\documentclass[a4paper,11pt]{article}
\usepackage[a4paper,textwidth=150mm,top=29mm,bottom=32mm,
  footskip=12mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsfonts,amssymb,amsthm,mathtools}
\usepackage{lmodern}
\usepackage{graphicx,booktabs,longtable,array,tabularx,enumitem}
\usepackage{xcolor,tikz}
\usetikzlibrary{arrows.meta,calc,positioning,patterns,decorations.markings}
\usepackage{needspace,etoolbox,microtype,url}
\usepackage[unicode,pdfpagelabels,hidelinks]{hyperref}
\usepackage{bookmark}
\definecolor{Link}{HTML}{15416C}
\definecolor{Ink}{HTML}{1B242A}
\definecolor{Jade}{HTML}{12566C}
\definecolor{Ochre}{HTML}{97480E}
\definecolor{Stone}{HTML}{4D5358}
\definecolor{Mist}{HTML}{E5EBEF}
\definecolor{Sea}{HTML}{8DD5D0}
\hypersetup{bookmarksnumbered=true,
  pdftitle={Uniform finiteness of limit cycles of planar polynomial vector fields},
  pdfauthor={},
  pdfsubject={An expository proof of the degree-uniform bound in Hilbert's sixteenth problem},
  pdfkeywords={Hilbert's sixteenth problem, limit cycles, uniform finiteness, quasianalyticity}}
\bookmarksetup{numbered,open,openlevel=0}
\allowdisplaybreaks[2]
\setlist{topsep=5pt,partopsep=0pt,itemsep=3.5pt,parsep=2pt,leftmargin=1.9em}
\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newtheorem*{theoremA}{Theorem A}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{construction}[theorem]{Construction}
\newtheorem{hypothesis}[theorem]{Hypothesis}
\newtheorem{notation}[theorem]{Notation}
\makeatletter
\newenvironment{localfigure}
  {\begin{center}\begin{minipage}{.97\linewidth}\centering\def\@captype{figure}}
  {\end{minipage}\end{center}}
\newenvironment{localtable}
  {\begin{center}\begin{minipage}{\linewidth}\def\@captype{table}}
  {\end{minipage}\end{center}}
\long\def\@makecaption#1#2{\vskip8pt
  \sbox\@tempboxa{\small\textsc{#1.}\enspace #2}%
  \ifdim\wd\@tempboxa>\hsize
    \noindent{\small\textsc{#1.}\enspace #2\par}%
  \else
    \global\@minipagefalse\hb@xt@\hsize{\hfil\box\@tempboxa\hfil}%
  \fi\vskip3pt}
\makeatother
\newcommand{\focus}[1]{\par\medskip\noindent\textbf{#1}\enspace\ignorespaces}
\newcommand{\observation}[1]{\par #1\par}
\newif\ifleannotes
\leannotesfalse
\newcommand{\source}[1]{\ifleannotes\par\smallskip
  \noindent{\footnotesize\textit{Lean}\enspace\texttt{\detokenize{#1}}}\par
  \fi\ignorespaces}
\makeatletter
\def\@oddfoot{\hfil\normalfont\hyperlink{contentslink}{\thepage}\hfil}
\let\@evenfoot\@oddfoot
\makeatother
\providecommand{\R}{\mathbb R}
\providecommand{\C}{\mathbb C}
\providecommand{\N}{\mathbb N}

\newenvironment{symbols}[1]{%
  \par\medskip\noindent\begin{minipage}{\linewidth}
  \small
  \if\relax\detokenize{#1}\relax\else
    \noindent\textbf{#1}\par\smallskip
  \fi
  \renewcommand{\arraystretch}{1.18}
  \noindent\begin{tabular}{@{}p{.31\linewidth}@{\hspace{.02\linewidth}}
          >{\raggedright\arraybackslash}p{.65\linewidth}@{}}
  \toprule}{\bottomrule\end{tabular}\end{minipage}\par\medskip}

\begin{document}
\thispagestyle{plain}
\pdfbookmark[0]{Title and abstract}{title}
\begin{center}
{\LARGE
 Uniform finiteness of limit cycles of\\
 planar polynomial vector fields\par}
\vspace{11pt}
{\small 15 December 2026\par}
\end{center}
\begin{abstract}
For every degree $d$, the number of limit cycles of a real planar
polynomial vector field of degree at most $d$ is bounded by a
finite integer depending only on $d$. We give an exposition of
OpenAI's proof following the subsequent Lean formalization.
If the cycle counts were unbounded at a fixed degree,
one system of equations would have infinitely many isolated
solutions. Its unknowns include the coefficients of the field.
We rule out such a sequence of solutions even when some
variables diverge arbitrarily fast and the limiting equation
in the remaining variables has a repeated root. The proof gives no
numerical bound. We compare the treatment of poles, exponential
errors, exceptional curves and short passages with the September
2026 preprint. The Lean supplement proves the formal statement.
\end{abstract}

\medskip
Let $V=(P,Q)$ be a real polynomial vector field on the plane.
A limit cycle is the image of a nonconstant periodic trajectory,
isolated among such images in the sense of Definition~\ref{intro:orbit}.
Write $n(V)$ for their number, allowing $+\infty$.
\begin{theoremA}
\leavevmode\phantomsection\label{intro:main}%
For every integer $d\ge1$ there is a finite integer $B(d)$
such that
\[
                    n(V)\le B(d)
\]
for every $V=(P,Q)$ whose two components have total degree at most $d$.
\end{theoremA}

A bound for each individual field would leave open the
possibility of a sequence of quadratic fields with more
and more cycles. Theorem~A rules out such a sequence at
every fixed degree. In our proof the field parameters become
unknowns in a system of equations. The decisive question is
whether one fixed system, obtained from the original one by
a finite list of operations, can have infinitely many isolated
solutions.

Why add equations? In the example of
Section~\ref{intro:family}, $\sin(x/a)$ has finitely many
zeros in $0<x<1$ for each $a>0$. Their number grows
without bound as $a$ tends to zero. Allow $a$ to vary
and the zeros trace straight lines. Add the equation
$x=1/2$ and there are infinitely many \emph{isolated}
solutions in the $(a,x)$-plane. The proof rules out
this last phenomenon for systems arising from cycles.

The result is Theorem~1.1 of \cite{OpenAI}. The present
proof follows the formal argument \cite{LeanH}.
Figure~\ref{fig:dependencies} shows how the parts fit.
Table~\ref{j:outline} locates their proofs, and
Section~\ref{diff:main} compares the two approaches.

\vfill
\noindent{\small\textit{Preparation of the article.}
OpenAI Codex produced this exposition. Claude Fable 5.2
assisted with critical reading of earlier drafts.
The verification in the supplement applies to the Lean
proof. The exposition and its adaptations have not had
independent human peer review.\par}
\clearpage
\thispagestyle{plain}
\pdfbookmark[0]{Contents}{contents}
\hypertarget{contentslink}{}
\begingroup
\setcounter{tocdepth}{1}
\makeatletter
\renewcommand{\l@section}[2]{%
  \par\addvspace{4pt}\noindent\begingroup
  \@dottedtocline{1}{0pt}{2.3em}{#1}{#2}\endgroup}
\makeatother
\tableofcontents
\endgroup
\setcounter{tocdepth}{3}
\medskip
\noindent\textbf{A first route through the argument.}
Start with the examples in Section~\ref{intro:question} and the
diagram in Figure~\ref{fig:dependencies}. Read the counting
principle (Theorem~\ref{c:count}), the geometric conclusion
(Theorem~\ref{g:family}) and the assembly of the bound
starting on page~\pageref{pr:A}. Table~\ref{j:outline} then
gives a route back to each premise.

\medskip
\noindent\textbf{A route through the analysis.}
Read the one-scale example in Section~\ref{j:curves}. Then
compare the hypothesis on a basic function
(Definition~\ref{a:uniform}) with the theorem that supplies
it for a passage (Theorem~\ref{t:supply}). These references
locate the dividing line between the general argument about
functions and the estimates specific to the equations.

\medskip
\noindent In the PDF, click a theorem reference to go to the
statement. Click the page number at the foot of a text
page to return to these contents.
Its bookmarks list the subsections. Appendix~\ref{d:chapter}
contains a glossary.
\clearpage

\section{Introduction}\label{intro:question}

Let $V=(P,Q)$ be a vector field on $\R^2$, with $P,Q$ real
polynomials. Write $\deg V=\max(\deg P,\deg Q)$ for the larger
of their total degrees. A zero polynomial is allowed at every degree.
The corresponding differential equations are
\begin{equation}\label{intro:field}
                       \dot x=P(x,y),\qquad \dot y=Q(x,y).
\end{equation}

\begin{definition}\label{intro:orbit}
A \emph{periodic orbit} is the image $C=\gamma(\R)$ of a nonconstant
solution of $\dot\gamma=V(\gamma)$ for which $\gamma(t+T)=\gamma(t)$ for
all $t$ and some $T>0$. It is a \emph{limit cycle} if there is an open set
$U\supset C$ such that every periodic orbit of $V$ contained in $U$ equals
$C$.
\end{definition}

Let $n(V)$ count the \emph{limit cycles} of $V$, with value $+\infty$
if there are infinitely many. The \emph{Hilbert number} of degree $d$ is
\[
 H(d)=\sup_{\deg V\le d} n(V).
\]

In this notation \hyperref[intro:main]{Theorem A} says that $H(d)<\infty$
for each $d\ge1$. The order of the choices is essential. We first
fix the degree and choose a finite bound. Both polynomials can
still vary afterwards. Even the sizes of the orbits and the times
needed to go around them are unrestricted.

\subsection{Orbits, isolation and uniformity}

A closed trajectory may be surrounded by other closed
trajectories, or it may be isolated. The image is what we
count. Changing the starting point or going around
the curve three times gives the same image. Equilibria do not count.
A curve may attract trajectories on both sides, repel them, or attract
on one side and repel on the other. The definition makes no choice
between these possibilities. One can also ask that no other periodic orbit
even meet $U$. Every orbit isolated in this stronger sense
satisfies Definition~\ref{intro:orbit}, so the same upper
bound applies under that convention.

Fix a degree, say five. Allow every coefficient in both polynomials of
degree at most five to vary, without any bound on its size. How many
limit cycles can there be in one phase portrait? Could fields of this
fixed degree have ten, a hundred, a million, then arbitrarily many cycles,
even though no single field has infinitely many? The last possibility is
the one that Theorem~A rules out.

The same $B(d)$ bounds the size of every finite selection of cycles.
No step assumes that the selection exhausts the cycles of a field.
If the set of cycles were infinite, we could choose
$B(d)+1$ distinct members and obtain a contradiction.

In Hilbert's list of problems \cite{Hilbert}, the question about
differential equations follows one about the topology of real algebraic
curves and surfaces. For differential equations he asked about both
the number of cycles and their relative positions. Theorem~A answers
the existence question about the number. It gives no formula for the
best bound and no classification of the ways in which cycles can nest.
Smale returned to the question of bounds in his list
of problems for the next century \cite[Problem~13]{Smale}.
At degree zero the conclusion is immediate, since a constant field has
no nonconstant periodic solutions.
\source{Hilbert16/ODE, Hilbert16/Statement, Hilbert16/Main}

\subsection{An explicit radial family}\label{intro:radial}

Let $p$ be a polynomial in one variable, choose $\omega>0$, and put
\begin{equation}\label{intro:radialODE}
 \dot x=-\omega y+x p(x^2+y^2),\qquad
 \dot y=\phantom{-}\omega x+y p(x^2+y^2).
\end{equation}
Away from the origin, polar coordinates give
\[
        \dot r=r\,p(r^2),\qquad \dot\theta=\omega .
\]
On an interval between successive zeros of $r p(r^2)$, the radius
moves strictly in one direction. Uniqueness prevents it from crossing a
zero. Thus if $p$ is nonzero, the cycles are exactly the circles
$r=\sqrt u$ for positive roots $u$ of $p$. If $p=0$, every circle is a
periodic orbit and none is isolated.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=.93, >=Latex, font=\small]
\foreach \k/\a/\b in {0/1/1,4.75/1/-1,9.5/-1/-1}{
  \begin{scope}[shift={(\k,0)}]
    \fill[Jade!6] (0,0) circle (1.53);
    \ifnum\a=1\relax
      \ifnum\b=1\relax
        \foreach \r in {.32,.6,.9,1.22}{
          \draw[Stone!80] (0,0) circle (\r);
          \draw[->,Stone!80] (\r,0) arc[start angle=0,end angle=60,radius=\r];
        }
        \node at (0,-1.94) {$p(u)=0$};
        \node[font=\small\sffamily,text=Stone] at (0,-2.48) {No isolated circle};
      \else
        \draw[Jade,thick] (0,0) circle (.95);
        \draw[Jade,->,thick] (.95,0) arc[start angle=0,end angle=60,radius=.95];
        \draw[Ochre,->,thick] (.23,0)--(.79,0);
        \draw[Ochre,->,thick] (1.49,0)--(1.05,0);
        \node at (0,-1.94) {$p(u)=1-u$};
        \node[font=\small\sffamily,text=Stone] at (0,-2.48) {Attracts on both sides};
      \fi
    \else
      \draw[Jade,thick] (0,0) circle (.95);
      \draw[Jade,->,thick] (.95,0) arc[start angle=0,end angle=60,radius=.95];
      \draw[Ochre,->,thick] (.79,0)--(.23,0);
      \draw[Ochre,->,thick] (1.49,0)--(1.05,0);
      \node at (0,-1.94) {$p(u)=-(u-1)^2$};
      \node[font=\small\sffamily,text=Stone] at (0,-2.48) {Attracts from outside};
    \fi
    \fill[Ink] (0,0) circle (.047);
  \end{scope}
}
\end{tikzpicture}
\caption{The straight arrows show the radial component of the velocity.
The actual trajectories also turn. In the middle example a nearby trajectory winds towards the circle.}\label{intro:circles}
\end{figure}

Write $R(r)$ for the radius after one turn starting at radius
$r$ close to $1$. In both isolated examples $R(1)=1$.
Linearizing the radial equation there gives
$\dot h=2p'(1)h$ for an infinitesimal change $h$ in radius.
One turn takes $2\pi/\omega$, so $R'(1)=e^{4\pi p'(1)/\omega}$.
For $p(u)=1-u$ we have $0<R'(1)<1$. A small change
of initial radius has a smaller effect on the radius
after one turn.
For $p(u)=-(u-1)^2$ we have $R'(1)=1$. The scalar equation
$R(r)-r=0$ therefore has a simple root in the first example
and a multiple root in the second. Both cycles are isolated.
A proof counting only simple fixed points must explain how it
also bounds cycles of the second kind.

Taking $p(u)=\prod_{j=1}^{k}(u-j)$ gives $k$ concentric cycles in
degree $2k+1$. This modest lower bound makes one point especially
clear. A number independent of the degree is impossible. Classical
constructions yield lower bounds of order $d^2\log d$
\cite{ChristopherLloyd,HanLi}. Examples with four cycles in degree two
\cite{ChenWang,Shi} and thirteen in degree three \cite{LiLiuYang} illustrate
how many cycles the radial construction misses.

\begin{remark}[Sharp bounds and examples in low degree]\label{intro:hexagon}
Producing a field with four cycles proves $H(2)\ge4$.
To conclude $H(2)=4$ one would also have to
exclude a fifth cycle for \emph{every} quadratic field.
Gerko's December 2026 Hexagon preprint \cite{Gerko2}
claims this sharp upper bound. Its main claim is
that at most three cycles can surround a single
equilibrium. It combines this with a restriction
on the distribution of cycles in two nests,
giving three around one equilibrium and one around
the other when there are four. The preprint also
reports a separate Lean proof of the bound, the
equality case and attainment. Theorem~A gives
finiteness for every degree and does not determine
$H(2)$. Our proof uses neither the sharp quadratic
bound nor its reported formalization.

For degree three, H.~Chen, He and Jia \cite{CHJ}
report three configurations with twenty-five cycles.
Gerko \cite{Gerko28,Gerko30} reports an explicit
field with twenty-eight cycles and then a rational
field with exactly thirty periodic orbits, all
hyperbolic. Be\v{s}evi\'c \cite{Besevic30} revisits
the thirty-orbit construction with new coefficients
and reports at least thirty hyperbolic cycles.
An exact count for one cubic field would give a
\emph{lower} bound for $H(3)$. It would leave open
whether some other cubic field has more cycles.

All four Hexagon records identify the text as
primarily AI-generated. The
\href{https://hexagonmath.org/about}{server}
moderates submissions without refereeing their
correctness. For the three deposits contributed
by Alex Gerko, the records say that no part
has been both checked and understood by a human.
He disclaims credit for \cite{Gerko30}. Be\v{s}evi\'c
reports human checking and understanding of some
parts and says that the analytic argument is only
partly formalized.

There is a connection to our supplement. With
Gerko's permission, its dynamics library adapts
local flow and periodic-orbit code from his
\texttt{FourCycles} project. Appendix~\ref{m:chapter}
lists the files. The formal proof supplied here
uses none of the four preprints' bounds.
\end{remark}

\focus{Growth with the degree.}
Among the 2026 preprints on lower bounds, Qin and
Sun \cite{QinSun} report order $d^2(\log d)^2$.
Liu, Qin and Sun \cite{LiuQinSun} report a lower bound
of order $d^{2.221004}$ for all sufficiently large $d$.
Lundberg \cite{Lundberg} reports $m^4$ nested hyperbolic
cycles in degree at most $12m$. We cite these and
the recent low-degree preprints as claims by their
contributors. None is a premise of the proof.
Such growth is compatible with
\hyperref[intro:main]{Theorem~A}, which supplies no rate.
Other constructions use perturbations of reversible centres
\cite{PT} or canard cycles \cite{ACDP}. Canard cycles are especially
instructive. The long passages that make an upper bound
difficult can also be used to produce many cycles.

\subsection{Why pointwise finiteness falls short}\label{intro:family}

Suppose we count instead the zeros in $0<x<1$ of
\[
                    f(a,x)=\sin(x/a),\qquad 0<a<1.
\]
For each $a$ there are only finitely many zeros. They occur at
$x=k\pi a$ for positive integers $k<1/(\pi a)$. Their number is
unbounded as $a\downarrow0$. The formula is analytic throughout
its open domain. Neither analyticity there nor a count for every
individual fibre settles the uniform question. This is
a rescaling of the example in \cite[Remark~11.3, p.~147]{OpenAI}.

Now let $a$ vary in the zero equation. The zeros run along lines, so
there are no isolated solutions in the two-dimensional open set.
Adding the single equation $x=1/2$ changes everything. The system has
infinitely many isolated solutions
\[
                     (a,x)=\left(\frac{1}{2\pi k},\frac12\right),
                     \qquad k=1,2,\dots .
\]
This is the reason for the somewhat unusual condition at the heart of
the proof. We will ask for finiteness of isolated solutions even in
systems \emph{derived} from the original one by a short list of
operations. The condition is imposed separately on each fixed derived
system. It does not demand a single bound for the infinitely many
systems one can derive.

\observation{A uniform bound across fibres will come from pointwise
finiteness of a larger collection of problems in which the parameters
are free to move.}

There is another trap. Closed curves can escape every bounded part of
the plane, even with bounded coefficients. In \eqref{intro:radialODE}, take
$p(u)=1-a^2 u$. Its cycle has radius $1/a$ for $a>0$ and disappears to
infinity as $a\downarrow0$. We will move any \emph{finite} selection
into a square and change the field along with it. The use of degree as
the only restriction makes this harmless.

\subsection{Return maps and isolation}

Cut a thin annulus around a periodic orbit by a short arc transverse
to the flow. Give the arc a coordinate $s$, with $s=0$ on the orbit.
Following a trajectory for one turn defines a local map $s\mapsto R(s)$.
Its fixed points give periodic orbits. The \emph{displacement}
$R(s)-s$ is analytic near zero. If it is not identically zero, it has
a first nonzero Taylor coefficient. This familiar fact about a
one-variable analytic germ explains why a single regular orbit is
manageable.

The domain on which one can make a full turn may deteriorate as the
field changes. A trajectory may spend a very long time near a
stationary point. Several such times may tend to infinity at different
rates. A limiting closed set may be made of trajectories joining
stationary points, a configuration known as a \emph{polycycle}.
A return map near such a set can contain powers, logarithms and
exponentials. A Taylor series at a regular orbit gives no common
neighbourhood or bound at that limit.

The proof will cut a turn into passages. It keeps the long times as
variables in equations for the endpoints. Cutting must be done with
a bound on the number of pieces depending only on $d$. The analysis
of a particularly long passage can then depend on the sequence of
solutions under investigation. These two uses of uniformity are
different and will be kept separate.

\subsection{Historical background}\label{intro:history}

\subsubsection{From closed curves to return maps}

One can view \eqref{intro:field} as an equation of directions
$P\,dy-Q\,dx=0$ wherever the field is nonzero. There need be no
algebraic equation for a closed integral curve. Degree bounds on the
number of components of an algebraic curve therefore do not
immediately bound $n(V)$. The analogy with the first part of Hilbert's
problem is a motivation, but it does not furnish the desired count.

A different use of algebraic geometry is to complexify the direction
equation and study the resulting foliation of the complex projective
plane. In 1955 Petrovskii and Landis proposed an argument of this
kind for a quadratic upper bound of three cycles \cite{PL}.
They extended the argument to higher degrees in 1957 \cite{PL57} and
published corrections to both papers in 1959 \cite{PLcorr}.
In a 1967 letter Landis and Petrovskii credit S.~P. Novikov
with pointing out a further error, in the proof of Lemma~12.
They make their conclusions conditional on that lemma
\cite{PLletter}. The four-cycle examples of
Chen and Wang and of Shi \cite{ChenWang,Shi} refuted
the quadratic bound. Ilyashenko's historical account
\cite{History} describes both the development of this method and
its lasting influence. Our complex variables are local to passage
maps and to the tests of their asymptotic expansions. We will not
count global leaves of a complex foliation.

\subsubsection{Dulac's question and the invisible remainder}

Dulac's problem asks for finiteness of $n(V)$ for one fixed field.
Dulac's memoir \cite{Dulac} developed expansions of return maps near
polycycles. There is a delicate uniqueness question behind such
expansions. On $s>0$ the two functions
\[
             s,\qquad s+e^{-1/s^2}\sin(1/s)
\]
have the same Taylor expansion at zero after smooth extension.
Both are increasing on some small interval. One has every point
fixed. The other has infinitely many isolated fixed points. Equality
to every algebraic order has not settled the fixed-point question.

Ilyashenko's treatment of nondegenerate singularities
and his account of Dulac's memoir \cite{Ilya84,Memoir}
explain the missing uniqueness step. Bamón proved
finiteness for each fixed quadratic field in 1986
\cite[Theorem~A]{Bamon}. Two ingredients were the
treatment of bounded graphics by Chicone and Shafer
\cite{CS} and Ilyashenko's result for hyperbolic graphics
\cite{Ilya84}. Écalle, Martinet, Moussu and Ramis
\cite{EMMR} announced a solution of the nonaccumulation
problem for a fixed field in 1987.
The work of Ilyashenko and of \'Ecalle on fixed-field finiteness
\cite{Ilya90,Ecalle90,Ilya,Ecalle,Digest} brought in complex domains and classes of
functions determined by suitable asymptotic data. Such uniqueness is
called \emph{quasianalyticity}. To use it one must be able to prove
that the class still contains the functions obtained by the operations
of the argument. Yeung \cite{Yeung} reports a gap in the 1991
approach. He gives an explicit counterexample to a
closure step for the proposed coefficient classes.
This threatens the inference of nonoscillation in
that argument. The counterexample concerns a function
class and supplies no polynomial field with infinitely
many cycles. A product or a derivative involving two
exponential scales can expose a term that was
negligible at the first scale.

We take no fixed-field finiteness theorem as a premise. We will need
two assertions about our own function class. First, its expansions
give a nonzero first coefficient or force local vanishing. Second,
this alternative remains available after solving a regular implicit
equation, differentiating, and repeating the procedure. The second
assertion will take considerably more work than applying the
ordinary implicit function theorem.

\subsubsection{Three other ways to seek uniformity}

\focus{Local cyclicity.}
Normalize the coefficients of a nonzero field to have norm one,
and compactify the plane. One can take limits of periodic orbits of
varying fields as compact sets. A local bound on the number of cycles
near each possible limiting configuration, valid throughout a
neighbourhood in parameter space, is called a bound on its
\emph{cyclicity}. Roussarie's program \cite{R88,Roussarie} uses compactness
to reduce a global bound to local bounds of this kind.
For the role of the topology of limits see also
Fran\c coise and Pugh \cite{FP}. For quadratic
fields, the list studied by Dumortier, Roussarie and Rousseau
\cite{DRR} contains 121 configurations. For a hyperbolic polycycle
with a return map and generic saddle eigenvalue ratios, Mourtada
\cite[Theorem~3]{Mourtada} bounded its cyclicity in a smooth
planar family by a function of the number of vertices.
For elementary polycycles in
generic families, one part of the Hilbert--Arnold problem \cite{IK},
Ilyashenko and Yakovenko \cite{IY} proved finite
cyclicity and Kaloshin \cite{Kaloshin} gave an explicit estimate.
For the configurations that occur in generic
families with few parameters, see Kotova and Stanzo \cite{KS}.
Gulkanov \cite{Gulkanov} reports a uniform bound for generic
smooth families on the sphere over a compact parameter space.
His December 2026 preprint invokes both uniform boundedness
for polynomial fields and a result of \cite{OpenAI} on neutral
periodic orbits. \hyperref[intro:main]{Theorem~A} alone does not supply
the result about neutral periodic orbits.

A much earlier landmark is Bautin's bound of three for the small
cycles born near a nondegenerate focus or centre under perturbations
within the quadratic family \cite{Bautin}.
This local bound allows a fourth cycle elsewhere in the plane.
Singular perturbations can lead to whole curves of
equilibria and to very long passages even in low degrees.

Here a finite subdivision is made for all fields of one degree.
The limiting configurations need not be classified individually.
Long and short passages have explicit equations, and their successive
endpoints must match. Degeneration now appears as a limit of solutions
of these equations.

\focus{Tame geometry.}
Speissegger surveys this approach in \cite{Survey}. In an
o-minimal structure, a definable family has uniformly bounded
numbers of connected components in its fibres. One way to see this
is to decompose the whole family into finitely many cells over
parameter space. Each cell contributes at most one connected set to
a fibre. If all the needed parametric transition maps could be put
in one such structure, one could count by this method. For results
on transition maps at nonresonant hyperbolic singularities see
\cite{KRS}. For algebras of germs determined by asymptotic
expansions see \cite{Speis,GKS}. Related finiteness ideas occur
in Khovanskii's theory of fewnomials and Wilkie's work on definability
\cite{Khov,Wilkie}. For cell decomposition see Knight, Pillay
and Steinhorn \cite{KPS} and van den Dries \cite{vdD}.
Van den Dries and Miller \cite{vdDM} study the real field
with restricted analytic functions and exponentiation.
For preparation results see Parusi\'nski \cite{Parusinski},
Lion and Rolin \cite{LionRolin} and Opris \cite{Opris}.
Cluckers and Miller \cite{CM} use preparation in studying
integration.

We prove the particular subdivision, preparation and local
finiteness results needed here in Sections~\ref{j:geometry}
and~\ref{j:flags}. For the general transition maps we prove just the
finiteness property required by the counting argument. There is no
assertion here that an arbitrary polynomial flow is definable in an
o-minimal structure. Even the flow of a linear centre, with
unrestricted time, contains the sine function.

\focus{The infinitesimal problem.}
Suppose $dH+\varepsilon\omega=0$ perturbs a family of regular ovals
$H=h$, with $\omega$ a polynomial one-form. Integrating the equation
along one perturbed turn gives the change in $H$ as
$-\varepsilon$ times the integral of $\omega$ along that turn.
If $\gamma_h$ is the unperturbed oval, the coefficient of
$\varepsilon$ in the return displacement of $H$ is therefore
$-\oint_{\gamma_h}\omega$. This function of $h$ is an Abelian integral. Its isolated zeros
are the subject of the infinitesimal Hilbert problem.
Khovanskii and Varchenko \cite{KhovProper,Varchenko}
proved existence of a bound in terms of the degrees of
$H$ and $\omega$. Binyamini, Novikov and Yakovenko
\cite{BNY} later gave an explicit bound.
The calculation clarifies the promise and the limitation
of first variation. A vanishing integral on a whole interval leaves
the displacement undecided, and the approximation near a singular
level needs separate justification.

\subsubsection{The sources of this argument}\label{hist:input}

The sequence of reductions used here originates in the OpenAI
preprint \cite{OpenAI}. The present account follows the
subsequent Lean proof \cite{LeanH}. It uses the same geometric
strategy and adapts the analytic part to the argument for
\texttt{Hilbert16.theoremA}. Section~\ref{diff:main} distinguishes
qualifications of statements in the September text from changes
of method and exposition.

Three choices in the formal proof are especially helpful for a
mathematical reader.
\begin{enumerate}
\item To disprove a uniform bound it suffices to give a countable
sequence of bad parameters. At each stage of the counting
argument a single regular perturbation can serve the entire
sequence then in use.
\item On a newly solved graph, the proof keeps the old functions and
rebuilds their expansions. The equations already solved and the
derivatives needed to solve one more equation are all retained.
\item Elimination transfers \emph{isolation} to a simpler problem
at each step. There is no need at the end to construct an entire
new arc of solutions of the original system.
\end{enumerate}
The complex uniqueness argument is still essential. It is used
where the first term of an expansion is decided, before the real
elimination argument asks for that term.

Some specific choices deserve attribution. The free
test curves and the changing sides of their domains,
the distinction between estimates along one curve
and estimates across a family, the successive scalar
solves, and the control of two separated rates follow
\cite{LeanH}. The proof there also supplies the
estimates for additive passages with a single choice
of amplitudes at all orders. Here we give a direct
polynomial proof of the geometric preparation, a
linear algebra proof of the minor estimate and one
set of analytic hypotheses for the five passage maps.
Appendix~\ref{m:chapter} gives a more detailed comparison.

\section{How the proof obtains a single bound}\label{intro:guide}
The next few pages explain the whole argument without any
estimates. One can read Figure~\ref{fig:dependencies} in
either direction. From the bottom up, ask what a uniform
count would require. From the top down, check that both
analytic arguments concern exactly the same functions.

\subsection{Reduction by contradiction}
Suppose a degree admits arbitrarily many cycles. The first step
places any finite selection of them in a fixed square and replaces
the field by one of the same degree bound with at least as many
hyperbolic cycles there. For such cycles the return map crosses the
identity with unequal slopes. This difference of slopes is what makes a
certain Jacobian minor of the matching equations nonzero.
We can then count connected components where the minor
does not vanish.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[
  every node/.style={align=center,font=\small},
  fact/.style={draw=Stone!75,rounded corners=2pt,inner xsep=4pt,
               inner ysep=6pt,text width=5.4cm,minimum height=12mm},
  depArrow/.style={thick,Stone,-{Stealth[length=2.1mm]}}]
 \node[fact] (p) at (-3.35,4.74) {\textbf{Differential equations}\\
  The five passage maps and their derivatives have expansions
  (\S\S\ref{j:models}--\ref{j:absolute}).};
 \node[fact] (u) at (3.35,4.74) {\textbf{Complex analysis}\\
  Expansions determine real leading terms, even after solving
  equations (\S\S\ref{j:curves}--\ref{j:graphs}).};
 \node[fact,text width=8.6cm] (e) at (0,1.84)
  {\textbf{A statement about zeros}\\
  These leading terms rule out an infinite sequence of isolated
  solutions to any one derived system (\S\S\ref{j:flags}--\ref{j:elim},
  \ref{f:chapter}).};
 \node[fact] (c) at (-3.35,-1.06) {\textbf{Counting in families}\\
   Each system has a uniform bound on the number of regular
   components in its fibres (\S\ref{c:chapter}).};
 \node[fact] (g) at (3.35,-1.06) {\textbf{Planar geometry}\\
   A finite list of these systems represents the hyperbolic cycles,
   apart from a bounded number of cycles (\S\ref{j:geometry}).};
 \node[fact,text width=8.6cm] (a) at (0,-3.96)
  {\textbf{One bound for the degree}\\
   Add the component bounds and the exceptions. The rotation
   argument extends this count to all limit cycles
   (\S\S\ref{r:chapter}, \ref{f:chapter}).};
 \draw[depArrow] (p.south)--([xshift=-3.35cm]e.north);
 \draw[depArrow] (u.south)--([xshift=3.35cm]e.north);
 \draw[depArrow] ([xshift=-3.35cm]e.south)--(c.north);
 \draw[depArrow] (c.south)--([xshift=-3.35cm]a.north);
 \draw[depArrow] (g.south)--([xshift=3.35cm]a.north);
\end{tikzpicture}
\caption{What each part of the proof supplies. Follow an arrow
from a result to its use. The geometric construction requires
only the real domains of the five passage maps.}
\label{fig:dependencies}
\end{figure}

There are three substantial obstacles left.
\begin{enumerate}
\item \textbf{Geometry.} Infinitely many different ways to go around
a closed curve would give infinitely many different systems. We
construct a finite list of possible sequences of passage rules.
Outside a bounded number of exceptions, every cycle is represented.
The connected components of the regular solution sets distinguish
the represented cycles.
\item \textbf{Uniformity.} One of these finitely many systems would
have arbitrarily many components as its parameters vary. The
counting principle then produces a \emph{fixed} derived system
with infinitely many isolated solutions, all its coordinates free.
\item \textbf{Analysis.} From these solutions take a sequence of
distinct points. Enlarge the system by writing the inputs and
outputs of the elementary functions as coordinates, with equations
to fix their values. If all effective inputs remain bounded, local
analytic geometry suffices. Otherwise we organize their rates of
escape, write a single scalar equation with the same local zeros
and eliminate the possibility of isolation.
\end{enumerate}

The parameters of a matching system include slots for
numbers read from the field and from the geometric subdivision.
We need one choice for a given field, shared by its represented
orbits. We require no continuous dependence of that choice
on the coefficients. This freedom to choose parameters relies on the
strength of hypothesis \eqref{c:weak} in the counting principle.
It covers \emph{every} regular square system derived by the
allowed operations, including new equations in derivatives
and Lagrange multipliers, once all parameters are free.
Analyticity of the original endpoints alone gives no such
conclusion. Sections~\ref{j:flags}--\ref{j:absolute} supply
the finiteness argument for those derived systems.

The transition from the second to the third step is decisive.
It frees us to pass to a subsequence and adapt the entire asymptotic
analysis to that sequence. No bound on the complexity of its
subsequence choices enters the bound on cycles.

\subsection{What happens in the unbounded case}

Imagine two positive times $L_i,W_i$ growing without bound. It can
matter whether $W_i/L_i$ tends to zero, whether $W_i-cL_i$ stays
bounded, and whether $W_i$ is comparable to $\log L_i$. A linear
change of variables followed by a finite number of logarithmic
comparisons produces an ordered list of scales
\[
 Z_1\gg Z_2\gg\cdots\gg Z_q\gg 1.
\]
Here $A\gg B$ means $B/A\to0$. The list, together with the relations
between its dependent and independent coordinates, is called a
\emph{flag}. Bounded variables near a limit $b$ are called
\emph{ordinary} variables and denoted by $y$. We seek an answer of
the form
\begin{equation}\label{intro:first}
  F=e^{-a\cdot Z}\bigl(g(y)+o(1)\bigr)
\end{equation}
with $g$ analytic and not identically zero near $b$. Local
vanishing of $F$ is the other possible answer.

The assertion $g\ne0$ as a germ allows $g(b)=0$. This distinction
explains much of the proof. Consider
\[
                   F(L,y)=y^2-e^{-L}.
\]
The first coefficient in \eqref{intro:first} is $y^2$. At $y=0$
it supplies no sign. Along the selected zeros $y=e^{-L/2}$, set
$y=e^{-L/2}u$. After division by $e^{-L}$, the equation is
$u^2-1=0$, with a simple zero at $u=1$. One can now vary $L$ and
solve for $u$, so the original point was not isolated.

In the full argument the centre about which to rescale can itself
be an implicit function. The width may have to be introduced as
a new scale. A lower-dimensional calculation may yield a quantity
too small to use as a divisor. The proof has to preserve earlier
equations, reconstruct the new coordinates and control the errors
in the derivatives. The number of ordinary variables and then the
order of vanishing in one direction give the two decreasing
integers in the induction.

\subsection{Why complex variables enter}

The first-term assertion is false for arbitrary analytic functions
on an open unbounded domain. Take $F(L)=e^{-L^2}\sin L$. On the
positive axis $F=o(e^{-NL})$ for every fixed $N$, but it has
isolated zeros arbitrarily far out. On the imaginary axis its
modulus at $it$ is $e^{t^2}|\sinh t|$. Complex growth distinguishes
this example from the functions to which our uniqueness argument
applies.

Here is a second obstruction. Even elementary passage equations
can have divergent asymptotic expansions. Let $0<\kappa<e^{-1}$ and
\[
 I(h)=\int_0^1 e^{-t/h} f(t)\,dt,\qquad
 f(t)=\frac{\kappa e^t}{1-\kappa e^t},\qquad h>0 .
\]
This integral is the inhomogeneous part of the endpoint of
$v'=-v/h+f(1-s)$ on $0\le s\le1$. Repeated integration by parts
gives, for fixed $N$,
\[
 I(h)=\sum_{j=0}^{N-1}h^{j+1}
       \bigl[f^{(j)}(0)-e^{-1/h}f^{(j)}(1)\bigr]
          +h^N\int_0^1 e^{-t/h}f^{(N)}(t)\,dt .
\]
The ordinary asymptotic series has coefficients
$f^{(j)}(0)=\sum_{k\ge1}k^j\kappa^k$. For every fixed $k$ their
$j$-th roots have lower limit at least $k$. Thus the series has
radius zero. In particular no convergent analytic germ in
$(h,e^{-1/h})$ represents $I(h)$ near zero. Such a germ, evaluated
at $(h,0)$, would have that same divergent series for its Taylor
series.

Nevertheless $f$ extends to a fixed complex neighbourhood of
$[0,1]$. Cauchy's estimate gives $|f^{(N)}|\le C A^N N!$ there
after a shrink. The integral remainder is at most
$Ch(Ah)^N N!$. Take $N=\lfloor1/(2Ah)\rfloor$. Using $N!\le N^N$
bounds this by $Ch\,2^{-N}$. The truncated formula, including
the two endpoints, now has exponentially small error.
The difficulty is to get such estimates \emph{and differentiate
them} as the truncation changes. Smooth interpolation of neighboring
truncations gives functions whose failure to be holomorphic is
exponentially small. We estimate that failure in the uniqueness
argument.

Finally, two exponential rates can collide, as in
\cite[Example~8.4, p.~103]{OpenAI}. For distinct
real $\alpha,\beta>0$,
\[
 \int_0^L e^{-\alpha(L-s)} e^{-\beta s}\,ds
 =\frac{e^{-\alpha L}-e^{-\beta L}}{\beta-\alpha}.
\]
At $\beta=\alpha$ the integral is $Le^{-\alpha L}$. The apparent
singularity is an artefact of splitting one function into two.
A bound on the real integral also does not give a bound on an
arbitrary fixed complex disc in $\beta$ when $\Im L$ grows.
This example explains why the proof sometimes keeps a group of terms
together and why it specifies the complex domains of its estimates.

\subsection{Order of the argument}

A first reading can follow the dynamics, the counting theorem and
the reduction to a sequence. Then read the \emph{statement} of the
graph elimination theorem and the final deduction of Theorem~A.
This gives the reader a list of obligations for the intervening
sections.

The analytic argument has two tasks. One concerns the special
functions produced by the differential equations. The other concerns
the operations performed on those functions. The first supplies
expansions with uniform estimates on complex domains. The second
shows how to keep those estimates while adding variables, taking
derivatives and solving a new regular equation on a graph. The
elimination theorem uses the resulting real conclusions. It does
not need to know which of the original differential equations
produced a particular function.

Why does Definition~\ref{a:uniform} require a function
of all the inputs to be fixed in advance? Suppose we know
a function near the positive integers and now need its values
near the half-integers. Small discs around the integers may
miss every new point. One of the changes of scales
permitted by the definition has exactly this effect (Example~\ref{a:ratemapexample}).
We specify one function of all the input slots before
changing scales. For each new layout we have to construct
a tree representing that same function. The limiting values
must also agree, near the ordinary centre, with a second
function fixed in advance. To differentiate,
we translate each input independently \emph{before}
imposing the equations between scales. To solve on a
particular real graph we also check that projection recovers
the old real inputs. These last identities have to be proved
for the graph in question.

Even when two projected free inputs differ by a quantity
tending to zero, the dependent inputs can be far apart.
Take a free node $z_0$ and a dependent node $z_1=e^{z_0}$.
At $z_0=n$ and $z_0=n+1/n$ the values of $z_1$ differ by
$e^n(e^{1/n}-1)\sim e^n/n$. Thus proximity of the free
inputs gives no fixed-radius neighbourhood in the full
space of nodes on which both sets of values can be read.

Keep track of three meanings of ``fixed.'' The geometric list
is fixed for a degree. A derived system and its sequence are
then fixed for a contradiction. Within that sequence, asking for
finitely many estimates fixes the precision, derivative orders and
domains \emph{before} a sufficiently late tail is chosen. An estimate
true eventually for each individual test can fail to hold uniformly
for a family. Whenever we vary a test, it matters which of these two
statements has been proved.

Table~\ref{j:outline} gives the principal implications.
Section~\ref{j:elim} is conditional on a calculus of leading
terms on graphs. Sections~\ref{j:curves}--\ref{j:graphs}
establish the calculus for a class of functions, and
Sections~\ref{j:models}--\ref{j:absolute} place the geometric
endpoint maps and their derivatives in that class.
For the final count we need both the elimination theorem
and membership of the geometric functions in the class
to which elimination applies. The last proof brings
these conclusions together.

\begin{table}[htbp]
\centering\small
\caption{Structure of the proof. The last column locates the
concluding argument for each result.}\label{j:outline}
\medskip
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}Xlr@{}}
\toprule
\S & Subject & Result & Proof, p.\\
\midrule
\ref{r:chapter} & Rotation of a finite set of cycles and rescaling
 & Cor.~\ref{r:square} & \pageref{r:square}\\[3pt]
\ref{c:chapter} & Uniform count of components in regular fibres
 & Thm.~\ref{c:count} & \pageref{pr:c:count}\\[3pt]
\ref{j:geometry} & A fixed finite family representing hyperbolic cycles
 & Thm.~\ref{g:family} & \pageref{pr:g:family}\\[3pt]
\ref{j:flags} & Independent coordinates on escaping sequences
 & Thm.~\ref{s:initial} & \pageref{s:initial}\\[3pt]
\ref{j:elim} & Elimination under the hypotheses on graphs
 & Thm.~\ref{e:exact} & \pageref{pr:e:exact}\\[3pt]
\ref{j:curves}--\ref{a:uniquechapter} & Uniqueness for a zero expansion
 & Thm.~\ref{a:uniqueness} & \pageref{pr:a:uniqueness}\\[3pt]
\ref{a:uniquechapter} & Recovery of the first nonzero coefficient
 & Thm.~\ref{a:recovery} & \pageref{pr:a:recovery}\\[3pt]
\ref{a:uniquechapter} & Recovery on moving tests with a common delay
 & Prop.~\ref{a:exactrecover} & \pageref{a:exactrecover}\\[3pt]
\ref{j:graphs} & Preservation of the algebra on implicit graphs
 & Thm.~\ref{a:protocol} & \pageref{a:protocol}\\[3pt]
\ref{j:models}--\ref{j:absolute} & Estimates for all five passage models
 & Thm.~\ref{t:supply} & \pageref{pr:t:supply}\\[3pt]
\ref{f:chapter} & Hereditary finiteness and the degree bound
 & \hyperref[intro:main]{Theorem A} & \pageref{pr:A}\\
\bottomrule
\end{tabularx}
\end{table}

By self-contained we mean relative to graduate real and
complex analysis, elementary algebra, ordinary differential
equations and the usual compactness and choice principles.
In particular we use implicit functions, existence, uniqueness
and analytic dependence for local flows, Cauchy integrals,
the maximum principle and the extension of a filter to an
ultrafilter. We prove the critical-value estimate needed for
counting, the crossing property of a closed orbit, polynomial
preparation, local finiteness of analytic sign conditions
and the uniqueness theorem for the expansions used here.
The comparison in Section~\ref{diff:main}
and the appendices are optional. Appendix~\ref{ex:chapter}
works through a family with a fold and a canard.
Appendix~\ref{m:chapter} gives the formal statement and
a concordance with Lean. Appendix~\ref{d:chapter} collects
notation, including the change of order of the scales
in the complex argument.

\section{How counting isolated points bounds whole families}\label{j:count}
If a field of degree at most $d$ has $k$ distinct limit cycles,
there is a field of degree at most $d$ with at least $k$
hyperbolic cycles. We first prove this for each finite $k$.
We then give a separate
criterion for counting components of regular fibres. Its
hypothesis concerns isolated zeros with all parameters free.
\begin{symbols}{Two counts in this section}
$V_\mu,\ R,\ D$ & Rotated field, local return map and return displacement.\\
$p,\ x,\ F(p,x)$ & Parameters, unknowns and equations for the second count.\\
$g_j$ & Strictly positive function measuring a domain constraint.\\
\end{symbols}
\subsection{Rotation and rescaling}\label{r:chapter}

The perturbation must work for many cycles of the same
field at once. A small rotation of one sign can destroy a
cycle. In that case a rotation of the opposite sign produces
two nearby hyperbolic orbits. We first determine which sign
works on each side of each cycle, then choose one sign for
the whole field. This way of using Duff's rotation
\cite{Duff} is already part of the argument of
\cite[\S11.4]{OpenAI}. We follow the formulation
in the formal proof \cite{LeanH}, keeping track of
distinct orbits for an arbitrary finite selection.
Corollary~\ref{r:square} separates the existence of
a field with the required orbits from the consequence
for $H(d)$.

\subsubsection{A first return}

Throughout this subsection $V$ is a real analytic field on a planar open
set. Write $\phi^V_t(z)$ for its local flow. We use uniqueness and
analytic dependence on initial point, time and analytic parameters.
To obtain analytic dependence on a compact interval of
existence, cover the solution arc by finitely many flow
neighbourhoods and compose the corresponding short-time
maps. Each short-time map is analytic by Picard iteration
on a complex time disc with a smaller polydisc of initial
values and parameters. Completeness of the flow is unnecessary.

Let $\gamma$ be a nonconstant periodic trajectory.
Its image is compact and, by uniqueness, contains no
stationary point. The set of periods of $\gamma$ is a
closed subgroup of $\R$ containing a positive number.
It is different from $\R$ since $\gamma$ is nonconstant.
Thus it has a smallest positive element $T$. If two
times in $[0,T)$ gave the same point, uniqueness would
make their difference a smaller positive period.
The image is therefore a regular simple closed curve.
By the same uniqueness argument distinct periodic
orbit images are disjoint.

Fix $z$ on such a curve $C$. Choose a vector $v$ so that
$\det(V(z),v)>0$. Write $\sigma(s)=z+sv$. We use only a short
open interval of this straight section. Suppose a field $V_\mu$
depends analytically on a real parameter $\mu$, with $V_0=V$.
The equation
\[
              \phi^{V_\mu}_{\tau}(\sigma(s))=\sigma(r)
\]
determines a unique pair of analytic functions
$\tau(s,\mu)$ and $R(s,\mu)$ near $(s,\mu)=(0,0)$
with $\tau(0,0)=T$ and $R(0,0)=0$. Indeed, subtract
$\sigma(r)$ from the left side. The columns of the
Jacobian in $(\tau,r)$ at $(T,0)$ are $V(z)$ and $-v$,
which are independent by the choice of $v$.

After shrinking the section and the input neighbourhood,
$\tau(s,\mu)$ is the time of the \emph{first} return.
On any closed subinterval of $(0,T)$ the central
trajectory stays a positive distance from $z$. Near
times $0$ and $T$ the velocity normal to the line
of the section has fixed nonzero sign. Together
these facts exclude an intervening crossing of the
short section, also for small $s,\mu$ by continuous
dependence. In particular, if $R(s,\mu)=s$,
the orbit through $\sigma(s)$ makes one closed turn, stays in any
prescribed open neighbourhood of $C$ for sufficiently small $s,\mu$,
and meets the short section just once per turn. Distinct such fixed
points give distinct images. The return map is defined on a possibly
smaller section than the one into which it maps.

\begin{definition}
A periodic orbit of a real analytic planar field is
\emph{hyperbolic} if the derivative of the first-return map
on a short analytic transverse section through a point of the
orbit differs from one at that point. In the family above,
at a fixed point $R(s,\mu)=s$ the test is
$\partial_s R(s,\mu)\ne1$.
\end{definition}

On two short transverse sections the return maps are conjugate by
the analytic passage from one section to the other. This passage
has the inverse obtained by flowing back. Thus the definition is
independent of the point and section. The derivative is positive.
To see this at the base orbit, write $\gamma(t)=\phi^V_t(z)$.
Set $w(t)=\partial_s\phi_t^V(\sigma(s))|_{s=0}$.
Both $w(t)$ and $V(\gamma(t))$ solve the variational
equation $\dot w=DV(\gamma(t))w$. Hence their
determinant is multiplied in one turn by
\begin{equation}\label{r:multiplier}
            \exp\left(\int_0^T \operatorname{div}V(\gamma(t))\,dt\right).
\end{equation}
The extra velocity term from differentiating the return time drops
out of the determinant. Since $V(\gamma(T))=V(z)$ and $w(0)=v$,
\eqref{r:multiplier} is exactly $\partial_s R(0,0)$. For $l$
complete turns the multiplier is its $l$-th power. For a hyperbolic
orbit this too differs from $1$.

\begin{example}
At a positive root $u$ of $p$ in \eqref{intro:radialODE} the transverse
linearization is $\dot{\delta r}=2u p'(u)\delta r$. The multiplier
is $\exp(4\pi u p'(u)/\omega)$. A multiple root gives a nonhyperbolic
cycle, whereas a simple root gives a hyperbolic one.
\end{example}

\subsubsection{The sign of a rotation}

The sign calculation is an instance of Duff's theory
of rotated vector fields \cite{Duff}. For the radial
example, a rotation replaces the radial factor $p$
by $p-\mu\omega$. Thus near $u=1$ the factor
$-(u-1)^2$ has two simple zeros after a small
negative rotation and none after a positive one.
We need the sign rule even when there is no radial
coordinate. Let $J(a,b)=(-b,a)$, and take
\[
       V_\mu=V+\mu JV,\qquad
       (P_\mu,Q_\mu)=(P-\mu Q,Q+\mu P).
\]
The angle is $\arctan\mu$ and the length factor is
$\sqrt{1+\mu^2}$, the same at every nonstationary point.
For a polynomial $V$ the degree cannot increase.
Write $D(s,\mu)=R(s,\mu)-s$ for the return displacement.

\begin{lemma}\label{r:variation}
For $V_\mu=V+\mu JV$ and $\det(V(z),v)>0$,
one has $\partial_\mu D(0,0)>0$.
\end{lemma}

\begin{proof}
Along $\gamma(t)=\phi^V_t(z)$ put
$w(t)=\partial_\mu\phi^{V_\mu}_t(z)|_{\mu=0}$.
Then $w(0)=0$ and $\dot w=DV(\gamma)w+JV(\gamma)$. We need the
component across the trajectory. In determinant form this is
$h(t)=\det(V(\gamma(t)),w(t))$. For a two by two matrix $A$,
\[
 \det(Au,w)+\det(u,Aw)=(\operatorname{tr}A)\det(u,w).
\]
Consequently
\[
 h'(t)=\operatorname{div}V(\gamma(t))h(t)+|V(\gamma(t))|^2 .
\]
The forcing term is strictly positive. Multiplying by the integrating
factor gives
\[
 h(T)=\int_0^T
 \exp\left(\int_s^T \operatorname{div}V(\gamma(t))\,dt\right)
       |V(\gamma(s))|^2\,ds>0 .
\]
Differentiating the return equation gives
$w(T)+V(z)\partial_\mu\tau(0,0)=v\partial_\mu R(0,0)$.
Thus $\partial_\mu D(0,0)=h(T)/\det(V(z),v)>0$.
\end{proof}

Although $D$ need not have a simple zero in $s$, it now has a simple
zero in $\mu$. We use the implicit function theorem in that direction.

\begin{lemma}\label{r:sides}
Let $C$ be a limit cycle of $V$. To each side
$s>0$ or $s<0$ of the section through $z\in C$
one can assign a sign. For every sufficiently small
nonzero $\mu$ of that sign, the field $V_\mu$ has
a hyperbolic periodic orbit meeting that side.
If the two signs agree, the two orbits of $V_\mu$
have distinct images.
\end{lemma}

\begin{proof}
The local solutions of $D(s,\mu)=0$ are exactly $\mu=f(s)$ for an analytic function
$f$ with $f(0)=0$. If $f$ vanished identically, the nearby fixed
points of $R(\cdot,0)$ would produce distinct whole orbits in the
isolating neighbourhood. Thus $f(s)=a s^m+O(s^{m+1})$ for some $m\ge1$
and $a\ne0$. Its derivative is nonzero on each sufficiently short
punctured side. Assign the sign of $f$ on that side. The two
signs agree for even $m$ and differ for odd $m$. Monotonicity
and continuity give a solution for every sufficiently small $\mu$
of the assigned sign. By Lemma~\ref{r:variation}, $D_\mu$ stays
positive near $(0,0)$. Hence
\[
                   D_s(s,f(s))=-D_\mu(s,f(s))f'(s)\ne0 .
\]
The fixed point is simple and the orbit hyperbolic. Distinctness
follows from the first-return construction.
\end{proof}

\begin{localfigure}
\begin{tikzpicture}[scale=1.0,font=\small,>=Latex]
\foreach \k/\m in {0/3,5.9/2} {
 \begin{scope}[shift={(\k,0)}]
  \draw[->,Stone] (-1.8,0)--(1.85,0) node[right]{$s$};
  \draw[->,Stone] (0,-1.2)--(0,1.6) node[above]{$\mu$};
  \draw[dashed,Ochre] (-1.72,.63)--(1.67,.63);
  \draw[dashed,Ochre] (-1.72,-.63)--(1.67,-.63);
  \ifnum\m=3\relax
    \draw[domain=-1.4:1.48,samples=50,very thick,Jade] plot(\x,{.4*\x*\x*\x});
    \fill[Ochre] (1.163,.63) circle(.06);
    \fill[Ochre] (-1.163,-.63) circle(.06);
    \node[font=\small\sffamily] at (0,-1.72){One for each sign};
  \else
    \draw[domain=-1.55:1.55,samples=50,very thick,Jade] plot(\x,{.55*\x*\x});
    \fill[Ochre] (1.07,.63) circle(.06);
    \fill[Ochre] (-1.07,.63) circle(.06);
    \node[font=\small\sffamily] at (0,-1.72){Two for one sign};
  \fi
 \end{scope}
}
\end{tikzpicture}
\caption{Local zero sets in the transverse coordinate $s$ and the rotation parameter $\mu$. A horizontal line selects one perturbation.}
\end{localfigure}

\subsubsection{One sign for an entire collection}

\begin{proposition}\label{r:aggregate}
Suppose $k$ distinct limit cycles of a real analytic planar field
lie in an open set $U$. A single sufficiently small signed rotation
produces at least $k$ distinct hyperbolic periodic orbits in $U$.
\end{proposition}

\begin{proof}
Choose disjoint open neighbourhoods in $U$ of the $k$ compact,
pairwise disjoint curves. Shrink the return constructions to keep
their closed turns in these neighbourhoods. Of the $2k$ sides, at
least $k$ have the same assigned sign. Choose that sign and a
magnitude small enough for all $k$ constructions. Orbits in
different neighbourhoods are different. Within one neighbourhood,
Lemma~\ref{r:sides} counts different images.
\end{proof}

It would be too much to claim that every selected cycle persists
under one sign of rotation. The proof preserves the \emph{total
count}. This is exactly what a uniform bound needs.

\begin{corollary}[Reduction to the square]\label{r:square}
Let $d$ be a degree bound and $k,B$ nonnegative integers.
\begin{enumerate}
\item If a planar polynomial field of degree at most $d$
has $k$ distinct limit cycles, there is a planar polynomial
field of degree at most $d$ with at least $k$ distinct
hyperbolic periodic orbits wholly in $(-1,1)^2$.
\item If all fields of degree at most $d$ have at most $B$
hyperbolic periodic orbits wholly in $(-1,1)^2$, then
$H(d)\le B$.
\end{enumerate}
\end{corollary}

\begin{proof}
Fix a field $V$ of degree at most $d$ and select any
$k$ distinct limit cycles. Choose $L>0$ so large that
their union lies in $(-L,L)^2$. The dilation $z\mapsto z/L$ takes the
orbits to orbits of $z\mapsto V(Lz)/L$ and takes isolating open sets
to isolating open sets. Apply Proposition~\ref{r:aggregate} in the
unit square. Both modifications respect the degree bound,
which proves part 1. Under the hypothesis of part 2
we get $k\le B$ for every finite selection of cycles
of every such field. This proves the bound on $H(d)$.
\end{proof}

\begin{example}[Degree one]
Let $\gamma$ be a nonconstant periodic solution of
$\dot z=Az+b$. Integrating over one period shows
that its mean $z_0$ satisfies $Az_0+b=0$.
Homotheties about $z_0$ now give periodic solutions
$z_0+c(\gamma(t)-z_0)$ for $c>0$. Their maximum distances from
$z_0$ distinguish the images. As $c\to1$ the whole images lie in
any prescribed neighbourhood of the original image. Hence $H(1)=0$.
\end{example}
\source{Hilbert16/Rotation/Variation, Hilbert16/Rotation/Branch}
\source{Hilbert16/Rotation, Hilbert16/Rescale, Hilbert16/Reduction}

\subsection{From isolated solutions to components of fibres}\label{c:chapter}

Given analytic equations $F(p,x)=0$, how many connected
components can their solution set in $x$ have when the
parameter vector $p$ is fixed? We seek one bound
valid for every $p$. To prove it we let one coordinate
of $p$ at a time become an unknown. This part of the
argument applies to general analytic systems.

Compare the use of derivatives in Rolle-type counting
\cite{KhovRolle}, and the uniform finiteness results
of Gabrielov and Bierstone--Milman \cite{Gabrielov,BM}
for subanalytic sets. Here we do not assume that a
family of solutions is subanalytic up to its boundary.
We connect the two counts by finding a critical point
in each component of a regular fibre and writing
equations for those points.

For a classical use of critical points to bound the
topology of real algebraic sets see \cite{MilnorBetti}.
The induction on parameters here originates in
\cite[Theorem~11.2]{OpenAI}. In that proof a single
linear tilt serves a countable sequence of fibres in
the rectangular case. The formal development
\cite{LeanH} uses the same device in the square
case too. It proves both the common choice of tilt
in Lemma~\ref{c:tilt} and the resulting uniform bound
in Corollary~\ref{c:pointcomp}. We use these results
in both parts of the induction.

\subsubsection{Open domains and the equations we may add}\label{c:derived}

Identify each finite-dimensional real space with a Euclidean space.
Write $z=(p,x)$ with $p\in\R^a$, $x\in\R^n$,
and take an analytic map $F\colon U\to\R^k$
on an open set $U\subset\R^{a+n}$.
With $U$ we are given a finite list of positive analytic functions
$g_1,\ldots,g_l$ on $U$, called \emph{margins}. We require
\begin{equation}\label{c:closed}
 \{z\in U:g_1(z),\ldots,g_l(z)\ge\delta\}\quad
 \text{is closed in }\R^{a+n}\quad\text{for every }\delta>0.
\end{equation}
For $l>0$ this is equivalent to $\min_j g_j(z_i)\to0$ whenever
$z_i\in U$ converges to a point outside $U$. For an empty list
of margins it requires $U$ itself to be closed.

One way to arrange \eqref{c:closed} is to start in the whole space,
impose $g_1>0$, then impose $g_2>0$, and so on, each function
analytic on the preceding open set. Indeed a limit with all
margins at least $\delta$ passes the first test by continuity,
then the second, and so on. This allows, for instance, using $\log x$
in a test conditioned on $x>0$. Imposing a further analytic strict
inequality and appending its left hand side to the list preserves
\eqref{c:closed}. So does taking the inverse image by a linear map,
by continuity.

Call $(U,g,F)$ a \emph{system}. Its fibre at $p$ is
\[
              S_p=\{x:(p,x)\in U,\ F(p,x)=0\}.
\]
The system has \emph{full row rank} if
$D_xF(p,x)\colon\R^n\to\R^k$ is onto at every
$(p,x)\in U$ with $F(p,x)=0$. It is \emph{regular
square} if $k=n$ and this derivative is invertible
at every such point. Include the cases of no parameters and of
no equations. The determinant of an empty square matrix is $1$.

\begin{definition}[Derived system]\label{c:def}
Start with the given system, including its margins. Repeat finitely
many of these operations.
\begin{enumerate}
\item Change the grouping into parameters and unknowns, or pull the
whole system back by a surjective linear map of total coordinate
spaces. This allows extra variables.
\item Adjoin equations, keeping the equations already present.
\item Impose a strict inequality $G>0$ and add $G$ to the margins.
\end{enumerate}
In the last two operations the expressions may use coordinates,
real constants, the current equations and margins, reciprocals of
current margins, addition, subtraction, multiplication and
arbitrary partial derivatives. Under pullback by a
surjective linear map $A$, the new domain is $A^{-1}(U)$,
the margins are $g_j\circ A$ and the equations are
$F\circ A=0$. With no operations the derived system
is the original one.
\end{definition}

Finite-dimensional linear and multilinear operations amount to
arithmetic in coordinates. Several equations can be adjoined at
once. In particular we can select the open locus of a minor
$\Delta\ne0$ by adding the margin $\Delta^2$.

\begin{definition}[Hereditary finiteness]\label{c:hereditary}
A system has \emph{hereditary finiteness} if every derived
system has only finitely many isolated zeros in its total
open set of parameters and unknowns. Isolation is tested
with \emph{all} coordinates free.
\end{definition}

This property passes to every derived system by concatenating
the two finite lists of operations. It also implies the following
weaker property, sufficient for the counting argument.
\begin{equation}\label{c:weak}
 \begin{gathered}
 \text{Every regular square derived system with zero parameters}\\
 \text{has only finitely many solutions.}
 \end{gathered}
\end{equation}
Indeed its solutions are isolated by the inverse function theorem.
Property~\eqref{c:weak} is hereditary too.
\source{Hilbert16/Margins, Hilbert16/Datum, Hilbert16/Expressions, Hilbert16/Derived}

\begin{theorem}[Counting principle]\label{c:count}
If a full-row-rank system satisfies \eqref{c:weak}, there is
a natural number $N$ such that every $S_p$ has at most $N$
connected components. In particular hereditary finiteness suffices.
\end{theorem}

We prove the bound first for regular square systems by
induction on the number of parameters. Freeing one parameter
makes a curve out of a family of discrete fibres. Conversely,
adding critical-point equations to a regular fibre gives a
square system at the same parameter count. We describe this
second step first.

\subsubsection{A minimum in each component}\label{c:critical}

Use the function
\[
       \rho(p,x)=1+|x|^2+\sum_{j=1}^l g_j(p,x)^{-2}.
\]
For fixed $p$ add a linear tilt $t\cdot x$, $t\in\R^n$.
Every sublevel set of $\rho+t\cdot x$ on $S_p$ is compact.
In fact $|x|^2+t\cdot x\ge |x|^2/2-|t|^2/2$ gives a bound on $|x|$
and bounds every reciprocal. Thus all the margins are bounded
away from zero. A convergent sequence in the sublevel stays in
$U$ at its limit by \eqref{c:closed}, and the equations and
sublevel inequality persist there. The assertion follows.
For each nonempty component choose one point and
the sublevel determined by the value of $\rho+t\cdot x$
there. Since the component is closed in $S_p$, its
intersection with this sublevel is compact. A minimum
on the intersection is a minimum on the whole component.

Assume full row rank. The fibre is then a manifold with open
components, so each such minimum is local on $S_p$. There is
a Lagrange multiplier $\lambda\in\R^k$ satisfying
\begin{equation}\label{c:lagrange}
           F(p,x)=0,\qquad
           D_xF(p,x)^{\mathsf T}\lambda-\nabla_x\rho(p,x)=t .
\end{equation}
For fixed $t$ these are $k+n$ equations in the
$k+n$ unknowns $(x,\lambda)$, with parameters $p$.
Pull the original system and its margins back by
$(p,x,\lambda)\mapsto(p,x)$. Adjoin the $n$
multiplier equations in \eqref{c:lagrange}. For
the resulting square system let $\Delta$ be the
determinant of its Jacobian in $(x,\lambda)$ and
adjoin the margin $\Delta^2$ to restrict to
$\Delta\ne0$. This gives a regular square derived
system, denoted by $K_t$. We must choose $t$ so
that this restriction retains a minimum in each
component of the fibres we wish to count.

We need just the equal-dimension case of Sard's critical-value
theorem \cite{Sard}. Here is a direct proof, including the
reason one derivative suffices.

\begin{lemma}[Critical values in equal dimensions]\label{c:sard}
For a $C^1$ map from a second-countable $n$-manifold
to $\R^n$, the image of the points where the derivative has
rank less than $n$ has Lebesgue measure zero.
\end{lemma}
\begin{proof}
For $n=0$
there are no such points. Otherwise cover the manifold by
countably many compact coordinate cubes inside charts.
In one cube let $M$ bound the derivative and let $\omega$
be its modulus of continuity. Subdivide into cubes of side
$h$. In each cube meeting the critical set, linearize at a
critical point. The error is at most
$\sqrt n h\,\omega(\sqrt n h)$ by integration on a segment.
The linearized image is in a hyperplane and has diameter
at most $\sqrt n h M$. Thus the image of the little cube
lies in a rectangular box with $n-1$ sides $O(h)$ and one
side $O(h\,\omega(\sqrt n h))$. The orientations may differ.
Summing the volumes of $O(h^{-n})$ boxes gives a bound
tending to zero. Countable subadditivity proves the assertion.
\end{proof}

\begin{lemma}[One tilt for a sequence]\label{c:tilt}
Suppose the system has full row rank. For any sequence $p_i$
one $t$ can be chosen so that each component of each $S_{p_i}$
supplies a solution of $K_t$ at $p_i$. Distinct components
supply distinct solutions.
\end{lemma}

\begin{proof}
Skip empty fibres. For $p=p_i$ with $S_p\ne\varnothing$,
the manifold $S_p\times\R^k$ has dimension $(n-k)+k=n$.
Define
\[
  \Psi_p\colon S_p\times\R^k\to\R^n,\qquad
  \Psi_p(x,\lambda)=D_xF(p,x)^{\mathsf T}\lambda-\nabla_x\rho(p,x).
\]
By Lemma~\ref{c:sard} the critical values of each
$\Psi_{p_i}$ form a null set. Choose $t$ outside
the countable union of these sets. At any preimage
of $t$, $D\Psi_{p_i}$ is invertible on the tangent
space of the manifold. A vector in the kernel of the
Jacobian of \eqref{c:lagrange} must first be tangent to
$S_p\times\R^k$, and then must be in the kernel of this invertible
derivative. Thus the Jacobian is invertible. Every minimum
gives a solution that survives the determinant restriction.
The $x$ coordinates distinguish the components.
\end{proof}

\begin{corollary}\label{c:pointcomp}
Suppose the system has full row rank and that for each fixed $t$
the number of solutions in a fibre of $K_t$ is bounded uniformly
in $p$. Then the number of components of $S_p$ is bounded
uniformly in $p$.
\end{corollary}

\begin{proof}
Otherwise take $p_i$ with more than $i$ components. Lemma~\ref{c:tilt}
supplies one $t$ for this sequence. The bound at this $t$ is
exceeded for large $i$.
\end{proof}

\observation{There need be no tilt regular at every parameter and no
bound uniform in all tilts. A single tilt regular on a countable
sequence is enough.}
\source{Hilbert16/Critical, Hilbert16/Sard, Hilbert16/Counting}

\subsubsection{Trading a parameter for a curve}

Now suppose $F$ is regular square and $a>0$.
Write $p=(b,s)$ with $s\in\R$. Regard $s$ as an unknown.
At fixed $b$ let
\[
  C_b=\{(s,x):(b,s,x)\in U,\ F(b,s,x)=0\}.
\]
Invertibility of $D_x F$ makes $C_b$ locally a
graph of $x$ over $s$. The following global
consequence lets us count an entire fibre.

\begin{lemma}\label{c:line}
For every $b$ and $s_0$, each connected component
of $C_b$ meets the hyperplane $s=s_0$ in at most one point.
\end{lemma}

\begin{proof}
On the curve the vector field
\[
            \left(1,-(D_xF)^{-1}\partial_s F\right)
\]
is tangent to $C_b$ by differentiation of $F(b,s,x)=0$.
The first coordinate of each integral curve increases
at unit speed. By the local graph property the image
of a maximal integral curve is open in $C_b$.
Uniqueness makes these open images disjoint or
identical, so each connected component is one such
image. Strict increase of $s$ gives the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{c:count}]
\leavevmode\phantomsection\label{pr:c:count}%
First prove a uniform \emph{point} bound for all regular square
systems with \eqref{c:weak}, by induction on $a$, the number of
parameters. With $a=0$ this is \eqref{c:weak} applied to the
system itself. Otherwise free $s$ as above. The resulting
system in $(s,x)$ has full row rank, since the
Jacobian still contains the invertible block $D_xF$.
It inherits \eqref{c:weak}. At each fixed tilt
$t\in\R^{n+1}$ its system $K_t$ is regular square
with $a-1$ parameters and satisfies \eqref{c:weak}. Apply
the induction hypothesis and then Corollary~\ref{c:pointcomp}.
This bounds the number of components of the curve uniformly
in $b$. Lemma~\ref{c:line} gives the same bound on points of
the original fibre, uniformly in $(b,s)$.

Now return to any rectangular full-row-rank system with
\eqref{c:weak}. For each $t$, the square result just proved
bounds the points in the fibres of $K_t$, at the original
number of parameters. Apply Corollary~\ref{c:pointcomp}
once more.
\end{proof}

The induction only returns to a square problem after the
parameter count has decreased. This explains why adding the
multipliers, which increase the number of unknowns, causes
no circularity.

\subsubsection{Counting selected solutions}\label{c:select}

In the application it is enough that $D_xF$ have full rank at
some distinguished solutions. At other solutions it may even
vanish. Take all $k$-column minors $\Delta_j$ of $D_xF$.
The restrictions by $\Delta_j^2>0$ are called \emph{regular
charts}. The counting principle gives a bound $N_j$ for the
number of components in any fibre of such a chart, provided
the original system has hereditary finiteness.

\begin{proposition}[Finite list of systems]\label{c:sum}
Fix a degree bound $d$, a nonnegative integer $M$ and a finite
list of systems $E_w$ with margins satisfying \eqref{c:closed}
and with hereditary finiteness. Suppose that for every polynomial
field $V$ of degree at most $d$ one can choose a single parameter
value $p_w(V)$ per system, shared by all orbits of this field,
with the following properties.
\begin{enumerate}
\item For all but at most $M$ of the hyperbolic periodic
orbits in $(-1,1)^2$, there exists a representative
$(w,x)$ with $(p_w(V),x)$ in the open domain of
system $w$, $E_w(p_w(V),x)=0$ and $D_x E_w(p_w(V),x)$
surjective. Here $E_w$ also denotes the equation map.
\item For fixed $V,w$ and minor $j$, the representatives
of two distinct orbits never lie in one connected
component of chart $j$ in the fibre at $p_w(V)$.
\end{enumerate}
Write $N_{w,j}$ for the uniform component bound for chart $j$
of system $w$. Then
\begin{equation}\label{c:sumformula}
                 M+\sum_w\sum_j N_{w,j}
\end{equation}
bounds both the number of hyperbolic periodic orbits in the square
and the number of limit cycles in the whole plane for every
such field.
\end{proposition}

\begin{proof}
For any finite list of represented orbits choose one solution
and one nonvanishing minor per orbit. Record the index $w$,
the minor index $j$, and the connected component of that chart
in the fibre at $p_w(V)$ through the solution.
By item 2 this assignment is injective on the
chosen orbits. There are at most $\sum_{w,j}N_{w,j}$
such records, independently of $V$. Item 1 adds
at most $M$ exceptions. The conclusion for limit
cycles follows from Corollary~\ref{r:square}(2).
\end{proof}

The choices of parameter values for a field need not depend
analytically, or even continuously, on its coefficients. The
equations and margins as functions of the independent parameters
must be analytic on their stated open domains. More than one
system and more than one chart may represent a single orbit.
This can only enlarge the sum. It is the two assertions in
Proposition~\ref{c:sum}, together with hereditary finiteness,
that the rest of the article will prove.
\source{Hilbert16/Curve, Hilbert16/Counting, Hilbert16/Minor, Hilbert16/Matching}

\section{Representing cycles by finitely many systems of equations}\label{j:geometry}
Cut a closed orbit into arcs. The endpoint of one arc
must equal the starting point of the next, and the last
arc must end where the first began. To use these equations
we must bound the number of arcs, choose their endpoint
formulas from a fixed finite list and show which orbits
one connected component of the solution set can represent.
The precise conclusion is Theorem~\ref{g:family}.
\subsection{What information must an endpoint map keep?}\label{g:saddle}

Fix a positive integer $d$. Write $a$ for the coefficient vector of a
field $V_a=(P_a,Q_a)$ of degree at most $d$. We have to count
hyperbolic periodic orbits in the open square $D=(-1,1)^2$ by
Corollary~\ref{r:square}(2). We shall
represent them, apart from a bounded number of exceptions, by zeros of
a finite list of analytic systems. The list is fixed before $a$ is chosen.

The plan of preparing scalar equations, subdividing the plane
and matching passages around one turn comes from
\cite[\S\S9--10, 11.2]{OpenAI}. The choices of coordinates,
the five models and the short connectors below follow the
formal construction \cite{LeanH}. Here we prove the needed
one-variable preparation directly for semialgebraic functions.
We also identify the pointwise semialgebraic tests that suffice
even for a passage whose formula involves an integral
(Proposition~\ref{g:interior}).

Why not describe each orbit by composing short pieces
of the flow? For initial points in the closed square
and coefficients in a bounded set, one short time
works uniformly, and the endpoint is analytic in
the initial point, time and coefficients. But an
orbit may spend arbitrarily long near an equilibrium.
A bound on the duration of each piece gives no bound
on the number needed for a complete turn. We reserve
short flow maps for crossing the boundaries of
regions. Inside each region we use a monotone coordinate
as time and solve a scalar equation for the other coordinate.

\subsubsection{One passage past a saddle}

A linear example shows what information an equation for a
passage must retain. Consider
\[
                  \dot x=x,\qquad \dot y=-\alpha y,
                    \qquad\alpha>0 .
\]
Take a short horizontal entering section at $y=b$, with
$b>0$ small. Leave at the vertical section $x=c>0$.
Starting at $(\xi,b)$ with $0<\xi<c$, the time to
the second section is $L=\log(c/\xi)$. The
outgoing height is
\[
                   y_{\rm out}=b e^{-\alpha L}
                                   =b(\xi/c)^\alpha .
\]
This map from the entering section to the exiting section
is a linear example of a Dulac map \cite{Roussarie,Compensator}.
For nonintegral $\alpha$ the power of $\xi$ has no analytic extension to zero.
In fact if $\alpha\to0$ as $\xi\to0$, even the limiting
height depends on the path of approach. Setting
$\xi=c\exp(-k/\alpha)$ gives $y_{\rm out}=b e^{-k}$
for each fixed $k>0$.

To retain analyticity at every finite input, we use a larger system.
Keep $L$ and the total damping $W$ as separate variables
and impose
\[
       \xi e^L=c,\qquad W=\alpha L,\qquad
                    y_{\rm out}=b e^{-W}.
\]
The three equations are analytic on an open set in
$(\xi,L,W,y_{\rm out})$. We can differentiate in $L$
and $W$ independently. At a solution the second
equation recovers the damping $\alpha L$ of the
actual passage. There is no requirement that the eigenvalue ratio $\alpha$
be rational. In the later preparation it is the
\emph{exponents of certain coordinate powers} that must
be rational. Variable rates such as $\alpha$ can enter
through independent clock or gain arguments.

For a nonlinear passage we may have no elementary expression
for the outgoing height. We use the exact solution of a scalar
initial-value problem as a function in the matching equations.
The next subsection lists the five types that suffice. On a
first reading, it is enough to remember two features of the
list. Each map follows a small state from one end to the
other. We can shrink the permitted state, amplitude and parameter
boxes without imposing an upper bound on the duration.

\focus{Terminology for a passage.}
A \emph{clock} in a planar chart is a coordinate that varies
strictly monotonically along the arc and can replace flow time.
In an endpoint map the clock arguments are positive quantities
such as the elapsed length $L$ and the accumulated damping $W$.
A \emph{gain} is a scalar multiplier in the equation for the state.
A \emph{kernel} is an analytic function appearing in that equation.
Some of its inputs are prescribed functions of the coordinates,
called \emph{profiles}. In a layer, the \emph{base} is the end
from which the layer is measured. An \emph{argument slot} is
one independent coordinate of the map. Its \emph{physical}
value is the one computed from the given field and orbit segment.

The \emph{annular} case uses $\log|u|$ as a coordinate, on
one side of $u=0$. The term places no topological condition
on the shape of the region in the plane. A scalar equation
\emph{regular at the limit} has a finite limiting state and
a nonvanishing denominator there, with the polynomial limits
specified before Proposition~\ref{g:descent}. A \emph{regular}
system or solution chart refers to the Jacobian rank in the
unknowns, as in Section~\ref{c:chapter}.

Tables~\ref{g:notation} and~\ref{g:dictionary} give the main
symbols and relate the independent model inputs to the
coordinates used to compute them.

\begin{table}[!ht]
\begin{symbols}{Notation from the planar field to the matching equations}
$a,\ V_a,\ D$ & Field coefficients, the field $(P_a,Q_a)$ and the open square $(-1,1)^2$.\\
$\mathcal U,\ p(a)$ & A choice of limiting conditions on fields and points. The tuple $p(a)$ stores data shared by the orbits of field $a$.\\
$c(a),\ t,\ u,\ v$ & Centre in the horizontal coordinate, chart time $\log|x-c(a)|$, affine state, and logarithmic state $\log|u|$ in \eqref{g:ann}.\\
$G,\ N,\ D_0$ & Gain, numerator and denominator of the rational scalar equation \eqref{g:rat}.\\
$R,\ m,\ A,\ H$ & Rescaling factor, order of vanishing and the two polynomials in the descent \eqref{g:depressed}.\\
$B,\ F,\ X_i,\ Z_i$ & Gain coefficient, kernel and profiles in \eqref{g:regular} and \eqref{g:ann}. The pointwise gain $b$ includes the exponential multiplying $B$.\\
$s,\ g,\ R,\ H_0,\ I_0$ & New clock, correction, resonant series and constants in Lemma~\ref{g:clock}.\\
$s_0,\ k,\ w$ & In the two-clock rule, the limiting slope, the slope after correction and the corrected coordinate in \eqref{g:affine}.\\
$L,\ W,\ e,\ \zeta$ & Clock arguments, base $e=0$ or $1$, and initial state of an endpoint map.\\
$b,\ B,\ c$ & Independent gain arguments in the four box equations of Definition~\ref{t:box}.\\
$q,\ v,\ v_+,\ p_+$ & Lower end, absolute coordinate, upper end and corrected upper end of an additive model.\\
$\delta,\ b_0,\ \chi,\ U$ & The coefficient of $\log(v/q)$ is $\delta q$. The lower bound on $q$ is $b_0$. The corrected coordinate and logarithmic length are $\chi,U$ in \eqref{t:clock}.\\
$E,\ E^+,\ \mathcal D$ & Endpoint map, atom with extra inputs and open domain of physical arguments.\\
$w,\ A_i,\ X,\ E_w$ & For matching, the list of passage labels, marked points, all the unknowns and the equations tying them together.\\
$M,\ k,\ H_i$ & Bound on cuts, number of interior runs and section-to-section maps along one turn.\\
$a_i,\ b_i,\ a_0,\ a_1$ & The profiles have amplitudes $a_i,b_i$. In Section~\ref{g:models}, $a_0,a_1$ are the ordered planar ends $(A,A')$ of Definition~\ref{g:serves}.\\
\end{symbols}
\caption{The same passage is described first by chart
coordinates and later by endpoint arguments. Several
letters change meaning between the two descriptions.}
\label{g:notation}
\end{table}

The letter $v$ denotes a rescaled state in
Lemma~\ref{g:tie} and the moving centre of a translation
in Proposition~\ref{g:descent}. The function $b(a,x)$ denotes the translation
in Lemma~\ref{g:poles} and $b$ in \eqref{g:depressed}
is the constant term after translation. We write $b_0=b$
when we index the coefficients in the descent.
The variables $w$ in that descent, in
the rescaling of Lemma~\ref{g:tilt} and in the
linearization at a simple root are local state
coordinates. We specify the two annular uses of $w$
in Table~\ref{g:dictionary}. In the final matching
argument $w$ indexes an entire list of passages.

\subsection{The five models and their endpoint maps}\label{t:chap}
\source{Hilbert16/Interior/BridgeSupply}
\source{Hilbert16/Interior/LinkSupply}

Let \(z(t)\) solve a scalar analytic differential equation with
initial state \(z(0)=\zeta\). For parameter values and initial
states admitting a solution on \([0,1]\), the \emph{endpoint map}
returns \(z(1)\). For the study of such maps between transverse
sections near singularities see \cite{Roussarie,Mourtada,IY}.
We specify five models. In their definitions \(t\) is normalized
time and primes denote \(d/dt\). Later in this section we derive
the equations from a planar field. First we address their domains.
Two arguments related along an orbit may vary independently in
a matching equation or in a derivative of that equation. We
therefore specify an open set for each map and prove that it
extends analytically past each finite boundary point.

\subsubsection{Layers measured from either end}

Let \(p\) range near \(p_0\) in a finite-dimensional real
coordinate space. Fix a real analytic germ \(f(p,u,z)\) at
\((p_0,0,0)\), and write
\[
                 \widetilde f(p,u,z)=f(p,u,z)-f(p,0,z).
\]
With two lists of profiles \(v,u\), use the notation
\(\widetilde f((p,v),u,z)=f(p,v,u,z)-f(p,v,0,z)\).
Only the profiles in \(u\) are set to zero. Either list may be empty.
The size of each profile is specified by a signed
\emph{amplitude}. For exponential profiles put
\[
 d_0(t)=t,\qquad d_1(t)=1-t,\qquad
 E_{e,s}(t)=e^{-s d_e(t)}\quad(e=0,1).
\]
The layer \(E_{e,s}\) is one at the end \(e\) and, for \(s>0\),
decays towards the other end. In the first two models fix
positive rational \(r_i\) and bases \(e_i\in\{0,1\}\), and set
\(u_i=a_i E_{e_i,r_i L}\). Throughout, the choices of germ,
rates, bases and orientation are part of the model. The
parameters \(p\), the amplitudes and \(\zeta\) are arguments
of the endpoint map.

\begin{definition}[Ordinary box]\label{t:box}
The additional arguments are \(L,b,B,c\). Choose one entry
of the following table as the right side of \(dz/dt\).
\[
\begin{array}{c|cc}
 &\text{short }(0<L<2) &\text{long }(L>1)\\ \hline
\text{unweighted}& b f(p,u,z)&
 b f(p,0,z)+L c\,\widetilde f(p,u,z)\\
\text{weighted}& b E_{e,\lambda L} f(p,u,z)&
 L B E_{e,\lambda L} f(p,u,z).
\end{array}
\]
In the weighted rules fix \(\lambda>0\) rational and a base
\(e\). Unused arguments can be omitted. If a common list
of arguments includes a positive \(W\), the box ignores it.
\end{definition}

For example, in a long unweighted physical passage we may
have \(b=Lc\). The two summands then add to \(Lc f(p,u,z)\).
The independent map must still make sense for nearby \(b,c\)
with \(b\ne Lc\). The subtraction in the second summand
is what permits this on arbitrarily long intervals.

\begin{definition}[Damped simple root]\label{t:damped}
Take independent \(L,W>0\) and use
\[
                      z'=-Wz+L\widetilde f(p,u,z).
\]
The ratio \(W/L\) ranges over \((0,\infty)\). In the
physical derivation, a change of clock absorbs the
nonvanishing analytic factor in the damping rate, leaving
the constant coefficient \(-W\) in normalized time.
\end{definition}

\begin{definition}[Two-clock annulus]\label{t:two}
Fix bases \(d_i,e_j\in\{0,1\}\) and rational rates
\(s_i>0,\alpha_j,\beta_j\). Fix real constants
\(0\le k_0<k_1\) and \(m_j>0\) for each mixed rate.
The open conditions
on the clocks are
\[
      L>0,\qquad k_0L<W<k_1L,\qquad
                   \alpha_j L+\beta_j W>m_j L .
\]
Put \(v_i=b_i E_{d_i,s_i W}\) and
\(u_j=a_j E_{e_j,\alpha_jL+\beta_jW}\).
The equation is \(z'=L\widetilde f((p,v),u,z)\).
\end{definition}

Only the mixed rate as a whole needs to be positive.
Its coefficients can have either sign. A change of units
\(W'=\kappa W\), \(\kappa>0\) constant, replaces
\(s_i,\beta_j,k_0,k_1\) by
\(s_i/\kappa,\beta_j/\kappa,\kappa k_0,\kappa k_1\),
respectively. If this makes the rates rational, we can
use Definition~\ref{t:two} in the new units and call its
endpoint with \(W'\). The geometric construction already
gives rational rates in its chosen units.

\subsubsection{Layers in an absolute coordinate}

In the last two models the independent arguments include
\(q,p_+\) and \(\delta\), with \(p_+>q>0\) and
\(|\delta|<1/2\). The absolute coordinate \(v\) has lower
end \(q\) and upper end \(v_+\). The argument \(p_+\)
specifies the upper end in the corrected coordinate
\(\chi\). Thus \(v_+\), the length \(L\) in \(\chi\) and
the logarithmic length \(U\) are functions of \(q,p_+,\delta\).
\begin{equation}\label{t:clock}
 \chi(v)=v+\delta q\log(v/q),\qquad
 \chi(v_+)=p_+,\quad v_+>q,\qquad L=p_+-q,\quad U=\log(v_+/q).
\end{equation}
Indeed \(\chi(q)=q\) and \(1/2<\chi'(v)<3/2\) for
\(v\ge q\). This proves existence and uniqueness of \(v_+\).
The implicit function theorem applies even at \(p_+=q\),
where \(v_+=q\). For \(s>0\) write
\[
               P_{0,s}(v)=(v/q)^{-s},\qquad
               P_{1,s}(v)=(v/p_+)^s .
\]
The indices \(0,1\) denote the lower and upper bases in the
absolute coordinate. The upper power is normalized using the
independent argument \(p_+\), so its value at \(v=v_+\) is
\((v_+/p_+)^s\).

\begin{definition}[Additive simple root]\label{t:addroot}
For the increasing traversal use \(\epsilon=1\) and
\(v=q e^{Ut}\). For the decreasing traversal use
\(\epsilon=-1\) and \(v=q e^{U(1-t)}\).
Fix bases \(e_i\) and positive rational rates \(r_i\).
With \(u_i=a_i P_{e_i,r_i}(v)\) use
\[
                  z'=-U(v+\delta q)z+\epsilon U\widetilde f(p,u,z).
\]
Along a decreasing traversal the lower base corresponds to
\(t=1\) and the upper base to \(t=0\).
\end{definition}

\begin{definition}[Additive annulus]\label{t:addann}
Put \(v=q+(v_+-q)t,\ A_0=q,\ A_1=p_+\). For fixed bases
\(d_i,e_j\), positive rational \(s_i,r_j\) and rational
\(\beta_j\), use
\[
 \begin{aligned}
 v_i^{\rm slow}&=b_i P_{d_i,s_i}(v),\\
 u_j&=a_j(v/A_{e_j})^{\beta_j}
       \exp(-4r_j|\chi(v)-A_{e_j}|),\\
 z'&=(v_+-q)\widetilde f((p,v^{\rm slow}),u,z).
 \end{aligned}
\]
In the exponential, the absolute value stands for
\(\chi(v)-q\) when \(e_j=0\) and \(p_+-\chi(v)\)
when \(e_j=1\). Use these signed analytic expressions
also to continue the equation.
\end{definition}

\subsubsection{Open domains and finite boundaries}

\begin{definition}[Restricted model domain]\label{t:boxes}
For a fixed model take the open conditions on its clocks
above. Require \(p\) to belong to a bounded open coordinate
box about \(p_0\), and each amplitude, the initial state
\(\zeta\) and each of the box arguments \(b,B,c\) in use
to lie in a bounded open interval about zero.
In either additive model require also
\[
                 q>b_0,\qquad |\delta|<\delta_0,
                     \qquad b_0>0,\quad 0<\delta_0<1/2 .
\]
Call the intersection \(\mathcal D\). A further restriction
shrinks any of these boxes or intervals about their
centres, decreases \(\delta_0\), or increases \(b_0\).
It retains the same clock inequalities.
\end{definition}

The radii of the bounded boxes do not depend on the
clocks. All tests for \(\mathcal D\) are strict
polynomial inequalities.

\begin{proposition}[Real domains]\label{t:domains}
Fix a model and a real neighbourhood of \(0\) in state space.
There is a restricted domain \(\mathcal D\) such that for
every argument tuple in \(\overline{\mathcal D}\) the solution
with initial value \(\zeta\) exists on \([0,1]\) and stays in
that neighbourhood. The endpoint \(E\) extends real analytically
near every finite point of
\(\overline{\mathcal D}\). In either additive model, write
\(v\in[q,v_+]\). In the annulus take \(v=q+(v_+-q)t\)
and \(b_0\ge|\beta_j|/r_j\) for every fast layer. Then
\begin{equation}\label{t:amplitudebound}
\begin{aligned}
 &|\log(v_+/p_+)|\le1,\qquad 1\le v/q,\qquad v/p_+\le e,\\
 &|P_{\epsilon,s}(v)|\le e^s,\qquad
       \int_q^{v_+} |P_{\epsilon,s}(v)|\,\frac{dv}{v}\le e^s/s
                   \qquad(\epsilon=0,1,\ s>0),\\
 & |u_j(t)|\le e^{|\beta_j|}|a_j|E_{e_j,r_j(v_+-q)}(t)
          \qquad\text{in the annulus}.
\end{aligned}
\end{equation}
All conclusions persist under every further restriction.
\end{proposition}
\begin{proof}
Take a closed complex polydisc about the centre of the
kernel inside the domain of a holomorphic representative.
On a smaller concentric polydisc we have \(|f|\le C\) and
\(|\widetilde f|\le C\sum|u_i|\) by integrating the first
derivatives in \(u\) along the segment from \(0\) to \(u\).
Take the state disc small enough that its intersection with
the real axis lies inside the prescribed neighbourhood.
Write the equation as \(z'=-D(t)z+R(t,z)\), with
\(D=0,W\) or \(U(v+\delta q)\). All three coefficients
are nonnegative, also at finite boundary points. Up to
the first exit from the state disc, variation of constants
therefore gives
\[
                 |z(t)|\le|\zeta|+\int_0^t|R(s,z(s))|\,ds .
\]

In a short box the integral is at most \(C|b|\).
In either long box use
\(L\int_0^1 E_{e,rL}\,dt\le 1/r\) for \(r>0\),
also at \(L=0\). The weighted integral is bounded by
\(C|B|/\lambda\), and the unweighted one by
\(C(|b|+|c|\sum_i |a_i|/r_i)\). For a damped root
the same estimate gives \(C\sum_i|a_i|/r_i\).
In the two-clock annulus the first list is bounded
by its amplitudes and the second gives the integral
bound \(C\sum_j|a_j|/m_j\).

For the two additive models, \eqref{t:clock} gives
\[
 |p_+/v_+-1|\le|\delta|Ue^{-U}\le|\delta|/e,\qquad
                         |\log(v_+/p_+)|\le1 .
\]
In the increasing coordinate \(\ell=\log(v/q)\in[0,U]\)
the two powers are \(e^{-s \ell}\) and
\((v_+/p_+)^s e^{-s(U-\ell)}\). Integrating in
\(d\ell=dv/v\) gives the second line of \eqref{t:amplitudebound}.
In either traversal of the simple root it bounds
\(\int_0^1 |R(t,z(t))|\,dt\) by
\(C\sum_i e^{r_i}|a_i|/r_i\).
For the annulus use, for \(q\le x\le y\le v_+\),
\[
 q\log(y/x)\le y-x,\qquad \chi(y)-\chi(x)\ge(y-x)/2 .
\]
Choose \(b_0\ge\max_j|\beta_j|/r_j\) when the list
is nonempty. Let \(D_j(v)\) be \(v-q\) at base zero
and \(v_+-v\) at base one. The preceding inequalities give
\[
 |(v/A_{e_j})^{\beta_j}|\le e^{|\beta_j|}e^{r_jD_j(v)},
 \qquad
 \exp(-4r_j|\chi(v)-A_{e_j}|)\le e^{-2r_jD_j(v)}.
\]
In particular the decay in \(\chi\) dominates the possible
growth of the power. Multiplication gives
\[
              |u_j|\le e^{|\beta_j|}|a_j|E_{e_j,r_j(v_+-q)}.
\]
Each slow profile is bounded by \(e^{s_i}|b_i|\).
With the multiplier \(v_+-q\) in the equation, integration
of the fast layers bounds the integral of \(|R|\) by
\(C\sum_j e^{|\beta_j|}|a_j|/r_j\).

Shrink the ordinary parameter, amplitude, initial state and
gain intervals so that, even on their closures, the profiles
stay in the smaller polydisc and the bound on \(|z(t)|\)
is strictly below the radius of the state disc. This excludes
first exit and permits continuation up to \(t=1\).
At any fixed finite tuple in \(\overline{\mathcal D}\)
the whole solution arc lies in the analytic domain of the
equation. Picard iteration
on a complex time disc gives holomorphic dependence near
each point of the arc. Finitely many such steps give an
analytic endpoint near the given argument. This works at
a collapsed interval as well, because the formulas for
the fields extend there.
\end{proof}

We leave strict margins when choosing the final boxes. For
example, compute the two-clock bounds with \(m_j/2\) before
selecting the amplitudes. For the additive bounds, first
choose a lower threshold for \(q\) and an upper threshold
for \(|\delta|\) satisfying the proof, then take \(b_0\)
larger and \(\delta_0\) smaller. The estimates then continue
to hold when arguments approach the boundary of
\(\mathcal D\).

\begin{remark}[A real representative]\label{t:realvalue}
Fix the representative of the field on the polydisc just used.
In an additive equation require \(q,p_+>0\), \(|\delta|<1/2\)
and take the solution \(v_+>q/2\) of \(\chi(v_+)=p_+\) whenever
it exists. It is unique since \(\chi'>0\) on that interval.
This convention also works when \(p_+\) decreases slightly
past \(q\). In all five equations use the endpoint along
\([0,1]\) wherever the field is defined in a neighbourhood
of the solution arc inside its analytic domain. These real
inputs form an open set containing \(\overline{\mathcal D}\).
Uniqueness along the segment and the finite sequence of
complex time discs in the proof give a single real
analytic function on this open set. Extend it to a function
of all real arguments by assigning zero outside the open
set, and denote that function also by \(E\). The domain
used for orbit matching remains \(\mathcal D\).
This extension lets us speak of \(E\) and its derivatives
near inputs approaching that domain's boundary.
\end{remark}

\subsubsection{Independent ratio and logarithm arguments}\label{t:guards}
\source{Hilbert16/Interior/LinkScaleRatio}
\source{Hilbert16/Interior/LinkLogProxy}

\begin{definition}[Endpoint atom]\label{t:atom}
Write \(x\) for all physical arguments of a model on
\(\mathcal D\). An ordinary box has atom \(E\) itself
on \(\mathcal D\). In each of the other models use a
pair of positive quantities \(T_1,T_2\).
\[
 (T_1,T_2)=
  \begin{cases}
    (L,W)&\text{for the damped root and the two-clock annulus},\\
    (p_+-q,q)&\text{for the two additive models}.
  \end{cases}
\]
Add two independent arguments \(J_{12},J_{21}\)
satisfying
\begin{equation}\label{t:ratiotests}
 J_{12},J_{21}>0,\qquad
 |J_{12}T_2-T_1|<1,\qquad
 |J_{21}T_1-T_2|<1 .
\end{equation}
In the additive cases add also \(J^{\log}_1,J^{\log}_2\)
satisfying \(|e^{J^{\log}_i}-T_i|<1\) for \(i=1,2\).
Denote the resulting open domain by \(\mathcal D^+\)
and the projection onto \(x\) by \(\pi\). For the box
take \(\mathcal D^+=\mathcal D\) and \(\pi\) the identity.
The \emph{atom} is \(E^+=E\circ\pi\).
The physical call assigns \(J_{ij}=T_i/T_j\)
and, if required, \(J^{\log}_i=\log T_i\).
\end{definition}

Every physical call lies in \(\mathcal D^+\). For example,
the ratio tests allow \(J_{12}\) to vary near \(T_1/T_2\)
with \(T_1,T_2\) held fixed. On \(\mathcal D^+\), any partial
derivative involving at least one differentiation in an
extra argument vanishes. The extension at finite
boundary points follows by projection from
Proposition~\ref{t:domains}. The benefit of the extra
arguments appears when \(T_1,T_2\) diverge at different
speeds. Even away from the exact ratio graph the first
error bound in \eqref{t:ratiotests} forces
\(J_{12} T_2/T_1\to1\) when \(T_1\to\infty\).

\paragraph{From chart coordinates to model inputs.}
Normalized time on $[0,1]$ is called $t$ in
Definitions~\ref{t:box}--\ref{t:addann}. In the
derivations we write $\xi$ for this time and
reserve $t$ for a chart clock. In the definitions,
$u_i,v_i$ are profiles, with amplitudes $a_i,b_i$.
In the charts, $u$ is a scalar state and
$v=\log|u|$ in the logarithmic equation.
The endpoint is always the final value of the
model state $z$. Table~\ref{g:dictionary} lists
the substitutions after their derivation.

\subsection{What one family of equations must accomplish}\label{g:prep}

\begin{definition}[Allowed formulas]\label{g:syntax}
For each model with its germ, orientation, rates and other fixed data,
fix a choice of the restrictions of Definition~\ref{t:boxes}
that satisfies Proposition~\ref{t:domains}. This assignment
of domains is part of the data in this definition.

Start with constants and real variables. Build a formula by finitely
many applications of the following operations to earlier formulas.
\begin{enumerate}
\item Addition, subtraction, multiplication, division with nonzero
denominator, the real exponential, and the logarithm of a positive
argument.
\item Evaluation in the interior of a compact box of a function
real analytic in a neighbourhood of the box.
\item Evaluation of an endpoint map of
Definitions~\ref{t:box}--\ref{t:addann} on the assigned domain.
One may use the extra arguments of Definition~\ref{t:atom}.
\end{enumerate}

The domain is specified by successive strict inequalities as in
Section~\ref{c:derived}. Write each test as $g>0$
with $g$ an allowed formula defined wherever the preceding
tests hold. For a nonvanishing test $H\ne0$ use $g=H^2$.
These functions $g$ are the margins of the system. In particular,
before applying any function we impose the inequalities of its
domain, pulled back by its arguments. We call a formula
\emph{elementary in the charts} if it uses no endpoint functions.
\end{definition}

All formulas are analytic on their open domains. A nonzero test can
use the square of the quantity being tested. A norm test on a box can
use the separate coordinate inequalities. A power $b^r$ with $b>0$
means $\exp(r\log b)$. To give the intermediate values
their own variables, order the operations of the formula
and write the output of step $j$ as $v_j$. If its
expression in the inputs $x$ and earlier values is
$H_j(x,v_1,\ldots,v_{j-1})$, adjoin the equation
$v_j-H_j(x,v_1,\ldots,v_{j-1})=0$. The Jacobian in
the added variables $(v_j)_j$ is triangular with ones
on the diagonal.

\begin{theorem}[Matching systems in bounded degree]\label{g:family}
For every assignment in Definition~\ref{g:syntax} and
each degree $d$ there are an integer $M$, a finite-dimensional
real parameter space and a finite list of systems $E_w(p,X)=0$
on open domains of Definition~\ref{g:syntax}. For each
coefficient vector $a$ of degree at most $d$, there is
one choice $p=p(a)$ for all the systems and all the
orbits of $V_a$. With this choice one can assign
representatives $(w,X)$ to all but at most $M$ of
the hyperbolic periodic orbits of $V_a$ in $D$,
with the following properties.
\begin{enumerate}
\item For each representative, $(p(a),X)$ belongs to
the domain of system $w$, $E_w(p(a),X)=0$ and
$D_X E_w(p(a),X)$ is surjective.
\item Fix $a,w$. Each connected component of the
solutions in $X$ with $D_X E_w(p(a),X)$ surjective
contains representatives of at most one orbit.
The same assertion holds upon further restriction
to a regular chart of Section~\ref{c:select}.
\end{enumerate}
Once the assignment is fixed, the dimensions, systems, domains
and exception bound depend only on $d$. The choice $p(a)$ need not be continuous or bounded in $a$.
All its entries are held fixed when taking components and computing
the rank in $X$.
\end{theorem}

\focus{Order of choices.}
This theorem uses the existence of the real endpoint
maps from Proposition~\ref{t:domains}. The supply
theorem will choose smaller domains that also support
the required derivative estimates. The quantifier
\emph{every assignment} means that we can first
make that choice and then use Theorem~\ref{g:family}.
For this reason the geometric construction has to
fit passages into arbitrarily small prescribed boxes.

The proof has three parts. Figure~\ref{g:casefig}
shows the cases in the first two. Keep the saddle in mind.
\begin{enumerate}
\item Find coordinates adapted to each possible limiting
configuration. At the saddle, $x$ was monotone and the
second equation became $dy/d\log x=-\alpha y$.
Lemma~\ref{g:forms} gives the two equations that
replace the saddle equation, and Proposition~\ref{g:interior}
gives the finite list of regions.
\item Check that a whole arc in the chosen region fits the
prescribed state and amplitude boxes. Merely fitting the
entering point would say nothing about a long arc.
\item Cut the closed curve into a bounded number of these
arcs and join them. Show both that the equations have the
required rank and that two represented orbits cannot lie
in the same regular component (Section~\ref{g:assembly}).
\end{enumerate}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
  box/.style={draw=Stone,rounded corners=2pt,align=center,inner sep=4pt},
  caseArrow/.style={-{Stealth[length=1.8mm]},draw=Jade,thick}]
\node[box,text width=2.5cm] (start) at (-5.64,0)
  {Rational scalar equation\\\eqref{g:rat}};
\node[box,text width=3.10cm] (still) at (0,1.85)
  {Stationary state};
\node[box,text width=3.10cm] (reg) at (0,0)
  {Regular equation \eqref{g:regular}};
\node[box,text width=3.10cm] (ann) at (0,-1.85)
  {Logarithmic equation \eqref{g:ann}};
\node[box,text width=4.20cm] (equality) at (4.67,1.85)
  {Equality of the two states};
\node[box,text width=4.20cm] (boxes) at (4.67,0)
  {Box, damped root or additive root\\Proposition~\ref{g:simple}};
\node[box,text width=4.20cm] (rings) at (4.67,-1.85)
  {Box, either annulus or reduction to \eqref{g:regular}\\Table~\ref{g:table}};
\draw[thick,draw=Jade] (start.east) -- (-4,0);
\draw[caseArrow] (-4,0) -- (-4,1.85)
  -- node[midway,above] {$N\equiv0$} (still.west);
\draw[caseArrow] (-4,0)
  -- node[midway,above] {$m\le1$} (reg.west);
\draw[caseArrow] (-4,0) -- (-4,-1.85)
  -- node[midway,above,font=\footnotesize] {dominant pair} (ann.west);
\draw[caseArrow] (still.east) -- (equality.west);
\draw[caseArrow] (reg.east) -- (boxes.west);
\draw[caseArrow] (ann.east) -- (rings.west);
\draw[caseArrow,dashed] (ann.south) -- (0,-3.23)
  -- node[midway,below] {Subtract the resonant slope}
     (-5.64,-3.23) -- (start.south);
\end{tikzpicture}
\caption{The three cases for a local passage. Descent in
Proposition~\ref{g:descent} resolves ties between monomials.
A resonant slope in the bottom row can require one return
to the rational equation (Lemma~\ref{g:tilt}).}
\label{g:casefig}
\end{figure}

\subsubsection{Subdivision by polynomial signs}

We use the Tarski--Seidenberg projection property and
the method of cylindrical algebraic decomposition
\cite{Tarski,Seid,Collins,vdD}. Keeping the signs of derivatives
to distinguish roots is the idea of Thom's lemma \cite{BCR}.
Two facts about polynomials will do most of the work in the
geometric subdivision. One is that real roots can be ordered
continuously if the pattern of coincidences stays fixed. The
other is that we can detect changes in that pattern by polynomial
tests on the coefficients. We give the details because the number
of pieces must be bounded even when the coefficients degenerate.

A \emph{semialgebraic} set is a finite Boolean combination of
polynomial sign conditions with real coefficients. A function
is semialgebraic if its graph is. A \emph{cell} in a line is a
point or an open interval, possibly unbounded. Inductively, over
a cell in the preceding variables a cell is either the graph of
a continuous function or the open strip between two ordered
continuous graphs. Either outside wall of a strip may be infinite.

\begin{lemma}[Ordered roots]\label{g:roots}
Fix a number of real univariate polynomials and
a bound on their degrees. There is a finite list of
polynomials in their coefficients with the following
property. Suppose the coefficients vary continuously
on a connected space and each test polynomial has
constant sign there. Which input polynomials vanish
identically, and the degrees of all the others,
are constant on the base. The union of the real root
sets of the nonzero polynomials
is given by finitely many continuous, strictly ordered functions.
On each graph every nonzero polynomial has constant multiplicity,
counting absence as multiplicity zero.
\end{lemma}
\begin{proof}
Test all coefficients and form the product $H$ of the nonzero
polynomials. We include the tests below for every
possible subset of nonzero factors and each possible
degree of their product. Thus the list of tests is
fixed before any coefficients are given. A product
$H$ of degree $n>0$ has $n-\deg\gcd(H,H')$
distinct complex roots. Its gcd degree is the nullity
of the linear map into polynomials of degree $<2n-1$,
\[
 (A,B)\longmapsto AH+BH',
 \qquad \deg A<n-1,\quad \deg B<n .
\]
Indeed, on writing $H=DJ,\ H'=DK$ with $D=\gcd(H,H')$, the
kernel consists of $(SK,-SJ)$ with $\deg S<\deg D$.
In the monomial bases every entry of this matrix
is polynomial in the input coefficients. Include its
minors among the tests, so that its rank and nullity
are fixed. A constant product, including the empty
product $1$, has no roots.

At any one base point draw disjoint small circles about the
distinct complex roots. The number of roots with multiplicity
inside each circle, for the product and for each factor, stays
fixed locally by Rouch\'e's theorem. Each circle must still
contain just one distinct root, since the total number of
distinct roots stays fixed. For a real root take a circle
symmetric under conjugation. The unique root inside remains
real. Nonreal roots have circles disjoint from the real axis.
This proves local constancy of the counts and multiplicities,
and continuity by taking arbitrarily small circles. Ordering
the real roots glues the local descriptions uniquely.
\end{proof}

\begin{lemma}[Semialgebraic subdivision]\label{g:cells}
Given finitely many semialgebraic subsets of $\R^n$
and an ordering of the coordinates, there is a finite
partition of $\R^n$ into cells such that each given
set is a union of cells. Each graph function is
semialgebraic and locally the restriction of a real
analytic function. For each $k<n$, the projections
of the cells onto the first $k$ coordinates are
cells of a single partition of $\R^k$.
Coordinate projections of semialgebraic sets are
semialgebraic.
\end{lemma}
\begin{proof}
Start with the polynomials defining the sets. Add all their
derivatives in the last coordinate, including constant
derivatives. Apply Lemma~\ref{g:roots} to this enlarged list.
Partition the preceding space for the signs of the resulting
polynomial tests by induction, starting with a point in dimension
zero. Above each cell take the ordered root graphs and all
intervening strips. They are connected, since a graph projects
homeomorphically onto its base and a strip is a product with
an open interval up to a continuous change of the last
coordinate. Each polynomial has constant sign on each piece.
For each root graph choose a factor having that
root with multiplicity $m>0$. Its $(m-1)$st
derivative in the last coordinate has a simple
root there. The implicit function theorem gives
the asserted local analytic extension to an open
neighbourhood in the preceding variables.

To verify semialgebraicity without yet using projection, fix
a base value. For a single polynomial, prescribing the signs
of all its derivatives and of the polynomial itself cuts out
an interval, a point or the empty set. Indeed,
starting with the highest derivative, descend
one order at a time. A fixed sign of the derivative
makes its primitive monotone or constant on the
interval obtained so far. Intersect the resulting intervals
for the different polynomials. Each root graph is distinguished
from its neighbouring strips by a zero of a nonzero polynomial
or derivative. The interval property therefore distinguishes
all the pieces in the fibre by their sign lists. These same
lists work on the entire base cell. This proves the induction.
Projection now takes a union of cells to a union of base cells.
Reordering coordinates and iterating proves the last assertion.
\end{proof}

Consequently any test with finitely many real quantifiers and
polynomial signs is semialgebraic. Existential quantification
is projection and universal quantification uses complements.
This covers fibre interiors, closures and derivative graphs
by their definitions with real quantifiers. For a
semialgebraic set $B\subset\R^m\times\R^n$ there
is a semialgebraic choice of a point in $B_a$
as $a$ ranges over its projection to $\R^m$.
Order the cells of $B$ with the parameter coordinates
first. For each $a$ take the first cell above it
and successively choose each of the remaining
coordinates. Use the graph value, the midpoint
of a bounded interval, a point one unit inside
a single finite wall, or zero for the whole line.

With parameters first, each cell contributes at most one cell
to each fibre. Thus a finite partition in the total space gives
a single bound for all fibres. In planar fibres the pieces are
open sets, regular arcs and points. The boundary of any union
of pieces meets no open piece. It is therefore contained in
the arcs and points, which have empty interior even in finite
union. This proves the facts about subdivision used below.

\subsubsection{Limits that give a finite cover}

In the geometric construction the word \emph{definable}
will mean semialgebraic. There are two different sorts of sets
to keep track of. A region in the physical plane describes
\emph{where} a passage rule works. We will cut the plane along
the boundaries of such regions. The rule itself is an equation
on an open set of independent arguments, including the two
endpoints. Neither the rule nor that open set has to be
semialgebraic.

If $P_a$ is identically zero, every trajectory stays on a vertical
line. An autonomous scalar equation on that line has no nonconstant
periodic solution, by uniqueness at a maximum. Exclude these parameters
and call the remaining parameter set $\mathcal A$. In
$\mathcal A\times D$ call a definable set $B$
\emph{thin} if for every $a$ the fibre
$B_a=\{(x,y):(a,x,y)\in B\}$ has empty interior
in the plane. Finite unions of thin sets are thin
by Lemma~\ref{g:cells}. We want to examine all possible limits
of the coefficients and points at once, allowing a new ratio to
be chosen after taking an earlier limit.

An \emph{ultrafilter}
$\mathcal U$ on a set selects subsets, excluding the empty set.
Supersets and finite intersections of selected sets are selected.
Of a set and its complement exactly one is selected. 
\begin{lemma}[Choosing a limit]\label{g:limits}
Let $\mathcal B$ be a collection of subsets of a
nonempty set $S$. If every finite subfamily has
nonempty intersection, there is an ultrafilter
$\mathcal U$ on $S$ selecting every member of $\mathcal B$.
For any ultrafilter on $S$ each finite partition of
$S$ has exactly one selected part, and every map
from $S$ to a compact Hausdorff space has a unique
limit along the ultrafilter.
\end{lemma}
\begin{proof}
Extend the collection to a maximal family with the finite intersection
property by Zorn's lemma. Maximality gives closure under
supersets and finite intersections. If a set cannot be added,
it misses a finite intersection already selected, so its
complement belongs to the family.

If no part of a finite partition were selected,
the intersection of the selected complements
would be empty. Disjoint parts cannot both be
selected. For a map $f\colon S\to K$ with $K$
compact Hausdorff, the closures of $f(B)$ for
$B\in\mathcal U$ have a common point $k\in K$
by compactness. For any open neighbourhood $O$
of $k$, the inverse image $f^{-1}(K\setminus O)$
cannot be selected, since its image has closure
disjoint from $k$. Thus $f^{-1}(O)\in\mathcal U$.
Disjoint neighbourhoods separate any two candidates
for $k$, proving uniqueness.
\end{proof}

In particular each real
quantity has a limit in $[-\infty,\infty]$. A statement true
on some selected set holds \emph{along} $\mathcal U$.
Call $\mathcal U$ on $\mathcal A\times D$ \emph{generic}
if it selects the complements of all thin definable sets.

\source{Hilbert16/Interior/Scene}
We follow the formal proof \cite{LeanH} in using generic
ultrafilters to obtain a finite choice of passage regions
in Lemma~\ref{g:compact}. Here the sets a generic ultrafilter
must avoid are the semialgebraic sets with empty interior in
every planar fibre. The ultrafilter facts of
Lemma~\ref{g:limits} are classical.

\begin{definition}[Passage equations on a region]\label{g:serves}
Let $U\subset\mathcal A\times D$ have open planar fibres
$U_a$ on which $P_a\ne0$. By a \emph{closed segment} in $U_a$
we mean a trajectory on a compact interval of positive duration,
with the two ends included. For either ordering $(A,A')$ of
the ends, let $T$ be the corresponding signed flow time and
$\varphi^a$ the flow of $V_a$. The \emph{local flow relation}
for this passage is the germ at $(A,A')$ of the pairs
$(B,\varphi^a_t(B))$ with $B$ near $A$ and $t$ near $T$.

Say that a finite list of scalar formulas $E_j(p,B,B')$
\emph{serves} $U$ if the following conditions hold.
The formulas have open domains in independent variables
as in Definition~\ref{g:syntax}. For each $a$ there is
a single tuple $p_U(a)$ for all segments in $U_a$.
For every such segment and either ordering of its ends,
some $E_j$ is defined at $(p_U(a),A,A')$. There its
differential in $(B,B')$ is nonzero and, with $p=p_U(a)$,
the germ of its zero set is the local flow relation.
\end{definition}

This is a local requirement at each physical pair. We make
no assertion about other zeros of the formulas far from the pair.

\begin{lemma}[Finite choice of passage regions]\label{g:compact}
Suppose that for every generic $\mathcal U$ one finds a definable
set $U\in\mathcal U$ served by a finite list in the sense of
Definition~\ref{g:serves}.
Then finitely many such regions cover $\mathcal A\times D$
except for a thin definable set.
\end{lemma}
\begin{proof}
If no such finite selection exists, the complements of all the
candidate sets, together with the complements of all thin sets, have
the finite intersection property. Indeed, the portion left over by
any finitely many candidates has interior in some fibre and cannot
be covered by finitely many thin sets. Extend this family to an
ultrafilter. It is generic and contains the complement of its own
candidate, a contradiction.
\end{proof}

Fix a generic $\mathcal U$ on $\mathcal A\times D$.
When a bound must hold on a whole region, we find
a smaller semialgebraic set in $\mathcal U$ on which
the bound holds. For any finite number of such
tests, intersect the selected sets to obtain $B$.
Replacing each $B_a$ by its interior removes a thin
set by Lemma~\ref{g:cells}. Thus the replacement
still belongs to $\mathcal U$. In particular,
an identity obtained by definable choice on $B$
holds on these open fibres. For functions of $(a,x)$
alone we similarly restrict to open intervals in $x$.
For instance, $P_a(x,y)\ne0$ along $\mathcal U$, since a nonzero
polynomial has no open zero set. For semialgebraic
$h,k$ with $h\ne0$, a state $h(a,x)y+k(a,x)$
is nonzero along $\mathcal U$, since its zero set
contains at most one $y$ for each $(a,x)$.

\source{Hilbert16/Interior/SceneLocal}
\source{Hilbert16/Interior/ScenePartition}

\subsubsection{Preparation along a generic limit}

Even a simple base function such as
$((x-a)^2+b^2)^{-1}$ has two distinct regimes.
Where $|x-a|\ge |b|$ and $x\ne a$, factor out
$|x-a|^{-2}$ and use $b/(x-a)$ as a bounded
argument. Where $|b|\ge |x-a|$ and $b\ne0$,
factor out $b^{-2}$ and use $(x-a)/b$. In
either case the remaining function is analytic and nonzero
at the limiting value of its argument. We need the same
conclusion for entire lists of functions, with one common
centre and without knowing the regimes in advance.

Compare the preparation theorems of Lion and Rolin,
Parusi\'nski, and van den Dries and Speissegger
\cite{LionRolin,Parusinski,Prepare}. Here we only need
the semialgebraic case, which we prove by induction
on polynomial degree.
Throughout the proof project the fixed generic ultrafilter
$\mathcal U$ from $(a,x,y)$ to $(a,x)$. A set in this
base space is \emph{selected} if its inverse
image belongs to $\mathcal U$. A function need only be defined
on some selected semialgebraic set. Two such functions have
the same \emph{germ} if they agree on a selected set. Thus
any finite list of identities of germs holds on a single
selected set. We take interiors in $x$ at the end.
A \emph{unit} below is a real analytic function on a
neighbourhood of the indicated finite limiting arguments,
nonzero at that limit.

\begin{lemma}[A common centre]\label{g:prepare}
Fix a generic ultrafilter $\mathcal U$ and finitely
many semialgebraic real functions of $(a,x)$, each
defined on a selected semialgebraic base set. There is a common
semialgebraic centre $c(a)$ and a selected semialgebraic
set on which $h=|x-c(a)|>0$. Each function there
either vanishes identically or has the form
\[
               D(a)h^\mu\, U\big((B_i(a)h^{r_i})_i\big).
\]
Here $\mu,r_i$ are rational, $D,B_i$ are
semialgebraic functions of $a$, and every
$B_i(a)h^{r_i}$ has a finite limit along
$\mathcal U$. These data and the unit $U$
may depend on the function. Each unit can
be taken semialgebraic near its limiting arguments.
\end{lemma}
\begin{proof}
We first show how to reduce the list to polynomials in $x$.
Then we choose the common centre for those polynomials.

\emph{Algebraic degree.} Semialgebraic germs form an ordered
field. A nonzero germ has a constant strict sign on a selected
set and can be inverted there. Let $K$ be the subfield
of germs represented by semialgebraic functions of $a$
alone. The coordinate $x$ is transcendental
over $K$. A nonzero polynomial over $K$, specialized where
its leading coefficient is nonzero, has only finitely many
zeros in each $x$-fibre. These lift to a thin planar set
and so cannot be selected by a generic ultrafilter
(see the definition before Lemma~\ref{g:compact}).
Every semialgebraic germ $f(a,x)$ is algebraic over $K(x)$.
Indeed write its graph by polynomial signs in $(a,x,Y)$.
At $Y=f(a,x)$ some test polynomial must vanish without
being identically zero in $Y$ for this $(a,x)$. Otherwise
all the signs would persist on an interval of $Y$,
contrary to uniqueness of the graph value.
The finitely many choices of such a polynomial
and a coefficient nonzero at $(a,x)$ cover a
selected set. Fix one choice on a smaller selected
set. This gives a nontrivial relation for $f$ in
the field of germs.

If the degree of $f$ over $K(x)$ is one, it is a quotient
of two polynomials in $x$ over $K$. In higher degree $n$,
let $E(Y)\in K(x)[Y]$ have degree $n$ and root $f$.
Restrict to a selected set where the denominators and
leading coefficient are nonzero. We
show how to express $f$ using germs of degree less than $n$.
Only products, quotients, rational powers of positive
quantities and units of bounded arguments will be needed.
An unrestricted subtraction of two prepared expressions
could cancel their leading terms. The next construction
does the necessary subtractions \emph{before} preparation.

\emph{A scale for the root.} We first centre the
polynomial in its \emph{value} variable $Y$. This
centre may depend on $x$ and is distinct from
the centre $c(a)$ sought for the coordinate $x$.
Start with $c_1=0$. At a later step $c_1$ is a
root of a positive-order derivative of $E$, hence
of degree less than $n$ over $K(x)$. The coefficients $d_i$ in
\[
                   E(c_1+Y)=\sum_i d_iY^i
\]
all belong to $K(x)(c_1)$, an extension of degree less
than $n$. If $f=c_1$ stop. Otherwise put $v=f-c_1\ne0$.
In the sum at $v$ the largest term in absolute value is
at most $n$ times the second largest, by the triangle
inequality. On a selected set fix the indices $i<j$
of the two largest terms, in either order of size.
Thus $|d_j v^j/(d_i v^i)|$ lies between $1/n$
and $n$. With this choice
\[
        H=|d_i/d_j|^{1/(j-i)}>0,\qquad v/H\longrightarrow z_*\ne0
\]
with $z_*$ finite, since $|v|/H$ stays bounded
above and away from zero. Divide $E(c_1+HZ)$
by a coefficient $d_kH^k$ of largest modulus,
fixing $k$ on a selected set.
The new polynomial $T(Z)$ has bounded coefficients
$t_l=d_lH^l/(d_kH^k)$, one of them one. Its limit $T_*$ is
nonzero and vanishes at $z_*$.

If $z_*$ is a simple root, the implicit function theorem
gives $v/H=U((t_l)_l)$, a unit. Its graph is semialgebraic
on a small box, by the polynomial equation and local
uniqueness. At the initial centre this already gives $f$.
At every subsequent centre $v=o(f)$, as shown next. Then
$c_1/f\to1$ and
\[
               f=c_1\{1+(H/c_1)U((t_l)_l)\}.
\]
The factor in braces is a unit of bounded arguments because
$H/c_1\to0$. This is the only addition needed in recovering $f$.

\emph{A multiple root.} If the multiplicity is $m\ge2$,
$T_*^{(m-1)}$ has a simple root at $z_*$. Select the nearby
real root $z'$ of $T^{(m-1)}$ on a fixed small interval.
Again this choice is semialgebraic. Put $c_2=c_1+Hz'$.
It is a root of $E^{(m-1)}$, so $c_2$ itself has degree
at most $n-m+1<n$ over $K(x)$, regardless of the degrees
of quantities used to find it. Also $f-c_2=o(H)$ since
$z'\to z_*$. At the first step $H$ is comparable to $|f|$.
At subsequent steps $H$ is comparable to $|f-c_1|=o(|f|)$.
This proves the asserted smallness at every new centre.

Repeat the scale choice with $c_2$ in place of $c_1$ unless
$f=c_2$. To see why this terminates, call the new scale
$H'$. It is comparable to $|f-c_2|$, so
$\theta=H'/H\to0$. Up to a scalar the new
polynomial before normalization is $T(z'+\theta Z)$.
Its coefficient of degree $m-1$ is zero. That of degree $m$
divided by $\theta^m$ tends to a nonzero number. All higher
coefficients are $o(\theta^m)$. After division by a
coefficient of largest modulus the new nonzero limit has
degree at most $m$ and no term of degree $m-1$.
The new limit of $(f-c_2)/H'$ is a nonzero
root of this limiting polynomial. It cannot have multiplicity $m$.
Indeed a nonzero multiple of $(Z-z)^m$ with $z\ne0$ has
a nonzero coefficient of degree $m-1$. The multiplicity
therefore decreases.

At termination we need only the final $c_1$ and the
coefficients of $E(c_1+Y)$ as lower-degree inputs. We
do not express $c_1$ by adding all the earlier displacements.
Induction on algebraic degree now gives a finite list of
terminal polynomials in $x$ for all the original functions.

\emph{One centre for all polynomials.} Fix their actual
degrees and factor each nonconstant polynomial over $\C$.
The real and imaginary parts of its roots, listed with
multiplicity in lexicographic order, are semialgebraic
functions of $a$ by Lemma~\ref{g:cells}. From
the resulting finite list of real parts choose
the closest to $x$, breaking ties by list order.
On a selected set the index is fixed. The
corresponding real part is a function $c(a)$
of the parameters alone.
It is enough to minimize over this finite list. We need
no closest element to $x$ in the whole field $K$.
If the list is empty take $c=0$. The locus
$x=c(a)$ lifts to a thin planar set. We can
therefore work on a fixed side
$x=c+\epsilon h$, with $\epsilon=\pm1$ and $h>0$.
For each root $\zeta$, nearest choice gives
$|x-\zeta|\ge h$. Put $d=c-\zeta$. If $|d|/h$ has
finite limit, write
\[
                  |x-\zeta|=h|\epsilon+d/h|.
\]
The factor $|\epsilon+d/h|$ is a unit of the
real and imaginary parts of $d/h$, since its
limiting modulus is at least one. If $|d|/h\to\infty$
use $|d|\,|1+\epsilon h/d|$, where the second
factor tends to one. Multiplication by the modulus of the
leading coefficient, and a fixed sign for the polynomial,
give the asserted form. Constant and zero polynomials
require no root.

\emph{Reconstruction.} Use the union of the argument lists
of the factors in a product or quotient. Multiply or divide
their coefficients and units, adding or subtracting their
exponents. For a positive $D h^\mu U$ take the rational
power $\rho$ as $|D|^\rho h^{\rho\mu}|U|^\rho$.
The last factor is an analytic unit near the limit, since
there $U$ has fixed strict sign. These operations on nonzero
expressions preserve semialgebraicity. Whenever
an expression $D h^\mu U$ is used as a bounded argument,
$D h^\mu$ has a finite limit because $U$ has nonzero
limit. Add this monomial to the argument list and substitute
its product with $U$ into the next unit. Zero arguments
are constants. This handles every coefficient $t_l$,
the ratio $H/c_1$ when needed and every bounded input to
a unit in the degree induction. All the decisions and
identities made on the way are semialgebraic on smaller
boxes. Intersect their finitely many selected sets.
\end{proof}

\subsubsection{Small arguments of the analytic units}

For an exponential profile we need each argument of nonzero
weight to tend to zero. Lemma~\ref{g:prepare} guarantees a
finite limit. If one of the limits is nonzero, it tells us
how to choose a new centre.

\begin{lemma}[Exponential profiles]\label{g:profiles}
Let $\mathcal U$ be generic and let a finite list of
semialgebraic functions of $(a,x)$ be defined on
a selected semialgebraic base set. There are a semialgebraic
centre $c(a)$ and a smaller selected semialgebraic
base with open $x$-fibres on one side of $c(a)$.
On this base use $t=\log|x-c(a)|$. Every function
on the list vanishes identically or has the form
\begin{equation}\label{g:prepeq}
 D(a)e^{\mu t} U(p,X),\qquad
 X_i=A_i(a)e^{r_i t},\qquad (p(a),X)\longrightarrow(p_*,0).
\end{equation}
The limit is along $\mathcal U$. The data depending on $a$
are semialgebraic. The exponents $\mu,r_i$ are rational
and each $r_i$ is nonzero. The function $U$ is analytic
and nonzero near $(p_*,0)$. Bounded functions on the list can also be written as
analytic functions of $(p,X)$ alone, enlarging the common lists as
necessary. Here boundedness means having a finite limit.

If a previous centre $c_0(a)$ is specified and semialgebraic,
the ratio $(x-c)/(x-c_0)$ is bounded along $\mathcal U$.
\end{lemma}
\begin{proof}
Include $x-c_0$ in the list if a previous centre is specified.
Use Lemma~\ref{g:prepare} on the common domain. Take the
interior in each $x$-fibre of the selected set and
split it into intervals by Lemma~\ref{g:cells}.
The discarded finitely many endpoints in each fibre lift to
a thin set. We may take the interval cell selected by the
filter. Ignore functions identically zero there, restrict
to where the other prefactors are nonzero and fix the
side of the centre. For each bounded function include
its prefactor times its power in the list of bounded arguments. This
quantity is bounded near the chosen limit because the unit is
bounded away from zero. Put the zero-weight arguments among $p$.
If all the remaining arguments tend to zero, we already have
\eqref{g:prepeq}.

Otherwise set $h=|x-c(a)|$ and choose an argument
$B(a)h^r$ with $r\ne0$ and nonzero limit $b$.
On the selected set where $b/B(a)>0$ put
$H(a)=(b/B(a))^{1/r}$. Then $h/H\to1$.
Take $c'=c+\epsilon H$, where $\epsilon$ is
the fixed sign of $x-c$, and put $X=(h-H)/H$.
On a fixed side of $c'$ this is a signed coefficient times
$|x-c'|$. Each former argument $B_jh^{r_j}$ equals
$B_j H^{r_j}(1+X)^{r_j}$. The new parameter $B_j H^{r_j}$ has
a finite limit. The old prefactor times its power becomes
$D H^\mu(1+X)^\mu$. The factors $(1+X)^s$ are analytic units at
$X=0$. This gives the desired form with clock $\log|x-c'|$,
using exponent zero on the new prefactor $D H^\mu$.
If the original function is bounded this prefactor has
finite limit and can itself go among the parameters.
The discarded new centre lifts to a thin set.

In either construction all further restrictions needed
for the identities are semialgebraic. In particular
we can restrict the new arguments to small boxes about
their limits, using rational powers of the positive distance to the centre.
Taking the interior in each $x$-fibre loses only a finite
set in that fibre and preserves selection by $\mathcal U$.

When $c_0$ is prescribed, apply the logarithmic
derivative in $t$ to the representation of $x-c_0$
at fixed $a$. Since $dx/dt=x-c$, with $c$ the
final centre, we obtain
\[
 \frac{x-c}{x-c_0}
 =\mu + \sum_i r_i X_i \frac{\partial_i U(p,X)}{U(p,X)} .
\]
The right side is bounded. The differentiation is valid because the
preparation identities hold on open interval fibres.
\end{proof}

When a base function is needed under a derivative, we may first
apply Lemma~\ref{g:cells} to its graph, putting the parameters
first, then $x$ and finally the value.
Over each base cell in its domain the value occupies a single
graph cell by uniqueness. After discarding the point cells in
the $x$-fibres we have local analyticity in $x$. The graph of
the derivative is semialgebraic by the difference quotient
criterion and projection. This argument works also for the
root choices and maxima used below. In particular, computing
$(a,x)\mapsto \partial_x f(a,x)$ this way for a base function $f$
leaves a previously chosen clock $t=\log|x-c(a)|$ unchanged.
In the semialgebraic computations the clock enters only through
$e^{rt}=|x-c(a)|^r$ for rational $r$ and through
$\partial_t f=(x-c(a))\partial_x f$.

Finally we need formulas valid for independent
parameters in an open set. Take a common representation
from Lemma~\ref{g:profiles} for the required base
functions and put the finitely many numbers depending on $a$
into independent parameter slots. Work inside a sufficiently small
box about $(p_*,0)$ with compact closure in the unit's analytic
domain. Impose the strict tests for that box and for the sign of
$x-c$. The resulting formulas are defined even for independent
slot values. They equal the base functions when the slots have
the values assigned to the field $a$. The common representation
can use a new centre simply to evaluate coefficients. For example,
writing a coefficient as a function of $|x-c'|$ leaves the
differential equation in the clock $t=\log|x-c|$ unless we
explicitly change its independent variable.

\source{Hilbert16/Interior/SceneProfiles}
\source{Hilbert16/Interior/SceneRealize}

\subsubsection{Poles and competing powers}

Where $P_a(x,y)\ne0$ a trajectory satisfies the scalar
equation $dy/dx=Q_a(x,y)/P_a(x,y)$. As $(a,x)$ varies,
zeros of $P_a(x,\cdot)$ can approach each other and the
current value of $y$. We translate $y$ so that even
after a change of scale the state stays separated
from these possible poles.

\begin{lemma}[Separated poles]\label{g:poles}
Along $\mathcal U$ one can translate $y$ by a semialgebraic
function $b=b(a,x)$ so that, with $u=y-b$, every complex root
$\zeta$ of $P_a(x,b+\cdot)$ satisfies $|u-\zeta|\ge |u|$.
The inequality persists if one multiplies the state
and the roots by the same nonzero real factor.
\end{lemma}
\begin{proof}
Where $P_a(x,\cdot)$ has positive degree, list the real parts of
its complex roots, using a semialgebraic ordering of the roots
and including repetitions. Choose the real part
nearest $y$, breaking ties by the ordering. Of the
at most $d$ possible indices one is fixed on a selected
set. The real part at that index gives $b(a,x)$ there.
Distance to a complex pole is at least the distance to its real
part. If the polynomial is a nonzero constant, use $b=0$.
The identically zero specialization is excluded by $P_a(x,y)\ne0$.
Translation gives the inequality and scaling multiplies both
sides by the same positive factor.
\end{proof}

As a first clock take $t=\log|x|$, discarding the
thin locus $x=0$. Restrict to open interval fibres
where $b(a,x)$ is differentiable in $x$, as explained
after Lemma~\ref{g:profiles}. Since $dx/dt=x$,
\[
 \frac{du}{dt}
 =x\,\frac{Q_a(x,b+u)-b_x P_a(x,b+u)}{P_a(x,b+u)} .
\]
More generally we keep equations
\begin{equation}\label{g:rat}
 \frac{du}{dt}=G(a,x)\frac{N(a,x,u)}{D_0(a,x,u)},
 \qquad t=\log|x-c(a)|.
\end{equation}
The state is $u=h(a,x)y+k(a,x)$ with $h\ne0$.
We call the nonzero factor $G(a,x)$ the \emph{gain}.
The coefficients of $N,D_0$ as polynomials in
$u$, and the functions $h,k,c,G$, are semialgebraic.
We work where $x\ne c(a)$ and $D_0(a,x,u)\ne0$.
If the coefficients of $N$ are all zero on a set selected
by $\mathcal U$, we restrict to a selected base with
open fibres where $N$ vanishes identically.
Then $u$ stays constant along trajectories in those
fibres. We call this the \emph{stationary case}.
The field itself still has nonzero horizontal velocity.

For a nonzero polynomial $N=\sum n_i u^i$, compare its monomials
along $\mathcal U$, where $u\ne0$. Fix on a selected
set an index at which $|n_i u^i|$ is maximal.
If every other monomial divided by the maximal
one tends to zero we call that power \emph{dominant}.
Otherwise there is a \emph{tie}. The ratio of the
maximal term and one other has a finite nonzero
limit. Denote their indices in increasing order
by $i<j$. Then the scale
\[
 R=|n_i/n_j|^{1/(j-i)}
\]
satisfies $u/R\to v_*\ne0$ finite. This argument applies to the
denominator as well. If there is a tie in either polynomial, put
$v=u/R$. In differentiating we keep $a$ fixed
and use $\partial_t R=(x-c)\partial_x R$.
With gain one the new numerator and denominator are
\[
       (G/R)\,N(a,x,Rv)-(\partial_t R/R)v D_0(a,x,Rv),
       \qquad D_0(a,x,Rv).
\]
We include the second term before testing for a stationary case.

\begin{lemma}[Normalization at a tie]\label{g:tie}
Assume the separation of Lemma~\ref{g:poles} holds in
\eqref{g:rat}. At a tie one obtains a stationary case or an
equation of the same form with state $v$ tending
to a finite $v_*\ne0$. Its numerator and denominator
have coefficientwise limits $N_*,D_*$, with
$N_*$ a nonzero polynomial and $D_*(v_*)\ne0$.
\end{lemma}
\begin{proof}
If the transformed numerator vanishes identically
we have the stationary case. Otherwise divide the
new numerator and denominator by their respective
coefficients of maximum modulus and take the ratio
of these coefficients as gain. Each list is bounded
and has an entry equal to one, with index fixed on
a selected set. Both limits are therefore nonzero
polynomials. If $D_*$ vanished
at $v_*$, take a small complex circle about $v_*$ of radius less
than $|v_*|/4$, avoiding every zero of $D_*$ on its boundary.
Coefficient convergence and Rouch\'e's theorem give a root of
the actual denominator inside this circle along $\mathcal U$.
That violates the separation inequality for $v$ sufficiently
close to $v_*$. The argument also covers a degree drop at the limit.
\end{proof}

In the absence of a tie there is a dominant power in each
polynomial. We call this a \emph{dominant pair}. Its natural
variable is $\log |u|$. Before treating that case we need to see
what happens when the normalized numerator at a tie has a
multiple zero.

\source{Hilbert16/Interior/ScenePoles}
\source{Hilbert16/Interior/SceneBins}

\subsubsection{Descent at a multiple root}

It helps to try the change of variable on
$u'=u^2-b^2$ with $b>0$ small. The two roots approach
one double root. If $u/b$ is unbounded, the power
$u^2$ dominates. Otherwise set $z=u/b$. The equation
becomes $z'=b(z^2-1)$, with a small factor outside a
polynomial having two simple roots. If $b$ varies with
the clock there is an additional term $-(b'/b)z$.
For a general numerator, a new linear term from
rescaling can restore the original multiplicity,
as the example after Proposition~\ref{g:descent}
shows. We now give a decreasing integer that
takes this possibility into account. Comparing monomials
to choose a scale recalls the Newton polygon method,
and translating and rescaling near a multiple root
recalls the changes of coordinates in resolution of
singularities \cite{BMresolve}. Here we need termination
for the transformed \emph{differential equation}, including
the term from differentiating the scale.

Call \eqref{g:rat} \emph{regular at the limit} if,
along $\mathcal U$, the state $u$ has a finite limit
$y_*$, the polynomials $N,D_0$ converge coefficientwise
to $n,h$, the polynomial $n$ is nonzero and $h(y_*)\ne0$.
Let $m$ be the order of vanishing of $n$ at $y_*$,
with $m=0$ when $n(y_*)\ne0$.

\begin{proposition}[Descent]\label{g:descent}
Starting from an equation \eqref{g:rat} regular at
the limit, finitely many affine state changes and
base clock changes give either a regular equation
of order at most one, or a dominant pair with
numerator power at least two greater than the
denominator power.
\end{proposition}
\begin{proof}
\focus{Centre the numerator relative to the denominator.}
At $m=0$ or $1$ we are done, so suppose $m\ge2$.
We want to express the shifted quotient as a term
independent of the shifted state plus a fraction
whose numerator has zero coefficients at degrees
$0$ and $m-1$. We choose a moving centre $v=v(a,x)$ near
$y_*$. Take the zero near $y_*$ of
\[
 D_0(v) N^{(m-1)}(v)-N(v)D_0^{(m-1)}(v)=0 ,
\]
where these derivatives are in the state variable. For the limiting
coefficients this zero is simple. Indeed the derivative there is
$h(y_*)n^{(m)}(y_*)\ne0$. The implicit function theorem in
coefficient space gives the unique root on small fixed
neighbourhoods. It is semialgebraic there, by its
polynomial equation and uniqueness. Write $w=u-v$. Then
\begin{equation}\label{g:depressed}
 \frac{dw}{dt}=G\left(b+\frac{A(w)}{H(w)}\right),\qquad
 b=\frac{N(v)}{D_0(v)}-\frac{\partial_t v}{G},
\end{equation}
where
\[
 H(w)=\frac{D_0(v+w)}{D_0(v)},\qquad
 A(w)=\frac{N(v+w)-N(v)H(w)}{D_0(v)} .
\]
Write $A_j=[w^j]A(w)$. Both polynomials have finite
coefficient limits and $H(0)=1$. The subtraction in
$A$ gives $A_0=0$, and the equation for $v$ gives
$A_{m-1}=0$. The limiting polynomial of $A$ has
order exactly $m$ at zero. Also $w\to0$. The term involving
$\partial_t v$ is needed even though the centre has a finite limit.
If $b$ does not tend to zero, use gain $Gb$ and numerator
$H+A/b$. Its limiting constant term is one. This ends the descent.

\focus{Choose a width, or keep the dominant power.}
Suppose then $b\to0$. Put $b_0=b$, and $b_j=A_j$ for
$1\le j<m$. If
\[
 b_j/w^{m-j}\longrightarrow 0\qquad(0\le j<m),
\]
the powers $m$ in $A+bH$ and $0$ in $H$ are dominant.
Indeed, for $j<m$ the coefficient of $w^j$ in
$bH$ times $w^{j-m}$ tends to zero since $b/w^m\to0$
and the coefficients of $H$ stay bounded. The
degree-$m$ coefficient of $A+bH$ has a nonzero limit.
Higher terms are negligible because $w\to0$. This gives
the second outcome of the proposition.

Otherwise
\[
 r=\max_{0\le j<m}|b_j|^{1/(m-j)}
\]
is nonzero along $\mathcal U$, tends to zero, and $w/r$ is
bounded. By Lemma~\ref{g:profiles} with the old centre included,
there is a new clock $s=\log|x-c_1|$ and a monomial
$R=C(a)e^{\gamma s}>0$, $\gamma\in\mathbb Q$, with
$r/R$ tending to a finite strictly positive number. Indeed one
can use the absolute value of the prefactor in the preparation of
$r$ and omit its unit. In particular all $b_j/R^{m-j}$ have
finite limits. At an index attaining the maximum
in the definition of $r$, fixed along $\mathcal U$,
the limit of $|b_j|/R^{m-j}$ is strictly positive.
The state $z=w/R$ has a finite limit.
Since $dR/ds=\gamma R$, equation~\eqref{g:depressed} becomes
\begin{equation}\label{g:rescaled}
 \frac{dz}{ds}=J\frac{\widehat A(z)}{\widehat H(z)}-\gamma z,\qquad
 J=\frac{x-c_1}{x-c}\,G R^{m-1},
\end{equation}
where $\widehat H(z)=H(Rz)$ and
$\widehat A(z)=R^{-m}\{A(Rz)+bH(Rz)\}$.
Thus $\widehat H\to1$ and $\widehat A$ tends to a degree $m$ polynomial
$A_*$ with zero penultimate coefficient and at least one
nonzero coefficient of degree less than $m$. Such a polynomial
has no zero of multiplicity $m$. Otherwise it would be a
multiple of $(z-z_0)^m$ and its penultimate coefficient would
force $z_0=0$.

\focus{Count a change of gain as progress.}
The Euler term $-\gamma z$ can spoil this last conclusion. We
account for it in the induction. If $\gamma=0$ the multiplicity
drops. If $\gamma\ne0$ and $J\to0$, use gain one in
\eqref{g:rescaled}. The limiting numerator is $-\gamma z$.
If $J$ does not tend to zero, keep $J$ as gain and use
$\widehat A-(\gamma/J)z\widehat H$ as numerator. Its limit still has degree
$m$. If $|J|\to\infty$ the multiplicity drops. The only
remaining possibility for retaining order $m$ is that $J$ has
a finite nonzero limit. In that event the old gain $G$ was
unbounded, since $R^{m-1}\to0$ and the clock ratio in
\eqref{g:rescaled} is bounded by Lemma~\ref{g:profiles}.

Consequently the integer
\[
 2m+\mathbf{1}_{\{|G|\to\infty\}}
\]
decreases at each rescaling that requires another
regular step. A decrease in $m$ reduces the integer
even if the indicator increases. At unchanged $m$
the new gain is bounded and the old one was
unbounded, so the indicator decreases. This proves
termination.
\end{proof}

\begin{example}
At order two the limiting rescaled numerator before the Euler
term could be $z^2+1$. Adding $-2z$ produces a double zero again.
Keeping track of whether the gain is unbounded prevents a
second step of this kind at the same order.
\end{example}

\source{Hilbert16/Interior/SceneResolve}
\source{Hilbert16/Interior/SceneNext}

\subsubsection{The regular and logarithmic equations}

We now express each of the two outcomes as an analytic
scalar equation. All limits in this construction are
along the fixed $\mathcal U$. Here $p=p(a)$ denotes
the bounded parameter tuple in the analytic function
$F$, with limit $p_*$. The outside coefficients
$B=B(a)$ and $A_i=A_i(a)$ can be
unbounded as functions of the field.

\begin{lemma}[The two forms]\label{g:forms}
Apart from the stationary case there are the following equations,
valid on open fibres along $\mathcal U$.
\begin{enumerate}
\item In the regular case of order at most one, translate the
state to have limit zero. With a base clock $t=\log|x-c|$,
\begin{equation}\label{g:regular}
 u'=B e^{\lambda t} F(p,X,u),\qquad
 X_i=A_i e^{r_i t},\qquad (X,u)\to(0,0).
\end{equation}
Here $B>0$, the rates are rational and $r_i\ne0$.
The analytic kernel has $F(p_*,0,0)\ne0$ or
$F_u(p_*,0,0)\ne0$.
\item In the dominant-pair case, use the logarithmic state
$v=\log|u|$ and a base clock $t=\log|x-c|$. Then
\begin{equation}\label{g:ann}
 v'=B e^{\lambda t+\kappa v} F(p,Z),\qquad
 Z_i=A_i e^{r_i t+\beta_i v}\to0 .
\end{equation}
Here $B>0$, the rates are rational, and
$F(p_*,0)\ne0$. The exponent $\kappa$ equals the dominant
numerator power minus the dominant denominator power minus one.
\end{enumerate}
The prime denotes differentiation with respect to $t$.
In either case the ratio of the new clock offset $x-c$ to the
previous offset is bounded along $\mathcal U$.
\end{lemma}
\begin{proof}
In the regular case use Lemma~\ref{g:profiles} on the bounded
coefficient lists and on $G/(x-c_{\mathrm{old}})$, including
the previous centre. At the new clock the gain must be multiplied
by $(x-c)/(x-c_{\mathrm{old}})$. We therefore recover the new
gain by multiplying the prepared $G/(x-c_{\mathrm{old}})$ by
$x-c=\pm e^t$. Absorb its unit and sign into the quotient of the
two prepared polynomials. The limiting denominator is nonzero
at the translated origin. Multiplication by the unit preserves
the required order.

In the second case factor off the two dominant monomials,
say $n_i u^i$ and $d_j u^j$. For differentiation of $\log|u|$
there is an additional factor $1/u$. Prepare together the base
coefficient $G n_i/((x-c_{\mathrm{old}})d_j)$ and every
coefficient ratio $n_k/n_i$, $d_l/d_j$ of the remaining powers.
As before multiply the first prepared expression by $x-c$.
Each other nonzero ratio multiplied by the corresponding power
of $u$ is a monomial $A e^{r t+\beta v}$ times an analytic
unit and a fixed sign. The monomial tends to zero by dominance
and nonvanishing of the unit. Include all the unit arguments as
additional profiles or ordinary parameters. Move any profile
of weight $(0,0)$ to the ordinary parameters. The quotient
left in the kernel has nonzero limiting value. The bound for
the clock ratio is part of Lemma~\ref{g:profiles}.
\end{proof}

At fixed $a$ the map from $(x,y)$ to $(t,u)$
or $(t,v)$ has nonsingular Jacobian. Indeed
$dt/dx=1/(x-c)$ is nonzero and the clock has
nonzero velocity $P_a/(x-c)$. Each affine change
of state has nonzero derivative in the transverse
variable. Taking $\log|u|$ multiplies that derivative
by $1/u$ on a fixed side of zero. Express $h,k$ in
$u=h(a,x)y+k(a,x)$ by the independent-parameter
formulas after Lemma~\ref{g:profiles}. Then all
three coordinates $t,u,v$ on their respective
domains can be evaluated at either endpoint by
the operations in Definition~\ref{g:syntax}.

\subsubsection{A rational change of slope}

One possible configuration of \eqref{g:ann}
requires us to return to the rational equation
\eqref{g:rat}. We show that this return can occur
at most once.

\begin{example}[A resonant slope]
For $\dot x=x,\ \dot y=y+x$ at $x,y>0$, use
$t=\log x$, $v=\log y$. Then $dv/dt=1+e^{t-v}$.
When $x/y$ tends to zero, the small profile $e^{t-v}$
has logarithmic derivative $1-dv/dt$ tending to zero.
Merely observing that the profile is small will not bound
its integral on a long interval. Put $u=y/x$.
Direct differentiation gives $du/dt=1$ and
$d\log u/dt=1/u\to0$. We have subtracted the whole
limiting slope from the logarithmic equation and retained
a rational equation in the new affine state.
\end{example}

Call a case \emph{solved} along $\mathcal U$ if
on a semialgebraic region belonging to $\mathcal U$,
open in each planar fibre, there are finitely many
equations serving all its segments in the sense of
Definition~\ref{g:serves}.

\begin{lemma}[Removing a resonant slope]\label{g:tilt}
Fix a generic $\mathcal U$. Suppose that for all
coordinate choices in \eqref{g:rat}, including
semialgebraic rescalings of the state, the stationary
case and the regular form \eqref{g:regular} are
solved. Suppose the logarithmic form \eqref{g:ann}
is also solved except possibly when
\[
 \lambda=\kappa=0,\qquad dv/dt\to s_0\in\mathbb R,\qquad
 r_j+\beta_j s_0=0\quad\text{for some }j\text{ with }r_j\ne0 .
\]
Then the original polynomial field admits a region and
equations as above along $\mathcal U$, even when these
exceptional conditions occur.
\end{lemma}
\begin{proof}
Start with the pole-separated equation. If a tie occurs,
Proposition~\ref{g:descent} ends in a regular case or with
$\kappa\ge1$. Thus the possible exception comes only from a
dominant pair in a pole-separated equation. If this exception
occurs, $\beta_j\ne0$ and $s_0=-r_j/\beta_j$ is a nonzero
rational number. Let $c_0$ be the
centre in that equation \eqref{g:rat} and $c$ the centre in
\eqref{g:ann}. Put $E=e^{s_0 t}=|x-c|^{s_0}$ and $w=u/E$.
On the chosen side of $c$ this is a semialgebraic scaling,
preserving pole separation. In the prepared clock $t$ we have
\[
 \frac{dw}{dt}
  =\frac{(x-c)G}{(x-c_0)E}\,
       \frac{N(a,x,Ew)}{D_0(a,x,Ew)}-s_0 w .
\]
Putting the two terms over the same denominator gives
\eqref{g:rat} again with semialgebraic coefficients.
Apply the tie test again. Stationarity, or a tie followed by descent, gives
a solved case. At another dominant pair the new logarithmic
state is $v-s_0 t$. If the preparation of this pair uses clock
$\hat t=\log|x-c'|$, then
\[
 \frac{d(v-s_0 t)}{d\hat t}
 =\frac{x-c'}{x-c}\left(\frac{dv}{dt}-s_0\right)
 \longrightarrow0
\]
by Lemma~\ref{g:forms}. The new limiting slope is
zero. With this slope no profile with $r_j\ne0$
can satisfy the exceptional relation.
\end{proof}

This is why the rationality in one-variable preparation matters
twice. It gives the rational rates required for the endpoint
estimates, and makes the rescaling $u/|x-c|^{s_0}$
semialgebraic, so that the polynomial comparison
can be repeated at a resonant slope.

\source{Hilbert16/Interior/SceneFinal}

\subsection{From scalar equations to passages}\label{g:models}

A local coordinate description at a single point is not yet an
endpoint rule. A segment that stays in a small region of the plane
can have arbitrarily large length in the new time. We must show that
\emph{every} such segment fits the assigned domains of Definition~\ref{g:syntax}.
We do this with estimates on the whole segment, in particular on
quantities obtained by integration. At the end, the arguments
actually fed to the endpoint functions will be expressions in the
two ends and the field parameters alone. Table~\ref{g:dictionary}
summarizes these substitutions for the five models.

\subsubsection{Endpoint conventions}

Use either orientation of a segment, and call its ends $a_0,a_1$
in the chosen order. Throughout this subsection the field is fixed.
Distinguish the elapsed time of the planar flow, the clock $t$ of
the chart, and the normalized time $\xi\in[0,1]$ used as the
independent variable in the endpoint maps of \S\ref{t:chap}. For a
clock $t$ increasing from $t_0$ to $t_1$, put $L=t_1-t_0$ and
$t=t_0+L\xi$. An exponential profile $A e^{rt}$, $r\ne0$, has
the expression
\[
  a\exp(-|r|L d_e(\xi)),\qquad
  (a,e)=
  \begin{cases}
  (A e^{r t_0},0),&r<0,\\
  (A e^{r t_1},1),&r>0.
  \end{cases}
\]
Here $d_0(\xi)=\xi$ and $d_1(\xi)=1-\xi$. In particular it
is small throughout if its absolute value is small at the
appropriate end. A profile of rate zero becomes an ordinary
parameter. Signed amplitudes cause no difficulty.

For an analytic function $f(p,X,z)$ write
$\widetilde f=f(p,X,z)-f(p,0,z)$. With a second set of profiles
$Y$ we treat $(p,Y)$ as the ordinary argument in this subtraction.
For each profile in $X$ we will bound the absolute rate below by a
positive constant in the relevant clock. Each profile then has
bounded integral in that clock uniformly in the length of the
segment. The subtraction transfers the integral bound to
$\widetilde f$ on a small box, as in Proposition~\ref{t:domains}.

\begin{lemma}[Using a scalar endpoint]\label{g:localflow}
Let $(t,u)$ be analytic functions on an open planar set
containing a compact oriented segment of a trajectory of $V$
from $a_0$ to $a_1$. Assume the following.
\begin{enumerate}
\item The Jacobian of $(t,u)$ is nonsingular and $dt(V)\ne0$
on the open set.
\item For starting point $\widehat a_0$ near $a_0$ and finishing
clock value $t_1$ near $t(a_1)$ the arguments of an
endpoint map $E$, including the initial state, are given by
an analytic function $\mathbf s(\widehat a_0,t_1)$ with the field
held fixed. At $(a_0,t(a_1))$ all its domain bounds are strict.
\item The clock orientation, the endpoint map $E$ and
the argument function $\mathbf s$ are fixed throughout
a neighbourhood of $(a_0,t(a_1))$. For each $(\widehat a_0,t_1)$
there, the scalar equation on the nearby flow segment
from $\widehat a_0$ to clock value $t_1$, in normalized
time on $[0,1]$, is the model equation with arguments
$\mathbf s(\widehat a_0,t_1)$. Its state is $u$ or
$u-u(\widehat a_0)$, with the same choice throughout
the neighbourhood.
\end{enumerate}
Then near $(a_0,a_1)$ a regular analytic defining function
of the passage from $\widehat a_0$ to $\widehat a_1$ is
\[
 u(\widehat a_1)-E\bigl(\mathbf s(\widehat a_0,t(\widehat a_1))\bigr)
\]
in the first case. In the second case it is
\[
 u(\widehat a_1)-u(\widehat a_0)-E\bigl(\mathbf s(\widehat a_0,t(\widehat a_1))\bigr).
\]
Both have derivative one in $u(\widehat a_1)$ at fixed
$\widehat a_0,t(\widehat a_1)$. For $du/dt=0$ the defining function is
$u(\widehat a_1)-u(\widehat a_0)$.
\end{lemma}
\begin{proof}
Keep the field fixed. A solution near the initial point can be
continued near the whole compact physical segment for nearby
amounts of elapsed flow time. This follows by ordinary continuous
dependence, applied on finitely many short intervals. The flow
time at which the coordinate $t$ has a prescribed value close
to $t(a_1)$ is analytic by the implicit function theorem, since
$dt(V)\ne0$ there. The resulting flow segment still lies in the
open set. Substitute the new starting point and the prescribed
finishing time. The strict domain tests persist by continuity.
By item 3 these new slots give the normalized
equation along the new segment, so uniqueness identifies its
finishing state with the endpoint value. Near the finishing end,
time and state determine the point uniquely. This proves the
assertion for the germ in \emph{both} endpoint variables as
in Definition~\ref{g:serves}. At fixed finishing time no slot
varies with the proposed finishing state, which gives the
derivative one. A reversal just exchanges the ends. The
chart need not be globally one-to-one.
\end{proof}

By a \emph{window} below we mean finitely many strict bounds on
quantities observed at a point of a physical chart. The bounds
include the choice of local domains of the analytic germs. They
hold on a set belonging to the fixed generic ultrafilter
$\mathcal U$. A segment in the window must satisfy the bounds
at every point, including both ends. For each case
we first identify the analytic kernel and rational
rates of the model. For a two-clock annulus we must
also specify the interval $k_0<W/L<k_1$ and the
lower bounds $m_j$ of Definition~\ref{t:two}. A
mixed rate can have either sign in its individual
coefficients, and $k_0$ can be zero. For the damped
simple root the model must allow \emph{every} $W/L>0$.
Once the model is fixed, the domain assignment in
Definition~\ref{g:syntax} supplies the bounds on the
ordinary parameters, amplitudes and states. We narrow
the window until all its segments meet those bounds.
The inequality
tests for a window will never involve an endpoint function.

\subsubsection{Small total gain}

Consider an equation
\begin{equation}\label{g:gain}
 z'=b(t)f(p,X,z),\qquad b(t)=B e^{\lambda t}>0 ,
\end{equation}
where the prime denotes $d/dt$ and $X$ is a list of exponential
profiles in $t$. Their rates and $\lambda$
are rational and $f$ is analytic near $(p_*,0,0)$. The coefficient
$B$ may depend on the initial point if $z$ is measured from that
point. We use the increasing clock, reversing the physical segment
if necessary.

\begin{lemma}[Box rule]\label{g:box}
Fix the kernel and rates in \eqref{g:gain}, and choose a
restricted domain for each applicable box in
Definition~\ref{t:box}. There is an $\eta>0$, independent of
$L=t_1-t_0>0$ and $B$, with the following property. Suppose a
solution stays in the analytic domain of \eqref{g:gain} and
\[
 \max\bigl\{|p-p_*|,|z(t_0)|,|X(t_0)|,|X(t_1)|,I\bigr\}<\eta,
 \qquad I=\int_{t_0}^{t_1} b(t)\,dt .
\]
Then the normalized equation agrees with one of the chosen
box equations for arguments strictly inside its domain.
The box endpoint for these arguments is $z(t_1)$.
\end{lemma}
\begin{proof}
Set $\ell=|\lambda|$ and $b_{\max}=\max b$ on the interval.
The maximum is at a fixed end chosen by the sign of $\lambda$.
Then
\[
 I=b_{\max}\int_0^L e^{-\ell s}\,ds .
\]
If $0<L\le1$, use the short endpoint, weighted for $\ell>0$
and unweighted for $\ell=0$, with gain argument $b=L b_{\max}$.
This slot is at most $e^\ell I$ even if $b_{\max}$ is
unbounded as $L\to0$. If $L>1$, then
$b_{\max}\le e^\ell I$. For $\ell>0$ use the long weighted
endpoint with its argument called $B$ in Definition~\ref{t:box}
set to $b_{\max}$. For $\ell=0$
use the long unweighted endpoint with slots $b=L b_{\max}=I$
and $c=b_{\max}$. Its drift plus its difference term is
$L b_{\max} f(p,X,z)$. Set the unused small slots to zero
and omit $W$. Each substitution gives the normalized right
side identically on its open length range. In particular at
$L=1$ the short substitution remains valid on both sides
of that value since its domain uses $0<L<2$. We need no
derivative of a choice between two rules. All amplitudes
are endpoint values, and $I$ only bounds the gain arguments.
Thus a single $\eta$ suffices for all the restricted domains,
and every argument is an expression in the specified ends and
coefficients. Uniqueness of solutions gives the claimed endpoint.
\end{proof}

Apply this first to \eqref{g:regular}. If $F(p_*,0,0)\ne0$,
take a window in which $F$ has fixed sign and $|F|\ge m_0>0$.
Then $I\le |u(t_1)-u(t_0)|/m_0$. Narrowing the range of $u$
makes this arbitrarily small. If $\lambda\ne0$ and $B e^{\lambda t}$
has a finite limit along $\mathcal U$, restrict the gain to a
small interval about that limit. The identity
\[
 I=|b(t_1)-b(t_0)|/|\lambda|
\]
holds even when $F$ vanishes. Thus the remaining regular cases
have $F(p_*,0,0)=0$, $F_u(p_*,0,0)\ne0$ and either a gain
constant in $t$ or a nonconstant gain tending to infinity along
$\mathcal U$.

\source{Hilbert16/Interior/SceneUnit}
\source{Hilbert16/Interior/SceneLimited}

\subsubsection{Straightening a scalar gain}

We need a change of clock for two purposes. It will make a
simple-root damping term explicit and remove the part of an
annular velocity that depends on just one coordinate. The
following calculation explains the logarithmic correction in
the additive models.

\begin{lemma}[Changing the clock]\label{g:clock}
Let $X_i=A_i e^{r_i t}$ with $r_i\in\mathbb Q$, and let
$c(p,X)$ be analytic with $c(p_*,0)\ne0$. Fix $\lambda\in\mathbb Q$.
There is a change $s=t+g(p,X)$ with $g(p,0)=0$, analytic in
$(p,X)$ near $(p_*,0)$, with $ds/dt$ tending to one there.
\begin{enumerate}
\item If $\lambda=0$, then $c(p,X)\,dt=R\,ds$ with $R$ constant
along the profile curve and tending to $c(p_*,0)$.
\item If $\lambda\ne0$, put $H_0(p)=c(p,0)/\lambda$. Then
\begin{equation}\label{g:straight}
 e^{\lambda t}c(p,X)\,dt
   =\bigl(\lambda H_0(p)e^{\lambda s}+I_0\bigr)\,ds
\end{equation}
with $I_0$ constant along the curve and
$I_0 e^{-\lambda s}\to0$ as $(p,X)\to(p_*,0)$.
\end{enumerate}
The constants have elementary chart formulas at any point of
the curve. In both cases $X$ can be recovered analytically near
zero from $p$ and $Y_i=A_i e^{r_i s}$.
\end{lemma}
\begin{proof}
The derivative along a profile at fixed $p,A_i$ acts on functions
of $(p,X)$ by $\mathcal D=\sum r_i X_i\partial_{X_i}$. Expand
$c=\sum c_\nu(p)X^\nu$. Put the terms for which
$\lambda+\nu\cdot r=0$ in $R$. Divide every other coefficient
by $\lambda+\nu\cdot r$ and put those terms in $H$. A common
denominator of the finitely many rational rates and $\lambda$
bounds all nonzero divisors away from zero. Both series thus
converge normally on smaller complex polydiscs and
\[
  (\lambda+\mathcal D)H=c-R,\qquad
  (\lambda+\mathcal D)R=0 .
\]
For $\lambda=0$, $R$ is constant along the curve, $H(p,0)=0$,
and $g=H/R$ gives $1+\mathcal Dg=c/R$.
For $\lambda\ne0$ we have $R(p,0)=0$,
$H(p,0)=H_0(p)$, and $I_0=e^{\lambda t}R(p,X)$ is constant.
Solve
\[
 H=H_0 e^{\lambda g}+Rg
\]
for $g$ near zero. The derivative in $g$ at $X=g=0$ is
$\lambda H_0\ne0$. The two expressions
$e^{\lambda t}H+I_0 t$ and $H_0 e^{\lambda s}+I_0 s$ are
identical. Differentiating proves \eqref{g:straight}.
Also $I_0 e^{-\lambda s}=R e^{-\lambda g}$.
Finally $ds/dt=1+\mathcal Dg$ and
$Y_i=X_i e^{r_i g(p,X)}$. This last map has identity derivative
in $X$ at zero, proving analytic recoverability.
\end{proof}

The resonant terms in $R$ need not vanish. For instance, when
$\lambda=0$, the product of $X_1=A_1e^t$ and $X_2=A_2e^{-t}$
equals the constant $A_1 A_2$. More generally, the
invariant used in Lemma~\ref{g:clock} is the sum
\[
 e^{\lambda t}R(p,X(t))
    =\sum_{\lambda+\nu\cdot r=0} c_\nu(p) A^\nu .
\]
It is $R$ for $\lambda=0$ and $I_0$ for $\lambda\ne0$.
At any point with $(p,X)$ inside the convergence
polydisc the series is absolutely convergent. It has
the same terms wherever $p$ and the $A_i$ are the
same, even on disconnected pieces of the chart.
Thus we may compute the invariant at the starting
point, or store it once in the field data if $p,A_i$
depend only on the field. The separation of resonant
monomials from the others is the step familiar from
Poincar\'e--Dulac normal forms \cite{Lectures}. Here the
rational rates bound every nonzero divisor away from zero.

\source{Hilbert16/Interior/Resonance}
\source{Hilbert16/Interior/SceneInvariant}

\subsubsection{The two simple-root rules}

\begin{proposition}[Endpoints in regular coordinates]\label{g:simple}
For the given generic ultrafilter $\mathcal U$, every regular
case \eqref{g:regular} has a window belonging to $\mathcal U$
whose segments are served by
ordinary boxes, the damped rule of Definition~\ref{t:damped},
or the additive rule of Definition~\ref{t:addroot}.
\end{proposition}
\begin{proof}
If the limiting value of $F$ is nonzero, or if the
gain varies exponentially with $t$ and stays bounded,
Lemma~\ref{g:box} and the integral estimates following it
apply. Otherwise $F$ has a simple zero. We first make
$F\partial_u$ linear with $p,X$ held fixed. Then we
allow $X$ to move. The derivative caused by this motion
will be the forcing in the new equation. Let $\alpha(p,X)$ be the implicit zero
of $F(p,X,u)$ and $c(p,X)=F_u(p,X,\alpha(p,X))$. With
$w=u-\alpha$, define
\[
 z=w\exp\left(\int_0^w
 \left(\frac{c(p,X)}{F(p,X,\alpha+h)}-\frac1h\right)\,dh\right).
\]
The integrand has a removable singularity and extends jointly
analytically, by factoring $h$ from $F(p,X,\alpha+h)$. The
derivative of $z$ in $u$ at the root is one, and
$F\partial_u z=cz$ everywhere near the root. The state $z$
tends to zero along $\mathcal U$. Including the $t$-derivatives of the profiles
at fixed $u$ and substituting the local analytic inverse for
$u$ gives
\[
 \frac{dz}{dt}=B e^{\lambda t} c(p,X)z+f_1(p,X,z),
 \qquad f_1(p,0,z)=0 .
\]
Indeed the extra derivative is $\sum r_iX_i\partial_{X_i}z$.
Use Lemma~\ref{g:clock} for $c,\lambda$.

If $\lambda=0$, the equation in $s$ has linear term $BRz$.
The remainder $f_1/(ds/dt)$ is analytic in $p,Y,z$ and
vanishes for $Y=0$. Use increasing time
$-\operatorname{sgn}(R)s$ and reverse the segment if necessary.
The sign is fixed on the window. In this time the remainder
still has the form $\widetilde f$ with a fixed analytic kernel.
The rates of $Y$ have at most changed sign. With $L$ the
positive elapsed time, the damping slot is $W=L B|R|>0$.
Normalization gives Definition~\ref{t:damped}. The state
and all endpoint amplitudes are arbitrarily small in a
narrow enough window.

Now let $\lambda\ne0$ and $B e^{\lambda t}\to\infty$ along
$\mathcal U$.
Introduce
\[
 K=B|H_0(p)|,\quad v=K e^{\lambda s},\quad
 \sigma=\operatorname{sgn}H_0(p),\quad
 \gamma=\sigma B I_0/\lambda .
\]
Since $v=|H_0(p)| e^{\lambda g}B e^{\lambda t}$ and
$\gamma/v=I_0 e^{-\lambda s}/(\lambda H_0(p))$, we have
$v\to\infty$ and $\gamma/v\to0$. In time $\log v$,
\eqref{g:straight} gives
\[
 \frac{dz}{d\log v}
 =\sigma(v+\gamma)z+\widetilde f(p,Y,z),\qquad
 Y_i=A_i K^{-r_i/\lambda}v^{r_i/\lambda} .
\]
The remainder is the former $f_1$ divided by
$\lambda\, ds/dt$ and written in $p,Y,z$.
Choose the traversal in which $\log v$ changes with sign
$\epsilon=-\sigma$. Let $q,v_+$ denote the smaller and larger
values of $v$ at the ends. Set
\begin{equation}\label{g:addslots}
 \delta=\gamma/q,\qquad p_+=v_++\gamma\log(v_+/q).
\end{equation}
The two ends to be used for $q,v_+$ are fixed by the orientation.
Restrict $v$ from below and $|\gamma/v|$ from above at every
point of the window. At the lower end these tests give precisely
the required bounds on $q$ and $|\delta|$. In particular
$|\delta|<1/2$ gives $p_+>q$. Uniqueness in \eqref{t:clock}
identifies its upper end with the actual $v_+$ of the segment.
With $U=\log(v_+/q)$ we have $d\log v/d\xi=\epsilon U$, so
\[
 \frac{dz}{d\xi}=-U(v+\delta q)z+\epsilon U\widetilde f(p,Y,z).
\]
To use Definition~\ref{t:addroot}, a profile $C v^\beta$
gets slot $Cq^\beta$ for $\beta<0$ and $Cp_+^\beta$ for
$\beta>0$. In the latter case this differs from the peak value
$C v_+^\beta$ by a factor bounded by $e^{|\beta|}$, since
\[
 |p_+/v_+-1|\le |\delta|\,(q/v_+)\log(v_+/q)\le|\delta|/e.
\]
All slots requiring smallness can therefore be made small.
The coordinate and profile transformations used here have
analytic inverses on fixed small boxes, and all physical slots
are elementary expressions. Lemma~\ref{g:localflow} applies.
\end{proof}

\source{Hilbert16/Interior/SceneStraight}
\source{Hilbert16/Interior/SceneSimple}
\source{Hilbert16/Interior/SceneActionLabel}

\subsubsection{Comparing the two logarithmic coordinates}

Return to \eqref{g:ann}, and abbreviate
\[
 b=B e^{\lambda t+\kappa v},\qquad
 \frac{dv}{dt}=b F(p,Z),\qquad
 Z_i=A_i e^{r_i t+\beta_i v}.
\]
Throughout the discussion of \eqref{g:ann}, limits refer to
the fixed generic ultrafilter $\mathcal U$. All $Z_i$ tend to
zero, and $F$ is bounded away from zero in a sufficiently
small window. Both $t$ and $v$ are therefore
strictly monotone along each trajectory in the window. We may exchange them, in
which case the new gain is $1/b$, the kernel is $1/F$, and
the new exponent pair is $(-\kappa,-\lambda)$. The order
of a profile's two exponents is reversed. These changes
are valid on open sets with the same nonsingular coordinates.

When the original gain tends to infinity, use $v$ as
independent coordinate and then rename the coordinates.
The gain in Table~\ref{g:table} always has a finite limit.
In its notation $\lambda$ multiplies the independent
coordinate in $\log b$ and $\kappa$ the dependent one.
The first row can have a vanishing mixed rate at
the limiting slope, as in \eqref{g:resonant}. In
that event Lemma~\ref{g:tilt} reduces the problem to
one without this exception.
\begin{localtable}\small
\caption{All possibilities in logarithmic coordinates.}\label{g:table}
\medskip
\begin{tabularx}{\linewidth}{@{}lXl@{}}
\toprule
When & Change of variables or estimate & Result\\
\midrule
$\lambda=\kappa=0$ & Keep the two lengths separately. & Prop.~\ref{g:twoclock}\\
$b\to b_*>0$, $(\lambda,\kappa)\ne(0,0)$
  & Use a multiple of $\log b$ as a state with finite limit. & Lemma~\ref{g:comparable}\\
$b\to0$, $\lambda\ne0$ & Integrate $b$ using $d\log b/dt$. & Lemma~\ref{g:tiny}\\
$b\to0$, $\lambda=0$, $\kappa\ne0$ & Change to a large coordinate of order $1/b$. & Prop.~\ref{g:high}\\
\bottomrule
\end{tabularx}
\end{localtable}

\begin{lemma}[Comparable gain]\label{g:comparable}
If $b$ tends to a finite strictly positive number and at
least one of $\lambda,\kappa$ is nonzero, the regular rules
of Proposition~\ref{g:simple} suffice.
\end{lemma}
\begin{proof}
Exchange coordinates if necessary so that $\kappa\ne0$.
Put $k=-\lambda/\kappa$ and
\[
 u=v-kt+\kappa^{-1}\log B .
\]
Then $b=e^{\kappa u}$, so $u$ has a finite limit. Further,
\[
 Z_i=X_i e^{\beta_i u},\qquad
 X_i=A_i B^{-\beta_i/\kappa}e^{(r_i+\beta_i k)t}\to0 .
\]
The equation becomes
$u'=e^{\kappa u}F(p,(X_i e^{\beta_i u})_i)-k$.
Move any zero rates into the ordinary parameters. With all
profiles set to zero and all ordinary parameters at their
limits, the derivative of the new kernel with respect to $u$
is $\kappa e^{\kappa u}F(p_*,0)\ne0$. Subtract the limiting
value of $u$ from the state and apply Proposition~\ref{g:simple}
with constant gain one.
\end{proof}

If $b\to\infty$, exchange the coordinates, so that the
new gain tends to zero. It remains to deal with $b\to0$
and with the case $\lambda=\kappa=0$ at bounded gain.
An estimate used repeatedly in doing this is
\begin{equation}\label{g:variation}
 \int_{t_0}^{t_1}|Y(t)|\,dt
 \le \frac{1}{c}\big||Y(t_1)|-|Y(t_0)|\big|
 \le \frac{1}{c}\sup_{[t_0,t_1]} |Y(t)|
\end{equation}
for $t_0<t_1$ and a nowhere-zero profile $Y$ whose
logarithmic derivative $d\log|Y|/dt$ has fixed sign and
modulus at least $c>0$.
It follows by integrating $|(|Y|)'|\ge c|Y|$ and using
monotonicity. It holds also for the identically zero profile.
The same bound holds on every subinterval. For example,
if a state satisfies $|z'|\le C|Y|$, its deviation from
$z(t_0)$ is at most $(C/c)\sup |Y|$ on the entire interval,
however long the interval is.

\begin{lemma}[Small gain with time exponent]\label{g:tiny}
If $b\to0$ and $\lambda\ne0$, ordinary boxes suffice.
\end{lemma}
\begin{proof}
On a sufficiently small window,
$d\log b/dt=\lambda+\kappa b F$ has modulus at least
$|\lambda|/2$ and fixed sign. The integral of $b$ tends
uniformly to zero as the window bound on $b$ shrinks, by
\eqref{g:variation}. Write $v=v_0+z$, with $v_0$ the
starting value for increasing $t$. Since $F$ is bounded,
$\sup|z|$ is then arbitrarily small. Set
\[
 X_i=A_i e^{\beta_i v_0+r_i t},\qquad
 b_1=B e^{\kappa v_0+\lambda t}.
\]
The equation for $z$ is
\[
 z'=b_1 e^{\kappa z} F(p,(X_i e^{\beta_i z})_i).
\]
The integral of $b_1=b e^{-\kappa z}$ is small and
$X_i=Z_i e^{-\beta_i z}$ is small at both ends. The
kernel in this display is a fixed analytic germ at zero
profiles and zero state. Apply Lemma~\ref{g:box}, moving
the zero-rate profiles to the ordinary parameters. The
variable $v_0$ enters only in elementary substitutions.
\end{proof}

\subsubsection{A constant gain and two clocks}

Assume $\lambda=\kappa=0$ and $B$ bounded along $\mathcal U$.
Write $s_0=\lim B F(p,Z)$. Separate the profiles according
to whether $r_i=0$ or $r_i\ne0$. Denote the former by
$P_i=A_i e^{\beta_i v}$, the latter by
$M_j=A_j e^{r_jt+\beta_jv}$. In the first list $\beta_i\ne0$.
With no profiles in a list, sums over it are zero. If
\begin{equation}\label{g:resonant}
 r_j+\beta_j s_0=0
\end{equation}
for some member of the second list, $s_0$ is a nonzero
rational number. This is the exception of Lemma~\ref{g:tilt}.
It cannot occur after exchanging the coordinates to replace
an infinite gain by one tending to zero, since then $s_0=0$.

\begin{proposition}[Two-clock rule]\label{g:twoclock}
Suppose $\lambda=\kappa=0$, $B$ has finite limit and
$r_j+\beta_j s_0\ne0$ for every mixed profile $M_j$.
Then on a window belonging to $\mathcal U$ the two-clock
maps of Definition~\ref{t:two} serve all segments.
\end{proposition}
\begin{proof}
First correct the state using only the pure-state profiles
$P_i$. Apply the zero-exponent case of Lemma~\ref{g:clock}
in variable $v$ to
$c(p,P)=1/F(p,P,0)$. Write $w=v+g(p,P)$ for the corrected
coordinate. Thus $dw/dv=c/R$, where $R$ is constant in $v$
and tends to $1/F(p_*,0,0)\ne0$. Put $k=B/R$, so $k\to s_0$.
Multiplying $v'=BF(p,P,M)$ by $c/R$ gives
\begin{equation}\label{g:affine}
 \frac{dw}{dt}
 =k+k c(p,P)\{F(p,P,M)-F(p,P,0)\}.
\end{equation}
The sign of $k$ is fixed and $|k|$ is bounded. Each $M_j$
with nonzero coefficient has logarithmic derivative
$r_j+\beta_j v'$ of fixed sign separated from zero,
by the nonresonance assumption. On a fixed small box the
absolute value of the second summand on the right of
\eqref{g:affine} is at most $C\sum_j |M_j|$. By
\eqref{g:variation}, the variation of $w-kt$ along any
segment can be made arbitrarily small by reducing the
window bounds on the mixed profiles.

Use increasing $t$. Write $w=kt+b_{\rm int}+z$, with
$b_{\rm int}=w(t_0)-kt_0$. Now $\sup |z|$ is small, regardless
of the size of $b_{\rm int}$. Define
\[
 S_i=A_i e^{\beta_i b_{\rm int}+\beta_i k t},\qquad
 Y_j=A_j e^{\beta_j b_{\rm int}+(r_j+\beta_j k)t}.
\]
By Lemma~\ref{g:clock}, $P$ is analytic in $p$ and
$(S_i e^{\beta_i z})_i$. Each mixed argument is
$M_j=Y_j e^{\beta_j(z-g(p,P))}$. Thus the right side of
the equation for $z$ is analytic in $p,k,S,Y,z$ near
$(p_*,s_0,0,0,0)$ and vanishes for $Y=0$. Moreover $S,Y$
are uniformly small on the segment, because the original
profiles are small and the correction and $z$ are small.

Take $L=t_1-t_0>0$, $W=|k|L>0$. The rates in normalized
time for $S$ have magnitudes $|\beta_i|W$. If
$\nu_j=\operatorname{sgn}(r_j+\beta_j s_0)$, then the
magnitudes for $Y$ are
\[
 \nu_j r_j L+\nu_j\beta_j\operatorname{sgn}(k)W .
\]
All rate coefficients are rational. Choose fixed
$0\le k_0<k_1$ about the limit of $|k|$, taking $k_0=0$
if that limit is zero. On a narrow enough cone
$k_0<W/L<k_1$ these mixed rates exceed $m_jL$ with
fixed $m_j>0$. The sides of all layers are now fixed.
Use the values of $S_i,Y_j$ at the designated ends as
amplitudes. Their defining formulas use the finishing time
$t_1$ but no finishing value of $v$. Use $(p,k)$ as ordinary
arguments and zero as the initial state. Take for the kernel
$f$ the second summand of \eqref{g:affine} expressed in
$p,k,S,Y,z$. Since $f$ vanishes at $Y=0$, it equals
$\widetilde f$ in Definition~\ref{t:two}. This
verifies every requirement of the two-clock rule. For
Lemma~\ref{g:localflow} take coordinates $(t,w-kt)$.
Indeed $R$ and hence $k$ are constant for the field in
this chart by the resonant series after Lemma~\ref{g:clock}.
The transverse derivative is $dw/dv=c/R\ne0$, and $z$
is the change of the second coordinate from its initial value.
\end{proof}

\source{Hilbert16/Interior/SceneFlat}
\source{Hilbert16/Interior/SceneAffineLabel}

\subsubsection{A large absolute coordinate}

The remaining case has $b\to0$, $\lambda=0$ and
$\kappa\ne0$. The gain now depends on the state.
Inverting the scalar equation makes this dependence a
large gain in the new time. We integrate the part that
depends only on $P$ and the field data exactly. Then we
estimate the change of the state after subtracting that integral.

\begin{proposition}[Additive annulus]\label{g:high}
If $b\to0$, $\lambda=0$ and $\kappa\ne0$, there is a window
belonging to $\mathcal U$ whose segments are served by the
additive annulus of Definition~\ref{t:addann}.
\end{proposition}
\begin{proof}
Keep the same split $P,M$ by $r_i=0$, $r_j\ne0$ as
in the two-clock argument. Use $v$ as independent
variable. With $A=B^{-1}$, $\ell=-\kappa$ and $C=1/F$,
\begin{equation}\label{g:high0}
 \frac{dt}{dv}=A e^{\ell v} C(p,P,M),
 \qquad A e^{\ell v}\to\infty .
\end{equation}
Apply Lemma~\ref{g:clock} in $v$ with exponent $\ell$
and kernel $c(p,P)=C(p,P,0)$. Denote the corrected
coordinate by $s=v+g(p,P)$. Define
\[
 K=A|H_0(p)|,\qquad w=K e^{\ell s},\qquad
 \sigma=\operatorname{sgn}H_0(p),\qquad
 \gamma=\sigma A I_0/\ell .
\]
Again $w\to\infty$ and $\gamma/w\to0$. Use $w$ as
increasing time. From \eqref{g:straight} the pure
part of $dt/dw$ is $\sigma(1+\gamma/w)$. Subtraction
leaves the following identity.
\begin{equation}\label{g:high1}
 \frac{d}{dw}\bigl(t-\sigma(w+\gamma\log w)\bigr)
 =
 \frac{e^{-\ell g(p,P)}}
      {\ell\, |H_0(p)|\, (ds/dv)}
 \{C(p,P,M)-C(p,P,0)\}.
\end{equation}
There is no unbounded coefficient on the right. The
prefactor is analytic in $p,P$ in a sufficiently small
box, since the sign of $H_0$ is fixed and $ds/dv$ is
an analytic unit.

Consequently $dt/dw\to\sigma$ along $\mathcal U$ and
$dv/dw=1/(\ell w\,ds/dv)\to0$. The logarithmic derivative
of each nonzero $M_j$ in time $w$ tends to $r_j\sigma\ne0$.
Choose the window so that these derivatives have fixed
sign and modulus bounded below. The right side of
\eqref{g:high1} is bounded by $C_1\sum_j|M_j|$ on that
window. Estimate~\eqref{g:variation} bounds its integral
in absolute value, on every subinterval, by a quantity
arbitrarily small with the window bounds on the mixed
profiles.

The absolute coordinate called $v$ in Definition~\ref{t:addann}
is $w$ here. Write $q=w(a_0)$, $v_+=w(a_1)$ and $t_0=t(a_0)$.
Set $\delta=\gamma/q$ and $p_+=v_++\gamma\log(v_+/q)$ as
in \eqref{g:addslots}. Write
\[
 \chi(w)=w+\gamma\log(w/q),\qquad
 t=t_0+\sigma(\chi(w)-q)+z .
\]
Then $z$ starts at zero and stays uniformly small.
Put $\theta_i=\beta_i/\ell$ for indices in either list and set
\begin{align*}
 S_i(w)&=A_i (w/K)^{\theta_i},\\
 Y_j(w)&=A_j (w/K)^{\theta_j}
          \exp\bigl(r_j t_0+r_j\sigma(\chi(w)-q)\bigr).
\end{align*}
By analytic inversion in Lemma~\ref{g:clock}, $P$ is
an analytic function of $p,S$. Also
\[
 M_j=Y_j(w)\exp\bigl(r_j z-\beta_j g(p,P)\bigr).
\]
Since $S_i=P_i e^{\beta_i g(p,P)}$ and both $z$ and $g$
are small, $S,Y$ are small at both ends. Substitution
in \eqref{g:high1} gives an analytic right side for
$dz/dw$ in $p,S,Y,z$ which vanishes for $Y=0$.

We check the slots of the additive model explicitly.
Each profile has the form $D w^\theta\exp(\nu\chi(w))$.
For $S_i$ take $D=A_i K^{-\theta_i}$, $\theta=\theta_i\ne0$
and $\nu=0$. For $Y_j$ take
$D=A_j K^{-\theta_j}\exp(r_j t_0-r_j\sigma q)$,
$\theta=\theta_j$ and $\nu=r_j\sigma\ne0$.
Choose the lower base $e=0$ for a negative slow exponent
$\theta$ or a negative fast rate $\nu$. Choose the upper
base $e=1$ for a positive slow exponent or a positive fast rate.
Write $\mathcal B_0=q,\ \mathcal B_1=p_+$ for the two normalizing
values. The amplitude is $D\mathcal B_e^\theta\exp(\nu\mathcal B_e)$
and the layer is
\[
 (w/\mathcal B_e)^\theta\exp(-|\nu|\,|\chi(w)-\mathcal B_e|).
\]
Their product equals the original profile, including for $D=0$.
This gives the slow power or the fast layer with envelope rate
$|\nu|/4$ of Definition~\ref{t:addann}. The exponents and
envelope rates are rational. With the upper base the amplitude
is the actual profile at $w=v_+$ times $(p_+/v_+)^\theta$.
This factor is bounded by $e^{|\theta|}$ as in
Proposition~\ref{g:simple}. Thus every
amplitude restriction is satisfied on narrowing the
window. We can force $q$ arbitrarily large and
$|\delta|=|\gamma|/q$ arbitrarily small. In affine
time $w=q+(v_+-q)\xi$ the equation acquires exactly
the multiplier $v_+-q$ in the additive annulus.

The two coordinates used for the endpoint equation
can be taken to be $w$ and $t-\sigma(w+\gamma\log w)$.
The second coordinate minus its value at $a_0$ is $z$.
The invariant $\gamma$ is constant on the chart for each fixed field,
as observed after Lemma~\ref{g:clock}. The Jacobian
is nonsingular since $dw/dv\ne0$. We thus have the
endpoint dependence and regularity of
Lemma~\ref{g:localflow}.
\end{proof}

\source{Hilbert16/Interior/SceneHighCorrection}
\source{Hilbert16/Interior/SceneHighLists}
\source{Hilbert16/Interior/SceneHighLabel}

Table~\ref{g:dictionary} records which variables of the
local chart give the physical inputs and states in each model.

\begin{localtable}\small
\caption{Physical substitutions in the five models.
Each row compares the model variables on the left
of an equality with the chart variables on the right.}
\label{g:dictionary}
\medskip
\noindent\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.23\linewidth}>{\raggedright\arraybackslash}p{.18\linewidth}>{\raggedright\arraybackslash}X@{}}
\toprule
Model & Derivation & Variables along the segment\\
\midrule
Box\newline Def.~\ref{t:box} & Lemma~\ref{g:box} &
$u_i=X_i$. The gain slots are computed from
$L$ and $b_{\max}=\max b(t)$ by the short or long rule.\\[3pt]
Damped root\newline Def.~\ref{t:damped} & Prop.~\ref{g:simple} &
$u_i=Y_i$, $W=LB|R|$. The state $z$ linearizes
the field at its moving zero.\\[3pt]
Two-clock annulus\newline Def.~\ref{t:two} & Prop.~\ref{g:twoclock} &
$v_i=S_i,\ u_j=Y_j,\ W=|k|L$. The state $z$ is the change in $w-kt$.\\[3pt]
Additive root\newline Def.~\ref{t:addroot} & Prop.~\ref{g:simple} &
$u_i=Y_i$. The absolute coordinate is $v=K e^{\lambda s}$ and
$\delta=\gamma/q$.\\[3pt]
Additive annulus\newline Def.~\ref{t:addann} & Prop.~\ref{g:high} &
$v_i^{\rm slow}=S_i,\ u_j=Y_j$. The absolute coordinate
$v$ of the model is $w=K e^{\ell s}$ in the chart.
The state $z$ is the change in $t-\sigma(w+\gamma\log w)$.\\
\bottomrule
\end{tabularx}\par
\end{localtable}

\subsubsection{From windows to a finite list}

\begin{proposition}[Finite interior passages]\label{g:interior}
Over the parameter set $\mathcal A$, where $P_a\not\equiv0$,
there are finitely many semialgebraic families of regions
open in each fibre. The complement of their union in
$\mathcal A\times D$ is thin.
On every such region $P_a\ne0$ and there is a strictly
monotone coordinate along trajectories. Each region is
served in the sense of Definition~\ref{g:serves} by
finitely many equations of Definition~\ref{g:syntax}.
A single tuple of parameters for each field suffices
for all the regions.
\end{proposition}
\begin{proof}
First fix an arbitrary generic ultrafilter $\mathcal U$.
The stationary case requires only an equality of
states. Lemma~\ref{g:forms} leaves two further cases.
For a regular equation use Proposition~\ref{g:simple}.
For an equation in logarithmic coordinates use
Table~\ref{g:table} and Lemma~\ref{g:tilt}.
This gives an endpoint \emph{formula}. We must still
find a region of the plane on which the formula
works for every segment, however long. Only then
can we use compactness to get a finite list.

\emph{Choice of semialgebraic windows.} We must justify this
choice even though the corrected coordinates contain integrals
and logarithms. Up to \eqref{g:regular} and \eqref{g:ann} the
root choices, derivatives, gains and affine changes involve
semialgebraic functions of $(a,x,y)$. At a resonance the
exponent in Lemma~\ref{g:tilt} is a fixed rational number
chosen from a limit. Dividing by $|x-c|^{s_0}$ preserves
semialgebraicity. No equality with a limiting slope needs
to be imposed at a point of the plane.

In \eqref{g:regular} use as controls $p,X,u$ and the gain
$b=B e^{\lambda t}$, replacing $b$ by $1/b$ when it diverges.
In \eqref{g:ann} use $p,Z$ and $b$ or $1/b$.
These functions are semialgebraic because $e^t=|x-c|$,
$e^v$ is the absolute value of the affine state, and the
rates are rational. Exchanging the clocks just interchanges
these two quantities. Use open boxes about the finite
limits of the controls. Any finite list of strict bounds
on continuous functions of the controls, valid at the
limiting control tuple, remains valid throughout a
sufficiently small box about that tuple.
The inverse image of the box under the control map is semialgebraic even when
those continuous functions are transcendental.

We list the bounds needed in each case. In all of them
we keep $P_a\ne0$ and fix the sides of any offsets used
in logarithms. In the stationary case it suffices to
stay in the domain of the affine state. For the other
cases the boxes lie inside the domains of the analytic
kernels and changes of coordinates.

\begin{enumerate}
\item \emph{Regular boxes.}
When $F(p_*,0,0)\ne0$, the controls $p,X,u$ give
$|F|\ge m_0>0$ with fixed sign and small $|u|$.
Thus the integral of the gain is at most
$2\sup |u|/m_0$. When $\lambda\ne0$ and $b$ has finite
limit, it is at most the width of the interval for $b$
divided by $|\lambda|$. These are the two estimates
following Lemma~\ref{g:box}.

\item \emph{Simple roots.}
The corrected state and profiles of Proposition~\ref{g:simple}
are continuous functions of $p,X,u$ tending to zero.
For constant gain $R$ is a unit of fixed sign and
$W/L=B|R|$ needs no further bound. For the additive rule,
\[
   v=b |H_0| e^{\lambda g},\qquad
   \gamma/v=\sigma R e^{-\lambda g}/(\lambda|H_0|).
\]
Thus $1/v$ and $\gamma/v$ are continuous in the bounded
controls, with limits zero. This gives the required
lower bound on $q$ and upper bound on $|\delta|$ at
the end where $v=q$.

\item \emph{Comparable annular gain.}
In Lemma~\ref{g:comparable} the new state is
$u=\kappa^{-1}\log b$, continuous near the positive
limit, and the new profiles are $Z_i e^{-\beta_i u}$.
After subtracting the limiting state we have the
preceding regular bounds with gain one.

\item \emph{Small annular gain with $\lambda\ne0$.}
The controls $p,Z,b$ give
$|\lambda+\kappa bF|\ge|\lambda|/2$ with fixed sign.
By \eqref{g:variation}, $\int b\,dt\le 2\sup b/|\lambda|$.
Hence $z=v-v_0$ is small and the factors
$e^{-\kappa z}, e^{-\beta_i z}$ in Lemma~\ref{g:tiny}
are bounded. The resulting box has small total gain
and small amplitudes.

\item \emph{Two clocks.}
Here $B=b$. In Proposition~\ref{g:twoclock} the slope
$k=B/R$ has fixed sign because $B>0$ and $R$ is a unit,
even if $B\to0$. The box on $B,p,Z$ places $|k|$ in
the chosen cone. Both $r_j+\beta_j k$ and
$r_j+\beta_j BF$ approach the same nonzero limit.
The first gives the required mixed rate, the second
gives \eqref{g:variation} for $M_j$. By \eqref{g:affine}
the change in $w-kt$ is bounded by a constant times
$\sum_j\sup |M_j|$.

\item \emph{Additive annulus.}
Here
$w=b^{-1}|H_0|e^{\ell g}$ and
$\gamma/w=\sigma R e^{-\ell g}/(\ell|H_0|)$ with $R$
from the pure-state correction. Both $1/w$ and
$\gamma/w$ tend to zero. By \eqref{g:high1},
$r_j\,dt/dw+\beta_j\,dv/dw$ extends continuously
in $b,p,P,M$ to the nonzero value $r_j\sigma$.
Estimate~\eqref{g:variation} in $w$ now bounds the
change in $t-\sigma(w+\gamma\log w)$ by a constant
times $\sum_j\sup |M_j|$.
\end{enumerate}

In the two-clock rule, the factors relating $S,Y$ to
$P,M$ are exponentials of fixed multiples of $z-g$.
In the additive annulus they are exponentials of fixed
linear combinations of $z$ and $g$. In both cases the
small change $z$ in the corrected state and the small
clock correction $g$ keep the factors and their reciprocals
bounded. We need no bound on the initial intercept.
Both additive models use the factor $(p_+/v_+)^\beta$ in
computing an upper-base amplitude of power $\beta$.
It is at most $e^{|\beta|}$. For a box the choice
between short and long uses the two endpoints of
the segment only after the region has been chosen.

The semialgebraic control boxes therefore suffice to
define all the regions. Take the interior of their
inverse images in each planar fibre. The endpoint
equations on these regions can then use the analytic
corrections without any additional subdivision.

\focus{Which choices are shared by the entire field?}
Store each needed coefficient from one-variable preparation in
a separate real argument depending on the field $a$ alone.
Profiles with zero rates in every coordinate and the
resonant constants can likewise be evaluated or stored.
Quantities that depend on the entry point,
including the intercepts used in the annuli, are
calculated from the entering point. The local formulas
extend to open domains of independent parameter and
endpoint variables by imposing all the required strict
tests, in evaluation order. We include both orientations
by interchanging endpoint variables. Neither the
geometric window nor the condition that a segment is
an actual trajectory is imposed in the analytic system.
Only the agreement of germs at physical pairs is needed.

The window for each $\mathcal U$ and its endpoint equations are
now fixed. Lemma~\ref{g:compact} selects finitely many of the
windows. For each field concatenate the corresponding parameter
tuples in the order of that finite list, filling in arbitrary
values for a chart with empty physical fibre. This gives one
finite tuple for all segments of the field.
\end{proof}

\source{Hilbert16/Interior/BridgeSupply}
\source{Hilbert16/Interior/BridgeFinal}

\subsection{Cutting and matching a closed orbit}\label{g:assembly}

The open regions in Proposition~\ref{g:interior} are
allowed to overlap. Their boundaries can contain points
where one of the scalar formulas is singular. To use the
formulas we first cut the orbit, then move the ends of
each interior piece slightly away from the cuts. Short
ordinary flows will bridge the resulting gaps.

\subsubsection{A bound on the number of cuts}

\begin{lemma}[Subdivision]\label{g:edges}
For every $a\in\mathcal A$ the square $D$ admits a subdivision
into open planar cells, embedded $C^1$ arcs parametrized by
open intervals, and points, with the following properties.
\begin{enumerate}
\item Every open cell lies in a passage region of
Proposition~\ref{g:interior}. The equations for that region
serve the cell in the sense of Definition~\ref{g:serves}.
\item Each arc consists entirely of zeros of $V_a$, is
everywhere tangent to $V_a$ with $V_a\ne0$, or is
everywhere transverse to $V_a$.
\item The total number of arcs and points is at most a
single integer $M$ depending only on the degree.
\end{enumerate}
\end{lemma}
\begin{proof}
Take the cell decomposition of Lemma~\ref{g:cells} for
the finite family of regions and their complement, with
the coefficient variables first. Every two-dimensional
fibre cell is open and cannot lie in the thin complement.
One-dimensional fibre cells are graphs $y=\xi(a,x)$
over intervals, or vertical intervals $x=\eta(a)$.
On a graph the determinant of the tangent $(1,\xi_x)$
with the field is $Q_a-\xi_x P_a$, evaluated on the
graph. The derivative $\xi_x$ is semialgebraic in
$(a,x)$ by the difference quotient criterion and
Lemma~\ref{g:cells}. On a vertical interval use $y$
as parameter and $(0,1)$ as tangent, giving
$-P_a(\eta(a),y)$. In either case the signs of the
determinant and of both field components are described
by semialgebraic sets in the field and interval parameters.
Decompose these sets with field parameters first.
The number of points and intervals in each fibre of
this further splitting is uniformly bounded. Collecting
these bounds over the first finite decomposition gives $M$.
The union of the points and arcs is relatively closed in
$D$, being the complement of a union of open cells.
\end{proof}

We recall two consequences of uniqueness for a smooth
autonomous field. Two distinct periodic orbit images
are disjoint. Each nonconstant periodic orbit has nonzero velocity
and, parametrized over one least period, is a simple
closed curve. Indeed, a return to a point gives a
period by uniqueness. The periods form a closed additive
subgroup of the line, discrete for a nonconstant solution.

The following is the transversal-crossing argument
of planar Poincaré--Bendixson theory. For the flow
and return-map setting see \cite{Lectures}.
\begin{lemma}[One crossing per transverse arc]\label{g:cross}
A periodic orbit meets each transverse arc of
Lemma~\ref{g:edges} at most once. The total number of
periodic orbits meeting the point pieces or the
nontransverse arcs is at most $M$.
\end{lemma}
\begin{proof}
Orient the periodic orbit $C$ by its field. The needed
consequence of the Jordan curve theorem is that successive
transverse crossings of $C$ from a single arc alternate
in direction. Here is a direct proof for these smooth orbits.
In complex coordinates the winding number
\[
                 I(p)=\frac{1}{2\pi i}\int_C\frac{dz}{z-p}
\]
is locally constant off $C$. Indeed it is continuous and
is the change of argument of $z-p$ around the curve
divided by $2\pi$. In a small rectangle about any point of
$C$ there is just one graph of $C$, by regularity, simplicity
and compactness. Relative to the orientation of $C$, write
$I_{\rm left}$ and $I_{\rm right}$ for the values of $I$
on the two sides of the graph. These values agree on the
respective sides in overlapping local rectangles along
$C$. Thus each is constant along the connected curve $C$.

To see that these two values differ, translate and rotate
a point of $C$ to zero with the tangent pointing right.
Write the local graph as $z=x+i f(x)$ with $f(0)=f'(0)=0$.
In $I(i\tau)-I(-i\tau)$ the integral away from that graph
tends to zero as $\tau\downarrow0$. On the graph the
integrand including its prefactor is
\[
      \frac{1}{\pi}\frac{\tau(1+i f'(x))}{(x+i f(x))^2+\tau^2}\,dx .
\]
Shrink the graph until $|f(x)|\le |x|/2$. The real part
of the denominator is at least $3x^2/4+\tau^2$. With
$x=\tau t$ the integrand is dominated by $C_1/(1+t^2)$
and converges to $1/(\pi(1+t^2))$ on the expanding interval.
Dominated convergence gives $I_{\rm left}-I_{\rm right}=1$.

Orient a transverse arc. The determinant of its tangent
with the field has constant strict sign on all of it.
As we travel along the arc, we therefore cross $C$ always
from the same side. Between two meetings there
would be consecutive ones, since the intersections on the
compact intervening parameter interval are closed and discrete.
Between consecutive meetings $I$ is constant, so the arc
must approach the second meeting from the side on which
it left the first. This contradicts the common direction.

Each point lies on at most one orbit. An arc of zeros meets
no nonconstant orbit. On a nonzero tangent arc a regular
parametrization has derivative a nonvanishing continuous
scalar multiple of the field. Integration of this scalar
gives a local reparametrization by flow time. Uniqueness
and connectedness put the entire arc on a single maximal
trajectory. It therefore meets at most one periodic orbit.
Summing over the point pieces and nontransverse arcs
gives the bound.
\end{proof}

Call a periodic orbit \emph{exceptional} if it meets a point
piece or a nontransverse arc. Every other periodic orbit
contained in $D$ has at most $M$ crossing points, all on
transverse arcs, and at least one. Otherwise by connectedness
it would stay in a single open cell, where its monotone
coordinate cannot return to its initial value. Deleting
the crossings from one turn leaves $k$ open runs in
individual cells, with $1\le k\le M$. A single run
can have the same crossing at both ends. Thus the
single bound $M$ on the number of arcs and points
controls both the number of exceptions and the number
of runs needed for any one remaining orbit.

\source{Hilbert16/Geometry}

\subsubsection{Uniformly short connectors}

\begin{lemma}[Ordinary connector]\label{g:connector}
For fields of degree at most $d$ there is one elementary
analytic formula for the endpoint of a positive-time
flow starting at any point of $D$. It uses the normalized
coefficient vector $b$ of the field and a normalized
time argument $0<\tau<h$, with $h>0$ depending only
on $d$. All connectors for the same field use the same $b$.
\end{lemma}
\begin{proof}
Let $a$ list the coefficients of the two polynomials on
the monomials of total degree at most $d$. Put
$N_a=1+\max_i|a_i|$, $b=a/N_a$. A connector follows
$V_b=V_a/N_a$ for time $\tau=N_a\Delta t$, where
$\Delta t$ is its duration for $V_a$. For coefficients
and initial points in the closed unit boxes the flow
of $V_b$ is analytic jointly with time on a neighbourhood
of the product with a time interval $[-h,h]$, $h>0$
depending only on $d$. For example, complexify the
polynomial system on slightly larger polydiscs of
coefficients and initial positions. On a still larger
position polydisc its value and first position derivative
are uniformly bounded. For a sufficiently small complex
time disc the integral operator of Picard iteration
preserves the closed ball of paths within the position
margin and is a contraction. Its analytic iterates
converge uniformly there and hence give a jointly
holomorphic solution on the smaller polydiscs.

Denote the resulting map by $\Phi(b,\tau,A)$, where
$A$ is the initial point. Use the two scalar equations
\begin{equation}\label{g:connectorrow}
 A' - \Phi(b,\tau,A)=0,\qquad 0<\tau<h .
\end{equation}
The normalized coefficients belong to the open unit
box and may be stored once in the field parameter.
The formula is analytic beyond the compact boxes in
use. The duration $\tau$ can be arbitrarily close to zero.
\end{proof}

Use elapsed $V_a$-time modulo the least period of the orbit.
Choose a small open interval about each crossing in this time
circle. Take intervals of length less than $h/N_a$ with
disjoint closures, small enough to leave a positive length
of every interior run. Their closures give the connectors.
The closed runs left after removing the open intervals are
contained in their respective open cells. This construction
does not require a lower bound on the distance between
crossings or on the velocity of the field.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.15cm,y=.93cm]
\draw[Stone,dashed] (-2.35,0) -- (2.35,0);
\draw[Jade,line width=1.5pt] (12:1.72) arc [start angle=12,end angle=168,radius=1.72];
\draw[Jade,line width=1.5pt] (192:1.72) arc [start angle=192,end angle=348,radius=1.72];
\draw[Ochre,line width=2.7pt] (-12:1.72) arc [start angle=-12,end angle=12,radius=1.72];
\draw[Ochre,line width=2.7pt] (168:1.72) arc [start angle=168,end angle=192,radius=1.72];
\foreach \ang in {12,168,192,348} {
 \fill[Ink] (\ang:1.72) circle [radius=1.65pt];
}
\fill[Stone] (0,0) circle [radius=1.5pt];
\draw[-{Stealth[length=2.3mm]},Jade,thick] (83:1.72) arc [start angle=83,end angle=97,radius=1.72];
\draw[-{Stealth[length=2.3mm]},Jade,thick] (263:1.72) arc [start angle=263,end angle=277,radius=1.72];
\node[text=Jade,above,font=\small] at (0,1.79) {Interior run};
\node[text=Ochre,right,font=\small] at (2.38,0) {Connector};
\node[above right,font=\small] at (12:1.72) {$A_1$};
\node[above left,font=\small] at (168:1.72) {$A_2$};
\node[below left,font=\small] at (192:1.72) {$A_3$};
\node[below right,font=\small] at (348:1.72) {$A_4$};
\end{tikzpicture}
\caption{Two cuts and four independent endpoint variables.
The two dashed pieces are separate arcs. The interior
equations are evaluated strictly away from the cuts.}
\end{figure}

\subsubsection{Cyclic words}

Make a label for each of the finitely many interior
endpoint equations, including the choice of orientation,
and one for the connector. A word is an alternating list
of $2k$ labels, $1\le k\le M$, first interior, then
connector, with a designated first position. If there
are $J$ interior labels, at most $\sum_{k=1}^M J^k$
words occur. Cyclic repetitions in the list need not
be removed.

For a word use independent planar variables
$A_i$, $1\le i\le 2k$, with the convention
$A_{2k+1}=A_1$, and normalized times $\tau_{2j}$ for
the connectors at positions $2j$, $1\le j\le k$.
Write $p$ for the tuple from Proposition~\ref{g:interior}
together with the normalized coefficients $b$ of
Lemma~\ref{g:connector}. Write $X$ for all the
endpoint and time variables. At position $i$, impose
the equation of its label on $(A_i,A_{i+1})$, using
$\tau_i$ in \eqref{g:connectorrow} when $i$ is even.
Each of the $k$ runs contributes one equation and each
connector contributes two. Thus there are $3k$ scalar
equations in $4k+k=5k$ variables $X$, before
any auxiliary variables for intermediate values.
Its domain is the intersection of the open domains
of the labels, imposed in evaluation order. Restrict
also $A_i\in D$. These are domains and equations
of Definition~\ref{g:syntax}.

Trimming one turn of any nonexceptional hyperbolic
orbit gives a solution of one of these systems. Call
it a representative. It need not be an isolated
solution. Moving the ends of its pieces a short
distance along the orbit produces more solutions.
We now prove that all nearby solutions have their
first endpoint on the same orbit. We must also
rule out joining two representatives by a path
of solutions on which the formulas cease to
describe actual passages.

\subsubsection{The derivative of the mismatch}

Fix a representative of a nonexceptional hyperbolic orbit
$C$ for a field $V_a$. Retain the specific passages along
one turn that gave this solution. Take analytic flow coordinates
$(l_i,s_i)$ near the represented position of $A_i$.
Here $s_i$ is a coordinate on a short section transverse
to $V_a$. A point with coordinates $(l_i,s_i)$ is obtained
from the section point $s_i$ by following $V_a$ for time $l_i$.
Set both coordinates to zero at the represented
position. Such coordinates follow from the analytic
flow and inverse function theorem at a nonzero field
value. The map along the selected piece from section
$i$ to section $i+1$ has the form
$s_{i+1}=H_i(s_i)$ for an analytic local
diffeomorphism fixing zero. Existence and analyticity
follow by continuing along the compact piece and
solving for the arrival time on a transverse section.
The inverse follows the piece backwards.

\begin{lemma}[Mismatch and rank]\label{g:rank}
At the representative the Jacobian of the matching
equations with respect to $X$ has rank $3k$. For $p$
fixed at the parameter tuple of $V_a$, every solution
sufficiently near the representative has $A_1\in C$.
\end{lemma}
\begin{proof}
For an interior equation, the germ is regular and
defines the passage between the two ends by
Lemma~\ref{g:localflow}. In the flow coordinates
its zero set is the hypersurface
\[
 s_{i+1}-H_i(s_i)=0.
\]
In fact the equation is an analytic unit
times this mismatch. Use the mismatch itself as
a coordinate in place of $s_{i+1}$. Since the
equation vanishes at mismatch zero, integrating
its derivative in this coordinate factors out the
mismatch. Nonvanishing of the original differential
implies that the remaining factor is a unit.
This includes a rule applied in the reverse direction.

For a connector at position $i$, let $A^*=\Phi(b,\tau_i,A_i)$
be the exact endpoint and put $G=(l_{i+1},s_{i+1})$.
Then
\[
 G(A_{i+1})-G(A^*)=
 \left(\int_0^1 DG\bigl(A^*+u(A_{i+1}-A^*)\bigr)\,du\right)
 (A_{i+1}-A^*).
\]
At the representative the matrix is $DG(A^*)$, which is
invertible. It therefore gives an invertible analytic
change of the two rows in \eqref{g:connectorrow} nearby.
The transverse row reads $s_{i+1}-H_i(s_i)=0$.
The longitudinal row has derivative $-1/N_a$ in $\tau_i$,
since a duration $\tau_i$ advances the $V_a$-time by
$\tau_i/N_a$. No other connector time occurs in this row.
The $k$ longitudinal equations can thus be solved independently.

There remain the $2k$ scalar mismatch equations,
independent of the longitudinal coordinates. Their
linearization in the transverse variables has kernel
given by
\[
 \Delta s_{i+1}=H_i'(0)\Delta s_i
 \quad(1\le i\le 2k),\qquad
 \Delta s_{2k+1}=\Delta s_1 .
\]
The product of the derivatives is the return
multiplier, since the chosen pieces follow one
turn of the orbit. By hyperbolicity the product
differs from one. Hence the kernel is zero. This
square block and the time block give full row
rank. The nonlinear mismatch equations have only
the solution $s_1=\cdots=s_{2k}=0$ nearby by
the inverse function theorem. In particular
$A_1$ lies on $C$. Introducing auxiliary graph
equations as in Definition~\ref{g:syntax} increases the rank
and the row count by the same amount, by triangular
elimination. The assertion about $A_1$ is unchanged.
\end{proof}

\source{Hilbert16/Assembly/Mismatch}
\source{Hilbert16/Rank}

\subsubsection{Separation on a whole regular component}

\begin{lemma}[Analytic propagation]\label{g:propagate}
Let $S$ be a connected real analytic manifold and
$e:S\to\mathbb R^2$ an analytic map. If $C$ is a
closed embedded real analytic curve and a nonempty
open part of $S$ maps into $C$, then $e(S)\subset C$.
\end{lemma}
\begin{proof}
Let $S_0\subseteq S$ consist of the points with a
neighbourhood mapped by $e$ into $C$. This set is open
and nonempty. For $x\in\overline{S_0}$ we have
$e(x)\in C$ because $C$ is closed. On a neighbourhood
$U$ of $e(x)$ take an analytic submersion $f$ with
$C\cap U=\{f=0\}$. Choose a connected coordinate
neighbourhood $W$ of $x$ in $e^{-1}(U)$. Then
$f\circ e$ vanishes on the nonempty open set $W\cap S_0$.
By the real analytic identity theorem it vanishes on $W$,
giving $x\in S_0$. Thus $S_0$ is closed and equals $S$.
\end{proof}

\begin{proof}[Conclusion of Theorem~\ref{g:family}]
\leavevmode\phantomsection\label{pr:g:family}%
For each word and fixed parameter tuple $p$, the set
of solutions where the Jacobian in $X$ has full row rank
is a real analytic manifold by the implicit function
theorem. Use its connected component containing the
representative as $S$ and the projection $X\mapsto A_1$
as $e$. A nonconstant periodic orbit is compact and
embedded, and it is analytic by the analytic differential
equation and nonvanishing velocity. The hypothesis on
an open part of $S$ follows from Lemma~\ref{g:rank}.
Thus $A_1$ stays on $C$ all over the component.
At another representative it lies on the corresponding
orbit as well, so that orbit must equal $C$.
This argument also applies to each connected component
on which a specified maximal minor is nonzero.
Trimming gives coverage, the construction of the words
gives the shared parameter tuple, and Lemma~\ref{g:cross}
bounds the exceptions. If $P_a\equiv0$, use arbitrary
parameter values, since there are no periodic orbits to represent.
\end{proof}

In particular, if the derived systems have the finiteness
property of Theorem~\ref{c:count}, the number of hyperbolic
orbits in $D$ for any one field is at most $M$ plus the sum
of the component bounds over all words and their maximal
minors in $X$. A cycle
counted in several charts only enlarges this sum.
The remaining task is finiteness for the allowed
equations, including their derivatives, when the
parameters are released as extra variables.

\source{Hilbert16/Separation}
\source{Hilbert16/Assembly}
\source{Hilbert16/Matching}

\subsubsection{Two marked points on a hyperbolic cycle}

Here is a small matching system with the freedom present
in a much longer one. Mark two points on a hyperbolic
cycle. Let $s_1,s_2$ measure displacement across the cycle
at the two marks and $l_1,l_2$ measure motion along it.
Write $H_1,H_2$ for the two maps from section to section.
After solving for any connector times, the equations are
\[
         s_2-H_1(s_1)=0,\qquad s_1-H_2(s_2)=0.
\]
At the cycle the determinant in the ordered variables
$(s_2,s_1)$ is $1-H_1'(0)H_2'(0)$. This is one minus the
multiplier. Thus locally $s_1=s_2=0$ are the only transverse
solutions. But the solution set in all four variables
contains a whole open rectangle in $(l_1,l_2)$. Sliding
either mark along the orbit produces yet another representative.
There may be no isolated representative at all.

This is why applying a theorem about isolated zeros
directly to the matching equations would miss the cycles.
We count \emph{components} of their regular fibres.
The result about isolated zeros enters only after the
construction of Section~\ref{c:chapter} has formed
additional equations in total spaces. The two uses of
geometry are different. Rank gives local uniqueness in the
transverse directions. Analytic propagation guarantees
that one component cannot count for two different cycles,
even far outside the neighbourhood where the marks were chosen.

\section{Following a sequence of zeros to infinity}\label{j:flags}
If the finiteness hypothesis of Theorem~\ref{c:count}
fails, one fixed system has a sequence of distinct
isolated zeros. Following \cite[\S11.3]{OpenAI}, we
introduce unknowns for the arguments of the endpoint
maps and equations that set them equal to their
prescribed values.

Suppose the analytic arguments stay bounded even as
some other unknowns escape. We put the latter in a
bounded coordinate chart and prove the local finiteness
result for analytic sign conditions that rules out
this case. See \cite{BM} for the classical theory.
When analytic arguments escape we need to compare
their rates of growth. The strategy of ordering scales
comes from \cite[\S2]{OpenAI}. The flag, its saturation
and the insertion of a new width below follow \cite{LeanH}.
\begin{symbols}{Coordinates for a fixed system}
$u,\ L_{\rm in}u$ & Enlarged unknown tuple and the inputs used by its analytic functions.\\
$Z_1\gg\cdots\gg Z_q$ & Divergent positive quantities, the largest first.\\
$x,\ Y$ & The independent divergent and convergent coordinates.\\
\end{symbols}
\subsection{Reduction to an escaping sequence}\label{b:chapter}

We are now in a position to put the vector fields to one side. There
will be no equation of motion in the reduction of this section.
It starts from a finite list of formulas of Definition~\ref{g:syntax}.
Its output is a \emph{single} real analytic function, evaluated near
a sequence of isolated zeros. Almost all of the rest of the article
is a proof that such a sequence cannot exist.

\subsubsection{Writing the intermediate quantities as unknowns}

Use the independent-argument form of Definition~\ref{t:atom}.
Here is the substitution that recovers the endpoint. For a damped or two-clock
endpoint supply both ratios of $L$ and $W$. For an additive
endpoint supply both ratios of $L=p_+-q$ and $q$ and the
two logarithms $\log L,\log q$. All these quantities exist on
the physical open domain. The resulting functions of independent
arguments, with the open tests of Section~\ref{t:guards}, will
be called \emph{atoms}. Since the added arguments do not affect
the value, substitution of their exact expressions agrees with
the original endpoint on its whole open domain, hence preserves
every derivative there. If tests on extra arguments were already
present we keep those tests too. The substituted ratios or logs
can diverge at a finite boundary of the physical domain.
Include as atoms also the restricted analytic functions used
in the formula and the exponential on the whole line. Every
atom extends analytically near each finite point of the closure
of its domain. For an endpoint with added slots use the extension
in Proposition~\ref{t:domains} after projecting away those slots.

A \emph{jet value} here is just one component of a derivative of
some finite order, including order zero. The variables in the
derivative are the argument slots of the atom itself. Flattening
a formula means writing down its evaluation as a list, and
introducing variables for entries of the list.

\begin{lemma}[Flattening]\label{b:flat}
Fix a system of allowed formulas and any one of its derived systems.
There are finitely many additional real variables and an open set
in the enlarged space on which the new equations are polynomials
in the coordinates and in finitely many jet values of atoms.
Each list of arguments of an atom is a linear selection of the
enlarged coordinates. The new zero set projects homeomorphically
onto the old one. In particular, distinct isolated zeros lift to
distinct isolated zeros.
\end{lemma}
\begin{proof}
Rewrite the formulas, their margins and all the derived equations
as expressions using arithmetic, division, logarithms, and jet values
of atoms at expressions. The chain rule proves this assertion by
induction. A partial differentiation of a jet call differentiates the
jet in each independent slot in turn and multiplies by the derivative
of the expression in that slot. A derivative of a logarithm uses
the reciprocal of its positive argument. A linear pullback changes
the input expressions and the directions in this rule.

Now work in evaluation order. Give each intermediate result its own
real variable, even a constant if it is to be an atom input. Put in
the corresponding defining equation. Replace $w=u/v$ by
$wv=u$, keeping $v\ne0$. Replace $w=\log u$ by $e^w=u$, keeping
$u>0$. Keep the open tests of the original domain and the
requirements that all the calls lie in the open atom domains.
All these tests hold on the graph over the original domain. They
give an open set in the enlarged space, since strict inequalities
are open and each test can be made after the preceding tests.
Add the equations setting the final outputs to zero.
At a solution the defining equations recover the entries of the
list uniquely, including the logarithms. Conversely, evaluation
on the original domain gives a continuous inverse to projection.
\end{proof}

\begin{example}
Consider $\log F(1/s)=w$, with $s>0$ and $F(1/s)>0$.
Writing $v=1/s$ and $u=F(v)$ gives
\[
                 vs=1,\qquad u=F(v),\qquad e^w=u .
\]
If a further equation uses $\partial_s\log F(1/s)$, its value is
$-v^2F'(v)/u$. It too can be recorded by a polynomial equation.
Thus a limit $s\to0$ is visible as escape of $v$. A limit
$F(v)\to0$ is visible as escape of $w$.
\end{example}

\subsubsection{Which variables must escape?}

Stack the argument lists of the finitely many atom calls in one
linear map $L_{\mathrm{in}}$. Its values are the \emph{effective inputs}.
These include the inputs of exponentials used to record logarithms.
The remaining coordinates can enter the flattened equations in a
polynomial way. They need not be bounded.

This is the local sign decomposition of semianalytic
geometry \cite{Loj,BM}. Its analytic ingredient is a
special case of Weierstrass preparation. We include
the argument so that the exact compactness requirement
will be apparent.
\begin{lemma}[Local finiteness of signs]\label{b:local}
For any finite list of real analytic germs at a point of
$\R^n$, there are arbitrarily small open neighbourhoods
of the point partitioned into finitely many connected
sets on which every germ has constant sign, allowing
sign zero. In particular the common zero set has only
finitely many isolated points in such a neighbourhood.
\end{lemma}
\begin{proof}
Induct on $n$, the case $n=0$ being immediate. Translate
the point to zero and omit identically zero germs. For
each remaining germ $f$, take the first nonzero homogeneous
part of its Taylor series. Their product is a nonzero
polynomial, so some nonzero vector is a common direction
of nonvanishing. Make a linear change of coordinates
$(x,t)$ with $x\in\R^{n-1}$, taking this vector as the
direction of the $t$-axis.

Extend the convergent series to a complex neighbourhood.
Take $r>0$ as small as desired such that each $f(0,t)$
has no zero in $0<|t|\le r$. For all complex $x$ near
zero there is still no zero on $|t|=r$. The number of
zeros inside that circle, counting multiplicities, is
the order $d_f$ of $f(0,t)$ at zero. Indeed for $k\ge0$
the integral
\[
  p_k(x)=\frac1{2\pi i}\int_{|t|=r}
            t^k\,\frac{\partial_t f(x,t)}{f(x,t)}\,dt
\]
is holomorphic in $x$ and, by residues, sums the $k$th
powers of these zeros with multiplicity. For $k=0$
it is integer valued and therefore constant. The
monic polynomial with precisely those zeros has
holomorphic coefficients. Explicitly, for
$P_f(x,t)=\sum_{j=0}^{d_f}a_j(x)t^{d_f-j}$ Newton's
identities give $a_0=1$ and
$j a_j=-\sum_{k=1}^j p_k a_{j-k}$. For real $x$ the
zeros are invariant under conjugation, so the coefficients
are real. This includes $P_f=1$ when $d_f=0$.

The polynomial tests of Lemma~\ref{g:roots} for these
lists of coefficients are thus analytic functions of
$x$. Apply induction to them in a small neighbourhood
of the base point. Over each connected piece the
ordered real roots of the union give finitely many
continuous graphs in $-r<t<r$. The list of functions
vanishing on each graph is fixed. Take these graphs
and the open intervals between consecutive graphs,
including the two constant boundaries $-r,r$ as
interval endpoints. Each graph is connected. Each
region of intervals is homeomorphic to the product
of the base piece with $(0,1)$ by affine interpolation
in $t$. On each of the resulting connected pieces
every $f$ either vanishes throughout or has no zero,
hence has constant sign. This partitions the product
of the base neighbourhood with $(-r,r)$. Every
isolated common zero must form a piece by itself.
\end{proof}

\begin{lemma}[Finite inputs]\label{b:finite}
If there are infinitely many distinct isolated solutions, there is
a sequence of such solutions $u_i$ with $\|L_{\mathrm{in}}u_i\|\to\infty$.
\end{lemma}
\begin{proof}
In fact only finitely many of the isolated solutions can have
$\|L_{\mathrm{in}}u\|\le B$, for each finite $B$. Otherwise pass to a
sequence of distinct ones with $L_{\mathrm{in}}u_i\to w$. Use linear
coordinates $(y,k)$ with $y=L_{\mathrm{in}}u\in\operatorname{im}L_{\mathrm{in}}$
and $k\in\R^{\dim\ker L_{\mathrm{in}}}$, choosing a linear right inverse
on the image. Extend the finitely many jets analytically
near $w$. Each equation now has the form $F(y,k)=0$,
polynomial in $k$ with coefficients analytic near $w$.
Each late solution is still isolated for these equations
alone, since they agree with the original equations in an
open neighbourhood of that solution.

Write $k^{(i)}$ for the kernel coordinates of $u_i$.
If they have a bounded subsequence, take a convergent
one and apply Lemma~\ref{b:local} at the joint limit.
Otherwise $\|k^{(i)}\|\to\infty$. Pass to a subsequence
on which the same coordinate, say $k_1$, has largest
modulus. Put $s=1/k_1$ and $z_j=k_j/k_1$ for $j>1$.
Now $s^{(i)}\to0$ and $z^{(i)}$ is bounded, so pass again to
a subsequence with $z^{(i)}\to z_*$. For an equation of
degree at most $d$ in $k$, use the equation
\[
                   s^d F\bigl(y,(1,z)/s\bigr)=0 .
\]
Its left side extends analytically near $(w,0,z_*)$
because all powers of $s$ after expansion are
nonnegative. For $s\ne0$ the coordinate change is
invertible and the multiplier is nonzero. Thus the
late solutions remain distinct and isolated even
for the extended system. Lemma~\ref{b:local} at
$(w,0,z_*)$ gives a contradiction in this case too.
\end{proof}

The polynomial dependence on the kernel coordinates
is what makes this change of variables possible.
Every analytic extension of an atom used in the proof
is taken at a finite input.

\subsubsection{The single equation}

Take the sum of the squares of the flattened equations. Its real
zero set is exactly the common zero set, with the same isolated
points. Each $u_i$ satisfies the strict domain inequalities.
By continuity they hold on an open ball about $u_i$.
The radii may tend to zero, but on each such ball the
inequalities remove no zero of the sum. Suppose this
sum agrees, in possibly different open neighbourhoods of each
late $u_i$, with a function in new coordinates obtained by a
local analytic diffeomorphism. Then the new function has isolated
zeros at the transformed points. We need agreement on both sides
of each point, but no lower bound on the size of these particular
neighbourhoods.

\begin{proposition}[The task left by counting]\label{b:task}
Fix a system of Definition~\ref{g:syntax}. For each of its
derived systems consider the equations of Lemma~\ref{b:flat}
in the full enlarged space, with parameters free. Suppose that
every escaping sequence of isolated solutions $u_i$ as in
Lemma~\ref{b:finite} admits, on a subsequence, local analytic
coordinates and a real algebra of functions in those coordinates
with the following properties.
\begin{enumerate}
\item For each coordinate of $u$ and each jet call in the flattened
list, one member of the algebra agrees with that function in
the new coordinates near every late selected point.
\item For each member of the algebra, only finitely many of
the selected points are isolated zeros of that member.
\end{enumerate}
Then the given system has hereditary finiteness.
\end{proposition}
\begin{proof}
If any derived system had infinitely many isolated zeros,
Lemmas~\ref{b:flat} and~\ref{b:finite} would supply such a
sequence. By the first condition and polynomial arithmetic,
one member of the algebra represents the sum of squares near
every late point of the subsequence. Local invertibility of the
coordinate change makes each such point an isolated zero of
that member, contradicting the second condition.
\end{proof}

Here is how we shall meet the conditions. The coordinate change
is made by linear operations and taking logarithms of selected
large coordinates. The elimination theorem will supply the
second property for any algebra with specified closure and
leading-term properties. We formulate those properties
on graphs of implicit functions in Section~\ref{j:elim}.
The sum of squares above lets us apply the scalar
theorem directly.
Complex analysis will produce the algebra. Finally we shall check the first property for
the endpoint functions themselves. These steps use the fixed
sequence only after the systems and their domains have been fixed.

\source{Hilbert16/Insertion/JetTest/Absolute}
\source{Hilbert16/Interior/BridgeElimination.lean}
\source{Hilbert16/Interior/BridgeSupply.lean}

\subsection{Coordinates at infinity}\label{s:chapter}

Three numbers may all tend to infinity at nearly the same rate.
Subtracting multiples of one from the others can reveal a second
rate. Taking a logarithm may reveal a third relation, this time
multiplicative. We need coordinates in which these relations are
identities on a neighbourhood of the points. Merely finding
asymptotic equivalents on a sequence would discard information
needed for differentiation.

\focus{Example.} Consider two lengths $L_i=i^2$ and
$W_i=2i^2+i$. Their ratio tends to $2$. If we set
$W=2L$ in a passage formula, we lose even the order of
$e^{2L-W}$, which actually tends to zero. Instead take
the coordinates $B=L$ and $C=W-2L$. The identity
$W=2B+C$ persists at every nearby point and the exponential
is $e^{-C}$. Along the sequence $C=\sqrt B$. We must
\emph{keep} the freedom to vary $C$ with $B$ held fixed.
In logarithmic coordinates set $x=\log C$,
$Y=\log B-2\log C$. The inverse is
\[
       C=e^x,\qquad B=e^{2x+Y}.
\]
Now $x_i=\log i$ diverges and $Y_i=0$. A derivative
transverse to the sampled parabola is still available
because $Y$ is an ordinary variable. This example explains
both kinds of change of coordinates in the construction.
\begin{localfigure}
\begin{tikzpicture}[font=\small,>=Stealth]
 \begin{scope}[x=.12cm,y=.43cm]
  \draw[->] (0,0)--(31,0) node[right] {$B$};
  \draw[->] (0,0)--(0,6) node[above] {$C$};
  \draw[domain=.3:5.4,smooth,Jade,thick] plot ({\x*\x},{\x});
  \foreach \i in {1,2,3,4,5}
     \fill[Jade] ({\i*\i},\i) circle[radius=1.7pt];
  \node[below] at (16,0) {$16$};
  \node[left] at (0,4) {$4$};
  \draw[Stone,densely dotted] (16,0)--(16,4)--(0,4);
 \end{scope}
 \draw[->,Ochre,thick] (4.25,1.2)--(5.8,1.2);
 \begin{scope}[shift={(7,1cm)},x=2.6cm,y=1cm]
   \draw[->] (-.18,0)--(1.86,0) node[right] {$x$};
   \draw[->] (0,-1.1)--(0,1.6) node[above] {$Y$};
   \foreach \i in {1,2,3,4,5}
     \fill[Jade] ({ln(\i)},0) circle[radius=1.7pt];
   \draw[<->,Ochre] ({ln(4)},.13)--({ln(4)},.88);
   \node[below] at ({ln(4)},-.06) {$\log 4$};
 \end{scope}
\end{tikzpicture}
\caption{Five samples before and after taking logarithms.
Moving vertically in the second diagram changes $L$
while fixing $W-2L$. The samples alone would never test
this direction.}\label{fig:flag}
\end{localfigure}

Orders of growth and logarithmic-exponential series
have a long history \cite{Hardy,HardyField,LEseries,Ecalle}.
Here linear comparison, subtraction and logarithm
give a finite list adapted to one subsequence. We prove
termination below.

\subsubsection{First put the linear scales in order}

We write $A\ll B$ to mean $A=o(B)$ along the sequence, with $B$
eventually positive. In this section $Z_1,\ldots,Z_q$ are in
\emph{decreasing} order of size.
\begin{definition}[Flag]\label{s:flag}
A flag consists of independent real inputs $(x,Y)$, a sequence of
input points $(x_i,Y_i)$ with $Y_i$ convergent, and nodes satisfying
\[
                Z_1\gg Z_2\gg\cdots\gg Z_q\gg1
\]
at these points. Each node is eventually positive. Some nodes, called
free, are exactly the individual coordinates of $x$, used once each.
The other nodes, called dependent, have identities
\begin{equation}\label{s:exp}
        Z_j=\exp\left(\sum_{k>j}a_{jk}Z_k+h_j(Y)\right),
\end{equation}
where $h_j$ is affine. The ordinary coordinates $Y$ are independent
of the free ones. The data without the choice of the values of the
ordinary coordinates form a \emph{real layout}. Its free
anchors are the selected values of $x$. Section~\ref{j:elim}
uses real layouts with additional projection properties.
Lemma~\ref{a:fromflag} explains how a saturated flag gives an
ordered layout on a filter in Section~\ref{j:curves}.
\end{definition}
The last node must be free. For a dependent node the first
nonzero entry of its row in \eqref{s:exp} exists and is positive,
by the ordering. Its index will be called the \emph{leader of
the logarithm}.

To insert a scalar quantity $T$ with selected values $T_i$,
start with remainder $T$. Visit the old nodes $Z_k$ from
largest to smallest. At each step divide the current
remainder by $Z_k$ at the selected points. Pass to a subsequence
on which this ratio has a limit in the extended real line. If
the limit is infinite, stop. If it is finite, subtract that
multiple of the node and proceed. At the end, if necessary,
pass again to a subsequence to get a finite or infinite limit
for the remainder. Change sign in the divergent case if needed.
Thus
\begin{equation}\label{s:new}
                T=\sum a_k Z_k+\sigma R,\qquad \sigma=\pm1,
\end{equation}
where $R$ is a new ordinary coordinate or a new free node
strictly separated in size from every old node. This display
defines $R$ as a \emph{function}. Even when $R_i=0$ for every
$i$, keep the coordinate $R$. If $T$ is a new independent
variable, \eqref{s:new} changes it by an invertible affine map
at fixed old inputs.

Taking the coordinates of the escaping points $u_i$ in
Lemma~\ref{b:finite} one by one gives an invertible linear
change to a flag with only free nodes. At least one node occurs.
We want \emph{every} linear selection of $u$ to involve only
dependent nodes and ordinary coordinates. Convert each of the
initial free nodes $X$ once by applying \eqref{s:new} to
$T=\log X$. The subtracted terms involve only smaller nodes
because $\log X=o(X)$. By the triangular identities
\eqref{s:exp}, those nodes are independent of $X$. At fixed
other inputs the change from $X$ to $R$ thus has derivative
$\sigma/X$. Its inverse replaces $X$ by
$\exp(\sum a_k Z_k+\sigma R)$. Keep $X$ as a dependent
node with this formula. In particular any larger node
already defined using $X$ keeps its exact value under the
change. The divergent remainder, if there is one, is
$O(\log X)$, since the first nonzero subtraction is
asymptotic to $\log X$ and subsequent ones are smaller.
If all subtracted coefficients vanish, the divergent
remainder is $\log X$ itself.
Consequently $R$, if free, is smaller than $X$ and the
identities remain triangular. Each conversion is a local
analytic diffeomorphism wherever $X>0$. The dimension of
the independent coordinate space has not changed.

\begin{example}
Suppose $u_i=(e^{2i}+i,e^i)$. The first two nodes are the two
coordinates with $u_1\gg u_2$. Convert $u_2$ first. Its new free
slot is $x=\log u_2$. Converting $u_1$ gives
$Y=\log u_1-2x\to0$. The exact formula is
\[
                       (u_1,u_2)=(e^{2x+Y},e^x).
\]
At the $i$th point the difference
$u_1-u_2^2=e^{2x}(e^Y-1)$ equals $i$, although
$e^Y-1$ tends to zero. Replacing $Y$ by its limit
would give zero at every point. Keeping $Y$
independent records both the actual difference
and its exact zero set $Y=0$.
\end{example}

\subsubsection{Why some free nodes need another logarithm}

For two positive divergent sequences write $A\preceq B$ if
$A\le\exp^{\circ h}(B)$ eventually for some nonnegative integer
$h$. Mutual comparison is an equivalence relation. Call its
classes \emph{height blocks}. Nodes in one block are consecutive.
Two nodes widely separated in size may belong to the same block.
For example $e^{e^{t}}$ and $\log t$ do, as $t\to\infty$.

For the moment we can take limits in a nonprincipal ultrafilter
on the indices. Equivalently, make consistent choices in every
comparison, treating a set of indices in that filter as eventual.
This convention gives every ratio an extended limit and decides
each comparison involving any finite tower of exponentials. We
return to an ordinary subsequence below. The convenience here is
that the proof of termination need not anticipate how many
comparisons it will make.

\begin{definition}[Saturation]\label{s:sat}
A flag is saturated if in each height block
\[
       \log X=o(\log D)
       \quad\text{for every free }X\text{ and dependent }D .
\]
We require also that across distinct blocks the faster nodes
eventually exceed every fixed exponential iterate of the
slower ones.
\end{definition}

The second condition matters on an ordinary sequence.
Failure of an eventual upper bound for the faster node
by a given iterate only gives infinitely many violations
of that bound. Saturation requires the strict reverse
inequality on a tail for \emph{each} fixed iterate.
This keeps distinct blocks separate on every subsequence.

A block containing dependent nodes must also contain a free one.
In fact the leader of $\log D$ belongs to the block of $D$, by
\eqref{s:exp}, and repeating this step reaches a free node.
In a saturated block the dependent nodes all precede the free
ones. This reserve of free variables at the slow end of a block
will allow us to draw complex curves through the chosen points.

\begin{lemma}[Finite saturation]\label{s:finite}
Any flag of Definition~\ref{s:flag} can be made saturated by finitely
many more conversions, followed by passage to a subsequence.
A free node $X$ need never be converted if for each current
dependent node $D$ either $\log X=o(\log D)$ or $X$ eventually
exceeds every fixed exponential iterate of $D$.
\end{lemma}
\begin{proof}
Freeze the finite set $\mathcal D$ of dependent nodes at the start
of the lemma. For arbitrary positive divergent sequences $D,X$,
using the ultrafilter convention, say that $D$ requires $X$ when
\[
              X\preceq D,\qquad \log D=O(\log X).
\]
This relation is transitive by composing the tower bounds and
multiplying the constants in the logarithmic bounds.
It implies mutual height comparison,
since $D\le X^C\le e^X$ eventually. For a free $X$ in the
block of $D$, failure of the saturation condition is equivalent
to being required, by the existence of a ratio limit. Either
of the two conditions in the last sentence of the lemma
excludes this requirement even on passing to the ultrafilter.

Convert only free nodes required by a member of $\mathcal D$.
Every dependent node created this way is itself required by
a member of $\mathcal D$. Consequently, by transitivity, no
other free node can create an obstruction. A conversion replaces
one free slot by at most one free slot. Follow that chain as
long as a conversion is required. If the chain were infinite,
its successive divergent nodes $X_n$ would satisfy
$X_{n+1}\le C_n\log X_n$ eventually. Hence
\[
                         X_{n+2}\le\log X_n
\]
eventually for each fixed $n$. Infinitely many of the $X_n$
would be required by the same $D\in\mathcal D$. Starting at
one such $n$, take $h$ with $X_n\le\exp^{\circ h}(D)$.
After $2h+2$ more steps the node is at most $\log D$.
All subsequent nodes are still smaller. Their logarithms
are $o(\log D)$, contrary to the requirement. There are
only finitely many chains to start.

To remove the ultrafilter convention, enumerate all the limit
tests used in the resulting finite construction and the countably
many tower comparisons between the final nodes. For limits use
tolerances $1/k$, or thresholds $k$ for divergence. Each finite
intersection of tests valid in the filter contains arbitrarily
large indices. Choose successively increasing indices passing
the first $k$ tests. This ordinary subsequence has the claimed
properties, and so does every further subsequence.
\end{proof}

\begin{theorem}[Initial coordinates]\label{s:initial}
Near a subsequence of any sequence escaping every bounded set
there is a saturated flag with at least one free node. The map
from its independent inputs to the original coordinates is a
local analytic diffeomorphism at every late point. Each old
coordinate is a linear combination of \emph{dependent} nodes
and ordinary coordinates.
\end{theorem}
\begin{proof}
Use the first linear reduction, convert all its nodes, and
apply Lemma~\ref{s:finite}. All the original linear identities
survive every conversion.
\end{proof}

The coordinate change preserves isolation locally even when
the ordinary limit lies on the boundary of a domain test.
The theorem gives no fixed radius on which the original
tests still hold. For Proposition~\ref{b:task} we shall
represent the equations near each selected point by
analytic functions available on balls of fixed radius.
That extension is a property of the algebra constructed
later in Theorem~\ref{a:protocol} and used in
Theorem~\ref{f:finite}.

\subsubsection{Stability and one more small variable}

For a fixed coefficient vector $a$, the sign of a divergent
linear combination $a\cdot Z$ is the sign of its first nonzero
coefficient. This simple rule must hold near the chosen points
as well. A small change of an input can change an iterated
exponential by an enormous factor. The following lemma is the
reason this does not spoil the rule.

\begin{lemma}[Stability]\label{s:stable}
In a saturated flag all the order and saturation properties
continue to hold if the free inputs change by $o(1)$ and the
ordinary inputs range in a fixed compact subset of their
domain. The height blocks and the leaders of the logarithms
stay the same. For the affine backgrounds in \eqref{s:exp}
the domain is the whole ordinary space, so this allows
every bounded sequence of ordinary inputs.
\end{lemma}
\begin{proof}
Among free nodes, all ratios and logarithmic separations used
here survive the change. A fixed tower comparison survives with
one or two extra exponentials in the upper bound. A separation
by every finite tower therefore survives as well.

Work from slower to faster blocks, and within a block from
slower to faster nodes. We maintain that every node processed
is comparable in height with a free node of its block. This
holds for free nodes. Once the smaller nodes are ordered,
$\log D$ is asymptotic to a positive multiple of its leader,
which is a smaller node of the same block. This proves the
height assertion for $D$, including separation from all slower
blocks. At the slowest dependent node $D_*$ of the block the
leader is free. Thus $\log X=o(\log D_*)$ persists for every
free $X$ of the block. For successive dependent nodes $D,D'$
of the block with $D$ faster, compare $\log D-\log D'$.
The first nonzero coefficient in the difference of their rows
is positive since $D/D'\to\infty$ originally. Such a coefficient
must exist because the ordinary backgrounds are bounded.
It involves only smaller nodes, already ordered, so the
difference still tends to $+\infty$. This orders $D$ and
preserves the logarithmic separation from the free nodes.
The induction proves the lemma.
\end{proof}

\begin{lemma}[Inserting a width]\label{s:width}
Let $r_i>0$ tend to zero along the selected inputs
$(x_i,Y_i)$ of a saturated flag. On a subsequence there is
a saturated flag with one additional independent slot
and a linear form $\ell$ in its nodes and ordinary slots.
\begin{enumerate}
\item In the enlarged layout the extra coordinate lies
in exactly one of the two spaces of inputs, free or
ordinary. Project that space onto the original one by
deleting the extra coordinate. On the other space
take the identity. The product of these two maps
$P$ sends the new samples exactly to $(x_i,Y_i)$. All
old nodes occur in the same order, with their marks
unchanged. Each included node equals the old node composed
with $P$ as a function. The dependent rows extend by zeros
and their backgrounds use only old ordinary slots.
\item At each new sample $\ell=-\log r_i$. The absolute
derivative of $\ell$ in the new slot is at least $1$
on a tail. This derivative bound still holds on a tail
after any $o(1)$ change of the enlarged free anchors
when the enlarged ordinary inputs range in a fixed
compact subset of their domain. As in Lemma~\ref{s:stable},
this covers every bounded sequence in the ambient
ordinary space of the flag.
\end{enumerate}
\end{lemma}
\begin{proof}
Give $T_i=-\log r_i$ its own independent slot and apply
\eqref{s:new}. Apply Lemma~\ref{s:finite} to obtain a
saturated flag by finitely many conversions and passage to
a subsequence. We check which slots can change.
Before the conversions the dependent nodes are exactly
the old ones. For any old pair $X,D$ as in Lemma~\ref{s:finite},
the first condition holds in a common block by saturation
and also if $D$ belongs to a faster block, since then
$D>e^X$ eventually. If $X$ belongs to a faster block,
the second condition holds. Thus no old free node needs to become dependent.

Only the chain starting with the new
remainder can be converted. In converting a member of this
chain, all earlier members are larger, so the subtracted
nodes come entirely from the old flag. At fixed old inputs
the derivative in the final slot of the original $T$ is thus,
up to sign, the product of the converted nodes of the chain.
The empty product is $1$. Each factor tends to infinity.
The product formula is a function identity. By
Lemma~\ref{s:stable} the same lower bound on the
absolute derivative holds if we change the enlarged
free inputs by $o(1)$ and keep the ordinary inputs
in the specified compact set.
Formula \eqref{s:new} for the original $T$ continues to
hold exactly and gives the desired $\ell$.

The last remainder gives the one extra independent slot.
Every old node keeps its order, mark and original formula.
Thus the projections in item~1 recover the old samples, and
each old dependent row has zero coefficients at the new nodes.
\end{proof}

Lemma~\ref{a:fromflag} turns the two flags into layouts
by reversing the order in both lists. By item~1 the
inclusion is then a \emph{faithful rate map} in
Definition~\ref{a:rate}. A width insertion has additional
properties. It keeps old free nodes free and the old
samples are exact projections of the new ones. Neither
property is required of a general faithful map.
The same insertion properties hold after finitely
many insertions, with the separate coordinate projections
composed. Stability applies at each stage. Together the last
two lemmas establish all the layout properties in
Definition~\ref{e:layout}.

\begin{example}
Add the width $r_i=e^{-i^2}$ to the earlier example with $x_i=i$.
Its logarithm in absolute value lies between $e^x$ and $x$.
It can be a new free node since $2\log i=o(i)$.
By contrast, $-\log r_i=e^{3i}$ must be converted. Its
logarithm leaves the ordinary remainder $U=\log(-\log r)-3x$.
The width now reads $\exp(-\exp(3x+U))$, and the derivative
of $-\log r$ in the new slot is $e^{3x+U}$. In both cases
there is exactly one extra independent slot.
\end{example}

\source{Hilbert16/Flags/Reduction.lean, Height.lean, Saturation.lean}
\source{Hilbert16/Flags/Chart.lean, Layout.lean, Promotion.lean}

\section{Why a sequence of zeros cannot stay isolated}\label{j:elim}
Suppose the functions in the equations have the leading
terms and closure properties stated in
Definition~\ref{e:protocol}. We shall prove that an
escaping sequence of isolated zeros is impossible.
After division by a leading monomial, the limiting
equation in an ordinary variable $t$ may have a root
of multiplicity $m\ge2$. The $(m-1)$st derivative
then has a simple root there. First we solve the
derivative equation and work on its graph, called
the \emph{derivative centre}. The selected zeros of
the original equation may all lie off this graph.
We then \emph{lift} the calculation on the derivative
centre to the original graph, recovering the selected
zeros exactly.
The centring at a zero of a derivative is akin to the
Tschirnhaus translation that removes the next-to-leading
power of a polynomial. Compare reduction of order in
Mourtada's finiteness algorithm \cite{Mourtada} and
Rolle-type methods in Khovanskii \cite{Khov,KhovRolle}.
The difficulty is that changing $t$ can change
the scale by which we divided the equation.

The distinction between visible and negligible
quantities and the induction using it come from
\cite[Proposition~5.5]{OpenAI}. We group the operations
of \cite{LeanH} into properties of layouts, towers of
width insertions and axioms for an algebra on each graph.
The record of solves and the lift also follow \cite{LeanH}.
Where the formal proof splits the space of equations
into two subspaces, Lemma~\ref{e:minor} selects a subset
of rows by the Cauchy--Binet formula. Table~\ref{tab:elimkey}
introduces the notation. Figure~\ref{fig:elimsteps} shows
how the induction uses the lift. The four steps of the
lift follow Proposition~\ref{e:reopen}.
\begin{table}[!ht]
\begin{symbols}{Graphs, equations and accuracy}
$(x,Y),\ (x,y)$ & Ambient inputs and independent graph inputs. The graph state is $Y=S(x,y)$.\\
$B,\ B_0,\ B_{\rm low}$ & Starting graph, derivative centre, final graph of the calculation on the centre.\\
$d,\ m$ & Ordinary dimension and order of vanishing on a chosen line. This pair orders the induction.\\
$t,\ K,\ c(s)$ & Transverse ordinary coordinate, height $\partial_t^{m-1}f$, and the value of $t$ at height zero.\\
$c_j,\ H,\ \omega_m$ & Taylor coefficients at the centre, their aggregate in \eqref{e:mass}, and the exponent $2m!$.\\
$\delta_i,\ \eta_i$ & Requested accuracy at sample $i$ and the size to resolve in the calculation on the centre.\\
$m_a,\ M,\ R$ & Monomial of exponent $a$, monomial from factoring $H$, and width used in lifting the calculation.\\
$P,\ p$ & Projection of the enlarged input space and its free component. The $p_i$ in the lifting argument are points.\\
$W,\ E_j,\ \iota_j$ & Full space before the solves, input space after $j$ solves, and the map $E_j\to W$.\\
$k,\ e,\ I$ & Counts of solves and added coordinates, and the indices of the $e$ rows of a nonvanishing minor.\\
$L,\ n,\ v$ & In the lift, the accuracy exponent, Taylor degree for correction and normalized height in case 1.\\
$m_{\rm low},\ m_{\rm up}$ & Divisors for a single row before and after the lift. The reference monomial $M$ comes from $H$.\\
Letters reused locally & $p$ is a parameter in the cubic example. $L$ denotes a length in the opening example and a numerator in \eqref{e:fraction}. In the jet comparison $d$ counts derivatives.\\
\end{symbols}
\caption{Following a selected zero through elimination.
For the numerators and the corrected points see the
notation after Example~\ref{e:nontrivial}.}
\label{tab:elimkey}
\end{table}
\subsection{Elimination on ordered scales}
\label{e:chapter}

Suppose that an equation has isolated zeros at a sequence of points
escaping to infinity. Some of the coordinates diverge and the others
converge. Even if division by a suitable positive factor gives an
analytic limiting equation in the convergent coordinates, that
equation can have a repeated root. Several distinct roots
at a finite input may have the same limit. To tell them
apart we will solve regular equations and rescale a variable
near that root. If we still have leading terms after these
operations, we can rule out an infinite sequence of isolated
zeros.

The induction will count the \emph{ordinary}, or convergent,
coordinates. It will also count the order of vanishing in one
ordinary direction. There is no induction bound on the number of
diverging scales. This distinction permits us to use the logarithm
of a very small width as a new independent variable.

\begin{figure}[!htp]
\centering
\begin{tikzpicture}[font=\small,>=Stealth,
  ob/.style={draw=Jade,fill=Jade!5,rounded corners=2pt,align=center,
    text width=3.68cm,minimum height=12mm},
  use/.style={->,Jade,thick}]
 \node[ob] (axes) at (0,0)
   {Algebra axioms\\Definition~\ref{e:protocol}};
 \node[ob] (jets) at (4.86,0)
   {Bounds and solves\\Lemmas~\ref{e:jets}--\ref{e:solve}};
 \node[ob] (minor) at (9.72,0)
   {Equations and minor\\Lemmas~\ref{e:rows}, \ref{e:minor}};
 \draw[use] (axes)--(jets);
 \draw[use] (jets)--(minor);
 \node[ob] (compose) at (0,-2)
   {Compose calculations\\Lemma~\ref{e:compose}};
 \node[ob] (tower) at (4.86,-2)
   {Retain the insertions\\Lemma~\ref{e:towersused}};
 \node[ob] (correct) at (9.72,-2)
   {Correct and solve again\\Lemmas~\ref{e:correct}--\ref{e:invertlift}};
 \draw[use] (axes)--(compose);
 \draw[use] (compose)--(tower);
 \draw[use] (tower)--(correct);
 \draw[use] (minor)--(correct);
 \node[ob,fill=Ochre!6,draw=Ochre] (small) at (0,-4)
   {Factor or suppress\\in dimensions $<d$};
 \node[ob] (lift) at (4.86,-4)
   {Lift from the centre\\Proposition~\ref{e:reopen}};
 \draw[use] (correct.south) |- (lift.east);
 \draw[use] (small)--(lift);
 \node[ob,fill=Ochre!6,draw=Ochre] (order) at (0,-6.2)
   {Lower orders at\\dimension $d$};
 \node[ob] (whole) at (4.86,-6.2)
   {Factor or suppress at $d$\\Proposition~\ref{e:two}};
 \node[ob] (exact) at (9.72,-6.2)
   {Exclude isolated zeros\\Theorem~\ref{e:exact}};
 \draw[use] (lift)--(whole);
 \draw[use] (small.south east)--(whole.north west);
 \draw[use] (order)--(whole);
 \draw[use] (lift.south east)--(exact.north west);
 \draw[use] (whole)--(exact);
\end{tikzpicture}
\caption{Logical dependencies in elimination. The ochre boxes
are induction hypotheses. After obtaining
Proposition~\ref{e:two} in every dimension, we use it
and Proposition~\ref{e:reopen} in a separate induction
for exact zeros.}\label{fig:elimsteps}
\end{figure}

For the plan of the induction see \eqref{e:scheme}.
The central construction is that of
Proposition~\ref{e:reopen}. Example~\ref{e:nontrivial}
follows an added free coordinate through the
correction and the two subsequent solves. The
construction follows the formal development
\cite{LeanH}. Lemma~\ref{e:minor} gives a
Cauchy--Binet proof of the minor estimate needed
for the correction.

\subsubsection{The hypotheses and the conclusion}

The simplest case to keep in mind is
\[
                   f(L,y)=y^2-e^{-L},\qquad L\to+\infty,\quad y\to0.
\]
We want to follow the exact zeros $y=\pm e^{-L/2}$.
Their two branches merge in the limiting equation $y^2=0$.
If $M=e^{-L/2}$, writing $2y=Mv$ and dividing by $M^2$
gives $v^2/4-1=0$. The two roots in the new variable
are simple. We shall explain how to find the analogue of
$M$ for a general equation, and how to make the change of
variables even when $M$ depends on the variable being changed.

We use finite-dimensional real Euclidean spaces. Passing to a
subsequence always means retaining infinitely many indices in
their original order. We generally renumber them. There are two
spaces to keep track of. The \emph{real layout} gives the formulas for
the scales in ambient coordinates. A \emph{graph} gives the values
of those coordinates as functions of independent inputs.

\begin{definition}[Real layout]\label{e:family}
In this section a layout means a real layout. It has free and ordinary ambient blocks $(x,Y)$, a sequence
of free anchors $x_i$, and analytic node functions $Z_1,\ldots,Z_q$.
The free block has positive dimension. Each node is marked
free or dependent, and the free coordinate system is part
of the data.
\end{definition}

\begin{definition}[Properties of a family of layouts]\label{e:layout}
Throughout the elimination argument use one family of
layouts with the following properties. In particular the
layouts required in items 2 and 3 belong to this family.
\begin{enumerate}
\item \emph{Order.} In the specified free coordinates each free
node is a coordinate of $x$. Each dependent node is the exponential
of a real affine function of $Y$ and nodes of strictly larger
index. The last node is free. For every $x=x_i+o(1)$ and every
convergent $Y$, all nodes tend to $+\infty$ and
$Z_{j+1}/Z_j\to0$ for $j<q$.
\item \emph{Change of anchors.} On any subsequence and for any
new free anchors $x_i+o(1)$ the same formulas with those anchors
give a layout, after further passage to a subsequence if needed.
The ambient ordinary values may converge to any finite vector.
We call this operation \emph{reanchoring}.
\item \emph{Insertion of one width.} Specify ambient points
$(x_i,Y_i)$ with $Y_i$ convergent and numbers $r_i>0$ tending to
zero. On some subsequence there is an enlarged layout with linear
surjections onto the two old blocks, separately. Write $P$ for
their product. Its kernel has dimension one. The new free anchors
and some convergent new ordinary values give points $\widehat p_i$
with $P\widehat p_i=(x_i,Y_i)$. There is an order-preserving
inclusion of the old nodes as new nodes. Each included node equals
the old node composed with $P$ as an analytic function.
An affine function $\ell$ of the new nodes and ordinary coordinates
satisfies
\[
     \ell(\widehat p_i)=-\log r_i,\qquad
     \|v\|\le C\,|d\ell_{\widehat p_i}(v)|\quad (v\in\ker P)
\]
for a common $C$ at all late indices. We call the second
inequality the \emph{slot derivative bound}. It persists
under reanchoring and bounded changes of the ordinary values,
possibly with a different $C$. The \emph{width function} of this
insertion is $R=e^{-\ell}$.
\end{enumerate}
\end{definition}

\begin{definition}[Monomial]\label{e:monomial}
Write $m_a=\exp(-a\cdot Z)$ for $a\in\mathbb R^q$, ordered
lexicographically with the fastest coordinate first.
Thus $a>0$ gives $m_a\to0$ and $a<0$ gives $m_a\to+\infty$.
We call $m_a$ a \emph{nonnegative monomial} when $a\ge0$ in
this order. All monomials, including ones with negative
exponents, have positive values.
\end{definition}

A width $e^{-\ell}$ factors
as a monomial times the exponential of an affine ordinary
function. That monomial has positive exponent since the
width tends to zero at insertion.

\begin{definition}[Tower of width insertions]\label{e:tower}
A tower is a finite list
\[
                  \Lambda_0\ \longleftarrow\ \Lambda_1\
                    \longleftarrow\ \cdots\ \longleftarrow\ \Lambda_r
\]
of layouts from this family on common retained indices.
An arrow consists of the following data from one insertion
as in Definition~\ref{e:layout}(3), allowing changes
of anchors at either end.
\begin{enumerate}
\item The separate linear projections, fixed linear splittings of
them and the inclusions of the nodes. An old exponent is extended
by zeros at the inserted indices.
\item All the functions $\ell$ and the identities for the nodes
under projection. Read each of these functions on a later layout
by composition with the intervening projections.
\item For the arrow from stage $j$ to stage $j-1$, let
$p_j$ be its free projection and $x_i^{(j)}$ the free
anchors of stage $j$. We require
\[
                p_jx_i^{(j)}-x_i^{(j-1)}\longrightarrow0 .
\]
This difference is zero when the anchors are those of
the insertion itself. The displayed condition also
allows reanchoring before using the arrow.
\end{enumerate}
The ordinary states used when choosing successive widths can
come from different graphs. A numerical equality $R=r_i$ is
required at the points of its insertion. At a new point the
width is always evaluated by its retained formula.
\end{definition}

Each additional independent coordinate, called a \emph{slot},
is either free or ordinary. This follows from the separate
surjections and the dimension-one kernel. For the layouts of
Section~\ref{s:chapter}, Lemmas~\ref{s:stable} and~\ref{s:width}
give precisely these properties. In particular the slot derivative
bound comes from a product formula that still holds at the new
ambient values.

\begin{definition}[Graphs and their algebras]\label{e:graph}
A designated graph $B$ consists of the following data.
\begin{enumerate}
\item A layout and independent inputs $(x,y)$. Identify the
independent free block by a fixed linear isomorphism with the
layout's nonempty free block. We always read the free nodes in the
specified layout coordinates. The ordinary block $y$ may be empty.
The selected inputs are $(x_i,y_i)$, where $x_i$ are
the layout's free anchors in this identification and $y_i\to b$.
\item A real analytic state map $S$ into the ambient ordinary block.
The layout is evaluated at $(x,S(x,y))$. Require a finite state
limit as $i\to\infty$, $y\to b$ with $x=x_i$. We call this joint
limit a \emph{limit at the base}. Some independent parameters
may be absent from the state.
\item A unital real algebra $\mathcal A_B$ of scalar real analytic
germs in the independent inputs. A function is \emph{admitted}
if its germ belongs to $\mathcal A_B$. The designation of $B$ can
include the operations that produced it, so the same state map
can occur with different algebras.
\end{enumerate}
A germ here specifies a function near $(x_i,v)$ for all sufficiently
late $i$ and all $v$ in a neighbourhood of $b$. Two such functions
give the same germ if, after shrinking the neighbourhood and
omitting finitely many indices, they agree near each $(x_i,v)$.
We allow any fixed affine coordinates on the independent ordinary
block. The \emph{ordinary dimension} is $\dim y$ and the
\emph{total dimension} is $\dim x+\dim y$.
\end{definition}

\begin{definition}[Thick neighbourhoods and limits]\label{e:thick}
A \emph{thick representative} of a germ on $B$ is analytic on
balls of one fixed positive radius about $(x_i,b)$ for all late
$i$ and represents the germ there. A \emph{thick limit at $v$}
means a limit along $x=x_i+o(1)$ and $y\to v$, including all
subsequences. A \emph{thick bound} is a uniform bound on some
such balls about $(x_i,b)$ for late $i$.
\end{definition}

Boundedness along all sequences $x=x_i+o(1)$, $y\to b$ gives
a thick bound for a thick representative. Otherwise, for each
$k$ one could choose a later index with a value of magnitude
greater than $k$ within distance $1/k$ of its centre. The same
criterion with $x=x_i$ gives a bound on a fixed ordinary
neighbourhood in the \emph{unshifted slices}. These are
the sets of inputs $(x_i,y)$ with $y$ variable and the
free input held at an anchor. Unless an ambient space
is specified, nodes, widths and monomials on $B$ always include
substitution of the state.

\begin{definition}[Algebra axioms]\label{e:protocol}
A class of designated graphs over the fixed family of layouts
satisfies the following axioms if each graph $B$ in it has
the properties below. Whenever a rule
produces a new graph, one designation of that graph must work
for the pullbacks of \emph{all} functions in $\mathcal A_B$.
\begin{enumerate}
\item \emph{Operations.} The algebra contains the components of
$S$, every ordinary analytic germ in $y$ at $b$, and all $m_a$.
It is closed under differentiation in every independent coordinate.
If an admitted tuple has a finite limit at the base, every function
analytic at that limit composed with the tuple is admitted.
In particular a scalar with a finite nonzero limit has an
admitted reciprocal.
\item \emph{Leading term.} Each $f\in\mathcal A_B$ is the zero
germ or has an exponent $a$ and an analytic germ $g$ at $b$,
not identically zero, such that $f/m_a$ has a thick representative
with thick limit $g(v)$ at every $v$ near $b$. On some fixed
balls about $(x_i,b)$ for all late $i$ this representative satisfies
\begin{equation}\label{e:seam}
                 |f/m_a-g(y)|\le 1/Z_q .
\end{equation}
Here $Z_q$ is the slowest node. It will be called
$Z_0$ after the index reversal in Section~\ref{j:curves}.
The estimate includes points where $g(y)=0$.
\item \emph{Changes of independent inputs.}
\begin{enumerate}
\item Any subsequence gives a graph of the class with the restricted
state. Its algebra contains the restrictions of the old functions.
\item For an extra ordinary block $v$ with any convergent selected
values $v_i$, the class contains the graph with inputs $(x,y,v)$,
selected inputs $(x_i,y_i,v_i)$ and state $S(x,y)$. Its algebra
contains the old functions independent of $v$.
\item Take any tower of Definition~\ref{e:tower} beginning at
the layout of $B$. At each insertion the width may have
been chosen on a different graph with the layout at that step.
Split the composite ambient projection as
\[
       (\widehat x,Y,z)\longmapsto(p\widehat x,Y),
\]
where $z$ is the block of all added ordinary slots. Let
$\widehat x_i^0$ be the free anchors of its last layout. For
\emph{any} data
\[
 \widehat x_i=\widehat x_i^0+o(1),\qquad
 p\widehat x_i=x_i,\qquad z_i\to z_*,
\]
reanchor the last layout at $\widehat x_i$.
On that layout the class contains, on a further subsequence
if necessary, the graph with inputs $(\widehat x_i,y_i,z_i)$
at the selected points and state
\[
       \widehat S(\widehat x,y,z)=\big(S(p\widehat x,y),z\big).
\]
Its algebra contains $f(p\widehat x,y)$ for every $f\in\mathcal A_B$.
This is \emph{activation} of the tower over $B$. It includes
inserting a single width at the current points.
\end{enumerate}
\item \emph{Regular equation.} In any affine splitting $y=(u,t)$
with $t$ scalar, suppose $K\in\mathcal A_B$ has limit zero at
the base and $K_t$ has a finite nonzero limit there. Let
$t=c(x,u)$ be the solution near the limiting $t$-coordinate.
The class contains the graph with selected inputs $(x_i,u_i)$,
state $S(x,u,c(x,u))$ and an algebra containing
$f(x,u,c(x,u))$ for every $f\in\mathcal A_B$.
The selected $t_i$ need not equal $c(x_i,u_i)$.
At step $l$ of Section~\ref{j:graphs} we write
$\Phi$ for this equation $K$ and $r_{l+1}$ for the
remaining ordinary input $u$.
\end{enumerate}
\end{definition}

The distinction between (3b) and (3c) matters. Adding the
parameter $v$ in $2y=Mv$ leaves the scales alone. Inserting a
width changes the layout. Activation allows us, for example,
to find a width on the graph $y=0$, then use its formula over
the original graph with $y$ independent again. The algebra of the
\emph{original} graph pulls back in this operation. A function
constructed only after solving for $y$ has no automatic extension
away from the solution. This is why we will record the equations
that led to the width.

\begin{remark}[How much precision elimination uses]\label{e:used}
A new width requires the slot derivative bound at its
insertion points in Lemma~\ref{e:invertlift} and in the
order-one case of Proposition~\ref{e:two}. In
Section~\ref{j:elim} we do not use its persistence
after a change of anchors. In Section~\ref{j:graphs}
we verify that clause of Definition~\ref{e:layout}(3)
at the projected points in Lemma~\ref{i:repeat}.
In Definition~\ref{e:protocol}(2) elimination uses the thick
representative and its thick limits near the ordinary base point.
It needs no particular speed of convergence once
these limits are known. The bound \eqref{e:seam}
is a stronger estimate furnished by the analytic
construction. In Lemma~\ref{i:interleave} it is
how we obtain limits throughout ordinary
neighbourhoods from estimates on test curves,
even at a zero of $g$.
\end{remark}

\begin{theorem}[Elimination]\label{e:exact}
Under Definitions~\ref{e:layout} and~\ref{e:protocol}, let $f$ be
admitted on any of the graphs. Only finitely many of the selected
points can be isolated zeros of $f$ in the full space of
independent variables. In particular it holds for the initial
graph $S(x,y)=y$ when it belongs to the class.
\end{theorem}

The proof occupies the rest of Section~\ref{j:elim}. We first
derive consequences of admission, then prove the change of
variables needed at a multiple zero, and finally give the induction.
We include the quantitative details of the change of variables
because the zero set must be preserved at the \emph{actual}
selected points.

\subsubsection{What can be deduced from a leading term}

\begin{lemma}[Bounds for derivatives]\label{e:jets}
Every admitted germ has a thick representative. Suppose $f$ is
admitted and, for every fixed $v$ near $b$, $f(x_i,v)$ is
bounded as $i\to\infty$. Then $f$ and every fixed mixed partial
derivative are bounded in the thick sense. There is an analytic
germ $g$ such that the ordinary derivatives of $f$ converge to
the corresponding derivatives of $g$ in the thick sense at $b$.
More precisely, for each finite order there is a
neighbourhood of $b$ such that the convergence through
that order holds as $x=x_i+o(1)$ and $y\to v$, for
each $v$ in the neighbourhood.
\end{lemma}

\begin{proof}
First, two thick analytic representatives giving the same germs
coincide on smaller uniform balls, by analytic continuation on
each ball. In particular their differentiated germs determine
the same derivatives there.

On unshifted slices with ordinary arguments sufficiently
near $b$ the ambient state is bounded, by its limit at the
base. Definition~\ref{e:layout}(1) gives node divergence
and separation for convergent ambient ordinary inputs.
If either failed for bounded ordinary inputs, select a
subsequence witnessing failure, then one on which those
inputs converge. By item~2 the unchanged free anchors and
node formulas give a layout on a further subsequence.
Item~1 now contradicts the failure.

For a nonzero germ satisfying the boundedness assumption the
leading exponent cannot be negative. In fact at any nearby
$v$ where the leading coefficient is nonzero the values would
diverge. On the unshifted slices the function thus has an
analytic limit, either zero for positive exponent or the
reported coefficient for exponent zero. Apply this reasoning
first to the components of the state, whose limit exists at the
base and whose values are therefore bounded at each fixed
ordinary input $v$ sufficiently near $b$. For any such component with limit $c$ add $1-c$.
This new germ has limit $1$ at the base, so its exponent must
be zero. Its thick representative less the added constant
represents the component, with a finite thick limit at every
nearby $v$. Consequently the ambient node estimates apply
on the thick graph. Now a normalized representative multiplied
by its monomial gives a thick representative of \emph{any}
admitted germ. The bounded $f$ has the analytic limit just
described also on the thick graph.

Let $D$ be a derivative in a coordinate direction. If $Df$
has a negative leading exponent, fix a nearby $v$ at which its
coefficient is nonzero. Write $L_i=Z_q(x_i)$ for the slowest
node. On the segment from $(x_i,v)$ of length $1/L_i$ in
direction $D$ the derivative has constant sign and magnitude
at least $2L_i$ for all late $i$. Indeed the normalized values
converge to the same nonzero number on that segment. A negative
exponent makes the monomial grow at least as
$\exp(c_1 Z_j)$ for some $c_1>0$ and some $j\le q$, and the
last node on the segment is $L_i+O(1/L_i)$. These estimates
are uniform there by the sequential thick limit. The derivative
of the thick representative equals the representative of the
derivative there by analytic continuation. Integration contradicts
the common limit of $f$ at the two endpoints. Thus $Df$ is
bounded and has an analytic limit near $b$. Iteration gives
the assertion for all mixed derivatives.

For an ordinary direction, integrate the derivative over a
short fixed segment at $x_i$. Its convergence is uniform on the
segment by compactness and convergence as the ordinary arguments approach any point of the
segment. Passing to the limit identifies the derivative of the
limiting germ. Iteration gives the asserted ordinary jets.
\end{proof}

We call a function with a thick analytic representative and
bounded derivatives of every fixed order, including order zero,
\emph{bounded with its derivatives}. The radius and bound can
vary with the order. The same convention applies to vector
functions. In particular let $\Psi(\widehat x,v)
=(P\widehat x,C(\widehat x,v))$, with $P$ linear and
$C$ bounded with its derivatives. Suppose that
$P\widehat x_i-x_i\to0$ and that $C$ has thick limit
$b$ at the new ordinary centre. If $f$ is bounded
with its derivatives near $(x_i,b)$, so is $f\circ\Psi$
near the new anchors. Indeed for each order, sufficiently
small fixed balls around the new centres map inside
the balls for that order of $f$. This follows from the
thick limit and the bound on the first derivative of
$\Psi$. The chain rule gives the bounds there.

\begin{lemma}[Monomial estimates]\label{e:weight}
On a layout, and after substitution of a state bounded with its
derivatives, every nonnegative monomial has bounded derivatives
of all fixed orders. For a positive exponent they all tend to
zero. If $M$ is such a monomial times an exponential of an
affine ordinary function, then for every fixed derivative order
$k$ and every $\epsilon>0$, on sufficiently small thick
neighbourhoods,
\[
      \|D^k M\|\le C M^{1-\epsilon},
      \qquad
      \|D^k(1/M)\|\le C M^{-1-\epsilon}.
\]
Here $D^k$ denotes the full differential of order $k$.
\end{lemma}

\begin{proof}
At first nonzero index $j$ with $a_j>0$ we have
$a\cdot Z\ge (a_j/2)Z_j$ eventually. Each derivative of
$Z_j,\ldots,Z_q$ in independent layout coordinates is a
polynomial in those nodes. This follows in reverse order by
the exponential rule for a dependent node. Such polynomials grow
at most as powers of $1+Z_j$. The same bounds persist by the
chain rule after substitution of a bounded state with bounded
derivatives. Differentiating either exponential gives that
exponential times factors bounded by powers of $1+Z_j$, which
are absorbed by $M^{-\epsilon}$. The exponent zero requires
only the bounds on the ordinary state.
\end{proof}

\begin{lemma}[Testing at the selected points]\label{e:test}
If all ordinary derivatives of an admitted $f$, including
its value, are bounded at $(x_i,y_i)$, then $f$ is bounded
with its derivatives. The limits of its ordinary derivatives
at those points are the Taylor data of its analytic limiting
germ at $b$.
\end{lemma}

\begin{proof}
Suppose there were a negative leading exponent $a$.
The bounded normalized germ $m_{-a} f$ has all its ordinary
derivatives converging to those of its reported coefficient by
Lemma~\ref{e:jets}. At the selected points every such derivative
tends to zero by the product rule and Lemma~\ref{e:weight}.
The coefficient would be identically zero by analyticity.
The nonnegative and zero-germ cases follow from
Lemma~\ref{e:jets}.
\end{proof}

This test is important because we will compare derivatives at
two moving sequences of points. We need estimates in all
fixed orders there, but no uniform radius of convergence for
the corresponding Taylor series.

\begin{lemma}[Regular solves]\label{e:solve}
In the last rule of Definition~\ref{e:protocol}, the solution
$t=c(x,u)$ exists on thick neighbourhoods, is unique near the
limiting value, and is bounded with its derivatives. The same
is true of $t=T(x,u,w)$ solving $K(x,u,t)=w$ near $w=0$.
\end{lemma}

\begin{proof}
By Lemma~\ref{e:jets}, $K$ and $K_t$ have the stated limits
also on the thick graph. On a fixed short $t$-interval about
the limiting value, $K_t$ therefore has constant sign and is
bounded away from zero. Shrinking in the other variables,
the endpoint values of $K$ straddle a fixed neighbourhood of
zero. The intermediate value theorem and the analytic implicit
function theorem give the unique solution. It tends to the
limiting $t$ as the inputs approach the base and $w\to0$.
In each differentiated equation the highest derivative of $T$
occurs linearly with coefficient $K_t$. The remaining terms use
bounded derivatives of $K$ and lower derivatives of $T$.
Induction gives the bounds.
\end{proof}

\subsubsection{Comparison with a prescribed accuracy}

In the two-branch example we could use the accuracy
$\delta_i=e^{-L_i/2}$. A change much smaller than every
power of $\delta_i$ would remain small even after division
by $e^{-L_i}=\delta_i^2$. It would still change the
selected inputs. We distinguish this situation from
recovering the inputs exactly.

\begin{definition}[Sizes relative to an accuracy]\label{e:accuracydata}
Fix numbers $\delta_i>0$ tending to zero. A sequence of numbers is
\emph{visible} relative to $\delta$ if its absolute value is
$\ge \delta_i^p$ eventually for some fixed $p>0$. It is
\emph{negligible} if it is $O(\delta_i^p)$ for every $p>0$.
For vectors we use the norm.

We write $O_\ast(\delta^{s})$ for a quantity bounded, for each
$\epsilon>0$, by $C_\epsilon\delta_i^{s-\epsilon}$.
Used for jets, this means the bound holds at every
\emph{fixed} derivative order, including zero, with the same
$s$. Constants and starting indices may depend on the
order.
\end{definition}

Every sequence has a subsequence of one of the two kinds.
Either a power lower bound holds infinitely often, or
each such bound eventually fails. Multiplication by a fixed
inverse power of $\delta_i$ preserves negligibility. If
$\eta_i\to0$ is positive and visible relative to $\delta$,
visibility relative to $\eta$ implies visibility relative to
$\delta$. Products add the exponents in $O_\ast$ estimates,
because in each fixed derivative order we can divide
$\epsilon$ among the finitely many factors in the product rule.

To compare two functions or maps $F^0,F^1$ with the same
target, let $p_i^0,p_i^1$ be their respective input points.
Identify the second input space with the first plus an
extra block by a fixed linear splitting. Write $Q$ for
projection onto the first block. A comparison in
\emph{increment coordinates} concerns the jet at $h=0$ of
\[
                F^1(p_i^1+h)-F^0(p_i^0+Qh).
\]
Thus the extra arguments are inert for $F^0$. The value
at order zero compares the actual outputs, even when
$Qp_i^1\ne p_i^0$. If no block is added we can take $Q$
to be the identity in the common coordinates.

\begin{lemma}[Relative change of a weight]\label{e:relative}
Let $M$ be as in Lemma~\ref{e:weight}. Suppose its value
$M_i$ at reference points is $\ge\delta_i^p$, $p>0$.
Its jet there is $M_i O_\ast(\delta^0)$ and that of its
reciprocal is $M_i^{-1}O_\ast(\delta^0)$. Move the points by
$O_\ast(\delta^{s})$, $s>0$, staying in the thick domain. The new
value divided by the old is $1+O_\ast(\delta^{s})$. More generally,
let the two points be values of two maps, compared in
increment coordinates. Suppose their positive-order jets
are bounded and their difference, including order zero,
is $O_\ast(\delta^{s})$ in jets. Then the quotient of the two
composite weights differs from $1$ by $O_\ast(\delta^{s})$ in
jets.
\end{lemma}

\begin{proof}
The first assertion follows by using arbitrarily small
$\epsilon$ in Lemma~\ref{e:weight}. For any fixed
$\theta>0$ the gradient of $M^\theta$ is bounded.
Choose $p\theta<s/2$. Along the segment of the displacement,
$M^\theta/M_i^\theta=1+o(1)$, so $M/M_i$ stays bounded
above and away from zero. Throughout the segment
Lemma~\ref{e:weight} now bounds $D^kM$ by
$C_{k,\epsilon}M_i\delta_i^{-p\epsilon}$ for any
$\epsilon>0$. Integrating $D^{k+1}M$ on the segment
shows that the two values of $D^kM$ differ by
$M_i O_\ast(\delta^{s})$.

For the two maps, expand a fixed derivative of each
composite by the chain rule in the common increment
coordinates. Subtract corresponding products by changing
one factor at a time. A change of a derivative of $M$
costs $M_i O_\ast(\delta^{s})$ by the segment estimate.
A change of a derivative of the inner map costs
$O_\ast(\delta^{s})$, with the derivative of $M$ bounded
by $M_i O_\ast(\delta^0)$. All other inner derivatives
are bounded. Thus the composite difference has jet
$M_i O_\ast(\delta^{s})$. Multiply by the reciprocal
of the reference composite, whose jet is
$M_i^{-1}O_\ast(\delta^0)$ by the same chain rule.
\end{proof}

\begin{definition}[Suppression]\label{e:suppressed}
An admitted $f$ is suppressed relative to $\delta$ if it
is the zero germ or, in a thick neighbourhood, satisfies
\[
                    |f|\le C m_a
\]
for some $a>0$ with $m_a(x_i,y_i)$ negligible relative
to $\delta$.
\end{definition}

For a suppressed $f$, every fixed mixed derivative at the
selected points is negligible. Indeed $f/m_a$ is admitted
and bounded, so use Lemmas~\ref{e:jets} and~\ref{e:weight}
with $\epsilon=1/2$. If $|k|^p\le |f|$ for an admitted
$k$ and $p>0$, then $k$ is suppressed as well, using
$m_{a/p}$. If the germ of $f$ is zero, the same
inequality gives $k=0$ on every neighbourhood
where $f=0$. Finally a thick bound for an
admitted multiplier only changes the constant
in the bound defining suppression.

\subsubsection{The form of a change of variables}

The argument at a multiple zero will call the induction
on a derivative centre, where one ordinary variable has been
solved for. It is essential to know how to repeat the
resulting change of variables \emph{off} that centre. For
this reason we retain the equations used to make the
change.

\begin{definition}[Recorded calculation]\label{e:calculation}
Start on a graph $B$ with one admitted input $f$ bounded
with its derivatives, and a sequence $\delta$ as above.
Allow the following finite operations.
\begin{enumerate}
\item Form scalar functions, called fields in this calculation,
using ordinary affine coordinates of the independent inputs,
constants, $f$ and the fields computed so far, nonnegative monomials, inserted
widths, addition, multiplication, differentiation, and
division by units or by visible nonnegative monomials or
visible widths. Here a unit is a field tending to a finite
nonzero number at the base. Any unit used as a divisor must
itself have been computed by the permitted operations.
Visibility is tested at the selected points of the current graph.
\item Pass to a subsequence, append an ordinary parameter,
or insert a visible width according to
Definitions~\ref{e:layout} and~\ref{e:protocol}. A finite
tower of width slots can also be activated at once, with all
its widths visible at the new inputs. Retain earlier fields
by pullback.
\item Solve a regular scalar equation in ordinary coordinates
as in Definition~\ref{e:protocol}, using a field formed by the
preceding operations. The solution at the selected inputs must
either recover the old coordinate exactly or differ from it
by a negligible amount. Retain earlier fields on the solution
graph.
\end{enumerate}
The map from the last graph to $B$ obtained by restoring
solved coordinates and forgetting added variables is denoted
by $\pi$. The free component is a linear projection at every
step. We require the estimate
\begin{equation}
             \|h\|\le \delta_i^{-p}\|d\pi_i h\|
                    \quad\hbox{for all }h
             \label{e:immersion}
\end{equation}
at the final selected points for some $p>0$.
\end{definition}

The record specifies how a field is computed. The algebra
at a given stage can be larger than the collection of
recorded fields. Each recorded field is admitted. For a width
this uses its expression as a monomial times an exponential
of an affine function of the ambient state, which also gives
its inverse. Testing whether an expression is a unit or
has a leading term uses the full algebra.

\begin{lemma}[Composition of recorded calculations]\label{e:compose}
Work on the retained indices at accuracy $\delta$.
\begin{enumerate}
\item Each map back to an intermediate graph recovers its selected
free inputs exactly. The ordinary displacement is negligible.
All visible widths and nonnegative monomials on that graph
remain visible at the recovered points.
\item If a calculation on $B$ gives a graph $B'$ and computes on
it a field bounded with its derivatives, we can start a second
recorded calculation with that field at the same accuracy. The
composite is a recorded calculation on $B$. Exact recovery holds
if both calculations have only exact solves.
\item A calculation at accuracy $\eta$ with only exact solves
can be used at accuracy $\delta$ whenever $\eta$ is visible
relative to $\delta$.
\end{enumerate}
\end{lemma}
\begin{proof}
At each step back, the free projection is exact and the ordinary
coordinates are projected or restored by a regular solve.
A solve has bounded first and second derivatives by
Lemma~\ref{e:solve}. Suppose the inputs recovered so far
differ negligibly from the selected inputs of the current
graph. Applying the map back one step to both tuples
leaves their difference negligible, by the first derivative
bound. By the rule for solves, the image of the selected
tuple differs negligibly from the selected tuple of the
preceding graph. Adding the two errors gives the assertion
one step earlier. This finite backward induction proves
part 1, with visibility following from Lemma~\ref{e:relative}.

For part 2 write the maps as $\pi_1:B'\to B$,
$\pi_2:B''\to B'$, in independent coordinates. Every expression
of the second record can use the computed field of the first
as input. We must still prove the differential bound for
$\pi_1\circ\pi_2$. Put $p'_i,p''_i$ for the selected inputs
and write $q'_i=\pi_2(p''_i)$. By part 1 their difference
$q'_i-p'_i$ is negligible. By composition of the bounded
second derivatives, so is
$\|d\pi_1(q'_i)-d\pi_1(p'_i)\|$. If the first and second
inverse estimates have powers $p_1,p_2$, then for all late $i$
\[
 \begin{split}
   \|d\pi_1(q'_i)v\|&\ge\tfrac12\delta_i^{p_1}\|v\|,\\
   \|d(\pi_1\circ\pi_2)(p''_i)h\|&\ge
                  \tfrac12\delta_i^{p_1+p_2}\|h\|.
 \end{split}
\]
Increasing the last exponent absorbs the factor $1/2$.
All local compositions are defined by the thick representatives
and the bounds on the restoring maps. When both records are
exact, each restored point equals the preceding one.

For part 3 take $s>0$ with $\eta_i\ge\delta_i^s$.
Replace every visibility power $p$ and inverse-bound power
$p$ in the record by $sp$. Exactness of the solves is
important because a negligible displacement for $\eta$
need not be negligible for $\delta$.
\end{proof}

\begin{lemma}[The tower of a recorded calculation]\label{e:towersused}
On the final retained indices, the layout changes
of a recorded calculation form one tower in the
sense of Definition~\ref{e:tower}. The composite
free projection takes the final free anchors
exactly to the initial ones.
\end{lemma}
\begin{proof}
Start with the empty tower. Solving an equation
and adjoining an independent ordinary parameter
leave the ambient layout unchanged. A subsequence
restricts the whole tower. Inserting a width
appends one arrow. Activating a tower appends
all its arrows and alters the last free anchors
by $o(1)$, with exact projection to those at
the start of this activation by
Definition~\ref{e:protocol}(3c). Each fixed
linear projection of this alteration is still
$o(1)$, as required in Definition~\ref{e:tower}(3).
None of these operations changes the identities
of the included nodes or the retained functions
$\ell$. Composing the exact free projections
at the ends of the successive operations proves
the last assertion.
\end{proof}

The first conclusion below expresses a function as a
monomial times a unit. Compare the preparation of
functions in \cite{Prepare,LionRolin}. Here the
factorization is made along selected points after
a sequence of changes of coordinates. The paired
induction on visible and negligible values comes from
\cite[Proposition~5.5]{OpenAI}. We use the recorded
equations of \cite{LeanH} to make such changes
at exact zeros.

\begin{proposition}[Factorization or suppression]\label{e:two}
On a graph $B$ of the class in Definition~\ref{e:protocol},
let $f$ be admitted and bounded along $x=x_i$, $y\to b$.
It is then bounded with its derivatives by Lemma~\ref{e:jets}.
Given $\delta_i>0$ tending to zero,
pass to a subsequence on which $f(x_i,y_i)$ is visible
or negligible relative to $\delta$. On a further subsequence
if necessary we have the corresponding conclusion below.
\begin{enumerate}
\item If $f(x_i,y_i)$ is visible, there is a recorded
calculation with only exact solves. The total dimension of
its final graph equals that of $B$, and
\[
                    f\circ\pi=m_a U
\]
where $a\ge0$, $m_a$ is visible and $U$ tends to a
finite nonzero number at the base. In particular $\pi$
is locally invertible at the selected points.
\item If $f(x_i,y_i)$ is negligible, there is a recorded
calculation for which $f\circ\pi$ is suppressed.
The total dimension may decrease.
\end{enumerate}
In both cases the final ordinary dimension is at most that
of $B$, and the composite map $\pi$ satisfies
\eqref{e:immersion} at accuracy $\delta$.
\end{proposition}

The proof starts on p.~\pageref{pr:e:two}. Here
is its order. First divide by a visible leading
monomial, unless the function is already suppressed.
For a limit of finite order on an ordinary line, a
simple zero can be solved directly. At higher order
we apply the proposition in smaller ordinary
dimension to a function measuring the coefficients
at a derivative zero. Proposition~\ref{e:reopen}
lifts the calculation off the derivative centre and either finishes
the factorization or reduces the order. To justify
this call on the induction, we next recover all
the equations of a recorded calculation before
any of its ordinary variables were eliminated.

\subsubsection{Writing all the equations on one independent space}

Collect every slot and parameter of the calculation into
one space $W$. Write its coordinates as
$(\widehat x,y,z,v)$, where $\widehat x$ is the enlarged
free block, $y$ is the original independent ordinary block,
$z$ consists of ordinary slots of the enlarged layout, and
$v$ consists of the appended parameters. Its original
coordinates are
\[
              P(\widehat x,y,z,v)=(p\widehat x,y).
\]
Its physical input to the enlarged layout, in split
coordinates, is
\[
            \big(\widehat x,S(p\widehat x,y),z\big).
\]
Thus on $W$ the monomials do not depend on $v$.
The tower of Lemma~\ref{e:towersused} expresses
every old width and monomial by an exact formula
on this layout. From the final selected inputs,
restore the ordinary coordinates by the solutions
in reverse order, keeping all added variables.
Call the resulting points of $W$ the \emph{full
points}. At these points $p\widehat x_i=x_i$ and
all ordinary coordinates have finite limits by
Lemma~\ref{e:compose}(1). The formulas on $W$
will only be used near these full points.

Call an expression on $W$ \emph{undivided} if it uses
$f\circ P$, ordinary affine coordinates of $W$, nonnegative
monomials of the enlarged layout, its inserted widths, and
only constants, sums, products and independent partial
derivatives. All undivided expressions are bounded with
their derivatives. This follows from Lemma~\ref{e:weight},
the state bounds and the linear projection to the original
inputs. A width tends to zero here, since its monomial has
positive exponent. Indeed the other factor has a positive
finite limit, and the width tended to zero at its insertion.

\begin{lemma}[Ordered numerator equations]\label{e:rows}
After a fixed affine splitting of the ordinary block of $W$,
let $t_1,\ldots,t_k$ be the variables solved in chronological
order, and let $y'$ be the surviving ordinary block. The
final graph in $W$ is locally given by
\[
                 N_1=\cdots=N_k=0.
\]
Each $N_j$ is undivided. On the graph of the first $j-1$
solves, the equation used to solve for $t_j$ can be taken
to be $N_j/m_{a_j}=0$, with $a_j\ge0$ and $m_{a_j}$
visible at the full points. This quotient has bounded
jets in all fixed orders at those points on the partial
graph. Its derivative in $t_j$ tends to a nonzero limit.
The partial graphs restore the preceding coordinates with
bounded derivatives of every positive order.
\end{lemma}

\begin{proof}
There are two tasks. First put the equations in chronological
order on $W$. Then show that every division and every derivative
in the record still leaves a numerator constructed using only
the undivided operations.

\focus{The partial graphs.}
Consider a solve $t=c(x,u)$ followed by adding slots, with
free projection $p_1$ and new ordinary slots $z_1$. We can
write the equation on the larger space before solving it.
Its solution there is $c(p_1\widehat x,u)$, independent of
$z_1$. If $S_1$ was the state before the solve, both orders
of the operations give the state
\[
       \big(S_1(p_1\widehat x,u,c(p_1\widehat x,u)),z_1\big).
\]
An appended parameter absent from the state merely stays
independent. This calculation works for a tower using the
composite projection. All old node functions agree by the
identities in Definition~\ref{e:tower}. We are rewriting local
formulas with the widths already chosen in the record. No
change is made to the points at which they were chosen.

Interchange additions and solves in this way until the formulas
use all the variables of $W$ from the start. Each affine splitting
of the surviving ordinary variables extends to $W$ by the
identity on variables already solved for and those still unused.
In the resulting coordinates let
\[
 E_j=(\widehat x,t_{j+1},\ldots,t_k,y'),\qquad
 \iota_j:E_j\longrightarrow W\qquad (0\le j\le k)
\]
denote the independent space after $j$ solves and its restoring
map. Here $\iota_0$ is the affine coordinate identification.
Write $\sigma_j:E_j\to E_{j-1}$ for insertion of the solved
$t_j$. Then $\iota_j=\iota_{j-1}\circ\sigma_j$.
These maps are used locally at the projections of the full
points $\iota_k(p_i^{\rm fin})$, where $p_i^{\rm fin}$ are the
final selected inputs. On the variables of each original
stage these projected points differ from its selected inputs
only by negligible ordinary movement, by
Lemma~\ref{e:compose}(1). Thus the thick solution maps of
Lemma~\ref{e:solve} apply there. All their positive-order
derivatives remain bounded. Their compositions have the same
bounds. To interpret a derivative taken before an addition,
lift its independent direction through the corresponding
linear projection by a constant vector. The chain rule gives
the old derivative pulled back, independently of this choice
of lift.

\focus{What is kept with a denominator.}
Write $[L]_j=L\circ\iota_j$ for any expression $L$ on $W$.
At stage $j$ we will write each field in the form
\begin{equation}\label{e:fraction}
       \frac{[L]_j}{[D]_j},\qquad
       [D]_j=[m_\mu]_j V,\qquad \mu\ge0 .
\end{equation}
Here $L,D$ are undivided on $W$, $m_\mu$ is visible at the
full points, and $V$ on $E_j$ has a finite nonzero limit at
the base and is bounded with its derivatives. We also keep
this form for every entry of $d\iota_j$. It is the factorization
of $D$ \emph{on the partial graph} that matters. The expression
$D$ on all of $W$ need not have such a factorization.

At stage zero, the input, coordinates allowed by the record,
monomials and widths use $D=1$. So do the constant entries
of $d\iota_0$. Newly available coordinates and monomials
at later stages are likewise restrictions of undivided
expressions. An affine ordinary coordinate which has been
solved for is still the restriction of the same affine
coordinate in $W$.

Here are the rules that preserve \eqref{e:fraction}.
For a sum or product of fractions use denominator $D_1D_2$
and numerator $L_1D_2+L_2D_1$ or $L_1L_2$, respectively.
The exponent becomes $\mu_1+\mu_2$, visible because the
two power lower bounds multiply. The new unit is $V_1V_2$.
For a visible monomial or a visible width $R$, division
replaces $D$ by $DR$. The width has a visible monomial
factor and a positive ordinary exponential factor bounded
with its derivatives. A divisor specified as a unit $U$
already has a fraction $[L_U]_j/[D_U]_j$ by induction.
The reciprocal has denominator $L_U$, and
\[
               [L_U]_j=[D_U]_jU=[m_{\mu_U}]_j V_U U.
\]
The bounds and nonzero limit for $U$ follow on its original
graph from Lemma~\ref{e:jets}. Pulling it back through the
independent projections and bounded restoring maps preserves
them. This proves the reciprocal rule without having to extend
$U$ itself off the partial graph.

\focus{Differentiating a fraction.}
Let $d$ be an independent direction in $E_j$, and write
$\partial_d\iota_j^\ell=[L_\ell]_j/[D_\ell]_j$ for the
components of the lift to $W$. In linear coordinates on $W$,
\[
 \partial_d\!\left(\frac{[L]_j}{[D]_j}\right)
    =\sum_\ell
       \frac{[(D\,\partial_\ell L-L\,\partial_\ell D)
                     L_\ell]_j}{[D^2D_\ell]_j}.
\]
All derivatives on the right act on undivided expressions
in $W$. The product and sum rules just proved give a
single fraction of the required form. Repetition permits
any finite number of differentiations at this stage.

\focus{Adding the next equation.}
Just before step $j$ write its equation function as
\[
       Q_j=[L]_{j-1}/[D]_{j-1},\qquad
       [D]_{j-1}=[m_{\mu}]_{j-1}V .
\]
Take $N_j=L$ and $a_j=\mu$. The quotient
$[N_j]_{j-1}/[m_\mu]_{j-1}=VQ_j$ has bounded jets because
the original regular equation has finite base limit zero
and Lemma~\ref{e:jets} applies to it. At a full point $Q_j=0$,
so the new slope there is $V\partial_{t_j}Q_j$, with
finite nonzero limit.

Restriction to the solution replaces $[D]_{j-1}$ by
$[D]_j=[m_\mu]_j(V\circ\sigma_j)$. The new unit retains
its bounds and limit, and visibility holds at the common
full points. For a remaining independent direction $d$,
hold $t_j$ fixed when taking the numerator derivative in
\[
      \partial_d(\sigma_j)_{t_j}
           =-\left(\frac{\partial_d Q_j}
                             {\partial_{t_j}Q_j}\right)\circ\sigma_j .
\]
The two derivatives have fraction forms at $j-1$.
The divisor $\partial_{t_j}Q_j$ is a unit, so restriction
of this fraction gives the required form at $j$.
All other entries of $d\sigma_j$ are constant. Hence the
matrix product $(d\iota_{j-1}\circ\sigma_j)d\sigma_j$
gives the fraction forms for $d\iota_j$. This closes the
induction, including fields differentiated after any solve.

Finally, on the preceding partial graph the new equation
$N_j=0$ has exactly the local zero set of $Q_j=0$,
because $[D]_{j-1}$ is nonvanishing there. Successive
implicit uniqueness therefore identifies the common
zero set of the first $j$ rows with the image of $\iota_j$
near every late full point.
\end{proof}

Let $e=\dim\ker P$ count both free and ordinary
additions. Along with the order of the scalar solves we
need an estimate in these \emph{extra} directions.

\begin{lemma}[A minor at fixed original inputs]\label{e:minor}
At the selected full points of a recorded calculation,
$k\ge e$. After a subsequence there is a fixed set $I$
of $e$ rows for which
\[
               dN_I|_{\ker P}\colon\ker P\longrightarrow
                          \mathbb R^e
\]
is invertible with inverse norm bounded by $\delta_i^{-p}$
for some $p$. If the total dimension is preserved, $k=e$
and all the rows are used.
\end{lemma}

\begin{proof}
Lift each $t_j$ direction to the graph of the preceding
solves. These $k$ vectors are bounded. The matrix of $dN$
on them is triangular, since earlier rows vanish on that
graph. Its diagonal entries are $m_{a_j}$ times quantities
with nonzero limits by Lemma~\ref{e:rows}. The other entries
are bounded. Thus $dN$ has a right inverse $J$ bounded
by a fixed inverse power of $\delta_i$, by the cofactor
formula. Its kernel is the tangent space to the final
graph. The parametrization of that graph by $(\widehat x,y')$
has bounded derivative. By \eqref{e:immersion},
for a tangent vector $v$ we have
$\|v\|\le\delta_i^{-p_1}\|Pv\|$, increasing $p_1$
if necessary.

For $h\in\ker P$, apply this inequality to $h-JdN h$.
It gives $\|h\|\le\delta_i^{-p_2}\|dN h\|$. Hence
$e\le k$ and all $e$ singular values on $\ker P$ are
at least a fixed power of $\delta_i$. In orthonormal
coordinates on that space, the sum of the squares of
the maximal minors is the product of the squared singular
values by the Cauchy--Binet formula. Retain a subsequence
on which the same minor realizes the maximum. Its
determinant has a power lower bound, and the entries
are bounded. The cofactor formula finishes the proof.
For $e=0$ take the empty minor. The last assertion
follows from $\dim W-k=\dim B+e-k$.
\end{proof}

\source{Hilbert16/Flags/Intrinsic/Seam.lean, Slope.lean}
\source{Hilbert16/Insertion/Plan/GraphRules.lean, Program.lean, RowSplit.lean}
\source{Hilbert16/Insertion/Plan/Divisor.lean, Kernel.lean, Pick.lean}

\subsubsection{The slope at fixed original inputs}

Consider the simplest extra-variable calculation. Start with
$(x,t)$, adjoin a large free variable $w$ and use one equation
\[
              N(x,w,t)=t-e^{-w}=0.
\]
The old inputs are recovered by the projection
$P(x,w,t)=(x,t)$. The equation is perfectly regular
in $t$. Its graph, parametrized by $(x,w)$, maps to the
original inputs by $(x,w)\mapsto(x,e^{-w})$. The inverse
derivative in the last direction has size $e^w$.

Now perturb $N$ while insisting that the old $x,t$ stay
fixed. The derivative one in the $t$ direction is of no
help. The only usable direction is $w$, and the
derivative there is $e^{-w}$. At points with accuracy
scale $\delta=e^{-w}$ its inverse costs $\delta^{-1}$.
For example, after adding a constant error $E$ with
$|E|<\delta/2$, the required change is exactly
\[
              \Delta w=-\log(1+E/\delta).
\]
In particular $|\Delta w|\le2|E|/\delta$. A bound
$|E|\le\delta^{p+1}$ still gives $|\Delta w|\le2\delta^p$.

Lemma~\ref{e:minor} finds the directions analogous to
$w$ even when several extra coordinates have been
introduced and the equations have been solved in quite
different directions. The power loss in its inverse
estimate determines how much accuracy we must obtain
\emph{before} trying to correct the extra coordinates.

\subsection{Lifting the calculation off the derivative centre}
\label{e:lifts}

\subsubsection{The derivative centre and its coefficients}

The choice of a derivative equation is related to
the use of a hypersurface of maximal contact in
resolution of singularities \cite{AHV,BMresolve}.
Here we start with the order on just one line.
The construction must also keep track of points
away from the derivative zero. For related
uses of differentiation and division in problems
of cyclicity see \cite{Roussarie,Mourtada}.

Write the ordinary variables on the starting graph $B$
as $(u,t)$, where $t$ is scalar, and put $s=(x,u)$.
Let $f$ be an admitted function bounded with its
derivatives. Suppose its ordinary limit along the
$t$-line through the base has order $m\ge2$ there.
Put
\[
 K=\partial_t^{m-1}f,\qquad
 \lambda=\lim\partial_t^m f\ne0.
\]
At the base $K\to0$. The function $K$ will serve as
a transverse coordinate. Use Lemma~\ref{e:solve} to
write $t=T(s,w)$ where $K(s,t)=w$, and put
$c(s)=T(s,0)$. We call $B_0$, the graph $t=c(s)$,
the derivative centre. Its algebra admits
\[
       c_j(s)=\frac{1}{j!}\partial_t^j f(s,c(s)),
                          \qquad 0\le j\le m .
\]
We have $c_{m-1}=0$, $c_j\to0$ for $j<m$, and
$c_m\to\lambda/m!$. They are bounded with their
derivatives. Define
\begin{equation}
     \omega_m=2m!,\qquad H(s)=\sum_{j=0}^{m-2}
                        c_j(s)^{\omega_m/(m-j)} .
     \label{e:mass}
\end{equation}
Call $H$ the \emph{mass} of the lower coefficients
and $H^{1/\omega_m}$ their \emph{coefficient width}.
The even powers come from \cite[(5.14), p.~61]{OpenAI},
which allows any common multiple of $1,\ldots,m$.
As in \cite{LeanH}, we take $m!$. Both sources
use the derivatives in the sum. With our Taylor
coefficients the $j$th summand is divided by
$(j!)^{\omega_m/(m-j)}$. For fixed $m$ these
positive divisors are bounded above and below
independently of the point. With the same multiple
$m!$ in both sums they are therefore comparable,
even when some coefficients vanish.

The widths come from balancing the two powers
$|c_j|\,|t-c|^j$ and $|t-c|^m$, as in a
Newton polygon estimate. In fact, for
$C_*=\max_{0\le j\le m-2}|c_j|^{1/(m-j)}$,
\[
                 C_*\le H^{1/\omega_m}\le(m-1)^{1/\omega_m}C_* .
\]
Every power in the sum \eqref{e:mass} is an even
integer, so the algebra admits $H$. We have
no such conclusion for its $\omega_m$th root, which
may even vanish. We evaluate the root at
individual points to prescribe a size. When
we need to divide, we will construct a
positive function of comparable size with
an admitted reciprocal.

Call $K(s,t)$ the \emph{height} above the
derivative centre. It is a signed coordinate
with a nonzero limiting slope in $t$. At the
original points $(s_i,t_i)$ set
\[
    h_i=K(s_i,t_i),\qquad H_i=H(s_i),\qquad
    \eta_i=\max\{|h_i|,H_i^{1/\omega_m}\}.
\]
The following elementary identity will also be used
after changes of variables. There are functions
$\beta(s,w)$, $E(s,w)$ bounded with their derivatives
such that, near the points in question,
\begin{align}
 T(s,w)-c(s)&=w\beta(s,w),\qquad
                      \beta\longrightarrow1/\lambda,
                      \label{e:offset}\\
 f(s,T(s,w))&=\sum_{j=0}^{m} c_j(s)
          (w\beta(s,w))^j+w^{m+1}E(s,w).
                      \label{e:taylor}
\end{align}
In fact $\beta$ is the average of $T_w(s,\theta w)$
for $0\le\theta\le1$. For $E$, use the integral
Taylor remainder in the original $t$-coordinate and
multiply by $\beta^{m+1}$. The bounds follow by
differentiation under the integral, separately for
each fixed order. These identities are for estimates.
No admission hypothesis on either integral is used.

\begin{lemma}[Size at a selected point]\label{e:height}
We have $|f(s_i,t_i)|=O(\eta_i^m)$. If
$h_i\ne0$ and $H_i^{1/\omega_m}/|h_i|\to0$, then
\[
        \frac{f(s_i,t_i)}{h_i^m}
                     \longrightarrow
                 \frac{\lambda^{1-m}}{m!}.
\]
At exact zeros with $h_i\ne0$ on a tail we must
have $H_i>0$ and $|h_i|=O(H_i^{1/\omega_m})$ on a tail.
\end{lemma}

\begin{proof}
In \eqref{e:taylor} use
$|c_j(s_i)|\le H_i^{(m-j)/\omega_m}$ for $j\le m-2$.
The degree $m-1$ is absent. This proves the size
bound and the limit. Failure of the last assertion
would give a subsequence satisfying the second one.
\end{proof}

\begin{example}[The scale of two merging roots]\label{e:merging}
Return to $f(L,y)=y^2-e^{-L}$ with selected points on
one of the two roots. Use $t=y$ as the transverse coordinate.
The new quantities have concrete values,
\[
 \begin{gathered}
  m=2,\quad K=2y,\quad c=0,\quad c_0=-e^{-L},
       \quad c_1=0,\quad c_2=1,\\
  \omega_m=4,\qquad H=e^{-2L},\qquad
  M=H^{1/4}=e^{-L/2},\qquad |h_i|=2M_i .
 \end{gathered}
\]
The graph $B_0$ has one fewer ordinary variable. There
the factorization of $H$ uses a monomial already present.
Reintroduce $y$, append $v$ and solve $K=Mv$ in $y$.
The selected inputs become $(L_i,\pm2)$, and the exact
map back to $(L,y)$ is $(L,v)\mapsto(L,Mv/2)$.
Its inverse derivative in the transverse direction costs
$2/M$. That is a fixed inverse power loss at accuracy
$\eta_i=2M_i$. Division by $M^2$ gives $v^2/4-1$.
The order at the selected ordinary limit drops from
two to one without changing the total dimension.
\end{example}

\begin{localfigure}
\begin{tikzpicture}[x=.85cm,y=.76cm,font=\small]
 \draw[->,Stone] (0,0)--(4.8,0) node[right] {$L$};
 \draw[->,Stone] (0,-1.6)--(0,1.8) node[above] {$y$};
 \foreach \n/\col in {1/Jade,-1/Ochre}{
  \draw[\col,thick,domain=0:4.4,samples=61]
               plot (\x,{\n*1.35*exp(-\x/2)});
 }
 \draw[->,Ink,thick] (5.65,0)--(7.35,0)
                         node[midway,above] {$v=2y/M$};
 \begin{scope}[shift={(8.5,0)}]
  \draw[->,Stone] (0,0)--(4.8,0) node[right] {$L$};
  \draw[->,Stone] (0,-1.6)--(0,1.8) node[above] {$v$};
  \draw[Jade,thick] (0,1.2) node[left] {$2$}--(4.4,1.2);
  \draw[Ochre,thick] (0,-1.2) node[left] {$-2$}--(4.4,-1.2);
 \end{scope}
\end{tikzpicture}
\caption{The branches $y=\pm M$ of Example~\ref{e:merging}
approach the derivative centre. Scaling the height $2y$
by $M$ separates the branches.}
\end{localfigure}

\subsubsection{A cubic worked by hand}

The following example anticipates the general calculation.
Take one free variable $x\to\infty$, two ordinary variables
$y,t\to0$, and set $M=e^{-x}$. Consider
\[
                 f=(t-y)^3-M^2(t-y)+y .
\]
At $x=\infty$ and $y=0$ the limiting equation in $t$
has a triple zero. Use the derivative of order two
$K=6(t-y)$ as a coordinate. On $K=0$ the lower
Taylor coefficients are $c_0=y$ and $c_1=-M^2$.
With $\omega_m=12$ the one function measuring both is
\[
                             H=y^4+M^{12}.
\]
Suppose first that $y_i/M_i^3$ stays bounded, where
$M_i=e^{-x_i}$. Write $y=M^3p$. This is an exact
ordinary solve for $y$ after adding $p$. The new
points use $p_i=y_i/M_i^3$. Pass to a subsequence
on which these values converge. On the centre we
have now factored $H=M^{12}(1+p^4)$ with a positive
unit. Off the centre put $t=y+Mv$, so $K=6Mv$ and
\[
                      f/M^3=v^3-v+p .
\]
Here $v$ is $1/6$ of the normalized height $K/M$.
The constant rescaling makes the cubic monic.
At an actual zero $v$ stays bounded by the cubic
equation. No value of $p$ gives a triple root.
At $p=2/(3\sqrt3)$ a double root remains at
$v=1/\sqrt3$. The argument has decreased the
order even though it has not made every root
simple. The transformation has nonzero Jacobian
$M^4$ in $(p,v)$ at each finite $x$.

If $|y_i|/M_i^3\to\infty$ the good scale of $t-y$
is $R_i=|y_i|^{1/3}$. Insert that width and fix
$\sigma=\operatorname{sgn}y_i$ along a subsequence.
Solve $y=\sigma R^3$, $t=y+Rv$ with the new
width function $R$. At the points the new equation
is $v^3-(M_i/R_i)^2v+\sigma=0$. Its limiting
polynomial $v^3+\sigma$ has a simple real zero.

There is a feature of this example that simplified
the first calculation. The formula for $M$ did
not depend on $t$. In a flag we could instead
have $Z=e^{x+t}$ and $M=e^{-Z}$. Now
\[
        \frac{M(x,t)}{M(x,0)}
                     =\exp\big(-e^x(e^t-1)\big).
\]
Even a shift $t=e^{-x/2}\to0$ makes this ratio
tend to zero. A shift of order $M(x,0)$ makes it
tend to one. On a graph with many solved
equations we have to find out which estimate
we can use for \emph{each divisor}. Moreover,
equations formed on the centre can miss the
selected points off it. Correcting those
equations without losing the decrease of
order is the purpose of the next proposition.

\subsubsection{Lifting a calculation from the derivative centre}

\begin{hypothesis}[Data for lifting from the centre]\label{e:liftdata}
On a designated graph $B$ let $(x,u,t)$ be independent
inputs, with $t$ a scalar ordinary coordinate, and put
$s=(x,u)$.
The function $f$ is admitted and bounded with its derivatives.
Its ordinary limit on the $t$-line through the base has
a zero of order $m\ge2$. Put $K=\partial_t^{m-1}f$.
The derivative centre $B_0$ is the graph of the solution
$t=c(s)$ of $K(s,t)=0$ near the ordinary base point.
At that point $K_t$ has limit $\lambda\ne0$.
At the selected $(s_i,t_i)$ put
\[
 h_i=K(s_i,t_i),\qquad H_i=H(s_i),\qquad
 \eta_i=\max\{|h_i|,H_i^{1/\omega_m}\}>0
\]
with $H$ from \eqref{e:mass}. Assume that $H_i$ is
visible or negligible relative to $\eta$ and that we
have a calculation for $H$ on $B_0$ at accuracy $\eta$
with the corresponding conclusion of
Proposition~\ref{e:two}. Write $\pi_0\colon B_{\rm low}\to B_0$
for the map from its final graph. In the visible
case every solve is exact and $\pi_0$ preserves
total dimension.
\end{hypothesis}

Here is what the calculation on the centre tells us.
In the visible case its factorization reads
\begin{equation}
                 H\circ\pi_0=M^{\omega_m} U,
                 \qquad M=m_{a/\omega_m},\quad U\to U_0>0 .
                 \label{e:Hunit}
\end{equation}
Here $a$ is the exponent returned by the calculation.
It is positive, since $H_i\to0$ and the points are
recovered exactly. Denote the value of $M$ at the
selected point on $B_{\rm low}$ by $M_i$. It is visible with
respect to $\eta$ and comparable to $H_i^{1/\omega_m}$.
The admitted functions on $B_{\rm low}$
\begin{equation}
        d_j=\frac{c_j\circ\pi_0}{M^{m-j}},
                       \qquad 0\le j\le m,
                       \label{e:oldcoef}
\end{equation}
are bounded with their derivatives. Indeed
$|d_j|^{\omega_m/(m-j)}\le U$ for $j\le m-2$, so
Lemma~\ref{e:jets} applies. In the negligible
case the calculation instead gives suppression of
$H\circ\pi_0$. Then $c_j\circ\pi_0$ is suppressed
for each $j<m$ by \eqref{e:mass}.

\begin{proposition}[Lifting the calculation]\label{e:reopen}
Assume Hypothesis~\ref{e:liftdata}. In the visible case
define $M_i$ by \eqref{e:Hunit} and pass to a
subsequence on which $h_i/M_i$ has a finite or
infinite limit. The three cases below are exhaustive.

There is a recorded calculation on $B$ starting with
$f$ and using accuracy $\eta$, after further
subsequences if needed. All its solves are
exact. Its map $\pi$ preserves total dimension and
does not increase ordinary dimension. It computes
a positive width $R$ which tends to zero, is a
monomial times a positive unit, and has selected
values comparable to $\eta_i$. In particular $R$
is visible relative to $\eta$. The admitted function
\[
                     F=\frac{f\circ\pi}{R^m}
\]
is bounded with its derivatives.
\begin{enumerate}
\item If $H_i$ is visible and $h_i/M_i\to v_0$
finite, there is a surviving ordinary coordinate
$v$ with limit $v_0$. On its line through the base
the limiting germ of $F$ is a polynomial of degree
$m$ with coefficient of degree $m-1$ zero and at
least one nonzero coefficient of degree $<m-1$.
Its order at $v_0$ is strictly less than $m$.
\item If $H_i$ is visible and $|h_i|/M_i\to\infty$,
then $F$ is a unit.
\item If $H_i$ is negligible relative to $\eta$,
then $F$ is a unit.
\end{enumerate}
\end{proposition}

\focus{Plan of the proof.}
There are two different uses of the lower equations.
We first correct their zeros while holding \emph{all original
inputs fixed}. This may require motion in extra free directions.
Only after choosing those points do we form a new graph by
solving equations in \emph{ordinary} directions. Here are the
steps, with the precision required of each.
\begin{enumerate}
\item Extend the undivided numerators from the centre
and approximate their old values to order $K^{n+1}$
(Lemma~\ref{e:extend} and \eqref{e:reverse}).
\item Choose a precision exponent $L$ to cover the
losses from the visible divisors. Then choose the
Taylor degree $n$ high enough to obtain this precision
after inverting the selected minor. Correct a square subsystem exactly at fixed
original inputs (Lemma~\ref{e:correct}). The residuals
of the other equations determine extra ordinary parameters.
\item Use the tower of slots from the lower calculation
over $B$. Prescribe $K$ by a new width or a bounded multiple
of the old one (Lemma~\ref{e:firstlift}). Repeat the lower
solves with the corrected equations (Lemma~\ref{e:repeat}).
Lemma~\ref{e:invertlift} proves local invertibility.
\item Compare the Taylor coefficients after division by
powers of the width (Lemma~\ref{e:coeff}). The final
calculation on p.~\pageref{pr:e:reopen} proves the three
conclusions from these comparisons.
\end{enumerate}

\begin{example}[An insertion, a correction and two solves]\label{e:nontrivial}
Use the family of saturated layouts. Take one
free node $x$, two ordinary inputs $y,t$
and the identity state. Consider
\[
       f(x,y,t)=t^2-(y+e^{-x})^2 .
\]
At $x_i\to\infty$ take $M_i=e^{-x_i^2}$,
$t_i=M_i$ and $y_i=M_i-e^{-x_i}$.
These are exact zeros. We will deliberately use
an insertion whose value depends on $t$. This
will let us see which coordinate has to move
when we lift the calculation from $t=0$ to $t=t_i$.

\focus{The lower calculation.}
Here $K=2t$, the centre is $t=0$, and
$H=(y+e^{-x})^4$ with $H_i=M_i^4$.
The accuracy of the lower calculation is
$\eta_i=2M_i$. The width $M_i$ is smaller
than any fixed positive power of $e^{-x_i}$.
We use the freedom in Definition~\ref{e:layout}(3)
to choose an insertion by hand. The elementary
choice would give width $e^{-\xi}$ everywhere.
We want the width to change away from $t=0$.
Insert a free node $\xi$ at $\xi_i=x_i^2$,
with width function
\[
                     R_{\rm old}=e^{-\xi-t}.
\]
Both nodes are free, so $\xi_i/x_i\to\infty$
gives the required order and there are no
dependent identities to check for saturation.
The projection forgets $\xi$, leaving the
ambient coordinates $x,y,t$ unchanged. In the
slot direction $\partial_\xi(-\log R_{\rm old})=1$.
At the centre its width has the prescribed
value $M_i$. There solve
$y+e^{-x}-R_{\rm old}=0$ in $y$. This equation
is a permitted recorded field, with slope one.
It recovers $y_i$ and gives the factorization
$H=e^{-4\xi}$. The lower map is
$(x,\xi)\mapsto(x,e^{-\xi}-e^{-x})$. It has
an inverse derivative of size $O(1/M_i)$
at the selected points. We have added one
independent slot $\xi$ and made one solve in $y$,
so $e=1$ and $k=1$.

\focus{The correction.}
On the full lower space the numerator is
$N_1=y+e^{-x}-e^{-\xi}$. Its extended
formula is $N_1^{\rm ext}=y+e^{-x}-e^{-\xi-t}$.
The minor in the extra direction is
$\partial_\xi N_1=M_i$ at the full point.
Choose an integer $n\ge1$ and write
$P_n(t)=\sum_{j=0}^n t^j/j!$.
The Taylor formula \eqref{e:reverse}
gives the approximation
\[
        N_{1,n}=y+e^{-x}-e^{-\xi-t}P_n(t).
\]
At the original $t_i$ this has a nonzero
residual $M_i(1-e^{-t_i}P_n(t_i))$.
Keep $x_i,y_i,t_i$ fixed and put
\[
           \widetilde\xi_i=\xi_i+\log(e^{-t_i}P_n(t_i)).
\]
Then $N_{1,n}=0$ exactly. The change
$\widetilde\xi_i-\xi_i=O(M_i^{n+1})$
is of the order of the residual divided by
the minor $M_i$. For any prescribed $L$
we can take $n\ge L$ to make the change
$o(\eta_i^L)$. The new free anchor still
projects to $x_i$, so we can activate this
insertion on the original graph.

\focus{The upper calculation.}
The lower factorization supplied the monomial
$M=e^{-\xi}$. Append $v$, solve $2t=Mv$
in $t$ and then $N_{1,n}=0$ in $y$. The
resulting formulas are
\[
       t=Mv/2,\qquad y=M e^{-t}P_n(t)-e^{-x}.
\]
At $\xi=\widetilde\xi_i$, choosing
$v_i=2t_i e^{\widetilde\xi_i}\to2$
recovers both original ordinary values. At
fixed $x$ the determinant of the map
$(\xi,v)\mapsto(y,t)$ is
$-M^2 e^{-t}P_n(t)/2$. Thus the change
is locally invertible. All entries of its
differential are bounded, and at the selected inputs
$M\sim M_i$, so its inverse norm is bounded
by a fixed inverse power of $\eta_i$, as in
\eqref{e:immersion}. The divided equation
is
\[
          f/M^2=v^2/4-(e^{-t}P_n(t))^2 .
\]
Its limit on the $v$-line is $v^2/4-1$,
of order one at $v=2$. The inverse minor,
the motion of the free slot and the
order drop are all visible in this
example.
\end{example}

\begin{symbols}{How the notation of Table~\ref{tab:elimkey} applies to this example}
$k,\ e,\ I$ & One lower solve, one added slot $\xi$, one selected row. Thus $k=e=1$ and $I=\{1\}$.\\
$P,\ p_i,\ \widetilde p_i$ & $P$ forgets $\xi$. The two points differ only in $\xi$ and both project to $(x_i,y_i)$.\\
$N_1,\ N_1^{\rm ext},\ N_{1,n}$ & Lower numerator, its extension off $t=0$, and its approximation by the Taylor formula at height zero.\\
$M,\ R_{\rm old},\ R$ & At $t=0$ the inserted $R_{\rm old}$ equals $M$. For the solve in $t$ the width $R=e^{-\xi}$ is independent of $t$.\\
$L,\ n$ & An accuracy exponent is prescribed first. Taking $n\ge L$ makes the change in $\xi$ smaller than order $\eta_i^L$.\\
\end{symbols}

\paragraph{The two independent spaces}

For the general proof let $p_i$ be the full
points of the lower calculation in $W$.
In the notation of Lemma~\ref{e:rows} these
are $\iota_k(p_i^{\rm fin})$. Project a variable
point $z\in W$ to the original centre inputs
$s=Pz$. If $H_i$ is visible, the lower
calculation preserves dimension and is exact,
so $k=e$ and $Pp_i=s_i$. If $H_i$ is
negligible, $k\ge e$ by Lemma~\ref{e:minor}.
Then Lemma~\ref{e:compose}(1) guarantees exact
free projection, but allows negligible ordinary
displacement in $Pp_i-s_i$.

The same enlarged layout is used on the independent
space $(z,t)$. Its physical input now uses
$S(Pz,t)$ where the input on $W$ used
$S(Pz,c(Pz))$. All extra ordinary slots are
unchanged. We put hats on quantities such as
$\widehat m_a$ when using this physical input.
In particular
\[
                   \widehat m_a(z,c(Pz))=m_a(z).
\]
Here $m_a(z)$ uses the enlarged layout over the
centre, before any solves from the lower record.
The same convention applies to all inserted
widths. Replacing $c(Pz)$ by a nearby $t$ may
change even a dependent node of the old layout.

At this point we use just the analytic formulas for the
nodes and the thick representatives of $f,S,c$. The two
spaces have the same enlarged free inputs and the states
are bounded with their derivatives. Thus the estimates
of Lemma~\ref{e:weight} apply in both spaces about the
reference inputs, before there is any admission claim
on the upper space. The equations from the lower solves
will enter the upper calculation only through their
undivided numerators.

\begin{lemma}[Extending a numerator]\label{e:extend}
Each $N_j(z)$ is the restriction at $t=c(Pz)$ of
a bounded expression $N_j^{\rm ext}(z,t)$ with bounded
derivatives. It can be computed on the upper
independent space from $f$, nonnegative monomials,
earlier widths and ordinary coordinates by
differentiation, ring operations and division
only by units.
\end{lemma}

\begin{proof}
The input $H(Pz)$ extends by the formula
\eqref{e:mass}, using the derivatives at $(Pz,t)$
in place of those at the centre. Widths and
monomials extend by their hatted versions.
Each ordinary affine coordinate extends by
ignoring $t$. Write $K$ also for $K(Pz,t)$.
For a derivative in direction $d$ of $W$ use
the upper operator
\[
             \partial_d-\frac{\partial_d K}{K_t}\partial_t.
\]
On the centre this differentiates the restriction
by the implicit differentiation formula. It uses
only the unit $K_t$ as an additional divisor.
Induction on the undivided expression proves the
claim, with all bounds following from
Lemmas~\ref{e:jets} and~\ref{e:weight}.
\end{proof}

\paragraph{Taylor expansion to height zero}

For an integer $n\ge1$, compute on the upper
independent space
\begin{equation}
  N_{j,n}=\sum_{\ell=0}^n
          \frac{(-K)^\ell}{\ell!}
          \left(\frac{1}{K_t}\partial_t\right)^\ell N_j^{\rm ext} .
          \label{e:reverse}
\end{equation}
Taylor's formula for $w\mapsto N_j^{\rm ext}(z,T(Pz,w))$,
expanded at $w=K(Pz,t)$ and evaluated at $0$, gives
\begin{equation}
           N_{j,n}(z,t)-N_j(z)
                  =K(Pz,t)^{n+1}E_{j,n}(z,t),
           \label{e:remainder}
\end{equation}
where $E_{j,n}$ is bounded with its derivatives.
Indeed the integral remainder uses the
$(n+1)$st derivative in $w$, evaluated between
$K$ and zero. The inverse $T$ has the required
bounds by Lemma~\ref{e:solve}. For each fixed $n$
and derivative order all these estimates hold on
thick neighbourhoods. The constants are allowed
to grow with $n$.

There is a useful distinction between derivatives
of \eqref{e:remainder} in independent variables
and derivatives \emph{after} prescribing $K$.
In the independent space an arbitrary derivative
can remove a power of $K$. If $K$ is prescribed
as a small weight times a bounded parameter, then
every fixed derivative of the prescribed value
will be $O_\ast(\eta)$, in the exponent notation of
Section~\ref{e:chapter}. The remainder in
\eqref{e:remainder} will then have jet estimate
$O_\ast(\eta^{n+1})$ in every order. This permits a
single finite $n$ to work for the entire argument.

\paragraph{Fixing the accuracy before choosing the new graph}

For the ordered row denominators in
Lemma~\ref{e:rows}, choose numbers $q_j>0$ with
\[
                    m_{a_j}(p_i)\ge\eta_i^{q_j}.
\]
In the visible case choose $q_*>0$ with
$M_i\ge\eta_i^{q_*}$. In the negligible case
put $q_*=1$. Choose an integer $L$ so large that
\begin{equation}
          L-\sum_{j=1}^k q_j
                      > m\max(1,q_*)+2 .
          \label{e:accuracy}
\end{equation}
The $q_j$ will pay for division by the row
denominators. The remaining accuracy pays for
division of the Taylor coefficients by powers
of a width. The choice uses only the lower
calculation and the two numerical sequences
$h_i,H_i$.

\begin{lemma}[Simultaneous correction]\label{e:correct}
For a sufficiently large fixed $n>L$ there are
points $\widetilde p_i$ in $W$ such that
\begin{align*}
 P\widetilde p_i&=s_i,\qquad
   \|\widetilde p_i-p_i\|=O(\eta_i^{L+1}),\\
 N_{j,n}(\widetilde p_i,t_i)&=0
                               &&(j\in I),\\
 N_{j,n}(\widetilde p_i,t_i)&=O(\eta_i^{L+1})
                               &&(j\notin I).
\end{align*}
The selected minor of the first set of equations
in $\ker P$ still has inverse bounded by a fixed
inverse power of $\eta_i$.
\end{lemma}

\begin{proof}
First move the ordinary coordinates of $p_i$ by
a negligible amount to get a point $p_i^*$ with
$Pp_i^*=s_i$. This step is unnecessary in the
visible case. The original rows vanish at $p_i$.
Their values and the changes of their derivatives
at $p_i^*$ are negligible by their uniform
derivative bounds. On the affine space
$p_i^*+\ker P$ with $t=t_i$, $K$ is constant
equal to $h_i$. By \eqref{e:remainder}, the
change from $N_j$ to $N_{j,n}$ and its first
derivative along this space are $O(\eta_i^{n+1})$
uniformly on balls shrinking to $p_i^*$.

Let $J_i$ be the inverse of the selected minor
for the vector of numerators $N_I$ at $p_i$, with $\|J_i\|\le\eta_i^{-q_{\rm inv}}$.
Choose $q_{\rm ball}>\max(q_{\rm inv}+1,L+1)$ and
$n>q_{\rm ball}+q_{\rm inv}+1$.
On the closed ball of radius $\eta_i^{q_{\rm ball}}$ about
$p_i^*$ in the affine space use the map
\[
              z\longmapsto z-J_i N_{I,n}(z,t_i).
\]
Its derivative has norm $o(1)$ by the bounds
just obtained and the second derivative bounds
for $N_I$. The displacement of the contraction map at the centre of
the ball is $o(\eta_i^{q_{\rm ball}})$. Thus it is a
contraction into the ball and has a fixed point.
The same derivative estimate, or the geometric
series for the perturbed inverse, proves the
minor bound there. All remaining rows have
the stated size by the value estimates and
bounded first derivatives. This also proves
the assertion for the empty minor.
\end{proof}

\subsubsection{Solving first for the transverse coordinate}

\begin{lemma}[First solve in the lift]\label{e:firstlift}
Assume Hypothesis~\ref{e:liftdata} in any of the
three cases of Proposition~\ref{e:reopen}. Let $P$ be
the projection from the enlarged space $W$ to the original
$s$-space, $I$ the indices of the selected rows, $L$
an accuracy satisfying \eqref{e:accuracy}, and
$n,\widetilde p_i$ as in Lemma~\ref{e:correct}.
Write $z\in W$.
The tower used on $B_0$ can be activated over
$B$ at the corrected inputs $(\widetilde p_i,t_i)$
in the sense of Definition~\ref{e:protocol}(3c).
On the subsequence obtained by activation, a regular
solve for $t$ recovers the original $t_i$ at each
retained input. Its graph has the following properties.
\begin{enumerate}
\item In case 1, $K=Rv$ for $R=\widehat M$ and
an added ordinary parameter $v\to v_0$ at the samples.
In cases 2 and 3, $K=\sigma R$ with $\sigma=\pm1$
and a new width $R$ of selected value $|h_i|$.
\item The selected values of $R$ are comparable to $\eta_i$.
The jets of $R$, $K$ and $t-c(Pz)$ are $O_\ast(\eta)$.
\item Only case 3 can have indices $j\notin I$.
Each then has an additional ordinary parameter $v_j$,
with selected values, for all sufficiently large $i$,
$v_{j,i}=N_{j,n}(\widetilde p_i,t_i)/\eta_i^L\to0$.
The new numerators
\begin{equation}
 \widetilde N_j=
 \begin{cases}
   N_{j,n}(z,t),& j\in I,\\
   N_{j,n}(z,t)-R^L v_j,& j\notin I
 \end{cases} \label{e:newrows}
\end{equation}
vanish at the corrected selected points. Their jets
there differ from those of $N_j(z)$ by $O_\ast(\eta^L)$.
\end{enumerate}
\end{lemma}
\begin{proof}

We check the data for activation explicitly. The graph
to be enlarged is $B$, with independent inputs $(s,t)$.
Lemma~\ref{e:towersused} gives a single tower
for all the insertions recorded on $B_0$.
Both graphs have the same starting layout and free anchors.
Write the corrected point of $W$ as
\[
 \widetilde p_i=(\widehat x_i,u_i,z_i',v_i'),
 \qquad P\widetilde p_i=(p\widehat x_i,u_i)=s_i .
\]
Here $z'$ denotes ordinary slots of the enlarged layout
and $v'$ the parameters absent from the state. By
Definition~\ref{e:graph}(1) and the tower construction
of Lemma~\ref{e:towersused} the free part of $p_i$ is
the last layout's free anchor. By Lemma~\ref{e:correct}
the change to $\widehat x_i$ is $O(\eta_i^{L+1})$,
and $z_i',v_i'$ retain their finite limits. Thus
Definition~\ref{e:protocol}(3c), followed by (3b)
for $v'$, gives a graph through $(\widetilde p_i,t_i)$
with ambient state $(S(Pz,t),z')$. Its algebra contains
the pullbacks from $B$. In particular $t$ is independent
again. No divided function from $B_{\rm low}$ has been extended.

At $p_i$ the old ambient state was
$(S(Pp_i,c(Pp_i)),z'(p_i))$. Since $Pp_i-s_i$ is
negligible, \eqref{e:offset} gives
$t_i-c(Pp_i)=O(\eta_i)$. Bounded first derivatives
of $S$ therefore make the change of the entire ambient
input $O(\eta_i)$. The old widths and monomials are
the same functions of this input by
Definition~\ref{e:tower}. The numerical width values
may change. Applying Lemma~\ref{e:relative} to each
visible width shows that its new value divided by its
old value tends to one. This proves the visibility
required in Definition~\ref{e:calculation}(2).
In the visible case it also proves
\begin{equation}
             \widehat M(\widetilde p_i,t_i)/M_i\to1 .
             \label{e:ratio}
\end{equation}
On this graph we have the pullback of $f$, all
hatted monomials, and the earlier widths evaluated
at the new state. We can differentiate in every
independent direction and use $1/K_t$ since
$K_t\to\lambda\ne0$. Lemma~\ref{e:extend}
and \eqref{e:reverse} thus compute each $N_{j,n}$
by recorded operations. Each occurrence of an earlier
node is its exact function of the new inputs.

There are two choices for the first solve.
\begin{enumerate}
\item In case 1 of Proposition~\ref{e:reopen}
take $R=\widehat M$. Append an ordinary parameter
$v$ with selected values
$v_i=h_i/\widehat M(\widetilde p_i,t_i)$.
These tend to $v_0$ by \eqref{e:ratio}. Solve
\begin{equation}
                        K-Rv=0
                        \label{e:vpivot}
\end{equation}
in $t$.
\item In cases 2 and 3 we have $\eta_i=|h_i|$
eventually. In case 2, \eqref{e:Hunit} gives
$H_i^{1/\omega_m}\asymp M_i$ and $|h_i|/M_i\to\infty$.
So $|h_i|$ is the larger entry in the maximum
defining $\eta_i$. In case 3 this follows because
otherwise $H_i=\eta_i^{\omega_m}$ infinitely often.
Discard the finite initial segment and take a
subsequence with constant sign
$\sigma=\operatorname{sign}h_i$. Insert the
width with selected values $|h_i|$, denote it
by $R$. In case 3, Lemma~\ref{e:correct} bounds
each unselected row by $O(\eta_i^{L+1})$. Thus
$v_{j,i}=O(\eta_i)$, and by
Definition~\ref{e:protocol}(3b) we append all the
ordinary parameters $v_j$ of item~3. In both cases solve
\begin{equation}
                         K-\sigma R=0
                         \label{e:wpivot}
\end{equation}
in $t$.
\end{enumerate}
In case 1 the full input is $(z,t,v)$ with
$z\in W$. In cases 2 and 3 the new width
requires one slot, which may be free or
ordinary. Split its projection linearly so
that we can still vary $t$ at fixed $z$
and fixed new slot. In case 3 hold the
added parameters $v_j$ fixed as well.
This is the meaning of the $t$-direction
in the first solve. In all later solves
any new free slot stays independent.

Both equations have zero value at the chosen
points. Their partial derivative in $t$ tends to
$\lambda$ because every fixed derivative of $R$
tends to zero by Lemma~\ref{e:weight}.
They admit the solve of Lemma~\ref{e:solve},
during which the points are recovered exactly.
On the solution graph the value of $R$ at the
points is comparable to $\eta_i$ in all three
cases. In case 1 use \eqref{e:Hunit} and the
boundedness of $h_i/M_i$. It follows by
Lemma~\ref{e:relative}, the chain rule and the
solve estimates that $R$ and $K$ on this graph
have jets $O_\ast(\eta)$. In particular the
restored $t$ differs from $c(Pz)$ by
$O_\ast(\eta)$ in jets by \eqref{e:offset}.

For $j\in I$ the numerators \eqref{e:newrows}
vanish by Lemma~\ref{e:correct}. For $j\notin I$
the equality $R=\eta_i$ at the sample gives
$R^L v_{j,i}=N_{j,n}(\widetilde p_i,t_i)$ there.
Thus the remaining equations are exact as well.
On the first
solution graph we have, in jets there,
\begin{equation}
             \widetilde N_j-N_j(z)=O_\ast(\eta^{L}).
             \label{e:rowclose}
\end{equation}
Use \eqref{e:remainder} and the product rule
on $K^{n+1}$ and $R^L$. This estimate for
all fixed orders was obtained after fixing
$L$ and $n$.
\end{proof}

\subsubsection{Repeating the ordered solves}

There are two precision requirements in this step.
The denominators evaluated using the hatted nodes
are close \emph{relatively} to those at the
centre. Their relative error may be much larger
than the required error of the solution graph.
To compare the solutions we will use a common
denominator in both equations. Multiplication
by a nonvanishing analytic germ preserves a
solution germ exactly.

\begin{lemma}[Repeating regular equations]\label{e:repeat}
On the first solution graph the equations
$\widetilde N_j/\widehat m_{a_j}=0$, $j=1,\ldots,k$,
admit successive regular solves in the ordinary directions
$t_1,\ldots,t_k$ of Lemma~\ref{e:rows}. Each equation
is restricted to the graph of the preceding solves.
Each solve recovers the selected points exactly.

For $0\le j\le k$, let $A_{\rm low}^{(j)}$ and
$A_{\rm up}^{(j)}$ map the remaining independent inputs to
their coordinates in $W$ after $j$ lower and repeated
solves, respectively. The upper map omits the output $t$
of Lemma~\ref{e:firstlift}. Both maps use the same
increments of the surviving coordinates. The lower
origin is the projection of $p_i$ and the upper origin
is the projection of $\widetilde p_i$. The lower map
is constant in the additional upper coordinates.
At zero increment,
\[
 A_{\rm up}^{(j)}-A_{\rm low}^{(j)}
        =O_\ast(\eta^{b_j}),\qquad
 b_j=L-\sum_{\nu=1}^j q_\nu .
\]
Thus the estimate compares values and every fixed
derivative, including derivatives in the extra coordinates.
\end{lemma}

\begin{proof}
In each comparison take the lower free
coordinates and surviving ordinary coordinates
at their reference values, namely the
corresponding projections of $p_i$. Take their
upper counterparts at the projections of
$\widetilde p_i$. Use a fixed linear splitting
for any additional free coordinate. Identify
the increments of the old coordinates on
the two sides and let the new coordinates
vary on the upper side only. In particular
the two coordinate origins in this comparison
are allowed to have different free inputs.

At step $j$ abbreviate $A_{\rm low}^{(j-1)}$ and
$A_{\rm up}^{(j-1)}$ to $A_{\rm low}$ and $A_{\rm up}$.
Their values at zero are $p_i$ and
$\widetilde p_i$. Their derivatives of every
positive order are bounded. Initially the maps
are affine and the estimate with $b_0=L$
holds by Lemma~\ref{e:correct}. Assume the
estimate with $b_{j-1}$.

Write $N^0=N_j\circ A_{\rm low}$ and let $N^1$ be
$\widetilde N_j$ read after the upper solves.
By the chain rule, \eqref{e:rowclose} and
the bounds on the derivatives of $N_j$,
\[
                   N^1-N^0=O_\ast(\eta^{b_{j-1}})
                          \quad\hbox{in jets}.
\]
For the use of these bounds at two arguments,
integrate one more derivative of $N_j$ along
the segment between the arguments. This
segment lies in its thick domain.

Let $m_{\rm low}=m_{a_j}\circ A_{\rm low}$ be the reference
divisor and $m_{\rm up}$ the upper divisor
$\widehat m_{a_j}$ after the preceding solves.
The corresponding two physical inputs in the
old enlarged layout differ by $O_\ast(\eta)$ in
jets. In fact their $W$-inputs differ by
$O_\ast(\eta^{b_{j-1}})$, and the extra displacement
in $t$ from the derivative centre is
$O_\ast(\eta)$ in jets. The starting state is
bounded with its derivatives. The unchanged
old nodes allow both weights to be evaluated
by the same layout formula. Hence
Lemma~\ref{e:relative} gives
\begin{equation}
      m_{\rm low}/m_{\rm up}=1+O_\ast(\eta),\qquad
      1/m_{\rm low}=O_\ast(\eta^{-q_j})
                  \quad\hbox{in jets}.           \label{e:rowweight}
\end{equation}
In particular the upper divisor is visible.

For the comparison of solutions put
\[
                   G^0=N^0/m_{\rm low},\qquad
                   G^*=N^1/m_{\rm low}.
\]
Then $G^*-G^0=O_\ast(\eta^{b_j})$ in jets. The
admitted equation on the actual upper
graph is $G^1=N^1/m_{\rm up}=(m_{\rm low}/m_{\rm up})G^*$.
The lower equation $G^0$ has bounded jets
and a nonzero limiting $t_j$-slope. Thus
the actual upper equation has bounded jets
at the selected points, value zero there
and the same limiting slope. The first
equality in \eqref{e:rowweight} suffices
for this conclusion. Lemma~\ref{e:test}
gives boundedness and the required limits
on the graph, so that Lemma~\ref{e:solve}
and the algebra rule for a regular solve
apply. The chosen upper points are on
this solution by uniqueness.

For the estimate on the restored coordinate
use $G^*$, which has the same local zero set as
$G^1$. Both $G^0$ and $G^*$ vanish at their
coordinate origins. The solution increments
there are zero. The derivative of the
solution of order $d\ge1$ is obtained by
dividing by the $t_j$-slope a polynomial
in the derivatives of the equation through
order $d$ and derivatives of the solution
of order $<d$. This follows by differentiating
the identity on the graph and separating the
term with the highest derivative. Slopes stay
bounded away from zero. Induction on $d$
shows the two solutions differ by
$O_\ast(\eta^{b_j})$ in jets. In absolute coordinates
their values differ by $O(\eta_i^{L+1})$
by the correction estimate. Substitution
in $A_{\rm low},A_{\rm up}$ gives the new maps to $W$
with the asserted accuracy. This proves
the induction on $j$.
\end{proof}

The auxiliary quotient $G^*$ uses the denominator
from the lower graph, in coordinates centred at $p_i$.
We use $G^*$ only for estimates of derivatives. The
actual equation is always $G^1=0$ with Taylor degree
$n$ fixed independently of $i$. Its formula belongs
to the algebra on the new graph.

\begin{lemma}[Local invertibility after lifting]\label{e:invertlift}
Under the hypotheses of Lemma~\ref{e:firstlift},
complete the $k$ solves of Lemma~\ref{e:repeat}.
Projection $\pi$ from the resulting graph to the
original independent inputs $(s,t)$ recovers each
late selected point. It preserves total dimension and
is a local diffeomorphism at these points, with
inverse differential bounded by a fixed inverse
power of $\eta_i$. The ordinary dimension does not increase.
\end{lemma}
\begin{proof}

The independent variables added to the upper
starting graph are the $e$ extra coordinates
in $W$, the one coordinate for $v$ or for
the inserted width, and the $k-e$ parameters
$v_j$ for the residual equations $j\notin I$.
Only case~3 can have $k>e$. There are $k+1$
of them. Exactly $k+1$ ordinary variables
have been solved for. This proves equality
of total dimensions and the required bound
on ordinary dimension.

Let $\pi$ be the resulting projection to
$(s,t)$. We check \eqref{e:immersion} on
the final graph. In the full independent
space take the original variables fixed
and split the extra directions into the
$e$ old ones, the one new direction and
the $v_j$-directions. Order the equations
as follows.
\begin{enumerate}
\item Take $N_{I,n}=0$, with $t$ still an
independent variable. These rows depend on
none of the last directions. Their derivative
in the old extra directions has an inverse with norm at most a fixed
inverse power of $\eta_i$, by Lemma~\ref{e:correct}.
\item Use \eqref{e:vpivot} or
\eqref{e:wpivot}. At fixed previous
inputs the derivative in the new direction
has magnitude $R$ in the parameter case.
In the slot case it has magnitude at least
$c_*>0$ times $R$ in a unit kernel direction,
by the slot derivative bound in
Definition~\ref{e:layout}. Indeed the old
graph state is then fixed, so varying the
slot lifts linearly to the kernel of the
ambient projection. This equation does not
use any $v_j$ with $j\notin I$.
\item For $j\notin I$ use
$N_{j,n}-R^L v_j=0$. Their derivative in
these $v_j$ is $-R^L$ times the
identity.
\end{enumerate}
All off-diagonal derivatives in this
triangular matrix are bounded. Since the
width is visible, the inverse norm is at
most a fixed inverse power of $\eta_i$.
Derivatives in original directions are
also bounded, taking a fixed linear lift.
For a tangent vector to the final graph
the derivative of every row is zero.
Subtract the lift of its original projection
and apply this inverse bound to its extra
component. Its full norm is thus at most
a fixed inverse power of $\eta_i$ times
the norm of its projection. The surviving
coordinates are read by a fixed affine
projection from the full space. This
proves \eqref{e:immersion} for their
parametrization. In particular $\pi$ is
a local diffeomorphism at the selected
points. All formulas defining the solves
are among the operations of
Definition~\ref{e:calculation}.
\end{proof}

\subsubsection{The coefficients after the lift}

Write $\pi=(s',t')$ on the new final graph
and set
\[
                  D_j=\frac{c_j(s')}{R^{m-j}},
                        \qquad 0\le j\le m .
\]
Here $s'$ is the map to the original
$s$-variables. These particular quotients
are used in estimates. We have no need to
assume that the functions evaluated on
the derivative centre extend as admitted
functions of $(s,t)$.

\begin{lemma}[Comparison of coefficients]\label{e:coeff}
In case 1 the jets of $D_j$ at the new
points differ by $o(1)$ in every fixed order
from those of $d_j$ in \eqref{e:oldcoef}
at the old points, with $v$ an inert argument
in the old function. In cases 2 and 3 all
fixed jets of $D_j$ for $j<m$ tend to zero.
In all cases $D_m$ has bounded jets and
value tending to $\lambda/m!$.
\end{lemma}

\begin{proof}
On the two final graphs take increment
coordinates as in Lemma~\ref{e:repeat}.
The new map $s'$ and the reference map
$\pi_0$ to the centre inputs differ by
$O_\ast(\eta^{b_k})$ in jets, since $P$ is linear.
The same estimate holds for
$c_j(s')-c_j\circ\pi_0$ by the derivative
bounds and the chain rule. In cases 1 and 2
use first the reference weight $M$ of
\eqref{e:Hunit}. Division by $M^{m-j}$
costs at most $(m-j)q_*$ in the exponent
by Lemma~\ref{e:relative}. The remaining
exponent is positive by \eqref{e:accuracy}.
Replacing $M$ by the corresponding hatted
weight introduces a factor $1+O_\ast(\eta)$
in jets, exactly as in
\eqref{e:rowweight}. The reference quotient
$d_j$ has bounded jets. This proves
the asserted comparison with denominator
$\widehat M^{m-j}$.

In case 1 this is the required denominator.
In case 2, $\widehat M/R\to0$ at the selected
points by \eqref{e:ratio}. This ratio is an
exponential of an affine ordinary function
times a monomial on the enlarged layout.
Its exponent must be positive, by its limit
at the points. Hence the ratio and all fixed
derivatives tend to zero by
Lemma~\ref{e:weight}. Multiply by
$(\widehat M/R)^{m-j}$.

In case 3, the old jets for $j<m$ are
negligible by suppression. Thus the new
undivided jets are $O_\ast(\eta^{b_k})$.
The width equals $\eta_i$ at the selected
points and division by $R^{m-j}$ costs
at most $m-j$ in the exponent.
Again \eqref{e:accuracy} leaves a positive
exponent. The statement about $D_m$
follows directly from the bounds for
$c_m$ and the fact that $s'$ sends the
selected points exactly to $s_i$.
\end{proof}

\begin{proof}[Completion of Proposition~\ref{e:reopen}]
\leavevmode\phantomsection\label{pr:e:reopen}%
By Lemmas~\ref{e:firstlift} and~\ref{e:repeat} all
solves recover their selected points. Lemma~\ref{e:invertlift}
gives the required dimensions and the bound in
\eqref{e:immersion}. It remains to identify the
ordinary limit of the divided equation.
Write $V=v$ in case 1 and $V=\sigma$
in cases 2 and 3. We have $K\circ\pi=RV$
as an exact germ identity, so
\eqref{e:taylor} gives
\begin{equation}
 F=\sum_{j=0}^m D_j V^j\beta(s',RV)^j
               +R V^{m+1} E(s',RV).
               \label{e:divided}
\end{equation}
The last term tends to zero in every fixed
jet by the width estimates and the bounds
on all the other factors. All jets of
the sum at the selected points are bounded
by Lemma~\ref{e:coeff}. The left side,
a recorded field on the new graph, is
admitted. By Lemma~\ref{e:test} it is
bounded with its derivatives and has an
analytic ordinary limit.

In cases 2 and 3 the value at the base
of this limit is
$\sigma^m\lambda^{1-m}/m!$, which is
nonzero. In case 1 let $d_j^0$ be the
limit of $d_j$ at the old base. The
lower coefficient $d_j$ is independent of the
extra argument $v$. Hence every positive-order
derivative of $D_j$ in $v$ tends to zero by
Lemma~\ref{e:coeff}. Likewise the lower map
to the centre inputs ignores $v$. By
Lemma~\ref{e:repeat} the derivatives of $s'$
in $v$ of positive order tend to zero.
All fixed derivatives of $RV$ tend to zero,
including its value. In the chain rule for
$\beta(s',RV)$ every positive-order derivative
in $v$ therefore has a factor tending to zero.
The other factors are bounded by \eqref{e:offset},
which also gives $\beta(s',RV)\to1/\lambda$.
Consequently all derivatives in $v$
of the limiting equation at the base
are the derivatives at $v_0$ of
\[
                 P_0(v)=\sum_{j=0}^m
                        d_j^0(v/\lambda)^j .
\]
Analyticity identifies the germ on the
line through the base with this polynomial.
Its coefficient of degree $m$ is
$\lambda^{1-m}/m!$, and $d_{m-1}^0=0$.
Moreover \eqref{e:Hunit} gives
\[
        \sum_{j=0}^{m-2}(d_j^0)^{\omega_m/(m-j)}
                              = U_0>0.
\]
If the order at $v_0$ were $m$, then
$P_0$ would be a constant times
$(v-v_0)^m$. Its missing degree $m-1$
would force $v_0=0$, contrary to the
last displayed equality. This proves
the strict decrease of order and
completes all three constructions.
\end{proof}

\source{Hilbert16/Insertion/First/Mass.lean, Calibrate.lean, Replay.lean}
\source{Hilbert16/Insertion/Plan/Controls.lean, Correct.lean, Lift.lean}
\source{Hilbert16/Insertion/First/Return.lean, Reopening.lean}

\subsection{Induction on dimension and order of vanishing}
\label{e:induct}

\subsubsection{The auxiliary induction}

The following scheme specifies where
Proposition~\ref{e:reopen} can be used. Write
$\mathcal P_d$ for the assertion of Proposition~\ref{e:two}
for every graph of ordinary dimension at most $d$ and
every accuracy sequence. Write $\mathcal P_{d,m}$ for
the same assertion when the ordinary limit of $f$
has finite order $m$ at the base along a specified
ordinary line. At $m=0$ the requirement is just a
nonzero limiting value. No line is needed. The scheme is
\begin{equation}\label{e:scheme}
 \begin{aligned}
  \mathcal P_{d'}\ (d'<d),\quad
  \mathcal P_{d,j}\ (j<m) &\ \Longrightarrow\ \mathcal P_{d,m},\\
  \mathcal P_{d,m}\ \text{for every }m
                &\ \Longrightarrow\ \mathcal P_d .
 \end{aligned}
\end{equation}
We call the induction on ordinary dimension $d$ the
outer induction and the induction on vanishing order
$m$ at fixed $d$ the inner induction.
In the first implication, the lower calculation for the
mass $H$ is supplied by $\mathcal P_{d-1}$. It is exactly
the hypothesis of Proposition~\ref{e:reopen}. In the
second implication we divide by a leading monomial if
its values are visible. The resulting limit has a line
of finite order or a nonzero value. Thus the proof of
the unrestricted assertion at $d$ comes \emph{after}
all its finite-order cases.

\begin{proof}[Proof of Proposition~\ref{e:two}]
\leavevmode\phantomsection\label{pr:e:two}%
Fix $d\ge0$ and assume $\mathcal P_{d'}$ for every $d'<d$.
For the first implication of \eqref{e:scheme}, use strong
induction on $m$. At order zero $f$ is itself a unit.
The identity calculation factors it with $m_0=1$.
If there are no ordinary variables, a nonzero
ordinary limiting germ is a nonzero constant.
The part of the argument for a general bounded
field below will therefore need only this
order-zero case in dimension zero.

\medskip
\noindent\emph{Order one.}
Write the given direction as a coordinate $t$ and
put $s=(x,u)$ for the other variables. The function
$f$ tends to zero at the base and $f_t$ has a
nonzero limit. If $f(s_i,t_i)$ is negligible,
solve $f=0$ and discard $t$. By the mean value
theorem with $|f_t|$ bounded below, the change in
$t_i$ is negligible. The inclusion of the graph
has a fixed linear left inverse given by projection.
The restricted field is zero.

If $f(s_i,t_i)$ is visible, retain its sign
$\sigma$ on a subsequence and insert the width
$R_i=|f(s_i,t_i)|>0$, with width function $R$.
Indeed $R_i\to0$ by the limit of $f$ at the base.
The admitted equation $f-\sigma R=0$ is regular
in $t$ and hits the selected inputs exactly,
since $R$ and its derivatives tend to zero.
Solve it. Total dimension is unchanged, and
ordinary dimension does not increase. At fixed
original inputs the magnitude of the derivative
of the equation along a unit slot direction is
at least a constant times $R_i$, since
$dR=-R\,d\ell$ and Definition~\ref{e:layout}(3)
gives the slot derivative bound. All first derivatives
are bounded. On the tangent space of the solution
the slot component is therefore bounded by a
fixed inverse power of $\delta_i$ times the
original projection, by splitting off a fixed
linear lift of that projection. This gives
\eqref{e:immersion}. On the new graph
$f\circ\pi=\sigma R$. The ordinary exponential
factor of $R$ has a positive finite limit.
Thus the monomial factor has positive exponent
and is itself visible.

\medskip
\noindent\emph{Order $m\ge2$.}
Use $K,c,H,h_i,H_i,\eta_i$ of
Section~\ref{e:lifts}. Pass to a subsequence
making $\eta_i$ either negligible or visible
relative to the given $\delta_i$.

\smallskip
\noindent\emph{Both the height and the coefficient
width are negligible.}
Now $f(s_i,t_i)$ is negligible by
Lemma~\ref{e:height}. Impose $K=0$ by a solve
with negligible displacement, using
\eqref{e:offset}. The lower-dimensional graph
is $B_0$ and its inclusion satisfies
\eqref{e:immersion}. On it $H$ is computed
from the recorded derivatives of $f$ by
restriction and \eqref{e:mass}. Since $H_i$
is negligible, apply the outer induction to
$H$ with accuracy $\delta$. It gives a
recorded calculation suppressing $H$.
On the centre $f=c_0$, and
$|c_0|^{\omega_m/m}\le H$. Thus the composition
suppresses $f$. Lemma~\ref{e:compose}(2)
preserves the differential bound and permits the
negligible displacements in both calculations.

\smallskip
\noindent\emph{At least one of the two sizes is
visible.}
Here $\eta_i$ is positive on a tail. Take
$\eta$ as a new accuracy sequence and decide
visibility of $H_i$ relative to it on a
subsequence. By the outer induction, applied
on $B_0$ with this accuracy, there is a
calculation of the kind required for
Proposition~\ref{e:reopen}. In the visible
case take a subsequence making $h_i/M_i$
converge to a finite limit or diverge in
absolute value. We obtain an exact calculation
with map $\pi$ to the original graph,
width $R$ comparable to $\eta_i$ at its points,
and divided field $F=f\circ\pi/R^m$.
This new calculation has only exact solves,
even if the lower calculation needed negligible
movements. Its estimates at accuracy $\eta$
are valid at accuracy $\delta$ by
Lemma~\ref{e:compose}(3), since $\eta$ is visible there.

In cases 2 and 3 of Proposition~\ref{e:reopen},
the identity $f\circ\pi=R^mF$ finishes the
factorization. Indeed $F$ is a unit, and
$R$ is a visible monomial times a unit.
The selected values of $f$ are therefore visible.

In case 1 the ordinary dimension is at most
$d$ and the order of $F$ on the new transverse
line is less than $m$. Thus the inner induction
applies to $F$ at accuracy $\delta$. The new
points map exactly to the old points, so
the selected values satisfy $F_i=f_i/R_i^m$.
We distinguish the two outcomes of this induction.
\begin{itemize}
\item If $f_i$ is visible, boundedness of $R_i$
implies visibility of $F_i$. The induction
factors $F$ by an exact calculation. Multiply
its factorization by the pullback of $R^m$.
By Definition~\ref{e:tower} each old exponent extends
by zeros at the added indices. Thus the monomial in
$R^m$ pulls back to a monomial. The calculation
recovers the selected values exactly, so the
unit in $R^m$ keeps its nonzero limiting value.
\item If $f_i$ is negligible, visibility of
$R_i$ makes $F_i$ negligible. The induction
suppresses $F$ on a further graph. The
pullback of $R^m$ is bounded there, so the
same calculation suppresses $f\circ\pi$.
\end{itemize}
In each outcome Lemma~\ref{e:compose}(2)
gives the required composite calculation.
This completes the induction on order.

\medskip
\noindent\emph{General bounded field.}
The zero germ is already suppressed.
Otherwise take a leading exponent $a$ and
coefficient $g$ for $f$. Boundedness gives
$a\ge0$ as in Lemma~\ref{e:jets}. Decide
visibility of $m_a$ at the points on a
subsequence. If it is negligible, then $a>0$
since $m_0=1$. The leading term in
Definition~\ref{e:protocol}(2) gives
$|f|\le C m_a$ on a thick neighbourhood.
Thus $f$ is suppressed in the sense of
Definition~\ref{e:suppressed}. If $m_a$ is
visible, division by it is a recorded
operation. The resulting field has a
nonzero analytic limiting germ $g$ and
is bounded with its derivatives. If
$g(b)=0$, take its first nonzero
homogeneous Taylor polynomial at $b$ and
a direction where that polynomial is
nonzero. The order on this line is finite.
If $g(b)\ne0$, use order zero. Apply the
inner result to $f/m_a$. Visibility or
negligibility of $f$ passes to the divided
field as above. Multiplication by the
pulled-back monomial gives the desired
factorization or suppression for $f$.
An ordinary space of dimension zero
admits only the nonzero constant limiting
germ in this last argument. Thus the
proof includes the initial case $d=0$
and completes the outer induction.
\end{proof}

\subsubsection{Isolated zeros}

In Example~\ref{e:merging} the selected zeros have
$H_i=e^{-2L_i}>0$ even though $f(L_i,y_i)=0$.
Factoring $H$ gives the width and leads to an
invertible change. Applying Proposition~\ref{e:two}
to the zero values of $f$ itself could move the points.
To deduce the assertion about exact zeros
we use only maps taking the selected points
\emph{exactly} to the original ones. A
continuous map with a locally unique
preimage of a selected point carries
isolation back to that preimage if the
new equation has the same local zero set as
the pullback. Indeed, in a small
neighbourhood every zero maps into the
isolating neighbourhood and hence to the
selected point. This observation applies
both to the inclusion of a graph and to
a local diffeomorphism.

\begin{proof}[Proof of Theorem~\ref{e:exact}]
\leavevmode\phantomsection\label{pr:e:exact}%
If infinitely many selected points are
isolated zeros, retain just those indices.
The zero germ is impossible, since the
nonempty free block gives other points
arbitrarily close to each selected point.
Divide by the leading monomial, which
is everywhere positive, to get a bounded
admitted function, again denoted by $f$,
with nonzero analytic ordinary limiting germ.
Its local zero sets
at the selected points are unchanged.

Use strong induction on $(d,m)$ in lexicographic order.
Fix the ordinary dimension $d$. The induction assertion
ranges over every graph of this dimension and every
normalized $f$ as above. Write $g$ for its limiting germ
and $b$ for the ordinary base point. For $m=0$ assume
$g(b)\ne0$. For $m>0$ choose any ordinary line through
$b$ on which $g$ vanishes to order exactly $m$ there.
The assertion in either case is that only finitely many
selected inputs are isolated zeros of $f$. We can choose
a new line at each of the two recursive steps,
\[
 \begin{array}{ll}
  (d,m)\longmapsto(d-1,m') &\text{on the derivative centre},\\
  (d,m)\longmapsto(d',m'),\quad d'\le d,\ m'<m
                 &\text{after the lift}.
 \end{array}
\]
In the first step $m'$ can be arbitrarily large.
Proposition~\ref{e:two} is now available in full
and is independent of this second induction.

A nonzero value at the base
immediately contradicts the selected
zeros. Otherwise a line of finite
order exists by the homogeneous Taylor
polynomial argument. This also rules
out dimension zero. At order one the
ordinary implicit function theorem
at each late point gives a solution
graph with at least one free dimension.
Its points cannot be isolated.

For order $m\ge2$ use the centre and
the measures of size in
Section~\ref{e:lifts}. If $h_i=0$
infinitely often, pass to these indices.
The centre now contains the actual
points. Restrict $f$ to it. Isolation
pulls back. If the restriction is the zero germ,
the free block already contradicts isolation.
Otherwise normalize afresh by its leading
monomial. At the base the new ordinary limit
either is nonzero or has a first nonzero homogeneous
Taylor polynomial. In the second case choose a line
where that polynomial is nonzero. In both cases
ordinary dimension has decreased by one, so the
induction applies whatever the new order.

Otherwise $h_i\ne0$ on a tail. By
Lemma~\ref{e:height}, $H_i>0$ and
$\eta_i$ is comparable to $H_i^{1/\omega_m}$.
In particular $H_i$ is visible relative
to $\eta$. Use the already proved
Proposition~\ref{e:two} on $H$ at
accuracy $\eta$. Its $M_i$ is comparable
to $H_i^{1/\omega_m}$, so $h_i/M_i$ is bounded.
After a subsequence use case 1 of
Proposition~\ref{e:reopen}. The change
is locally invertible at the new points,
recovers the exact old points, and
divides the pulled-back equation by a
positive function. Thus the new points
are isolated zeros. The new divided function
already has leading exponent zero. Indeed it
is bounded and its ordinary limit on the
surviving transverse line is a nonzero
polynomial. Hence no further normalization
is needed here. The ordinary dimension has
not increased and the order on this line
has strictly decreased. The new pair
of dimension and order is therefore smaller in
lexicographic order. The induction hypothesis
for this pair rules out the isolated zeros
on the new graph.
\end{proof}

The following consequence records the sum-of-squares
argument on any graph. For Theorem~A we use the scalar
theorem directly, as in Proposition~\ref{b:task}.

\begin{corollary}[Passage from systems to a scalar]\label{e:system}
On a graph of a class satisfying Definitions~\ref{e:layout}
and~\ref{e:protocol}, suppose the common zero set of a finite
system near each late selected input agrees with that of one
admitted scalar equation. There cannot be
an infinite subsequence of selected points that are
isolated solutions of the system. In particular the
conclusion holds if the scalar is the sum of squares
of admitted equations representing the system locally.
\end{corollary}

\begin{proof}
The local zero set of the scalar determines whether each
point is an isolated solution. Apply
Theorem~\ref{e:exact}. A sum of real squares vanishes
precisely when all its terms vanish.
\end{proof}

\source{Hilbert16/Elimination/Descent.lean, Drop.lean}
\source{Hilbert16/Insertion/Plan/Close.lean}
\source{Hilbert16/Flags/Intrinsic/Initial.lean}

\subsubsection{Seeing both decreases in one equation}

Take one free variable $x$ tending to $+\infty$, one
ordinary variable $t$ and the equation
\[
             f(x,t)=(t^2-e^{-2x})^2=0 .
\]
Follow points with $t=e^{-x}$. The ordinary limiting
equation is $t^4=0$. Its order in $t$ is four and
the derivative centre $\partial_t^3 f=0$ is $t=0$.
The selected points lie off this centre. At the centre
the lower coefficients are $e^{-4x},0,-2e^{-2x}$.
Their weighted sizes give a width comparable to $e^{-x}$.

Here $M=e^{-x}$ itself is available. The height is
$K=\partial_t^3 f=24t$. Use $v=t/M$, one
twenty-fourth of $K/M$, and divide by $M^4$.
The equation becomes
\[
                       (v^2-1)^2=0 .
\]
We still have one ordinary input. At $v=1$ the order
has dropped from four to two. It was unnecessary for
the order to drop to one. At this new root the derivative
of the equation vanishes and the second derivative equals
eight. Thus on this occasion the selected points already
lie on the local derivative centre $v=1$. Restriction
to it leaves \emph{no} ordinary inputs and the zero
function of the free variable $x$.

Varying $x$ now gives nearby solutions. The two reductions
preserve the actual selected zeros, so they cannot have
been isolated. In a general equation most of the work
in Section~\ref{e:lifts} goes into finding a usable width
and preserving these zeros. The two decreasing integers
behave exactly as illustrated here.

\section{Expansions on nested complex domains}\label{j:curves}
\noindent\emph{Index convention.} Throughout
Sections~\ref{j:curves}--\ref{j:absolute} the order
of the nodes is reversed. With $q$ nodes, index $i$,
$0\le i<q$, here corresponds to $q-i$ in the
real elimination argument. Thus $Z_0$ is the
slowest and $Z_{q-1}$ the fastest. Lexicographic
comparison still starts with the fastest.
\par\medskip
A nonzero function can have all its asymptotic coefficients
zero along the positive real axis. We begin with one scale
to see how estimates over a sufficiently wide complex
domain can exclude this possibility. At several scales the
original function is estimated on the narrowest domain.
Its coefficient functions extend successively to wider ones.

Two kinds of tests will be needed. The holomorphic moving tests
use arbitrary proper filters and define what an endpoint map must
satisfy on every receiving layout. Smooth sequence tests let us vary the inputs
to successive implicit solutions near a sequence of real points. The use of quasianalytic expansions has
classical precedents \cite{Ilya,Ecalle,Speis}. The particular
domains, path conditions and order of the tests come from
\cite{LeanH}. We state the estimates they share and show
how each kind of test meets their hypotheses.

Table~\ref{tab:pathsymbols} collects the notation
used in this section. The first example uses only
one complex scale.

\begin{table}[!ht]
\caption{Notation for the path and expansion estimates.}
\label{tab:pathsymbols}
\centering
\small
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}p{.31\linewidth}@{\hspace{.02\linewidth}}
                >{\raggedright\arraybackslash}p{.65\linewidth}@{}}
\toprule
$L,\ E,\ \mathcal L$ & Layout, anchor set and filter of anchors.\\
$Z_i^*,\ A_{ij},\ c(i)$ & Stored scale, logarithmic coefficient and leader of a dependent node.\\
$s=u+ih,\ u_{\rm L}$ & Complex time, with real time $u$, signed height $h$ and left endpoint $u_{\rm L}$.\\
$z_i,\ l_i,\ \theta_i$ & Complex node $z_i=e^{l_i}$, chosen logarithm and phase $\theta_i=\Im l_i$.\\
$Z_i,\ v_i,\ w_i$ & Values on the real ray of $z_i$, $l_i$ and the derivative $v_i'$.\\
$U_i,\ R_i,\ \gamma_i$ & Modulus, real part and cosine of the phase, so $R_i=U_i\gamma_i$.\\
$V_i=Z_i/w_i$ & Scale of $R_i$ on a joining collar.\\
$b_i,\ \sigma_i,\ \Delta_{ki}$ & Breadth $|h|w_i$, margin $w_i\gamma_i$ and relative speed difference $1-w_k/w_i$.\\
$\Lambda_i,\ C_i,\ S_i$ & Side function, correction and real part of the side function.\\
$\Omega_i,\ \mathcal C_i$ & Zone and core. The active margin is $\delta$, the collar margin $\varepsilon$.\\
$A,\ K,\ K_*$ & Multiplier of the slower nodes, exponent in the correction and upper bound on that exponent.\\
$P_j,\ Q_j,\ T_{\rm tow}$ & Two functions in a capped increment and the iterated exponential in a free curve.\\
$Y,\ h_j,\ \beta_j$ & Ordinary profile, background as a function of the ordinary input and background as a function of time.\\
$T,\ \mathcal F,\ d_\nu,\ k$ & Moving family, its index filter, starting time on member $\nu$ and delay stage.\\
$\mathcal P,\ J,\ P$ & Full input space, ordinary domain and compact ordinary range.\\
$D,\ F,\ S,\ d$ & Tree, row function, support of that row and cutoff in the expansion.\\
$H_i,\ W,\ J_n$ & Logarithmic growth bound, size governing defect decay and norm of the jet through order $n$.\\
$F^{\rm live},\ F^{\rm fr}_\xi$ & Formula in the lower inputs and its holomorphic approximation chosen at the full base point $\xi$.\\
Local uses & In a free increment $d=v_j^*-v_{j-1}^*$. In width bounds $D,D_0,D_1$ are positive numbers. A subscript on $D$ can also label a bound for a slower term.\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Why a zero expansion can force an identity}\label{a:warm}

This is a Phragm\'en--Lindel\"of argument \cite{PLind}. Like
Watson's uniqueness theorem and its refinement by
Nevanlinna \cite{Watson,Nevanlinna,Sokal},
it uses the shape of a complex domain to rule out invisible
terms. For the relation to return maps see Ilyashenko
\cite{Ilya90} and the work on quasianalytic algebras
\cite{Speis,GKS}. Our proof for moving scales will need
estimates up to specified sides of the domain.

Before building the complex curves for several scales, we work
through the one-scale maximum argument. The calculation is
useful even if the rest of the complex analysis is deferred
on a first reading. It shows exactly where uniqueness enters.
Consider $F(L,y)=y^2-e^{-L}$ from
Example~\ref{e:merging}. Suppose we knew the two
terms of this formula from an expansion extending
to every order, with all subsequent coefficients
zero. Could a further term change the zeros? On
the real ray an error like $e^{-L^2}\sin L$ is
smaller than $e^{-NL}$ for every fixed $N$, so no
real error estimate of these orders settles the
question. We will prove that a difference with
zero expansion vanishes under suitable complex
bounds, first for the single variable $z=L$.

\subsubsection{Two boundaries with different jobs}

Write a complex point as $z=re^{i\theta}$, with $r$ large,
$|\theta|\le\pi/2$, and put $v=\log r$, $R=r\cos\theta$.
Use $\log z=v+i\theta$. Take the part of this half-plane,
outside a large circle, in which
\begin{equation}\label{a:warmdomain}
          \Re\Lambda(z)\ge0,\qquad
          \Lambda(z)=z-\frac{z}{(\log z)^2}.
\end{equation}
The sides touch neither the positive ray nor the imaginary
axis. For a small constant $\varepsilon>0$ put two inner
curves at $v\cos\theta=\varepsilon$. Call the region between
these curves the core. The two thin regions from the inner
curves out to the sides of \eqref{a:warmdomain} are the
flanks.

\begin{localfigure}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\fill[Mist] (0,.83) .. controls (2,1.37) and (6.2,1.57) .. (8.35,1.59)
  -- (8.35,1.92) .. controls (6.9,1.90) and (2.0,1.87) .. (0,1.51) -- cycle;
\fill[Mist] (0,-.83) .. controls (2,-1.37) and (6.2,-1.57) .. (8.35,-1.59)
  -- (8.35,-1.92) .. controls (6.9,-1.90) and (2.0,-1.87) .. (0,-1.51) -- cycle;
\foreach \k in {-1,1}{
 \draw[Stone,dotted] (-.12,\k*2) -- (8.55,\k*2);
 \draw[Jade,thick] (0,\k*1.51) ..controls (2,\k*1.87) and (6.9,\k*1.90) .. (8.35,\k*1.92);
 \draw[Ochre,thick] (0,\k*.83) ..controls (2,\k*1.37) and (6.2,\k*1.57) .. (8.35,\k*1.59);
}
\draw[Stone,-Stealth] (0,-2.12) -- (0,2.33)node[above]{$\theta$};
\draw[Stone,-Stealth] (0,0)--(9.05,0)node[right]{$\log r$};
\node[left] at (0,2){$\pi/2$};
\node[left] at (0,-2){$-\pi/2$};
\node[text=Jade] at (1.00,1.36) {flank};
\node[text=Ink] at (4.15,.49) {core};
\node[right,text=Jade] at (8.42,1.98){$\Re\Lambda=0$};
\node[right,text=Ochre] at (8.42,1.46){$v\cos\theta=\varepsilon$};
\node[right,text=Stone] at (1.6,-.25){positive real ray};
\end{tikzpicture}
\caption{The domain in logarithmic coordinates. The widths are exaggerated.}
\end{localfigure}

We verify the size comparison in the picture. On the sector,
\[
 \Re\frac{z}{(\log z)^2}
   =r\,\frac{(v^2-\theta^2)\cos\theta+2v\theta\sin\theta}
             {(v^2+\theta^2)^2}.
\]
For large $v$ it is positive, at most
$C r(\cos\theta/v^2+1/v^3)$, and at least $c r/v^3$.
For the lower bound use the first term when
$|\theta|\le\pi/4$ and the second otherwise.
Hence $R\ge cr/v^3$ throughout the domain and
$\Re\Lambda\sim R$ on the core. In particular the whole
core lies in the domain eventually. The equations
$\Re\Lambda=0$ have two side solutions in $\theta$
for large $r$, one in either half. Indeed away from
the two ends of the angular interval $\Re\Lambda$ is
positive, and near the ends $\Re\Lambda/r$ is strictly
decreasing in $|\theta|$ by differentiation.

\subsubsection{First obtain all orders, then an exact zero}

\begin{proposition}[One scale]\label{a:warmp}
Let $F$ be holomorphic inside \eqref{a:warmdomain},
continuous up to the boundary, with $|F|\le C e^{CR}$.
For every positive integer $N$ suppose that
$|F|\le C_N e^{-NR}$ on both flanks for all sufficiently
large $r$. The positive $\varepsilon$ defining the flanks
may depend on $N$. Then $F=0$.
\end{proposition}

\begin{proof}
Fix $N$ and its $\varepsilon$, and move the starting
circle out far enough for the flank bound. We first
prove a bound of order $N$ throughout the core.
Choose $\alpha>0$ so small that
$\alpha\pi/2<\varepsilon/4$. Put
\[
                  B(z)=z(\log z)^\alpha .
\]
Its phase differs from $\theta$ by at most
$\alpha\pi/(2v)$. Since $\cos\theta\ge\varepsilon/v$
on the core, its real part is at least
$\tfrac12 v^\alpha R$ there. For $t>0$ apply the
maximum modulus principle to
\[
                       F(z)\exp(Nz-tB(z))
\]
inside the core, between the starting circle and a
second circle of radius $S$. On the two angular sides
the flank estimate bounds the expression independently
of $t$. The same is true on the starting circle by
compactness and positivity of $\Re B$. On the circle
of radius $S$ use the growth assumption to bound the
modulus by
\[
             C\exp\big((C+N-\tfrac12 t(\log S)^\alpha)R\big).
\]
For fixed $t$ this tends uniformly to zero as
$S\to\infty$. Now let $t\downarrow0$. We have proved
$|F|\le C'_N e^{-NR}$ eventually on the whole
domain. The constant and starting radius can still
depend on $N$.

For the second use of the maximum principle fix a
\emph{single} starting circle, large enough for the
domain description and the bound at $N=1$.
On this circle let $\Re\Lambda\le K$, with $K>0$.
On both outer sides $\Re\Lambda=0$ and $F$ is
bounded. Apply the principle now to
$F(z)\exp(N\Lambda(z))$. The bound on the starting
circle and outer sides is at most $C' e^{NK}$
with $C'$ independent of $N$. On the second
circle let $S\to\infty$ and use the estimate of
order $N+1$ just proved, together with
$\Re\Lambda\le R$ and $R\to\infty$. We get
\[
                  |F(z)|\le C'e^{-N(\Re\Lambda(z)-K)} .
\]
Keep $z$ fixed with $\Re\Lambda(z)>K$ and let
$N\to\infty$. This proves vanishing on an open
set. The identity theorem gives the assertion.
\end{proof}

In the curve parameter $s$ of Section~\ref{a:paths} the
slowest scale obeys $\log z=v_*e^s$ with $v_*>0$.
Then $z(\log z)^\alpha=v_*^\alpha e^{\alpha s}z$.
This accounts for the multiplier $e^{\kappa s}z$
in Lemma~\ref{a:inner}. Write $u=\Re s$ and $h=\Im s$.
On the ray the speed is $w_0=v_*e^u$. Off the
ray we have $\log |z|=w_0\cos h\sim w_0$
for $|h|w_0\le2$. Thus the core boundaries
here have the same leading height as the
boundaries used for that lemma.

The hypothesis of Proposition~\ref{a:warmp}
gives every requested order throughout a
thin outer flank. In Theorem~\ref{a:uniqueness}
even at depth one we only request each order
on a fixed collar inside that flank. As
above, the inner estimate gives all orders
on the ray. Lemma~\ref{a:double} will then
remove the unknown ray bound from a second
maximum estimate. The same function
$z-z/(\log z)^2$ will have nonpositive real
part on the slightly wider sides used
there. This is enough to make the zero exact.

\observation{The first maximum argument gives a different
constant for every order. The second converts them all into
one bound of the form $C'e^{NK}$ on a fixed boundary.
Only then can we send $N$ to infinity at a fixed point.}

For comparison, $F(z)=\exp(-z\log z)$ decays on the
positive ray faster than $e^{-Nz}$ for every fixed $N$.
It even satisfies $|F(z)|\le\exp(\pi r/2)$ in the
sector. Yet on our two outer sides the equation
$\Re\Lambda=0$ gives $\cos\theta=O(v^{-3})$, so
\[
 \log |F(z)|=-vR+r\theta\sin\theta
                    =(\pi/2+o(1))r .
\]
This violates the bound in terms of $R$ there.
Thus ray decay and a bound of exponential type in
$|z|$ alone would allow a nonzero function. The
distinction matters when we start the general maximum
argument from decay known only on the ray.

\subsubsection{What changes at the second scale?}

Suppose a term at scale $X$ has a coefficient $G$ at
the smaller scale $Y$. To discard the term on the flank
of $X$, precisely where an expansion at $X$ is available,
we need a bound for $G$ of any prescribed order in
$\Re X$. Bounds of every fixed order in $\Re Y$
are too weak. The proof will keep the location and
size of each error made in approximating $G$. The
weight in the second maximum argument will then be
chosen to deliver the needed order \emph{at the target
point} on the flank of $X$.

There is also a domain problem. The actual function of
$X$ may be available only very close to the real ray.
Farther out we have functions of $Y$, some constructed
by smoothly truncating divergent series. Joining these
descriptions gives a smooth function with a small
Cauchy--Riemann defect. After multiplying the function by
a holomorphic weight we apply an area integral to the
weighted defect. Its size at every point of its support
matters. Section~\ref{a:paths}
constructs curves and proves exactly the comparisons
used to bound those costs.

\source{Hilbert16/Maximum/Inner.lean, Hilbert16/Maximum/Hyperbolic.lean}

\subsection{Complex curves through escaping points}\label{a:paths}

We have ordered the positive nodes of a flag on a sequence.
The next task is to preserve that order on unbounded curves
through its points, and to open each curve up into a complex
domain. The fastest node will have the narrowest domain.
At the edge of that domain the next slower node must still be
well inside its own domain. Merely ordering the absolute
values of the complex nodes would tell us very little about
the sizes of the exponentials of their negatives.

\focus{Why we use two kinds of test.}
To evaluate $y^2-e^{-L}$ on a complex curve
we can let $y$ be a bounded holomorphic function
of time. Now impose the graph equation
$y=t+e^{-L}$. In the new ordinary variable
$t$ the restricted function becomes
\[
       t^2+(2t-1)e^{-L}+e^{-2L}.
\]
The original equation is evaluated at
$y=t+e^{-L}$, while the leading coefficient
uses the limiting value $y=t$. For a graph
obtained by an implicit solve at several
scales, there can be a different ordinary
state at every level. Some intermediate
states may be only smooth functions of time.

A \emph{holomorphic moving test}, also called
a \emph{holomorphic test} or an \emph{exact test},
uses a single holomorphic ordinary input at
every level. We use the shorter name
\emph{moving test}. For a given family
and band input, one compact ordinary set
contains all the ordinary values tested
on sufficiently late members. We can
include extra independent
complex parameters ranging over a compact
set without changing the paths
(Lemma~\ref{a:pulltest}). The uniform action of an endpoint map
(Definition~\ref{a:uniform}) includes a test
after every faithful rate map of
Definition~\ref{a:rate}. The ordered nodes
may then belong to a new layout.

A \emph{smooth sequence test} follows real
samples and permits different ordinary states
at different levels. A reference profile
determines the domains. We bound the differences
between the states and their Cauchy--Riemann
defects. In either setting a \emph{join} extends
a coefficient towards the real ray. A
continuously differentiable cutoff interpolates
between the coefficient and the parent
multiplied by the inverse of the coefficient's
exponential factor.
Table~\ref{tab:testsystems} shows where
the two kinds of estimates enter.

\begin{localtable}
\small
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.29\linewidth}
 @{\hspace{.018\linewidth}}>{\raggedright\arraybackslash}p{.30\linewidth}
 @{\hspace{.018\linewidth}}>{\raggedright\arraybackslash}p{.35\linewidth}@{}}
\toprule
Smooth sequence tests & Holomorphic moving tests & Where the estimates enter\\
\midrule
Family and individual limits \ref{a:request}
 & Index filter and delayed start \ref{a:moving}
 & Affine sites \ref{i:packet}, translated rays \ref{a:translate}\\
Reference profile \ref{a:reference}, changes of input \ref{a:room}
 & Admissible path \ref{a:testpath}, band input \ref{a:bandinputs}
 & Common geometry \ref{a:nesting}, \ref{a:exactgeo}\\
Costs on joining domains \ref{a:costlist}
 & Costs on moving paths \ref{a:allowed}
 & Comparison at two times \ref{a:transport}, \ref{a:exactprice}\\
Expansion with level inputs \ref{a:development}
 & One development on a layout \ref{a:develops}
 & Arithmetic \ref{a:arithmetic}, \ref{a:arithfull}\\
Pointwise jet bounds \ref{a:frozen}
 & Stationary freezing \ref{a:freezing}
 & Restriction to curves \ref{a:jointtest}, differentiation and integration \ref{a:exactcalc}\\
Uniqueness data \ref{a:testdata}
 & Moving data \ref{a:movedata}
 & Leading term \ref{a:recovery}, recovery after a common delay \ref{a:exactrecover}\\
\bottomrule
\end{tabular}
\caption{Two settings for the same geometric and maximum
estimates. Entries give the numbers of definitions and results.}
\label{tab:testsystems}
\end{localtable}

Two uses of smooth estimates need to be distinguished.
To start the algebra of Theorem~\ref{a:affine},
only the moving estimates on the initial endpoint
maps are needed. Lemma~\ref{i:packet}
specializes these estimates to real samples.
The stronger estimates on \emph{individual endpoint
maps} in the smooth column of
Table~\ref{a:jointmatrix} are supplementary
conclusions of Theorem~\ref{t:supply}(1).
The proof of Theorem~A does not use that column.
We record how to restrict and compose such
maps in Lemmas~\ref{a:jointtest}
and~\ref{a:smoothclosure}. Smooth sequence
estimates on \emph{graphs} are needed in the
proof of Theorem~A. They are constructed
successively in Section~\ref{j:graphs}.

\focus{Sources and organization.}
The maximum principle and normal families are
classical. For the background on ordered
exponents and quasianalytic expansions see
\cite{GenSeries,Speis,GKS}. The strategy of running
curves through a logarithmic flag and using nested
complex domains comes from \cite[\S2, pp.~7--19]{OpenAI}.
Our precise flag and saturation conditions, the
free curves and the side functions follow \cite{LeanH}. Definitions~\ref{a:testpath},
\ref{a:moving}, \ref{a:bandinputs},
\ref{a:develops} and~\ref{a:freezing} give
the path, input, expansion and jet conditions
of that development. Definitions~\ref{a:request},
\ref{a:reference}, \ref{a:development}
and~\ref{a:frozen} are our formulation
of the smooth sequence estimates.
The comparison of jets itself, with its
decay weights in Definition~\ref{a:frozen},
comes from \cite{LeanH}.

Here we organize the argument around the
numerical Hypotheses~\ref{a:bounds}
and~\ref{a:costdata}. Lemma~\ref{a:fromflag}
identifies the real samples with a layout.
Lemmas~\ref{a:builtbounds} and~\ref{a:exactgeo}
give two routes to the same geometric estimates.
This presentation lets us prove nesting
and the comparison of errors at different
times once, for both columns. In particular,
Lemmas~\ref{a:price} and~\ref{a:transport}
organize the quantitative bounds behind the
cost estimates in \cite{LeanH}. We recover
the moving bounds with their specified constants
in Lemma~\ref{a:exactprice}.

In this part of the proof we number the nodes in the
\emph{reverse} of the order in Section~\ref{s:chapter},
starting at zero. Thus
\[
       1\ll Z_0\ll Z_1\ll\cdots\ll Z_{q-1}.
\]
Assume $q\ge1$. We describe the ordered data on
which the curves are constructed.

\subsubsection{Frames and ordered layouts}

We use filters to allow arbitrary auxiliary parameters
and arbitrary sets of anchors. Recall that a filter
$\mathcal L$ on a set $E$ is a collection of subsets
containing $E$, closed under supersets and finite
intersections. It is \emph{proper} (also called
\emph{nontrivial}) if it does not contain
the empty set. A property holds \emph{eventually} if
the set where it holds belongs to the filter.
For the tail filter on $\mathbb N$ this means
\emph{for all sufficiently large indices}. On
$\mathbb N\times P$ we can require a property for
all points of $P$ at all sufficiently large indices.
This expresses uniformity in $P$. In the following
definition all comparisons and limits refer to
$\mathcal L$. For identities of real functions on all
of $E$, use $\log |t|$ at $t<0$ and set $\log 0=0$.
Every scale is eventually positive.

\begin{definition}[Frame and layout]\label{a:layout}
A \emph{frame} consists of three finite sets of real
functions on $E$, the scales $\mathcal S$, dependent
scales $\mathcal D$ and ordinary functions $\mathcal O$.
It is valid if
\begin{itemize}
\item the scales tend to $+\infty$ and for distinct
scales one is little-oh of the other,
\item $\mathcal D\subseteq\mathcal S$, and each function in
$\mathcal O$ has a finite limit,
\item for $d\in\mathcal D$, $\log d$ is in the real
linear span of $1$, $\mathcal O$ and those $x\in\mathcal S$
with $x=o(d)$.
\end{itemize}
The free scales are $\mathcal S\setminus\mathcal D$.
Write $x\preceq y$ if $x\le\exp^{\circ k}(y)$ eventually
for some integer $k\ge0$. Mutual comparison gives the
height blocks. Saturation requires $\log x=o(\log d)$
for every free $x$ and dependent $d$ of the same height.
Height order requires, for each pair $x,y$ of scales
and each $k\ge0$, either $x\preceq y$ or
$\exp^{\circ k}(y)<x$ eventually.

A \emph{layout} on $(E,\mathcal L)$ is a valid saturated
frame with height order, a bijective enumeration
$Z^*_0,\ldots,Z^*_{q-1}$ of $\mathcal S$ with $q\ge1$ and
$j<k\ \Leftrightarrow\ Z_j^*=o(Z_k^*)$, and a chosen
equation for each dependent $j$,
\[
 \log Z_j^*=\sum_{k\le c(j)}A_{jk}Z_k^*+b^*_j,\qquad
 c(j)<j,\quad A_{j,c(j)}>0 .
\]
The leader $c(j)$ is in the same height block as $j$.
The background $b^*_j$ is in the span of $1$ and
$\mathcal O$ and converges. The remainder after subtracting
the leading term is $o(Z^*_{c(j)})$. Set the unlisted
coefficients to zero. Frame identities are identities of
functions. Only their asymptotic properties use the filter.
\end{definition}

The ordering of a layout already implies
properness, since on an improper filter
$Z_0^*=o(Z_0^*)$. Given a nonempty scale set in a valid saturated
frame with height order on a proper filter, order the
scales by little-oh. This is a strict total order by
growth and separation. In each triangular identity the
largest scale with nonzero coefficient exists since
$\log d\to\infty$. Dividing by that scale proves positivity
of the coefficient and the remainder estimate.
Exponentiation gives $d\preceq Z_{c(j)}^*$, using at most
two iterates, and the reverse comparison follows from
the strict order. A free node of this block must precede
every dependent node in it by saturation.

\begin{lemma}[The layout of a saturated flag]\label{a:fromflag}
Take a saturated flag of
Definitions~\ref{s:flag} and~\ref{s:sat}, with $q\ge1$
nodes and samples $(x_n,Y_n)$. On the tail filter
of its index set it determines a layout in
Definition~\ref{a:layout}. In the notation of
\eqref{s:exp} its data are
\[
 \begin{aligned}
 Z_j^*(n)&=Z_{q-j}(x_n,Y_n),&
 b_j^*(n)&=h_{q-j}(Y_n),\\
 A_{jk}&=a_{q-j,q-k}\quad(k<j),&
              &0\le j<q .
 \end{aligned}
\]
The background and coefficients in this display are
for dependent $j$. The ordinary functions are the
coordinate sequences of $Y_n$.

The conclusion holds after any reindexing
$n\mapsto k_n$ with $k_n\to\infty$. This
includes subsequences and also permits
repeated indices. We may then displace
the free anchors by $o(1)$ and replace
the ordinary samples by any convergent sequence.
The conclusion also holds on the sequence obtained
by interleaving two sequences for the same node formulas,
provided both give saturated flags with the same
node order and height blocks, and both ordinary
sequences have the same limit. In particular we
can interleave the original samples with
$(x_{k_n}+e_n,Y'_n)$ for $k_n\to\infty$,
$e_n\to0$ and
$Y'_n\to\lim Y_n$. The marks, leaders and
coefficient rows stay unchanged.
\end{lemma}
\begin{proof}
The ordering of the flag gives distinct divergent
scale functions and exactly the required little-oh
order after reversal. Take the functions marked
dependent as the dependent set. The exponential
identities give the displayed logarithmic equations
at every sample, with backgrounds affine in the
ordinary functions. Coincidences among the ordinary
sequences merely reduce the size of this finite
set. They impose no equality on the independent
ordinary variables of the flag.

The leading term and height of each dependent
node follow by division and exponentiation as
above. Within a block the height comparison
holds in both directions. Across blocks the
second condition of Definition~\ref{s:sat}
gives the strict inequality for every fixed
iterate whenever $x\not\preceq y$. The first
condition gives the required free-log comparison.
This proves every condition in
Definition~\ref{a:layout}.

All the limits and inequalities just used hold
on tails, including the strict comparison
between distinct blocks for each fixed number
of exponential iterates. For each tail
$k\ge k_0$ we have $k_n\ge k_0$ for
all sufficiently large $n$. Thus all
these properties persist under reindexing,
including repetitions. In an interleaving
the members from each sequence keep their
own order. Only finitely many terms of
either sequence precede its threshold for
a given comparison. After those terms the
comparison holds on the whole interleaving. For two nodes in the same block
take the larger of the two iterate counts
witnessing the height comparison, in each
direction. The node identities hold on every
sample, and the ordinary coordinates still
converge. For the displaced samples
Lemma~\ref{s:stable} gives precisely the
same order, blocks and saturation as for
the original ones.
\end{proof}

Starting with a real layout of
Definition~\ref{e:family}, we must specify
convergent ordinary samples and verify that the
result is a saturated flag before applying
Lemma~\ref{a:fromflag}. The definition of a
real layout places no saturation condition of
its own. The passage to a layout retains the
coefficients and the marks on the nodes, so an
order-preserving inclusion that retains each
old dependent node and extends its coefficient
vector by zeros gives a faithful rate map
in Definition~\ref{a:rate}. That map records
neither the ordinary inputs nor their analytic
dependence on independent variables.

\source{Hilbert16/Flags/Saturation.lean, Leading.lean, Layout.lean}

\subsubsection{The ordinary arguments}
A dependent node has an affine
logarithm with largest nonzero node index $c(j)<j$ and
positive coefficient $A_{j,c(j)}$. In the construction below
we first prescribe the free nodes, then evaluate
\begin{equation}\label{a:pathrow}
       l_j=\sum_{k\le c(j)} A_{jk}z_k+h_j(Y),\qquad z_j=e^{l_j}.
\end{equation}
Here $s=u+ih$ is complex time. The free nodes depend
on $s$ alone. For the smooth curves each $h_j$ is holomorphic in a
neighbourhood of a compact set of ordinary arguments,
and takes real values at the real arguments used on the
ray. The holomorphic tests in
Definition~\ref{a:bandinputs} allow general complex $h_j$
and require symmetry only of the time backgrounds.
The functions $h_j$ need not reproduce the affine
backgrounds of the layout at its anchors.
A choice of a function $s\mapsto Y(s)$ taking
values in this set is called a \emph{reference profile}. It
determines the dependent nodes by \eqref{a:pathrow}.
For estimates of the nodes we can even take the values
of all the $h_j$ as independent coordinates. Composing
with the original $h_j$ recovers estimates in $Y$ by
the chain rule. On the real ray put
\[
  v_j(u)=l_j(u),\qquad Z_j(u)=e^{v_j(u)},\qquad
  w_j=v_j',\qquad V_j=Z_j/w_j .
\]
In complex time we keep the specified logarithms $l_j$
even when a node winds around zero. Later a
\emph{graph profile} will include a separate
state for each level. We will still use one
reference profile to draw the regions.

\subsubsection{What it means to test an estimate}

A sequence gives us many curves. On one such curve we
can go as far out as necessary to use a desired estimate.
To draw a conclusion about the sequence we must also
control the original points of the curves, where $u=0$.
This is why the order of the two quantifiers below matters.

\begin{definition}[Sequence tests and finite requests]\label{a:request}
A \emph{test} specifies the free curves, a reference
profile and the dependent identities \eqref{a:pathrow}
on a real ray with the complex widths used at each
level. When testing functions we specify also the
arguments used in evaluating them. These may include
an ordinary profile for each level and a common
argument for the final ordinary coefficients.
A family of tests is indexed by $n$.

A \emph{finite request} lists the functions or rows,
expansion cutoffs, derivative orders, and any desired
accuracies in limits to be estimated together. Each
list is finite. For example, we may want a
bound for the second derivative of one function
and an expansion of another through exponent
$3$. Domain parameters prescribed by the
statement are part of the request. If a
positive margin can depend on the request,
its choice precedes the starting index or
time. The bounds are uniform over any
specified set of auxiliary inputs.
We use \emph{eventually} in two senses, one for
the family (F) and one for each individual test (I).
\begin{enumerate}
\item[\textup{(F)}] For every request and $B>0$ the
bounds hold for $n\ge n_1$ and $u\ge-B$. The index
$n_1$, constants, positive rates and any required
positive margins can be chosen in common on this
range.
\item[\textup{(I)}] There is one $n_0$ such that
for \emph{every} $n\ge n_0$ and \emph{every}
request the bounds hold for $u\ge u_{\rm L}$. Here $u_{\rm L}$,
constants, rates and margins may depend on $n$
and the request. For a single test require this
property just on that test.
\end{enumerate}
Both statements include all heights in the specified
domain. An estimate on every sufficiently thin fixed
collar first gives a positive range of collar margins.
Within that range fix any one margin. The eventual
threshold and bounds may depend on it. An estimate
on a whole flank gives the same bound everywhere
on any narrower flank. A request may restrict
the domain on which a function is estimated.
Two requests concerning that function on one
test must give the same value at every point
where both apply.
\end{definition}

For sequence tests we prove both limits unless one
is singled out. In \textup{(F)} the room $B$ to the
left of each anchor will accommodate a finite number
of applications of the maximum principle. In
\textup{(I)} we can increase a cutoff arbitrarily
often on the \emph{same} ray. A family of bounds
whose first admissible index grows with the cutoff
would give no such ray. The finite exceptional set
in the following lemma is specific to sequences.
Definition~\ref{a:moving} gives the quantifiers used
on arbitrary filters.

\begin{lemma}[Combining finite requests]\label{a:finite}
Let $\mathcal A$ be a collection of functions
on the sequence tests of Definition~\ref{a:request},
with the input estimates in (a) and (b) below.
For the second conclusion let $\Phi$ be a rule
for constructing a function $G$ from members
of $\mathcal A$, satisfying (c).
\begin{enumerate}
\item[(a)] The input estimates have \textup{(F)} and
share one $n_0$ in \textup{(I)}. The restrictions
of each function agree on their common domains.
\item[(b)] For each input estimate that requires
a choice of $A$ there is a threshold above
which every fixed $A$ is admissible. For
each required margin there is a positive upper
bound below which every fixed positive margin
is admissible. These ranges have the quantifier
order in Definition~\ref{a:request}. A bound
on a whole region remains valid with the
same constants on a smaller region. For a
fixed collar the constants may depend on
its margin.
\item[(c)] There is a fixed finite input request
$\mathcal R_0$ with the following property.
On any domain where these bounds hold,
$\Phi$ defines $G$. Two such constructions
on the same member agree wherever their
domains intersect. For each
output request $\mathcal R$ there are a finite
input request $\mathcal R'\supseteq\mathcal R_0$
and an advance $t_{\rm adv}\ge0$ independent of the index
and starting time. If the bounds for
$\mathcal R'$ hold from $u_{\rm L}$ onward,
those for $\mathcal R$ hold from $u_{\rm L}+t_{\rm adv}$
onward. The input bounds and the request
determine the output constants, positive
rates and margin ranges uniformly in the
index and any auxiliary inputs.
\end{enumerate}
Then the following conclusions hold.
\begin{enumerate}
\item Under (a) and (b) a finite list can be
estimated simultaneously in both senses,
retaining $n_0$ in \textup{(I)}. For bounds
on nested whole regions, valid unchanged on
subregions, one range of parameters works for
\textup{(F)} and all members in \textup{(I)}.
For estimates only on fixed collars, the list
has a common range in \textup{(F)} and a
possibly different range on each member
in \textup{(I)}.
\item Under (a)--(c) the estimates for $G$ have
both \textup{(F)} and \textup{(I)}. The
same $n_0$ as in (a) works in \textup{(I)} for
all requests. If several constructions, even
infinitely many, satisfy (c) with inputs from
$\mathcal A$, each retains this $n_0$.
\end{enumerate}
\end{lemma}
\begin{proof}
In each eventual sense intersect the finitely
many parameter ranges. Fix parameters in the
intersection. Take the largest of the index
thresholds in \textup{(F)} or of the time
thresholds in \textup{(I)}.

For nested whole regions we can also make
the two choices of ranges agree. Take one
such region in \textup{(F)} with $B=1$.
Above the resulting index threshold the
same estimate holds individually on every
smaller region. From $n_0$ up to this
threshold there are only finitely many
indices. Include their individual ranges
and bounds, decreasing the margins and
increasing the threshold for $A$ as needed.
For any other prescribed $B$ intersect
with the corresponding range in \textup{(F)}.
Take the largest upper bound and the
smallest positive rate.

Distinct fixed collars need not be nested.
Here the index threshold in \textup{(F)} may
depend on the collar. To use one range in
both senses for estimates of this kind, we
need a common individual range from the
hypotheses, or a bound on a whole flank.
With this range given, for each fixed collar
we can again include finitely many exceptional
indices in choosing the constants and rates.

For the second conclusion apply \textup{(F)}
to $\mathcal R'$ with $B+t_{\rm adv}$ in place of $B$.
This gives the output bounds back to $-B$.
For \textup{(I)} fix any $n\ge n_0$ from (a).
Each input bound in $\mathcal R_0$ holds
on a tail of ray $n$. By (c) the construction
therefore defines $G$ on a common tail of
that ray for these finitely many bounds.
Now fix an output request $\mathcal R$. The input estimates for
the finite list $\mathcal R'$ hold beyond
some common $u_{\rm L}$ on ray $n$.
By (c) the estimates for $G$ hold beyond
$u_{\rm L}+t_{\rm adv}$. This time can
depend on $n$, $\mathcal R$ and the
construction. None of these choices
changes $n_0$.
\end{proof}

\subsubsection{The free curves}

Take a layout on $(E,\mathcal L)$ and use $n\in E$ for
the anchor, suppressing $n$ in the formulas.
Write $v_j^*=\log Z_j^*(n)$ for a free node. The
free curves pass through the free coordinates there at
$u=0$. We recover the other nodes there as well if
the initial background values match those of the layout.

\begin{construction}\label{a:freecurve}
Set $l_0(s)=v_0^* e^s$. For a free $j>0$ use the following
rules.
\begin{enumerate}
\item If $j-1$ is dependent, follow leaders from $j-1$ down
to a free node $b$. Let $m\ge1$ be the number of steps.
Form
\[
 T_{\rm tow}(s)=\exp^{\circ(m-1)}(z_b(s)^2),\qquad
 l_j(s)=(v_j^*-T_{\rm tow}(0)^2)e^s+T_{\rm tow}(s)^2.
\]
Here $\exp^{\circ0}$ means the identity.
\item If $j-1$ is free, set $d=v_j^*-v_{j-1}^*$.
Usually take $l_j=l_{j-1}+d e^s$. There is one exception.
Look forwards to the first dependent node $j_+$ after $j$,
if there is one. If $c=c(j_+)<j$, put
\begin{gather*}
 \eta=\max\left\{\sqrt{d/Z_c(0)},\ e^{-\sqrt{v_0^*}}\right\},
 \qquad P_j(s)=\frac{d e^s}{1-d/(\eta Z_c(0))},
 \\ Q_j(s)=\eta z_c(s),\qquad
 l_j=l_{j-1}+\frac{P_j Q_j}{P_j+Q_j}.
\end{gather*}
\end{enumerate}
Always put $z_j=\exp l_j$.
\end{construction}

The coefficient $v_j^*-T_{\rm tow}(0)^2$ in the first rule is positive
eventually. Indeed $j$ starts a faster height block, so
even $v_j^*$ exceeds every fixed exponential iterate of
$Z_b(0)$. In the exception in the second rule, $c$ is in
the block of $j_+$, is free, and all nodes from $c$ up to
$j_+-1$ are free. Saturation gives $d=o(Z_c(0))$.
Both $\eta$ and $d/(\eta Z_c(0))$ tend to zero along 
$\mathcal L$. Direct substitution gives $l_j(0)=v_j^*$
in every case. These facts remain valid if the anchor free
coordinates have changed by $o(1)$, by Lemma~\ref{s:stable}.

The first rule prevents the preceding dependent nodes from
overtaking the new free one far along the curve. The second
rule prevents a free logarithm from overtaking the leader of
the next dependent logarithm when we go \emph{backwards}.
On the real ray the capped increment lies between
$\tfrac12\min(P_j,Q_j)$ and $\min(P_j,Q_j)$.
It is analytic through a crossing of the two functions.

The free coordinates need not vary independently on one
test. For instance, if the nodes from zero through $j$
are free and no increment there is capped, then
$l_j(s)=(v_j^*/v_0^*)l_0(s)$. The corresponding nodes
are exact powers of $z_0$ with the specified logarithm.
To pass from identities on curves to identities in open
sets of independent inputs we will vary the anchors
(Lemma~\ref{i:interleave}).

The complex formulas have different domains. In a width
for node $j$ we use the free formulas only through $j$.
The denominator of a faster free node can vanish there.
A faster dependent node with leader at most $j$ can
still be evaluated by \eqref{a:pathrow} without any of
the intervening faster free nodes.

For the individual estimates restrict once to the set
of anchors with positive scales,
$v_0^*\ge1$, positive gaps
between consecutive free nodes, positive coefficients
$v_j^*-T_{\rm tow}(0)^2$ and positive denominators in the definition
of $P_j$. Each condition holds eventually in $\mathcal L$,
so the intersection belongs to $\mathcal L$. In the
induction below a fixed such index is allowed, with
$u\to\infty$. In particular no separation by arbitrarily
many exponentials is required along that ray.

\subsubsection{Control of the logarithms and their differences}

\begin{definition}[Reference profiles]\label{a:reference}
Fix $D_0\ge4$. A reference profile $Y$ is
real on the ray and $C^2$ in $(u,h)$ on
$|h|w_0(u)\le D_0$. It has values in a fixed
compact subset of the background domain and
satisfies
\[
                  \partial_hY(u,0)=i\partial_uY(u,0).
\]
When the profile depends on auxiliary real
parameters, require $C^2$ dependence on all
variables jointly. Use fixed upper bounds
for all partial derivatives through order
two, including mixed ones, for all parameter
values being tested. The free curves are
independent of these parameters.
\end{definition}

In a vertical estimate at just one $u$ we
may prescribe the ordinary values by
$Y(u,0)+ih\partial_uY(u,0)-h^2\partial_u^2Y(u,0)/2$.
For estimates of mixed derivatives we use
the joint regularity in the definition.

The phase of $z_j$ at a small height should be
close to $hw_j$. To compare two nearly equal
speeds we need the error in the phase difference
to be small relative to $|h|(w_j-w_k)$.
This explains why we estimate the logarithmic
gaps in the same induction as the logarithms
themselves.

\begin{lemma}[Growth and separation]\label{a:jets}
Use Construction~\ref{a:freecurve} on a layout
on $(E,\mathcal L)$, \eqref{a:pathrow} and a reference profile
as in Definition~\ref{a:reference}. Let $L=l_j$
or $L=l_j-l_k$, $k<j$, and $f=L|_{h=0}$.
Primes denote real time derivatives. Fix
$\omega>0$ and $D_1>0$. The following estimates
hold in each of the following limits, uniformly
over all profiles with the given bounds and
compact set of values.
\begin{itemize}
\item For every fixed real $B$, eventually in
$\mathcal L$ and simultaneously for $u\ge-B$.
\item For \emph{each} anchor satisfying the initial
positivity conditions of Construction~\ref{a:freecurve},
as $u\to\infty$.
\end{itemize}
For a sequence these are precisely \textup{(F)}
and \textup{(I)} of Definition~\ref{a:request}.
\begin{enumerate}
\item On the real ray $f\to+\infty$,
$|f''|/(f')^2\to0$, and
\begin{equation}\label{a:deriv}
       \tfrac12 f\le f'\le C_\omega f^{1+\omega}.
\end{equation}
For the adjacent gap $g=v_{i+1}-v_i$,
\begin{equation}\label{a:relgap}
                       g'/g\le 8 w_i
\end{equation}
eventually, with a constant independent of the
layout and background bounds.
\item On the part of $|h|w_j(u)\le D_1$
inside the profile domain, the formulas
through level $j$ are defined and
\[
    |\partial^\alpha L(u+ih)|
              \le C_{\omega,D_1} f(u)^{1+\omega}
                    \qquad (1\le|\alpha|\le2).
\]
Here $\alpha$ ranges over the variables
$u,h$ and the auxiliary real parameters of
the profile. This also holds on any larger
vertical segments in that width to which
the profile extends with the same bounds.
\item On those same segments,
\begin{align}
 \Re L &= f+O(h^2 f^{1+\omega}),\label{a:mag}\\
 \Im L &= h f'+O(h^2 f^{1+\omega}),\qquad
 \partial_h\Im L=f'+O(|h|f^{1+\omega}).\label{a:angle}
\end{align}
In particular $\Re L=f+o(1)$ and
$\partial_h\Im L=(1+o(1))f'$. Off the ray
$\Im L/(h f')\to1$, uniformly down to
arbitrarily small nonzero $|h|$.
\end{enumerate}
\end{lemma}

\begin{proof}
For the first limit use the filter on pairs $(n,u)$
in which an eventual set contains
$E'\times[-B,\infty)$ for some $E'\in\mathcal L$.
For the second use the tail filter of real times
at the chosen anchor. In either case carry along
all the profiles by requiring each bound for every
profile in the given class. Convergence or a bound
in the induction refers to these filters. At each
step we intersect only finitely many earlier
eventual sets for fixed orders and tolerances.

We give the induction details because bounds on a difference
obtained by estimating the two terms independently can be
quite inadequate. Prove the assertions for adjacent gaps
and for the individual logarithms in increasing order.
For longer gaps add adjacent gaps, all positive eventually
with positive derivatives. It suffices to prove the derivative
bounds for arbitrarily small positive $\omega$. An estimate
of order $f^{1+o(1)}$ below means an upper bound
$C_\omega f^{1+\omega}$ for each such $\omega$.
Once the bounds on derivatives are proved, Taylor's formula
and the first-order condition on the profile give
\eqref{a:mag}--\eqref{a:angle}.
Indeed $\partial_h L(u,0)=if'(u)$ by the chain rule.
Take $\omega<1$. Since $f\le v_j$ and $w_j\ge v_j/2$,
both $h^2 f^{1+\omega}$ and $|h| f^{1+\omega}/f'$
are $O(v_j^{-1+\omega})$. This proves the uniform
consequences just stated. The ratio involving $f''$
is $O(f^{-1+\omega})$.

For $v_0$ and the uncapped increments $d e^u$ the assertions
are immediate. If a new logarithm is a sum of positive
increments, the width needed for its estimates is no larger
than that needed for any constituent, because the speeds add.
For an earlier node on its own width, \eqref{a:mag} gives
$|z_k|=Z_k e^{o(1)}$. Its first and second derivatives
are bounded by $Z_k$ times a fixed power of $v_k$, by the
chain rule. On the ray $Z_k'=w_kZ_k$.

\focus{A capped increment.}
Write $p,r$ for the positive real values of $P_j,Q_j$
and set $g=pr/(p+r)$. On $u\ge-B$,
$v_c\ge v_0=v_0^*e^u$ and $\log r=v_c+\log\eta
=(1+o(1))v_c$. This also holds for a fixed anchor far
along the curve. Hence $p,r\to\infty$. We have
\[
         g'=g\left(\frac r{p+r}+w_c\frac p{p+r}\right),
         \qquad g\le r,\qquad g'\le g w_c.
\]
In the uniform limit $g/Z_c\le\eta\to0$. In the individual
limit use $g\le p=O_n(e^u)$ and $Z_c\ge\exp(v_0^* e^u)$.
Thus also $g'=o(w_c Z_c)$ in both limits.

If $g<\sqrt r$, then $p\le2g$ and
$|P_j/Q_j|=O(r^{-1/2})$ on the required width, which is at
most $D_1/w_c$. Derivatives of this ratio through order
two are bounded by the same estimate times a fixed power
of $v_c$. Differentiating $P_j/(1+P_j/Q_j)$ gives $O(g)$.
If $g\ge\sqrt r$, then $w_j\ge g$ and
$|h|w_c=o(1)$. Both $P_j/p$ and $Q_j/r$ tend uniformly to
one there. The modulus of the denominator is at least
$(p+r)/2$. For a derivative of positive order of
$(P_j+Q_j)^{-1}$, each term with $a$ differentiated factors
of $P_j+Q_j$ has denominator $(P_j+Q_j)^{a+1}$. Each such
factor is bounded by $(p+r)$ times a fixed power of
$v_c$. A derivative of the numerator costs at most
$Cpr$ times a fixed power of $v_c$. Together these give
the bound $Cg$ times a fixed power of $v_c=O(\log g)$.
These arguments also exclude poles on the specified widths.

\focus{A dependent logarithm.}
On the ray, any nonzero row in the already constructed
nodes, with positive last coefficient $a$ at index $r$
and bounded ordinary background, has value
$(a+o(1))Z_r$ and first derivative $(a+o(1))w_r Z_r$.
Indeed the slower nodes have vanishing ratios to $Z_r$
and their speeds are smaller. On the width of node $r$
the derivatives through order two of the row are bounded
by $C Z_r$ times a fixed power of $v_r$.
Apply this first to the new logarithm. If its predecessor
is dependent, apply it also to the difference of the two
rows. The last nonzero coefficient of the difference
is positive by the anchor ordering. If its predecessor
is free, start at the free leader $c$. Up to the predecessor
the additional logarithmic increments are capped. Their
sum is $o(Z_c)$ with derivative $o(w_c Z_c)$, and
$v_c$ has the same two bounds. Thus the adjacent gap
and its derivative are asymptotic to those of the new
logarithm. The two-derivative bound for the subtracted
free logarithm follows from the induction hypothesis.
In all cases the new speed exceeds the preceding speed
eventually. The ratio $g'/g$ of the adjacent
gap is asymptotic to $w_r$ or $w_c$, respectively.
Both indices are at most $j-1$, so this ratio
is eventually at most $2w_{j-1}$.

\focus{The first free node after a dependent one.}
Write $t=T_{\rm tow}(u)$ and $F=v_{j-1}$. Along the chain from
$b$ to $j-1$ each logarithm is asymptotic to a positive
constant times the preceding node. In particular when
$m=1$, $F\asymp Z_b$ and $t=Z_b^2$.
When $m\ge2$, $F$ lies between
$\exp^{\circ(m-1)}(a Z_b)$ and
$\exp^{\circ(m-1)}(A Z_b)$ for some $0<a<A$.
This follows by widening the two constants slightly at
each of the finitely many exponentiations. In this case
$\log F=o(\log t)$, since the ratio of $A Z_b$ to
$Z_b^2$ tends to zero and this persists after any
fixed number of exponentiations. Thus $F^{3/2}=o(t)$
for every $m\ge1$. Also
\[
  \frac{t'}t= 2w_b
       \prod_{\nu=0}^{m-2}\exp^{\circ\nu}(Z_b^2)
      =t^{o(1)},\qquad t'/t=O(w_{j-1}).
\]
The empty product is one. For $m\ge2$ write
$E_\nu(s)=\exp^{\circ\nu}(z_b(s)^2)$ and
$e_\nu=E_\nu(u)$. Then $\log e_{m-2}=o(\log F)$.
For $m=2$ this uses $2\log Z_b=o(aZ_b)$.
For $m\ge3$ compare $Z_b^2$ with $\exp(a Z_b)$
and exponentiate both sides $m-3$ times. Thus even
fixed powers of $w_b$ and the factors in the product
together give $F^{o(1)}$, hence $o(F)$ and $t^{o(1)}$.
This proves the bounds for $t'/t$ since $w_{j-1}\ge F/2$.

On $|h|\le D_1/t$ the initial change of $z_b^2$ is
$O(|h|Z_b^2v_b^2)$ by the derivative bound at $b$.
For $m\ge2$ we get successively
\[
 |E_\nu(u+ih)-e_\nu|
 \le C_m |h|v_b^2\prod_{k=0}^{\nu} e_k
 \le t^{-1+o(1)}\qquad(0\le\nu\le m-2).
\]
Indeed for a preceding change $\Delta=o(1)$ the next
change is bounded by $2e_\nu|\Delta|$. At the last
exponentiation this gives $T_{\rm tow}(u+ih)/t=1+o(1)$.
For $m=1$ the initial change divided by $t=Z_b^2$
is already $o(1)$.
Differentiating $T_{\rm tow}$ once or twice gives $T_{\rm tow}$ times
polynomials in the entries below it and in derivatives
of $l_b$. Their sizes are $t^{o(1)}$, so the
derivatives of $T_{\rm tow}$ are bounded by $t^{1+o(1)}$.

Write $x=(v_j^*-T_{\rm tow}(0)^2)e^u$. Then
\[
       v_j=x+t^2,\qquad w_j=x+2t t'\ge v_j\ge t^2.
\]
The required width lies in the one just estimated.
The derivatives of $T_{\rm tow}^2$ are bounded by $t^{2+o(1)}$
through order two. The subtracted $F$ and the first two
derivatives of $l_{j-1}$ are $o(t)$ there, by
$F^{3/2}=o(t)$ and the induction hypothesis. Thus
$v_j-F\sim v_j$ and $w_j-w_{j-1}\sim w_j$.
The upper derivative estimates follow for both
logarithms. For the gap $g=v_j-F$ we have
$g'/g\sim w_j/v_j\le\max(1,2t'/t)$.
For $m=1$, $t'/t=2w_b=o(F)$ since
$F\asymp Z_b$ and $w_b\le v_b^2$ eventually.
For $m\ge2$ the product estimate above gives
$t'/t=F^{o(1)}$. In both cases
$w_{j-1}\ge F/2$ and hence $g'/g\le8w_{j-1}$
eventually. This proves \eqref{a:relgap}
in the last case and completes the induction.
\end{proof}

\begin{remark}\label{a:higher}
With bounded profile derivatives through any fixed order
the upper derivative estimate in Lemma~\ref{a:jets}
holds through that order. Indeed each mixed derivative
of $e^L$ is a sum of terms proportional to
$e^L\prod D^{\alpha}L$ where the nonzero multi-indices
in the product add up to the prescribed multi-index.
Thus for a dependent row with leader $r$ the bounds
cost $Z_r$ times a fixed power of $v_r$. This applies
to a difference of dependent rows after collecting
terms, with $r$ the leader of the difference.
In the capped case the small ratio $P_j/Q_j$ still absorbs
every fixed power of $v_c$ in the first range, and
$\log g$ controls $v_c$ in the second by the same
reciprocal differentiation rule. In the tower
case fixed powers of all the penultimate factors are
still $t^{o(1)}$. The product rule bounds each fixed
derivative of $T_{\rm tow}^2$ by $t^{2+o(1)}$. These estimates close the induction
for any mixture of time, height and ordinary parameter
derivatives. The free curves are held fixed under
ordinary parameter differentiation.
\end{remark}

\source{Hilbert16/Flags/Path.lean, Structure.lean, CapJets.lean}
\source{Hilbert16/Flags/ExponentialChain.lean, Angular.lean}

\subsubsection{Nested zones and their flanks}\label{a:zones}

Use the notation
\[
  \theta_i=\Im l_i,\quad b_i=|h|w_i,\quad
  U_i=|z_i|,\quad R_i=\Re z_i,\quad \gamma_i=\cos\theta_i .
\]
We call $b_i$ the \emph{breadth} at level $i$. It measures
height in units of $1/w_i$. The \emph{first sector} at
that level consists of the points with $b_i\le2$ and
$|\theta_i|\le\pi/2$. The identity $R_i=U_i\gamma_i$
holds at every point where the node is defined. It
gives $R_i\ge0$ in the first sector, which is where
we take all level-$i$ expansion estimates. We will
also use the formulas for the nodes themselves on
wider vertical segments, in particular in the tube
of Proposition~\ref{a:flankthm}.

\begin{definition}[Sides and zones]\label{a:side}
Fix $A\ge0$ and a real exponent $K\ge2$. Put
\[
 C_i(K)=\exp(l_i-K\log l_i),\qquad
 \Lambda_i(A,K)=z_i-A\sum_{k<i}z_k-C_i(K).
\]
The logarithm of $l_i$ is principal, since $\Re l_i$ is
large and positive. The \emph{zone} of $i$ is the part
of its first sector on which $\Re\Lambda_i(A,K)\ge0$.
Its two lateral \emph{sides} have $\Re\Lambda_i(A,K)=0$.
The \emph{core} with margin $\varepsilon>0$ is given
in the sector by $w_i\gamma_i\ge\varepsilon$. A
\emph{collar} has $\varepsilon\le w_i\gamma_i\le2\varepsilon$.
The \emph{outer flank} has $w_i\gamma_i\le 2\varepsilon$
in the zone, including the collar. Write
$\sigma_i=w_i\gamma_i$ for the number compared
with the margins in these definitions.

Write $\Omega_i$ for the zone and $\mathcal C_i(\delta)$
for the core with margin $\delta>0$. The
\emph{active part} with active margin $\delta$ is
\[
 \Omega_i^{\rm act}(\delta)=
 \begin{cases}
   \Omega_i\setminus\operatorname{int}\mathcal C_{i+1}(\delta),
                                            &i<q-1,\\
   \Omega_i,&i=q-1 .
 \end{cases}
\]
Take the interior relative to the available real time
range. Increasing $\delta$ enlarges the active part.
A collar of $i+1$ with $2\varepsilon<\delta$ then
lies in the overlap with the active part of $i$,
by the nesting proved below.
\end{definition}

The two parameters have different purposes. Increasing $A$
restricts the contribution of the slower nodes to the real
part available at $i$. Increasing $K$ enlarges the zone and
gives room for changes of arguments even at $i=0$, where
the sum is empty. We prove the geometric estimates
uniformly for $2\le K\le K_*$ with any fixed finite $K_*$.
For the smooth sequence \emph{estimates}
we use $2<K<4$, reserving the endpoints of
$[2,4]$ for geometric comparisons and
holomorphic approximations. The holomorphic tests of
Definition~\ref{a:testpath} use the full
range with arbitrary $K_*$. We choose $A$
sufficiently large and hold it fixed when taking either
limit of Definition~\ref{a:request}. A further increase of $A$
for an estimate up to the sides is discussed in
Lemma~\ref{a:budget}.

All the stated inequalities include equality.
For the exclusion of closed cores and the collar
endpoints of the moving families see
Definition~\ref{a:moving} and
Lemma~\ref{a:activecompare}.
When we differentiate at a boundary point,
we require an extension of the function to
an open neighbourhood of that point. For
example, for an active part we can obtain
such room by using estimates with a larger
$K$ and a larger $\delta$.
Both the flank and the collar have two
components, one above and one below the ray.

\begin{localfigure}
\begin{tikzpicture}[x=1cm,y=.93cm,font=\small,>=Stealth]
 \foreach \side/\outc/\inc in {5.5/4.9/4.25,2.7/2.1/1.45}{
  \fill[Jade!17] (0,\side)
    .. controls (2,.85*\side) and (5,.72*\side) .. (7,.70*\side)
    -- (7,.70*\outc) .. controls (5,.72*\outc) and
            (2,.85*\outc) .. (0,\outc) -- cycle;
  \fill[Ochre!45] (0,\outc)
    .. controls (2,.85*\outc) and (5,.72*\outc) .. (7,.70*\outc)
    -- (7,.70*\inc) .. controls (5,.72*\inc) and
            (2,.85*\inc) .. (0,\inc) -- cycle;
  \draw[Jade,thick] (0,\side)
    .. controls (2,.85*\side) and (5,.72*\side) .. (7,.70*\side);
  \draw[Ochre,dashed] (0,\outc)
    .. controls (2,.85*\outc) and (5,.72*\outc) .. (7,.70*\outc);
  \draw[Ochre] (0,\inc)
    .. controls (2,.85*\inc) and (5,.72*\inc) .. (7,.70*\inc);
 }
 \draw[Ink,densely dotted,thick] (0,.82)
   .. controls (2,.70) and (5,.59) .. (7,.57);
 \draw[Stone,->] (0,0)--(9.1,0) node[right] {$u$};
 \draw[Stone,->] (0,0)--(0,5.88) node[above] {$h$};
 \draw[<->,Ink] (-.33,.82)--(-.33,5.5);
 \node[anchor=east,align=right] at (-.39,3.15) {Active\\part of $i$};
 \draw[<->,Jade,thick] (-.78,4.25)--(-.78,5.5);
 \node[anchor=east] at (-.84,4.86) {Flank of $i$};
 \node[anchor=west,text=Jade] at (7,3.85) {Side of $i$};
 \node[anchor=west] at (7,3.19) {Collar of $i$};
 \node[anchor=west,text=Jade] at (7,1.89) {Side of $i+1$};
 \node[anchor=west] at (7,1.24) {Collar of $i+1$};
 \node[anchor=west] at (7,.57) {$w_{i+1}\gamma_{i+1}=\delta$};
 \node[anchor=north] at (3.6,0) {Real ray};
\end{tikzpicture}
\caption{Positive heights in the complex time plane.
For either index the zone extends from the ray
to its green side. The two colours together
show the flank, with the collar in ochre.
The core ends at the dashed edge, so its
intersection with the flank is the collar.
The faster zone lies entirely in the slower
core. Since $2\varepsilon<\delta$, the dotted
edge of the slower active part is strictly below
the faster collar. Both rows can therefore be
used on that collar. The widths are exaggerated.}
\label{fig:twozones}
\end{localfigure}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=.85cm,font=\small]
 \draw[-{Stealth},Stone] (0,0)--(9.65,0) node[right] {$h$};
 \draw[Stone] (0,0)--(0,3.45);
 \node[below] at (0,0) {$0$};
 \foreach \yy/\lo/\hi/\txt in {3/0/3/2,2/1.48/6/1,1/4.48/9/0}{
   \node[anchor=east] at (-.12,\yy) {Level $\txt$};
   \fill[Mist] (0,\yy-.2) rectangle (\hi,\yy+.2);
   \fill[Jade] (\lo,\yy-.2) rectangle (\hi,\yy+.2);
   \draw[Ink] (0,\yy-.2) rectangle (\hi,\yy+.2);
 }
 \foreach \xx/\yy in {2/3,5/2,8/1}{
   \fill[Ochre] (\xx,\yy-.18) rectangle (\xx+.5,\yy+.18);
   \draw[Stone,densely dashed] (\xx,\yy-.22)--(\xx,\yy-.77);
   \draw[Stone,densely dashed] (\xx+.5,\yy-.22)--(\xx+.5,\yy-.77);
 }
 \fill[Ochre] (2,1.82) rectangle (2.5,2.18);
 \fill[Ochre] (5,.82) rectangle (5.5,1.18);
 \node[Stone,anchor=west] at (3.18,3) {side of level $2$};
 \node[Stone,anchor=west] at (6.18,2) {side of level $1$};
\end{tikzpicture}
\caption{Three zones on the positive half of a vertical
line, with widths exaggerated. Each outlined interval
is a whole zone. The dark portions are active.
Ochre marks the joining collars. Since $2\varepsilon<\delta$,
the slower active interval starts strictly before
the faster joining collar. Level zero
joins to an ordinary function.}
\end{figure}

\subsubsection{Geometric bounds common to both tests}

We isolate the numerical hypotheses for the comparisons
in this subsection. This allows the curves to come
from anchors tending along the layout filter,
from a single anchor, or from a family indexed
in a completely different way.

\begin{hypothesis}[Bounds on a family of curves]\label{a:bounds}
Let $\mathcal F$ be a proper filter on an index set.
Each index $\nu$ specifies a curve and a left
endpoint $u_{\rm L}(\nu)$. An eventual estimate
holds on a set of indices in $\mathcal F$, for
every $u\ge u_{\rm L}(\nu)$ and every indicated
height. For a limit, this requirement applies
to each fixed tolerance. A single curve fits
this description. Index its successive tails
by their starting time, with $u_{\rm L}(\nu)=\nu$
and the filter $\nu\to+\infty$.
\begin{enumerate}
\item For $f=v_i$ and for $f=v_i-v_k,\ k<i$,
require $f\to+\infty$ and eventually
\[
 f/2\le f'\le f^{9/8},\qquad |f''|\le f^{9/8}.
\]
For $g=v_{i+1}-v_i$ require $g'\le M_{\rm path}g w_i$
with a fixed $M_{\rm path}$.
\item On $b_i\le2$, $l_i$ is $C^1$ with real
values $v_i$ on the ray. Require
$U_i/Z_i\to1$, $\theta_i/(hw_i)\to1$ off the ray,
$\partial_h\theta_i\ge w_i/2$ and
$|\partial_h l_i|\le2w_i$.
\item In the first sector of $i$, for $k<i$
put $\Delta_{ki}=1-w_k/w_i$. Require
\begin{equation}\label{a:phaseorder}
 |\theta_k|\le|\theta_i|,\qquad
 (\gamma_i+\Delta_{ki})/16\le\gamma_k\le8(\gamma_i+\Delta_{ki}).
\end{equation}
\end{enumerate}
\end{hypothesis}

\begin{lemma}[The comparisons for constructed curves]\label{a:builtbounds}
A family with the estimates of Lemma~\ref{a:jets}
in either limit there satisfies Hypothesis~\ref{a:bounds}
in that limit, with constants independent of the
profiles in the given class.
\end{lemma}
\begin{proof}
For the first limit use the filter on anchors,
with $u_{\rm L}=-B$. In the second limit the
left endpoint itself indexes the tails
of the fixed ray.
For these curves $M_{\rm path}=8$ suffices
in item 1 by \eqref{a:relgap}. A larger constant
works as well.
Use a power loss $\omega<1/8$ in Lemma~\ref{a:jets}.
The fixed factors in its derivative bounds are then
absorbed by $f^{1/8-\omega}$. Equations
\eqref{a:mag}--\eqref{a:angle} give item 2, since
$\partial_h l_i=iw_i+O(|h|v_i^{1+\omega})$.

To prove item 3 put $a=|\theta_i|$ and $a'=|\theta_k|$.
Apply \eqref{a:angle} to both logarithms and their
difference. At positive and negative heights alike
$b_i \Delta_{ki}/2\le a-a'\le 2b_i \Delta_{ki}$ eventually.
Thus $\gamma_i\le\gamma_k\le\gamma_i+4\Delta_{ki}$.
When $a\ge\pi/4$ we have $b_i\ge\pi/8$
and $\gamma_k\ge(2/\pi)(\pi/2-a')\ge \Delta_{ki}/8$.
Together these bounds give \eqref{a:phaseorder}.
When $a<\pi/4$ the lower bound follows from
$\gamma_k\ge\cos(\pi/4)$ and $\Delta_{ki}\le1$.
\end{proof}

\begin{lemma}[The side correction]\label{a:correction}
Assume Hypothesis~\ref{a:bounds}.
In the sector of $i$, for
$2\le K\le K'\le K_*$ and $\Delta=K'-K$, eventually
\begin{align*}
  |C_i(K)| &= U_i |l_i|^{-K},&
  \Re C_i(K)&\ge \frac{U_i}{2|l_i|^{K+1}},\\
  \Re\big(C_i(K)-C_i(K')\big)
           &\ge \frac{\Delta}{1+2\Delta}\Re C_i(K).
\end{align*}
In particular $\Re C_i(K)\ge Z_i/(4(2v_i)^{K+1})$.
\end{lemma}
\begin{proof}
Put $\phi=\arg l_i$ and $\theta=\theta_i$. They have
the same sign and $\sin|\phi|=|\theta|/|l_i|$. Since
$|l_i|\to\infty$, we have $K_*|\phi|\le|\theta|$ eventually.
The real part of the correction divided by its modulus is
\[
    \cos(\theta-K\phi)=\cos(|\theta|-K|\phi|)
          \ge\sin(K|\phi|)\ge (2K/\pi)|\phi|\ge|\phi|.
\]
For $|\theta|\ge1/2$ the last quantity is at least
$1/(2|l_i|)$. For $|\theta|<1/2$ use $\cos(1/2)$ as a
lower bound. Changing $K$ to $K'$ increases this cosine
by at most $\Delta|\phi|$, hence by a factor at most
$1+\Delta$. At the same time the modulus falls by a
factor $|l_i|^\Delta\ge1+2\Delta$ as soon as $\log |l_i|\ge2$.
This proves the comparison. Use $|l_i|\le2v_i$ and
$U_i\ge Z_i/2$ from item 2 for the last bound.
\end{proof}

\begin{proposition}[Nesting under the common bounds]\label{a:nesting}
Assume Hypothesis~\ref{a:bounds}.
For each fixed $A\ge0$, uniformly for $2\le K\le K_*$,
the following estimates hold eventually.
\begin{enumerate}
\item In the sector of $i$, $U_k/Z_k\to1$ for $k\le i$,
$|\theta_k|=(1+o(1))b_k$ with the sign of $h$ for
$\theta_k$, and $|\theta_k|\le|\theta_i|$.
For $k<i$ put $g=v_i-v_k$. Then
\[
 \gamma_k\asymp\gamma_i+g'/w_i,\qquad
 w_k\gamma_k\longrightarrow\infty.
\]
On the flank of $i$, $\gamma_i=o(\gamma_k)$.
\item Each fixed core of $i$ is inside every fixed zone
of $i$. On that core
\[
 \sum_{k<i} R_k=o(R_i),\qquad |C_i(K)|=o(R_i),\qquad
 \Re\Lambda_i(A,K)\sim R_i .
\]
The whole sector
of $i$ is inside every fixed core of each slower node.
\item On the whole zone of $i$,
\[
    R_i\ge A\sum_{k<i}R_k+\frac{U_i}{2|l_i|^{K+1}} .
\]
Consequently $\gamma_i\ge c v_i^{-K_*-1}$,
$R_i\ge e^{v_i/2}$ and $\log(2+U_i)=o(R_i)$.
For $K_*=4$ we may use $\gamma_i\ge c v_i^{-5}$.
The zone is bounded above and below by graphs over $u$,
with heights $\pm(\pi/2+o(1))/w_i$ where
$\Re\Lambda_i(A,K)=0$ and $w_i\gamma_i\to0$.
The same heights to leading order
describe the collars. There $R_i\asymp\varepsilon V_i$.
On the whole flank, $R_i\le3\varepsilon V_i$ and
$\sum_{k<i}R_k=o(V_i)$.
\end{enumerate}
\end{proposition}

\begin{proof}
First $w_k<w_i$, so the same height is available
at every lower level. The two-sided cosine estimate
is \eqref{a:phaseorder} with $\Delta_{ki}=g'/w_i$.
If $w_k<w_i/2$ then $\gamma_k\ge1/32$.
Otherwise $w_k\gamma_k\ge g'/32$. Both cases give
$w_k\gamma_k\to\infty$. On the flank
$\gamma_i/\gamma_k\le32\varepsilon/g'\to0$.
On a fixed core we have
\[
       \gamma_k/\gamma_i\le 8(1+g'/\varepsilon).
\]

Thus on a core
$R_k/R_i\le C e^{-g}(1+g'/\varepsilon)=o(1)$, since
$g'\le Cg^2$ eventually. On a flank use instead
\[
   \frac{R_k}{V_i}\le C e^{-g}(2\varepsilon+g')=o(1).
\]
Both estimates extend by summation to all $k<i$.
On a core $|C_i(K)|/R_i\le C w_i/(\varepsilon v_i^2)=o(1)$
by $w_i\le v_i^{9/8}$. This proves the core assertions.
The defining inequality and Lemma~\ref{a:correction}
give the lower bound throughout the zone. Every slower
real part is nonnegative by the phase ordering.

For the graph assertion, divide $\Re\Lambda_i(A,K)$ by $U_i$.
On $|\theta_i|\in[\pi/4,\pi/2]$ the derivative of
$\gamma_i$ with respect to $|h|$ is at most $-c w_i$.
For $k\le i$, $|\partial_h l_k|\le2w_k\le2w_i$.
Thus the derivative of
$A z_k/U_i$ for $k<i$ is $O(A w_i U_k/U_i)=o(w_i)$.
For $C_i(K)/U_i=e^{i\theta_i}l_i^{-K}$ it is
$O(w_i v_i^{-2})$. The derivative of the normalized
side function therefore stays negative. Each angle
$\pm\pi/2$ is reached before $|h|w_i=2$.
There the real part of the side function is negative
by Lemma~\ref{a:correction}. For $|\theta_i|\le\pi/4$
the point is in a fixed core and the real part is positive.
The two side graphs are $C^1$ by the implicit function
theorem. Since every fixed core is eventually strictly
inside the zone, $w_i\gamma_i\to0$ on the sides.
At sides and collars $|\theta_i|\to\pi/2$.
The phase limit in Hypothesis~\ref{a:bounds}(2)
then gives the asserted heights.
Each collar has vertical thickness comparable to
$\varepsilon/w_i^2$ by the derivative estimate for $\gamma_i$.
\end{proof}

\begin{corollary}[Linear combinations of nodes]\label{a:linearangle}
Assume Hypothesis~\ref{a:bounds}.
On the zone of $i$ take
$L=a z_r+\sum_{k<r}a_k z_k+b$ with $r\le i$, $a\ne0$,
real coefficients and a bounded ordinary term $b$.
Then $L/z_r\to a$. If $r<i$, or if we are on any
fixed core of $i$, then $\Re L=(a+o(1))R_r$.
For $r=i$ on the whole zone with $A>0$ we have
\[
     \left|\frac{\Re L}{R_i}-a\right|
              \le \frac{\max_{k<i}|a_k|}{A}+\frac{|b|}{R_i},
\]
with an empty maximum taken to be zero. In particular
for any finite list of such forms we can choose
$A$ large enough to have the sign of each leading
coefficient and any prescribed positive relative accuracy
in each real part eventually.
If $\Im b=O(|h|)$, then
$\Im L=(a+o(1))U_r\sin\theta_r$ off the axis,
including on the whole flank.
\end{corollary}
\begin{proof}
Use $U_k=o(U_r)$ for $k<r$ in the complex ratio.
Apply the core or zone bound for the sum of real
parts at $r$. If $r<i$ the entire sector of $i$
lies in a fixed core of $r$ by nesting.
For the imaginary parts use $\sin|\theta_k|\le
\sin|\theta_r|$ and $U_r|\sin\theta_r|\ge cU_r w_r|h|$.
\end{proof}

\begin{lemma}[Allowing for slower terms at a join]\label{a:budget}
Assume Hypothesis~\ref{a:bounds}.
Fix $i>0$ and write, off the ray,
\[
     L_{<i}=1+\sum_{k<i}R_k+\log(1+1/|h|).
\]
On any fixed collar of $i$, $L_{<i}=o(R_i)$.
On its whole outer flank we have
$L_{<i}/R_i\le 1/A+o(1)$ for fixed $A>0$.
Given finitely many constants $D_\nu\ge0$ and positive
gaps $\delta_\nu$, for all sufficiently large fixed $A$
we have eventually on that flank
\[
       \exp\big(D_\nu L_{<i}-\delta_\nu R_i\big)
                 \le \exp(-\delta_\nu R_i/2)
                 \qquad\text{for every }\nu .
\]
If the same curves and inputs are available at a
preliminary parameter $A_0$, the constants $D_\nu$
can be taken from lower-row estimates obtained there.
\end{lemma}
\begin{proof}
Throughout the flank $|h|\asymp1/w_i$. Hence the
height term is $O(1+\log w_i)=o(R_i)$.
Proposition~\ref{a:nesting} gives the two bounds on
the remaining sum. Fix the constants first and take
$A\ge A_0$ with $D_\nu/A<\delta_\nu/4$ for each $\nu$.
Then take the data sufficiently far out for the
remaining $o(1)$ loss.

To see why there is no circular choice, suppose the
level $i-1$ estimates hold on its active part with
parameter $A_0$. Fix a positive active margin there and
take $2\varepsilon$ at most that margin. The upper flank
with margin $\varepsilon$ is outside the excluded
inner core's interior. By nesting it lies in every
fixed core of $i-1$, hence in the lower zone for
$A_0$. These two inclusions hold for every fixed
upper $A$. Thus the constants in bounds
$\exp(D_\nu H_{i-1})$ from Section~\ref{a:places}
are available there, with $H_{i-1}\le L_{<i}$.
Use the smallest of the permitted active margins
for a finite list. For products add the constants
before choosing $A$. For a fixed collar the
$o(R_i)$ estimate works for every such constant
without increasing $A$.
\end{proof}

The distinction between the two bounds in this lemma
is necessary. Take two uncapped free logarithms with
anchors $v_0^*=x$, $v_1^*=x+\log\log x$, $x\to\infty$.
At $u=0$ on a side of level one, $U_1/U_0\sim\log x$
and $\gamma_0\ge c\,(\log\log x)/x$
by Proposition~\ref{a:nesting}. Hence
\[
     \frac{|C_1(K)|}{R_0}
           \le \frac{C\log x}{x\log\log x}\longrightarrow0 .
\]
The side equation gives $R_1/R_0\to A$ for fixed
$A>0$. The ratio $R_0/R_1$ can therefore exhaust
the allowance $1/A$ right at the side.

\source{Hilbert16/Flags/Side.lean, Correction.lean}

\subsubsection{Changes of the ordinary arguments}\label{a:near}

Two uses of a profile should be distinguished. It determines
the real speeds and the boundaries of domains. It may also
give the ordinary input to a function evaluated in one of
these domains. In the latter use the input can vary a little
with the level. We record quantitative margins for making
these changes.

\begin{lemma}[Ordinary variations]\label{a:variation}
Hold the free curves fixed. In a vertical width
$|h|w_j\le D_1$ with fixed $D_1>0$, vary the ordinary
argument at that point by at most $C/w_j$ in complex norm.
For $k\le j$ the variation of $l_k$ is $o(1)$ and
$\|D_Y l_k\|=o(w_k)$ throughout this ball.
The estimates of Lemma~\ref{a:jets} on derivatives of
$l_k$ through order two hold also with such constant
displacements, including derivatives with respect to
the displacements. The derivative bounds of
Remark~\ref{a:higher} extend in the same way.

On the real ray, regard $w_j$ as a function of the two
bounded ordinary data $Y,Y'$ at each $u$. Uniformly on
compact real sets of these data on which the backgrounds
and their velocities are real,
\[
  \|D_{Y,Y'}(1/w_j)\|=o(1),\qquad
  \|D_{Y,Y'}(1/w_j^2)\|=o(1/w_j).
\]
Changing $Y'$ by a bounded amount at fixed $Y$ changes
$w_j$ by $o(w_j)$.
\end{lemma}
\begin{proof}
The free logarithms are independent of the ordinary data.
For a dependent one, differentiate \eqref{a:pathrow}.
By induction the earlier moduli are at most $2Z_k$
throughout the ball, since the earlier variations are
$o(w_k)/w_j=o(1)$. The derivative in $Y$ is therefore
$O(1)+\sum_{k\le c(j)} Z_k\,o(w_k)=o(w_j)$ by the
leading-row estimate for $w_j$. Integrate along a
radius of the ball to bound the variation. The same
proof works up the chain when only a smaller $k$ is
under consideration. This establishes the modulus bound
needed in the derivative induction of Lemma~\ref{a:jets},
so it applies unchanged. At a real point
$w_j=\partial_u l_j+D_Y l_j\,Y'$, with $\partial_u$
here holding $Y$ fixed. The derivative in directions
$(a,b)$ of the two independent real data $(Y,Y')$ is
\[
     (\partial_u D_Y l_j)a+D_Y^2l_j[a,Y']+(D_Y l_j)b .
\]
For bounded $a,b,Y'$ the mixed derivative estimate
just proved bounds this by $O(v_j^{1+\omega})$.
For $1/w_j$ divide by $w_j^2$, obtaining
$O(v_j^{-1+\omega})=o(1)$ by \eqref{a:deriv} with
$\omega<1$. For $1/w_j^2$ there is the extra factor
$2/w_j$. The last assertion follows from the
coefficient $D_Y l_j=o(w_j)$ of $Y'$.
All inductions on the ray were uniform for bounded
ordinary values and bounded derivatives.
\end{proof}

\begin{lemma}[Margins for changing inputs]\label{a:room}
Fix the free curves and a reference profile
of Definition~\ref{a:reference}. Fix
$A\ge0,\ 2\le K\le K_*$ and $m_0>K_*+2$.
At a point $s=u+ih$ of the zone of $i$,
allow the following three changes.
\begin{itemize}
\item In the complex node formulas replace
$Y(s)$ by any $\widetilde Y$ with
$|\widetilde Y-Y(s)|\le C|h|^{m_0}$.
\item For the speeds alone, take the real
backgrounds $h_j(Y(u))$ and change each
of their values by at most $Ch^2$.
\item In the same speed calculation change
the real derivatives $(h_j\circ Y)'(u)$
by at most $C$.
\end{itemize}
Here $C$ is fixed. The speed changes can
be chosen independently of the complex
change. For $K_*=4$ we may take $m_0=8$.
Denote the changed quantities by tildes.
The following bounds hold in either limit
of Lemma~\ref{a:jets}, uniformly for profiles
with the given bounds and compact range.

For $k\le i$ we have
$|\widetilde l_k-l_k|=O(w_k|h|^{m_0})$.
For fixed $\bar A\ge0$ and $2\le\bar K\le K_*$,
\begin{equation}\label{a:sidechange}
     \big|\widetilde\Lambda_i(\bar A,\bar K)
                         -\Lambda_i(\bar A,\bar K)\big|
     \le C_1(1+\bar A)U_i w_i |h|^{m_0}
     =o(Z_i/w_i^{K_*+1}).
\end{equation}
If $j=i+1<q$ and $|h|w_j>3$, then eventually
$1/\widetilde w_j<|h|/2$. For $|h|w_j\le3$
we have $|\widetilde\theta_j-\theta_j|=o(1/w_j)$.

These bounds give three comparisons.
\begin{enumerate}
\item For $k\le i$, the ratios of the new and old
$w_k,\gamma_k,U_k,R_k$ tend to one, and so does
$\widetilde\theta_k/\theta_k$ if $h\ne0$.
\item For fixed $0\le A'\le A$ and $K<K'\le K_*$,
the width, angle and side inequalities for the
changed zone all hold strictly. More precisely
\[
   \Re\widetilde\Lambda_i(A',K')
     \ge \Re\Lambda_i(A,K)+c\,Z_i/w_i^{K+1}.
\]
On an original side, if $2\le K_-<K$ is fixed,
\[
   \Re\widetilde\Lambda_i(A,K_-)
           \le -c_- Z_i/w_i^{K_-+1}.
\]
Here $c,c_->0$ can depend on the exponent gaps.
\item Flank and collar bounds on $w_i\gamma_i$ persist
after any fixed widening of their endpoints. For
$i+1<q$ a point outside the interior of the next
core with margin $\delta$ stays outside the changed
core with any fixed margin $\delta'>\delta$.
Thus the active region passes into the enlarged zone
of part 2 with this larger active margin.
\end{enumerate}
The bounds and comparisons also hold between
two changed inputs satisfying the indicated
bounds relative to a common reference profile.
In this case the point is assumed to lie in
the zone for the first input, and the tildes
refer to the second.
\end{lemma}
\begin{proof}
First consider a real speed $w_j$. Use the reciprocal
bound of Lemma~\ref{a:variation} while changing the
background values with the old velocities held fixed.
Then change the velocities, which costs a relative
$o(1)$ in the speed at the new values. One may integrate
on straight segments in the real background values and
velocities taken as independent data. Thus
\[
        1/\widetilde w_j=(1+o(1))/w_j+o(h^2).
\]
In every fixed width $|h|w_j\le D_1$ we get
$\widetilde w_j/w_j\to1$. There even a complex
displacement of order $O(h^2)$ changes $\theta_j$
by $o(w_j h^2)=o(1/w_j)$, by
Lemma~\ref{a:variation}.

On the given zone the stipulated smaller displacement
changes $l_k$ by $O(w_k|h|^{m_0})$ for $k\le i$. This
is $o(|\theta_k|)$ when $h\ne0$. Also
\[
 w_k |h|^{m_0}\le 2^{m_0} w_i^{1-m_0}
           =o(w_i^{-K_*-1}) .
\]
By Proposition~\ref{a:nesting} and $v_i\le2w_i$,
$\gamma_k\ge\gamma_i\ge c w_i^{-K_*-1}$.
Hence the relative changes of the cosines, moduli
and real parts tend to zero, even at a side. The
angle remains strictly within the first sector since
$\pi/2-|\theta_i|\ge\gamma_i$, and the width test
persists since $|h|w_i\le\pi/2+o(1)$.

To prove \eqref{a:sidechange}, use the bound
$O(U_k w_k|h|^{m_0})$ for the change in each node.
The derivative of the correction in $l_i$ is
$C_i(\bar K)(1-\bar K/l_i)$, of modulus $O(U_i)$ along
the change. At the original input
Lemma~\ref{a:correction} gives
\[
\begin{split}
 \Re\big(\Lambda_i(A',K')-\Lambda_i(A,K)\big)
   &\ge (A-A')\sum_{k<i}R_k
       + \frac{K'-K}{1+2(K'-K)}\Re C_i(K),\\
 \Re C_i(K) &\ge \frac{Z_i}{4(4w_i)^{K+1}} .
\end{split}
\]
This proves the positive margin after
\eqref{a:sidechange}. Apply the same comparison to
$K_-,K$ in increasing order to get the negative
margin on the sides.

Part 1 gives the widened flank and collar bounds.
For the inner exclusion set $j=i+1$. If
$|h|w_j>3$, the reciprocal bound gives
$1/\widetilde w_j\le(1+o(1))|h|/3+o(h^2)<|h|/2$.
The point fails the new width test without any
evaluation of the faster complex node. Otherwise
$|h|w_j\le3$, so the formulas are available there.
If the point enters the changed first sector, then
$|h|w_j\le\pi/2+o(1)<2$ by \eqref{a:angle} and
the bound $|\widetilde\theta_j-\theta_j|=o(1/w_j)$.
Either the original angle lay just outside the sector
and had nonpositive cosine, or it was in the sector
and $w_j\gamma_j\le\delta$. Thus
\[
       \widetilde w_j\widetilde\gamma_j
           \le (\widetilde w_j/w_j)\delta+o(1)<\delta'.
\]
This proves exclusion. The argument uses no angle
beyond a bounded width for its own index.

For the last assertion suppose the first
input is in the zone. The reciprocal-speed
estimate above expresses either reciprocal
speed as $(1+o(1))/w_j+o(h^2)$ in terms
of the reference speed $w_j$. Eliminating
$1/w_j$ gives the same estimate between
the two inputs, also for $j=i+1$ when present.
It gives $|h|w_i\le 3$ at the reference
point. On this width
the estimates for the change of each angle
and \eqref{a:sidechange} apply in both
directions. To check the positivity needed
for the ratios, the angles for either
input retain their ordering. For $k<i$ the
reference gap of absolute angles is
$(1+o(1))|h|(v_i-v_k)'$ off the ray,
by \eqref{a:angle}. The error of either
angle is $O(w_i |h|^{m_0})=o(|h|)$. Thus
all slower real parts are nonnegative
at the first input. The side inequality
there and Lemma~\ref{a:correction} give
the same lower bound $c w_i^{-K_*-1}$
for its cosine. The estimates in the
proof now apply starting at this input.
\end{proof}

For arbitrary fixed $c>0$, a change of the ordinary
input of size $O(e^{-cR_i})$ changes the \emph{nodes}
and the side functions through $i$ by
$O(e^{-c'R_i})$ for any $0<c'<c$.
Indeed differentiating those expressions costs at most
$e^{O(v_i)}$, with $v_i=o(R_i)$. A dependent logarithm
above $i$ with leader at or below $i$ has this same
absolute error. Its exponential has that small a
\emph{relative} error. These observations apply also
on a collar with $V_i$ in place of $R_i$.

\source{Hilbert16/Flags/Zone/Bounds.lean}
\source{Hilbert16/Flags/Nearby.lean, IndividualProfile.lean}

\subsection{Holomorphic tests on arbitrary filters}\label{a:universalpaths}

There are two independent limits to keep track of.
The filter $\mathcal L$ of a layout orders its scales
and determines which free increments to cap. A second
filter specifies where to read the functions along
its curves. For example, we may hold the anchor
fixed and go to infinity along just one curve.
The anchor need not tend to infinity in $\mathcal L$.
We give the full test for this second limit, including
the geometric conditions that make such freedom possible.
The parameters below remain fixed while the
starting values and gaps tend to infinity.

\begin{symbols}{Moving tests (see also Table~\ref{tab:pathsymbols})}
$\mathcal L,\ \mathcal F$ & Filter of the layout and filter indexing the moving family.\\
$A,\ K,\ K_*$ & Coefficient of the slower-node sum in the side function, exponent in the correction and upper bound for that exponent.\\
$M_{\rm path},\ N_{\rm path}$ & Common constants controlling the real rates and the smallest cosines.\\
$b_i,\ \sigma_i$ & Breadth $|h|w_i$ and margin $w_i\gamma_i$ from the edge of the first sector.\\
$\delta,\ \varepsilon$ & Active margin and collar margin.\\
$-B,\ d_\nu,\ k$ & Left edge of the path, initial time for member $\nu$ and number of ten-unit delays.\\
$\beta_{\nu j},\ o_\nu$ & Time background of a dependent node and ordinary input.\\
$\Xi_T,\ \mathcal B_T$ & Full input point and filter of points on a specified region.\\
\end{symbols}

The definition below prescribes the width of
a slab \emph{larger} than any zone of that node.
We will use it when two consecutive speeds have
a large ratio. We give the constants explicitly
so that an admissible path is specified even
before we know the ratio. Put
\begin{equation}\label{a:extent}
 \begin{split}
 C_{\rm path}&=\log(512M_{\rm path}),\\
 D_{\rm path}&=\max\{e^{M_{\rm path}C_{\rm path}},
                  \,M_{\rm path}^2e^{C_{\rm path}+e^2}\},\\
 \lambda_{\rm path}&=\tfrac12\min\{1,(4D_{\rm path})^{-1}\},
 \qquad E_{\rm path}=8/\lambda_{\rm path}.
 \end{split}
\end{equation}
In the comparison of two times,
$C_{\rm path}$ bounds the backward change of a
logarithm and $D_{\rm path}$ bounds the corresponding
loss in estimating a gap. The resulting decay rate
$\lambda_{\rm path}$ determines the slab width
$E_{\rm path}$. The constants are deliberately
generous. Their adequacy is verified in
Lemma~\ref{a:exactprice} and in the tube calculation
of Proposition~\ref{a:flankthm}.

\begin{definition}[Admissible holomorphic path]\label{a:testpath}
Fix a layout $L$ on $(E,\mathcal L)$, an anchor
$a\in E$ and complex time functions $\beta_j(s)$.
Use Construction~\ref{a:freecurve} at $a$, inserting
$\beta_j(s)$ in place of $h_j(Y)$ in
\eqref{a:pathrow}. Fix real $A,B,K_*,K$, real $M_{\rm path}$
and an integer $N_{\rm path}$ such that
\[
       8\le M_{\rm path}\le A,\qquad 2\le K\le K_*,\qquad N_{\rm path}>K_*+1 .
\]
For every dependent $j$, writing $c=c(j)$,
require $128\le M_{\rm path} A_{jc}$, $2 A_{jc}\le M_{\rm path}$ and
$-2 A_{jk}\le M_{\rm path} A_{jc}$ for each $k$.
These inequalities provide room to subtract
the negative terms of a logarithmic row
while retaining a positive fraction of its
leading term, as in Corollary~\ref{a:linearangle}.
The four groups of requirements below describe
the ray, the sides and the two widths of
Figure~\ref{fig:admissible}.
Write $\sigma_i=w_i\gamma_i$ and
$S_i(t)=\Re\Lambda_i(A,t)$.

\begin{enumerate}
\item \emph{Growth on the ray.} Fix the power loss
in \eqref{a:deriv} at $1/8$. This makes the
derivative of $1/f'$ tend to zero and the speeds
stable on intervals of length $O(1/f')$.
On $u\ge-B$ the $l_i$ are real,
with values $v_i$. Each $f=v_i$ and each
$f=v_i-v_k$, $k<i$, is twice differentiable there and
\[
       f\ge16,\qquad f/2\le f'\le f^{9/8},
       \qquad |f''|\le f^{9/8}.
\]
For $i>0$,
$e^u\le v_{i-1}$ and
$w_i-w_{i-1}\le M_{\rm path}(v_i-v_{i-1})w_{i-1}$.
For dependent $j$,
$M_{\rm path}^{-1}Z_{c(j)}\le v_j\le M_{\rm path} Z_{c(j)}$.

\item \emph{Locating the sides.} We require
the phase to turn through a right angle and the
side function to have a simple zero first,
as in Proposition~\ref{a:nesting}.
On $u\ge-B-1$,
$b_i=|h|w_i\le2$, one has $w_i\ge4$,
$\Re l_i>0$, and $l_k$ for $k\le i$
are holomorphic at each point. The dependent time
backgrounds respect conjugation there.
On the positive half-segment $\theta_i$ starts
at zero, has derivative in $h$ at least $w_i/2$,
and ends in $(\pi/2,3\pi/4]$. The differentiable
function $S_i(K)$ is positive up to
$\theta_i=\arccos(1/w_i)$, negative at $\pi/2$
and has strictly negative vertical derivative
where $\pi/4\le\theta_i\le3\pi/4$.
On $u\ge-B$, $b_i\le2$, require $|l_i'|\le2w_i$.

\item \emph{Comparison on the first sector.}
Use the cosine bounds of \eqref{a:phaseorder}
and a quantitative lower bound on the
real part of each logarithm led by $i$.
At $u\ge-B$,
$b_i\le2$ and $|\theta_i|\le\pi/2$ require
\begin{align*}
  |\theta_i|&\le2b_i, &|\Re l_i-v_i|&\le1,\\
  Z_i\gamma_i/2&\le R_i\le2 Z_i\gamma_i .
\end{align*}
For $k<i$ require $|\theta_k|\le|\theta_i|$,
$\sigma_k\ge1$ and
\[
 \frac{\gamma_i+1-w_k/w_i}{16}
       \le\gamma_k\le 8(\gamma_i+1-w_k/w_i).
\]
For every $2\le t\le K_*$ require $S_i(t)\le R_i$
and, if $\sigma_i\ge1$, $S_i(t)\ge R_i/2$.
If $S_i(t)\ge0$, require
$2\gamma_i v_i^{N_{\rm path}}\ge1$ and
$16\gamma_i Z_i\le M_{\rm path}\Re l_j$ for every
dependent $j$ with $c(j)=i$.
For every such $j$ require on the first sector
\begin{equation}\label{a:stripre}
                    v_j-\Re l_j\le v_j^{9/8}h^2 .
\end{equation}

\item \emph{Continuing the faster logarithm.}
The slab retains an absolute error bound
even beyond the first sector. On $u\ge-B$, $b_i\le E_{\rm path}$,
$l_i$ is complex differentiable and
\[
         |\Re l_i-v_i|\le1,\qquad
         |\Im l_i-hw_i|\le1.
\]
For $k=\max(0,i-1)$ we have $|\theta_k|\le1/2$
if $u\ge-B$ and $b_k\le1/4$.
\end{enumerate}
\end{definition}

For each $i$ the open region $u>-B-1,\ b_i<2$
contains a neighbourhood of the closed zone
including its left edge. Indeed item 2 gives a
unique positive side height strictly below
$2/w_i$, where $\partial_h S_i(K)<0$.
Reflection gives the lower side. The implicit
function theorem gives smooth side graphs.
The functions $z_i$ and $\Lambda_i(A,K)$ are
holomorphic on the open region. On the closed
zone their real parts satisfy
$0\le S_i(K)\le R_i\le U_i$ and
$|\theta_i|\le\pi/2$. Also $\Re l_i\to\infty$
uniformly in height as $u\to\infty$, by items
1 and 3. These are the domain properties
needed for the maximum principle.

For a path at an arbitrary anchor, the constants in
Construction~\ref{a:freecurve} are calculated from
the \emph{stored} scales $Z_i^*(a)$. In particular
use $Z_c^*(a)$ in the cap, the coefficient
$d\,\eta Z_c^*(a)/(\eta Z_c^*(a)-d)$ of $e^s$ in $P_j$,
and $\exp^{\circ(m-1)}(Z_b^*(a)^2)$ in place of
$T_{\rm tow}(0)$ in the first rule. Here a \emph{total function} has
a prescribed value at every input. To define
the path even at exceptional anchors we use
the following conventions. Real $\log x$ off the positive
axis means $\log|x|$ for $x\ne0$ and zero at zero,
$\sqrt x=0$ for $x<0$, and division by zero
gives zero. The requirements in the definition
apply to the resulting path. In particular they
require regularity only in the stated domains.
We never differentiate across a pole of a faster
free node on the width of a slower one.

\begin{definition}[Moving families and delay]\label{a:moving}
Let $\mathcal F$ be any proper filter on any set $I$.
A moving family $T$ for $L,A,B,K_*,K$ gives for
every $\nu\in I$ an admissible path with anchor
$a_\nu\in E$ and time backgrounds $\beta_{\nu j}$,
with \emph{common} $M_{\rm path},N_{\rm path}$, and a starting time
$d_\nu>-B$. As $\nu$ tends along $\mathcal F$,
require all $v_i(d_\nu)$ and all
$v_i(d_\nu)-v_j(d_\nu)$ for $j<i$ to tend to
$+\infty$. There is no requirement on the map
$\nu\mapsto a_\nu$ beyond the path conditions.

At delay stage $k\in\mathbb N$ and on regions $O_\nu$
the points filter $\mathcal B_T(k,O)$ means
\begin{equation}\label{a:every}
 \text{eventually in }\mathcal F,\quad
 \text{for all }s\in O_\nu\text{ with }\Re s\ge d_\nu+10k .
\end{equation}
Delay by $m$ replaces $d_\nu$ by $d_\nu+10m$.
It adds $m$ to every stage and preserves all the
conditions, since the real values and gaps increase.

\emph{Regions.} In the time range $u\ge-B$ use
$\Omega_i$ and $\mathcal C_i(\delta)$ from
Definition~\ref{a:side}. The moving active set is
\[
 \Omega_i^{\rm mov}(\delta)=
 \Omega_i\setminus\bigcup_{j>i}\mathcal C_j(\delta).
\]
The moving collar of margin $\varepsilon$ is the
part of the first sector where
$2\varepsilon/3\le\sigma_i\le3\varepsilon/2$.

\emph{Filters.} The \emph{narrow} filter at $(i,k)$ means that for
every sufficiently small fixed $\varepsilon>0$ the
property holds in
$\mathcal B_T(k,\text{moving collar of margin }\varepsilon)$.
The \emph{flank} filter means that for some
$\varepsilon>0$ it holds in
$\mathcal B_T(k,\Omega_i\cap\{\sigma_i<\varepsilon\})$.
In particular the margin in the latter assertion
is fixed before the eventual set of indices.
\end{definition}

\begin{localfigure}
\begin{tikzpicture}[x=1cm,y=.92cm,font=\small,>=Stealth]
 \fill[Jade!10] (0,-2.2) rectangle (8.95,2.2);
 \fill[Ochre!23] (-.65,-.83) rectangle (8.95,.83);
 \foreach \y in {-2.2,2.2}
   \draw[Jade,thick] (0,\y)--(8.95,\y);
 \foreach \y in {-.83,.83}
   \draw[Ochre,thick] (-.65,\y)--(8.95,\y);
 \draw[Stone,->] (-.85,0)--(9.3,0) node[right] {$u$};
 \draw[Stone,->] (0,-2.2)--(0,2.55) node[above] {$h w_i(u)$};
 \node[left] at (-.7,.83) {$2$};
 \node[left] at (-.7,-.83) {$-2$};
 \node[left] at (-.7,2.2) {$E_{\rm path}$};
 \node[left] at (-.7,-2.2) {$-E_{\rm path}$};
 \node[below] at (0,-2.25) {$-B$};
 \foreach \x in {1.7,4.65,7.6}
   \draw[Stone,densely dashed] (\x,-2.2)--(\x,2.2);
 \node[below] at (1.7,-2.25) {$d_\nu$};
 \node[below] at (4.65,-2.25) {$d_\nu+10$};
 \node[below] at (7.6,-2.25) {$d_\nu+20$};
 \node[above] at (1.7,2.2) {Start};
 \node[above] at (4.65,2.2) {Stage $1$};
 \node[above] at (7.6,2.2) {Stage $2$};
\end{tikzpicture}
\caption{Widths and starting times for one admissible path.
Plotting the signed height in speed units straightens
the edges. Its absolute value is the breadth. The ochre strip contains the zone and
extends one unit farther left. The green slab gives
extra room for the faster logarithm. A delay restricts
us to the right of the specified line. Widths and the
initial time interval are schematic.}
\label{fig:admissible}
\end{localfigure}

\begin{lemma}[Active sets and collars on the same path]\label{a:activecompare}
On each member of a moving family the following
comparisons hold with the regions of
Definition~\ref{a:side}, including at $u=-B$.
\begin{enumerate}
\item For $0<\delta<\delta'\le1$,
\[
 \Omega_i^{\rm mov}(\delta)
 \subseteq \Omega_i^{\rm act}(\delta)
 \subseteq \Omega_i^{\rm mov}(\delta').
\]
At $i=q-1$ these are the whole zone. For $i<q-1$
the first set is $\Omega_i\setminus\mathcal C_{i+1}(\delta)$.
\item The moving collar of margin $\varepsilon$ is
the union of the two collars of Definition~\ref{a:side}
of margins $2\varepsilon/3$ and $3\varepsilon/4$.
Conversely, the collar of margin $\varepsilon$ in
Definition~\ref{a:side} lies in the moving collar of
margin $3\varepsilon/2$. Thus a fixed bound holds eventually on every
sufficiently thin fixed collar in one convention
if and only if it does in the other, at the same stage.
\end{enumerate}
\end{lemma}
\begin{proof}
Item 1 is immediate at $i=q-1$. Suppose $i<q-1$.
For $j>i+1$ the first sector of $j$ lies in
$\mathcal C_{i+1}(1)$ by items 1 and 3 of
Definition~\ref{a:testpath}. Thus the union
of excluded moving cores is just the next
closed core when $\delta\le1$. Removing that
core removes at least its relative interior.
Conversely, on $\mathcal C_{i+1}(\delta')$
the angle has absolute value strictly below
$\pi/2$ and the breadth is strictly below two
by item 2 of Definition~\ref{a:testpath}.
Since $\sigma_{i+1}\ge\delta'>\delta$,
continuity puts the point in the interior
of $\mathcal C_{i+1}(\delta)$ relative to
$u\ge-B$. This gives the second inclusion.

For item 2 the intervals
$[2\varepsilon/3,4\varepsilon/3]$ and
$[3\varepsilon/4,3\varepsilon/2]$
overlap and cover the moving interval exactly.
For the converse, $[\varepsilon,2\varepsilon]$
lies in $[\varepsilon,9\varepsilon/4]$.
Hence at most two eventual sets need be
intersected for any one fixed collar.
\end{proof}

\begin{remark}[The sign on a lower active part]\label{a:activesign}
Let $i<q-1$. On $\Omega_i^{\rm mov}(\delta)$
for $0<\delta\le1$ and $u\ge-B$,
\[
            |h|w_{i+1}>1/4,\qquad h\,\Im z_0>0 .
\]
Under Hypothesis~\ref{a:bounds} both inequalities
hold eventually on $\Omega_i^{\rm act}(\delta)$
for every fixed $\delta>0$, and hence also on
$\Omega_i^{\rm mov}(\delta)$ since it excludes
the entire next core.

Indeed, if $|h|w_{i+1}\le1/4$, integrate
$|\partial_h l_{i+1}|\le2w_{i+1}$ from the ray.
Then $|\theta_{i+1}|\le1/2$ and
$\sigma_{i+1}\ge w_{i+1}\cos(1/2)$. On a moving
path this exceeds one by Definition~\ref{a:testpath}(1)--(2).
Under Hypothesis~\ref{a:bounds} it eventually exceeds
any fixed $\delta$. In either case the point lies
in the interior of the excluded core, relative to
the time range. Hence $h\ne0$. On the first sector
of $i$ we have $|\theta_0|\le\pi/2$.
The phase $\theta_0$ increases with height from
zero on the ray, so $\Im z_0=U_0\sin\theta_0$
has the sign of $h$. This sign is locally constant
on the active part. In our node formulas $z_0$ is
free, so the sign is also unchanged by variations
of the ordinary input.
\end{remark}
\source{Hilbert16/Flags/Freezing/Splice.lean}

On a fixed path take $I=\mathbb R$ with its
$+\infty$ filter and $d_t=\max(-B+1,t)$.
This moving family reads the individual path
arbitrarily far to the right.

\begin{definition}[Inputs on the band]\label{a:bandinputs}
Fix a complex normed ordinary space $\mathcal Y$,
a set $J\subseteq\mathcal Y$ and background functions
$h_j\colon\mathcal Y\to\mathbb C$.
An input for $T$ consists of a compact $P\subseteq J$
and functions $o_\nu(s)$ with the following properties.
In $\mathcal B_T(0,\Omega_0)$ eventually
$o_\nu(s)\in P$, $o_\nu$ is holomorphic at $s$,
and for every dependent $j$
\[
                  h_j(o_\nu(s))=\beta_{\nu j}(s).
\]
There is one finite $H$ such that eventually in
$\mathcal F$ the dependent $\beta_{\nu j}$ are
holomorphic and conjugation-symmetric on
$\Re s>-B-1,\ |\Im s|<1$, with
$|\beta_{\nu j}|,|\beta_{\nu j}'|\le H$ there.
Write $\Xi_T(\nu,s)=(z(s),o_\nu(s))$ for the full
input point.
\end{definition}

The ordinary input itself need not be real on
the ray or have bounded derivatives. In particular,
new independent parameters can have arbitrary fixed
complex values. If the chosen backgrounds cannot
be realized by symmetric time functions, the
corresponding tests simply do not occur. Every
eventually admissible input gives admissible
individual inputs on an eventual set of indices.
Indeed on that set the stage-zero requirements hold
at \emph{every} point beyond $d_\nu$ and the
fixed-strip condition already holds. Use the moving
family of the single path just described. This one
eventual set is chosen before any expansion or
derivative order.

\source{Hilbert16/Realization/Test.lean, Lists.lean, Moving/Family.lean}
\source{Hilbert16/Defects/Strip.lean, Along.lean, Targets.lean}
\source{Hilbert16/Passage/Direct.lean, Paths.lean, Collars.lean}
\source{Hilbert16/Transfer/Tree/Universal.lean}
\source{Hilbert16/Flags/ActiveBand.lean, Delay.lean, Flank.lean}

\subsubsection{Obtaining the tests and using their axioms}

\begin{lemma}[Making admissible paths]\label{a:makepaths}
There is an $M_{\rm path}$ depending only on the layout
such that the following holds. Fix $A\ge M_{\rm path}$,
finite $K_*\ge2$, $N_{\rm path}>K_*+1$ integral, $B\in\mathbb R$
and a common bound $H$. On a set of anchors in
$\mathcal L$, every choice of symmetric
holomorphic dependent time backgrounds with
$|\beta_j|,|\beta'_j|\le H$ on
$\Re s>-B-2,\ |\Im s|<1$ gives admissible paths
with these $M_{\rm path},N_{\rm path}$ for every $2\le K\le K_*$.
This assertion also holds on every single
anchor satisfying the initial positivity
conditions of Construction~\ref{a:freecurve},
for every sufficiently negative $B$.
In this last assertion the anchor is chosen
\emph{before} the parameters.
\end{lemma}
\begin{proof}
\focus{Choice of constants.}
First choose $M_{\rm path}\ge8$ satisfying the
coefficient inequalities of Definition~\ref{a:testpath}.
This is possible because the layout has finitely
many dependent rows with positive leading coefficients.
By \eqref{a:relgap}, $8$ already suffices for
the adjacent gaps. Thus the choice is independent
of $K_*$, $B$ and the background bound $H$.

\focus{The two limits.}
In Lemma~\ref{a:jets} take the vector of dependent
time backgrounds as the reference profile.
Cauchy's estimates give common derivative bounds
through order two on $u\ge-B-1$, $|h|\le1/2$.
In the family limit with $B$ fixed, all the
bounds below then hold on an eventual set of
anchors for every profile in this class.
In \eqref{a:pathrow} the row at time $s$ reads
each background only at $s$. Its derivatives
through order two depend only on the background
values and derivatives through order two there.
Estimates obtained by vertical integration also
use these data on the intervening segment.
Thus for a fixed anchor satisfying the positivity
conditions, the time threshold of
Lemma~\ref{a:jets} is uniform even when a new
profile with the same bounds is chosen for
each strip as $-B$ increases.

\focus{Item 1. Growth on the ray.}
Each value and gap $f$ tends to infinity.
Use the bounds of Lemma~\ref{a:jets} with
$0<\omega<1/8$, so that $f^{1/8-\omega}$
absorbs the constants in the upper bounds
for both derivatives. We have
$v_{i-1}\ge v_0=v_0^*e^u\ge e^u$.
For a dependent $j$ led by $c$, the
comparison with $Z_c$ follows from
$v_j\sim A_{jc} Z_c$ and the two
coefficient bounds on $A_{jc}$.

For $g=v_j-v_{j-1}$,
\eqref{a:relgap} gives
$g'\le8g w_{j-1}\le M_{\rm path}g w_{j-1}$.
It covers both a difference of dependent
rows and the tower in a free node.

\focus{Item 2. Locating the sides.}
On $u\ge-B-1$, $b_i\le2$, we have
$w_i\ge4$ and $\Re l_i=v_i+o(1)>0$.
The free formulas through $i$ have no
poles there by Lemma~\ref{a:jets}. They and
the dependent formulas are holomorphic and
respect conjugation. Integrating the second
derivative bounds over the vertical segment
gives $l_i'=w_i+o(w_i)$.
In particular $\partial_h\theta_i\ge w_i/2$
and $|l_i'|\le2w_i$. At the upper endpoint
the angle tends to $2$, strictly between
$\pi/2$ and $3\pi/4$.

By Lemma~\ref{a:builtbounds} the curves
satisfy Hypothesis~\ref{a:bounds}.
Proposition~\ref{a:nesting} gives positivity
of $S_i(K)$ through the core of margin one.
Lemma~\ref{a:correction} gives negativity
at angle $\pi/2$. On the full width
$b_i\le2$ we have
$\partial_h R_i=-U_i w_i(\sin\theta_i+o(1))$.
For $k<i$, $|\partial_h z_k|\le2U_kw_k=o(U_i w_i)$.
The correction has derivative
$C_i(K)(1-K/l_i)\partial_h l_i=o(U_i w_i)$.
Thus $\partial_h S_i(K)<0$ on the whole
specified range from $\pi/4$ to $3\pi/4$.

\focus{Item 3. Comparison on the first sector.}
The bounds for $\theta_i,\Re l_i,R_i$
follow from \eqref{a:mag}--\eqref{a:angle}.
Equation~\eqref{a:phaseorder} orders the two
absolute angles and compares their cosines.
Proposition~\ref{a:nesting} gives
$\sigma_k\ge1$ and both bounds on $S_i(t)$.
Where $S_i(t)\ge0$, the lower bound on
$\gamma_i$ in that proposition gives $2\gamma_i v_i^{N_{\rm path}}\ge1$
because $N_{\rm path}>K_*+1$.

Let $j$ have leader $i$. Where $S_i(t)\ge0$,
the sum of all negative slower terms in
$\Re l_j$ has magnitude at most
$M_{\rm path}A_{ji}R_i/(2A)\le A_{ji}R_i/2$.
The bounded background has magnitude at
most $A_{ji}R_i/4$ eventually. Thus
\[
 M_{\rm path}\Re l_j\ge M_{\rm path}A_{ji}R_i/4
                 \ge32R_i\ge16Z_i\gamma_i .
\]
For \eqref{a:stripre} use the entire first
sector of $i$. The second vertical derivatives
in the affine row for $l_j$ are bounded by
$C Z_i(1+v_i)^C=o(v_j^{9/8})$.
Its first vertical derivative has zero real
part on the ray. Taylor's formula gives
the stated bound.

\focus{Item 4. Wider slab.}
Its width in speed units is now fixed.
Even $E_{\rm path}/w_0$ tends to zero, so
the profiles are available throughout.
On $b_i\le E_{\rm path}$,
Lemma~\ref{a:jets} gives holomorphy
and absolute errors $o(1)$ in both
parts of $l_i$ by \eqref{a:mag}--\eqref{a:angle}.
The phase estimate for the preceding index
$k$ gives $|\theta_k|\le2b_k\le1/2$
when $b_k\le1/4$. This finishes the
verification of Definition~\ref{a:testpath}.
\end{proof}

For a fixed $B$, starting at $-B+1$
therefore gives a moving family of paths
through anchors tending along $\mathcal L$.
Explicitly, restrict to the eventual set given by
Lemma~\ref{a:makepaths}. For each anchor $n$
in it, let $\mathcal V_n$ be the nonempty set
of background choices to be tested there.
Use the index set of pairs $(n,\beta)$,
$\beta\in\mathcal V_n$. A subset is eventual
if it contains every such pair over all anchors
in some set of $\mathcal L$. This defines a
proper filter and makes the bounds uniform over
the choices in each $\mathcal V_n$.
For an individual anchor satisfying the positivity
conditions use the
same construction with $-B$ sufficiently
large, then let $d_\nu$ increase to infinity.
In each construction the values and gaps
diverge uniformly because of Lemma~\ref{a:jets}.

Conversely an arbitrary admissible moving
family need not have been obtained by
either construction. Its starting values
and gaps alone diverge. We verify what
this gives on the entire forward domains.

\begin{lemma}[Geometry on every moving family]\label{a:exactgeo}
Use Definitions~\ref{a:testpath} and~\ref{a:moving}.
On $[d_\nu,\infty)$ the family satisfies
Hypothesis~\ref{a:bounds}. In particular the
following hold eventually in $\mathcal F$,
uniformly also in the choice of side exponent
in $[2,K_*]$.
\begin{enumerate}
\item The whole first sector of $i$ is inside
each fixed core of $j<i$. There
$\gamma_j\asymp\gamma_i+(w_i-w_j)/w_i$
and $U_j/Z_j\to1$. On the whole flank of
$i$ we have $\gamma_i/\gamma_j\to0$.
\item Throughout the zone of $i$,
$R_i\ge A\sum_{j<i}R_j+U_i/(2|l_i|^{K+1})$,
$\gamma_i\ge c_{K_*}v_i^{-K_*-1}$
and $R_i\ge e^{v_i/2}$.
On any fixed core $\Re\Lambda_i(A,K)\sim R_i$
and $\sum_{j<i}R_j=o(R_i)$.
\item For $i>0$ the quantity
$1+\sum_{j<i}R_j+\log(1+1/|h|)$
is $o(R_i)$ on fixed collars and at
most $(1/A+o(1))R_i$ on whole flanks.
For a linear combination led by a
nonzero coefficient at $i$, the eventual
relative error in its real part can
be made arbitrarily small on this
zone by choosing $A$ from the coefficients
and the tolerance alone.
\end{enumerate}
On every fixed
subwidth $b_i\le D<E_{\rm path}$, for $u\ge d_\nu+1$,
\[
 l_i(u+ih)=v_i(u)+i h w_i(u)+o(1),\qquad
 l_i'(u+ih)=(1+o(1))w_i(u).
\]
No bound on derivatives of an ordinary
input is required.
\end{lemma}
\begin{proof}
Monotonicity in item 1 makes every value and
gap uniformly large beyond $d_\nu$. Moreover
$|f''|/(f')^2\le4 f^{-7/8}$ there.
We detail the local rescaling argument
for the sharper phase and modulus limits.
Write $w=w_i(u)$ and
\[
          \mathcal H(\xi)=l_i(u+\xi/w)-v_i(u).
\]
On any bounded rescaled real interval
that stays to the right of $-B$ the real
speed divided by $w$ tends uniformly to
one. Indeed the derivative of $1/w_i$
is $O(v_i^{-7/8})$. To apply this also
slightly to the left of $u$, stop first
if $v_i$ falls to half its value at $u$.
Before stopping, the reciprocal speed
changes by $o(1/w)$ in time $O(1/w)$,
so the value changes by only $O(1)$ and
the stopping point cannot be reached.

For $u\ge d_\nu+1$ each compact subset
of $|\Im\xi|<E_{\rm path}$ is eventually in the
rescaled slab. By item 4, $\mathcal H$ is locally
bounded there. On the real line $\mathcal H(\xi)\to\xi$.
Vitali's convergence theorem \cite{Vitali} gives
local uniform convergence in the slab.
Indeed, by Montel's theorem for locally
bounded families \cite{Montel}, along any
sequence with starting values and gaps
tending to infinity we can extract a
subsequence converging on compact subsets,
using an exhaustion of the slab.
The identity theorem forces
the limit to be $\xi$, and Cauchy's formula
gives convergence of derivatives on
compact subsets. This argument
works on arbitrary filters. If a fixed
tolerance failed, choose counterexamples
with the minimum starting value and gap
arbitrarily large, and apply the ordinary
subsequence argument to those examples.
In the one-node case use $v_0(d_\nu)$ alone.

For $u\ge d_\nu$ without the extra unit,
the argument still works in the half-slab
$\Re\xi>0$. On its left edge at
$|\Im\xi|\le2$ we get the same limit of
values. Indeed for any fixed $0<\eta<1$
move the height first to
$(1-\eta)\Im\xi$, then move horizontally
by $\eta$. On both segments item 2 gives
$|\mathcal H'|\le3$ eventually by the speed
comparison. Let $\eta\downarrow0$ after
taking the limit. If $0<b_i\to0$, to
get the relative phase estimate apply
the same argument to $\mathcal H(b_i\xi)/b_i$
at $\xi=\pm i$. Indeed, on each bounded
subset of the closed right half-plane the
new heights in speed units are at most
$(1+o(1))b_i|\Im\xi|\to0$. The derivative
of the rescaled function is $\mathcal H'(b_i\xi)$,
eventually bounded by three there. This
gives local boundedness by integration
from zero, and the same continuity estimate
at the edge. The limit on the positive
real axis is again the identity. Thus $U_i/Z_i\to1$
and $\theta_i/(hw_i)\to1$ even down
to arbitrarily small nonzero heights.

This proves the two limits in item 2 of
Hypothesis~\ref{a:bounds}. Its vertical
derivative bounds follow from item 2
of Definition~\ref{a:testpath}, using
conjugation symmetry for negative
heights. Its comparison \eqref{a:phaseorder}
is item 3 of that definition. Item 1 of
the hypothesis holds by the ray bounds
and the divergence at $d_\nu$.

We can now apply Proposition~\ref{a:nesting}
and Lemma~\ref{a:budget} under precisely
their stated hypothesis. In particular, for
a fixed leading coefficient $a\ne0$ the
slower terms in Corollary~\ref{a:linearangle}
cost at most $\max|a_j|/(A|a|)$ in relative
error, plus $o(1)$ for the bounded background.
Thus the threshold for $A$ does not
depend on $K_*$.
\end{proof}

The last statement concerns numerical
losses fixed \emph{before} choosing $A$.
For two arbitrary moving families the
constant of a lower growth estimate may
differ. To assert a whole-flank expansion
universally we will use the separate
side condition of Definition~\ref{a:develops}.

\source{Hilbert16/Realization/Test.lean, Moving/Family.lean}
\source{Hilbert16/Flags/RealJets.lean, Holomorphic.lean, Phase.lean}

\subsubsection{Estimates for exponentially small errors}\label{a:cost}

Fix level $i$. If $j>i$ is dependent with $c(j)\le i$,
formula \eqref{a:pathrow} determines $U_j=e^{\Re l_j}$
even where the phase of $z_j$ has passed far beyond the
first sector. The following numbers will measure the
decay of errors made at level $i$,
\begin{equation}\label{a:prices}
                  W=U_j \quad\text{or}\quad W=U_j\gamma_k,\quad k\le i.
\end{equation}
When different levels use different ordinary arguments,
compute all factors of such a weight using the argument
at the level where the error occurs. We allow differences
$O(|h|^{m_0})$ from the reference profile as in
Lemma~\ref{a:room}. We can take $m_0=8$ for $2\le K\le4$.
For the large exponential $U_j$ this need not give a bounded
multiplicative change. In the comparisons below
$v,w,R$ and the target always refer to the reference
geometry. In computing $W$, the logarithm of $U_j$
is evaluated at the possibly displaced input.

For the smooth curves choose $A_0\ge1$ from the finitely many dependent
rows so that for each $j$ with leader $c=c(j)$,
\begin{equation}\label{a:costthreshold}
        \max_{k<c}|A_{jk}|/A_0 < A_{jc}/4 .
\end{equation}
Use an empty maximum of zero. This threshold
depends on the finitely many coefficients alone.
For a moving test, item 3 of Definition~\ref{a:testpath}
gives $\Re l_j\ge16 Z_c\gamma_c/M_{\rm path}$
on the zone of its leader $c$. This will replace
\eqref{a:costthreshold} in the estimate of $U_j$.

\begin{hypothesis}[Two settings for cost estimates]\label{a:costdata}
For fixed $A$ and $2\le K\le K_*$ the curves
and the inputs belong to one of the following
two classes.
\begin{enumerate}
\item \emph{Smooth curves.} Assume
$A\ge A_0$ of \eqref{a:costthreshold}.
The free curves are independent of the
ordinary inputs. For the reference profiles
of Definition~\ref{a:reference} the nodes
satisfy \eqref{a:pathrow} and the three
estimates of Lemma~\ref{a:jets}, uniformly
for profiles with the given bounds.
At the point where the weight is evaluated,
the ordinary input differs from the reference
profile by at most $C|h|^{m_0}$, with
fixed $C$ and $m_0>K_*+2$. Require the
variation and comparison bounds of
Lemmas~\ref{a:variation} and~\ref{a:room}
for this displacement, with the same uniformity.
\item \emph{Moving tests.} The family,
its index filter $\mathcal F$ and its
parameters are as in Definition~\ref{a:moving}.
Each weight is evaluated on the path
itself at the source.
\end{enumerate}
\end{hypothesis}

For the curves of Construction~\ref{a:freecurve},
Lemmas~\ref{a:variation} and~\ref{a:room}
give the displacement bounds directly.
Lemma~\ref{a:translate} proves them for the
translated curves before using the cost estimates.
In case 1 each estimate below holds in either
limit of Lemma~\ref{a:jets} in which the
hypotheses hold. The word \emph{eventually}
refers to that limit, uniformly over the profiles.
On smooth sequence tests these limits are
\textup{(F)} and \textup{(I)}.
For moving tests it means eventually in
$\mathcal F$ for all times $u\ge d_\nu$,
uniformly on the indicated zones for all
side exponents in $[2,K_*]$.

Both settings satisfy Hypothesis~\ref{a:bounds},
by Lemmas~\ref{a:builtbounds} and~\ref{a:exactgeo}.
In case 1 the notation $\Re l_j$ in a cutoff
cost below includes the displacement at its
source. All comparisons on the ray use the
reference values.

\begin{lemma}[An independent jet weight at its source]\label{a:price}
Under Hypothesis~\ref{a:costdata} fix a level $i$.
The following estimates hold.
\begin{enumerate}
\item For every jet weight $W$ in \eqref{a:prices},
$W/R_i\to\infty$ on the whole zone of $i$.
On the active part of $i$ we also have
\[
            \frac{W}{1+R_i+\log(1+1/|h|)}\longrightarrow\infty .
\]
There are no such weights at the fastest level.
On each whole outer flank of any level $i$,
$\log(1+1/|h|)=o(R_i)$.
\item Let $j>i$ be the dependent node in $W$,
$c=c(j)\le i$, $\tau=v_i$ and $F=v_j$.
Throughout the zone of $i$, for constants
$C<\infty$ and $\kappa_1>0$,
\begin{equation}\label{a:cutlower}
       F-\Re l_j\le C F^{9/8}h^2,\qquad
       \Re l_j\ge\kappa_1 Z_c\gamma_c
\end{equation}
and
\begin{equation}\label{a:costlog}
               \log(W/R_i)\ge\Re l_j-\tau-C .
\end{equation}
For moving tests one can take $\kappa_1=16/M_{\rm path}$.
\item With the same notation and some $\kappa_2>0$,
\begin{equation}\label{a:three}
 \begin{array}{ll}
 F\le\tau^{3/2} & \Re l_j\ge F-o(1),\\
 \tau^{3/2}<F\le\tau^4 & \Re l_j\ge(1-o(1))F,\\
 F>\tau^4 & \Re l_j\ge\kappa_2 R_c .
 \end{array}
\end{equation}
In the last two ranges $\Re l_j\ge\tau^{4/3}$
eventually.
\end{enumerate}
\end{lemma}
\begin{proof}
\focus{Item 2. Comparing the exponential with its leader.}
Put $\mu=w_i$. In the notation of item 2 we have
$F\asymp Z_c$ and $F-\tau\to\infty$.
For all $k\le i$ the cosine used in $W$
is at least $(1-o(1))\gamma_i$, by
\eqref{a:phaseorder} and, for a displaced
input, Lemma~\ref{a:room}. Thus
$W\ge\tfrac12 e^{\Re l_j}\gamma_i$,
whereas $R_i\le2e^\tau\gamma_i$.
This proves \eqref{a:costlog}.

For a moving family the first bound is
\eqref{a:stripre} at $c$. For the second,
if $c=i$ use the side exponent of the
zone containing the source. If $c<i$,
the point is in the core $\sigma_c\ge1$
by the first-sector condition of
Definition~\ref{a:testpath}, hence belongs
to a zone of $c$. Either way that
definition gives $\kappa_1=16/M_{\rm path}$.

For a smooth family, on the width of
$i$ all lower terms through $c$ have
second derivatives bounded by
$C Z_c(1+v_c)^C$ by Lemma~\ref{a:jets}.
Their first vertical derivatives on
the ray are purely imaginary.
Taylor's formula on the width of $i$ bounds the real
error of the row by $C h^2 F (1+\log F)^C$.
To estimate the change of $l_j$ in the
ordinary argument, differentiate
\eqref{a:pathrow}. We are on the width of
each $k\le c$ and the displacement is
$O(|h|^{m_0})=O(1/w_c)$. Thus
Lemma~\ref{a:variation} applies to these
lower nodes along the displacement. Their
ordinary derivatives cost at most
$C Z_c(1+v_c)^C$. The chain rule for the
affine row therefore gives an additional
error at most $C|h|^{m_0}F(1+\log F)^C$
even when we are outside the width of $j$.
Since $v_c=O(\log F)$ and $m_0>2$,
this proves the first bound in \eqref{a:cutlower}.
For the second apply Corollary~\ref{a:linearangle}. When $c=i$ the choice
of $A_0$ bounds the slower terms by at most a
quarter of the leading real part before displacement.
When $c<i$ we are in a fixed core of $c$ and the
slower terms are $o(R_c)$. The bounded background
and relative $o(1)$ changes of node real parts from
Lemma~\ref{a:room} leave a fixed positive fraction
of $A_{jc}R_c$ in either case.

\focus{Item 3. The three ranges.}
In \eqref{a:cutlower} we have $|h|\le4/\tau$. In the first range
$F^{9/8}h^2=O(\tau^{27/16-2})=o(1)$.
For smooth curves the Taylor estimate is two-sided,
so in this range $\Re l_j=F+o(1)$.
In the second $F^{1/8}h^2=O(\tau^{-3/2})$.
In the third range, $R_c\le 2Z_c\gamma_c$,
so \eqref{a:cutlower} gives the bound with
$\kappa_2=\kappa_1/2$. If $c<i$,
$\gamma_c\ge\kappa_3/\mu$ by
Proposition~\ref{a:nesting}, so $R_c\ge\kappa_4F/\mu$
for constants $\kappa_3,\kappa_4>0$.
If $c=i$, $R_c\ge e^{\tau/2}$. Thus in the last
two ranges $\Re l_j$ exceeds $\tau^{4/3}$ eventually,
and in the first $\Re l_j-\tau\to\infty$.

\focus{Item 1. Absorbing the growth and height losses.}
The three ranges give $\Re l_j-\tau\to\infty$,
so \eqref{a:costlog} gives $W/R_i\to\infty$.
At a level with a jet weight we have $i<q-1$.
By Remark~\ref{a:activesign}, for every fixed
active margin we eventually have
$|h|>1/(4w_{i+1})$ on the active part.
Since $w_{i+1}\le w_j$, the height loss is
$O(1+\log w_j)=O(1+\log F)=O(1+v_c)=o(R_i)$.
On a whole flank simply use $|h|\asymp1/w_i$.
\end{proof}

So far we have controlled the error where it is made,
at the \emph{source}. The integral in the maximum
argument at a point $s_*$, the \emph{target}, also
uses errors from other points of the same test.
For instance, an error bounded by $e^{-cW(s)}$
may be multiplied there by $e^{N R_i(s)}$, with
$N$ chosen at the target. Thus we want a lower
bound for $W(s)/R_i(s)$ expressed in terms of
data at $s_*$. The points with very small
$R_i(s)/R_i(s_*)$ will be estimated separately.

\begin{definition}[Central and flank targets]\label{a:targets}
Fix $i<q-1$, put $p=i+1$, and use
\[
 \tau=v_i,\quad \mu=w_i,\quad g=v_p-v_i,\quad
             r=g'/\mu,\qquad w_p=(1+r)\mu .
\]
Let $s_*=u_*+ih_*$ be the target. A star on a
real-ray quantity, such as $g'$ or $w_p$, means
evaluation at $u_*$. On a quantity defined at
complex points, such as $\gamma_p$ or $R_i$,
it means evaluation at $s_*$. A \emph{central target}
is one with $|\theta_i|\le\pi/4$ in the zone of $i$.
A \emph{flank target} lies on an outer flank of $p$
with margin bounded by a fixed constant. In either
case $X_*=R_i(s_*)$.
\end{definition}

\begin{lemma}[Size of a target]\label{a:targetbounds}
Under Hypothesis~\ref{a:bounds}, each target of
Definition~\ref{a:targets} eventually lies in
every fixed core of $i$. Its size satisfies
\begin{equation}\label{a:targetsize}
  X_*\asymp
   \begin{cases}
      e^{\tau_*} &\text{at central targets},\\
      e^{\tau_*}g'_*/w_{p,*}&\text{at flank targets}.
   \end{cases}
\end{equation}
\end{lemma}
\begin{proof}
At either target $U_i/Z_i\to1$.
At a central target $\gamma_{i,*}\ge1/\sqrt2$
and $w_{i,*}\to\infty$. At a flank target
$\gamma_{p,*}=O(1/w_{p,*})$ whereas $g'_*\to\infty$.
Hence \eqref{a:phaseorder} at $p$ gives
$\gamma_{i,*}\asymp g'_*/w_{p,*}$.
The inclusion in each fixed slower core
is part of Proposition~\ref{a:nesting}.
\end{proof}

\begin{definition}[Defect costs for smooth joins]\label{a:costlist}
Fix any level $i$ and $A\ge A_0$ of
\eqref{a:costthreshold}. A \emph{cost} $W$
specifies the size of an error bound
$C e^{-cW}$ with $c>0$. A list of costs
on $\Omega_i$ consists of finitely many
pairs $(E_\nu,W_\nu)$ of the following kinds.
\begin{enumerate}
\item $E_\nu$ lies in the active part of
$i$. The cost is a weight \eqref{a:prices}
of level $i$.
\item For some $k>i$, $E_\nu$ lies both
in a fixed core and in the active part
of $k$. The cost is a weight
\eqref{a:prices} of $k$.
\item For some $k>i$, $E_\nu$ lies in a
fixed collar of $k$ and $W_\nu=V_k$.
\end{enumerate}
All core margins, active margins and
collar margins are fixed and positive.
In the first two cases compute the weight
at the input of its own level, allowing
the $O(|h|^8)$ displacement of
Lemma~\ref{a:room} when $K_*=4$.
Only terms with $s\in E_\nu$ are included
in an error bound at $s$. The sets
$E_\nu$ may overlap.
\end{definition}

The third case will arise from a smooth
join on a collar. By Lemma~\ref{a:price}
and Proposition~\ref{a:nesting}, every
listed $W_\nu$ satisfies $W_\nu/R_i\to\infty$
on $E_\nu$. At the fastest level the
only possible list is empty.

\begin{definition}[Defect costs on a moving path]\label{a:allowed}
Fix a margin $0<\eta_{\rm cost}\le1$.
A \emph{moving defect cost} at level $i$ is
one of the following numbers at the specified point.
\begin{enumerate}
\item A \emph{join cost}
$V_k$ for $k>i$
in the first sector of $k$ with $\sigma_k\le1$.
\item A cutoff cost $U_j$ or $U_j\gamma_m$
where $k\ge i$, $j>k$ is dependent,
$c(j)\le k$ and $m\le k$. The point
must be in the zone of $k$ for \emph{some}
side exponent in $[2,K_*]$ at the
given $A$. If $k>i$ require
$\sigma_k\ge\eta_{\rm cost}$.
\end{enumerate}
A defect satisfies the \emph{moving cost bound}
on a points filter if for some $\eta_{\rm cost}$
as above and some $r_{\rm cost}>0$ it is
eventually zero or has modulus at most
$e^{-r_{\rm cost}W}$ for a moving defect cost
$W$ at the point. Which cost applies
may depend on the point.
\end{definition}

There are only finitely many choices of indices
and therefore finitely many cost functions.
In item 2 take the union of the zones over
all side exponents as the domain before
imposing the condition on $\sigma_k$.
These costs bound the defect of a
\emph{function of time}. For its independent
derivatives at level $i$ we will allow just
the weights \eqref{a:prices} at $i$. For
a smooth join use the list in
Definition~\ref{a:costlist}.

\begin{symbols}{Comparing two times on a single curve}
$s,\ s_*$ & Source of the error and target point.\\
$\tau,\ \mu$ & Real logarithm $v_i$ and speed $w_i$ of the slower node.\\
$g,\ r$ & Gap of real logarithms and relative increase $g'/w_i$ in speed.\\
$W(s),\ X_*$ & Cost at the source and $R_i(s_*)$ at the target.\\
\end{symbols}

\begin{lemma}[Slower real parts at two times]\label{a:backbounds}
Assume Hypothesis~\ref{a:bounds} for the
reference nodes. Let $s=u+ih$ lie in the first
sector of $i$. Let $u_*$ be another real time
on the same curve and $\tau_*=v_i(u_*)$.
Both times range over the interval of the
hypothesis. For each fixed $0<\eta_{\rm b}\le1/16$
we have eventually for all such times and
all $k\le i$
\begin{equation}\label{a:backconstant}
 Z_i(u)\gamma_i(s)\ge\eta_{\rm b} Z_i(u_*)
 \quad\Longrightarrow\quad
 Z_k(u)\gamma_k(s)\ge (\eta_{\rm b}/e) Z_k(u_*).
\end{equation}
Consequently for each fixed $c_0>0$ there
is $c_1>0$ such that
\begin{equation}\label{a:backscale}
 R_i(u+ih)\ge c_0 e^{\tau_*}
       \quad\Longrightarrow\quad R_k(u+ih)\ge c_1 Z_k(u_*).
\end{equation}
\end{lemma}
\begin{proof}
Put $\tau=v_i(u)$ and $\mu=w_i(u)$.
For $k=i$ the assertion is immediate.
Let $k<i$ and use $\tau=v_i$ as a real
coordinate. If $\tau\le\tau_*$, then
$v_k(u)-v_k(u_*)\ge\tau-\tau_*$
because $dv_k/d\tau=w_k/\mu\le1$.
By \eqref{a:phaseorder} and the assumed
bound, $\gamma_k\ge\gamma_i\ge\eta_{\rm b} e^{\tau_*-\tau}$.
Multiplying gives \eqref{a:backconstant}.

Suppose $\tau>\tau_*$ and write
$\Delta_{ki}=1-w_k/\mu=(v_i-v_k)'/\mu$.
The growth bounds on $v_i-v_k$ give
$1/\mu\le \Delta_{ki}<1$ eventually. We have
\[
 \Big|\frac{d\log \Delta_{ki}}{d\tau}\Big|
 \le\frac{|(v_i-v_k)''|}{\mu(v_i-v_k)'}
            +\frac{|v_i''|}{\mu^2}
 \le C\tau^{-7/8}.
\]
Indeed $v_i-v_k\le\tau$ and
Hypothesis~\ref{a:bounds}(1) applies
to both $v_i$ and the gap. Set
\[
 B_\tau=\min\{\tau-\tau_*,\,\log(1/\Delta_{ki}(u))\}.
\]
Since $B_\tau=O(\log\tau)$, the variation
of $\log \Delta_{ki}$ over
$[\tau-B_\tau,\tau]$ is $o(1)$. Thus
$\Delta_{ki}$ on this interval is at most
twice its value at the source. Using
monotonicity of $v_k$ and integrating
$dv_k/d\tau=1-\Delta_{ki}$ there gives
\[
 v_k(u)-v_k(u_*)\ge B_\tau-2\Delta_{ki}(u)B_\tau
                         \ge B_\tau-2/e .
\]
Now $\gamma_k\ge\max(\gamma_i,\Delta_{ki}(u)/16)$
by \eqref{a:phaseorder}. In the two cases
defining $B_\tau$, respectively,
$\gamma_i\ge\eta_{\rm b} e^{-B_\tau}$ or
$\Delta_{ki}(u)/16\ge\eta_{\rm b} e^{-B_\tau}$.
Multiplying proves \eqref{a:backconstant}
since $2/e<1$. For \eqref{a:backscale}
take $\eta_{\rm b}=\min(c_0/2,1/16)$ and use
$U_j/Z_j\to1$ for $j\le i$.
\end{proof}

\begin{lemma}[Comparison with a target]\label{a:transport}
Assume Hypothesis~\ref{a:costdata}. Let
$i<q-1$, $p=i+1$ and use
Definition~\ref{a:targets}. A cost $W$ at the
source $s=u+ih$ comes from
Definition~\ref{a:costlist} in the smooth
case and Definition~\ref{a:allowed} in the
moving case. The target $s_*$ lies on
the same curve. The estimates are uniform
in \emph{both} times over the interval of
the chosen limit. For moving tests both
times can be anywhere in
$[d_\nu,\infty)$, eventually in $\mathcal F$.

All constants denoted by $\kappa$ below, with
or without a subscript, are strictly positive.
In items 1 and 2 let $\rho>0$ be fixed
and require $R_i(s)\ge\rho X_*$.
\begin{enumerate}
\item If $r_*\le r_{\max}$ for fixed $r_{\max}$
and the target is of either kind, then
$W/R_i\ge \kappa_{r_{\max}} e^{g_*}/g'_*$.
\item At a central target with no restriction
on $r_*$, $W/R_i\ge e^{\kappa g_*}$ with $\kappa>0$
independent of $r_*$.
\item For any cost from a faster level $k>i$
there are the following bounds at the source,
independent of the target,
\begin{equation}\label{a:localtarget}
       W\ge \kappa V_p,\qquad
       W/R_i\ge \kappa\,e^g/(1+g').
\end{equation}
The second bound also holds for a cutoff
cost at $i$ in the first range of
\eqref{a:three}.
\item For every fixed $D_1>0$, if
$|h|w_p\le D_1$ and $r\ge r_{\rm tube}$,
with $r_{\rm tube}$ sufficiently large
depending on $D_1$, then every cost
present satisfies $W\ge \kappa_{D_1}V_p$.
This local estimate is independent of
the target.
\end{enumerate}
\end{lemma}

\begin{proof}
For a cutoff at $i$ use $j$, $F=v_j$
and $c=c(j)$ as in Lemma~\ref{a:price}.
We first prove the local estimates of item 3.
For the comparison of two times in items 1
and 2 we combine them with
Lemma~\ref{a:backbounds}. The proof of
item 4 returns to a single point in the
wider tube.

\focus{Item 3. Costs from a faster level.}
At a faster cutoff level $k\ge p=i+1$
the source is in a fixed core of $k$.
Here $W\ge R_k$ eventually by
Lemma~\ref{a:price}. If $k>p$
then $R_p=o(R_k)$ and the point
is also in a fixed core of $p$.
For $k=p$ we already have
$\sigma_p\ge\eta>0$ with fixed $\eta$.
Thus $W\ge \kappa R_p\ge \kappa' V_p$.
Also \eqref{a:phaseorder} gives
$\gamma_i\le 8(\gamma_p+g'/w_p)$, so
$\gamma_p/\gamma_i\ge \kappa/(1+g')$.
This proves both inequalities in
\eqref{a:localtarget} for these costs.

For a join at $k>p$ we have
$\sigma_k\le C$ and $\sigma_p\ge1$.
Writing $\Delta=v_k-v_p$, we obtain
$R_p/V_k\le 16 e^{-\Delta}(C+\Delta')=o(1)$
by \eqref{a:phaseorder}. Thus $W=V_k$
satisfies the preceding bounds as well.
For a join at $k=p$ we have $W=V_p$
and $R_i\le16 Z_i(C+g')/w_p$.
This proves \eqref{a:localtarget} even at
$\sigma_p=0$, outside the zone of $p$.
The second inequality also holds in the first range of
\eqref{a:three} for a cutoff cost at $i$, since
$F\ge v_p$ and $W/R_i\ge \kappa e^{F-\tau}$.

\focus{Items 1 and 2. Moving a gap estimate along the ray.}
Regard $\tau$ as a real coordinate. Then $dg/d\tau=r$
and $|d\log g/d\tau|\le M_{\rm path}$ by
Hypothesis~\ref{a:bounds}(1).
If $\tau\ge\tau_*-C_0$, integration (or
monotonicity for $\tau\ge\tau_*$) gives
$g\ge e^{-M_{\rm path}C_0}g_*$.
For a central target the size condition
$R_i(s)\ge\rho X_*$ implies this lower bound
on $\tau$ for some fixed $C_0>0$, since
$R_i(s)\le2e^\tau$ and $X_*\asymp e^{\tau_*}$
by Lemma~\ref{a:targetbounds}. Also
$\log(1+g')=o(g)$ by Hypothesis~\ref{a:bounds}(1).
Thus item 2 follows for all costs covered by
the second bound of \eqref{a:localtarget}.

\focus{Item 1. Bounded speed ratio.}
For item 1 we need a lower bound on $g-g_*$ itself.
The ratio $e^g/g'$ is increasing eventually because
$|g''|/(g')^2=o(1)$ by Hypothesis~\ref{a:bounds}(1). So only
$u<u_*$ needs attention. By Lemma~\ref{a:targetbounds},
\[
  0\le\tau_*-\tau\le C+\log(1+1/r_*)=O(\log\tau_*).
\]
Indeed $g'_*\ge1$ and $\mu_*\le\tau_*^2$ eventually.
When $r_*\le r_{\max}$, $g\le g_*\le 2r_{\max}\mu_*$ on this
interval. With $\omega=1/8$,
\[
 \left|\frac{d\log g'}{d\tau}\right|
     \le C g^\omega/\mu,\qquad
 \left|\frac{d\log\mu}{d\tau}\right|
     \le C\tau^{-1+\omega}.
\]
The first bound is $O(\tau_*^{9/64-1})$ there
since $g\le C\tau_*^{9/8}$ and $\mu\ge\tau/2$.
The second is $O(\tau_*^{-7/8})$. Both
integrate to $o(1)$ on the interval, so $r\sim r_*$
and $g'\sim g'_*$ there. Hence
$g_*-g\le C r_*(1+\log(1+1/r_*))=O_{r_{\max}}(1)$.
Together with $g'\sim g'_*$ this proves item 1 for
every cost covered by the second bound of \eqref{a:localtarget}.
In the remaining two ranges of \eqref{a:three},
$g_*\le 2r_{\max}\mu_*=O_{r_{\max}}(\tau^{1+\omega})$ at relevant
points, even if $u\ge u_*$. Inserting
$\Re l_j\ge\tau^{4/3}$ from
Lemma~\ref{a:price}(3) into \eqref{a:costlog}
proves item 1 for these remaining costs.

\focus{Item 2. Remaining costs at central targets.}
For a cutoff at $i$ in the middle range
of \eqref{a:three}, use $F\ge g\ge \kappa' g_*$
and $\tau=o(F)$ in \eqref{a:costlog}.
In the last range, $\tau=o(\Re l_j)$
by Lemma~\ref{a:price}(3).
Since the target is central, $R_i(s)\ge
\rho X_*\ge c_0 e^{\tau_*}$. Apply
Lemma~\ref{a:backbounds} with $k=c(j)=c$.
By \eqref{a:backscale} we get $R_c\ge\kappa_{\rm b} Z_c(u_*)$
for some $\kappa_{\rm b}>0$.
Since $g_*\le F_*\le C Z_c(u_*)$, the last range
of \eqref{a:three} gives
\[
       \Re l_j\ge\kappa_2 R_c\ge (\kappa_2\kappa_{\rm b}/C)\,g_*.
\]
Substitution in \eqref{a:costlog} concludes item 2.

\focus{Item 4. The wider vertical tube.}
If $|h|w_p\le D_1$ and $r\ge r_{\rm tube}$, then
$|h|\mu\le D_1/(1+r_{\rm tube})$ and $\gamma_i$ is bounded
below. Thus the point is in a fixed core of $i$.
It remains to treat a cutoff weight at $i$.
Every $\gamma_k$ through $i$ has a positive
lower bound, also for the actual smooth inputs.
Since $F\asymp Z_c$, \eqref{a:cutlower}
gives $\Re l_j\ge \kappa' F$ with $\kappa'>0$.
If $\kappa' F\ge v_p$, this is enough.
Otherwise $F\le v_p/\kappa'$ and
$F^{9/8}h^2\le C_{D_1}v_p^{-7/8}$.
Thus $\Re l_j\ge F-o(1)\ge v_p-o(1)$.
In both cases $W\ge \kappa''e^{v_p}\ge \kappa''V_p$.
\end{proof}

\begin{remark}[How the free-curve construction gives the tube bound]
On the constructed smooth curves the stronger
bound $W\ge c e^{v_p}$ for weights at $i$
also illustrates the role of the cap in
Construction~\ref{a:freecurve}. If $p$ is dependent, its row can be read on
the width $D_1/w_p$, so $\Re l_p=v_p+o(1)$ there.
This is still true under the displacement
$O(|h|^{m_0})$ by Lemma~\ref{a:variation}. When $j>p$,
evaluate both $l_j$ and $l_p$ at the input used
in $W$. Their common terms cancel exactly.
The row for $l_j-l_p$ has positive last coefficient
at an index at most $i$, and hence has positive real
part by the core case of Corollary~\ref{a:linearangle}
and Lemma~\ref{a:room}. This gives
$W\ge c e^{v_p}$ also for $j=p$.

If $p$ is free, let $j_+$ be the first dependent node
after it. Such a node exists because $j$ is dependent.
We have $c(j_+)\le c(j)\le i$, since a larger leader
would give $v_{j_+}\gg v_j$ at the anchors in contradiction
to $j_+\le j$. The block of $j_+$ contains its leader
and all intervening nodes, including $i$ and $p$.
In our slowest-first indexing the free nodes of a
saturated block precede the dependent ones. This
reverses the order in Section~\ref{s:chapter}.
Thus every node from $c(j_+)$ through
$p$ is free. From $c(j_+)+1$ through $p$ all increments
are capped using $j_+$, so $v_p=o(Z_{c(j_+)})$ by
the capped-increment proof. Here
$\Re l_j\ge cZ_{c(j)}$ since the cosines through $i$
are bounded below. Thus the same bound holds.
\end{remark}

\subsubsection{A quantitative bound for the wider slab}

For a smooth curve we can ask for the width
in the faster logarithm after we find a positive
rate in Lemma~\ref{a:transport}. For a moving
test the available width was fixed at the
outset. We therefore record a rate in terms
of the same path constant that fixed this width.

\begin{lemma}[Size and decay rate of moving defect costs]\label{a:exactprice}
On every moving family, eventually in
$\mathcal F$ and uniformly beyond $d_\nu$,
the following estimates hold.
\begin{enumerate}
\item At level $i$, every cost $W$ of
Definition~\ref{a:allowed} tends to infinity
on its domain, with $W\ge e^{v_i/3}$.
On the zone, $W/R_i\to\infty$ wherever
the cost is present. On any fixed active
part with $i<q-1$,
\[
   W/(1+R_i+\log(1+1/|h|))\longrightarrow\infty .
\]
These statements include the independent jet
weights \eqref{a:prices} on that zone.
\item Take $i<q-1$ and a central target $s_*$
at level $i$ as in Definition~\ref{a:targets}.
If $R_i(s)\ge R_i(s_*)/8$ on the same curve,
then for each cost present at $s$
\[
         W(s)/R_i(s)\ge \exp(2\lambda_{\rm path} g_*),
         \qquad g_*=(v_{i+1}-v_i)(\Re s_*) .
\]
Both source and target times may vary
arbitrarily beyond $d_\nu$.
\end{enumerate}
\end{lemma}
\begin{proof}
\focus{Item 1. Size at the source.}
Consider first a cutoff cost with index $k\ge i$
in Definition~\ref{a:allowed}(2). Its source
belongs to a zone of $k$ for at least one
side exponent in $[2,K_*]$. There $W\ge R_k\ge e^{v_k/2}$
eventually by Lemmas~\ref{a:price} and~\ref{a:exactgeo}.
A join at $k>i$ has cost $e^{v_k}/w_k\ge
e^{v_k/2}$ eventually. For costs at $i$
the two ratio limits are Lemma~\ref{a:price}.
For faster costs, Lemma~\ref{a:transport}(3)
gives both $W\ge cV_{i+1}$ and
$W/R_i\to\infty$. By Remark~\ref{a:activesign},
$|h|>1/(4w_{i+1})$ at an active point, so
$\log(1+1/|h|)=O(1+\log w_{i+1})=o(V_{i+1})$.

\focus{Item 2. How far back can the source lie?}
Use the notation
$p=i+1$, $\tau=v_i$, $\mu=w_i$, $g=v_p-v_i$
of Lemma~\ref{a:transport}. For a cutoff
at $i$ write $F=v_j$ and $c=c(j)$.
Take $\rho=1/8$. Since $X_*\ge e^{\tau_*}/4$,
at relevant sources
$e^\tau\gamma_i\ge e^{\tau_*}/64$.
In particular $\tau\ge\tau_*-\log64$.
Integrating $0\le d\log g/d\tau\le M_{\rm path}$
gives $g\ge64^{-M_{\rm path}}g_*$.

\focus{Costs controlled by the gap.}
For a faster cost use Lemma~\ref{a:transport}(3).
The loss $\log(1+g')+O(1)$ is $o(g)$ since
$g'\le g^{9/8}$. For a cutoff at $i$
we have $F\ge v_p$ and by \eqref{a:costlog}
$\log(W/R_i)\ge\Re l_j-\tau-O(1)$.
In the first range of \eqref{a:three}
this last expression is at least $g-O(1)$.
In the middle range it is at least
$(1-o(1))F$ since $\tau=o(F)$.
Thus in all these cases
\[
       \log(W/R_i)\ge g/2\ge 64^{-M_{\rm path}}g_*/2
\]
eventually.

\focus{A cutoff with $F>\tau^4$.}
We need a bound in terms of the leader
at the target, even when the source is
much farther along the ray. Apply
Lemma~\ref{a:backbounds} with $k=c(j)$
and $\eta_{\rm b}=1/64$ in \eqref{a:backconstant}.
It gives $Z_c\gamma_c\ge Z_c(u_*)/(64e)$.
By \eqref{a:cutlower} with the constant
$16/M_{\rm path}$,
$\Re l_j\ge g_* /(4e M_{\rm path}^2)$
since $g_*\le F_*\le M_{\rm path} Z_c(u_*)$.
Lemma~\ref{a:price}(3) gives $\tau=o(\Re l_j)$.
By \eqref{a:costlog},
$\log(W/R_i)\ge g_* /(8e M_{\rm path}^2)$
eventually.

\focus{One rate for both estimates.}
By \eqref{a:extent},
$D_{\rm path}\ge64^{M_{\rm path}}$
and $D_{\rm path}>2e M_{\rm path}^2$.
Thus both coefficients of $g_*$ just
obtained exceed $(4 D_{\rm path})^{-1}=
2\lambda_{\rm path}$.
\end{proof}

In particular a finite sum of bounds with positive
rates and fixed prefactors implies the moving
cost bound. At any point where the sum is nonempty,
use the smallest of its costs and half the smallest
rate. Since each cost diverges, the new bound
absorbs the sum of the prefactors. The empty
sum is zero.

\source{Hilbert16/Realization/Lists.lean, Moving/Costs.lean}
\source{Hilbert16/Defects/Track.lean, Targets.lean, Strip.lean}

\source{Hilbert16/Flags/MovingWeights.lean, JointScale.lean}
\source{Hilbert16/Flags/GapTargets.lean, RayWeights.lean}

\subsubsection{Moving the origin on one ray}

Suppose that a proposed estimate fails arbitrarily far
along a single ray. We will want to treat the offending
points as the origins of a new family of tests. It
matters that these tests follow the original free curves.
Applying Construction~\ref{a:freecurve} anew at each point
could change the functions $P_j,Q_j$ used in a cap.

\begin{lemma}[Translated tests]\label{a:translate}
Fix any one index $n$ satisfying the initial positivity
conditions of Construction~\ref{a:freecurve}. Let
$T_\nu\to+\infty$ and use the free logarithms
$l_{j,n}(s+T_\nu)$ on the $\nu$th test. Recompute the
dependent nodes by \eqref{a:pathrow} with profiles
$Y_\nu(s)$ satisfying the hypotheses of
Lemma~\ref{a:jets} with common bounds and a
common compact range. For each fixed $B>0$,
to obtain the family estimates on $u\ge-B$
require the profiles on the indicated widths
already for $u\ge-B-1$, eventually in $\nu$.
For the individual estimates on any fixed
member they need only be available on a tail.
For higher derivatives assume the
corresponding profile bounds.

With $\nu$ as the family index, the three conclusions
of Lemma~\ref{a:jets} hold in \textup{(F)} and
\textup{(I)} of Definition~\ref{a:request}, uniformly
in the profiles with the stated bounds. Here
$l_0(s)=\alpha_\nu e^s$, $\alpha_\nu=v_{0,n}^*e^{T_\nu}>0$.
The conclusions of Lemmas~\ref{a:variation}
and~\ref{a:room} hold with the same uniformity.
The translated curves satisfy Hypothesis~\ref{a:bounds}.
With $A$, $K$ and the displacements as in
Hypothesis~\ref{a:costdata}(1), they satisfy that
hypothesis as well. In particular nesting and the
comparison at two points on the same translated
curve hold in both limits.
\end{lemma}
\begin{proof}
First keep the original time $t=u+T_\nu$. On the
fixed ray $v_{0,n}^*e^t\to\infty$. Every uncapped
increment has a fixed positive coefficient, as does
the linear term accompanying each tower. For a cap
the decisive estimate is
\[
       \frac{pr}{(p+r)Z_c}
          \le \frac{p}{Z_c}
          \le C_n e^t\exp(-v_{0,n}^* e^t)\longrightarrow0 .
\]
Here $c$ is free. Thus the estimate is independent
of all the $Y_\nu$. In particular we need no limit
$\eta\to0$ for the fixed cap.

We explain how to put all the varying profiles
on this one original ray. Fix $B>0$, and
write $t_\nu=T_\nu-B$. The extra unit
of time in the hypothesis lets us extend
the backgrounds to the left of $t_\nu$.
In the affine rows use
the vector of background values
\[
       \mathbf b_\nu(t,h)=
         \big(h_j(Y_\nu(t-T_\nu+ih))\big)_{j\ {\rm dependent}} .
\]
As functions of this vector the backgrounds
are just coordinate projections, defined
on the whole complex vector space. We may
therefore extend these background values
even if the original domain of $Y_\nu$
is not convex.

Choose a smooth real cutoff $\chi$ equal
to zero on $(-\infty,-1]$ and one on
$[0,\infty)$. On the original ray use
\[
       \big(\chi(t-t_\nu)+ih\chi'(t-t_\nu)\big)
                    \,\mathbf b_\nu(t,h)
\]
for $t>t_\nu-1$ and zero earlier. The
multiplier $\varphi$ satisfies
$\partial_h\varphi=i\partial_t\varphi$ at $h=0$,
so these are reference profiles in the
background coordinates. Their $C^2$
bounds are common. Indeed their transition
occurs where even the slowest width
$D_0/w_0(t)$ tends to zero, and the
bounds for the derivatives of $\chi$
are independent of $\nu$. This argument
works at any requested fixed higher order
with the corresponding bounds on the
original profiles.

Apply the individual estimates on the original
ray to this bounded family of profiles.
Lemma~\ref{a:jets} gives a common time
threshold for each estimate. In Lemmas~\ref{a:variation}
and~\ref{a:room} the independent variations
can be made directly in the background
coordinates. On $t\ge t_\nu$, displacements
of $Y_\nu$ by $O(1/w_j)$ or $O(|h|^{m_0})$
give displacements of those same orders in
the background values. Indeed the $h_j$ have
bounded derivatives on a fixed neighbourhood
of the common compact range. The chain rule
then gives the derivative estimates of
Lemma~\ref{a:variation} in the original variables,
including those for the reciprocal speeds.
The independent changes in real background
values and velocities of Lemma~\ref{a:room}
already use the background coordinates.
Thus both lemmas hold on the translated portion.

For $t\ge t_\nu$ the extended backgrounds
and their derivatives are exactly the
specified ones. Thus $v_j,w_j$ there
are the specified real values and speeds,
and every width $|h|w_j\le D_1$ is
unchanged by the translation. The bounds
on any additional vertical segments
used in \eqref{a:three} and in the wider
tube of Lemma~\ref{a:transport} are the
bounds on the corresponding translated
segments. In the tube the extra height
at $p$ still satisfies $|h|w_i\le D_1/(1+r)$
and is inside the available slower
width. For the two-point estimates of
that lemma both endpoints and the entire
real interval of integration stay in
$t\ge t_\nu$ on the same member. The
derivatives with respect to $\tau=v_i$
are unchanged. So are the real parts at
the source and the ray values at the
target time in Lemma~\ref{a:backbounds}.

Each geometric request thus has a threshold
$t_0$ in original time independent of $\nu$.
For \textup{(F)} use $T_\nu-B\ge t_0$.
For \textup{(I)} on any one member
make the same extension from a time at
which its profile is available and use
the individual estimates past that time.
Lemma~\ref{a:builtbounds} now gives
Hypothesis~\ref{a:bounds}, hence
Proposition~\ref{a:nesting}. The displaced
estimates give case 1 of
Hypothesis~\ref{a:costdata}, hence
Lemmas~\ref{a:price} and~\ref{a:transport}.
The functions themselves still have to
satisfy the required estimates on these
tests. Translation of the geometry alone
makes no assertion about their bounds.
\end{proof}

\subsubsection{Two angles at the same height}

Draw a vertical line through a real point of a test. Go up
until the faster node is on its joining collar. Look at the
two complex numbers at this \emph{same} height. Divide each
by its own modulus to see their angles.

\begin{localfigure}
\begin{tikzpicture}[x=2.55cm,y=2.55cm,font=\small]
 \foreach \j/\angl/\col in {0/42/Jade,1/84/Ochre}{
  \begin{scope}[shift={({2*\j},0)}]
   \draw[Stone,->] (0,0)--(1.28,0);
   \draw[Stone,->] (0,0)--(0,1.20);
   \draw[Stone!50] (1,0) arc (0:90:1);
   \draw[\col,line width=1.15pt,-{Stealth}] (0,0)--(\angl:1);
   \draw[\col,densely dashed] (\angl:1)--({cos(\angl)},0)
      node[below] {$\gamma_{\j}$};
   \node[\col,anchor=south west] at (\angl:1) {$z_{\j}/U_{\j}$};
   \node[below] at (1,0) {$1$};
  \end{scope}}
\end{tikzpicture}
\caption{Directions of the slower node (left) and the faster node (right). Projections on the horizontal axis give the two cosines.}
\end{localfigure}

For numbers to put on this picture take two free nodes
with $v_0(u)=A e^u$ and $v_1(u)=2Ae^u$ for large $A$.
Put $\tau=Ae^u$. The angles at height $h$ are
$\tau\sin h$ and $2\tau\sin h$. Where the second angle
is nearly $\pi/2$, the first is nearly $\pi/4$.
On the particular line in the faster collar where
$w_1\gamma_1=\varepsilon$,
\[
  h\sim\frac{\pi}{4\tau},\qquad
  R_0\sim\frac{e^\tau}{\sqrt2},\qquad
  R_1\sim\frac{\varepsilon e^{2\tau}}{2\tau}
                          =\varepsilon V_1 .
\]
Thus $R_0=o(R_1)$ even when $\varepsilon$ is a very small
fixed number. A coefficient allowed growth $e^{C R_0}$
is negligible beside $e^{aR_1}$ for every fixed $a>0$.
The reverse inference would fail. Decay $e^{-C R_0}$
for each fixed $C$ gives no specified rate in $R_1$.
The estimates just proved let us use a maximum principle
to obtain decay $e^{-c V_1}$ in this situation when
the appropriate expansion vanishes.

\subsection{Expanding one scale at a time}\label{a:trees}

Suppose $X\gg Y\gg1$. Compare $e^{-X}$ with $e^{-NY}$ for
every fixed positive integer $N$. No matter how many terms of
a power series in $e^{-Y}$ we keep, we may still have no
information at the precision $e^{-X}$. The way out is to
keep the \emph{function} of $Y$ as a coefficient at the
$X$ level. We can ask a separate question about its
expansion at the $Y$ level.

This section specifies the estimates with which we use such
coefficients. They will be needed in two settings. The first
is an ordinary analytic expression in the nodes and parameters.
The second is an expression restricted to a graph, where the
equations defining the graph themselves have expansions.
In the second setting a function and its coefficients can
be evaluated at different points.

\subsubsection{Trees of coefficients}

Continue to number the nodes $z_0,\ldots,z_{q-1}$ from
slowest to fastest. Write an exponent vector in the order
$(a_{q-1},\ldots,a_0)$ and compare such vectors lexicographically.
The first component still refers to the fastest node.
Write $y$ for ordinary input. In the sequence applications
we use a connected complex polydisc $J$ centred at a
real point. In the holomorphic tests $J$ can be any
set in the ordinary space, with analyticity at each
of its points. We may work locally near any complex centre.
For the use of generalized expansions in
quasianalytic algebras and in the study
of transition maps see \cite{GenSeries,KRS,Speis,GKS}.
Here we keep the actual coefficient functions
at the intermediate levels as part of the
data, even if every formal coefficient
below them vanishes.

\begin{definition}[Tree of coefficients]\label{a:tree}
A tree of depth zero consists of two holomorphic functions
on $J$, one for each sign of the imaginary direction of the
test. They form a leaf. A tree of depth $i+1$ has
\begin{itemize}
\item an actual function $F$ at level $i$, called a row,
\item a set $S\subset\R$ with $S\cap(-\infty,d]$ finite
for every real $d$,
\item for each $t\in S$, a tree of depth $i$ with row $F_t$
at level $i-1$, or leaf $F_t^\pm$ at depth zero.
\end{itemize}
At an exponent outside $S$ use the zero tree. Every leaf
in the whole tree is holomorphic on the \emph{same} $J$.
The top row of a full tree $D$ of depth $q$ is
its root, with function $D_{\rm root}$.
Each row is a function of all the nodes and ordinary
arguments. We will require local formulas in fewer
variables at the points where we use a row. The
leaf function on the full inputs uses the positive
sign if $\Im z_0\ge0$ and the negative sign otherwise.
This agrees with the height convention off the ray
on the zones in use. The full tree with the support and
leaf properties above is called \emph{legal on $J$}.
The row $F$ is the \emph{parent} of its children $F_t$.
Children of the same parent are \emph{siblings}, ordered
by their real edge labels $t$. An earlier sibling of
$F_t$ has label $b<t$. The labels from the root to a
given row or leaf form its \emph{prefix}. The root
has the empty prefix. A full prefix $a$ reaches a
leaf and is an \emph{exponent} of the tree. The leaf
functions $F_a^\pm$ are its two formal coefficients.
\end{definition}

Here a row is an actual function to be expanded.
The rows of \eqref{a:pathrow} were affine formulas
for the logarithms of nodes. They specify part of
the input of the functions in the tree.

The support condition on $S$ is called \emph{left finiteness}.
It implies that a nonempty subset of $S$ has a least element.
Applying this at most $q$ times shows that if there is a
nonzero leaf, there is a first exponent with a nonzero
coefficient on at least one side. Here zero means identically
zero on $J$. On a connected polydisc this is equivalent
to being zero as a germ by the identity theorem.
A function whose value happens to vanish at the centre
need not be the zero germ.

\begin{example}[The merging branches]\label{a:mergetree}
In Example~\ref{e:merging} take $z_0=L$. The full
tree of $F=y^2-e^{-L}$ has depth one. Its support
is $\{0,1\}$ and its leaves on either side are
\[
                 F_0^\pm(y)=y^2,\qquad F_1^\pm(y)=-1.
\]
The first exponent is zero even at the centre
$y=0$, since $y^2$ is a nonzero germ there.
If we \emph{restrict the equation} to the graph
$y=0$ chosen by $F_y=2y=0$, the new tree has
a zero coefficient at exponent zero and first
nonzero coefficient $-1$ at exponent one.
This change explains why the order must be
computed again after a restriction.
\end{example}

\begin{example}\label{a:treeexample}
Let $X=z_1$, $Y=z_0$ and consider
\[
 F=\frac{y^2}{1-e^{-Y}}+e^{-X+3Y}
      +e^{-2X}(y+e^{-Y}).
\]
The first support is $\{0,1,2\}$. Its three children are
$y^2/(1-e^{-Y})$, $e^{3Y}$, and $y+e^{-Y}$.
The exponents below the first child are $0,1,2,\ldots$,
all with coefficient $y^2$. The exponent below the second
child is $-3$, with coefficient $1$. The exponent $(1,-3)$
is positive and greater than \emph{every} $(0,n)$.
This is why the whole set of exponents need not be left
finite in the lexicographic order. The parent has a
finite cutoff, and each child has a separate finite cutoff.
\end{example}

\begin{localfigure}
\begin{tikzpicture}[x=1.55cm,y=.9cm,
 vert/.style={inner sep=4pt,text=Ink},
 arr/.style={draw=Jade,line width=.65pt,-{Stealth[length=4pt]}},
 tag/.style={font=\small,fill=white,inner sep=1.8pt,text=Ochre}]
\node[vert](F) at (0,0) {$F$};
\node[vert](A) at (-2.35,-1.5) {$y^2/(1-e^{-Y})$};
\node[vert](B) at (0,-1.5) {$e^{3Y}$};
\node[vert](C) at (2.35,-1.5) {$y+e^{-Y}$};
\draw[arr](F)--node[tag]{$0$}(A);
\draw[arr](F)--node[tag]{$1$}(B);
\draw[arr](F)--node[tag]{$2$}(C);
\node[vert](A0) at (-3.18,-3) {$y^2$};
\node[vert](A1) at (-2.35,-3) {$y^2$};
\node[vert](Ae) at (-1.52,-3) {$\ldots$};
\node[vert](B0) at (0,-3) {$1$};
\node[vert](C0) at (1.9,-3) {$y$};
\node[vert](C1) at (2.8,-3) {$1$};
\draw[arr](A)--node[tag]{$0$}(A0);
\draw[arr](A)--node[tag]{$1$}(A1);
\draw[arr](A)--(Ae);
\draw[arr](B)--node[tag]{$-3$}(B0);
\draw[arr](C)--node[tag]{$0$}(C0);
\draw[arr](C)--node[tag]{$1$}(C1);
\end{tikzpicture}
\caption{The two levels of coefficients in Example~\ref{a:treeexample}. Edge labels are exponents.}
\end{localfigure}

\focus{Two meanings of zero.}
A formally zero tree has zero leaves on both sides along
every path. It may still have rows given by functions whose
vanishing has yet to be proved. An actual zero tree has zero
rows as well. Replacing the former by the latter throughout
a calculation, without a uniqueness argument, could remove
the very function whose isolated zeros we are counting.

\begin{definition}[Central rows and clean trees]\label{a:clean}
Follow only edges marked zero, starting at the root. Call
these the central rows. A tree is \emph{clean} if no negative
edge occurs at a central row and the two values of the
central leaf agree. When the leaf functions are defined
on the entire ordinary space, require equality everywhere,
even though holomorphy is required only at points of $J$.
Thus we can extend the two central leaves from $J$
by making the same choice for both at every other point.
Denote the common function by $g=D_{\rm centre}$
for a clean tree $D$.
Negative edges below a strictly positive one are allowed,
as in Example~\ref{a:treeexample}. A \emph{signed}
tree allows arbitrary real edge labels subject
to left finiteness. For example, the tree of
$e^{z_0}$ has a negative label $-1$ but its
two leaves at that exponent are both $1$.
The signs $+$ and $-$ on a leaf always
refer to the sign of $h$.
\end{definition}

\subsubsection{Where the estimates apply}\label{a:places}

Along a test let $s=u+ih$ be the complex parameter. Write
$R_i=\Re z_i$, $U_i=|z_i|$, $\gamma_i=R_i/U_i$.
Use the regions of Definition~\ref{a:side}. The zone
of $i$ lies inside those of all slower levels, but
the level-$i$ row is available only on the active
part. For $i<q-1$ this means excluding the interior
of a fixed core of $i+1$. At the fastest level
the whole zone is active. On a joining collar both
neighbouring rows are available. Write
$w_i=(\log Z_i)'$ on the reference ray. The collar
$\varepsilon\le w_i\gamma_i\le 2\varepsilon$ is part
of the \emph{outer flank} $w_i\gamma_i\le 2\varepsilon$
inside the zone. We distinguish an estimate on each
fixed collar from one on the entire flank. Points on the
side of the zone need never enter any one fixed collar.
Only the fastest row is evaluated
at $h=0$. At a leaf take the sign of $h$.

For a row at level $i$ it is useful to abbreviate the allowed
logarithm of a growth bound by
\[
 H_i=1+R_i+
 \begin{cases}
   \log(1+|h|^{-1}) & i<q-1,\\
   0 & i=q-1 .
 \end{cases}
\]
The height term allows a power of $|h|^{-1}$. We cannot charge
this power to $R_i$ indiscriminately. On a flank of level
$i$ it is $o(R_i)$. For $i>0$ the essential distinction is
\begin{equation}\label{a:twoloss}
 \frac{H_{i-1}}{R_i}
   \begin{cases}
     \to0 &\text{on each fixed collar},\\
     \le A^{-1}+o(1)&\text{on the whole flank}.
   \end{cases}
\end{equation}
Thus a lower row of growth $\exp(C H_{i-1})$ costs less
than $\exp(\eta R_i)$ for any given $\eta>0$ on the whole
flank if $A$ is sufficiently large. We can bound the
lower row on smooth sequence tests \emph{before} choosing this larger $A$ because
the upper sector is inside every fixed lower core
(Lemma~\ref{a:budget}). A leaf is bounded on compact
ordinary sets.

There is a much smaller type of error. For a dependent
$j>i$ whose logarithmic leader $c(j)$ satisfies $c(j)\le i$
the modulus $U_j$ is determined by the coordinates at and
below $i$ and the ordinary background. The \emph{jet weights}
\eqref{a:prices} at $i$ are
\begin{equation}\label{a:weights}
                       U_j,\qquad U_j\gamma_k\quad (k\le i).
\end{equation}
By the estimates of Section~\ref{a:cost} each such weight
divided by $H_i$ tends to infinity. Call a quantity
\emph{damped} if it is zero or bounded in modulus by
\[
              C\sum_{W\ {\rm in}\ \eqref{a:weights}}\exp(-cW)
                 \qquad(C<\infty,\ c>0).
\]
The empty sum is zero. Multiplication by $\exp(C'H_i)$
preserves damping, since $\exp(C'H_i-cW)\le\exp(-cW/2)$
eventually. Fixed finite sums preserve it as well.
For this list, at the fastest level and at \emph{any} level $i$
with no dependent $j>i$ having $c(j)\le i$, a damped
Cauchy--Riemann defect vanishes exactly. In that case
the actual row must be holomorphic in the interior
of its active part. A faster free node contributes
no weight of its own. This smaller list applies to
independent jets. For the one-dimensional defect in
a full holomorphic development use the larger list
of Definition~\ref{a:allowed}. It too is empty
at the fastest level.

\begin{definition}[Expansion estimates on smooth sequence tests]\label{a:development}
A tree gives a \emph{development} on the smooth
sequence tests if for each compact ordinary set in $J$
and each compact subinterval of the available open
range of $K$ (here $2<K<4$) there is a base
threshold $A_{\rm base}\ge A_0$, with $A_0$ from
\eqref{a:costthreshold}, having the following property.
For each fixed $A$ above that threshold and each
fixed $K$ in the subinterval, the estimates below
hold in both senses of Definition~\ref{a:request}.
The choice of $A_{\rm base}$ precedes the choice of
rows, cutoffs and derivative orders. The active
margins can be chosen sufficiently small for each
finite request.
\begin{enumerate}
\item On the active part the row is continuously differentiable
as a function of $s$, has size at most $\exp(CH_i)$, and
its Cauchy--Riemann defect
$\bar\partial F=(\partial_u+i\partial_h)F/2$ is damped.
At the fastest level it is holomorphic in the interior
of the whole zone. All rows are continuous up to the
boundaries used.
\item At the join from level $i$ to the next slower level,
for each real cutoff $d$,
\begin{equation}\label{a:transition}
 F(\Xi^{[i]})=\sum_{t\in S,\ t\le d}
       e^{-t z_i(\Xi^{[i]})} F_t(\Xi^{[i-1]}) + O(e^{-dR_i}).
\end{equation}
Here $\Xi^{[i]}$ is the level-$i$ input, $\Xi^{[i-1]}$ the
level-$(i-1)$ input. At $i=0$ read the child on the
appropriate side at its ordinary input. Require both
of the following forms of the estimate.
\begin{itemize}
\item On every sufficiently thin \emph{fixed collar}, at
every fixed $A$ above the base threshold for the development.
\item On the \emph{whole flank}, for sufficiently large
$A$ and sufficiently small positive flank margin.
In this clause alone the threshold for $A$ can be
increased for the finite request.
\end{itemize}
\end{enumerate}
We call a clean development \emph{concentrating} if every
central row converges on its active part to the central
leaf at the ordinary input. This last condition will be
verified directly for the basic functions.
\end{definition}

\focus{Which input does a term use?}
Before solving any graph equations we can evaluate both
rows of \eqref{a:transition} on the same ordinary
profile, keeping at each level the nodes it needs.
After a solve, the ordinary state at level $i$
comes from the level-$i$ equation, while the state
at level $i-1$ comes from a coefficient of that
equation. These solutions can differ. We always
take the \emph{phase} $-t z_i(\Xi^{[i]})$ at the upper
input and the \emph{coefficient} $F_t(\Xi^{[i-1]})$
at the lower input. Each row also uses its own
input for its defect weights. To use common
geometric bounds we must verify the comparison
of inputs in Lemma~\ref{a:room}.

\focus{One parameter for a finite list.}
For whole-flank precision, the required $A$ can
depend on lower growth constants. Obtain these
constants at a preliminary parameter, as in
Lemma~\ref{a:budget}. In the notation of
Definition~\ref{a:request}, the uniform estimate
covers every $n\ge n_1$. Take the maximum of
its constant and the individual constants for the
finitely many $n_0\le n<n_1$, reducing the positive
margins to a common minimum if necessary. Choose
the larger $A$ using this maximum. Thus we lose
none of the individual rays in \textup{(I)}.
The choice involves only the finitely many actual
rows used in the calculation.

\focus{Extra accuracy at a cutoff.}
For each $d$ there is $d'>d$ with the same finite cutoff
set. Use \eqref{a:transition} first at $d'$. Its error
absorbs every fixed loss $\exp(o(R_i))$ at that join and
still gives the estimate at $d$. On the whole flank,
for a loss $\exp(C H_{i-1})$ first fix $C$ on the lower
region, then take $C/A<(d'-d)/2$. A finite list of losses
can be treated together by adding their constants.
To absorb a loss
$\exp(KR_i)$ one must request a higher cutoff, then account
for \emph{all} the newly included terms. For example
$1+e^{-z_i}$ cannot be replaced by $1$ to order $2R_i$,
however narrow the collar. No choice of a geometric width
changes its exponent gap.

\source{Hilbert16/Transfer/Tree/Data.lean}
\source{Hilbert16/Flags/Development.lean, NearFits.lean, SideFit.lean}

\subsubsection{Holomorphic jets with a small error}\label{a:defect}

The estimates so far are one-dimensional. We shall apply them
after changing more than one variable. Bounds just on
$\bar\partial_s F$ along one test curve give no control on
the derivatives of $F$ in a direction transverse to that curve.
Here is the stronger condition used at the start.

At level $i$ use an open neighbourhood in the
\emph{independent} complex variables
\[
                 \xi=(z_0,\ldots,z_i,y).
\]
Here $y$ includes any auxiliary ordinary parameters.
In the full input space the node identities cut out
a locus where $z_j=\exp(A_j\cdot z+h_j(y))$ at every
dependent index. The requirement on a lower formula
$F^{\rm live}(\xi)$ is that it reproduce the actual
row on a neighbourhood in this locus, after projection
onto $\xi$. For example, a faster dependent node $j$
with $c(j)\le i$ can be eliminated from the formula
by inserting its exponential. The variables $z_k$
with $k\le i$ remain independent when taking the jet,
even if some of them are dependent on the locus.
Thus we require an extension off the locus and
estimate \emph{its} derivatives in all directions.
For the classical use of approximately holomorphic
extensions see \cite{Dynkin}. The following comparison
with a holomorphic jet at each input, with its specific
decay weights, comes from \cite{LeanH}.

\begin{definition}[Pointwise frozen jets]\label{a:frozen}
A row has frozen jet estimates if it has a smooth formula
$F^{\rm live}(\xi)$ in the lower variables as above, locally
at the active inputs, satisfying the following condition.
Use the norm
\[
      \|J^N f(\xi)\|=\max_{|\alpha|\le N}
                       |\partial^\alpha f(\xi)|,
\]
where derivatives are taken in the real and
imaginary coordinates of all the independent
inputs. For a vector use the maximum over
its components. For each integer $N\ge0$
require $\|J^N F^{\rm live}(\xi)\|\le\exp(C_N H_i)$.
At each such $\xi$ there must be a holomorphic germ
$F^{\rm fr}$ with $F^{\rm fr}(\xi)=F^{\rm live}(\xi)$
and with $\|J^N(F^{\rm live}-F^{\rm fr})(\xi)\|$
damped by the jet weights \eqref{a:weights}.
The derivatives here use a single germ chosen at
the indicated input. In Definition~\ref{a:freezing}
the subscript in $F^{\rm fr}_\xi$ records the full
base point of that choice.
For a fixed
row and order, $C_N$ and the damping
constants have the uniformity of
Definition~\ref{a:request} on the
active inputs of the given test family,
including the indicated compact ranges
of auxiliary parameters. In particular
they are common over all allowed profiles
with the specified bounds when such
uniformity is required.
The top row itself has a holomorphic germ on a neighbourhood
of the inputs.
\end{definition}

For an illustration, let $X(\xi)>0$ be large and smooth,
and let $\psi$ be smooth, equal to one for $t\le a$
and zero for $t\ge b$, with $0<a<b$. Consider
\[
       F^{\rm live}(\xi)=\sum_{n\ge0}\psi(n/X(\xi)) f_n(\xi)
\]
with holomorphic $f_n$. The sum is locally finite.
At $\xi_*$ put $X_*=X(\xi_*)$ and define
\[
       F^{\rm fr}(\xi)=\sum_{n\ge0}\psi(n/X_*) f_n(\xi).
\]
The values at $\xi_*$ agree. In any derivative of
the difference at that point, all terms with no
derivative on the cutoff cancel. Every surviving
term therefore has $aX_*\le n\le bX_*$.

Suppose the derivatives of $X$ through order $N$
are bounded by a power of $X_*$ there, and those
of $f_n$ in the indicated range by $C_Ne^{-c_N X_*}$
with $c_N>0$. The chain rule bounds the differentiated
cutoffs by a fixed power of $X_*$. There are only
$O(X_*)$ terms. Thus the jets differ by
$O(e^{-c_N X_*/2})$. This proves the frozen
comparison if $X_*$ dominates a positive multiple
of a jet weight. Growth of the entire jet,
including the terms with $n<aX_*$, is a separate
requirement. No approximation on a fixed disc
around $\xi_*$ is needed.

\begin{lemma}[A jet criterion]\label{a:wirtinger}
For a smooth lower formula of the stated growth, the frozen
comparison at order $N$ is equivalent to damping of every
partial derivative through order $N$ that involves at least
one derivative in a conjugate variable.
\end{lemma}
\begin{proof}
Write real derivatives in terms of the complex differential
operators $\partial_\xi$ and $\partial_{\bar\xi}$, and
conversely, by fixed linear combinations. A holomorphic germ
has none of the conjugate derivatives. For the converse take
the Taylor polynomial of degree $N$ at the point and delete
every term containing a conjugate increment. The polynomial
left over provides the matching holomorphic jet. Finitely
many constant factors can be absorbed by decreasing the
positive damping constant.
\end{proof}

This criterion concerns one order at one point.
For a full holomorphic development we will impose
the additional condition in Definition~\ref{a:freezing}
that the same formula works at every order and
that the rule for freezing is independent of the
ordinary coordinates of the base point. Deleting
conjugate increments from a Taylor polynomial
does not by itself give either property.

The lemma is a convenience for operations such as integration
over a parameter. It lets us check each conjugate derivative
inside the integral. The explicit truncations in the passage
estimates provide one frozen formula for all orders.

\begin{lemma}[Passing the defect through a substitution]\label{a:composejet}
Suppose $\xi(s)$ has real derivatives through order $N$,
of positive orders bounded by $\exp(C_N H_i)$, and all
derivatives that involve $\bar\partial_s$ are damped.
Then the composite with a row having frozen jets has
these same bounds, including damping for derivatives
involving $\bar\partial_s$. The assertion holds with
several complex input variables and for each fixed order.
\end{lemma}
\begin{proof}
Ordinary growth follows from the iterated chain rule.
For the conjugate estimate start with
\[
 \bar\partial_s F^{\rm live}(\xi(s))
  =\sum_l\left(
   F^{\rm live}_{\xi_l}\,\bar\partial_s\xi_l+
   F^{\rm live}_{\bar\xi_l}\,
                      \overline{\partial_s\xi_l}\right).
\]
After further differentiation the first term always retains
a derivative of the inner function involving $\bar\partial_s$.
In the second the outer derivative always involves
$\partial_{\bar\xi_l}$. These factors are damped, the others
have at most the allowed growth, and \eqref{a:weights}
absorbs the finite product. Commuting partial derivatives
proves the assertion for any mixture of them.
\end{proof}

In particular a row tested on a holomorphic path with the
specified derivative growth has exactly the defect allowed
in Definition~\ref{a:development}. On an implicitly defined
test the inputs themselves can have small defects. The lemma
uses damping at the \emph{same} level as the outer function.
Transferring damping between two different sets of inputs
requires a comparison of their weights. That comparison
will be included in the implicit construction.

\subsubsection{Three elementary rules for estimates}\label{a:basic}

These rules work also when the two inputs at a join
differ. They refer to expansions satisfying the estimates
in the common geometry, with the two bounds in \eqref{a:twoloss}.

\begin{lemma}[Arithmetic]\label{a:arithmetic}
Sums and products of developments are developments.
Their formal coefficients are respectively sums and
convolutions, computed separately on the two sides.
Smooth jet and defect estimates are preserved where
they are available.
\end{lemma}
\begin{proof}
Take the actual sum or product at the root. For a sum,
unite the supports and add the child trees of like index.
For a product use support $S+T$ and add the products of
child trees over $s+t=r$. If both supports are nonempty,
they have lower bounds $s_0,t_0$. A pair with sum at most
$d$ has $s\le d-t_0$ and $t\le d-s_0$. Hence there are
only finitely many such pairs. Iterate down the tree.
With an empty support use the empty sum.

Fix growth bounds for the two factors at a preliminary
value of $A$. Increasing $A$ restricts the zone and
preserves those bounds. Approximate each factor to a positive order
$D$ larger than $d$ plus both growth constants there
and larger than $d-s_0,d-t_0$ when applicable. The
difference of the product and the product of the two
finite approximations is $O(e^{-dR_i})$ by the two growth
bounds and the triangle inequality. The finitely many
terms of total exponent strictly larger than $d$ have
size at most $\exp(-(s+t)R_i+C H_{i-1})$ for $i>0$
at a common input, with a bounded coefficient at $i=0$.
Use the actual upper real part in the phase and the
actual lower bound for the child. A relative $o(1)$
change in the real parts costs $o(R_i)$ in the exponent.
On a collar this bound absorbs every strict gap $s+t-d$.
On the whole flank fix the finitely many child bounds
and choose $A$ by Lemma~\ref{a:budget} for half the
smallest gap. This justifies discarding those terms.
The phases multiply at the upper input while the
children multiply at the lower one. The sum estimate
needs only a common cutoff. Use the product rule and
absorption by the weights for the derivatives.
\end{proof}

\begin{lemma}[Real symmetry]\label{a:symmetry}
Reflecting domains and functions by
$F^*(z,y)=\overline{F(\bar z,\bar y)}$ preserves the
estimates when applied to reflected test data. It
interchanges the two sides of each leaf. For real
backgrounds and real-invariant domains,
$(F+F^*)/2$ represents the real part of $F$ on
real inputs.
\end{lemma}
\begin{proof}
All exponents are real. Reflection leaves the real parts,
moduli and heights in the bounds unchanged and conjugates
each exponential phase. The chain rule gives the same
jet and defect bounds. Apply Lemma~\ref{a:arithmetic}.
\end{proof}

\begin{lemma}[Powers of precision]\label{a:precision}
Suppose a row has an expansion at a join and its
support has no negative exponent. Subtract its child
of exponent zero, evaluated at the lower input.
The remainder is $O(e^{-\sigma R_i})$ for some
$\sigma>0$. If this holds for several rows, any
product of $m$ such differences is
$O(e^{-m\sigma R_i})$ with one common $\sigma>0$.
\end{lemma}
\begin{proof}
Choose $\sigma$ strictly below the first positive
support member for each row that has one.
Apply \eqref{a:transition} at $\sigma$.
\end{proof}

These rules by themselves do not allow us to discard
a child known only to be formally zero. Doing so would
require bounding its value on the join of its \emph{parent}
to every prescribed exponential order of the \emph{parent}.
Section~\ref{a:uniquechapter} supplies the missing estimate.

\source{Hilbert16/Flags/FrozenAt.lean, DampedJets.lean}
\source{Hilbert16/Flags/Freezing/Resolved.lean, Compensation.lean}
\source{Hilbert16/Flags/ActiveJoint.lean, SideAlgebra.lean}

\subsection{One tree for every holomorphic test}\label{a:fulltests}

For a given layout the same row functions and supports
must work on all the moving families of
Definition~\ref{a:moving}. We distinguish two ways of
requiring a bound. A bound on a \emph{particular}
moving family may involve its constants. For a
bound on a \emph{filter of inputs}, the property
required of the input point is specified before
choosing any moving family.

\begin{definition}[Interior and side filters]\label{a:interior}
Fix a layout $L$, ordinary space $\mathcal Y$,
backgrounds $h_j$ and full input space
$\mathcal P=\mathcal P_L(\mathcal Y)=\mathbb C^q\times\mathcal Y$.
\begin{enumerate}
\item A set $V\subseteq\mathcal P$ belongs to the
\emph{interior filter} at $y_*$,
$\mathcal I_L(h,y_*)$, if there are a neighbourhood
$J$ of $y_*$ and an integer $k\ge0$ such that
for all sufficiently large $A$, for every moving
family $T$ with that $A$ and every band input
in $J$, eventually in
$\mathcal B_T(k,\mathcal C_{q-1}(1))$
we have $\Xi_T(\nu,s)\in V$.
\item Given $J\subseteq\mathcal Y$, the
\emph{side filter} $\mathcal S_{L,i}(h,J)$
has the same definition with this fixed $J$,
an existential $k\ge0$, and the flank
filter at $(i,k)$ in place of the points
filter on the top core.
\end{enumerate}
In both clauses the quantifier over families
includes every $I,\mathcal F$ with
$\mathcal F$ proper, every $B,K_*,K$ and
all the path data. The threshold for $A$
and the delay $k$ precede all of
these choices. They may depend on $V$.
\end{definition}

Finite intersections use the larger delay
and threshold, and in the first clause
the intersection of the neighbourhoods.
The ordinary projection tends to $y_*$
in the interior filter by the band-input
condition. In the side filter all $R_j$
for $j\le i$ tend to infinity and
$R_j=o(R_k)$ for $j<k\le i$. Indeed
on the $k$-zone $R_j\le R_k/A$
eventually and we can first take $A$
arbitrarily large. This filter statement
is consistent with the earlier example
where $R_{i-1}/R_i$ tends to $1/A$
on a side with $A$ fixed.

\begin{lemma}[Changing ordinary inputs]\label{a:pulltest}
Let $r$ be holomorphic near $x_*$,
$r(x_*)=y_*$. Then $(z,x)\mapsto(z,r(x))$
sends $\mathcal I_L(h\circ r,x_*)$ to
$\mathcal I_L(h,y_*)$ in the sense of
filter convergence. It sends the side
filter for $P$ to that for $r(P)$
when $r$ is holomorphic near $P$.

For an extra locally compact ordinary
space and a point $t_*$ therein, appending
the coordinate $t$ sends
$\mathcal I_L(h,y_*)\times\mathcal N(t_*)$
to the interior filter at $(y_*,t_*)$
with backgrounds independent of $t$.
On any moving test we may append
arbitrary constant values from a nonempty
compact set and test uniformly over it.
\end{lemma}
\begin{proof}
Shrink the initial ordinary neighbourhood
so that $r$ maps into the required one.
Compose the ordinary input with $r$.
The compact image is compact, the
composite is holomorphic at the tested
points and the time backgrounds have not
changed. This also proves the side assertion.

For the second assertion choose a product
neighbourhood in the one given and a
compact neighbourhood $Q$ of $t_*$ in
its second factor. Use indices $(\nu,t)$
with $t\in Q$ and the filter whose eventual
sets contain $E'\times Q$ for some
$E'\in\mathcal F$. This is a proper filter.
Copy the paths and starts from $\nu$ and
use $(o_\nu(s),t)$ as ordinary input.
Every eventual conclusion now holds
simultaneously for all $t\in Q$ at
the original stage, with a common
eventual set of indices. This gives
the claimed product-filter convergence.
The same argument works for any nonempty
compact set of additional values.
\end{proof}

On a filter of points write \emph{order $d$ at $i$}
for the bound $|G|\le e^{C-dR_i}$
eventually, for some finite $C$. On a
narrow filter the same $C$ must work
for every sufficiently small fixed collar.
On a side filter it precedes the choice
of delay, $A$ and test. When we have
any strict surplus of order, the bound
at the lower order holds with $C=0$
since $R_i\to\infty$.

\begin{definition}[Development on a layout]\label{a:develops}
A signed tree $D$ of depth $q$ is a
\emph{development} for $(L,h,J)$ if it
is legal on $J$ and satisfies both
conditions below. At a row $F$ of level
$i$ with support $S$ put
\[
 Q_t(z,y)=e^{-t z_i}F_t(z,y),\qquad
 E_d=F-\sum_{t\in S,\ t\le d}Q_t .
\]
At zero use the leaf sign in
Definition~\ref{a:tree}.
\begin{enumerate}
\item \emph{Side estimates.} For every row
and every compact $P\subseteq J$ use
$\mathcal S_{L,i}(h,P)$. Each $E_d$
has order $d$, for all real $d$.
Each $Q_t$, $t\in S$, has every order
strictly below $t$.
\item \emph{Moving tests.} There exist one
integer $k\ge0$ and one threshold $A_0$
such that for every $A\ge A_0$, every
moving family with that $A$ and every
band input in $J$ the following hold
at stage $k$.
\begin{itemize}
\item At every row, for every sufficiently
small fixed active margin $\delta>0$,
eventually on the active points
$F(\Xi_T(\nu,s))$ is $C^1$ at $s$,
has size $\le e^{C H_i}$ and its
$\bar\partial_s$ satisfies the cost bound
of Definition~\ref{a:allowed}. Also
$(s',y')\mapsto F(z(s'),y')$ is jointly
$C^1$ at $(s,o_\nu(s))$.
\item For each row and each real $d$,
$E_d(\Xi_T(\nu,s))$ has order $d$ on
the narrow filter at $(i,k)$.
\item Eventually on the \emph{whole}
top zone the root is holomorphic
at $\Xi_T(\nu,s)$ in the full independent
input space.
\end{itemize}
\end{enumerate}
In item 2 one choice of $k,A_0$ works
for the entire tree, all moving families
and all band inputs. Once the family,
input and row are fixed, the range of
active margins may depend on them. For
each fixed margin the constants and
eventual set of indices may also depend
on that margin. In item 1 each order
estimate on a side filter has a delay
and a threshold of its own. They may
depend on the compact set, row and
requested order, but they apply to
every family and input at that threshold
or above.
\end{definition}

On the active part of a lower row
the bound $|F|\le e^{C H_i}$ allows
growth like a power of the reciprocal height.
More precisely it is equivalent, with
a change of constants, to
$|h|^m|F|\le e^{C_1R_i+C_2}$ for some
integer $m\ge0$. Indeed $0<|h|\le1$
there eventually, so $1/|h|\le
1+1/|h|\le2/|h|$. At the root one
must take $m=0$ and include the ray.

The joint $C^1$ requirement concerns
the actual row as the ordinary input
varies with the node path held fixed.
Such variation can leave the locus
of the dependent equations.

\source{Hilbert16/Flags/InteriorFilter.lean, SideFilter.lean, Wide.lean}
\source{Hilbert16/Flags/Development.lean, ActiveRows.lean, ActiveJoint.lean}
\source{Hilbert16/Flags/NearFits.lean, SideTree.lean, SideFit.lean}

\subsubsection{One formula for all independent derivatives}

Call a point $\xi=(z,y)$ \emph{balanced} if
$z_j=\exp(\sum_m A_{jm}z_m+h_j(y))$
at every dependent node. Write $\xi_{\le i}$
for $\xi$ with $z_j$ replaced by zero for
$j>i$. For any real differentiable function
through order $n$ put
\[
             J_n(F,\xi)=\sum_{a=0}^n
                   \|D_{\mathbb R}^a F(\xi)\| .
\]
These are operator norms of real Fréchet
derivatives, including the absolute value
at order zero. In finite dimension the
sum and the norm in Definition~\ref{a:frozen}
bound each other up to a fixed factor
depending only on the dimension, norm
and order.

\begin{definition}[Stationary freezing on a layout]\label{a:freezing}
Fix the data of Definition~\ref{a:develops},
an integer $k\ge0$ and a threshold $A_{\rm fr}$.
For every row $F$ of level $i$ require
one live function $F^{\rm live}\colon\mathcal P\to\mathbb C$
and one rule assigning a function
$F^{\rm fr}_\xi\colon\mathcal P\to\mathbb C$
to a base point $\xi$. It must be
\emph{stationary}, meaning
\[
               F^{\rm fr}_{(z,y)}=F^{\rm fr}_{(z,0)}
                    \quad\text{as functions for every }z,y .
\]
For every $A\ge A_{\rm fr}$, every moving
family with that $A$ and every band
input in $J$, require that for every
sufficiently small fixed active margin
$\delta>0$ and every integer $n\ge0$
there be $r>0$ and $C<\infty$ such
that eventually on the active points
at stage $k$ the following hold.
Set $\xi=\Xi_T(\nu,s)$ and $\xi'=\xi_{\le i}$.
\begin{enumerate}
\item For every $\zeta$ in some neighbourhood
of $\xi'$ and every balanced $\chi$ with
$\chi_{\le i}=\zeta$, one has $F(\chi)=F^{\rm live}(\zeta)$.
\item $F^{\rm live}$ is $C^n$ at $\xi'$,
$F^{\rm fr}_\xi$ is holomorphic there
and $F^{\rm live}(\xi')=F^{\rm fr}_\xi(\xi')$.
\item $J_n(F^{\rm live},\xi')\le e^{CH_i}$.
Either $J_n(F^{\rm live}-F^{\rm fr}_\xi,\xi')=0$
or this error is at most $e^{-rW}$
for one of the weights \eqref{a:prices}
at $\xi$.
\end{enumerate}
Use the same $k,A_{\rm fr}$ throughout the tree.
The margin range for a fixed row and
input precedes $n$. The eventual set
of indices can depend on $n$.
\end{definition}

In item 1 the neighbourhood restricts
the lower projection alone. There is
no proximity condition on the faster
coordinates of a balanced lift. In
item 2 the \emph{argument} of the
frozen function still includes independent
ordinary variables. Only the choice
of that function is independent of
the ordinary part of its \emph{base}.
For instance a cutoff on $|z_j|$ at
a faster dependent node can use this
number at the full base point to choose
a truncation, then insert the analytic
dependent expression for $z_j$ in the
resulting function of the lower variables.
Both the growth factor $H_i$ and the weight
$W$ in item 3 use the full path at the base
point. Neither varies as we differentiate
the functions in the independent inputs.

\begin{lemma}[Arithmetic for the full predicates]\label{a:arithfull}
Sums and products preserve
Definition~\ref{a:develops} and, when
present, Definition~\ref{a:freezing}.
For the moving and freezing conditions
one can take the maxima of the respective
delays and initial thresholds of the inputs.
Cleanness is preserved when both inputs
are clean.
\end{lemma}
\begin{proof}
Use the trees of Lemma~\ref{a:arithmetic}.
Any one coefficient is a finite combination
of coefficients of the two trees.
On a moving family take the common delay,
then fix the margins and the desired
cutoff. Joint smoothness, growth and
the outer holomorphy follow by ordinary
arithmetic. The product rule for the defect
uses $W/H_i\to\infty$ by
Lemma~\ref{a:exactprice}. On a fixed
collar the proof of Lemma~\ref{a:arithmetic}
uses only $H_{i-1}=o(R_i)$ and the
finite transitions there. Use a strict
surplus below the next support member
of the product to set the uniform
narrow-filter prefactor to one.

For the side clause work \emph{on the
side filter}. Both full factors have
some finite order there. Indeed take
a cutoff below their supports, or
any cutoff for an empty support.
The error formula is then just the
full factor. Approximate both factors
sufficiently far, using these lower
bounds on their orders as in
Lemma~\ref{a:arithmetic}. Each product
$Q_s Q'_t$ has every order strictly
below $s+t$ by the individual term
bounds. Thus discarding a finite
list of terms with $s+t>d$ has order
$d$, and the new terms satisfy their
own individual bounds. This argument
never needs a uniform growth constant
over unrelated moving families.

For the jet condition use the same
arithmetic on the live formulas and
separately on the stationary frozen
formulas. Intersect the finitely many
neighbourhoods in item 1. At each
order the error of a product is a
sum of products involving at least
one error, by Leibniz's rule. The
other factors have the stated growth,
using the triangle inequality also
for the frozen jets. Each error
absorbs this growth by
Lemma~\ref{a:exactprice}. For a finite
sum take the smallest weight present
and reduce the rate. The permitted
margin range is fixed before the order
by taking a finite intersection at
the given row. Repeating this argument
down the finite depth never increases
the initial maxima, regardless of
the number of rows. In a clean product
the only contribution to a central
child is the product of the two central
children, and in a sum they add.
\end{proof}

\source{Hilbert16/Flags/FrozenAt.lean, Freezing/Tests.lean}
\source{Hilbert16/Flags/Freezing/Since.lean, Resolved.lean}

\section{Uniqueness and recovery of the leading term}\label{a:uniquechapter}

The functions we compare on two overlapping regions
will be joined with a smooth cutoff. The joined
function need no longer be holomorphic. We estimate
its $\bar\partial$ derivative and use the Cauchy--Pompeiu
formula to control the effect on the maximum principle.
For the connection between estimates of this derivative
and uniqueness see Dyn'kin \cite{Dynkin}.

To pass from a parent at level $p>0$ to a
selected child at level $p-1$, we use the
normalized parent near the real ray and the
child farther from it. The \emph{join} interpolates
between them on a fixed collar
$\varepsilon\le\sigma_p\le2\varepsilon$.
This is the \emph{joining collar}. At $p=0$
the collar is where we compare the last
normalized row with a lateral leaf.

At a real point the scale $Z_i$ is large. On a joining
collar the scale that determines the precision of a
transition is $V_i=Z_i/w_i$, much smaller. This apparent
loss gives us an advantage. If an error on \emph{all}
the sufficiently narrow collars is at most $e^{-cV_i}$
with the \emph{same} $c>0$, then for every fixed $N$
we can make this error smaller than $e^{-N R_i}$
by moving the collar nearer the side.

We will obtain just such a bound for an earlier child
whose formal expansion vanishes. The proof uses two
inductions. From the children to the parent we deduce
decay to all orders along the real ray. At each level,
going from earlier to later children, we use that real
decay in a maximum principle to obtain the collar bound.
There is no assumption that a coefficient with zero
expansion is the zero function.

\begin{symbols}{Time, estimates and the two inductions}
$u_{\rm L},\ d_\nu,\ k$ & Current left endpoint, starting time of a moving member and delay in ten-unit stages.\\
$i,\ p=i+1$ & Slower child level and faster parent level in a join. At a leaf the parent is $p=0$.\\
$\delta,\ \varepsilon$ & Active margin at $i$ and joining collar margin at $p$, with $2\varepsilon<\delta$.\\
$F_i,\ G_i$ & Actual row on the active part at level $i$ and joined function on the whole zone, including near the ray.\\
$P=e^{a\widetilde z_p}G_p$ & Parent normalized at the selected label $a$. In the maximum principle $P$ denotes a general holomorphic function.\\
$D,\ \mathcal K,\ \Delta_i$ & Development, compact ordinary range and difference of a central row from its expected limit.\\
$E_\ell,\ W_\ell,\ c_\ell$ & Domain, cost and rate for a defect bounded by $C_\ell e^{-c_\ell W_\ell}$.\\
$\widetilde z_j,\ \widehat z_j$ & Node at the joined profile and its holomorphic approximation.\\
$b,\ a,\ d$ & Earlier label, selected label and expansion cutoff in an isolation step.\\
$S_{\rm join},\ k_{\rm pref}$ & Total advance in real time and an upper bound for it in delay stages.\\
Local uses & In a width estimate $D$ is a positive bound. In a disc estimate $d$ can denote the radius. The power or order $N$ is fixed in each estimate.\\
\end{symbols}

\subsection{The tests and the conclusions}\label{a:tests}

\subsubsection{Smooth sequence tests and leading terms}

There are three different ordinary arguments in the
proof. The \emph{reference profile} determines the
domains. A \emph{level profile} supplies the values
of the dependent nodes used by a row. The
\emph{leaf argument} gives the independent ordinary
variables on which the formal coefficients are
holomorphic. In a direct test all three may be
the same function of $s$. After an implicit solve
even the dimensions of the state and the leaf
argument can differ.

We give two sets of hypotheses. The first allows a
change of ordinary state from a parent to a child.
The second tests an unchanged holomorphic input
on an arbitrary family of curves. We prove the
estimates for a single join and the two inductions
under either set of hypotheses.

\begin{hypothesis}[Smooth data for uniqueness and recovery]\label{a:testdata}
On a single test the estimates below hold in
\textup{(I)} of Definition~\ref{a:request}. On
a family they hold in \textup{(F)} and \textup{(I)},
with one $n_0$ in \textup{(I)} for all the data.
\begin{enumerate}
\item \emph{Geometry.} There are $q\ge1$ nodes.
The free logarithms are holomorphic and
$l_0(s)=\alpha e^s$ with $\alpha>0$ on each test.
The dependent nodes satisfy \eqref{a:pathrow}.
The reference profile $Y$ is as in
Definition~\ref{a:reference}. In Definition~\ref{a:side}
we have $2<K<4$ and a fixed $A$ at least $A_0$
of \eqref{a:costthreshold} and above the base
threshold for the rows. Hypothesis~\ref{a:bounds}
holds, as do the estimates of Lemmas~\ref{a:jets},
\ref{a:variation}, \ref{a:room}, \ref{a:price}
and~\ref{a:transport} and Proposition~\ref{a:nesting}.
For each $j$ and fixed $D>0$ the formulas through
$j$ are eventually defined throughout the reference
domain on $|h|w_j\le D$. For $j>0$ this includes
the part of the zone of $j-1$ in that width.
\item \emph{Domains and regularity.} Use the
whole fastest zone. At each lower level $i$
use $\Omega_i^{\rm act}(\delta)$ with a fixed
active margin $\delta>0$. Rows and level
profiles are $C^1$ inside and continuous up
to the boundaries used, including the sides.
Data supplied for different margins or
starting times agree on their common domain.
\item \emph{Level profiles.} Level $i$ uses state
$Y^{[i]}$ on its active part, with
$\|Y^{[i]}-Y\|\le C|\Im s|^8$ and each component
of $\bar\partial Y^{[i]}$ damped by the weights
\eqref{a:weights} at this state. Superscript $[i]$
indicates evaluation of nodes with $Y^{[i]}$.
The top profile is holomorphic and real on the ray.
For $i>0$ the two profiles on every sufficiently
thin fixed joining collar satisfy
\begin{equation}\label{a:profilegap}
      |Y^{[i]}-Y^{[i-1]}|=O(e^{-c R_i}),\qquad c>0 .
\end{equation}
The rate may depend on the collar.
\item \emph{Rows and coefficients.} The tree
of Definition~\ref{a:tree} has depth $q$. Its root
$F$ is holomorphic inside the top zone, with
$|F|\le\exp(C(1+R_{q-1}))$ up to its sides.
Each lower row satisfies $|F_i|\le\exp(CH_i)$
with damped $\bar\partial F_i$ on its active part.
All leaves are holomorphic on one connected
polydisc $J$, with arguments in a fixed compact
subset of $J$.
\item \emph{Transitions.} For each row and every
real cutoff, \eqref{a:transition} holds on every
sufficiently thin fixed collar. The parent input
$\Xi^{[i]}$ gives the exponent $-t z_i^{[i]}$.
The coefficient uses the child input $\Xi^{[i-1]}$
at state $Y^{[i-1]}$ if $i>0$, and the leaf argument
for the corresponding sign of $h$ if $i=0$.
\end{enumerate}
\end{hypothesis}

Item 1 follows from Section~\ref{a:paths} for
Construction~\ref{a:freecurve}, and from
Lemma~\ref{a:translate} for the translated families.
We can therefore use either family once we have
checked items 2--5. The width clause of item 1
lets us evaluate a faster node outside its first
sector while still in the slower zone.

For a child with active margin $\delta$, a
sufficiently thin fixed joining collar with
$2\varepsilon<\delta$ lies in both domains of
item 2 by Lemma~\ref{a:jointbounds}(1).
Defining the functions on slightly larger fixed
regions is one way to ensure the boundary
regularity. In item 3 a common holomorphic profile has
identically zero defect and gap.

In bounds without superscripts use the reference
$R_k,\gamma_k$. For $k\le i$ these are asymptotic
to $R_k^{[i]},\gamma_k^{[i]}$ by
Lemma~\ref{a:room}. In the transition \emph{error}
we can pass between $R_i$ and $R_i^{[i]}$ by first
taking a slightly higher cutoff with the same terms.
In the terms themselves we keep the actual parent
node $z_i^{[i]}$. We compute each defect weight at the input
where that defect arose, as in
Section~\ref{a:cost}. In particular, the
modulus of a faster exponential need not be
asymptotic to its reference value.

Item 5 is the fixed-collar clause of
Definition~\ref{a:development}. It allows us
to keep $A$ fixed while testing a zero subtree
to arbitrarily high orders. The resulting bound
for each earlier child holds on a \emph{whole}
flank. If we want to use it in a whole-flank
expansion to a prescribed precision, we choose
$A$ for that precision before starting the proof.

In a graph problem the limiting ordinary state
may have the form $(y,\phi(y))$, with $\phi$
holomorphic. In that case use the functions
$y\mapsto F_a^\pm(y,\phi(y))$ as the leaves,
and test whether they vanish \emph{after} this
substitution. From now on $y$ denotes the full
argument of the resulting leaves. We call a
holomorphic choice $s\mapsto y(s)$ a \emph{trial}.

\begin{theorem}[Uniqueness]\label{a:uniqueness}
Assume Hypothesis~\ref{a:testdata}
and that both formal coefficients at every leaf
are zero germs at the centre of $J$. On a single
test $F$ vanishes on a real tail and on every connected
domain to which it extends holomorphically from that tail.
For a family, for each $B>0$ there is $n_2\ge n_0$
such that for all $n\ge n_2$ the root vanishes on
the whole top zone for $u\ge-B$.
\end{theorem}

\begin{theorem}[Recovery of a leading term]\label{a:recovery}
Assume Hypothesis~\ref{a:testdata}.
Let $a$ be the first exponent at which at least one
of the two formal coefficients is a nonzero germ.
For each real $y$ in an open neighbourhood of the
centre of $J$, suppose at least one test with that
constant leaf argument satisfies the single-test
hypotheses with the same formal coefficients.
Then $F_a^+=F_a^-$ on $J$. Denote their common
value by $f$.

For the limit below suppose that on each test the
two sides use the restriction of a single trial
$y(s)$ on the slowest zone. Its values on all
tests lie in a common compact subset of $J$.
Then for every integer $N\ge0$
on the real ray
\[
 Z_0(u)^N\left(e^{\sum_{j=0}^{q-1}a_j Z_j(u)} F(u)
        - f(y(u))\right)\longrightarrow0 .
\]
On any fixed core of the top zone the same limit holds
at $s$, with $z_0(s)^N$ in front and $z_j^{[q-1]}(s)$
in the exponent. On a single test the limit is as
$u\to\infty$. For a family and any fixed $B>0$ it is
as $n\to\infty$, uniformly for $u\ge-B$ in the specified region.
The trial can vary with the family index, subject
to the hypotheses above. The error tends to zero
even if $f(y(s))=0$.
\end{theorem}

Write $z_0=L$ in Example~\ref{a:mergetree}.
Recovery on the original tree gives
$F=y^2+o(|z_0|^{-N})$ for every fixed $N$.
This is an absolute error bound even at $y=0$.
On the tree restricted by $F_y=0$ it gives
$e^{z_0}F=-1+o(|z_0|^{-N})$. Both statements
are consistent with the two exact zeros
$y=\pm e^{-z_0/2}$ of the unrestricted equation.

\subsubsection{The same problem on moving tests}

Theorems~\ref{a:uniqueness} and~\ref{a:recovery}
use smooth sequence tests. For the moving
tests the conclusions are in
Proposition~\ref{a:exactrecover}. The path
is holomorphic, but individual rows below
the root can still have a nonzero defect.
We will need the same estimates for joining
rows and the same two inductions. The table
below compares the inputs to those proofs.

\begin{hypothesis}[Moving data for uniqueness and recovery]\label{a:movedata}
Use the following five conditions in the order of
Hypothesis~\ref{a:testdata}.
\begin{enumerate}
\item \emph{Geometry.} Take a moving family
$T$ of Definition~\ref{a:moving}, with any
$2\le K\le K_*$, and fix a delay stage $k$.
\item \emph{Domains and regularity.} At level
$i<q-1$ the domain consists of the active
points of level $i$ of Definition~\ref{a:moving},
for every sufficiently small fixed active
margin $\delta>0$. At $i=q-1$ it consists
of the entire top zone. At each tested
point of a row, its restriction to the
path is $C^1$ in a neighbourhood of
that point. Restrictions of the same row
agree on overlaps.
\item \emph{Inputs.} Take a band input $o_\nu$
in $J$ as in Definition~\ref{a:bandinputs}.
Use exactly $\Xi_T(\nu,s)$ at every level and
$o_\nu(s)$ for both leaf arguments.
\item \emph{Rows and coefficients.} Use a tree
legal on $J$. The root as a function of time
is holomorphic at the tested points of the
top zone. Every row is bounded by $e^{C H_i}$
on its own active part. Its time defect
satisfies Definition~\ref{a:allowed}.
\item \emph{Transitions.} For every row and real
cutoff $d$ require \eqref{a:transition} on the
narrow filter of its level at stage $k$,
with the same input in each term.
\end{enumerate}
In items 2 and 4 the bounds hold in
$\mathcal B_T(k,\text{active part})$.
For a fixed row, input and margin, the constants
and positive rates precede the eventual set of
indices. This is what \emph{common bounds} means
on the moving family.

For an argument using all orders on a single
ray we impose the \emph{individual clause}.
Given $\nu$, let $T^{(\nu)}$ repeat just the
path and input of that member, with index
$t\to+\infty$ and starts $d_t=\max(t,-B+1)$.
We assume that there is one $I_0\in\mathcal F$
such that for every $\nu\in I_0$ the repeated
family and its input are admissible under
items 1 and 3, and items 2, 4 and 5 hold
for them at stage $k$ for every row and
cutoff. Thus each estimate holds on a tail
of the fixed path. The constants, admissible
margins and starting times for each estimate
may depend on $\nu$. The set $I_0$ precedes
all these choices.
\end{hypothesis}

\begin{localtable}
\small
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.22\linewidth}
@{\hspace{.02\linewidth}}>{\raggedright\arraybackslash}p{.34\linewidth}
@{\hspace{.02\linewidth}}>{\raggedright\arraybackslash}p{.37\linewidth}@{}}
\toprule
Data & Smooth tests \ref{a:testdata} & Moving tests \ref{a:movedata}\\
\midrule
Time of a common estimate & Begin sufficiently far left of $-B$ in (F).
  & Begin at $d_\nu+10k$. Advance the delay for the conclusion.\\
Individual estimates & (I) on each late member
  & Retest each admissible member with its own starts tending to infinity.\\
Node in a join & $\widetilde z_p$ at an interpolated profile
  & $z_p$ on the given path\\
Holomorphic side function & Approximate $\widetilde\Lambda_p(A,2)$
  & Use $\Lambda_p(A,K)$ at the given $K$, including $K=2$.\\
Time defect & Smooth costs \ref{a:costlist}
  & Moving costs \ref{a:allowed}\\
Leaf value & Trial, possibly on a limiting graph
  & $g(o_\nu(s))$ on the given compact range\\
\bottomrule
\end{tabular}
\caption{The inputs to the common estimates for uniqueness.}
\label{tab:movingdata}
\end{localtable}

\begin{lemma}[The two limits for a development]\label{a:movinglimits}
If $D$ is a development in Definition~\ref{a:develops}
with moving delay $k$ and threshold $A_0$, then
Hypothesis~\ref{a:movedata}, including its individual
clause, holds for every $A\ge A_0$, moving family
at that $A$ and band input in $J$.
\end{lemma}
\begin{proof}
The moving clause gives items 2, 4 and 5 at stage $k$.
For holomorphy in time at the root, all the nodes
are holomorphic on the top zone and the ordinary
input is holomorphic there. A finite selection
of bounds, including bounds at different margins,
holds by intersecting finitely many sets in
$\mathcal F$.

For the individual clause take the one eventual
set of admissible individual inputs obtained at
the end of Definition~\ref{a:bandinputs}. Fix a
member there and use its path and input unchanged
in a new moving family, with $d_t=\max(t,-B+1)$
and $t\to\infty$. Its logarithms and gaps tend
to infinity by the ray inequalities. Each estimate
at stage $k$ of this new family holds for all
sufficiently large $t$, hence on a whole tail of
the fixed member. This gives every estimate on
every such member with no countable intersection
in $\mathcal F$. Lemma~\ref{a:finite} for sequences
is unnecessary here. The universal quantifier
over moving families already includes these
individual tests.
\end{proof}

\subsubsection{Guide to the proof and its sources}

\focus{Sources.}
The strategy of joining a parent to a coefficient,
using decay to all orders and identifying the two
lateral leaves is that of
\cite[\S3, pp.~19--37]{OpenAI}.
The Cauchy--Pompeiu formula and the
Phragm\'en--Lindel\"of principle are classical.
The quantitative comparisons on the flanks and
the family of holomorphic paths with delays
follow \cite{LeanH}. For implicit graphs
the corresponding uniqueness result there
is \texttt{Traversal.null\_real}. It assumes
real analyticity along the ray and concludes
vanishing there. We give the two settings
a common proof and use holomorphic continuation
to conclude vanishing throughout the top zone.
Section~\ref{diff:precision} explains the
order of choices for the joining collar
and compares it with
\cite[Definition~3.1(4), p.~22]{OpenAI}.

\focus{The estimate for one child.}
Hypothesis~\ref{a:movedata} and
Lemma~\ref{a:movinglimits} separate the two
uses of uniformity. Definition~\ref{a:pair}
states what each join must preserve.
Table~\ref{tab:jointimes} records how far
each estimate advances the left endpoint.
The elementary correction and maximum principle
below let us work with functions that are only
approximately holomorphic. Lemma~\ref{a:submean}
then joins an isolated coefficient to its parent
and gives it the growth bound of the slower level
all the way to the ray. Proposition~\ref{a:flankthm}
converts qualitative decay of this function along
the ray into a quantitative bound on the flank of
the parent.

\focus{The inductions.}
That flank bound supplies the step from an
earlier sibling to the next one in
Figure~\ref{fig:doubleind}.
Proposition~\ref{a:erase} permits discarding
earlier siblings whose formal subtrees vanish.
At the last level a contour integral identifies
the two coefficients. Proposition~\ref{a:center}
also treats central rows on all the active parts.
Examples~\ref{a:twoscale} and~\ref{a:defectexample}
illustrate the induction with a bounded speed
ratio and with a ratio tending to infinity.

The later arguments in Lemmas~\ref{i:clean}
and~\ref{i:interleave} use the common leading
coefficient. The second uses $N=1$ to pass from an
error at most $1/Z_0$ on real tests to \eqref{e:seam}
on real neighbourhoods.

\subsection{A bounded correction and two maximum principles}

Let $\bar\partial=(\partial_u+i\partial_h)/2$.
We use the Cauchy--Pompeiu formula, also called
the Cauchy--Green formula. For the general
$\bar\partial$ method see \cite{Hormander}.
The bounds required here are elementary,
including on domains that are very thin.

\begin{lemma}[A bounded correction for $\bar\partial$]\label{a:green}
Let $\mathcal D\subset\C$ be open and
$G\in C^1(\mathcal D)$. Put $E=\bar\partial G$
there and extend $E$ by zero. Either of
the following hypotheses suffices.
\begin{enumerate}
\item $\mathcal D\subset\{u>u_{\rm L},\ |h|<1\}$ and
$|E(s)|\le m e^{-(u-u_{\rm L})}$ in $\mathcal D$.
\item $\mathcal D$ lies in a disc of radius
$d\le1$ and $|E(s)|\le m$ there.
\end{enumerate}
The function
\[
   \mathcal T E(s)=\frac1\pi\iint_{\C}
        \frac{E(t)}{s-t}\,d\Re t\,d\Im t
\]
is continuous on $\C$, and $G-\mathcal T E$
is holomorphic in $\mathcal D$. With one
absolute $C$ we have $\sup|\mathcal T E|\le Cm$
in case 1 and $\sup|\mathcal T E|\le Cmd$
in case 2. Boundary continuity of $G$ is
preserved.
\end{lemma}
\begin{proof}
In case 1 split the integral into a unit disc
centred at $s$ and its complement. On the
disc the integral of $|s-t|^{-1}$ is $2\pi$,
and outside use $\int_{\C}|E|\le2m$.
In case 2 use radius $d$ for the split and
$\int_{\C}|E|\le m\pi d^2$. In either case the
integral over a disc of radius $\varepsilon$
around the singularity is $O(m\varepsilon)$.
Away from the singularity continuity follows
by dominated convergence.

For a closed triangle $\Delta\subset\mathcal D$,
the absolute integral bound times its perimeter
permits interchanging the area and boundary
integrals. On the positively oriented boundary
the integral of $(s-t)^{-1}$ in $s$ is $2\pi i$
for $t$ inside $\Delta$ and zero for $t$
outside. The boundary has area zero. Thus
\[
    \int_{\partial\Delta}\mathcal T E(s)\,ds
            =2i\iint_\Delta E(t)\,d\Re t\,d\Im t
            =\int_{\partial\Delta}G(s)\,ds
\]
by Green's formula. Morera's theorem proves
the holomorphy assertion.
\end{proof}

\begin{notation}[Left endpoint of an estimate]\label{a:leftend}
Say that the \emph{data at $u_{\rm L}$ are sufficiently
late} for a finite list of bounds if those
bounds hold throughout the specified regions
for $u\ge u_{\rm L}$, and $v_0(u_{\rm L})$ exceeds a fixed
threshold for the list. On an individual
ray we can move $u_{\rm L}$ to the right. In
\textup{(F)} we fix $u_{\rm L}$ first, possibly
negative, and reach the threshold by taking
the family index large. On a moving family
$u_{\rm L}=d_\nu+10k+t$ with fixed $t\ge0$.
It may differ from one member to the next.
We impose the threshold by restricting the
indices to a set in $\mathcal F$. In every case
$v_i(u_{\rm L})\ge v_0(u_{\rm L})$ for every $i$ eventually.
\end{notation}

\begin{lemma}[A common integrable bound]\label{a:envelope}
Use either setting of Hypothesis~\ref{a:costdata}.
Fix a list of the corresponding defect costs
(Definition~\ref{a:costlist} or~\ref{a:allowed}) with positive
rates $c_\ell$ and finite constants $C_\ell$.
Work in $\Omega_i$ for $u\ge u_{\rm L}$ with
sufficiently late data in the sense of
Notation~\ref{a:leftend}. Then
\[
       \sum_{\ell:\ s\in E_\ell}
                   C_\ell e^{-c_\ell W_\ell(s)/2}
                \le m_{u_{\rm L}} e^{-(u-u_{\rm L})},\qquad
       m_{u_{\rm L}}\longrightarrow0
              \quad\text{as }v_0(u_{\rm L})\to\infty .
\]
The bound is uniform with common geometry,
constants and rates. It also applies on
any open subset of the zone. Thus if a
holomorphic multiplier has modulus at
most $e^{c_\ell W_\ell/2}$ on each $E_\ell$,
Lemma~\ref{a:green} still applies to the
multiplied function when the original
defect has the full rates $c_\ell$.
\end{lemma}
\begin{proof}
On $E_\ell$ we have $W_\ell\ge e^{v_i/3}$
eventually. This is Lemma~\ref{a:exactprice}
for the moving costs. For a smooth jet weight at level
$k\ge i$ this follows from
Lemma~\ref{a:price} and $R_k\ge e^{v_k/2}$.
For a collar cost use $V_k=Z_k/w_k$ and
$w_k\le v_k^2$. Now Hypothesis~\ref{a:bounds}(1) gives
$v_i(u)\ge v_i(u_{\rm L})(1+(u-u_{\rm L})/2)$.
For any one of the rates $c>0$, this implies
\[
          cW_\ell/2\ge (c/2)e^{v_i(u_{\rm L})/3}+(u-u_{\rm L})
\]
eventually, by $e^t\ge1+t$. Sum the resulting
bounds. The zone lies in $|h|<1$ eventually
by Proposition~\ref{a:nesting}. For the
empty list the bound holds with $m_{u_{\rm L}}=0$.
\end{proof}

The following Phragm\'en--Lindel\"of argument
\cite{PLind} uses the sign of the height on
the first pass. On the second pass it gives
a bound independent of the constants on the ray.

\begin{lemma}[Two uses of the maximum principle]\label{a:double}
Work on a zone beyond $u_{\rm L}$. Suppose $P$ is holomorphic
in its interior and continuous up to its boundary,
with $|P|\le M_{\partial}$ on the two sides and the left edge.
Suppose it is bounded on the real ray by some finite number.
Suppose $\log^+|P|\le C(1+Z_i(u))$ in the zone of $i$.
Assume there is a holomorphic $\zeta$ there, continuous
up to the boundary, with $|\zeta|\sim Z_i(u)$ and
$\arg\zeta=\theta_i+o(1)$. For this assertion it
suffices to have $\tfrac12 Z_i\le|\zeta|\le2Z_i$
and $|\arg\zeta-\theta_i|\le\pi/24$ eventually
on the whole zone. Then $|P|\le M_{\partial}$
everywhere in the zone.
\end{lemma}
\begin{proof}
On the upper half multiply by
$\exp(-\eta(e^{-i\pi/4}\zeta)^{3/2})$ for
$\eta>0$, taking the principal power. On a
sufficiently late part of the zone the real part
of the power is at least $c Z_i^{3/2}$, since
$\tfrac32(\pi/4+\pi/24)<\pi/2$.
This dominates the growth on the
vertical edge $u=d$ as $d\to\infty$. The maximum
principle on bounded pieces followed by
$\eta\downarrow0$ shows that $P$ is bounded on
the upper half, also when a compact initial piece
has been left out. On the lower half use the
opposite rotation. Apply the maximum principle
again on the whole zone, now multiplying by
$e^{-\eta(s-u_{\rm L})}$. Boundedness suffices on the
right edge. Let $d\to\infty$ and $\eta\downarrow0$.
The real ray is interior in this second application.
Its bound, however large, has disappeared.
\end{proof}

The last observation is essential when the order of
decay on the ray can be requested arbitrarily high
but the starting time for that decay is unknown.

\source{Hilbert16/Maximum/Two.lean, Weighted.lean, Flat.lean}

\subsection{Joining an isolated coefficient to its parent}

Recall that a lower row has no estimates very near
the real ray. A maximum principle using the ray
needs a function there. For a child with exponent
$a$ we take the parent multiplied by $e^{a z_p}$
near the ray and the child on its own outer domain.
If these values nearly agree on a collar, a smooth
interpolation has a small defect. The task is to
give the resulting function a growth estimate in
units of the child's scale.

\begin{definition}[Joined pair and reached prefix]\label{a:pair}
Use items 1--3 of either Hypothesis~\ref{a:testdata}
or Hypothesis~\ref{a:movedata}. In the smooth case
we need \eqref{a:profilegap} only on collars used
for a join. In the moving case set $Y^{[j]}=o_\nu$
for every $j$, and $z_i^{[j]}=z_i$ whenever
$i\le j$.
Let $F_p$ be a row on the active part
of $p$. A \emph{joined pair} at that
row beyond $u_{\rm L}$ consists of $(G_p,\widetilde Y_p)$
on all of $\Omega_p$ for $u\ge u_{\rm L}$.
Require the following.
\begin{enumerate}
\item Both functions are $C^1$ in the interior
and continuous on the boundary.
In the smooth case require
$\widetilde Y_p-Y=O(|h|^8)$, so the profiles
agree on the ray. In the moving case require
$\widetilde Y_p=o_\nu$ identically.
\item On every fixed outer flank of $p$
we have $(G_p,\widetilde Y_p)=(F_p,Y^{[p]})$
eventually. At the fastest level require
these equalities throughout the domain.
\item With $C<\infty$ we have
\begin{equation}\label{a:glgrowth}
                  |G_p|\le e^{C(1+R_p)} .
\end{equation}
Use a finite list of smooth defect costs
(Definition~\ref{a:costlist}) or moving defect
costs (Definition~\ref{a:allowed}), respectively.
With domains $E_\ell$ and positive rates $c_\ell$
at level $p$ require
\begin{equation}\label{a:gldefect}
    |\bar\partial G_p|+\|\bar\partial\widetilde Y_p\|
              \le\sum_{\ell:\ s\in E_\ell}
                       C_\ell e^{-c_\ell W_\ell(s)} .
\end{equation}
\end{enumerate}
For a tree a prefix is \emph{reached} when
the successive joins along it have given
such a pair at its last row. Say that
the pair has \emph{common bounds} on a
family if the constants, rates and margins
in these estimates are common and item 2
holds eventually for each fixed flank.
For smooth families use
Definition~\ref{a:request}(F).
For moving families take
$u_{\rm L}=d_\nu+10k+t$ with one offset
$t\ge0$ and use \eqref{a:every} with this
left endpoint. The list of cost indices and
the lower bound on their rates are also common.
The sets where each cost applies can vary
with the member of the family.
\end{definition}

The empty prefix is reached by the root and
its top profile, since both have zero
defect. In a joined pair a tilde on
a node, logarithm or side function
means evaluation with $\widetilde Y_p$.
For moving data the tildes leave every such
expression unchanged. Even if $o_\nu(u)$
is complex, the time backgrounds are real
on the ray. In both cases
$\widetilde z_p(u)=Z_p(u)$.
We will normalize by the exact tilded
node, even when a holomorphic approximation
to that node is available.

\begin{lemma}[Holomorphic approximations]\label{a:hats}
Given a pair of Definition~\ref{a:pair} beyond
$u_{\rm L}$ with sufficiently late data, there are
holomorphic functions on the whole zone of $p$
for $u>u_{\rm L}$, continuous
up to the boundary, with the following choices.
For a smooth sequence test take
\[
 \widehat z_j=\widetilde z_j+o(1)\quad(j\le p),\qquad
 \widehat\Lambda_p=\widetilde\Lambda_p(A,2)+o(1).
\]
Given common bounds on the pairs, the supremum
of each absolute error tends to zero as
$v_0(u_{\rm L})\to\infty$. For a moving test take
\[
 \widehat z_j=z_j\quad(j\le p),\qquad
 \widehat\Lambda_p=\Lambda_p(A,K).
\]
In both cases $\Re\widehat z_j\sim R_j$ and
$\Re\widehat\Lambda_p\le (1+o(1))R_p$
on the whole zone. In particular
$\Re\widehat\Lambda_p\le 2R_p$ there eventually.
We may take
$\widehat l_p=\log\widehat z_p$ with principal
logarithm. On every fixed core
$\Re\widehat\Lambda_p\sim R_p$, and on the sides
$\Re\widehat\Lambda_p\le0$.
\end{lemma}
\begin{proof}
For moving data the node and side expressions
are already holomorphic on the zone. The side
function has real part zero on the sides,
at most $R_p$ everywhere and asymptotic to
$R_p$ on fixed cores by Lemma~\ref{a:exactgeo}.
This uses no strict gap above $K=2$.

For smooth data, by Lemma~\ref{a:variation}, differentiation in the
ordinary slots of the node and side expressions costs
at most $e^{C v_p}$. At fixed ordinary slots they are
holomorphic. Thus their defects have the same finite
list of error estimates with slightly decreased rates.
Apply Lemmas~\ref{a:envelope} and~\ref{a:green}
to each expression on the whole zone. The
relative estimates of Lemma~\ref{a:room} and the
lower bounds $R_k\ge e^{v_k/2}$ give the estimates
for the nodes and ensure the logarithm exists.
For the other approximation the difference of
the two unperturbed side functions is particularly
simple. All the slower nodes cancel, leaving
\[
 \Lambda_p(A,2)-\Lambda_p(A,K)=C_p(K)-C_p(2).
\]
By Lemma~\ref{a:correction} the real part on the
right is negative, of magnitude at least
$c U_p/v_p^3$ for our fixed $K>2$.
The perturbation of $\Lambda_p(A,2)$ costs
$O(U_p w_p |h|^8)=o(U_p/v_p^3)$ by
\eqref{a:sidechange} in Lemma~\ref{a:room}.
The integral correction costs $o(1)$. Since
$U_p/v_p^3\to\infty$, the negative difference
dominates both errors on the whole zone. Hence
$\Re\widehat\Lambda_p\le\Re\Lambda_p(A,K)$
eventually. The right side is at most $R_p$
and vanishes on the sides. On a fixed core
both $A\sum_{k<p}R_k$ and $U_p/v_p^2$ are $o(R_p)$.
This proves the core assertion.
\end{proof}

\begin{definition}[Isolation on a collar]\label{a:isolation}
An exponent $a$ is \emph{isolated on a collar}
of $p$ if there, for some $c>0$,
\begin{equation}\label{a:isol}
   e^{a z_p^{[p]}}F_p=F_{p-1}+ O(e^{-cV_p}),
\end{equation}
where $F_{p-1}$ is the child at $a$ on its own inputs.
At $p=0$ read the appropriate lateral leaf in this
formula. We allow $a$ outside the support, inserting
the zero child.
\end{definition}

To justify Construction~\ref{a:joining},
we first locate the
overlap of the two active parts and check
which bounds on the defect at the parent
level also apply at the child level.

\begin{lemma}[Bounds for a join in either setting]\label{a:jointbounds}
Assume items 1--3 of Hypothesis~\ref{a:testdata}
or~\ref{a:movedata}. Let $p$ be a parent level.
When $p>0$ write $i=p-1$ for the child level,
let $\delta>0$ be its active margin and fix
$0<2\varepsilon<\min(1,\delta)$.
\begin{enumerate}
\item If $p>0$, the collar
$\varepsilon\le\sigma_p\le2\varepsilon$
eventually lies in both active domains.
There $H_i=o(R_p)$ and
$\varepsilon V_p/2\le R_p\le3\varepsilon V_p$.
On the whole flank $\sigma_p\le2\varepsilon$
in $\Omega_p$,
$R_i\asymp e^{v_i}(w_p-w_i)/w_p$.
\item Every defect cost at $p$ on its domain in
$\Omega_p$ satisfies $W\ge e^{v_p/3}$ eventually
and $W/R_p\to\infty$. If $p>0$, then
$W$ restricted to $\mathcal C_p(\varepsilon)$
and $V_p$ restricted to the joining collar
are both defect costs at $i$.
\item If $u_{\rm L}$ is in the interval of the
estimates, then eventually
$v_j(u_{\rm L}+t)\ge e^{t/2}v_j(u_{\rm L})$
for every $j$ and all $t\ge0$.
\end{enumerate}
\end{lemma}
\begin{proof}
For item 1 assume $p>0$.
The fixed collar lies in the zone by
Proposition~\ref{a:nesting}. It misses every
faster core because the entire faster sector
is eventually inside $\sigma_p>1$. For the
child the strict inequality $2\varepsilon<\delta$
keeps even the inner edge active. In the moving
case this collar lies in the moving collar of
margin $3\varepsilon/2$ by
Lemma~\ref{a:activecompare}(2).
By Lemma~\ref{a:budget} the slower real parts
are $o(R_p)$ there. The height loss is
$O(1+\log w_p)$ by $|h|w_p\to\pi/2$.
This also proves $H_i=o(R_p)$ directly on
$2\varepsilon/3\le\sigma_p\le3\varepsilon/2$.
Use $U_p/Z_p\to1$ to compare with $V_p$.
Lemma~\ref{a:targetbounds} gives the
whole-flank estimate.

The size bounds in item 2 follow from
Lemmas~\ref{a:price}, \ref{a:transport}
and~\ref{a:exactprice}, with $R_j\ge e^{v_j/2}$
on zones and $V_j\ge e^{v_j/2}$ on the ray.
For the change of level in item 2 suppose $p>0$.
For smooth costs the core condition supplies
the additional restriction in
Definition~\ref{a:costlist}(2) when the cost
comes from $p$. For a moving cost at $p$
let $\eta_{\rm cost}$ be the margin in
Definition~\ref{a:allowed}. To use that
cost at $i=p-1$, take the new margin
$\min(\eta_{\rm cost},\varepsilon)$.
A cutoff cost at $p$ now counts as a
faster cost. It satisfies the required
lower bound on $\sigma_p$ wherever
we use the parent, because there
$\sigma_p\ge\varepsilon$. For an
original cutoff cost at level $j>p$
the bound on $\sigma_j$ can only
weaken. Every original join cost
remains admissible. On the collar
$\sigma_p\le2\varepsilon<1$, so $V_p$
itself is admitted as a join cost.
Finally integrate $v'_j/v_j\ge1/2$
from Hypothesis~\ref{a:bounds}(1).
\end{proof}

\begin{construction}[Joining at one exponent]\label{a:joining}
Take a joined pair at level $p$ and a fixed
collar of margin $0<\varepsilon<1/2$ on which
\eqref{a:isol} holds. Require the agreement
in Definition~\ref{a:pair}(2) on this collar,
and, for $p>0$, the gap \eqref{a:profilegap}
and an active margin $\delta>2\varepsilon$
for the child. On $\mathcal C_p(\varepsilon)$ put
\[
                   P=e^{a\widetilde z_p}G_p .
\]
On the joining collar the tilded profile is exactly
the one at level $p$. The function $P$ has growth
$e^{C'(1+R_p)}$, and its defect has the same costs
as the defect of $G_p$, with some positive rates.
Indeed $R_p=o(W)$ for each cost present, by
Lemma~\ref{a:jointbounds}(2). For a smooth
profile, differentiating $\widetilde z_p$ in
the multiplier costs at most $e^{O(v_p)}$
times the profile defect. For moving data
$\bar\partial\widetilde z_p=0$.

For $p=0$ this $P$ is the terminal normalization.
For $p>0$ put $i=p-1$. Use a real $C^1$
cutoff $0\le\chi\le1$ equal to
one for $w_p\gamma_p\ge2\varepsilon$, zero outside the
core $w_p\gamma_p\ge\varepsilon$, and a fixed smooth
function of $w_p\gamma_p/\varepsilon$ in between.
Choose $\chi$ to be constant in a neighbourhood
of each edge of the collar. Its
support is inside the first sector of $p$.
Set its value to zero everywhere outside
this sector. No value of $l_p$ on the
rest of the slower zone is needed. Define on
the whole zone of $i$
\begin{align}
 G_i &= \chi P+(1-\chi)F_i,\label{a:glue}\\
 \widetilde Y_i&=\chi\widetilde Y_p+(1-\chi)Y^{[i]}.\notag
\end{align}
Use each summand only where it is defined, extending
by zero where its cutoff is zero.
\end{construction}

For smooth data the distance from
$\widetilde Y_i$ to $Y$ is $O(|h|^8)$ by
convexity. For moving data both profiles
in the interpolation equal $o_\nu$.
On the joining collar the derivatives of
$\chi$ are bounded by a constant times
$|v_p''|+w_p\|\nabla\theta_p\|$.
This is polynomial in $v_p$ by
Lemma~\ref{a:jets} for smooth data and
items 1 and 2 of Definition~\ref{a:testpath}
for moving data. The terms from differentiating
$\chi$ are therefore bounded by $C e^{-cV_p}$
for some $c>0$, by \eqref{a:isol} and, in
the smooth case, \eqref{a:profilegap}.
Lemma~\ref{a:jointbounds}(2) covers both
this new defect and every inherited one.
In a smooth defect the profile used to
compute its weight stays unchanged.

There are two useful agreement regions.
Where $\sigma_p\le\varepsilon$ in
$\Omega_p$ the cutoff vanishes, so
$G_i=F_i$. This includes all joining
collars of $p$ with margin at most
$\varepsilon/2$. On each whole fixed outer
flank of $i$ we also have $G_i=F_i$,
since the sector of $p$ eventually misses
that flank. On the ray $G_i=e^{aZ_p}G_p$.

We still have to replace the bound involving $R_p$
in the inner part by one involving $R_i$. The growth
of the child may include an arbitrarily large power
of $1/|h|$. We keep that power during one application
of the maximum principle, then cancel it on a
small circle centred on the ray.

\begin{lemma}[Growth on an inner core]\label{a:inner}
Take a joined pair as in Definition~\ref{a:pair}
and sufficiently late data at $u_{\rm L}$.
Let $P$ be any $C^1$ function inside
$\mathcal C_p(\varepsilon)$, $u>u_{\rm L}$, continuous
up to the edges. Suppose
$|P|\le\exp(C(1+R_p))$ and that
$|\bar\partial P|$ has a bound of the
form \eqref{a:gldefect} with a list of
costs at $p$. For $p>0$ assume
on the two lateral edges that
\[
     |P|\le \exp\big(C(1+R_{p-1}+\log(1+1/|h|))\big).
\]
Then for $p>0$, on this core for $u\ge u_{\rm L}+4$,
\begin{equation}\label{a:innerv}
      |P|\le e^{C'(1+R_{p-1})}(1+v_p)^N
\end{equation}
for some fixed $C',N$. For all $p\ge0$, a constant
bound on the two lateral edges gives a constant bound
on the core for $u\ge u_{\rm L}+4$. Common bounds
in the assumptions give common bounds in
the conclusions.
\end{lemma}
\begin{proof}
Take the approximations of Lemma~\ref{a:hats} at
level $p$. In the first case divide $P$ by the holomorphic factor
$\exp(C_1\widehat z_{p-1})\widehat l_p^N$.
On the lateral edges $1/|h|\asymp w_p\le v_p^2$
and $|\widehat l_p|\sim v_p$, so sufficiently large
$C_1,N$ leave a constant bound there. For a constant
edge bound use the divisor one. In either case the
reciprocal of the divisor is uniformly bounded
throughout the core. Call the quotient $P_1$.

We must deal also with the left edge and with growth
far to the right. Multiply $P_1$ by
\begin{equation}\label{a:innerdamp}
   \exp\left(-e^{2v_p(u_{\rm L})}\widehat z_p^{-1/2}
             -\eta e^{\kappa_{\rm in}(s-u_{\rm L})}\widehat z_p\right).
\end{equation}
The principal inverse square root has real part
$\ge c e^{-v_p/2}$ everywhere. Choose $\kappa_{\rm in}>0$
sufficiently small compared with $\varepsilon$.
Since $|h|\le2/w_p$ and $\gamma_p\ge\varepsilon/w_p$,
\[
       \Re(e^{\kappa_{\rm in}(s-u_{\rm L})}\widehat z_p)
                 \ge c e^{\kappa_{\rm in}(u-u_{\rm L})}R_p .
\]
For moving data the angular error is zero.
For smooth data the angular error of $\widehat z_p$
relative to $z_p$ is
$O(w_p|h|^8)+o(1)/Z_p=o(1/w_p)$.
The factor \eqref{a:innerdamp} has modulus at most
one for every $\eta>0$. At the left edge its
first term dominates $C Z_p(u_{\rm L})$, and at any
sufficiently distant right edge its second term
dominates $C R_p$ uniformly in height.

The defect of the product still has the common
integrable envelope, independently of $\eta$ and
of $e^{2v_p(u_{\rm L})}$ by Lemma~\ref{a:envelope}.
Use the correction of Lemma~\ref{a:green}
on the core beyond $u_{\rm L}$, and apply the
maximum principle on pieces cut off to the right.
On restoring the correction we obtain a constant
bound. Let $\eta\downarrow0$. For $u\ge u_{\rm L}+4$
we have $v_p(u)\ge e^2 v_p(u_{\rm L})$ by Lemma~\ref{a:jointbounds}(3),
so the cost of undoing the first multiplier is
bounded. Undoing the divisor gives the assertion.
\end{proof}

\begin{lemma}[Removing the height loss]\label{a:submean}
Use Construction~\ref{a:joining} with the
regularity, growth and defect bounds for
the child in items 2 and 4 of
Hypothesis~\ref{a:testdata} or~\ref{a:movedata},
on the chosen active part.
Assume sufficiently late data at $u_{\rm L}$.
For $p>0$ the function \eqref{a:glue} has
\eqref{a:glgrowth} at $i=p-1$ beyond $u_{\rm L}+5$.
For $p=0$ the terminal normalization $P$ is
uniformly bounded on the core beyond $u_{\rm L}+4$.
\end{lemma}
\begin{proof}
The edge bounds in Lemma~\ref{a:inner} follow
from isolation, the child growth bound and, at
zero, boundedness of the leaves. In the core of
$p$ one has $v_p\le2w_p\le4/|h|$ for $h\ne0$.
Thus \eqref{a:innerv} and the child growth bound
give, beyond $u_{\rm L}+4$ on the entire zone of $i$
away from the ray,
\[
     \log^+|G_i|\le C(1+R_i+\log(1+1/|h|)).
\]
Near each point of the ray $G_i=P$ and
$\widetilde Y_i=\widetilde Y_p$. They are $C^1$
across it by induction from the holomorphic top data.
At $u+ih$ with $|h|\ge d=e^{-v_i(u)}$ the height loss
is $O(v_i)=o(R_i)$. At $|h|<d$ take the disc
of radius $d$ about the \emph{real} point $u$. For $u\ge u_{\rm L}+5$
the disc is to the right of $u_{\rm L}+4$ since $d<1$,
and it lies in the zone. In fact
$|(1/v_i)'|\le1$, so on $[u-d,u+d]$ the
change of $v_i$ is $O(d v_i(u)^2)=o(1)$.
At any point of the disc we have
$|\Im s|w_i(\Re s)\le 2d\,O(v_i(u)^2)=o(1)$.
Thus the disc is in a fixed core by
Proposition~\ref{a:nesting}.
Its real parts $R_i$ are comparable to $R_i(u+ih)$.
Choose an integer $N>C$. Multiply $G_i(s)$ by
$((s-u)^2-d^2)^N$. On the circle the modulus of
the quadratic factor is $2d\,|\Im s|$, so the
product is bounded by $\exp(C'(1+R_i(u+ih)))$,
including the two real points by continuity.
Throughout the disc the multiplier has modulus at
most $(2d^2)^N$. Thus the defect of the product
is bounded by a constant. By
Lemma~\ref{a:green}(2) its correction
on this disc is bounded uniformly.
Subtract the correction, apply the maximum principle
and restore the correction. At $s=u+ih$ the
quadratic has modulus $h^2+d^2\ge d^2$.
Division costs at most $e^{2Nv_i(u)}$, absorbed
by increasing $C'$. The assertion at
$p=0$ was already proved by the constant-bound
case of Lemma~\ref{a:inner}.
\end{proof}

Thus the joined function satisfies the same requirements
as its parent, now on the entire slower zone. The
following accounting of constants will be useful
when the number of terms in a subtree is infinite.

\begin{lemma}[Uniformity of one join]\label{a:joinbounds}
Under the assumptions of
Lemma~\ref{a:submean}, for $p>0$
Construction~\ref{a:joining} gives a
joined pair at the child beyond $u_{\rm L}+5$.
If the parent pair and all the inputs
to the construction have common bounds,
including positive rates on the same
fixed collar, the resulting pair has
common bounds. At $p=0$ the
normalized parent has a common constant bound
on the core beyond $u_{\rm L}+4$.
\end{lemma}
\begin{proof}
Fix the exponent and the collar. In the normalization
the logarithm of every new factor in a defect
bound is at most $C(1+R_p)$. For each inherited
cost $W$ this is $o(W)$ uniformly by
Lemma~\ref{a:jointbounds}(2), so we can
retain half its rate. On the collar, derivatives
of the cutoff grow polynomially in $v_p$ and
$R_p\ge\varepsilon V_p/2$. The new terms
in \eqref{a:glue} therefore have positive
common rates by isolation and the profile
gap. For moving tests the profile gap and
the defect of the profile are zero.

To bound the growth, the integral corrections
of Lemma~\ref{a:hats} are bounded by the same
absolute constant times the size of the envelope
on each test. In Lemma~\ref{a:inner} the common
edge bound fixes the divisor, and $\varepsilon$
fixes an admissible $\kappa_{\rm in}$. The coefficient
$e^{2v_p(u_{\rm L})}$ may depend on the test, but the
factor containing it has modulus at most one.
Beyond $u_{\rm L}+4$ the logarithmic loss in removing it
is at most
\[
                 C\exp\big((2-e^2/2)v_p(u_{\rm L})\big)
\]
uniformly. In Lemma~\ref{a:submean} we thus
choose one integer $N$ for all discs. The extra
unit of time covers their radii, all smaller
than one. This proves the claimed bounds.
No estimate for any descendant of the child
is used in this step.
\end{proof}

\source{Hilbert16/Maximum/Inner.lean, Junction.lean}
\source{Hilbert16/Expansion/Isolation.lean}

\subsection{From qualitative real decay to a uniform flank bound}

Call a joined function $G_i$ \emph{flat on the ray}
if for every $N>0$ it is $O(e^{-NZ_i(u)})$
individually as $u\to\infty$. Neither the constant
nor the starting time need be uniform. The
conversion to a bound on a faster flank
follows \cite{LeanH}. We first choose
a multiplier using the desired target and
estimate the weighted defect on its entire
domain. If the speeds differ too much,
a second multiplier uses stronger decay
at later times.

\begin{symbols}{Two maximum estimates at a target}
$u_{\rm L},\ u_*$ & Left endpoint of the bounds and real time of the target.\\
$X_*,\ v_*$ & Slower real part $R_i(s_*)$ and faster real logarithm $v_{i+1}(u_*)$.\\
$L_{\rm cost},\ \lambda$ & Lower bound for $W/R_i$ and the corresponding multiplier parameter.\\
$J_*,\ r_0,\ D_{\rm tube}$ & Half-width in the faster logarithm, speed-ratio threshold, and stretch to the right edge.\\
\end{symbols}

\begin{lemma}[A weight chosen at one target]\label{a:direct}
Take a pair of Definition~\ref{a:pair} beyond
$u_{\rm L}$ with $G_i$ flat on the ray. Take a target $s_*$
in a fixed core of $i$ with $u_*\ge u_{\rm L}+2$ and put
$X_*=R_i(s_*)$. Suppose that for each
$(E_\ell,W_\ell)$ in \eqref{a:gldefect},
at every $s\in E_\ell$ in that domain with
$R_i(s)\ge X_*/8$ we have
$W_\ell(s)/R_i(s)\ge L_{\rm cost}$. Then
\[
               |G_i(s_*)|\le C e^{-c L_{\rm cost} X_*}
\]
for $L_{\rm cost}$ sufficiently large. The constants are uniform
for a fixed core and fixed growth and defect estimates
beyond a sufficiently late $u_{\rm L}$. There is no dependence
on the size of the bound on the ray or when it starts.
If there are no defects, $L_{\rm cost}$ can be arbitrarily large.
\end{lemma}
\begin{proof}
Choose the approximations of Lemma~\ref{a:hats}
before choosing $L_{\rm cost}$, and put
$x=\Re\widehat\Lambda_i$. Thus $x\le0$ on the
sides, $x\le 2R_i$ everywhere and $x(s_*)\ge
3X_*/4$. On the left edge $x\le3e^{v_i(u_{\rm L})}
\le X_*/4$ eventually. Indeed $v_i(u_*)\ge
e v_i(u_{\rm L})$ and $X_*\ge e^{v_i(u_*)/2}$.
Multiply $G_i$ by
\[
      \mathcal W=\exp\big(\lambda(\widehat\Lambda_i-X_*/4)
                                  -C_1\widehat z_i\big).
\]
Choose $C_1$ large enough to cancel its growth
on the boundary. Choose $\lambda=c_0 L_{\rm cost}$ with $c_0>0$
small enough that $2c_0$ is less than half the
smallest positive defect rate. For an empty list
take $c_0=1$. Where $x\le X_*/4$ this weight
costs nothing in modulus. Else $R_i\ge X_*/8$
and $\lambda x\le2c_0W$ for every defect present.
Thus by Lemmas~\ref{a:envelope} and~\ref{a:green}
the correction of $\mathcal W G_i$
is bounded by a common constant independent
of $L_{\rm cost}$ and of the target. The order of the
operations matters. A bounded correction applied
to $G_i$ first would itself be multiplied by
the potentially very large $\mathcal W$.

The corrected function is bounded by a common
constant on the boundary and has logarithmic
growth $O_\lambda(1+Z_i(u))$. It is bounded on the
real ray for each $\lambda$ by flatness and boundedness
on compact intervals. Apply Lemma~\ref{a:double}
with $\zeta=\widehat z_i$ and restore the
correction. We get a bound on $\mathcal W G_i$ independent
of $\lambda$ everywhere. At the target the logarithm
of the modulus of $\mathcal W$ is at least
$(\lambda/2-2C_1)X_*$. This proves the claim.
\end{proof}

Suppose $p=i+1$ exists. Recall $g=v_p-v_i$,
$r=g'/w_i$. For every fixed upper bound on the
margin of the flank of $p$, we claim
that flatness of $G_i$ implies
\begin{equation}\label{a:flankflat}
                 |G_i|\le C e^{-c V_p}
\end{equation}
there, with fixed $c>0$ \emph{independent of how
close to the side of $p$ we are}. Fix one core
margin for $i$. By nesting, even the whole sector
of $p$ eventually lies in that core. For bounded $r$
this follows immediately from Lemma~\ref{a:direct} and
Lemma~\ref{a:transport}(1), since
\[
      \frac{e^{g_*}}{g'_*}X_*
            \asymp\frac{e^{g_*}}{g'_*}
             e^{v_i(u_*)}\frac{g'_*}{w_p(u_*)}=V_p(u_*).
\]
At a central target $X_*\asymp e^{v_i(u_*)}$.
Since $w_p\ge g'$, multiplication by
$e^{g_*}/g'_*$ again gives at least a fixed
multiple of $V_p(u_*)$. This proves the
bound at central targets with bounded $r$.

At \emph{all} central targets,
Lemma~\ref{a:transport}(2) gives
\begin{equation}\label{a:centralflat}
             |G_i|\le \exp(-e^{c_2 v_p}),\qquad 0<c_2<1.
\end{equation}
Indeed the exponent in Lemma~\ref{a:direct} is bounded
below by a constant times $e^{v_i+c g}$ there.

When $r$ is large the entire flank of $p$ is
central at level $i$, but \eqref{a:centralflat}
can still be much weaker than \eqref{a:flankflat}.
Write $v_*=v_p(u_*)$. Farther to the right, where
$v_p$ has grown to $D_{\rm tube}v_*$, the known exponent
$e^{c_2D_{\rm tube}v_*}$ can exceed $e^{v_*}$. We transfer part
of that decay to $s_*$ using a weight of
modulus one on three edges of a rectangle.
The required tube is wider than the entire zone
of $p$ but stays near the middle of zone $i$.
Figure~\ref{fig:tubebd} shows the edge conditions.

\begin{localfigure}
\begin{tikzpicture}[font=\small,>=Stealth]
 \fill[Jade!5] (0,0) rectangle (7,2.8);
 \draw[Jade,thick] (0,0) rectangle (7,2.8);
 \draw[Ochre,thick] (7,0)--(7,2.8);
 \node[above] at (3.5,2.8) {$\Im\psi=J_*\quad(\Re\Phi=0)$};
 \node[below] at (3.5,0) {$\Im\psi=-J_*\quad(\Re\Phi=0)$};
 \node[left,align=right] at (0,1.4)
   {$\Re\psi=v_*-1$\\$\Re\Phi=0$};
 \node[right,align=left] at (7,1.4)
   {$\Re\psi=D_{\rm tube}v_*$\\Central estimate};
 \draw[Ochre,dashed,thick] (3.45,0) -- (3.55,2.8);
 \node[align=left,right] at (3.58,1.25)
   {Possible cut\\$r=r_0$\\Bounded ratio};
 \fill[Ink] (.95,1.95) circle (2pt);
 \node[right] at (1,1.95) {$\psi(s_*)$};
\end{tikzpicture}
\caption{Boundary conditions for the maximum principle. The domain is
in the $s$-plane. We draw its restrictions in the $\psi$-plane,
schematically. For a time $u$ with $r(u)=r_0$, the cut is
near the vertical line $\Re\psi=v_p(u)$. The component
of the target may end at this cut before reaching the right edge.
The proof works without injectivity of $\psi$.}
\label{fig:tubebd}
\end{localfigure}

\begin{proposition}[Flatness on the next flank]\label{a:flankthm}
Take $i<q-1$, $p=i+1$, and a pair of
Definition~\ref{a:pair} at level $i$
beyond $u_{\rm L}$. Suppose $G_i$ is flat on
the ray. Fix an upper bound for the flank
margin at $p$. Then for sufficiently late
data at $u_{\rm L}$, \eqref{a:flankflat} holds on that
whole flank for $u\ge u_{\rm L}+4$. In a family each member may have its own
starting times and constants of flatness on
the ray. If the joined pairs have common
bounds, one choice of $c>0$ and $C<\infty$
works for every sufficiently late member
on this flank and all thinner flanks.
\end{proposition}
\begin{proof}
\focus{Choose a tube.}
For smooth data choose $J_*>4$ so large
that $\kappa_{\rm tube}=\pi/(2J_*)<c_2/2$.
For moving data we can take
\[
       c_2=\lambda_{\rm path},\qquad
       J_*=\frac7{2\lambda_{\rm path}},\qquad
       \kappa_{\rm tube}=\frac{\pi\lambda_{\rm path}}7 .
\]
In fact Lemma~\ref{a:exactprice}(2) gives
$L_{\rm cost}=e^{2\lambda_{\rm path}g_*}$ in
Lemma~\ref{a:direct}. The exponent $c L_{\rm cost} X_*$
there dominates $e^{\lambda_{\rm path}v_p(u_*)}$
with room for the constant prefactor,
since $v_p=v_i+g$ and $\lambda_{\rm path}\le1/2$.
This proves \eqref{a:centralflat} with this $c_2$.
We have $\kappa_{\rm tube}<c_2/2$ and
$2J_*=7/\lambda_{\rm path}<E_{\rm path}$.
Thus the slab specified in \eqref{a:extent}
contains the width needed here.

In either case choose $r_0$ sufficiently large
for Lemma~\ref{a:transport}(4)
at width $2J_*$ and for $2J_*/r_0<1/4$.
If $|h|w_p\le 2J_*$ and $r\ge r_0-1$,
then $|h|w_i\le 2J_*/r_0$. For moving tests
item 4 of Definition~\ref{a:testpath} gives
$|\theta_i|\le1/2$. For smooth sequence tests the
phase estimate of Hypothesis~\ref{a:bounds}
gives the same inequality eventually.
Thus the tube lies in the central part of
the slower zone, inside every fixed core
there. Every cost present is at least $cV_p$.
If $r_*\le r_0+1$ the bounded-ratio proof
already applies. Consider a flank target with
$r_*>r_0+1$.

On the open tube $r>r_0-1$, $|h|w_p<2J_*$ beyond
$u_{\rm L}+2$ form a holomorphic approximation $\psi$
to the logarithm $l_p$ with absolute error $o(1)$.
For moving data use $\psi=l_p$. The left
edge is already beyond $d_\nu+1$, so
Lemma~\ref{a:exactgeo} gives the absolute
errors below up to the tube walls.

For smooth data, if $p$ is free use its formula directly, which
is holomorphic on that width by Lemma~\ref{a:jets}.
If $p$ is dependent, read its affine logarithm
using the profile $\widetilde Y_i$ through
level $i$. Its variation from the reference
logarithm is $o(1)$ by Lemma~\ref{a:variation}
on the width of $p$. Its defect is bounded by
that of $\widetilde Y_i$ times $e^{O(v_i)}$
and hence has the common envelope with constant
$o(1)$ by Lemma~\ref{a:envelope}.
Apply Lemma~\ref{a:green} on the tube.
In either setting we have throughout the tube,
up to its boundary,
\begin{equation}\label{a:psi}
          \Re\psi=v_p(u)+o(1),\qquad
          \Im\psi=h w_p(u)+o(1).
\end{equation}
In particular we never extend a joined
ordinary profile beyond the slower zone.

\focus{Choose a bounded domain and a weight.}
Set $v_*=v_p(u_*)$. Choose a fixed $D_{\rm tube}>1$ such
that $c_2D_{\rm tube}>1+\kappa_{\rm tube}(D_{\rm tube}-1)$. Inside the tube
consider the component containing $s_*$ of
\[
        v_*-1<\Re\psi<D_{\rm tube}v_*,\qquad |\Im\psi|<J_*,\qquad r>r_0 .
\]
It contains $s_*$ by \eqref{a:psi} and
$|h_*|w_p(u_*)\to\pi/2$. It is bounded because
$v_p$ increases to infinity. Its boundary cannot
reach the tube walls in height or the line $u=u_{\rm L}+2$,
by \eqref{a:psi}, $u_*\ge u_{\rm L}+4$ and
$v_p'\ge v_p/2$. No assertion of injectivity of
$\psi$ is needed. On a rectangle, harmonic measure of the
right edge gives the weight of its boundary
bound in the two-constants theorem
\cite{Ransford}. Here we use an explicit
positive harmonic function vanishing on
the other three edges. Composed with
$\psi$, this function is $\Re\Phi$ for
\[
     \Phi = d_{\rm wt}\,\frac{e^{v_*}}{w_p(u_*)}
                  \sinh\big(\kappa_{\rm tube}(\psi-v_*+1)\big).
\]
Its real part is a positive constant times
$\sinh(\kappa_{\rm tube}(\Re\psi-v_*+1))\cos(\kappa_{\rm tube}\Im\psi)$.
Both factors are nonnegative. The first vanishes
at $\Re\psi=v_*-1$ and the second at $|\Im\psi|=J_*$.
By Hypothesis~\ref{a:bounds}(1),
$|d\log w_p/dv_p|=|v_p''|/w_p^2
\le4v_p^{-7/8}$. Integrating
with upper bound $1-\kappa_{\rm tube}$ to the right gives
\[
  w_p(u)/w_p(u_*)\le
           \exp\big((1-\kappa_{\rm tube})(v_p(u)-v_*)\big)
                      \qquad (u\ge u_*).
\]
To the left $v_p\ge v_*-O(1)$ on this component,
so the same inequality holds up to a constant
factor. As $\Re\psi=v_p+o(1)$, it follows that
\[
             \Re\Phi\le C d_{\rm wt}\, e^{v_p(u)}/w_p(u).
\]
\focus{Check the interior and each boundary.}
For small enough fixed $d_{\rm wt}>0$ the weight
$e^\Phi$ uses at most half of each defect rate,
since each corresponding cost is at least
$cV_p$. Thus the defect of the product has the
common integrable envelope. On the boundary
$r=r_0$ the bounded-ratio estimate at central
targets gives $C'e^{-c'V_p}$. Decrease $d_{\rm wt}$
further so that $Cd_{\rm wt}<c'$. On the three edges
where $\Re\Phi=0$ use \eqref{a:centralflat}
directly. On $\Re\psi=D_{\rm tube}v_*$ the positive
logarithm of the weight is at most
$C d_{\rm wt}\exp((1+\kappa_{\rm tube}(D_{\rm tube}-1))v_*)$. In
\eqref{a:centralflat} the magnitude of the
negative exponent is $\exp(c_2 D_{\rm tube}v_*+o(1))$,
which dominates by the choice of $D_{\rm tube}$.

Subtract the correction of Lemma~\ref{a:green}
with the bound of Lemma~\ref{a:envelope}. Apply the
maximum principle on this bounded component.
After restoring the correction, $e^\Phi G_i$
has a common bound. At the target
$\Re\Phi\ge c_3 d_{\rm wt} V_p(u_*)$ by \eqref{a:psi}
and $\cos(\kappa_{\rm tube}\pi/2)>0$. This proves
\eqref{a:flankflat} also for large ratios.
\end{proof}

\source{Hilbert16/Expansion/Targets.lean, Hilbert16/Maximum/Hyperbolic.lean}

\subsection{Zero subtrees and the first nonzero leaf}

In the two inductions take either
Hypothesis~\ref{a:testdata} or~\ref{a:movedata}. Use reached prefixes and joined
pairs in the sense of Definition~\ref{a:pair}.
We start at the
empty prefix, with the holomorphic root and
its top profile. At the next step we need to
isolate one coefficient. The following lemma
makes explicit which information about its
siblings we need.

\begin{lemma}[Isolating a child]\label{a:pick}
Suppose we have reached a row $F_p$ and wish
to take the child at exponent $a$. Allow an
inserted zero child. For each earlier exponent
$b<a$ in the support suppose that on a sufficiently
thin whole flank of $p$
\begin{equation}\label{a:earlier}
           |F_{p-1,b}|\le C_b e^{-c_b V_p},
           \qquad c_b>0 .
\end{equation}
At $p=0$ it suffices that all earlier leaves
vanish. Then isolation \eqref{a:isol} holds
on every sufficiently thin fixed collar.
With common bounds there is a single
$\varepsilon_0>0$ for the family. Each
$0<\varepsilon<\varepsilon_0$ gives a
rate $c(\varepsilon)>0$ common to the
sufficiently late members.
\end{lemma}
\begin{proof}
Take any fixed cutoff $d>a$ and multiply
\eqref{a:transition} by $e^{a z_p^{[p]}}$.
For moving data $z_p^{[p]}=z_p$. The narrow
estimate supplies the transition on the chosen
collar by Lemma~\ref{a:activecompare}(2).
On a fixed collar of margin $\varepsilon$ we have
$\varepsilon V_p/2\le R_p^{[p]}\le3\varepsilon V_p$
eventually. Take the collar inside the flanks
in \eqref{a:earlier} and small enough that
$3(a-b)\varepsilon<c_b/2$ for every $b<a$.
The earlier terms are then bounded by
$C_b e^{-c_b V_p/2}$.

The children with $a<t\le d$ have growth
$\exp(o(R_p))$ on the fixed collar by
Lemma~\ref{a:jointbounds}(1), or are bounded leaves if
$p=0$. After multiplication their terms are
at most $\exp(-(t-a)R_p/2)$ eventually,
because $R_p^{[p]}/R_p\to1$. By the same
comparison the remainder is
$O(\exp(-(d-a)R_p/2))$. These bounds
give positive rates in $V_p$ for each
fixed $\varepsilon>0$. There are only finitely
many terms, so we may take the minimum
of the rates. We have used no transition
at a descendant of the selected child.
\end{proof}

To get \eqref{a:earlier} for the first sibling,
we can isolate it using an empty list of
predecessors. If its subtree is formally zero,
the next lemma applies to its join at a
strictly smaller depth. This is the downward
step in Figure~\ref{fig:doubleind}.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[font=\small,>=Stealth,
  stepbox/.style={draw=Jade,fill=Jade!5,rounded corners=2pt,align=center,
     text width=3.46cm,minimum height=12mm},
  next/.style={->,Jade,thick}]
 \node[stepbox] (prev) at (0,0) {Earlier children\\satisfy \eqref{a:earlier}};
 \node[stepbox] (cur) at (4.32,0) {Isolate $b$ on\\a thinner collar};
 \node[stepbox] (nxt) at (8.64,0) {Repeat for each\\remaining $b<a$};
 \node[stepbox,text width=10.5cm,minimum height=1.35cm] (endstep) at (4.32,2.04)
   {Now isolate $a$. For a zero subtree take $a>N$.
    On the ray the growth of the child gives
    $G_p=O(e^{-NZ_p})$. This closes the induction on depth.};
 \draw[next] (nxt.north)--(nxt.north |- endstep.south);
 \draw[next] (prev)--(cur);
 \node[stepbox] (join) at (4.32,-1.96)
   {Join to form $G_{p-1,b}$\\with common bounds};
 \node[stepbox] (bd) at (8.64,-1.96)
   {Cutoff zero on a flank\\gives \eqref{a:earlier} for $b$};
 \node[stepbox,draw=Ochre,fill=Ochre!8] (sm) at (4.32,-3.92)
   {Smaller depth\\gives all orders on\\each ray};
 \node[stepbox] (max) at (8.64,-3.92)
   {Maximum estimate\\independent of ray\\constants};
 \draw[next] (cur)--(join);
 \draw[next] (join)--(sm);
 \draw[next] (sm)--(max);
 \draw[next] (max)--(bd);
 \draw[next] (bd)--(nxt);
 \node[align=left,text width=3.25cm] at (0,-1.9)
   {For the first child\\the earlier list\\is empty.};
 \node[align=left,text width=3.25cm] at (0,-3.9)
   {At a zero leaf\\use its value\\directly.};
\end{tikzpicture}
\caption{Two inductions in the uniform deletion of an earlier
child $b$ whose formal subtree is zero. The green boxes
use a finite selection of common bounds. The ochre box
uses individual bounds for \emph{every} order. For smooth
families these are (F) and (I). For moving families use
Lemma~\ref{a:movinglimits}. In the proof of individual
flatness all the bounds can be individual.}
\label{fig:doubleind}
\end{figure}

\begin{lemma}[All orders along one ray]\label{a:flatind}
On one ray assume either \textup{(I)} of
Hypothesis~\ref{a:testdata} or the individual
clause of Hypothesis~\ref{a:movedata}. Let $G_p$
be \emph{any} joined function for a reached
prefix whose entire formal subtree is zero.
Then $G_p$ is flat on the ray.
\end{lemma}
\begin{proof}
We prove the assertion for all such prefixes and
all choices made in reaching them, by induction
on the remaining depth $p+1$. Fix the function
$G_p$ and a desired real order $N>0$. Choose
$a>N$ and insert a zero child at $a$ if that
exponent is absent.

\focus{Depth one.}
If $p=0$, all the leaves under $G_0$ are
identically zero. Apply Lemma~\ref{a:pick}
at $a$ and then the terminal case of
Lemma~\ref{a:submean}. On the real ray
$e^{a Z_0}G_0$ is bounded. This proves the
desired estimate.

\focus{Greater depth.}
Suppose $p>0$. List the finitely many labels
$b<a$ of the parent in increasing order.
We prove \eqref{a:earlier} for each in turn.
For the first, Lemma~\ref{a:pick} requires
no earlier bound. At a general step all
bounds for labels smaller than $b$ have
already been proved. Isolate $b$ and use
\eqref{a:glue} to form $G_{p-1,b}$ on
the slower zone. Its subtree is formally
zero and has depth $p$. The induction
hypothesis gives \emph{all} orders on
the ray for this particular function.

Apply Proposition~\ref{a:flankthm} to
$G_{p-1,b}$. It gives a positive rate in
$V_p$ on a whole flank of $p$. If the
joining collar for $b$ had margin
$\varepsilon_b$, then on a flank of margin
at most $\varepsilon_b/2$ the cutoff is zero.
There $G_{p-1,b}=F_{p-1,b}$. This proves
\eqref{a:earlier} for $b$, completing the
step through the siblings.

Now Lemma~\ref{a:pick} isolates $a$. On
the real ray the join satisfies
$G_{p-1,a}=e^{aZ_p}G_p$. Its growth bound
from Lemma~\ref{a:submean} alone yields
\[
        |G_p|\le \exp\big(-aZ_p+C(1+Z_{p-1})\big)
                 =O(e^{-NZ_p}),
\]
because $Z_{p-1}=o(Z_p)$.

\focus{Why we can vary $N$.}
All steps for this $N$ use restrictions of
the given $G_p$. On any fixed joining collar
of $p$, this function eventually agrees with
$F_p$ by nesting. Moving the starting time
to the right preserves that agreement. A new
choice of $N$ may change the list of children
and all collars below $G_p$, but it leaves
$G_p$ itself unchanged. At every step using
all orders the depth has strictly decreased.
Thus the conclusion holds for the same
$G_p$ to every order, with no assertion of
a common starting time for those orders.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{a:uniqueness}]
\leavevmode\phantomsection\label{pr:a:uniqueness}%
The root is flat on each test with the individual
estimates. At its level there are no defects.
Lemma~\ref{a:direct} at any sufficiently late real
target allows $L_{\rm cost}\to\infty$, giving zero at that
target. The identity theorem extends vanishing
through the connected domain of holomorphy. Given
$B>0$, use \textup{(F)} solely for the top
regularity and geometry on $u\ge-B$. For
every sufficiently large index the open
top zone there is connected by
Proposition~\ref{a:nesting}. It contains
the real tail where its root vanishes.
The identity theorem on this zone and
continuity on its boundary give vanishing
back to $u=-B$.
\end{proof}

The last proof may use different starting times
for arbitrarily many orders. To recover a nonzero
term at the anchor we need a bound on the original
family extending back to $u=0$. We now separate
the use of all orders on a single ray from every
bound whose constants must be uniform.

\begin{notation}[Advance in time along a prefix]\label{a:jointime}
For each selected level $p$ of a finite prefix
let $S_p$ be the support of the row reached
there and $a_p$ the label to be selected.
Put $m_p=|\{b\in S_p:b<a_p\}|$ and
\begin{equation}\label{a:leftroom}
  S_{\rm join}=\sum_{\substack{p>0\\\text{selected}}}
          (9m_p+5)
       +\begin{cases}4&\text{if a leaf is selected},\\
                      0&\text{otherwise}.\end{cases}
\end{equation}
This is our accounting of the advances
of the left endpoint in real time for
the proof in this section. It depends only on
the prefix and the supports of the rows
along it.
\end{notation}

\begin{localtable}
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}Xrl@{}}
\toprule
Estimate & Time advance & Result\\
\midrule
Bound at a specified target & $2$ & Lemma~\ref{a:direct}\\
Bound on the faster flank, including the target step
   & $4$ & Proposition~\ref{a:flankthm}\\
Bound inside a core & $4$ & Lemma~\ref{a:inner}\\
Join at $p>0$, including the small disc around the ray
   & $4+1=5$ & Lemma~\ref{a:joinbounds}\\
One earlier sibling at $p>0$ & $5+4=9$ & Proposition~\ref{a:erase}\\
All earlier siblings and the selected child at $p>0$
   & $9m_p+5$ & Proposition~\ref{a:erase}\\
Normalize at the selected leaf & $4$ & Lemma~\ref{a:submean}\\
Follow a full prefix and recover its common leaf
   & at most $S_{\rm join}+4$ & Lemma~\ref{a:prefixlimit}\\
Convergence of central rows from adjacent gaps
   & $5(q-1)+4$ & Proposition~\ref{a:center}\\
One delay stage of a moving family & $10$ & Definition~\ref{a:moving}\\
\bottomrule
\end{tabularx}
\caption{An advance of $t$ gives a conclusion from $u_{\rm L}+t$
when the hypotheses hold from $u_{\rm L}$. The rows give
upper bounds on the total advances, followed
by the duration of one stage.}
\label{tab:jointimes}
\end{localtable}

\begin{notation}[Delay for a finite prefix]\label{a:prefdelay}
In the notation above put
\[
 I(S_p,a_p)=\{a_p\}\cup\{t\in S_p:t\le a_p+1\},
 \qquad
 k_{\rm pref}=\sum_{p\ {\rm selected}}
                     \big(3|I(S_p,a_p)|+3\big).
\]
In \cite{LeanH} the full prefix of zeros is
assigned this many stages for discarding
children with negative labels before
selecting the zero child at each level.
The count at a level includes all support
members through $a_p+1$ and the selected
label itself, even when it has to be
inserted. For a general prefix we use
the same allowance at every step. The
leading-term induction in \cite{LeanH}
counts $3|I(S_p,a_p)|+1$ at each step.
Our larger allowance covers the real-time
bounds in Table~\ref{tab:jointimes}.
For the joins we need
only $10k_{\rm pref}\ge S_{\rm join}$.
Indeed $|I(S_p,a_p)|\ge m_p+1$ at each step.
\end{notation}

For the prefix $(2,0)$ in
Example~\ref{a:defectexample}, the supports
along the prefix are $\{0,2\}$ and $\{0\}$.
There is one earlier sibling at level one.
Thus $S_{\rm join}=9+5+4=18$. The same
supports give $k_{\rm pref}=(3\cdot2+3)
+(3\cdot1+3)=15$ stages, or $150$ time
units. This illustrates how much larger
the delay allowance can be than the advance
used for the joins.

\begin{proposition}[Discarding earlier formal zeros]\label{a:erase}
Assume Hypothesis~\ref{a:testdata} or
\ref{a:movedata}, including the individual
estimates in either case. Let a finite prefix
have the property that at each step the subtree
of every earlier sibling is formally zero.
\begin{enumerate}
\item Each selected label is isolated in the sense
of \eqref{a:isol} on every sufficiently thin
fixed collar of its level. The successive
joins at positive levels satisfy Definition~\ref{a:pair}.
If the prefix $a$ reaches a leaf, write
$P=e^{a_0\widetilde z_0}G_0$.
For each sufficiently small fixed $\varepsilon>0$,
$P$ is uniformly bounded in $\mathcal C_0(\varepsilon)$.
On the two halves of the terminal collar of margin
$\varepsilon$,
\begin{equation}\label{a:lastcollar}
          P=F_a^\pm(y^\pm(s))+O(e^{-cV_0}),\qquad c>0 ,
\end{equation}
where $y^\pm(s)$ is the leaf argument on that side.
\item At a step of level $p>0$, each earlier
child satisfies \eqref{a:earlier} on a thin
whole flank, with the same $c_b>0$ on every
thinner flank. For every fixed real $d$,
on a sufficiently thin whole flank we have
\begin{equation}\label{a:erasedterm}
        \big|e^{-b z_p^{[p]}} F_{p-1,b}\big|
                   =O(e^{-dR_p})
               \qquad\text{for every earlier label }b .
\end{equation}
At $p=0$ each earlier term is zero on both sides.
In any whole-flank transition to cutoff $d$,
omitting all earlier terms therefore leaves
an error $O(e^{-dR_p})$ on a thinner flank.
\end{enumerate}
On smooth sequence tests these estimates
hold in \textup{(F)} for a family and
eventually on each individual test.
On a moving family they hold with common
bounds for $u\ge d_\nu+10k+S_{\rm join}$,
with $S_{\rm join}$ from \eqref{a:leftroom}.
\end{proposition}
\begin{proof}
We verify the advances in \eqref{a:leftroom}
one sibling and one selected child at a time.
The total $S_{\rm join}$ has already been
fixed by the prefix, before any estimates
of the functions or choices of collars.
In \textup{(F)} start at
$u_{\rm start}=-B-S_{\rm join}$ to obtain
a conclusion on $u\ge-B$. Take indices
at least $n_0$ from \textup{(I)}. For
moving data start at $u_{\rm start}=d_\nu+10k$
on the eventual set where the individual
clause holds. Make every request for
common bounds from this original left end.

\focus{One earlier sibling.}
Suppose we have reached level $p>0$ with
common growth and defect bounds beyond
time $u_{\rm L}$, initially $u_{\rm L}=u_{\rm start}$.
Process the earlier siblings in increasing
order. For the next one, $b$, choose a
cutoff $d>b$. Ask for the bounds for the
parent, its transition to $d$, the profiles
and the finitely many child rows occurring
there. Choose a common collar within their
margins and the flanks already obtained.
Make its margin small enough for the
inequalities of Lemma~\ref{a:pick}, using
the positive rates obtained at earlier
steps. For this fixed margin obtain the
common transition estimate and, if needed,
the profile-gap estimate. Lemma~\ref{a:pick} gives a
common isolation rate. Lemma~\ref{a:joinbounds}
then gives the join $G_{p-1,b}$ and its
profile with common bounds beyond
$u_{\rm L}+5$.

Fix any member in the current eventual
set. The join just made on this member
is flat by Lemma~\ref{a:flatind}. For an
arbitrary order that lemma uses \textup{(I)}
or the individual clause of
Hypothesis~\ref{a:movedata}. It restricts
the same join to a later tail, keeping
the original cutoff and the functions
in it unchanged. For item 2 of
Definition~\ref{a:pair}, on this
individual ray the faster sector
eventually misses any prescribed
slower flank, by nesting. Thus the
join agrees with its child where
each subsequent estimate needs it.
We use only the existence
of this flatness. Lemma~\ref{a:double} removes
the individual bound on the ray from the
quantitative estimate in Lemma~\ref{a:direct}.
Thus the constants available from $u_{\rm L}+5$,
together with the common geometry, suffice
in Proposition~\ref{a:flankthm}. It gives
\eqref{a:earlier} beyond $u_{\rm L}+9$ where
the cutoff of this join is zero. For example,
take a flank whose margin is half that
of this joining collar. The join stays fixed
and the bound persists up to the side as
we choose still thinner collars for later
siblings. Replace $u_{\rm L}$ by $u_{\rm L}+9$.

\focus{The selected child.}
After the $m_p$ earlier siblings, use
Lemma~\ref{a:pick} once more at the
selected exponent. By Lemma~\ref{a:joinbounds}
we advance by $5$ to reach the selected
row. At $p=0$ the earlier leaves vanish
on $J$. Lemma~\ref{a:pick} then gives
isolation there as well. On the terminal
collar the joined pair equals the actual
row and its profile by
Definition~\ref{a:pair}(2), which gives
\eqref{a:lastcollar}. Lemma~\ref{a:submean}
bounds $P$ on the core after an advance
of four units. This proves \eqref{a:leftroom}.

Only finitely many shifts, widths, orders
and common rates have been used in this
quantitative part of the proof. In \textup{(F)}
take the largest of the finitely many
index thresholds. On a moving family
the offsets from $d_\nu+10k$ are fixed
and the starting logarithms and gaps
already tend to infinity. Intersect the
finitely many eventual sets on which
the common bounds are valid. Thus the
varying left endpoint causes no additional
delay. On a single test we start far
enough to the right for each new estimate,
restricting the earlier joins as needed.

\focus{Deleting a term.}
For an earlier sibling at $p>0$ use
$R_p^{[p]}\le2R_p$ and the whole-flank
bound $R_p\le3\varepsilon V_p$. This gives
\[
 e^{dR_p}\big|e^{-b z_p^{[p]}} F_{p-1,b}\big|
 \le C_b\exp\big((3\varepsilon(|d|+2|b|)-c_b)V_p\big).
\]
Keep the proved rates $c_b$. Choose
$\varepsilon$ so small that the coefficient
of $V_p$ is at most $-c_b/2$ for each
of the finitely many earlier labels.
This proves \eqref{a:erasedterm} for
each earlier label and hence the same
estimate for their finite sum. At $p=0$
these terms are already zero.
\end{proof}

\source{Hilbert16/Expansion/Tree.lean, Quasianalytic.lean}
\source{Hilbert16/Flags/ClearedPrefix.lean, RegularNull.lean}

\begin{example}[Nonzero rows below a zero root]\label{a:twoscale}
Take two free nodes, $l_0=\alpha e^s$,
$l_1=2l_0$, hence $z_1=z_0^2$, with
$\alpha\to+\infty$ in a family or one
$\alpha>0$ fixed on a ray. This is
Construction~\ref{a:freecurve} at the
anchors $(e^\alpha,e^{2\alpha})$.
There are no dependent rows. Fix $A\ge1$,
$2<K<4$ and constant ordinary profiles
with values in a compact subset of a
leaf polydisc. On the two components of
the active part of level zero define
\[
 B(s)=
    \begin{cases}
       e^{i z_0(s)^2}, & h>0,\\
       e^{-i z_0(s)^2},& h<0 .
    \end{cases}
\]
The real ray is excluded from this
active part for every fixed active
margin eventually. Moreover $\Im z_0$
has the sign of $h$ there. Thus $B$ is
given by a single function of $z_0$
on two disjoint half-planes, holomorphic
near every point used, including the
boundary points. Let a holomorphic
root $F$, with the top growth and boundary
bounds in Hypothesis~\ref{a:testdata}, have a
two-term expansion with children $B$ and
$B^2$ at exponents $0$ and $1$. Thus
for every $d>1$ on sufficiently thin fixed
collars of level one assume, in both
eventual senses,
\[
         F=B+e^{-z_1}B^2+O(e^{-dR_1}).
\]
What does this tell us about $F$ on the ray?

On the active part of level zero both
children have zero defect, and
\[
       \log |B|=-U_0^2\sin(2|\theta_0|)
                  =-2U_0 R_0\sin|\theta_0|\le0 .
\]
On the whole outer flank of zero we have
$\sin|\theta_0|\to1$. Thus $B$ and $B^2$
are $O(e^{-dR_0})$ there for every fixed
$d$. Give both children empty supports.
All leaves of the resulting tree are zero.
The displayed expansion at level one gives
the lower cutoffs as well, since $B$ is
bounded. Theorem~\ref{a:uniqueness}
now forces $F=0$ on the whole late top zone.
Yet $B$ and $B^2$ are nowhere zero on their
domains.

We can see the two induction steps here.
Join the first child to $F$ near the ray.
The empty support gives all orders on the
ray for that join by Lemma~\ref{a:flatind}
at depth one. Proposition~\ref{a:flankthm}
gives a uniform bound $Ce^{-cV_1}$ for
$B$ on a thin flank of level one. We can
therefore isolate $B^2$ by multiplying
by $e^{z_1}$ on a still thinner collar.
After treating that child we can isolate
an inserted zero child at any order $a>1$.
This gives all orders for the root on the
ray. With no root defect,
Lemma~\ref{a:direct} gives exact vanishing.

In this example we can also check directly
that the hypothesis is consistent. On the
entire faster flank $2|\theta_0|=|\theta_1|\to\pi/2$, so
$\log|B|=-(1+o(1))U_1$ while $R_1=o(U_1)$.
Thus $F\equiv0$ has the indicated expansion
there to every order. All these comparisons
follow from the single real limit
$v_0=\alpha e^u\to\infty$, which holds
both on each ray and uniformly on $u\ge-B_0$
for fixed $B_0$ as $\alpha\to\infty$.
If for a constant
ordinary trial $y$ we include a third
child $y^2$ at exponent $2$
with the same all-orders remainder, apply
the argument to $F-e^{-2z_1}y^2$.
The only possible top function is $e^{-2z_1}y^2$.
\end{example}

\begin{example}[Unbounded speed ratio and a nonzero defect]\label{a:defectexample}
Keep $l_0=\alpha e^s$ with the two limits of
Example~\ref{a:twoscale}, but make node one
dependent. Take $l_1=z_0$, so $z_1=e^{z_0}$.
On the ray
\[
       v_1=Z_0,\qquad w_1=Z_0 w_0,\qquad
       r=\frac{w_1-w_0}{w_0}=Z_0-1\longrightarrow\infty .
\]
With constant $y$ on a compact ordinary disc
consider the holomorphic root $F=e^{-2z_1}y^2$.
Give it children $B=e^{-|z_1|}$ and $y^2$
at exponents zero and two. Give $B$ empty
support and $y^2$ the constant expansion
at exponent zero.

We check how a nonzero defect is compatible
with expansion to every order. On the entire
slower zone,
\[
       U_1=e^{R_0},\qquad
       B=e^{-U_1},\qquad
       \bar\partial B=-\tfrac12 U_1 B\,\overline{z_0'} .
\]
Here $\log|z_0'|=\log v_0+\log U_0=O(v_0)$,
while $R_0\ge e^{v_0/2}$. Hence
$|\bar\partial B|\le e^{-U_1/2}$ eventually.
This is damping by the jet weight $U_1$
at level zero. Also $|B|\le e^{-dR_0}$
eventually for every fixed $d$. Both
statements use $U_1=e^{R_0}$ even where
$z_1$ has gone far outside its first sector.

On the whole faster flank $R_1=U_1\gamma_1$
with $\gamma_1=O(1/w_1)\to0$. Thus for every
fixed $d>0$,
\[
            F=B+e^{-2z_1}y^2+O(e^{-dR_1}).
\]
For cutoffs below two, omitting the second
term gives the required error since $y$
is bounded. Below zero the bounded root
itself has the required order. The root
has zero defect on its zone, and we use
the same constant profile throughout.
All estimates hold on every sufficiently
late ray and uniformly in the family on
$u\ge-B_0$ for fixed $B_0$. The first
formally nonzero exponent is $(2,0)$.

Here one can read off the earlier child's
smallness from its formula. Suppose we
only had the conclusion \eqref{a:centralflat}
about its join, with $0<c_2<1$. The
logarithmic decay it guarantees is
$e^{c_2 v_1}$, whereas isolation of label
two on a fixed collar requires decay
comparable to $V_1=e^{v_1}/w_1$.
Their ratio $w_1 e^{-(1-c_2)v_1}$
tends to zero. This is exactly the loss
repaired by the wider tube in
Proposition~\ref{a:flankthm}.
\end{example}

\subsection{Agreement of the two sides}

\begin{proof}[Proof of Theorem~\ref{a:recovery}]
\leavevmode\phantomsection\label{pr:a:recovery}%
Follow the exponent $a$. Every earlier child
along this path has zero formal subtree by
lexicographic minimality.
Proposition~\ref{a:erase}(1) gives
\eqref{a:lastcollar} for $P=e^{a_0\widetilde z_0}G_0$
and bounds $P$ uniformly on the core.
Its defect is uniformly small by the joining estimates.

First take any one of the real constant inputs
$y$ in the hypothesis. In the core of node zero
integrate $P\,ds$ around the boundary between
vertical lines $u=t$ and $u=t+1$ for large $t$.
Take the two lateral arcs at $w_0\gamma_0
=\varepsilon$. Their heights are
\[
           \pm\arcsin\!\left(
              \frac{\arccos(\varepsilon/v_0)}{v_0}\right),
           \qquad v_0=\alpha e^u ,
\]
so the heights and their derivatives are
$O(1/v_0)$ and the arc lengths tend to one.
The vertical segments have lengths tending to zero. By
Green's formula the integral is $2i$ times
the area integral of $\bar\partial P$, tending
to zero with the area. With positive orientation
the lower arc contributes $F_a^-(y)+o(1)$
and the upper arc $-F_a^+(y)+o(1)$ by
\eqref{a:lastcollar}. Hence the values agree.
The identity theorem applied successively
in the ordinary variables gives
equality on the connected polydisc $J$.

The remaining assertion follows from
Lemma~\ref{a:prefixlimit} below, since all
earlier siblings on the path to $a$ have
formally zero subtrees and we have just
proved equality of the two leaves.
\end{proof}

\begin{lemma}[Limit after normalization]\label{a:prefixlimit}
Under either hypothesis of
Proposition~\ref{a:erase}, let $a$ be a
full prefix to which the proposition applies.
Assume its two leaves agree on $J$ with
common value $f$, and both use one
holomorphic trial $y(s)$ on the slowest
zone with values in a fixed compact subset
of $J$. On every fixed top core, for all
integers $N\ge0$,
\[
 z_0^N\left(\exp\Big(\sum_{j=0}^{q-1} a_j z_j^{[q-1]}\Big)
               F-f(y(s))\right)\longrightarrow0.
\]
For a smooth sequence test use the limits in
Theorem~\ref{a:recovery}. For moving data
an advance of at most $S_{\rm join}+4$
from $d_\nu+10k$ suffices, independently
of $N$.
\end{lemma}
\begin{proof}
Use Proposition~\ref{a:erase} along $a$
and denote the terminal normalization by
$P$. On each lateral edge of the chosen
core at level zero, \eqref{a:isol} gives
$P-f(y(s))=O(e^{-cV_0})$. The same
bounded holomorphic function $f(y(s))$
is defined on the entire core. Apply the
constant-bound assertion of
Lemma~\ref{a:inner} to
\[
             z_0^{N+1}\big(P-f(y(s))\big),\qquad N\ge0 .
\]
Here $z_0$ is free and holomorphic. For fixed $N$
the logarithm of the cost of the multiplier is
$(N+1)\log U_0=o(R_0)$. The edge estimate
just obtained absorbs this factor. Growth and damping
retain the required bounds in the interior.
The displayed product is therefore bounded
on the core. Dividing by $z_0$ proves the
limit with power $N$. To identify $P$ on a specified core
$\sigma_{q-1}\ge\rho>0$, take
$2\varepsilon<\rho$ in the first join.
Its cutoff is identically one there.
Every later cutoff is also one, by
nesting of faster sectors in every
fixed slower core. For $q=1$ take
the terminal collar with $\varepsilon<\rho$.
All the profiles on the specified core
equal the top profile and
\[
             P=\exp\Big(\sum_j a_j z_j^{[q-1]}\Big)F .
\]
This also gives the real formula since
$z_j^{[q-1]}=Z_j$ on the ray.

The advance $S_{\rm join}$ already allows
four units for bounding the terminal
normalization. Starting again there, we allow
four more for Lemma~\ref{a:inner} with the
power $N+1$. This upper bound on the
advance is independent of $N$. In \textup{(F)}
start at $-B-S_{\rm join}-4$.
For moving tests start at $d_\nu+10k$.
In each case the bound after division
by $z_0$ tends uniformly to zero because
$U_0\to\infty$. The argument uses only
the supremum of the selected leaf on the
compact ordinary range and the estimates
for the finitely many rows in these joins.
\end{proof}

\subsection{A finite criterion for convergence of the central rows}

Suppose we already know the function $g(y)$
expected as the limit. At each level subtract
$g(y(s))$ from the actual central row and call
the difference $\Delta_i$. We wish to prove that
each $\Delta_i$ is small throughout its active
part. Here the only comparisons needed are
between neighbours, at one positive precision
per level. This fact lets us estimate derivatives
of a central row before constructing any
expansions for those derivatives.

\begin{proposition}[Concentration on active parts]\label{a:center}
Use the geometry, domains and level profiles
in items 1--3 of Hypothesis~\ref{a:testdata}
or~\ref{a:movedata}. Take just one
function $\Delta_i$ per level, satisfying on
its active part the regularity, growth and
defect bounds of items 2 and 4 of the chosen
hypothesis, including holomorphy of the top
function.
Put $\Delta_{-1}=0$.
Assume at each level on a sufficiently thin
whole flank
\begin{equation}\label{a:centergap}
            \Delta_i-\Delta_{i-1}=O(e^{-d_i R_i}),\qquad d_i>0.
\end{equation}
Then on the active part of every level, for fixed $N\ge0$,
\[
                         U_0^N \Delta_i\longrightarrow0,
\]
for every sufficiently small fixed active
margin, with the range chosen before $N$.
The outer sides remain included. We need
the profile gaps only on the fixed collars
used below. On smooth sequence tests the conclusion
holds in \textup{(F)} or \textup{(I)}
whenever the corresponding finite bounds
above hold. For moving tests the common
bounds alone suffice. Starting from stage
$k$ the conclusion holds at real times
$u\ge d_\nu+10k+5(q-1)+4$.
\end{proposition}
\begin{proof}
Join with all exponents zero, using
\eqref{a:centergap} in place of isolation, choosing
each collar inside the given flank and the
available overlap. For either kind of family, the
$q-1$ applications of Lemma~\ref{a:joinbounds}
at positive levels advance the left end by
$5(q-1)$ units. Fix all the collars before
choosing $N$. At level zero we can work
with $G_0$ directly. On the lateral edges
of its core,
$z_0^{N+1}G_0=z_0^{N+1}\Delta_0$ is bounded by
\eqref{a:centergap} at $i=0$. As in the
last step of recovery, Lemma~\ref{a:inner}
bounds the product throughout the core
after just four more units. This gives
$5(q-1)+4$ in total.
Thus $G_0=o(U_0^{-N})$ there.
Outside this core it is $\Delta_0$,
which has the same estimate by
\eqref{a:centergap}. Thus $G_0$ is small
on the whole zone.

Inside the inner edge of the joining collar
of level $i>0$ we have $G_i=G_{i-1}$.
On the rest of its zone, $G_i=\Delta_i$ by
nesting. There \eqref{a:glue} and
\eqref{a:centergap} give
$G_i-G_{i-1}=O(e^{-d_i R_i})$.
These two cases give the same bound
$o(U_0^{-N})$ for $G_i$, since $\log U_0=o(R_i)$.
This proves the bound by increasing
induction on $i$. For $i<q-1$, outside the outer
edge of the collar of $i+1$ the joined function
$G_i$ equals $\Delta_i$. If the collar margin
at $i+1$ is $\varepsilon$, take the active
margin at most $2\varepsilon$.
The only remaining active points lie on the
collar, where $G_{i+1}=\Delta_{i+1}$ by nesting
and \eqref{a:glue} gives
$G_i-\Delta_i=\chi(\Delta_{i+1}-\Delta_i)=O(e^{-d_{i+1}R_{i+1}})$.
For the fastest level $G_{q-1}=\Delta_{q-1}$ everywhere.
This proves the assertion for the actual rows.
\end{proof}

The following supplementary corollary
estimates every central row on smooth
sequence tests of an endpoint map. The
proof of Theorem~A uses the moving
counterpart in Proposition~\ref{a:exactrecover}(4)
and does not require this corollary.

\begin{corollary}[Limit of each central row]\label{a:cleanrecover}
On smooth sequence tests of a clean tree, choose
at each central row a cutoff $d_i>0$ smaller
than every positive exponent of that row.
Fix $A$ such that Hypothesis~\ref{a:testdata}
holds and the whole-flank transitions of
Definition~\ref{a:development} hold at
these cutoffs.
Suppose both central leaves are evaluated
at a single trial $y(s)$ on the slowest
zone with values in a common compact
subset of $J$. Denote their common
function by $g$ and let $F_i$ be the
actual central row at level $i$.
For every sufficiently small fixed active
margin and every integer $N\ge0$,
\[
                 U_0^N (F_i-g(y(s)))\longrightarrow0
\]
throughout that active part, including its
outer sides. Use \textup{(I)} for a single
test and also \textup{(F)} for a family.
If the hypotheses hold for every sufficiently
large $A$, the conclusion holds for each such $A$.
The threshold for $A$ and the range of active
margins at each $A$ may be chosen before $N$.
\end{corollary}
\begin{proof}
Left finiteness of each support gives the cutoffs.
The sum at $d_i$ equals the child at exponent
zero. If zero is absent, both the sum and that
child are zero by Definition~\ref{a:tree}. Subtract
$g(y(s))$ from each central row. This
bounded holomorphic function is the same
at each level, so the adjacent differences
and the defects are unchanged. At level zero
the child itself is $g(y(s))$. The finitely
many whole-flank estimates give
\eqref{a:centergap} at every level.
Now apply Proposition~\ref{a:center}.
\end{proof}

For a signed tree assume the two central
leaves agree and every negative label at
each central row leads to a formally zero
subtree. Keep all the test and trial
hypotheses of the corollary, with
the same choice of positive cutoffs. Proposition~\ref{a:erase}
applied to the prefix of zeros bounds
the sum of the negative terms by the
remainder at that cutoff on a thinner
whole flank. The adjacent differences
then satisfy \eqref{a:centergap}, giving
the same conclusion by
Proposition~\ref{a:center}.

\source{Hilbert16/Expansion/Normalization.lean}
\source{Hilbert16/Flags/NearInterior.lean, Traversal.lean, TraversalCenter.lean}

\subsection{Reading the result at a zero of the coefficient}

Use $X\gg Y\gg1$ again and consider a full tree beginning
with the following two rows at the join for $X$,
\[
       A(Y,y)+e^{-2X}B(Y,y)+\cdots .
\]
Suppose every formal coefficient of $A$ vanishes.
In $B$ suppose both sides vanish at exponents smaller
than $-3$, and at least one has term $e^{3Y}y^2$ at
exponent $-3$. The dots stand for children of exponent
greater than $2$ and the stipulated remainders. Assume
the estimates of this section, with both signs available.
Then $(2,-3)$ is the first exponent of the full tree.
For each fixed integer $N\ge0$ the original function
on the real ray satisfies
\[
                   e^{2X-3Y}F=y^2+o(Y^{-N}).
\]

There are three separate conclusions in this calculation.
First, the loss from multiplying $A$ by $e^{2X}$ at the
join can be absorbed by its uniform flank estimate.
Second, both sides give the same $y^2$. Third, if the
selected $y$ tends to zero, recovery still gives a limit
for the normalized function. It gives no relative error
bound after division by $y^2$ near zero.

For example the exact real function
$e^{-2X+3Y}(y^2-e^{-Y})$ has all these leading data and
vanishes at $y=e^{-Y/2}$. To understand zeros there, one
uses the derivative centre and the width $e^{-Y/2}$.
This is the point at which the analytic conclusion of
this section meets the real induction of
Section~\ref{j:elim}.

\subsection{Recovery on the full family of holomorphic tests}

We now apply the two inductions to a development
on a layout. The order of the quantifiers
matters even for the tree of $y^2-e^{-z_0}$.
If we ask for an error $o(|z_0|^{-m})$,
the delay must be independent of $m$
even when the ordinary range includes zero.
Table~\ref{tab:jointimes} gives the advances
in real time. Notation~\ref{a:prefdelay}
expresses an allowance for a given prefix
in ten-unit delay stages.

\begin{proposition}[Recovery with a common delay]\label{a:exactrecover}
Let $D$ be a development for $(L,h,J)$
with moving delay $k$ and threshold $A_0$.
Write $D_{\rm root}$ for its root function.
If $D$ is clean, write $D_{\rm centre}$
for its common central leaf function.
In parts 1--3 take every $A\ge A_0$,
every moving family $T$ at that $A$
and every band input in $J$.
\begin{enumerate}
\item If all leaf functions vanish on
$J$, the root vanishes eventually in
$\mathcal B_T(k,\Omega_{q-1})$.

\item Fix a prefix such that at each
step every earlier sibling has a formally
zero subtree on $J$. For a step at level
$p$ and any such earlier label $b$,
the term $e^{-b z_p}F_b$ has every
real order in the narrow and flank
filters at $(p,k+k_{\rm pref})$.
It also has every order on the
side filter $\mathcal S_{L,p}(h,\mathcal K)$
for every compact $\mathcal K\subseteq J$.

\item Suppose the prefix of part 2 is
a full exponent $a$ and its two leaves
agree on $J$ with common value $g$.
For each integer $m\ge0$ and each fixed
$\rho>0$,
\[
      z_0^m\big(e^{\sum_i a_i z_i}
         D_{\rm root}(z,o_\nu(s))-g(o_\nu(s))\big)
                   \longrightarrow0
\]
in $\mathcal B_T(k+k_{\rm pref}+1,\mathcal C_{q-1}(\rho))$.
In particular, suppose $D$ is clean
and $J$ is a neighbourhood of $y_*$.
Then $D_{\rm root}\to D_{\rm centre}(y_*)$
in $\mathcal I_L(h,y_*)$. Also, the set
of points where $D_{\rm root}$ is
holomorphic in all its independent
variables belongs to $\mathcal I_L(h,y_*)$.

\item Suppose $D$ is clean and fix a
compact $\mathcal K\subseteq J$. There exist
$k_{\mathcal K}\ge k$ and $A_{\mathcal K}\ge A_0$. For
every $A\ge A_{\mathcal K}$, moving family at $A$
and band input in $\mathcal K$, there is
$\delta_0>0$ such that for every
$0<\delta<\delta_0$, integer $m\ge0$
and central row $F_i$,
\[
     U_0^m\big(F_i(\Xi_T(\nu,s))
             -D_{\rm centre}(o_\nu(s))\big)\longrightarrow0
\]
on the active points of margin $\delta$
at stage $k_{\mathcal K}$. At the fastest level
this is the whole zone. For each $m$
the corresponding limit also holds
on $\mathcal S_{L,i}(h,\mathcal K)$.
\end{enumerate}
\end{proposition}

\begin{proof}
Lemma~\ref{a:movinglimits} gives the two
kinds of estimate required by
Hypothesis~\ref{a:movedata}. The
individual estimates are used only
for subtrees whose formal coefficients
vanish. Common bounds begin at
$u_{\rm L}=d_\nu+10k$.

\focus{A zero tree.}
Fix a member with the individual
estimates. Lemma~\ref{a:flatind} gives
flatness of the root along the ray.
The root has zero defect. Hence we
can let $L_{\rm cost}\to\infty$ in
Lemma~\ref{a:direct} to get exact
vanishing on a tail of that ray.
On a common eventual set of members
the root is holomorphic on the
connected top zone past $u_{\rm L}$,
including at the boundary points.
The identity theorem and continuity
give part 1 at the original stage $k$.

\focus{Earlier terms.}
For part 2 apply
Proposition~\ref{a:erase}(2) at the
specified prefix. Given any real $d$,
use order $d+1$ in \eqref{a:erasedterm}.
Each earlier term is then
$O(e^{-(d+1)R_p})$ on a thin whole
flank at stage $k+k_{\rm pref}$.
Since $R_p\to\infty$, the term there
is eventually bounded by $e^{-dR_p}$
with prefactor one. Every sufficiently
thin fixed collar is eventually in
this flank, which gives the narrow
bound. The prefactor, delay and
threshold $A_0$ are independent
of the family. Hence the set of
input points satisfying the same
bound belongs to each specified
side filter by Definition~\ref{a:interior}.

\focus{One common leaf.}
For part 3 take $y(s)=o_\nu(s)$ in
Lemma~\ref{a:prefixlimit}. The band
condition supplies a compact ordinary
range and holomorphy on the slowest
zone. The extra stage covers the final
four-unit advance for every $m$.
In a clean tree take the exponent
zero. The ordinary projection tends
to $y_*$ in the interior filter and
$D_{\rm centre}$ is continuous there.
These facts, together with the limit
at $\rho=1$, give the claimed value.
For holomorphy use the last clause
of Definition~\ref{a:develops} on
the full independent input space.

\focus{Every central row.}
For part 4 choose a positive cutoff
strictly below the first positive
support member at each central row,
or any positive cutoff if there is
none. At level $i$ the sum through
this cutoff consists just of the child
at zero, taken to be zero if absent.
At level zero it is the common
central leaf. For the given $\mathcal K$, the
finitely many side estimates have
a common delay $k'\ge k$ and
threshold $A_{\mathcal K}\ge A_0$. Fix the
family and the input in $\mathcal K$ only
after choosing them.

Set
\[
   \Delta_i(\nu,s)=F_i(\Xi_T(\nu,s))
                     -D_{\rm centre}(o_\nu(s)).
\]
The subtracted term is bounded and
holomorphic in time at every tested
point. Thus $\Delta_i$ has the time
defect of its row.
The side estimates give
\eqref{a:centergap} on whole flanks
at stage $k'$. Apply
Proposition~\ref{a:center}. We may
take $k_{\mathcal K}=k'+q$ since
$5(q-1)+4\le10q$. The collars there
fix a range of active margins before
we choose $m$ or any tolerance in
the limit. By nesting, at each level
a sufficiently thin whole flank lies
in the active part. For every fixed
$m$ and tolerance the resulting
pointwise bound thus belongs to
the side filter, with the same $k_{\mathcal K}$
and $A_{\mathcal K}$.
\end{proof}

We record Proposition~\ref{a:exactrecover}(2)
for completeness. It gives the order of
each discarded term separately on the
three filters. For example, suppose
the labels preceding zero at a row of level
$p$ are $-1$ and $-3$, and all the
predecessor subtrees along the prefix
through zero vanish formally. Even if
the two actual children are nonzero,
$e^{z_p}F_{-1}+e^{3z_p}F_{-3}$ has
every order in the indicated filters.
Indeed for a requested order $d$, take
$d+1$ in part 2 for both terms and use
$2e^{-R_p}\le1$ eventually.

For a general signed tree, a complex background
may exclude some constant trials from the
admissible tests. This is why part 3 assumes
agreement of the two leaves. In
Theorem~\ref{a:recovery} the real constant
trials supplied the separate proof of
agreement by contour integration.

\source{Hilbert16/Flags/Discarded.lean, ActiveLimit.lean, NearInterior.lean}
\source{Hilbert16/Flags/LocalResolved.lean, WholeRecovery.lean}

\section{Keeping the estimates after solving an equation}\label{j:graphs}
An equation may involve derivatives of any of the
functions already restricted to an implicit graph.
We need the uniqueness and leading-term estimates
for each such derivative. There are two steps.

First keep the variables independent. We use Cauchy's
formula for derivatives and test all the nearby inputs
specified in Lemma~\ref{i:packet}. The first goal,
Theorem~\ref{a:affine}, gives the estimates before
any implicit solve. For each successive solution we
construct a smooth function of complex time and the
remaining inputs. This \emph{profile} locates the
regions in which we can estimate the solution at
each level. The second goal,
Theorem~\ref{a:protocol}, gives the algebra required
by real elimination on every resulting graph.

When differentiating an expansion, the preprint
\cite[\S4]{OpenAI} keeps the exponential factor
at the solution for the faster level, even when its
coefficient is expanded at the solution for the
slower level. Here we follow the rate maps, uniform
actions and successive solves of \cite{LeanH}.
We collect the estimates for endpoint maps in
Definition~\ref{a:jointaction}. By Lemma~\ref{a:certify},
only the moving tests in that criterion are needed
for Theorem~A. Its parallel smooth sequence tests
for endpoint maps are supplementary. The smooth
profiles for the implicit graphs are essential.
\subsection{The problem of successive implicit equations}\label{a:calculus}

The ability to solve a simple equation within a class of germs
is important in other quasianalytic finiteness problems as
well. See for example \cite{RSW,KRS}. Here a solved variable
can enter the logarithm of one of the scales of the expansion.
We will keep track of the equation and the scale together.

Our running example has free input $x\to+\infty$ and ordinary
inputs $r,t$ near zero. We want to solve
\begin{equation}\label{i:model}
      t-r=e^{-L},\qquad L=e^{x+t},
\end{equation}
and restrict the function $e^L(t-r)$ to the solution.
Its value there is exactly $1$. The problem is to obtain
this value from the tree for the old function, using a
procedure that also works for functions given by infinite
expansions. We start with all inputs independent.
At this stage the ordinary state is affine. A transition
compares a row and its children at the same ordinary input.

Table~\ref{tab:graphkey} distinguishes the independent
inputs from the successive scalar solutions.

\begin{table}[!ht]
\begin{symbols}{Independent inputs and the implicit equation}
$x_n,\ X_n(s)$ & Free anchor and its curve, with $s=u+ih$\\
$z_0,\ldots,z_{q-1}$ & Nodes from slowest to fastest, as in
Section~\ref{a:paths}\\
$A,K,\ A_j$ & Two side parameters and the coefficient
row in the logarithm of a dependent node\\
$Y^\circ,\ Y,\ y$ & Reference profile, actual geometric
ordinary input, and ordinary input of a function\\
$d=(d_j),\ \eta$ & Independent shifts of the node and
ordinary slots of a uniform action\\
$r,\ t$ & Retained ordinary parameters and the next scalar
unknown\\
$p,\ \rho,\ p_0$ & At a site $r=p+ih\rho$.
The real bases $p$ may converge to any point $p_0$ of a fixed box.\\
$r_*,\ r_{l,*}$ & Ordinary centre of the graph,
also written $r_{l,*}$ at stage $l$. This is $b$ in
Definition~\ref{e:graph}.\\
$\Phi,\ \phi,\ \chi$ & Scalar equation $\Phi=0$, limiting
equation $\phi=0$ and its solution $t=\chi(r)$\\
$Y_j,\ Y_{-1}$ & Ordinary state at level $j$ and its limiting
holomorphic function\\
$S,\ S_D,\ S_F$ & Real graph state, support of a row of
the equation, support of a row of another tree\\
$d_{\rm hi},\ \psi_j$ & Higher cutoff in a transition and
smooth cutoff function near a collar at level $j$\\
$w_j,\ \omega,\ \nu$ & Real logarithmic speed of node $j$,
auxiliary slot, direction of differentiation\\
$D_j,\ t_j$ & Central row of the scalar equation and its
solution at level $j$\\
$T_M,\ \Delta$ & Taylor polynomial of degree $M-1$ and
the exact difference $t_j-t_{j-1}$ at a join\\
Letters reused locally & $L=e^{x+t}$ in the running
example. $L$ also denotes a layout. A scalar $d$ is
a cutoff, while a tuple $d$ is a node displacement.\\
\end{symbols}
\caption{Notation for successive solves. In the first
part of the argument the ordinary variables are still
independent.}\label{tab:graphkey}
\end{table}

There are two useful distinctions. A monomial of negative
order need not be bounded. We use it as a \emph{factor},
and never feed it by itself to a holomorphic function
defined only in a small disc. Also, in a derivative of
a formula such as $F(e^{x+y},y)$ we distinguish the
partial derivatives of $F$ from differentiation along the
flag. The latter brings in the potentially very large
factor $e^{x+y}$. We shall prove closure under both kinds
of differentiation.

Figure~\ref{a:calculusscheme} distinguishes two uses of
tests. We define the initial algebra and prove its
calculus using holomorphic moving tests. These suffice
for the estimates at the independent inputs before the
first solve. For explicit passage formulas we also give
estimates on smooth sequence tests in
Section~\ref{a:passagechecklist}. These supplementary
estimates are optional for \hyperref[intro:main]{Theorem A}.
The subsequent induction on graphs does require its
own smooth profiles. We construct them from the
independent-input estimates at each solve.
Figure~\ref{i:dependencies} shows that induction.

The definitions of rate map, faithfulness, jet trace and
uniform action below are mathematical transcriptions of
the corresponding definitions in \cite{LeanH}. We give
the calculus with its domains and delays in one lemma.
The results on projection and differentiation of traces
are consequences of the trace rules in \cite{LeanH}.
Here we prove them directly and give a composition
rule with explicit domains of agreement. The source
algebra follows the generators used in \cite{LeanH}.
Theorem~\ref{a:affine} gives our joint formulation of
their regularity, differentiation and behaviour on
a receiving layout.
The formulation of the sufficient conditions in
Definition~\ref{a:jointaction} and of their verification
in Lemma~\ref{a:certify} is specific to this article.
The passage from moving tests to estimates at
independent inputs in Lemma~\ref{i:packet} is
also specific to this article. We construct
holomorphic trials through these inputs and
group them into moving families. A bound on a
family holds uniformly over the parameters of
its trials. This gives the estimates of
Theorem~\ref{a:affine} for any uniform action,
without imposing the supplementary conditions
on smooth sequence tests.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[
  box/.style={align=center,text width=3.9cm,inner sep=4pt,
    minimum height=1.25cm,rounded corners=2pt,font=\footnotesize,
    fill=Mist,draw=Jade,text=Ink},
  edge/.style={->,>=stealth,semithick,Stone}]
\node[box] (rate) at (0,5.85)
  {Rate map\\Definition~\ref{a:rate}};
\node[box] (joint) at (9.8,5.85)
  {Joint estimates\\Definition~\ref{a:jointaction}};
\node[box] (trace) at (0,3.9)
  {Jet traces\\Definitions~\ref{a:jettrace}, \ref{a:displaced}};
\node[box] (uniform) at (4.9,3.9)
  {Uniform action\\Definition~\ref{a:uniform}};
\node[box] (check) at (9.8,3.9)
  {Verification\\Lemma~\ref{a:certify}};
\node[box] (calc) at (0,1.95)
  {Calculus on trees\\Lemma~\ref{a:exactcalc}};
\node[box] (lemmas) at (4.9,1.95)
  {Calculus on traces\\Lemmas~\ref{a:tracegerm}--\ref{a:composeaction}};
\node[box] (element) at (9.8,1.95)
  {Elementary actions\\Corollary~\ref{a:elementaction}};
\node[box] (packet) at (0,0)
  {Trials through sites\\Lemmas~\ref{i:through}, \ref{i:packet}};
\node[box] (affine) at (4.9,0)
  {Affine graph\\Theorem~\ref{a:affine}};
\node[box] (sites) at (9.8,0)
  {Data at independent sites\\Corollary~\ref{i:affinesites}};
\draw[edge] (rate)--(trace);
\draw[edge] (trace)--(uniform);
\draw[edge] (joint)--(check);
\draw[edge] (check)--(uniform);
\draw[edge] (uniform)--(lemmas);
\draw[edge] (calc)--(lemmas);
\draw[edge] (lemmas)--(element);
\draw[edge] (lemmas)--(affine);
\draw[edge] (element.south west)--(affine.north east);
\draw[edge] (packet)--(affine);
\draw[edge] (affine)--(sites);
\end{tikzpicture}
\caption{Two ways of reading the uniform action condition.
On the left are the objects in the definition. From the
right comes a sufficient condition used for the passage
formulas. The bottom two rows apply to every uniform action.
In particular, the trials through independent sites give
the affine estimates without the supplementary estimates
on smooth sequence tests.}
\label{a:calculusscheme}
\end{figure}

\begin{symbols}{Reading a uniform action from left to right}
$L,\ H,\ \iota$ & Original and receiving layouts, increasing
map of their node indices. In Lemma~\ref{i:packet}
the layout is $H_{\rm lay}$ and $H_i$ bounds logarithmic growth.\\
$R,\ R_*a,\ R[\pi]$ & Rate map, extension of a vector by
zeros, projection of the node slots with ordinary map $\pi$\\
$\mathcal P_L(W)$ & Full input space $\mathbb C^q\times W$
on $L$\\
$X,\ W,\ V=X\times W$ & Ordinary spaces for the receiving
geometry, the function and both together\\
$Y,\ y,\ (Y,y)$ & Elements of $X,\ W,\ V$, with centres
$Y_*,y_*,(Y_*,y_*)$\\
$v,\ (e_z,e_y)$ & Ordinary input in $V$ and direction
for the line derivative of an action\\
$Y_{\rm src}$ & The source centre in $W_{\mathbb R}$
when the flag supplies the function inputs\\
$c_j,\ h_j,\ c(j)$ & Arbitrary receiving background, background
in a particular flag, index of the logarithmic leader\\
$F,\ g,\ D$ & Two fixed total functions and a tree for a
particular choice of receiving data\\
$\mathcal I_H(c,v_*)$ & Interior filter with backgrounds $c$
and ordinary centre $v_*$\\
$A,\ A_{\rm fr},\ K,\ K_*$ & Side parameter, threshold for
stationary freezing, side exponent and its upper bound\\
$k,\ \delta,\ \varepsilon$ & Delay in stages of ten time units,
active margin and collar margin\\
$H,\ P$ in estimates & In Lemma~\ref{i:criterion},
$H$ is a comparison function and $P$ a compact
real box. We also use $P$ for a neighbourhood or
a closed polydisc of ordinary inputs.\\
$d$ in moving tests & The initial time of a
path. Table~\ref{tab:graphkey} distinguishes
the two uses of $d$ in the calculus.\\
Letters reused locally & $R_i=\Re z_i$, $V_i=Z_i/w_i$.
In a family $o_\nu$ the subscript $\nu$ is a member index.\\
\end{symbols}

\subsection{Uniform actions and the affine starting graph}\label{a:actions}

The functions needed at the start of elimination include
endpoints of differential equations. The expansion of such
an endpoint can involve a large parameter and several very
different smaller ones. Inserting a scale between two of
them changes the heights at which we have to compare a row
with its children. The old collar estimates alone give no
information at those new heights.

The same endpoint must have an expansion after each
faithful map of Definition~\ref{a:rate}. The
noncentral coefficients can depend on the new layout.
The limiting ordinary germ must be the same.
To differentiate the endpoint in its original slots,
we include independent complex shifts of those slots.

\subsubsection{Changing the ordered scales}

When a formula is moved to another layout two different
questions arise. Which node slots should we read? Do the
real inputs on the new graph project to the selected inputs
on the old graph? We answer the first question here.
The second will matter when we repeat the history of a
particular graph in Lemma~\ref{i:repeat}.
Here the term \emph{rate map} refers to the ordered
scales of a layout. It does not refer to a change
in a rate parameter of a differential equation.

\begin{definition}[Rate map and faithfulness]\label{a:rate}
Let $L,H$ be layouts as in Definition~\ref{a:layout},
with $q,\widehat q\ge1$ nodes. They may be based on
unrelated frames, index sets and filters. A \emph{rate map}
$R\colon L\to H$ is a strictly increasing injection
$\iota\colon\{0,\ldots,q-1\}\to\{0,\ldots,\widehat q-1\}$
such that $H$ marks $\iota(j)$ dependent whenever $L$
marks $j$ dependent. To \emph{carry} a vector $a$ write
$R_*a$ for the vector with entries $a_j$ at $\iota(j)$
and zeros elsewhere. The map is \emph{faithful} if
\[
             A^H_{\iota(j)}=R_* A^L_j
             \qquad(j\text{ dependent in } L).
\]
Write $\mathcal P_L(V)=\mathbb C^q\times V$. For an
ordinary map $\pi\colon V\to W$ define
\[
   R[\pi]\colon\mathcal P_H(V)\longrightarrow\mathcal P_L(W),
   \qquad
   R[\pi](\widehat z,v)=(\widehat z_\iota,\pi(v)),\qquad
   (\widehat z_\iota)_j=\widehat z_{\iota(j)} .
\]
\end{definition}

An old free node can become dependent.
Faithfulness places no condition on the
ordinary backgrounds or on which points are tested.
It preserves the order and sign of exponents because
the last nonzero entry stays last among the nonzero
entries. It also preserves the logarithmic leader
and its coefficient at every old dependent node.
Compositions of faithful maps are faithful since
successive extensions by zeros give the same result
as extension along the composite.

\begin{example}[A free node becomes dependent]\label{a:ratemapexample}
Take one free node $z$ with real values $n$. On
the new layout take one free node $\widehat z_0$
with values $\log(n+1/2)$ and one dependent node
$\widehat z_1=\exp(\widehat z_0)$. Use $\iota(0)=1$.
The map is faithful, since the old layout had no
dependent rows. Each new projected value $n+1/2$
is at distance at least $1/2$ from every old
anchor. For $F(z)=e^{-z}$ the displaced expression
is $e^{-\widehat d_1} e^{-\widehat z_1}$.
It is determined by the same total $F$ even near
these new points. A prescription given only as
germs in discs of radius $1/4$ about the old
anchors would leave all those values unspecified.
\end{example}

\begin{example}[Reanchoring during elimination]
Suppose all old free nodes remain free, and let
$p_\iota$ project the new free coordinates to them.
A particular relation between two families of
anchors that we use later is
\begin{equation}\label{a:anchorfamily}
        p_\iota\widehat x_n=x_{k_n}+\Delta_n,\qquad
               k_n\to\infty,\quad \Delta_n\to0 .
\end{equation}
The indices can repeat. One can interleave the
original family with these projected points by
Lemmas~\ref{s:stable} and~\ref{a:fromflag}.
For a second projection with index map
$n\mapsto k'_n$, $k'_n\to\infty$, and error
$\Delta'_n\to0$, the composite index map is
$n\mapsto k_{k'_n}$. The total error is
$\Delta_{k'_n}+p_\iota\Delta'_n\to0$.
This condition allows us to
pull back limits on real graphs. The definition of
a uniform action below quantifies over \emph{all}
faithful rate maps, including maps for which
$p_\iota$ on free coordinates has no meaning.
\end{example}

\source{Hilbert16/Flags/ModelEmbed.lean, RateFaithful.lean}

\subsubsection{A function, its trace and all its displacements}

A formula originally defined on an open set can be made a
function everywhere by assigning a value, for instance zero,
off its domain. Such an extension is called a \emph{total}
function. The domains on which we shall need analyticity
and equality to the formula are specified below. Total
functions let us compare values on unrelated families
without choosing a new continuation of a germ on each one.
The \emph{top} row of a full tree is its root at
the fastest level.

\begin{definition}[Resolution with jets and jet trace]\label{a:jettrace}
Let $H$ have $\widehat q$ nodes, with ordinary space $V$,
centre $v_*$ and backgrounds $c=(c_j)$.
Write $\mathcal I_H(c,v_*)$ for the interior filter of
Definition~\ref{a:interior}.
\begin{enumerate}
\item A full tree $D$ is \emph{resolved with jets} on
$J\subset V$ if it is a development in the sense of
Definition~\ref{a:develops}, is clean, and there are a
delay $k\in\mathbb N$ and a threshold $A_{\rm fr}\in\mathbb R$
for which the entire tree satisfies the stationary
freezing condition of Definition~\ref{a:freezing}.
It is \emph{locally resolved with jets} at $v_*$ if
this holds for some neighbourhood $J$ of $v_*$.
\item For total functions $F\colon\mathcal P_H(V)\to\mathbb C$
and $g\colon V\to\mathbb C$, a \emph{jet trace} of $(F,g)$
means that there is one locally resolved tree with
\[
 \begin{aligned}
    D_{\rm root} &= F
       &&\text{eventually on }\mathcal I_H(c,v_*),\\
    D_{\rm centre} &= g
       &&\text{on a neighbourhood of }v_* .
 \end{aligned}
\]
Here $D_{\rm centre}$ is the common value of the two
central leaves. For functions with values in a complex
normed space, a \emph{jet trace of a map} requires this
scalar statement after composition of both functions
with each continuous complex linear functional.
\end{enumerate}
\end{definition}

The first equality uses a filter of points in the full
node and ordinary space. In particular it is a condition
on one function of these inputs. The test paths need
not fill an open set in that space. We shall recover
open germs by introducing the following extra variables.

\begin{definition}[Displaced jet trace]\label{a:displaced}
Say that $(F,g)$ has a \emph{displaced jet trace} for
$(H,c,v_*)$ if the following pair has a jet trace with
ordinary space $V\times\mathcal P_H(V)$, centre $(v_*,0)$
and backgrounds $(v,\xi)\mapsto c_j(v)$.
Write $\xi=(d,\eta)$ and take the pair
\[
  (z,v,\xi)\longmapsto F(z+d,v+\eta),\qquad
      (v,\xi)\longmapsto g(v+\eta).
\]
The same convention applies to a jet trace of a map.
\end{definition}

All displacements are independent. Even if $z_j$ is
dependent, the value inserted in its slot is $z_j+d_j$.
The nodes in the exponentials of the expansion and in
the cost of freezing are still the \emph{unshifted} ones.

Recall that a \emph{proper filter}, also called a
\emph{nontrivial filter}, does not contain the empty set.
The geometric ordinary space $X$ below ranges over all
finite-dimensional complex normed spaces with the
usual restriction of scalars to $\mathbb R$. Equivalently
it ranges over the complex normed spaces with compatible
real scalars in which each closed bounded set is compact.
This equivalence is the compactness criterion for the
unit ball.

\begin{definition}[Uniform action]\label{a:uniform}
Fix a layout $L$, a complex normed ordinary space $W$
with a real normed space structure for taking real jets,
a centre $y_*\in W$ and total functions
\[
       F\colon\mathcal P_L(W)\to\mathbb C,\qquad
       g\colon W\to\mathbb C .
\]
The pair is a \emph{uniform action} on $L$ at $y_*$ if
the following holds.
\begin{enumerate}
\item Take any index set $\beta$, any nontrivial filter
$m$ on it, any frame on $\beta$, any layout $H$ on
this frame and filter with any positive number of nodes,
and any faithful rate map $R\colon L\to H$.
\item Take any finite-dimensional complex normed
space $X$ as above, any $Y_*\in X$,
and any maps $c_j\colon X\to\mathbb C$
analytic at $Y_*$ on the dependent indices of $H$.
\item Put $V=X\times W$, $v_*=(Y_*,y_*)$ and
$\widetilde c_j=c_j\circ\mathrm{pr}_X$. Require a
displaced jet trace for $(H,\widetilde c,v_*)$ of
\[
                   \big(F\circ R[\mathrm{pr}_W],\
                               g\circ\mathrm{pr}_W\big).
\]
\end{enumerate}
\end{definition}

The definition itself does not require $W$ to be
finite-dimensional. In the calculus below $W$ too
is a finite-dimensional complex normed space with
its usual real scalar multiplication. Write the
displacement of the entire target input as
$(\widehat d,\eta_X,\eta)$. The two functions in the
required trace are exactly
\begin{equation}\label{a:actionshift}
        F(\widehat z_\iota+d,\,y+\eta),\qquad
        g(y+\eta),\qquad d=\widehat d_\iota .
\end{equation}
The unused coordinates of $\widehat d$ and the displacement
$\eta_X$ still belong to its ordinary space. The
backgrounds use $Y$ without $\eta_X$. The tree,
neighbourhood, delays and base thresholds may depend
on items 1 and 2. Neither function in the original pair
is chosen again.

There is no real structure on the background \emph{maps}
in this definition. In a moving test the dependent
composites $c_j(Y(s))$ must agree with the bounded
holomorphic time backgrounds of Definition~\ref{a:bandinputs},
which obey conjugation symmetry. The ordinary path
$Y(s)$ itself need not have that symmetry. For example,
$c(Y)=iY$ and $Y(s)=-i\,b(s)$ represent any allowed
time background $b$. If no inputs are compatible,
universal tests on that family are vacuous. The
interior filter itself need not be nontrivial. We verify
the existence of all tests needed for the real
argument in Lemma~\ref{i:packet}.

\source{Hilbert16/Flags/UniformAction.lean}
\source{Hilbert16/Flags/Freezing/Resolved.lean, Trace.lean, Displacement.lean}

\subsubsection{Calculus on holomorphic moving tests}

Two details are important for the use of Cauchy's formula.
We need one estimate around a whole circle. And because
a circle is a set of ordinary inputs, freezing cannot
select a different comparison function at each point
of the circle.

\begin{notation}[Common data for the holomorphic calculus]\label{a:calculusdata}
Fix a layout $H$ with $\widehat q$ nodes, ordinary variables
$v$ in a finite-dimensional complex normed space, backgrounds
$c_j(v)$ and a centre $v_*$. Let $0\le i<\widehat q$.
We use the following two conditions on a tree $D$ starting
at level $i$.
\begin{enumerate}
\item \emph{Estimates at stage $k$ for $A\ge A_0$ on $J$.}
The tree is legal on the ordinary domain $J$.
Every row, from level $i$ down to level $0$, satisfies
the side estimates of Definition~\ref{a:develops}(1).
The delay and threshold for a side estimate may vary
with the compact ordinary range, the row and the order.
All rows satisfy the moving estimates of
Definition~\ref{a:develops}(2) and stationary freezing
as in Definition~\ref{a:freezing}, at the same $k,A_0$
for all families and band inputs in $J$. In these
estimates all weights use the full layout $H$.

When $i=\widehat q-1$, the initial row must be
holomorphic in all independent variables eventually
throughout the fastest zone. When $i<\widehat q-1$,
the initial row has just the regularity conditions
of a row at level $i$. For every finite order $n$
its live formula is eventually $C^n$ on the active
part, with an eventual set that can depend on $n$.
Any additional holomorphy in an ordinary slot
will be stated separately.
\item \emph{Central convergence at $k,A_0$ on $J$.}
The tree is clean with common central leaf $g$.
For each $A\ge A_0$, every moving family $T$
and band input $o_\nu$ in $J$, let $\Xi_T$ denote
the full input of Definition~\ref{a:bandinputs}.
For every central row $D_j$ and every sufficiently
small fixed active margin $\delta>0$ we have
\[
         D_j\big(\Xi_T(\nu,s)\big)-g(o_\nu(s))\longrightarrow0
\]
on the active points filter at stage $k$ of
level $j$. The range of $\delta$ precedes
the tolerance in the limit.
\end{enumerate}
\end{notation}

For a full clean development, after restricting $J$
to an ordinary neighbourhood with compact closure,
Proposition~\ref{a:exactrecover}(4) supplies item 2
with a possible increase of $k,A_0$. For a tree
starting below the top we will check item 2 where
it is needed.

\begin{lemma}[Ordinary analytic functions]\label{a:ordinarytree}
Let $b$ be an ordinary holomorphic function on $J$.
Starting at any level, the tree with the single
edge zero at each step, and $b$ at each row and
both leaves, satisfies both conditions of
Notation~\ref{a:calculusdata} with $k=0$
and $A_0=0$.
\end{lemma}
\begin{proof}
Extend $b$ once off $J$ and use it, ignoring the
nodes, as total row, live formula and frozen formula.
This gives stationary reading and zero jet error
at every order. Its jets are bounded on compact
ordinary sets. Since the band input is holomorphic,
the time defect is zero. All transitions at
nonnegative cutoffs are exact. At negative
cutoffs compact boundedness suffices for the error
estimate and gives the orders of the zero edge.
The central row equals the leaf identically.
\end{proof}

This supplies, in particular, the coordinate functions
$\omega_a$ used to form Cauchy kernels.

\begin{lemma}[Calculus with stationary formulas]\label{a:exactcalc}
\emph{Input estimates.} The finitely many input
trees have the same initial level. Each satisfies
Notation~\ref{a:calculusdata}(1) on an ordinary
neighbourhood of its indicated centre. Items 3--5
also assume central convergence as in
Notation~\ref{a:calculusdata}(2). Write $k$ for
the largest input delay and $A_0$ for the largest
base threshold for these hypotheses.

\emph{Output estimates.} Each operation below
gives one legal tree satisfying
Notation~\ref{a:calculusdata}(1) with the same
$k,A_0$. Items 1 and 2 preserve cleanness and
central convergence whenever all inputs have
them. In items 3--5 the output is clean and has
central convergence at $k,A_0$. The side filters
retain their separate order-dependent delays
and thresholds.

\emph{Ordinary domain.} In items 1 and 2 any
relatively compact ordinary neighbourhood on
which the input conditions hold may be used.
For a pullback its closure must map into the
input domain. For integration the stated domains
must cover the product of its closure with
the contour. No further shrinkage of this
neighbourhood is needed at any order. In items
3--5 the output neighbourhood may be smaller
to accommodate the analytic operation or
the contour.
\begin{enumerate}
\item \emph{Arithmetic and ordinary pullback.}
Take finite sums and products on a common layout
and domain. For a change of ordinary argument
$v=\pi(v')$ analytic near $v'_*$ with
$\pi(v'_*)=v_*$, use $c_j\circ\pi$ as backgrounds.
In each case apply the indicated operation to
the initial rows, and to the central leaves for
clean inputs.
\item \emph{Contour integration.}
Let $\omega$ be extra ordinary slots absent from
all backgrounds. Take a product of circles
$\mathcal C$ in these slots, a continuous
integration density there, and optionally a factor
analytic near $\{v_*\}\times\mathcal C$.
Require the input estimates for one tree with
one set of stationary formulas on a neighbourhood
of this compact set, or on a finite cover with
these same data. Integrate its total rows and
leaves against the density and factor. This
requires no slot analyticity of a lower row.
\item \emph{Analytic operation.}
If the initial rows form a tuple $\mathcal D$
with central leaves $g$, take any function $G$
analytic near $g(v_*)$. The output has initial
row $G(\mathcal D)$ wherever this is defined
and central leaf $G(g)$.
\item \emph{Substitution.}
Take an outer tree with initial row $D_i(z,v,\omega)$
and central leaf $g(v,\omega)$, and inner trees
with initial tuple $\mathcal B_i(z,v)$ and central
tuple $b(v)$. The slots $\omega$ are absent
from the backgrounds. Use a closed polydisc
$P$ about $\omega_*=b(v_*)$ in the outer ordinary
domain, with positive radii. On every test as in
Notation~\ref{a:calculusdata}(2), eventually on
the active part at $i$ and stage $k$, require
$\omega\mapsto D_i(z,v,\omega)$ holomorphic on
a neighbourhood of $P$. The output initial
row is a contour integral. It equals
$D_i(z,v,\mathcal B_i(z,v))$ where this
holomorphy holds and $\mathcal B_i$ is inside
$P$, in particular eventually on those active
parts. Its central leaf is $g(v,b(v))$.
\item \emph{Simple zero.}
Take a tree with initial row $D_i(z,v,\omega)$
and central leaf $g(v,\omega)$. The scalar
slot $\omega$ is absent from the backgrounds.
Let $P$ be a closed disc of positive radius
about $\omega_*$ in the ordinary domain.
On every test as in Notation~\ref{a:calculusdata}(2),
eventually on the active part at $i$ and stage
$k$, require $D_i(z,v,\cdot)$ holomorphic on
a neighbourhood of $P$. Assume
$g(v_*,\omega_*)=0$ and
$\partial_\omega g(v_*,\omega_*)\ne0$.
On a smaller fixed disc about $\omega_*$ the
initial row eventually has exactly one zero,
counted with multiplicity, for these active
inputs. The output initial row is
a contour integral giving this zero there.
Its central leaf is the local analytic zero of
$g(v,\cdot)$ in the same disc.
\end{enumerate}
\end{lemma}
\begin{proof}
Work on a smaller ordinary neighbourhood with compact
closure. For arithmetic see Lemma~\ref{a:arithfull}.
For a pullback $v=\pi(v')$ evaluate each total row at
$(z,\pi(v'))$ and apply the same substitution in both
parts of its freezing formula. A balanced completion
for $c\circ \pi$ then gives a balanced completion for
$c$. Truncation of the node vector commutes with the
substitution. The frozen comparison still depends
only on the base \emph{node} vector for its choice.
Compact bounds for each finite jet of $\pi$ and the chain
rule control the new jets. The evaluated test is the
original one with ordinary argument $\pi$ composed with
its new argument. This proves the estimates, including
those on the side filter by taking the compact image
of the new ordinary range. Joint $C^1$ regularity
of the total rows and top analyticity pull back
directly. If two sets of dependent backgrounds agree
near the centre we may replace one by the other by
shrinking the ordinary neighbourhood.

\focus{Integration on a fixed contour.}
Denote the ordinary variables integrated out by $\omega$.
Adjoin to the test index the points of a compact set
$P$ of values of $\omega$, and ignore this coordinate in
the index filter. Each path uses its constant value
of $\omega$. By the widening rule of Lemma~\ref{a:pulltest}
an eventual assertion now holds simultaneously
for every $\omega\in P$, in the same region and at
the same stage. Use the contour for $P$, or the
closed polydisc for holomorphy on the inside.
A fixed finite cover works also, by taking maxima
of the delays and base thresholds. This argument
applies to all the assertions on active parts,
including those about open germs, and to the
narrow collar estimates. Use the side assertion
with the product of the given compact ordinary
range and $P$. Its delay, threshold and constant
precede the widened test. The resulting bound
holds on the side filter in the remaining
variables. In all these estimates the support
and the exponential factors are independent of $\omega$.

Integrate the total rows, assigning zero where a
required integral is undefined. Integrate also the
live formula and, at a complete base vector $z$,
the frozen formula indexed by $z$. The latter
is one function of the variable lower slots and $\omega$,
by stationarity. On a late active input each point
of the contour has a neighbourhood of joint
regularity of the live and frozen formulas and
of the reading identity. By compactness there
is a common neighbourhood in the lower slots
on which the identity holds for every balanced
completion and every $\omega$ on the contour.
The same compactness argument for the \emph{total}
row gives a neighbourhood for differentiation in
time and the remaining ordinary inputs, treating
the latter as independent of the path nodes.
Thus the integrated live formula reads the integrated
row, and the integrated frozen formula is
holomorphic there and stationary. Their values
at the base agree. For each order the norm of
their jet difference is at most the total variation
of the integration density times a uniform upper
bound on the old jet differences. Use the largest
of the finitely many permitted exponential bounds
at the given node vector. It is independent of
$\omega$, and a slight decrease of the damping rate
absorbs the constant. An empty set of weights
means zero error. The same argument applies to
the time defect using the allowed weights of
Definition~\ref{a:allowed} and Lemma~\ref{a:exactprice}.
Holomorphic factors in the density have bounded
ordinary jets on compact sets and zero time defect
on the moving tests. This proves the active
assertions. Linearity proves the transition and
order bounds and the assertion on central values.
Top analyticity, where required, follows by
integration of jointly analytic germs on a common
neighbourhood of the contour.

\focus{Analytic operations.}
Work by induction on the height of the tree. At
a leaf use ordinary composition. Otherwise collect
the tuple of children at each edge $t$ into $C_t$,
putting zeros at missing entries. Write $C_0$ for
the zero child tuple. The child at $b\ge0$ is
\begin{equation}\label{a:collection}
 \sum_{\substack{k'\ge0,\ t_1,\ldots,t_{k'}>0\\
                    t_1+\cdots+t_{k'}=b}}
 \frac{1}{k'!} D^{k'}G(C_0)
                [C_{t_1},\ldots,C_{t_{k'}}] .
\end{equation}
Each $t_l$ is in the union of the input supports.
By left finiteness the positive edges, if present,
have a positive minimum. Thus below any prescribed
cutoff there are finitely many choices of $k'$
and of all the $t_l$. The zero child is $G(C_0)$.
The derivatives of $G$ applied to $C_0$ have
trees by induction at the next lower level.
Multiply their scalar entries by entries of
the indicated children and add. This gives
a tree with a specified total row at every
edge, including those with signed descendants.

At the initial row use $G$ on the tuple of total
input rows. Extend the operation
arbitrarily off its domain, using the same extension
for the two central leaves. Apply it also to the live
formulas and to the frozen formulas at a fixed base
node vector. Shrink the ordinary domain once so
that the tuple of central leaves ranges in a compact
subset of the domain of $G$. By concentration all
the central input rows eventually lie in a slightly
larger compact subset of that domain. On this
larger compact set $G$ is uniformly continuous.
Thus each central output row converges to $G(g)$
at the same stage and threshold as the input rows,
throughout the same range of active margins.
At every late point the live and frozen input values
agree. Continuity therefore gives neighbourhoods
on which both compositions are defined. For each finite
order the jet difference is a finite sum of
products with a damped factor and other factors
of cost at most $\exp(C H_i)$, by the chain rule
at the common value. Lemma~\ref{a:exactprice}
absorbs that cost. The chain rule on the actual
test gives the time defect from the input time
defects. Varying the ordinary inputs independently
of the path nodes gives joint $C^1$ regularity
in time and those inputs. All derivatives of the operation
are defined on the same ordinary subdomain.
Induction on depth and finite arithmetic therefore
work for every noncentral child with the same
delay and base threshold. The active margin
in freezing can be fixed before the jet order
because there are only finitely many input rows
for each output row and the operation has one
domain for all orders.

\focus{Transitions under analytic operations.}
We prove the order estimate for the output remainder
first on the side filter, where $R_i\to\infty$.
Central convergence of a parent
and its zero child holds there because a thin
flank places both on active parts at the common
stage. At level zero the child is an ordinary
leaf. The difference between parent and zero
child has order $\sigma>0$, by using a cutoff
in the gap before the first positive edge.
After Taylor expansion to degree $m$ the remainder
has order $(m+1)\sigma$. Choose this strictly
above the requested cutoff. In the finite polynomial
use side transitions for each input to any required
higher cutoff. A term on edge $t$ has \emph{every}
order strictly below $t$. Thus a product has every
order below the sum of its edge labels. One can
discard each of the finitely many products above
the target, obtaining the transition for
\eqref{a:collection} and then the orders by
subtracting transitions on opposite sides of
one isolated exponent. This takes a finite
intersection of side-filter assertions. It
never uses a test-dependent jet constant to
choose a side threshold. On narrow collars the
identical calculation works at the original
delay and threshold. Term orders there follow by
the same subtraction of two transitions.

\focus{Evaluating a substitution.}
Shrink the ordinary neighbourhood so that
$b(v)$ is in the interior of $P$ with room
in each coordinate. By central convergence
the same holds on the active tests for
$\mathcal B_i$ and its central rows. Take
$\mathcal C$ to be the product of the boundary
circles of $P$. Form the tree for
\[
    \frac{1}{(2\pi i)^{\dim\omega}}
        \oint_{\mathcal C} D_i(z,v,\omega)
        \prod_{a=1}^{\dim\omega}
              \frac{d\omega_a}{\omega_a-\mathcal B_{i,a}(z,v)} .
\]
The limiting denominators on the contour are
bounded away from zero. Apply item 3 to the
reciprocal in each coordinate, using one
formula for the reciprocal and its derivatives
on a neighbourhood of the compact range of
denominators. Apply items 1 and 2 to multiply
and integrate. This gives the stated tree,
with central convergence uniform on the contour
by widening. Cauchy's formula on $P$ gives the
identity of initial rows at the indicated inputs
and the substitution at the central leaf.
At a lower initial row only the given
$\omega$-holomorphy enters this calculation.

\focus{Finding a simple zero.}
Choose two concentric circles in the slot
disc with the simple zero the only zero
of $g(v_*,\cdot)$ inside or on the larger.
After shrinking the ordinary neighbourhood
its analytic zero stays strictly inside the
smaller circle $\mathcal C$, and $|g|$ there
has a positive lower bound. Widening over
the circles gives uniform central convergence
on them. On $\mathcal C$ Rouché's theorem
gives one zero of $D_i$ inside, and the argument
principle gives its value as
\[
       \frac{1}{2\pi i}\oint_{\mathcal C}
             \omega\,\frac{\partial_\omega D_i(z,v,\omega)}
                               {D_i(z,v,\omega)}\,d\omega .
\]
Construct the numerator by item 2 on the
larger circle, with Cauchy's derivative kernel
and evaluation point $\omega$ near the smaller
circle. This only differentiates the holomorphic
initial row and the leaf by Cauchy's formula.
All intermediate rows are defined by integration.
Now use the reciprocal, product and integral
rules on $\mathcal C$. At the leaf they give
the same formula for $g$ and hence its analytic
zero. These constructions preserve central
convergence. In both contour arguments the
domain shrinks and the circles depend only
on the starting domain and limiting germs.
All estimates use the stated $k,A_0$.
\end{proof}

\begin{example}[The reciprocal at a join]\label{a:reciprocal}
Suppose a tree satisfying both conditions of
Notation~\ref{a:calculusdata} has a nonzero limiting
value at the centre. At some central row suppose
the expansion begins
\[
                 F=C_0+e^{-z_i}C_1+e^{-2z_i}C_2+\cdots ,
\]
with no other edges through exponent two. Write
$G(v)=1/v$. In Lemma~\ref{a:exactcalc}(3) the
coefficient at two receives contributions
from the edge $2$ and the pair $1,1$.
Formula~\eqref{a:collection} gives the three children
of the reciprocal through exponent two as
\[
       C_0^{-1},\qquad -C_1 C_0^{-2},\qquad
                C_1^2 C_0^{-3}-C_2 C_0^{-2}.
\]
The denominators use only $C_0$, which stays away
from zero on its own active part by concentration.
The other two children may have zeros and signed
descendants. The delay for the analytic operation
is the one at which the input estimates and
concentration were both available.
\end{example}

\source{Hilbert16/Flags/Freezing/Pull.lean, Average.lean, Analytic.lean}
\source{Hilbert16/Flags/SideFit.lean, CutProduct.lean}

\subsubsection{Returning from a trace to the actual function}

\begin{lemma}[Germs and change of base]\label{a:tracegerm}
Use finite-dimensional ordinary spaces with their compatible
real structures. Suppose $(F,g)$ has a displaced jet trace
for $(H,c,v_*)$.
\begin{enumerate}
\item It has a jet trace there. The function $g$ is
analytic at $v_*$. Eventually on $\mathcal I_H(c,v_*)$
the total function $F$ is analytic in all independent
inputs. More precisely, for the displaced tree $D$
there is a disc about zero in the full displacement
space on which
\[
       F(z+d,v+\eta)=D_{\rm root}(z,v,d,\eta)
\]
holds for every $(d,\eta)$, eventually in $(z,v)$ on
that filter. There the right-hand side is analytic
in the shifts.
\item Let $a,b$ be ordinary maps analytic at $v'_*$,
both taking it to $v_*$. Then
\[
        (z,v')\longmapsto F(z,b(v')),\qquad
        v'\longmapsto g(b(v'))
\]
have a displaced jet trace for $(H,c\circ a,v'_*)$.
\end{enumerate}
\end{lemma}
\begin{proof}
Pull a trace back by an analytic map of its ordinary
variables. Lemmas~\ref{a:pulltest} and~\ref{a:exactcalc}
give the two agreements and the locally resolved tree.
In particular setting the displacement to zero gives
the ordinary jet trace and hence analyticity of $g$
by the central leaf identity.

For the assertion about open germs intersect the
interior-filter equality for $D$ with analyticity
of its root. This analyticity on the interior filter
is given by Proposition~\ref{a:exactrecover}(3).
Lemma~\ref{a:pulltest} pulls the intersection back
to $\mathcal I_H(c,v_*)\times\mathcal N(0)$, where
$\mathcal N(0)$ is the neighbourhood filter in the
displacement space. By definition of the product
filter it contains a product $E\times Q$ with
$E\in\mathcal I_H(c,v_*)$ and $Q$ a neighbourhood
of zero. At $(z,v)\in E$, translation carries
an open disc in $Q$ to a neighbourhood of $(z,v)$.
This proves the claim about the \emph{total} function.
A jet trace without displacements would only give
agreement on a set of interior inputs.

For item 2 pull the displaced trace back by
\[
   (v',d,\eta')\longmapsto
    \big(a(v'),\,d,\, b(v'+\eta')-a(v')\big).
\]
At the ordinary centre with zero shifts this gives
$(v_*,0,0)$. The backgrounds become $c\circ a$,
while the two functions use $b(v'+\eta')$.
This is exactly the new displaced trace.
\end{proof}

\begin{lemma}[Projection and change of ordinary slots]\label{a:project}
Let $R\colon L\to H$ be faithful and let $\pi$ be
ordinary analytic at $v_*$ with $\pi(v_*)=y_*$.
If $(F,g)$ is a uniform action on $L$ at $y_*$,
then $(F\circ R[\pi],g\circ \pi)$ is one on $H$
at $v_*$. On $H$ with nontrivial index filter,
for \emph{any} dependent backgrounds $c$ analytic
at $v_*$ this pair has a displaced jet trace
for $(H,c,v_*)$.
\end{lemma}
\begin{proof}
For the displaced trace take $X$ to be the new
ordinary space and apply Definition~\ref{a:uniform}
to $R$ with backgrounds $c$. In
Lemma~\ref{a:tracegerm}(2) use
$a(v)=b(v)=(v,\pi(v))$. The resulting pair and
backgrounds are as stated.

For the universal assertion let $R'\colon H\to G$
be any further faithful map to a layout with
nontrivial index filter. Choose unrelated backgrounds
on a space $X$ as in Definition~\ref{a:uniform}(2).
Use the original action on the composite rate map
$R'R$. Apply the same change of base with
\[
                a(Y,v)=b(Y,v)=(Y,\pi(v)).
\]
Thus the target node displacements stay unchanged,
and the old ordinary displacement in the formula
is $\pi(v+\eta')-\pi(v)$. Projection of the shifted
nodes along $R'R$ projects them first along $R'$
and then along $R$. This proves the universal
assertion. In particular, a slot of the old
function can be set equal to a constant by using
a constant component of $\pi$.
\end{proof}

\begin{lemma}[Differentiating a uniform action]\label{a:line}
Let $(F,g)$ be a uniform action on $L$ at $y_*$.
Take a direction $(e_z,e_y)\in\mathcal P_L(W)$ in
the node and ordinary slots. Then
$(\partial_{(e_z,e_y)}F,\partial_{e_y} g)$ is a
uniform action on $L$ at $y_*$. Here the two
derivatives are complex line derivatives of the
total functions and have value zero where they
do not exist. The conclusion holds for any
finite iteration in prescribed directions.
\end{lemma}
\begin{proof}
For arbitrary data in Definition~\ref{a:uniform}(1)--(2)
lift $e_z$ to a vector $\widehat e_z$ with
$(\widehat e_z)_\iota=e_z$. Use the original displaced
trace and pull its tree back by adding
$\lambda(\widehat e_z,0,e_y)$ to the displacement,
where $\lambda$ is a new complex slot centred at
zero. The backgrounds are independent of $\lambda$.
Denote the resulting tree by $D$. On an eventual
set of the interior filter for the remaining slots
we can use a fixed closed disc $|\lambda|\le r_0$
for both root analyticity and equality to the
total function. Indeed the product-filter argument
of Lemma~\ref{a:tracegerm} applies with
$\lambda$ the extra coordinate. Also take $r_0$
inside the common ordinary domain of $D$ and
the neighbourhood of centre agreement.

Integrate the rows of $D$ with density
$d\lambda/(2\pi i\lambda^2)$ on $|\lambda|=r_0$.
Lemma~\ref{a:exactcalc} gives local resolution
with jets for this tree. Eventually on the
interior filter its root is
\[
  \frac{1}{2\pi i}\oint_{|\lambda|=r_0}
    F(\widehat z_\iota+d+\lambda e_z,\,y+\eta+\lambda e_y)
                    \frac{d\lambda}{\lambda^2}.
\]
It equals the line derivative at the shifted
input by Cauchy's formula. The centre integral is
$\partial_{e_y} g(y+\eta)$ near the ordinary centre.
In particular it is zero for a pure node
derivative. This proves exactly the displaced
trace for the differentiated pair.
\end{proof}

\source{Hilbert16/Flags/Freezing/Assign.lean, Displacement.lean, Trace.lean}
\source{Hilbert16/Flags/UniformAction.lean}

\subsubsection{Composition in ordinary slots}

\begin{lemma}[Composition of uniform actions]\label{a:composeaction}
Let $F(z,y,\omega)$ be a uniform action on a given layout
with limit $f(y,\omega)$ at the ordinary centre $(y_*,\omega_*)$.
Let each component of $B(z,y)$ be a uniform action
on that layout with limiting tuple $b(y)$, and
$b(y_*)=\omega_*$. Then
\[
                    (z,y)\longmapsto F(z,y,B(z,y))
\]
is a uniform action with limit $f(y,b(y))$.

Suppose in addition that, for a given
receiving layout and backgrounds,
the chosen displaced trees have the central
convergence of Notation~\ref{a:calculusdata}(2).
Suppose that on every moving test, eventually on
the \emph{whole} fastest zone, their roots agree
on open neighbourhoods of the tested points with
their prescribed displaced functions. Take a common
delay $k$ and threshold $A_0$ for these properties
and the estimates of Notation~\ref{a:calculusdata}(1).
Then we have the following stronger conclusions.
\begin{enumerate}
\item The displaced composite has such a tree
at the same $k,A_0$, with agreement on open
neighbourhoods of the tested points. In
particular the composition retains stage zero
when all these hypotheses hold at stage zero.
\item One may choose the prescribed displaced
composite itself as the total root of the tree.
\end{enumerate}
\end{lemma}
\begin{proof}
Fix arbitrary data in Definition~\ref{a:uniform}(1)--(2)
and write $Z'=\widehat z_\iota+d$, $y'=y+\eta$.
Use the displaced trees of $F$ and the components
of $B$, setting the shift of $\omega$ in the first tree
to zero. We write $D$ for the resulting outer tree
and $C$ for the tuple of inner trees. The independent
ordinary slot $\omega$ is absent from the geometry.
Since the outer domain is open, it contains
a product of a closed polydisc about $\omega_*$
of positive radii and a fixed neighbourhood of
the centre of the remaining ordinary slots.
By the product-filter argument of
Lemma~\ref{a:tracegerm} we can take the polydisc
small enough that, eventually on the interior
filter of the remaining slots,
$D_{\rm root}$ is analytic in $\omega$ and agrees
with $F(Z',y',\omega)$ for all $\omega$. The inner roots
agree there with the tuple $B(Z',y')$. Shrink
all ordinary neighbourhoods so that $b(y')$
is strictly inside this polydisc with a margin.

Use the polytorus $\mathcal C$ of the distinguished
boundary. Whenever the input trees already have
central convergence with a common stage and threshold,
take those. Otherwise use
Proposition~\ref{a:exactrecover}(4) on these full
clean trees. First restrict the
ordinary variables to a neighbourhood with
compact closure in their common domain. Take
the common delay and base threshold furnished
for this compact set. These choices precede the
moving tests and all orders. For the outer tree
include the entire closed polydisc of $\omega$ in
the compact set. The central rows of the inner
trees therefore stay inside the polytorus with
a fixed margin on the required active parts.

Form the tree by the reciprocal, product and
integration rules of Lemma~\ref{a:exactcalc}.
At the level of total roots the expression is
\[
     \frac{1}{(2\pi i)^{\dim \omega}}
       \oint_{\mathcal C} D_{\rm root}(\cdot,\omega)
                 \prod_j \frac{d\omega_j}{\omega_j-C_{j,{\rm root}}(\cdot)} .
\]
The compact contour has a neighbourhood on which
the limiting denominators stay away from zero.
The same reciprocal formula and coefficients work
around the contour. We obtain one locally resolved
tree. On the interior filter the identities above
and Cauchy's formula give $F(Z',y',B(Z',y'))$.
At the central leaf the same formula gives
$f(y',b(y'))$. This proves the required trace.

For item 1 widen the top tests
over the closed polydisc of $\omega$. At a late
point, compactness gives a common open
neighbourhood in the remaining independent
inputs for the identities and analyticity.
The inner roots stay inside the polydisc on
a smaller such neighbourhood. Thus Cauchy's
formula gives equality there, even when the
inputs move off the dependent identities.
This also proves item 2. Replacing the total
top row by the prescribed displaced function
preserves its local equality to the live formula. The
reading identity at that level is local
in every input. Each step uses only the maximum
of the input stages, including those for the
stated convergence and agreement.
\end{proof}

\subsubsection{The elementary calculus}\label{a:operations}

The first examples here use generalized powers of the
quantities $e^{-z_j}$. For background on generalized
series and their supports see \cite{GenSeries}.
For $a=(a_{q-1},\ldots,a_0)$ write
\[
                 m_a(z)=\exp\left(-\sum_j a_j z_j\right).
\]
At level $i$ use only the indices $j\le i$ in this
formula, the faster exponents having already been
removed. The dependency identities have the convention
$z_j=\exp(A_j\cdot z+h_j(y))$, with $A_j$ supported
at indices strictly below $j$.

\begin{definition}[Convergent expressions]\label{a:convergent}
A \emph{signed elementary factor} is $b(y)m_a(z)$
with $b$ ordinary holomorphic and $a$ any real
exponent vector. A \emph{signed convergent expression}
is a finite sum of terms of the form
\begin{equation}\label{a:elementaryformula}
 b(y)m_a\,
 G\big(y,m_{d_1},\ldots,m_{d_k}\big)
\end{equation}
where $G$ is holomorphic near $(y_*,0,\ldots,0)$,
$y_*$ is the ordinary centre and each $d_l>0$ in
lexicographic order. Call the expression \emph{clean}
if every multiplier $m_a$ in the sum has $a\ge0$.
\end{definition}

\begin{lemma}[Elementary developments]\label{a:elementary}
Every signed convergent expression gives a tree with
the estimates of Notation~\ref{a:calculusdata}(1)
at stage zero. A clean expression also has
central convergence as in item 2 there. The
assertions hold from any prescribed lower initial
level containing all the slots of the expression.

For the entire family of signed monomials $m_a$
one ordinary domain and one threshold $A_0$
in item 1 work for \emph{all} vectors $a$ and
all initial levels. Each tree has the single
edge $a_i$ at level $i$. The jet constants and
the separate side-filter thresholds may depend
on $a$ and the requested order. In item 2
the threshold for concentration of a positive
monomial may also depend on $a$.
\end{lemma}
\begin{proof}
For a monomial give the row at $i$ just one child, at
exponent $a_i$. The phase identity is exact. When the
cutoff $d$ falls below $a_i$, the lower exponential
factor has log modulus at most
$\sum_{k<i}|a_k|R_k$. On the collar this is $o(R_i)$.
On the whole zone it is at most $R_i\max_{k<i}|a_k|/A$
when $i>0$. Choose $A$ large enough to absorb this
in the gap $a_i-d$. This is precisely the distinction
between the two transition estimates. Each formula
is holomorphic. The same bound gives growth of every
frozen jet already at a fixed base threshold for $A$, even for
negative $a_i$.
For $a>0$ let $j$ be the \emph{largest} index at
which $a_j\ne0$. Then $a_j>0$. Choose $A$ so that
$\max_{k<j}|a_k|/A<a_j/2$, taking the maximum
of the empty list to be zero. At and above $j$
the central row has modulus at most
$|b(y)|e^{-a_jR_j/2}$ and tends to zero even at
the side. At $j$ the only edge is labelled
$a_j>0$, so below $j$ the central branch is
the zero tree. For $a=0$ the value is $b(y)$
at every level, as in Lemma~\ref{a:ordinarytree}.

On moving tests take the same monomial expression
for the total, live and frozen row, ignoring the faster
slots. It is stationary, reads all balanced completions,
is jointly regular and has zero defect. The bounds above
hold by Lemma~\ref{a:exactgeo}. On the side filter and
on each narrow collar filter the single term has every
order strictly below $a_i$, since there
$\sum_{k<i} R_k=o(R_i)$. This proves the transition
for a cutoff that omits the term. The other cutoffs
give exact equality. For a signed multiplier the
base threshold for growth, defects and narrow
transitions is independent of the vector $a$.
Only concentration of a positive multiplier requires
a threshold calculated from that vector.

For the general expression use
Lemma~\ref{a:exactcalc}(1) and (3).
The ordinary arguments of $G$ are fed in by the
zero-exponent tree. For its other arguments take
the base threshold for the finitely many positive
$d_l$. Their values tend to zero, and the same
ordinary domain of $G$ works for every order.
\end{proof}

\begin{corollary}[Elementary uniform actions]\label{a:elementaction}
Ordinary analytic germs represented by total functions
and $m_a(z)$ with $a\ge0$ are uniform actions.
Any analytic operation on a finite list of uniform
actions, defined near their tuple of limiting values
at the centre, gives a uniform action. This
includes all clean convergent expressions
of Definition~\ref{a:convergent}.
\end{corollary}
\begin{proof}
An ordinary analytic function $f$ gives the same
value $f(y+\eta)$ at every level along the zero
branch. Given a faithful rate map, put
$\widehat a=R_*a$. The shifted monomial is
\[
               e^{-a\cdot d}m_{\widehat a}(\widehat z).
\]
Take the one-edge construction of
Lemma~\ref{a:elementary}, with the extra
ordinary factor $e^{-a\cdot d}$. For the
moving tests its total row at $i$ reads
only the slots through $i$ and the ordinary
factor. Use this same function for the live
and frozen formulas. All defects are zero
and joint regularity follows by composition
with the node path. The independent jet bounds
follow from $\sum_{j<i} R_j\le R_i/A$ and
compact bounds for the ordinary factor, by
Lemma~\ref{a:exactgeo}. Raising $A$ at the
outset to dominate the slower components
below the last nonzero one yields central convergence.
On the narrow collar the slower cost is
$o(R_i)$. On the side filter it is also
$o(R_i)$ by Definition~\ref{a:interior}.
Thus any cutoff below the single edge has
the asserted order, and at or above that
edge the remainder is zero. These tests
work already at stage zero, with the
base threshold independent of $K_*$.
The same construction works for any signed
exponent if we only require the development
and the freezing estimates.

The limit is zero for $a>0$ and one for $a=0$.
These are the two possibilities for a clean
monomial. For a general analytic operation
apply Lemma~\ref{a:composeaction} to an outer
function of ordinary slots only, extending it
arbitrarily off its given domain. An instance is
the function $G$ in~\eqref{a:elementaryformula},
followed by finite multiplication and addition.
\end{proof}

\begin{lemma}[Reflection of an action]\label{a:reflectaction}
In ordinary coordinates, if $(F,g)$ is a uniform
action at $y_*$, then
\[
     F^\#(z,y)=\overline{F(\bar z,\bar y)},\qquad
     g^\#(y)=\overline{g(\bar y)}
\]
give a uniform action at $\bar y_*$. In particular
the function $(z,y)\mapsto\overline{F(z,y)}$ on
real inputs is the restriction of $F^\#$ to those
inputs.
\end{lemma}
\begin{proof}
For any target and any choice of its analytic
backgrounds $c_j$ near $Y_*$, use complex coordinates
in its finite-dimensional background space. Apply
the original action to that same target with
backgrounds $\overline{c_j(\bar Y)}$ near $\bar Y_*$.
Reflect each row and each of its live and frozen
formulas in all inputs, reflecting also the node
vector indexing the frozen formula. Conjugate
their values. Swap and reflect the two leaves
at each full exponent. The supports are unchanged.

Indeed for any admissible input $o_\nu$ for $c$
the input $\overline{o_\nu(\bar s)}$ works for
the reflected backgrounds, with the same time
backgrounds by their conjugation symmetry.
The free time formulas have real coefficients
and the recursion \eqref{a:pathrow} commutes
with conjugation. Thus reflection of time
reflects all nodes, preserves stages and all
regions and costs, and exchanges the signs
at the slowest join. That join has $h\ne0$.
The interior and side tests correspond by
the same reflection of the sets of inputs.
Balanced completions correspond, and a fixed
linear coordinate conjugation changes the
real jet norms by at most a fixed factor
at each order. Holomorphy, stationarity and
all defect estimates are therefore preserved.
The central leaves still agree. Projection
and displacement commute with reflection,
giving the two trace equalities for
$(F^\#,g^\#)$. For an ordinary map $\pi$ taking
complex values on real inputs, use the
analytic map $\pi^\#(r)=\overline{\pi(\bar r)}$.
At real $z,r$ we then have
$F^\#(z,\pi^\#(r))=\overline{F(z,\pi(r))}$.
\end{proof}

\subsubsection{Independent variables at a test point}\label{i:tests}

The domain of a row on a graph lies in several complex
variables. The maximum estimates of Section~\ref{a:tests}
are for one complex variable. We distinguish the point
where a mixed jet is taken from the one-variable curve
through that point. We first specify the points.

\begin{definition}[Sites]\label{i:sites}
Fix a family of free curves $X_n(s)$ and a compact
real box $P$ in an open neighbourhood of the centre
of the remaining ordinary variables $r$. A \emph{site}
has the form
\begin{equation}\label{i:site}
      (n,s,r),\qquad s=u+ih,\qquad r=p+ih \rho,\qquad
      p\in P,\quad \rho\ \text{real}.
\end{equation}
At $h=0$ take $\rho=0$. At level $j$ use the free
curves only through that level. Require the specified
zone, active part, collar or flank condition on $s$.
An estimate at sites uses \textup{(F)} and \textup{(I)}
of Definition~\ref{a:request}, in each case with $\rho\to0$.
\begin{enumerate}
\item In \textup{(F)}, $n\to\infty$ and $u\ge-B$
for fixed $B>0$.
\item In \textup{(I)}, $n$ is fixed and $u\to\infty$.
One lower threshold for $n$ must work for all finite
requests, including requests at larger fixed $A$.
\item In \textup{(F)} and \textup{(I)} require the estimates locally
uniformly in $p$. For a jet at a site require
a germ on an open neighbourhood in the
independent variables $(s,r)$ through the
order being estimated.
\end{enumerate}
\end{definition}

On a fixed compact box $P$ it suffices to use
sequences with $p$ converging in $P$.

\begin{lemma}[Sequential criterion at sites]\label{i:criterion}
Fix the regions, a compact box $P$ of ordinary arguments
and a nonnegative function $H$ at the sites. In \textup{(F)}, $f=O(H)$ on every sequence of sites with
$p$ convergent in $P$ is equivalent, for each $B>0$, to
$|f|\le C H$ throughout the indicated regions for
$n\ge n_1,\ u\ge-B,\ p\in P,\ |\rho|\le \rho_0$, with some
$C<\infty$ and $\rho_0>0$. For $f=o(H)$ this last assertion
must hold with $C$ any prescribed positive number.
For \textup{(I)} replace $n\ge n_1,\ u\ge-B$
by $u\ge u_1$ for the given $n$. The equivalences
apply also to eventual vanishing by taking $H=0$.
\end{lemma}
\begin{proof}
The uniform bound applies eventually to each such sequence.
Conversely, if the bound fails, choose violating points
with $C=k$, $|\rho|\le1/k$ and $n\ge k$ or $u\ge k$,
respectively. Compactness gives a subsequence with
convergent $p$. For the limit $f=o(H)$ keep $C$
fixed at the positive tolerance which fails.
\end{proof}

\begin{lemma}[Holomorphic trials through sites]\label{i:through}
For a site with $|h|<1/2$ the function
\begin{equation}\label{i:trial}
 r(\zeta)=p+\rho\,\frac{h}{\tan h}\tanh(\zeta-u),
 \qquad |\Im\zeta|<1 ,
\end{equation}
with the quotient at zero set to one, is holomorphic
and real on the real axis. It takes the given value
at $\zeta=s$ and the value $p$ at $\zeta=u$.
For sites with $p\to p_0$ in $P$ and $\rho\to0$, the trials
converge uniformly to $p_0$ on any closed smaller
strip. All their positive-order derivatives, and
$\Im r(\zeta)/\Im\zeta$ off the ray, tend to zero
uniformly there. On \emph{each} such trial these
derivatives and this ratio tend to zero on right-hand
tails, while $r$ tends to a real limit.
\end{lemma}
\begin{proof}
Use $\tanh(ih)=i\tan h$. On a closed strip of width
less than $\pi/2$, $\tanh$ is bounded and tends
uniformly to $1$ on right-hand tails. Cauchy's
inequality on intermediate strips gives the
corresponding derivative estimates. The ratio of
imaginary parts is bounded by the supremum of
$|r'|$ on the vertical segment from the real
axis, by integration and reality on that axis.
For a single trial the right-hand limit is
$p+\rho h/\tan h$. In a family we can work in a
slightly larger compact box in the original
neighbourhood to include these real limits.
\end{proof}

Thus $\partial_{\Re r_k}F(s,r)$ can be formed with
$s$ fixed and \emph{then} tested along
\eqref{i:trial}. Differentiating the function
$F(\zeta,r(\zeta))$ in $\zeta$ would include
the variation in both arguments. Below we need
the independent derivative even when the value
of $r$ on the test varies.

\subsubsection{Which tests give estimates at the affine sites?}

There are two traps in using a trace. The delay in a
development could take us past time zero, and the
range of admissible collars could be different for
each trial. We choose an earlier start and use one
moving family in which \emph{all} the trials are
represented. For an individual ray the anchor stays
fixed and the starts go to infinity.

\begin{lemma}[Testing every affine site]\label{i:packet}
Let $H_{\rm lay}$ be the layout of a saturated flag with
its given free anchors, as in Lemma~\ref{a:fromflag}.
Use the free curves of
Construction~\ref{a:freecurve}. Take backgrounds
$c_j(r)$ analytic near a real centre $r_*$ and
real on the real slice at each dependent node.
Suppose a signed tree is a development and has
stationary freezing near $r_*$ in the senses of
Definitions~\ref{a:develops} and~\ref{a:freezing}.
Then on a smaller ordinary neighbourhood it
gives the following data.
\begin{enumerate}
\item At sites use the actual independent $r$
in the node formulas. Use the real base $p=\Re r$
held constant to measure speeds there. On the
active parts there are row functions of $(s,r)$
whose jets through each order $N$ have bound
$\exp(C_N H_i)$ and whose derivatives involving
a conjugate variable are damped. At the fastest
level the function is holomorphic.
\item At the joins the functions satisfy
\eqref{a:transition} with that same $r$ on both
sides, on each sufficiently thin fixed collar
and, after increasing $A$ for a given cutoff,
on a sufficiently thin whole flank. The base
threshold for growth, defects and fixed collars
precedes all requests in \textup{(F)} and \textup{(I)} of
Definition~\ref{i:sites}. For the assertions of this
lemma in \textup{(I)}, every index $n$ satisfying
the initial positivity conditions of
Construction~\ref{a:freecurve} is admissible.
This set of indices depends only on the flag
and the free anchors. It is independent of the
tree, the backgrounds and all finite requests.
The starting time on such a ray may depend on
all of these data and on $n$.
\item Every eventual assertion on
$\mathcal I_{H_{\rm lay}}(c,r_*)$ holds on the real rays
for all $r$ in a sufficiently small real box
in \textup{(F)} and \textup{(I)}. In particular it holds
throughout that box at all late real anchors.
\end{enumerate}
The ordinary neighbourhood in items 1 and 2
is common to the tree. In item 3 the box can
depend on the assertion. Extra ordinary slots
absent from the backgrounds may be held fixed
in a compact subset of the relevant domain.
\end{lemma}
\begin{proof}
Choose a compact real box $P$ about $r_*$
strictly inside the domain of the assertions
being used. Take the entire family of trials
\[
                 r(\zeta)=p+a\tanh(\zeta-\tau),
   \qquad p\in P,\quad a\in\mathbb R^{\dim r},\quad
                |a|\le a_0,\quad \tau\in\mathbb R .
\]
Take $a_0>0$ small enough that the images on
$|\Im\zeta|<1$ lie in one compact subset of
the ordinary domain. Their first derivatives
are uniformly bounded there. The dependent
composites $c_j(r(\zeta))$ are symmetric by
reality and have common holomorphic bounds
through the first derivative. This gives the
band inputs of Definition~\ref{a:bandinputs}
on the paths supplied by Lemma~\ref{a:makepaths}.
The family includes the trial~\eqref{i:trial}
through any site under consideration with
sufficiently small $|\rho|$.

\focus{The two choices of index filter.}
Take the maximum $k$ of the development and
freezing delays and the maximum of their base
thresholds and the geometric threshold of
Lemma~\ref{a:makepaths}. For item 3 take
the neighbourhood, delay and threshold witnessing
the chosen interior-filter assertion in
Definition~\ref{a:interior}(1). Intersect the
ordinary domain with that neighbourhood, and
include its delay and threshold in the two maxima.
For a whole-flank estimate first fix the compact
ordinary range and the requested side-filter
order, then include its delay and threshold.
These last choices are needed only for that
estimate.

In \textup{(F)}, to cover $u\ge-B$ use a path
window with left edge $-B-10k-1$ and initial
time $d=-B-10k$. Fix $A$ above the indicated
thresholds. We may work with $K_*=4$ and any
integer $N_{\rm path}>5$, with a fixed exponent
$2<K<4$. Index by all sufficiently late $n$
and all the trial parameters. The filter
requires $n\to\infty$ and imposes no condition
on the trial parameters. By Lemma~\ref{a:makepaths}
the paths have common constants and the initial
values and gaps tend to infinity on this filter.
Stage $k$ begins at $-B$.

In \textup{(I)}, fix any $n$ satisfying the
initial positivity conditions of
Construction~\ref{a:freecurve}. For the
chosen $A$ we can put the left edge sufficiently
far to the right to get the admissible paths
with this one anchor and all trial parameters
by the individual assertion of
Lemma~\ref{a:makepaths}. Let the initial time
$d$ tend to infinity, again imposing no
condition on the trial parameters. Values and
gaps diverge on this filter. An eventual bound
on the points at stage $k$ thus holds for all
the trials on a whole tail $u\ge d_0+10k$.
In particular larger thresholds or delays
for side orders may change the left edge
and starting time. The same $n$ works for
all of them. In both constructions the
filter is nontrivial, and a single application
to it fixes the active and collar margins
uniformly over the trial parameters.

\focus{Locating the site.}
At $u+ih$ the trial~\eqref{i:trial} gives the
specified $r$ and at $u$ it gives $p$. Thus
the complex node values and their logarithms
used to locate the site coincide. The change
in real background velocities at $u$ is
$O(|\rho|)$. Lemma~\ref{a:variation} gives
ratios of speeds tending to one at all levels,
irrespective of the complex height. At level
$i$ the site has $|h|w_i\le2$, so the trial
has $|h|w_i^{\rm trial}\le3$. Lemma~\ref{a:jets}
on this width and equality of the angles
improve the latter bound to $\pi/2+o(1)<2$.
We also need to exclude the next faster core
when $i$ is below the fastest level. Suppose
the trial point belonged to that core, tested
with a strictly larger active margin. Then
$|h|w^{\rm trial}_{i+1}\le\pi/2+o(1)$.
The speed comparison would give $|h|w_{i+1}<2$
at the site too. At level $i+1$ the two angles
would now both be available and equal. Thus
the site would lie strictly inside its excluded
core, contrary to its choice in the active part.
In this argument a phase at an uncontrolled
faster level is never required.
Thus we can use a slightly larger fixed
$K'<4$ and slightly larger active and
flank margins on the trial.
A fixed collar with margin $\varepsilon$
is covered by the trial collars at
$\varepsilon/2,\varepsilon,2\varepsilon$. Choose
$\varepsilon$ small enough that all three are
admissible. We may start with $K'$ above a
given compact subrange of $2<K<4$.
The common base threshold on the moving
tests already works at $K'$. The phases and
the jet weights~\eqref{a:prices} depend on the
complex node values, which have stayed the
same. This gives the bounds in \textup{(F)}
and \textup{(I)} as in Lemma~\ref{i:criterion}.

\focus{Forming a function of several variables.}
At a level $i$ evaluate the one live formula
of Definition~\ref{a:freezing} after forming
the nodes through $i$ from $(s,r)$ and setting
the faster slots to zero. Use this function for
all trials. Near a late site the formula reads
the total row for every balanced completion.
This is why the time and ordinary arguments
can be varied independently in taking jets.
It also identifies the value in the narrow
collar and side transitions of the test.
For each finite cutoff we use the reading
identities of just the parent and finitely
many children. Take a sufficiently small
margin so they apply together. At the slowest
join the sign of $\Im z_0$ is the sign of $h$.

The node map through $i$ is holomorphic in
$(s,r)$ there. For a free node, by
Lemma~\ref{a:jets} and Remark~\ref{a:higher},
each fixed derivative is bounded by its
modulus times a polynomial in $1+v_i$.
For a dependent node differentiate its
exponential formula. This multiplies the
node by a polynomial in derivatives of
its logarithm. Induction over indices up
to $i$ therefore bounds the jets of the
whole node map through any fixed order $N$
by a polynomial in $1+v_i+\max_{k\le i}U_k$.
Proposition~\ref{a:nesting} bounds this by
$\exp(C_N H_i)$. Compose
the live formula and its holomorphic comparison
at this site with that map. The chain rule
and Lemma~\ref{a:price} give the growth and
damping of item 1. No trial derivative has
replaced an independent ordinary derivative.
For each finite order we have the regularity
on an open neighbourhood required to take
those derivatives. The functions themselves
are fixed across all orders. At the top, use
the total root in the balanced node formula.
It is holomorphic locally by the whole-zone
condition and agrees with the live formula
there. This also proves agreement on overlaps.

For item 3 take the constant trials and
$h=0$. These points lie in the top core of
margin one eventually, since the top speed
tends to infinity. Both choices of starts
therefore give the asserted interior-filter
property on the real slice. Compact sets
in slots ignored by the backgrounds can
be included in the index by the widening
rule of Lemma~\ref{a:pulltest}.
\end{proof}

This argument obtains all the real tests from
the quantifiers of Definition~\ref{a:uniform}.
It does not assert that an arbitrary trace
controls every $C^2$ profile and every
independent pointwise perturbation of it.
No such implication is needed to start
the implicit induction.

\subsubsection{Starting on an affine graph}

For other uses of real algebras of functions with
quasianalytic asymptotic expansions see \cite{Speis,GKS}.
Here we specify the initial algebra at a chosen ordinary
centre. Changing that centre changes the neighbourhoods
on which equality of two expressions is required.

\begin{definition}[Initial source algebra]\label{a:source}
Fix a saturated flag with free anchors $x_n$ and
real ordinary space $W_{\mathbb R}$. Fix an
ambient ordinary centre $Y_{\rm src}\in W_{\mathbb R}$.
Let $L$ be its layout from Lemma~\ref{a:fromflag}
and $W$ the complexification of $W_{\mathbb R}$.
On the independent real inputs $(x,Y)$ take
the complex algebra generated by
\begin{itemize}
\item the real signed convergent expressions of
Definition~\ref{a:convergent}, including ordinary
real analytic germs at $Y_{\rm src}$ and the monomials
$m_a$ for \emph{all} real exponent vectors $a$,
\item $F(Z(x,Y),Y)$ for every uniform action
$(F,g)$ on $L$ at $Y_{\rm src}$ with ordinary space
$W$ in Definition~\ref{a:uniform}.
\end{itemize}
Use finite arithmetic and complex constants. Identify
two functions when there exist $n_0$ and an open
neighbourhood $P$ of $Y_{\rm src}$ such that they agree
as germs at $(x_n,Y)$ for every $n\ge n_0$ and
every $Y\in P$. The \emph{real source ring at
$Y_{\rm src}$} consists of all real-valued elements
of this algebra, with that same notion of equality.
\end{definition}

Equivalently we may use ordinary analytic functions,
signed monomials and uniform actions, allowing
analytic changes of ordinary inputs and complex
conjugates on the real slice. Indeed, by
Corollary~\ref{a:elementaction}, the factor $G$
of \eqref{a:elementaryformula} evaluated at the
positive monomials is an action. For the changes
of inputs and conjugates use
Lemmas~\ref{a:project} and~\ref{a:reflectaction}.
In particular a real part can always be taken.

The source ring contains expressions in the old
coordinates of Theorem~\ref{s:initial}. It need not
contain every free coordinate as a function. A free
coordinate has no assumed exponential identity.
The initial logarithmic conversions ensured that it
never occurs \emph{linearly} in the old coordinates.

\begin{theorem}[The affine starting case]\label{a:affine}
Fix a saturated flag with free inputs $x$ and a
real affine state $Y=S(r)$, where the independent
ordinary centre is $r_*$ and the ambient ordinary
centre is $S(r_*)$. Generate an algebra by ordinary
analytic germs of $r$ and the functions of
Definition~\ref{a:source} at $Y_{\rm src}=S(r_*)$
evaluated at $(x,S(r))$.
\begin{enumerate}
\item Every partial derivative in $x$ or $r$ of an
element belongs to this algebra.
\item Each element has a signed tree at the sites of
Definition~\ref{i:sites}, using the backgrounds
$h_j\circ S$ and the state $S(r)$ at all levels.
The fixed-collar and whole-flank transitions and
the jet bounds of Lemma~\ref{i:packet}(1)--(2)
hold, with a holomorphic root. A real
element may use a conjugation-symmetric tree.
\item \emph{Change of flag.}
Suppose a second saturated flag has affine state
$\widehat Y=\widehat S(\widehat r)$ and there is a
faithful rate map $R$ from the original layout
to this receiving layout. Let $\pi$ be analytic
near its ambient ordinary centre, with
$\pi(\widehat S(\widehat r_*))=Y_{\rm src}$.
For a specified source generator with formula
$G(Z,Y)$ the receiving formula is
\[
   G\big(\widehat Z_\iota(\widehat x,\widehat S(\widehat r)),\,
           \pi(\widehat S(\widehat r))\big).
\]
The following hold for these formulas and their
finite sums and products with ordinary analytic
germs of $\widehat r$.
\begin{enumerate}
\item The resulting expressions belong to the
receiving algebra and satisfy items 1 and 2 there.
\item For each expression there is a real box
about the new parameter centre on which the
following holds for every late free anchor.
At the anchor and every parameter value in
this box the expression is analytic in all
independent free and ordinary inputs.
When the free inputs follow the curve through
that anchor, the top row agrees with the
expression as a germ in complex time and
the ordinary parameters at time zero.
\item In particular, the conclusions hold with
unchanged node formulas when the free anchors
are the interleaving of $x_n$ and
$x_{k_n}+\Delta_n$ for any $k_n\to\infty$ and
$\Delta_n\to0$. The indices may repeat.
Here the node map is the identity. The conclusions
also hold for the ordered node inclusions of
a tower of saturated flags as in
Definition~\ref{e:tower}. These inclusions
are faithful and keep free nodes free.
\end{enumerate}
\end{enumerate}
In item 3 one ordinary neighbourhood and one tree
work for the entire receiving sequence. They
may depend on the specified expression and
the receiving data.
\end{theorem}
\begin{proof}
By Lemma~\ref{a:project}, the projection of each
uniform action under a faithful map with an
ordinary substitution is again a uniform action.
The exponents of monomials extend by zeros.
We can therefore give the proof once on the
receiving layout. Write $c_j=h_j\circ S$ for
the backgrounds there. They are real on the
real slice. Denote the ordinary argument of
an action by $y_{\rm in}(r)$, analytic at $r_*$ and
taking it to the given centre.

\focus{Actual values and germs.}
Apply the action first with geometric variable
$r$ and backgrounds $c_j$, leaving the original
ordinary slots $y$ \emph{independent}. Use
Lemma~\ref{a:tracegerm}(1) to obtain analyticity
of the total displaced formula around zero
displacement, eventually on the interior filter.
Lemma~\ref{i:packet}(3), with $y$ included
as extra constant slots, gives this analyticity
on the late real rays uniformly on smaller boxes.
In particular take $y=y_{\rm in}(r)$. The node projection
has a linear right inverse, obtained by extending
a shift by zeros. The shifts of $y$ are arbitrary.
Consequently the original $F$ is analytic at
these projected inputs in every one of its own
slots, even when $y_{\rm in}$ is not surjective. Composing
the analytic germ there with the real node
formulas gives analyticity in \emph{all} independent
free and ordinary arguments.

Next substitute $y=y_{\rm in}(r)$ and set the shifts to
zero in the displaced tree. Pullback gives a
jet trace by Lemmas~\ref{a:exactcalc}
and~\ref{a:pulltest}. This supplies the tree used
in item 2. Its root agrees with the substituted
total formula eventually on the interior filter,
and hence on the real rays by
Lemma~\ref{i:packet}(3). On the ray this gives
agreement on a real open neighbourhood in
$(u,r)$, taking a slightly earlier time and a
slightly larger box if needed. Both germs there
are analytic. Their complexifications thus agree
in $(s,r)$. Equality of \emph{different} trees
on arbitrary complex points is unnecessary.
Their real germs come from the same total
function.

\focus{One tree for the entire expression.}
So far we have trees for the generators on the
receiving layout. For elementary factors use
Lemma~\ref{a:elementary}. Before restricting
to sites, take all sums and products there by
Lemma~\ref{a:arithfull}. For conjugation use
Lemma~\ref{a:reflectaction} and conjugate the
ordinary coefficients of elementary factors.
If the resulting function is real on the real
slice, average the tree with its reflection.
The backgrounds are real there, so reflection
preserves the same layout tests and exchanges
the sides, as in the proof of
Lemma~\ref{a:reflectaction}. This gives a
symmetric signed tree. Now apply
Lemma~\ref{i:packet}(1)--(2) once to the
combined tree. The transitions, regularity
and mixed jets hold also on every sufficiently
late individual ray.

Here is the derivative calculation. If $\partial$ is
one independent real direction, derivatives of the
free nodes are constants. Compute the remaining
derivatives in increasing order of size from
\[
         \partial z_j=z_j
           \left(\sum_{k<j}A_{jk}\partial z_k+
                          \partial h_j\right).
\]
After each use, replace the factor $z_j$ by the signed
monomial $m_{-A_j}$ times $e^{h_j}$. This proves
admission of all the velocities in the source algebra,
including velocities of new nodes in an enlargement.
Use $\partial m_a=-m_a\,a\cdot\partial z$.
For a uniform action multiply its slot derivatives
from Lemma~\ref{a:line} by these velocities and the
ordinary velocities, and sum. Every derivative is
again an expression of the same kinds. Repeating
the calculation treats any finite order. At
each late real input Lemma~\ref{a:tracegerm}(1)
and Lemma~\ref{i:packet}(3) give an analytic
germ of the original total function in all its
slots. The chain rule just used differentiates
that germ. It imposes no upper bound on the
velocities of the nodes.

\focus{Interleavings and towers (item 3c).}
Lemmas~\ref{s:stable} and~\ref{a:fromflag}
give the receiving layout on the interleaving
for every $k_n\to\infty$, with identity rate map.
For the additional samples use ordinary values
with the same limit as the original ones.
The quantifier in Definition~\ref{a:uniform}
includes this one layout for the entire interleaving.

For a width insertion, Lemma~\ref{s:width}
gives the ordered inclusion and preserves the
old dependent rows by extending them by zeros.
Thus its rate map is faithful, as is a composite
of such maps.
For any tower of saturated flags we can deduce
both faithfulness and preservation of free nodes
from the ambient node identities.
A dependent node is everywhere positive.
A free node is a linear coordinate taking
both signs, also after composition with
the surjective projection. The identities
hold everywhere by real analyticity, so the
inclusion preserves both kinds of nodes.
For an old dependent node, take logarithms
in its identity and subtract the two formulas.
The backgrounds are bounded at the new anchors.
If the new row differed from the extension of
the old row by zeros, a nonzero linear combination
of the new nodes would be bounded there. This
contradicts their strict order and divergence.

In both cases the real values come from the same
total formulas. The finitely many generators
in any expression allow a common ordinary
box and a common initial index for individual
validity. If a projection preserves the
ambient node identities and $\pi$ is its
ordinary component, the receiving formula
is the original ambient formula pulled
back by that projection. This also gives the
pullback on the graph whenever its state
projects to the old state.
For an arbitrary rate map item 3 concerns
the specified total expressions. Two expressions
agreeing just as germs at the old inputs need
not agree at unrelated projected inputs.
\end{proof}

\begin{example}[The starting graph for the running equation]\label{i:affineexample}
In~\eqref{i:model} take the identity state
$Y=(r,t)$ at the ordinary centre $(0,0)$.
In the independent variables $(x,r,t)$ the two
functions are
\[
             \Phi=t-r-e^{-z_1}, \qquad F=e^{z_1}(t-r),
             \qquad z_1=e^{x+t}.
\]
At level 1 the tree of $\Phi$ has child $t-r$ at
zero and child $-1$ at one. The tree of $F$ has
just the child $t-r$ at exponent $-1$. These
children pass unchanged through level zero.
Varying $t$ on the affine graph gives
\[
        \partial_t\Phi=1+z_1e^{-z_1},
        \qquad
        \partial_t F=e^{z_1}\big(1+z_1(t-r)\big).
\]
Here $z_1=e^t e^{z_0}$, so even the large
velocity $\partial_t z_1=z_1$ is an ordinary factor times a signed
monomial. This exhibits the derivative closure
in Theorem~\ref{a:affine}(1). We still have all
three independent real arguments, and
$\partial_t\Phi\to1$ at the base. When we solve
for $t$ the negative edge of $F$ will contribute
the constant one.
\end{example}

Corollary~\ref{i:affinesites} uses this theorem with
the same affine state at every level. It identifies
exactly which state, derivative and monomial trees
are available before the first implicit solve.

\observation{The derivative of a transfer in one of its
own slots has a bounded central value. The derivative of
the same transfer along the flag may contain large
monomials. The signed trees accommodate them.}

\source{Hilbert16/Flags/UniformAction.lean}
\source{Hilbert16/Flags/Intrinsic/Source.lean, Inputs.lean}
\source{Hilbert16/Flags/Intrinsic/AxisRegistry.lean}

\subsection{Verifying the passage formulas}\label{a:passagechecklist}

\subsubsection{Auxiliary estimates for explicit formulas}

Of the two kinds of estimates in this subsection,
\hyperref[intro:main]{Theorem A} uses only those
on moving tests.
These give a uniform action by Lemma~\ref{a:certify}
and hence the affine starting case just proved.
The right-hand column of Table~\ref{a:jointmatrix}
is a supplementary result for the passage formulas.
It is not used in the proof of Theorem~A.

\focus{Reading this subsection for Theorem A.}
Read the common and moving-test clauses of
Definition~\ref{a:jointaction}, the corresponding
column of Table~\ref{a:jointmatrix}, and
Lemma~\ref{a:certify}. You may skip
Definitions~\ref{a:inputs} and~\ref{a:pointwise}
and the material from Lemma~\ref{a:jointtest}
through Lemma~\ref{a:smoothclosure}. The argument
on implicit graphs resumes in Section~\ref{a:implicit}.

We include the supplementary estimates because they
allow slightly different geometric inputs to be used
to locate a region and to evaluate an endpoint.
Lemma~\ref{a:jointtest} shows how to restrict such
formulas to smooth curves. Lemma~\ref{a:smoothclosure}
shows that the same estimates survive projections,
differentiation and composition. We prove these
estimates for the models of
Theorem~\ref{t:supply}(1) on the same trees as
the estimates on moving tests.

There is a separate use of smooth profiles in
the induction on implicit graphs. There the
ordinary inputs on \emph{opposite sides of a
join} can differ. The induction starts with the
estimates at independent inputs in
Theorem~\ref{a:affine}(2). At each solve we use
the estimates on the previous graph to construct
a profile on the new one. No extra estimates for
the generators of the source algebra are assumed.

\begin{definition}[Smooth geometric inputs]\label{a:inputs}\label{a:smoothinputs}
A smooth geometric input has the following data.
\begin{enumerate}
\item The receiving layout $H$ comes from a
saturated flag with free anchors $\widehat x_n$
by Lemma~\ref{a:fromflag}. Its filter is the tail
filter of this sequence. When testing an action
on $L$ we use an arbitrary faithful map $L\to H$.
There is no condition relating the anchors of
$H$ to those of $L$.
\item Let $X$ be the complex space of geometric
ordinary inputs and $Y_*$ its centre. A real
slice for this test is $Y_*+X_{\mathbb R}$, where
$X_{\mathbb R}$ is a real form, so
$X=X_{\mathbb R}\oplus i X_{\mathbb R}$ over
$\mathbb R$. For a complexified real flag one
can take its given real coordinates. In general
any choice of real form is allowed.
The dependent backgrounds $h_j$ are holomorphic
near $Y_*$. A reference profile $Y^\circ$ as in
Definition~\ref{a:reference} has values on the
slice for real $u$, with
\[
     h_j(Y^\circ(u))\in\mathbb R
     \quad(j\text{ dependent}),\qquad
     \bar\partial_sY^\circ(u)=0 .
\]
It and its first two derivatives are bounded
on the required widths. The free curves through
$\widehat x_n$ are those of
Construction~\ref{a:freecurve}.
\item At level $i$ the point $s=u+ih$ is on the
active part, including the whole zone at the fastest
level, or on the indicated collar or flank at a
join. The margins are as in Section~\ref{a:places},
with $2<K<4$. A constant $C\ge0$ is part of the
test data. The actual ordinary input $Y$ is any
point of the domain such that
\[
                   |Y-Y^\circ(s)|\le C |h|^8 .
\]
All estimates are uniform over these choices of
$Y$ for each fixed $C$.
Together $Y$ and the nodes through $i$ computed
at $Y$ by~\eqref{a:pathrow} are the geometric
input at $i$. For $j>i$ dependent with $c(j)\le i$
they also determine $U_j$. At a join the two
levels use the same $Y$, each with the nodes
available to it.
\item The reference profile determines the real
speeds and the sides and collars. The \emph{actual}
geometric input of item 3 determines all phases
and damping weights.
\end{enumerate}
\end{definition}

The real form is data of a smooth sequence test only. It
imposes no reality assumption on the maps $c_j$ of
Definition~\ref{a:uniform}. For a fixed choice of
those maps we take $h_j=c_j$. If there is no
compatible reference profile, there are no such
smooth sequence tests for that choice. For example, a
dependent background identically equal to $i$
cannot be real on a reference ray.

By Lemma~\ref{a:room} a slight
enlargement of the margins accommodates the change
to $Y$. Each background at $Y$ has imaginary part
$O(|h|)$ by bounded differentiation and reality on the
ray. Even the indicated small perturbation can
change the modulus of a \emph{faster} dependent node
by an unbounded factor.

\begin{definition}[Development with frozen jets in independent inputs]
\label{a:pointwise}
Fix the enlarged flag, free family and backgrounds
of Definition~\ref{a:inputs}. Allow additional ordinary
arguments on polydiscs, independent of the geometry.
Choose an initial level $i_0$ between $0$ and the
fastest level, inclusive.
A tree gives a \emph{development with frozen jets in
independent inputs} if the following conditions hold.
\begin{enumerate}
\item Each row at level $0\le i\le i_0$ has local smooth representatives
in the independent node slots through $i$, the geometric
ordinary variable $Y$ and the additional arguments. They
agree on the dependent identities. At every admissible
active input their jets in all these variables satisfy
Definition~\ref{a:frozen} to every finite order.
In particular the size bound is $\exp(CH_i)$.
The root of a full tree is holomorphic. The leaves are
holomorphic on one common connected ordinary domain.
If $i_0$ is below the fastest level, impose on the
initial row the regularity and weights of $i_0$.
\item At a common input on a join require
\eqref{a:transition} for every cutoff on fixed collars
and on whole flanks as in Definition~\ref{a:development}.
Require the same additional arguments on both sides.
For a \emph{concentrating} tree require also convergence
of each central row to its common central leaf on the
active part.
\item With the thresholds of Definition~\ref{a:development},
the estimates hold in \textup{(F)} and \textup{(I)}
of Definition~\ref{a:request}. All estimates,
including the starting times on a fixed individual ray,
are uniform on compact subsets of the ordinary domains
and over the profiles and perturbations with given
bounds in Definition~\ref{a:inputs}(2)--(3).
\end{enumerate}
\end{definition}

Differentiation in this definition keeps the slots
independent, including dependent node slots that have
values prescribed by a node identity. The use of
holomorphic comparisons with small jet errors is
related to almost-analytic extension
\cite{Dynkin,MelinSjostrand}. To get a
one-variable development we substitute a test curve
and control the derivatives of the substitution.
Lemma~\ref{a:jointtest} gives the precise rule.

\subsubsection{A sufficient criterion for the passage formulas}

We give a checklist for proving that a particular formula
is a uniform action. It includes useful extra estimates
for smooth sequence tests and central rows. The real algebra
in Definition~\ref{a:source} uses Definition~\ref{a:uniform}
itself. Table~\ref{a:jointmatrix} separates the
conditions by the two kinds of test.

\begin{definition}[Joint estimates for an action]\label{a:jointaction}
Let $L,W,y_*,F,g$ be as in Definition~\ref{a:uniform},
with $W$ finite-dimensional and with its usual real
scalars. The pair $(F,g)$ is a \emph{joint action}
if the following conditions hold.
\begin{enumerate}
\item[(Q)] \emph{Domains and quantifiers.}
For every choice of receiving data in
Definition~\ref{a:uniform}(1)--(2) there exist a
full tree with total rows and leaves, its row
formulas and a product $J$ of open polydiscs
about $(Y_*,y_*,0)$ in $V\times\mathcal P_H(V)$.
These choices precede all the following tests,
profiles, cutoffs and jet orders.
\begin{enumerate}
\item \emph{Moving tests.}
There exist a stage $k$ and a base threshold
$A_0$ for the entire tree. For every $A\ge A_0$
the moving estimates in (U1)--(U5) hold at
stage $k$ on every moving family over every
nontrivial filter, for all admissible $B,K_*,K$
including every $2\le K\le K_*$, and every band
input in $J$ as in Definition~\ref{a:bandinputs}.
The side-filter estimates in (U4) have separate
delays and thresholds.
\item \emph{Smooth sequence tests.}
If $H$ is as in Definition~\ref{a:inputs}(1),
the smooth estimates in (U1)--(U5) hold on every
test of that definition with the receiving
backgrounds $h_j=c_j$. The tree is the same
for every choice of real slice and compatible
profile. The estimates have the uniformity
of Definition~\ref{a:pointwise}(3) in both
\textup{(F)} and \textup{(I)}. In particular
the base threshold may depend on a compact
subrange of $2<K<4$. On compact ordinary
sets the estimates are uniform for the given
bounds on profiles and perturbations. In
\textup{(I)} one initial ray index works for
all finite requests.
\end{enumerate}
\item[(U1)] \emph{Actual function.}
On the interior filter of the extended ordinary space
the total root eventually equals the first function
in~\eqref{a:actionshift}.

\emph{Moving tests.} The root is eventually analytic
in all independent inputs on the entire fastest zone.

\emph{Smooth sequence tests.} Both analyticity and equality
to~\eqref{a:actionshift} hold eventually throughout
the fastest zone, with independent shifts.
Taking the prescribed displaced function itself
as total root fulfils (U1) as soon as the
stated analyticity holds.
\item[(U2)] \emph{One tree.}
The tree for both tests is legal on $J$ and clean.

\emph{Moving tests.} For every sufficiently small
fixed active margin, each total row with path nodes
and a variable ordinary input is eventually jointly
$C^1$ near the tested points in time and that ordinary
input. Here the ordinary input can vary independently
of the one used to form the path nodes.
\item[(U3)] \emph{Bounds and jets.}

\emph{Moving tests.} In the notation of
Definition~\ref{a:bandinputs} set $\widehat z=z(s)$
and write $o_\nu(s)=((Y,y),(\widehat d,\eta_X,\eta))$.
Use $\widehat z$ and $Y$ for the weights before
adding any displacement in~\eqref{a:actionshift}.
Each row has the stationary
formulas of Definition~\ref{a:freezing}, with the
reading identity for \emph{all} balanced completions
of nearby lower inputs. The growth, agreement and
damped jet bounds hold on the active parts for
every sufficiently small fixed active margin and
then for every finite jet order. The constants
and rates can depend on the family, band input,
margin, row and order. They must work uniformly
over the eventual set of members and over the
active points on each such member. The evaluated row
has the active growth and Cauchy--Riemann defect
bounds of Definition~\ref{a:develops}.

\emph{Smooth sequence tests.} For the weights use
the perturbed $Y$ and the resulting node values
of Definition~\ref{a:inputs}(3), again before
adding the displacements. Every row has the
representatives and independent jet estimates
of Definition~\ref{a:pointwise}(1).
\item[(U4)] \emph{Transitions and orders.}
In~\eqref{a:transition} the two sides have the same
input. The transition holds at every row and every
real cutoff.

\emph{Moving tests.} The narrow-filter estimate in
Definition~\ref{a:develops}(2) holds at the stage
of (Q). On the side filter for each compact subset
of $J$ the remainder has the prescribed order, and
each term on edge $t$ has every order $b<t$, as in
Definition~\ref{a:develops}(1). For each such side
estimate its prefactor, delay and threshold precede
the moving family. They may depend on the row,
compact set and order.

\emph{Smooth sequence tests.} The fixed-collar and whole-flank
estimates of Definition~\ref{a:pointwise}(2) hold.
\item[(U5)] \emph{Limit.}
The two central leaves equal $g(y+\eta)$ on $J$.
Each central row differs from this function by
$o(1)$ on the active part for every sufficiently
small fixed active margin. The range of margins
precedes the tolerance.

\emph{Moving tests.} This is the convergence of
Notation~\ref{a:calculusdata}(2) at the $k,A_0$
of (Q).

\emph{Smooth sequence tests.} This is concentration as
in Definition~\ref{a:pointwise}(2).
\end{enumerate}
\end{definition}

\begin{localtable}
\small
\centering
\renewcommand{\arraystretch}{1.25}
\begin{tabularx}{\linewidth}{@{}l
 >{\raggedright\arraybackslash}X
 >{\raggedright\arraybackslash}X@{}}
\toprule
 & Moving tests & Smooth sequence tests\\
\midrule
(Q) & Arbitrary receiving layouts.
Fix $k,A_0$ before $K_*$, $K$ and the
families. & Receiving layouts in
Definition~\ref{a:inputs}(1).
Use \textup{(F)} and \textup{(I)} for
compact subranges of $2<K<4$.\\
(U1) & Root equality on the interior
filter. Analyticity on the entire
eventual fastest zone. &
Equality and analyticity on the entire
eventual fastest zone.\\
(U2) & Joint $C^1$ regularity with the
ordinary argument varied separately
from the path nodes. &
The same clean, legal tree, with local
representatives in (U3).\\
(U3) & Stationary freezing and reading for
all balanced completions. Control also the
evaluated time defect. &
Frozen jets in the independent inputs
at the perturbed point.\\
(U4) & Narrow collar and side filters.
Individual term orders on the side filter. &
Every sufficiently thin fixed collar
and a sufficiently thin whole flank.\\
(U5) & Central convergence on the
active parts at stage $k$. &
Central convergence on the active
parts in \textup{(F)} and \textup{(I)}.\\
\bottomrule
\end{tabularx}
\caption{In Definition~\ref{a:jointaction} both columns
use the same tree and the same displaced central value.
The left column gives a uniform action and suffices
for Theorem~A. The right column gives the
supplementary estimates of Theorem~\ref{t:supply}.}
\label{a:jointmatrix}
\end{localtable}

\begin{lemma}[Verification of a uniform action]\label{a:certify}
A joint action is a uniform action. It suffices
to assume the common tree and domain conditions,
the interior-filter and central-leaf identities,
and the moving and side-filter estimates. No smooth
estimate is needed. Also, for the individual
term orders in (U4) it suffices to prove the
side transitions at every real cutoff.
\end{lemma}
\begin{proof}
\focus{Individual orders.}
For an edge $t$ and $b<t$ pick $d\in(b,t)$
with no edges in $(d,t)$. Subtract the transitions
at $d$ and $t$. Their difference is the single
term at $t$, of size $O(e^{-d R_i})$ on the
side filter. This implies the order $b$. In
particular the delay and threshold need only
cover the two side transitions.

\focus{Verification of the trace.}
Legality, the side estimates of (U4) at each
row, and the moving tests in (U1)--(U4)
give the three parts of a development. For the
tests, (U3) gives active regularity, (U4) the
narrow estimates, (U2) joint regularity and
(U1) top analyticity. The stationary part of
(U3) and the common choices in (Q) give
freezing for the whole tree. Together with
cleanness from (U2) this gives resolution
with jets on $J$. The identities
in (U1) and (U5) give exactly the two
equalities of Definition~\ref{a:jettrace}
for the displaced pair. We made no restriction
on the data of Definition~\ref{a:uniform}(1)--(2).
\end{proof}

\subsubsection{From pointwise estimates to estimates along curves}

A holomorphic function can have a nonholomorphic restriction
to a smooth profile. For instance the ordinary coordinate
function $Y$ becomes $h^2$ on the profile $Y(u+ih)=h^2$.
In (U3) the input $Y$ is independent when taking jets.
We now specify when these jets also control derivatives
along a test.

\begin{lemma}[Joint estimates and restriction to a test]\label{a:jointtest}
At level $i$ form the free nodes through $i$ from $s$ and
the dependent nodes through $i$ from $s,Y$. Keep $s$,
$Y$, the ordinary inputs and the shifts independent.
At each admissible input the resulting row of a
development as in Definition~\ref{a:pointwise} has
mixed real jets through any fixed order $N$
bounded by $\exp(C_N H_i)$. Every derivative involving
a conjugate variable is damped at that input.

Suppose now that the ordinary inputs, including $Y$
and the shifts, are given by $C^1$ functions on a test,
with admissible values, first derivatives bounded by
$\exp(C H_i)$ and $\bar\partial_s$ derivatives damped
at level $i$ with the weights of the actual input.
Suppose these conditions hold on each
active part, in \textup{(F)} and \textup{(I)}, and use the same
inputs on both sides of each join. Then the restriction
is a development in the sense of
Definition~\ref{a:development}. Cleanness and
concentration, if present, are preserved. In particular
both properties hold for a joint action. The corresponding
jet estimates hold through order $N$ if the inserted
functions satisfy these bounds through order $N$,
with damping for every derivative involving a conjugate
variable.
\end{lemma}
\begin{proof}
The free curves through $i$ are holomorphic there.
For a free $k\le i$, $|h|w_k$ is bounded.
Apply Lemma~\ref{a:jets} and Remark~\ref{a:higher}
at level $k$ with a constant profile, since the free
logarithm and its speed are independent of $Y$.
At each fixed order the derivatives of a free node
are bounded by its modulus times a fixed polynomial
in $1+v_i$. To form the dependent nodes use
\eqref{a:pathrow} in increasing order. A derivative
of the exponential is its value times a polynomial
in derivatives of its argument. All background derivatives
of fixed order are bounded on smaller compact sets.
Thus the resulting jets cost at most a polynomial in
$1+v_i+\max_{k\le i}U_k$, bounded by $\exp(C_N H_i)$
by Proposition~\ref{a:nesting} and the perturbation
estimates of Section~\ref{a:near}. This computation
uses only the \emph{value} of the geometric profile
at the point. The node map in the independent variables
is holomorphic there. Lemma~\ref{a:composejet} gives
the first assertion.

Apply the same lemma to the stated substitution.
It gives continuous differentiability and the required
defect along the test. At the fastest level the list
of weights is empty, so the restriction is holomorphic
on the interior of the whole zone. The common inputs
preserve the transitions and concentration by evaluation.
This proves the second assertion. For joins with
different ordinary inputs on the two sides we will
instead prove the transition on the graph in
Section~\ref{i:transportchapter}.
\end{proof}

\focus{Concentration on one trial.}
Restrict a clean tree as in Lemma~\ref{a:jointtest}.
Take a common trial for the two central leaves with
values in a fixed compact subset of their domain.
Choose the finitely many positive cutoffs of
Corollary~\ref{a:cleanrecover}. Fix $A$ for which
Hypothesis~\ref{a:testdata} and the whole-flank
estimates at these cutoffs hold. The corollary
then gives, for each sufficiently small fixed active
margin, convergence of every central row to the
common leaf along this trial, with error
$o(U_0^{-N})$ for every integer $N\ge0$. Thus on this trial
concentration follows from the whole-flank
transitions. The concentration requirement of
Definition~\ref{a:pointwise}(2) concerns
\emph{all} admissible perturbed inputs.

The arithmetic of Lemma~\ref{a:arithmetic} and the
operations proved next can be performed before
restricting to a curve. Their transitions use
common inputs and the uniform bounds. For the
frozen jets we differentiate the lower
representatives in independent variables.

\subsubsection{Calculus on smooth sequence tests}\label{a:smoothcalculus}

\begin{lemma}[Holomorphic operations]\label{a:holop}
Let $F_1,\ldots,F_k$ have clean concentrating developments
in the sense of Definition~\ref{a:pointwise} at the
same geometric inputs, and limiting ordinary
values $g_1,\ldots,g_k$. Let $G$ be holomorphic near the
tuple of limiting values at the centre. After shrinking
the ordinary domain, $G(F_1,\ldots,F_k)$ has a clean
concentrating development with frozen jets and limiting
value $G(g_1,\ldots,g_k)$.
\end{lemma}
\begin{proof}
Use induction on depth. At depth zero take the ordinary
composition. At level $i$ collect the vector of children
$C_t=((F_l)_t)_l$ using the union of the supports, with
missing entries zero. The new child at exponent
$b\ge0$ is again the sum~\eqref{a:collection},
\[
 \sum_{\substack{k'\ge0,\ t_1,\ldots,t_{k'}>0\\
                    t_1+\cdots+t_{k'}=b}}
 \frac{1}{k'!}D^{k'}G(C_0)
                [C_{t_1},\ldots,C_{t_{k'}}] .
\]
When $k'=0$ this is $G(C_0)$ at exponent zero.
The positive indices come from the union of the supports.
They have a positive minimum if there are any. Thus only
finitely many terms occur below any fixed bound on $b$.
The induction hypothesis constructs the developments of
the derivatives of $G$ at the vector of central children.
Multiply their scalar components by the indicated signed
children and sum by Lemma~\ref{a:arithmetic}. The
central child is clean and concentrating. The other
children need no sign constraint.

For the estimate at a join let $F=(F_1,\ldots,F_k)$.
Use Taylor's formula about $C_0$ with its remainder on
a compact subdomain of the holomorphic domain of $G$.
Both $F$ and $C_0$ lie there, by concentration and a
shrink of the ordinary box. The Taylor remainder after
degree $m$ is at most $C_m e^{-(m+1)\sigma R_i}$ by
Lemma~\ref{a:precision}. For any specified cutoff $d$
first take $(m+1)\sigma>d$, then expand the differences
in the polynomial part sufficiently far. Lemma~\ref{a:arithmetic}
or the same finite product estimate permits discarding
terms of total exponent greater than $d$. This proves
the transition with the displayed children. The chain
rule, local bounds for
derivatives of $G$, and Lemma~\ref{a:wirtinger} give the
growth and frozen estimates. Concentration is preserved
by continuity on the compact subdomain.

The domain chosen for $G$ works for all its derivatives.
The base threshold covering the finitely many central
inputs also covers growth and fixed-collar transitions
under sums and products. Lemma~\ref{a:finite} therefore
applies to every coefficient in~\eqref{a:collection}.
\end{proof}

In particular the reciprocal has the children
computed in Example~\ref{a:reciprocal}. Here the
denominators stay away from zero uniformly over
the allowed perturbations of the geometric input.

\subsubsection{Differentiating in independent slots}\label{a:cauchy}

Introduce extra ordinary slots $\omega$ that do not enter
the geometry, in particular the dependent logarithms.
Use estimates locally uniformly on compact sets in these
slots, with one tree and fixed supports. Require the
root to depend holomorphically on $\omega$ throughout
the indicated small polydisc. Some lower rows may be
only smooth in $\omega$. The following rules avoid any
need to differentiate the remainders of their expansions
in $\omega$.

\focus{Starting partway down a tree.}
The rules in this section also apply to a subtree whose
first row is at level $i<q-1$. That row need only be
smooth with frozen jets in the variables of its level.
For Cauchy's formula it must be holomorphic in the
\emph{independent slots} integrated around. Keep the
original flag and hence all the damping weights at $i$.
In the proofs, holomorphy in the other inputs is inherited
wherever it is present. In particular we retain it at
the root of a full tree and at every leaf. This distinction
will matter when we solve for a passage endpoint using
smoothly truncated coefficients.

\begin{lemma}[Cauchy integration]\label{a:average}
Let a tree satisfy Definition~\ref{a:pointwise},
with ordinary slots $\omega$ absent from the geometric
inputs and all node identities. Integrate in $\omega$
on a fixed product of circles $\mathcal C$ in
its domain, with a continuous density. The
integrated tree still satisfies Definition~\ref{a:pointwise}
in all remaining variables. If it was concentrating,
the new limit is the integral of the old limiting
function. The density may also have a factor
$P(\omega,y)$ holomorphic on a neighbourhood of
$\mathcal C$ times the remaining ordinary domain.
It suffices to have the stated input estimates
on a finite cover of $\mathcal C$ by ordinary
polydiscs in $\omega$, with the same tree and
agreement on overlaps.
\end{lemma}
\begin{proof}
Integrate each row and leaf on the same contour.
The phases in \eqref{a:transition} are independent
of $\omega$ and each cutoff sum is finite, so integration
commutes with the prescribed approximation. Compact
uniformity bounds the error by its previous supremum
times a finite constant. The weights are independent
of $\omega$.

There is a point about choosing representatives for
the integral. Two lower formulas may agree only on
the locus of the dependent identities. Precompose
each with the holomorphic map which keeps the free
nodes through $i$ and the ordinary variables and
recomputes the dependent nodes through $i$, in
order, by \eqref{a:pathrow}. It fixes that locus.
By local equality there, the resulting formulas
agree as open germs. At a test input every fixed
jet of the map is bounded by a polynomial in
$1+\max_{k\le i}U_k$. Indeed each derivative of
an exponential is its value times a polynomial
in the derivatives of its argument, and the
backgrounds have bounded jets on smaller boxes.
Section~\ref{a:zones} bounds this polynomial by
$\exp(CH_i)$. By Lemma~\ref{a:composejet} the new
germs have the required estimates. In particular
these estimates are independent of which original
extension is used off the locus.

At a fixed lower input we can now cover the compact
contour by finitely many patches carrying the agreeing
germs and use a common smaller lower neighbourhood.
Equivalently, integrate the representatives with a
nonnegative partition of unity in the contour variable
alone. Derivatives in the remaining variables do not
hit this partition. Differentiation under the
integral therefore gives the growth
bounds and the conjugate estimates of
Lemma~\ref{a:wirtinger}. For the actual root integrate
the given holomorphic formula in its independent inputs,
leaving all its independent shifts free. The recomputation
above is used only to choose representatives for the jet
bounds. Holomorphy of the resulting root and leaves
follows by differentiation or Morera's theorem. Apply uniform convergence
under the integral to the central rows.
\end{proof}

In particular the integral with the usual Cauchy
differentiation kernels represents any derivative of
the root in the independent slots near their centre.
It has the corresponding derivative of the limiting
germ as its central coefficient. The domain of the
remaining variables can be chosen first and then kept
for any finite list of derivatives. We use no
term-by-term differentiation of a divergent series.

\begin{lemma}[Substitution in independent slots]\label{a:insert}
Work in a fixed geometric family. Let $F(z,y,\omega)$ and
the entries of $\mathcal B(z,y)$ have clean
concentrating developments as in Definition~\ref{a:pointwise}
starting at the same level. Assume $\omega$ is absent
from the geometry, $F$ is holomorphic in $\omega$ on the
whole slot polydisc, and the limit of $\mathcal B$
at the centre is interior to this polydisc.
Then $F(z,y,\mathcal B(z,y))$ has a clean
concentrating development with frozen jets
in the remaining independent inputs.
Its limit is the ordinary substitution of the two
limiting germs.
\end{lemma}
\begin{proof}
Around the limiting vector at the centre take a
polytorus with positive radii inside the $\omega$-domain.
On shrinking the ordinary domain, the vector of
limiting germs and the late central rows of $\mathcal B$
are strictly inside with a fixed positive margin.
The desired root is the Cauchy integral of
\[
                   F(z,y,\omega)\prod_l
                         \frac{1}{\omega_l-\mathcal B_l(z,y)}
\]
on this polytorus with the density
$(2\pi i)^{-\dim \omega}\prod_l d\omega_l$. The
reciprocal factors have the developments of
Lemma~\ref{a:holop} with uniform estimates on
the polytorus. Indeed the same collection formula
applies throughout, the limiting denominator has
a positive lower bound there, and the Cauchy
estimates of each fixed order are uniform.
Multiply and integrate. At the leaf the same
integral evaluates the substituted limiting germ.
\end{proof}

\begin{corollary}[A solve in an independent slot]\label{a:easyroot}
Suppose $F$ as in Lemma~\ref{a:insert} has one complex
slot $\omega$, its limiting germ has a simple zero in
that slot at the centre, and the root is holomorphic
in the whole slot disc. The nearby unique zero
as a function of the remaining variables has a
clean concentrating development with frozen jets.
\end{corollary}
\begin{proof}
On a small fixed circle enclosing just the simple
zero, the limiting equation is bounded away from
zero. After an ordinary shrink the same holds on
the circle for all the late central rows. Rouché's
theorem gives a unique zero, counted with
multiplicity, at the top. The argument principle
writes it as
\[
            \frac{1}{2\pi i}\int
               \omega\,\partial_\omega F\,F^{-1}\,d\omega .
\]
Use Cauchy differentiation on a slightly larger
disc, the reciprocal operation on the circle and
Lemma~\ref{a:average}. The integral of the limiting
expression gives the limiting zero.
\end{proof}

The independence of the slot is essential. In the
elimination argument the unknown may enter a
dependent logarithm, hence an iterated exponential.
There is then no fixed circle of ordinary inputs on
which the hypotheses just used are available.
Section~\ref{a:implicit} treats that case.

\source{Hilbert16/Flags/Freezing/Analytic.lean, Average.lean, Trace.lean}
\source{Hilbert16/Flags/Freezing/Solve.lean, Displacement.lean}

\begin{lemma}[Preservation of the supplementary estimates]\label{a:smoothclosure}
For the holomorphic constructions above we have
the following supplementary results.
\begin{enumerate}
\item The tree of Lemma~\ref{a:elementary} for a
signed convergent expression satisfies
Definition~\ref{a:pointwise}, also from any lower
initial level containing all the slots in the expression.
For a clean expression it is concentrating.
Ordinary analytic functions, nonnegative monomials
and all clean convergent expressions give joint actions.
\item If $(F,g)$ is a joint action, so are its
projection with analytic change of ordinary inputs
in Lemma~\ref{a:project} and its iterated line
derivatives in Lemma~\ref{a:line}.
\item In Lemma~\ref{a:composeaction}, suppose
the outer pair and every inner pair are joint
actions. Then the composite is a joint action.
If the input roots agree with their prescribed
functions on open neighbourhoods of the
fastest-zone inputs of smooth sequence tests, the same is
true of the composite. In particular, the
analytic operations of Corollary~\ref{a:elementaction}
preserve joint actions.
\end{enumerate}
\end{lemma}
\begin{proof}
For each operation use the very tree constructed on the
moving tests. The same row formulas, ordinary
substitutions and contours are used for the smooth
estimates. We spell out the domain choices.

\focus{Elementary functions (item 1).}
The one-edge computation of Lemma~\ref{a:elementary}
uses the actual geometric input. The smaller
real parts there have sum $o(R_i)$ on a fixed
collar and at most $(A^{-1}+o(1))R_i$ on
a whole flank by Lemmas~\ref{a:budget}
and~\ref{a:room}. The same strict gaps therefore
give both transition estimates. Differentiation
in the independent slots only multiplies the
exponentials by constant factors and
differentiates their ordinary factors. For a
positive monomial use the strict dominance
of its last positive component to get (U5).
Apply Lemma~\ref{a:holop} to the analytic
factor of \eqref{a:elementaryformula} and
multiply by the signed monomial. For a clean
expression this preserves (U5) along the
zero branch.
For a joint action carry each exponent by the
faithful map and include the factor $e^{-a\cdot d}$
for the independent node shifts, as in
Corollary~\ref{a:elementaction}. These shift
factors and the shifted ordinary coefficients
are holomorphic on fixed polydiscs. The
resulting root agrees with the displaced
expression throughout the eventual fastest zone.

\focus{Projection (item 2).}
The substitution in Lemma~\ref{a:project} leaves
the geometric input $Y$ unchanged. Compact subsets
of smaller ordinary and shift polydiscs map into
compact subsets of the old domains. The chain
rule and the common substitution on both sides
of each join preserve the additional estimates.

\focus{Differentiation (item 2).}
Use the circle of Lemma~\ref{a:line} and smaller
polydiscs in (Q). The circle stays inside the
old shift domain. By (U1) Cauchy's formula
therefore differentiates the actual function.
Lemma~\ref{a:average} gives the smooth estimates
and convergence on the contour gives (U5).
For several directions choose several circles
whose combined displacements stay inside the
original discs. A single smaller ordinary
polydisc suffices for any such finite order.

\focus{Composition (item 3).}
By (U1) the outer root agrees with the prescribed
formula throughout the fastest zone, uniformly
in the enclosed slot polydisc. The inner tuple
is inside with a fixed margin by (U5). Thus
the contour integral gives the true composite
there. Where the input identities hold as
open germs, compactness of the enclosed
polydisc gives the asserted open agreement,
as in Lemma~\ref{a:composeaction}(1).
Lemma~\ref{a:insert} gives (U2)--(U5)
with shifts retained as independent variables.
The phases and weights of both trees use the same
unshifted nodes. The common domains, contour
and thresholds are fixed by the input trees and
the limiting separation. For a finite request
on a whole flank the threshold may have to
increase.
For an ordinary analytic operation
on a tuple of joint actions combine the ordinary
function of item 1 with this composition rule.
\end{proof}

\subsection{Estimates on successive implicit graphs}
\label{a:implicit}

The real implicit function theorem solves a simple equation for
one scalar variable. For the elimination of Section~\ref{e:chapter}
we need considerably more. Suppose that we solve for $t$, and
that an old function contains
\[
                   \exp\bigl(\exp(x+t)\bigr).
\]
An error small compared with every power of $1/x$ in the value of
$t$ can still ruin an estimate for this function. Also, the next
equation may involve a high derivative of an old one. It is
important to take the \emph{exact} restriction of every old
function. We shall change the coefficients of its tree.

Here and in Section~\ref{i:transportchapter} we work in one saturated flag.
Keep \emph{all} its original ordinary coordinates $Y$, including
those for which we have already solved. Write $r$ for the
remaining independent ordinary parameters. We construct a state
$Y_i$ at every level $i$, from the fastest $q-1$ down to $0$,
and a holomorphic limiting state $Y_{-1}(r)$. At the fastest
level we impose the equations themselves. At each slower level
we impose their successive coefficients of exponent zero. The
state in a coefficient can therefore differ from the state in
the function being expanded.

At each solve we retain a tree for the monomial of
\emph{every} real exponent vector. Differentiating
a dependent node brings in the node itself, which is
an ordinary factor times a signed monomial. Also,
elimination can divide by a leading monomial whose
exponent is only found on the new graph. Keeping
all these trees lets us perform either operation
after the solve, without guessing the exponent
when we choose the graph's ordinary domain and rays.

\subsubsection{Why a fixed Cauchy circle stops working}

Return to the real equation~\eqref{i:model} in $t$,
\[
                t-r=e^{-L},\qquad L=e^{x+t}.
\]
Its nodes are $z_0=x$ and $z_1=L$. Near $t=r$ and
for $x$ large and real, the derivative of
$t-r-e^{-L}$ with respect to $t$ is $1+Le^{-L}$.
It approaches one. There is a unique nearby real solution.
Along the solution the old expression $e^L(t-r)$ equals
one exactly. Using just the limiting solution $t=r$
would give zero instead.

Suppose we try to keep the exact solution by using
Lemma~\ref{a:exactcalc}(5) with a fixed circle in $t$.
At an upper collar where $\arg L$ approaches $\pi/2$
from below, moving $t$ by $i\eta$ rotates $L$ by
$\eta$. Even for a tiny \emph{fixed} $\eta>0$,
$\Re(e^{i\eta}L)$ is then negative and of order
$-\eta |L|$. The small term can grow exponentially
on the circle. There is no uniform estimate of the
kind used to invoke Rouché's theorem there.

Moving the independent argument $L$
of $e^{-L}$ by a fixed bounded complex number $\xi$
only multiplies its value by $e^{-\xi}$. That is
the displacement covered by Lemma~\ref{a:line}.
We now locate the unknown $t$ far more
precisely before choosing the disc on which to solve.

\subsubsection{How the solve changes an expansion}

To restrict an old tree we need to locate each
complex solution, compare it with its neighbour
and express the old coefficients at the new inputs.
We do this in three steps.
\begin{enumerate}
\item A high, \emph{finite} Taylor polynomial of the real
state locates the complex domains where we can solve.
\item Consecutive states differ exponentially little where
they meet. Smooth interpolation between them supplies the
single geometry required by the maximum estimates.
\item The difference of the solved coordinates has a full
expansion at the join. This lets us recalculate every coefficient
to arbitrary precision with the phase fixed at the upper state.
\end{enumerate}
Proposition~\ref{i:advance}(1)--(2) carries out step 1.
For step 2, item 3 gives the solutions and their gaps,
and Lemma~\ref{i:blend} gives the interpolation.
Lemma~\ref{i:approx} and Theorem~\ref{i:transport}
carry out step 3.
The proof of each solve starts with the information
already obtained on the preceding graph.
The differentiated transition in
\cite[(4.2), Theorem~4.4(4), pp.~39--40]{OpenAI}
already keeps the phase at the upper state.
Solving separately at successive levels and expanding
the differences of the exact roots follow
\cite{LeanH}. Section~\ref{diff:graphs} describes
the relation between these arguments.

\begin{example}[Equations at two levels]\label{i:twosolve}
In \eqref{i:model} the top equation and its zero
child are
\[
              D_1=t-r-e^{-z_1},\qquad D_0=t-r .
\]
The second has solution $t_0=r$, which is also
the solution of the leaf equation. Write $t_1$
for the solution of the top equation. The two
formulas use different states, $(r,t_1)$ and
$(r,r)$. In this example the exact difference
$\Delta=t_1-t_0$ is $e^{-z_1(x,t_1)}$.
In particular the node used in the exponential
is evaluated at the solution whose existence
we still have to prove in the whole top zone.
\end{example}

\begin{localfigure}
\begin{tikzpicture}[
  box/.style={align=center,text width=3.35cm,inner sep=5pt,
    minimum height=1.2cm,rounded corners=2pt,
    font=\small,fill=Mist,draw=Jade,text=Ink},
  edge/.style={->,semithick,Stone,>=stealth},
  note/.style={font=\small,text=Ink,fill=white,inner sep=2pt}]
\node[box] (a) at (0,2.15) {Top equation\\$D_1=t-r-e^{-z_1}$};
\node[box] (b) at (5.5,2.15) {Top state\\$t=t_1$};
\node[box] (c) at (0,-.7) {Lower equation\\$D_0=t-r$};
\node[box] (d) at (5.5,-.7) {Lower state\\$t=t_0=r$};
\draw[edge] (a) -- node[note,above]{solve} (b);
\draw[edge] (c) -- node[note,above]{solve} (d);
\draw[edge] (a) -- node[note]{zero child} (c);
\draw[edge] (d) -- node[note]{$+\,\Delta$} (b);
\end{tikzpicture}
\caption{The two equations in Example~\ref{i:twosolve}.
At the join the old expansion uses $t_1$ also in its
lower coefficients. Those coefficients must therefore
be expanded at $t_0$ with increment $\Delta$.}
\label{i:solvefig}
\end{localfigure}

Recall the sites and holomorphic trials of
Definition~\ref{i:sites} and Lemma~\ref{i:through}.
The geometry at each site now depends on an unknown
state. Predicting that geometry from the real
solution lets us specify the domains before solving
any equation at complex inputs.

\subsubsection{Predicting the geometry from the real graph}

Fix an integer $M\ge8$ for the next definition.
Lemma~\ref{i:room} will give a lower bound for
$M$ that works at every level. We choose one
such $M$ for the ensuing graph induction.
Write $S(u,p)$ for the state at the fastest level
on the real ray. It is real
analytic locally. In the induction we shall have, at the real
sites and in every fixed order, convergence of the jets of $S$
to those of $Y_{-1}(p)$, viewed as independent of $u$. In
particular all positive time derivatives, including mixed ones,
tend to zero. Use the polynomial
\begin{equation}\label{i:predict}
 T_M(s,r)=\sum_{k=0}^{M-1}\frac{i^k}{k!}
       D^k S(u,\Re r)[(h,\Im r)^k],
\end{equation}
where $i^k$ is the power of the imaginary unit.
We index $T_M$ by the first omitted degree, so its
degree in the imaginary increments is at most $M-1$.
The entries of $T_M$ have bounded derivatives of
each prescribed finite order, on the sites in question.
Its imaginary part divided by $h$ tends to zero. Its real
part differs from $S(u,\Re r)$ by $O(h^2)$.

This is a finite-order almost analytic extension.
Indeed write $\mathbf v=(u,\Re r)$, $\mathbf h=(h,\Im r)$.
For the $l$th coordinate of $\mathbf v+i\mathbf h$ and the corresponding
unit vector $e_l$, direct differentiation gives
\[
  2\bar\partial_l T_M
   =\frac{i^{M-1}}{(M-1)!}\, D^M S(\mathbf v)[e_l,\mathbf h^{M-1}],
\]
since the real derivative of each term except the last
cancels the imaginary derivative of the following term.
For almost-analytic extensions see \cite{Dynkin,MelinSjostrand},
and for the $\bar\partial$ method see \cite{Hormander}.
Here the polynomial supplies
the geometry for a solve. Its finite-order defect alone
would not give the exponential damping of~\eqref{a:weights}.

\begin{definition}[Predicted regions]\label{i:predicted}
For the given $M$, at a site~\eqref{i:site} form the complex nodes from
$X_n(s)$ and $T_M(s,r)$. Measure the real speeds $w_j$
at $(u,p)$ using $S(u,p)$ with $p$ held fixed.
The \emph{predicted regions} are those of
Definition~\ref{a:side} for these complex nodes and
real speeds, with side function $\Lambda_j(A,K)$
and $2<K<4$. For the active
part at $j<q-1$ exclude the interior of the next
core where $w_{j+1}\gamma_{j+1}>\delta$, with $\delta>0$
fixed and small. Increasing $\delta$ enlarges the active
part. The flank at $j$ is the part of its zone with
$w_j\gamma_j\le2\varepsilon$. Take $2\varepsilon<\delta$
to ensure availability of the next slower row. At $j=0$
that row is a leaf. Use only the first sector of
Section~\ref{a:zones} for the angle tests.
\end{definition}

\begin{lemma}[Room for changes of input]\label{i:room}
Fix a saturated flag and its free curves. Suppose
$S(u,p)$ takes values in the real ordinary block,
is locally real analytic and has jets which
at real sites converge through every fixed order to
those of a holomorphic limiting state of $p$ alone.
There is an integer $M_{\min}\ge8$ depending only
on the geometry with the following properties
for each fixed integer $M\ge M_{\min}$.

For the comparison in item 1, let $Y^\circ$
be a reference profile as in
Definition~\ref{a:reference}. At $s=u+ih$
consider two choices of complex inputs, real
bases and real velocities. Assume the following
pointwise bounds.
\begin{itemize}
\item The complex inputs $Y,Y'$ differ from
$Y^\circ(s)$ by $O(|h|^M)$.
\item The real states used to measure speeds
differ from $Y^\circ(u)$ by $O(h^2)$. The
corresponding background velocities differ from
the reference velocities by $o(1)$.
\end{itemize}
The conclusions are eventual in \textup{(F)} and
\textup{(I)} of Definition~\ref{i:sites}.
The comparison is uniform over reference profiles
with common $C^2$ bounds and a common compact range,
provided the pointwise bounds above are uniform.
In particular the reference profile may vary from
site to site. In \textup{(I)} the starting time
may depend on the ray.
\begin{enumerate}
\item \emph{Comparison.}
A point of the $(A,K)$ zone for $Y$ belongs
to the $(A',K')$ zone for $Y'$ whenever
$0\le A'\le A$ and $2<K<K'<4$ are fixed.
Active and flank conditions persist with any
strictly larger respective margins. On common
zones the ratios of the two $R_j$ tend to one.
\item \emph{Change of site.}
At a join of level $j$, consider changes in
the independent arguments $(s,r)$ of size
$O(e^{-\sigma_{\rm step} R_j})$ for fixed
$\sigma_{\rm step}>0$. The comparisons of item 1
still hold for the predicted data at the two sites
and for data satisfying the two pointwise bounds
relative to the predictor there. The sign of $h$
is unchanged. Moreover, when following one
state with bounded first derivatives between the
two sites, the absolute change of $R_j$ is $o(1)$.
\item \emph{Higher degree.} For any two fixed indices
$M',M''\ge M$ we have
$T_{M'}(s,r)-T_{M''}(s,r)=O(|h|^M)$.
Consequently item 1 allows either predictor
in place of $T_M$. The polynomial difference
estimate holds also for the predictors of any
real scalar function with bounded real jets
through order $\max(M',M'')-1$ at the real
sites. For such a function and fixed $C>0$
the disc of radius $C|h|^{M'}$ about its
predictor of degree $M'-1$ lies in the disc of
radius $C'|h|^M$ about its predictor of degree
$M-1$, for some fixed $C'$.
\item \emph{Reference profile for the predictor.}
At a site $r=p+ih\rho$ there exists a reference
profile agreeing with $T_M(u+i\tau,p+i\tau\rho)$
along the vertical segment from $\tau=0$ to $\tau=h$.
For the trial version, suppose the trials
$r(s)$ of Lemma~\ref{i:through} stay in a
common compact subset of the ordinary domain
and that their defining slopes $\rho$ tend to
zero in \textup{(F)}. Then $s\mapsto T_M(s,r(s))$
is a reference profile along each trial. In
both versions the profiles have common $C^2$
bounds. The predicted data of
Definition~\ref{i:predicted}, including the
fixed-parameter speeds, satisfy the pointwise
bounds of item 1 relative to these profiles.
\end{enumerate}
\end{lemma}
\begin{proof}
\focus{Reference profile (item 4).}
We first produce a bounded reference profile agreeing
with $T_M$ along the vertical segment
$(u+i\tau,p+i\tau\rho)$. Extending the linear
ordinary argument along the entire ray could
take it outside its domain. Choose a smooth
real function $\psi$ of compact support with
$\psi(v)=v$ for $|v|\le1$. In $T_M(\zeta,r(\zeta))$
put
\[
 r(v+ik)=p+\rho\big(\psi(v-u)+ik\psi'(v-u)\big).
\]
This function equals $p+\rho(\zeta-u)$ near
the segment. It stays in a common compact
ordinary domain for small $|\rho|$. For the
whole-trial version take~\eqref{i:trial} as
$r(\zeta)$ instead.

In both versions $r$ has uniform $C^2$ bounds
on the required widths. This follows for the
first formula from the bounded derivatives of
$\psi$ and for the trials from Lemma~\ref{i:through}.
Both are real on the ray and satisfy
$\partial_k r(v+ik)|_{k=0}=i\,r'(v)$.
The real jet bounds for $S$ through order $M+1$
therefore bound the derivatives through order
two of $Y^\circ(\zeta)=T_M(\zeta,r(\zeta))$.
These bounds are uniform on compact ordinary
boxes, also for mixed derivatives in the trial
parameters, by the two formulas for $r$.
The constant and linear terms of~\eqref{i:predict}
give
\[
  Y^\circ(v)=S(v,r(v)),\qquad
  \left.\partial_kY^\circ(v+ik)\right|_{k=0}
       =i\big(S_u+D_p S\,r'(v)\big)=i\,\partial_vY^\circ(v).
\]
This verifies the reference-profile conditions
in both cases. At the single site $r'(u)=\rho$,
so the additional velocity is $D_p S\,\rho=o(1)$.
For the whole trial,~\eqref{i:trial} gives
$\sup_{|\Im\zeta|\le1/2}|r'(\zeta)|\le C|\rho|$,
since $h/\tan h$ and the derivative of
$\tanh$ on this strip are bounded.
Thus $r'$ tends to zero uniformly as the
defining slopes tend to zero. On the tail of
each fixed trial $r'$ also tends to zero by
Lemma~\ref{i:through}. Taylor expansion
on a vertical segment gives
$\Re r(u+ih)-r(u)=O(h^2)$. Boundedness of the
jets of $S$ now gives the required $O(h^2)$
change of real base and $o(1)$ change of velocity
from the fixed-parameter convention.

\focus{Zones, phases and speeds (item 1).}
On $|h|w_j\le4$, the log-nodes $l_k$,
$k\le j$, have first derivatives in the ordinary
background and complex time bounded by a fixed power
of $w_j$. This remains true on the short segments of
inputs under consideration. The speed $w_j$ and
$v_j=\log Z_j$ bound each other by fixed powers.
Consequently we may take $M$ so large that the change
of each such $l_k$ is
\[
                 o(v_j^{-5})\quad\hbox{and}\quad o(1/w_j).
\]
Use the same $M$ at the finitely many indices.
By Proposition~\ref{a:nesting}(3) we have
$\gamma_j\ge c v_j^{-5}$ even at the sides of
the original zone. Lemma~\ref{a:room} shows
that increasing $K$ to $K'$ accommodates the
change in the inputs.
Increasing $K$ matters even at $j=0$, where the
sum multiplying $A$ is empty and changing $A$
leaves the boundary fixed. The bounds on $l_j$
and the lower bound on $\gamma_j$ show separately
that both factors in $R_j=|z_j|\gamma_j$
change by a relative $o(1)$. The additive
change of $w_j\gamma_j$ due to the angle is $o(1)$.

For the real speeds, changing a bounded background velocity
by $o(1)$ changes the speed by $o(w_j)$, since
$|D_Y v_j|=o(w_j)$. In changing the base by $O(h^2)$
the change of $1/w_j$ is $o(h^2)$ by Lemma~\ref{a:variation}.
Thus the speed ratio tends to one whenever $|h|w_j\le4$.
For the faster core test split into two cases. If
$|h|w_{j+1}\le4$ originally, use the angle estimate
at level $j+1$ and the speed comparison above.
If $|h|w_{j+1}>4$, entry into that core would
require the new speed $w'_{j+1}$ to obey
$|h|w'_{j+1}\le3$. This would increase the
reciprocal speed by more than $|h|/12$.
The velocity change contributes $o(1/w_{j+1})=
o(|h|)$ and the base change contributes $o(h^2)$.
The total change is $o(|h|)$, less than the
required $|h|/12$. This rules out entry into
the core using only the real speeds. The
faster angle can remain undefined at this site.
Throughout this comparison the estimates of
Lemmas~\ref{a:variation} and~\ref{a:room}
depend on the profiles and perturbations only
through their common bounds. They therefore apply to the
families of profiles just constructed.

\focus{Small changes of site (item 2).}
On a flank of level $j$, $|h|w_j$ is bounded above
and below by positive constants. In particular
$e^{-\sigma_{\rm step} R_j}=o(|h|^k)$ for every fixed $k$.
The perturbed height has the same sign and its ratio
to $h$ tends to one. Thus $\Im r/h$ still tends to zero
even after changes in imaginary directions. We allow
a slightly larger compact real box in~\eqref{i:site}.
Along a state with bounded first derivatives, including
$T_M$, the change of $z_j$ is at most
$e^{-\sigma_{\rm step} R_j}|z_j|$ times a fixed power
of $w_j$. This tends to zero. In particular the
changes of the predicted log-nodes are smaller
than the errors permitted in item 1.
Changing $u$ by this small
amount in the test of an inner exclusion is harmless since
$|(1/w_{j+1})'|=|v_{j+1}''|/w_{j+1}^2=o(1)$ by
Lemma~\ref{a:jets}.

\focus{Higher degree (item 3).}
For $S$ and equally for a scalar function with
the stated jet bounds, the two polynomials agree
through degree $M-1$.
The remaining terms have bounded coefficients
and $|(h,\Im r)|=O(|h|)$, giving the stated
$O(|h|^M)$ difference. The disc inclusion
follows by the triangle inequality.
\end{proof}

\begin{construction}[Reserving margins]\label{i:margins}
Fix $M\ge M_{\min}$ as in Lemma~\ref{i:room}.
For a compact subrange of $2<K<4$ let $K_{\rm hi}$
be its upper endpoint. Reserve the larger endpoint
$K'=(K_{\rm hi}+4)/2$. Use the base threshold
$A_0$ and the initial ray index $n_0$ in \textup{(I)}
supplied for the enlarged compact interval from
the original lower endpoint up to $K'$.
If a finite request uses successive comparisons,
subdivide $(K_{\rm hi},K')$ to give each one a positive
margin. The number of subdivisions can grow
with the request while $K'$ stays fixed.
For a small active margin use, for example, half
the permitted one. The first omitted degree $M$
in the domain comparison stays fixed at every
exponential precision.
\end{construction}

\subsubsection{What is required of the state and its functions}

There are two separate sets of estimates. For the state
we need bounded low-order jets to control how the regions
move. For a function on that state even its values can
grow exponentially. We control its jets relative to the
scale of the row and compare the rows at successive
inputs. The common feature of both sets of estimates
is the damping of derivatives in conjugate variables.

\begin{notation}[Regularity at sites]\label{i:regularity}
The \emph{top} of a full tree or a profile is
its fastest level $q-1$. For an estimate
through order $N$ at sites require
local $C^N$ regularity on an eventual region for
that request. This is what we mean below by
smoothness at sites. The functions are chosen
before $N$. Analyticity of the top, when required,
means analyticity in an open neighbourhood of
each tested point in all the independent variables.
\end{notation}

We never take an intersection of
infinitely many eventual regions or infer that
at a fixed point all orders exist simultaneously.
For example, to differentiate a row and use its
jets through $N$, request order $N+1$ of the
original row. For the contraction in
Proposition~\ref{i:advance} one common finite
request suffices for existence. Subsequent
finite requests give higher regularity of the
same locally unique solution.

\begin{definition}[Graph profile]\label{i:profile}
Fix a saturated flag, a family of free anchors and
locally analytic real states $S(u,p)$ along its free
curves. A \emph{graph profile} consists of local functions $Y_j(s,r)$,
$0\le j<q$, with values in the complexified ambient
ordinary space, and one holomorphic function $Y_{-1}(r)$
on an ordinary polydisc. The curve index $n$ is implicit
in $Y_j$ and $S$. Conjugating both inputs conjugates each
output. We keep $r$ as an independent input of every
level, even when a component of $r$ is absent from the
ambient state. Impose the following conditions at
the sites of Definition~\ref{i:sites}. In items
2--4 let $N$ range over all nonnegative integers.
Item 4 specifies the ranges of the estimates.
\begin{enumerate}
\item The top is holomorphic locally and equals $S(u,p)$
on real inputs. For every fixed multi-index $\beta$,
\[
             D_{u,p}^\beta(S(u,p)-Y_{-1}(p))\longrightarrow0
\]
at real sites. These are the estimates used in
forming the predictor~\eqref{i:predict}.
\item \emph{Bounds at a level.}
On the predicted active parts of
Definition~\ref{i:predicted} each $Y_j$ is smooth
locally, differs from $T_M$ by $O(|h|^M)$, and has mixed
real jets through order $N$ bounded by
$\exp(C_N H_j)$. Derivatives involving a conjugate
variable are damped at $j$, using the input $Y_j$.
We also require the stronger bound $O(1)$ for
all jets through order $N$ in the range of $A$
specified for $N$ in item 4.
The limiting state $Y_{-1}$ differs from $T_M$ by $O(|h|^M)$
on the outer flank of $0$ and out to $|h|w_0=4$.
\item \emph{Gap at a join.} On the flank of $j$
the difference $Y_j-Y_{j-1}$ and all its jets
through order $N$ are $O(e^{-aR_j})$ for some
$a>0$ that may depend on $N$. Here $R_j$
uses the upper input.
\item \emph{Ranges of validity.}
On each compact subinterval of $2<K<4$ there
is a base threshold $A_0$ for the entire profile.
At every fixed $K$ in the subinterval an
estimate is required for each fixed $A\ge A_0$,
with just two exceptions. For each $N>2$
there is a threshold $A_N\ge A_0$ such that the
$O(1)$ jet bound of item 2 and the gap bound of
item 3 through order $N$ are required for each
fixed $A\ge A_N$. For $0\le N\le2$ both bounds
are required for every fixed $A\ge A_0$.

All estimates hold in \textup{(F)} and \textup{(I)}.
For each finite request there are positive upper
bounds on the active and flank margins. The estimates
hold for every fixed smaller positive margin, with
the quantifiers of Definition~\ref{a:request}.
One index $n_0$ suffices in \textup{(I)} for every
request. The local functions agree wherever
their regions overlap.
\item For a profile \emph{on a specified real graph}
of Definition~\ref{e:graph} require agreement
with its state at the real anchor slices throughout
a common ordinary box. Its top there is the germ of
the state composed with the free curve.
\end{enumerate}
\end{definition}

\begin{remark}[Using a larger side parameter]\label{i:sameranges}
At any fixed core or collar an estimate which requires
larger $A$ is eventually valid already at the original
threshold. Indeed these sets lie inside the zone for
every fixed larger $A$ by
Proposition~\ref{a:nesting}(2).
For the other margins use Construction~\ref{i:margins}.
\end{remark}

A graph profile is a \emph{list}
of functions of $(s,r)$. Lemma~\ref{i:blend} will
construct a single \emph{reference profile} of $s$
from this list once a trial has been chosen.

\begin{notation}[Inputs at a level]\label{i:levelinputs}
Put $P_j=(X_n(s),Y_j(s,r))$ with the free inputs truncated
at $j$, and write $z_k^{[j]}$ for node $k\le j$ formed at
this input. For $k>j$ dependent with $c(k)\le j$ its
exponential formula also uses only these inputs.
When evaluating a row at $P_j$ we allow the independent
parameters $r$ as additional arguments. In particular we can
carry parameters absent from the ambient state. All $R_j$,
$H_j$ and weights for a row use its own input. The notation
$V_j=Z_j/w_j$ uses the real base of the test.
\end{notation}

Why truncate the free inputs? At a complex point of
the zone of $j$, a faster free curve might have a pole.
The predictor can use its derivatives at \emph{real}
time $u$ even in this case. For complex time the
initial live formula from Definition~\ref{a:freezing}
reads the row from the slots through $j$. Each
subsequent solve at $j$ uses the equation and
the state of that level. Thus neither construction
requires the faster free curve at $u+ih$.

\begin{definition}[Trees on a graph profile]\label{i:trees}
Take a graph profile of Definition~\ref{i:profile} and a
tree of Definition~\ref{a:tree} with ordinary leaf
variable $r$. For \emph{each} row at level $j$ denote
its local function by $F_j(s,r)$ and the functions of
its children by $F_{j-1,\lambda}(s,r)$. These symbols
refer to the chosen row and its own children. We
require the following at the sites of
Definition~\ref{i:sites}.
\begin{enumerate}
\item \emph{Active parts.} Each row is smooth as
in Notation~\ref{i:regularity}. Mixed real jets
of each fixed order are bounded by $\exp(C H_j)$,
and derivatives involving a conjugate variable
are damped at $j$. At the fastest level the row
is holomorphic.
\item \emph{Transitions.} For each real cutoff $d$
the expansion
\begin{equation}\label{i:joint}
 F_j(s,r)=\sum_{\lambda\le d}
  e^{-\lambda z_j^{[j]}(s,r)} F_{j-1,\lambda}(s,r)
                 + O(e^{-d R_j})
\end{equation}
holds on fixed collars and on whole flanks as
in Definition~\ref{a:development}(2).
At $j=0$ use the holomorphic leaf for the sign of $h$.
\item \emph{Ranges of validity.} All leaves have
one common ordinary polydisc. On each compact
subinterval of $2<K<4$ there is one threshold
$A_{\rm tree}\ge A_0$ for the entire tree,
with $A_0$ from Definition~\ref{i:profile}(4).
For each fixed $K$ in this subinterval the
requirements are as follows.
\begin{itemize}
\item For every fixed $A\ge A_{\rm tree}$, item 1
holds through each order. For every cutoff
item 2 holds on every sufficiently thin fixed collar.
\item For each row and cutoff there is a threshold
$A'\ge A_{\rm tree}$ such that for every fixed
$A\ge A'$ item 2 holds on a whole flank of
sufficiently small positive margin.
\end{itemize}
These estimates have both limits \textup{(F)} and
\textup{(I)} and the margin ranges of
Definition~\ref{a:request}. In \textup{(I)} one
index $n_0$ suffices for all requests on this tree.
\item \emph{Common inputs.}
For each finite request the local representatives
agree on overlaps and are defined near all points
of the indicated eventual regions, including boundary
points. In \eqref{i:joint} the same $s,r$ are used on
both sides. The geometric state in the exponential
is $Y_j$, while that in each child is $Y_{j-1}$.
\end{enumerate}
\end{definition}

By item 4, for example, each finite list
of requirements on the top is available on the whole
corresponding complex zone for all sufficiently late tests.
In a construction by implicit equations, we specify the
solution by local uniqueness close to a given predictor.
Identity of the determinations on overlaps will be checked
when making the solve.

\subsubsection{The data saved at each solve}

Write $\partial_{\nu}$ for differentiation in a real ordinary
direction $\nu$, acting on the real parts of the independent
ordinary coordinates at a complex site. At a holomorphic germ
it is the corresponding complex directional derivative. Fix
a basis of these directions when finitely many data are needed.

\begin{definition}[Data for differentiation]\label{i:data}
The following are \emph{data for differentiation} on a graph
profile. The trees must satisfy Definition~\ref{i:trees}.
\begin{enumerate}
\item For each component of the state, a full clean tree
whose central rows and leaf are precisely its values at all
levels. Keep such trees also for each component of
$\partial_{\nu} Y_j$, with leaf $\partial_{\nu}Y_{-1}$, for the basis
directions.
\item For every level $j$ and every vector $a$ through level
$j$, a tree with root
\begin{equation}\label{i:weighttree}
    M_{j,a}=\exp\left(-\sum_{k\le j}a_k z_k^{[j]}\right)
\end{equation}
whose first support is bounded below by $a_j$.
\item One ordinary leaf domain and one base threshold for $A$
on each compact subrange of $2<K<4$ cover these trees
for \emph{all} $j,a$ in item 2. This threshold is
for growth, defects and fixed-collar transitions.
Require a common $n_0$ for \textup{(I)} of
Definition~\ref{a:request}. The constants and
starting times can depend on the requested exponents
and orders.
\end{enumerate}
\end{definition}

\begin{corollary}[The affine graph at independent sites]\label{i:affinesites}
On the original flag or any receiving flag in
Theorem~\ref{a:affine}(3), let $q$ be the number
of nodes and $S$ the affine state of that flag.
Then $Y_j(s,r)=S(r)$ for $-1\le j<q$ defines
a graph profile of Definition~\ref{i:profile}
with the data of Definition~\ref{i:data}. Each real
source expression there and each independent real
partial derivative of it has a full tree satisfying
Definition~\ref{i:trees} at sites. The real root agrees
as a germ at the anchors throughout an ordinary box
with that same expression or derivative. In particular
these statements hold on every interleaving of the
original free anchors with $x_{k_n}+o(1)$, for
any $k_n\to\infty$, including repeated indices.
\end{corollary}
\begin{proof}
The predictor equals the affine state at all sites,
so the gaps are identically zero and its ordinary
derivatives are constants. These functions use
only exponent-zero edges. For~\eqref{i:weighttree}
extend $a$ by zeros at indices $k>j$ and take
the full tree of that monomial on the flag.
Follow its zero edges down to level $j$.
The remaining tree has a single edge of exponent
$a_k$ at each $k\le j$, root $M_{j,a}$ and
last coefficient one. The full transition is exact. Lemma~\ref{a:elementary}
gives the growth and jet bounds without an
increase of the base threshold for signed
exponents. If a cutoff omits the edge, that
lemma gives the estimate at the same threshold
on each fixed collar. On a whole flank the
permitted increase depends only on the finite
request. Lemma~\ref{i:packet}(2) applies on every
ray satisfying the initial positivity conditions of
Construction~\ref{a:freecurve}, for every vector
$a$ and level $j$. Choose $n_0$ so that these
conditions hold for all $n\ge n_0$. This gives
the common index in Definition~\ref{i:data}(3)
without taking a maximum over the exponents.
All monomial leaves are constant, so the same
ordinary domain works for them all.

In Theorem~\ref{a:affine}(2) the site transitions
with $S(r)$ on both sides are exactly~\eqref{i:joint}.
The other bounds there give the required jets
in $(s,r)$. Parts 1 and 3 give the claims
about derivatives and interleavings.
\end{proof}

For example, $e^{-nu}$ is $O(e^{-du})$ on $u\ge0$
for each fixed $d$ once $n\ge d$. On no single
ray $n$ does this hold for \emph{all} $d$ as
$u\to\infty$. We will need all orders on a single
ray in the uniqueness argument. In the affine case
the monomial transitions are exact and the geometric
ratios have their required limits on each late ray.
Thus changing an exponent or differentiation order
can change the time threshold there without costing
any further rays.

Figure~\ref{i:dependencies} traces the argument
from the affine graph through a solve and back to
the data for differentiation. In particular, a derivative
estimate at an old site can be used before any derivative
estimate for the state under construction.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[
  stage/.style={align=center,text width=3.9cm,inner sep=4pt,
    minimum height=1.5cm,rounded corners=2pt,font=\footnotesize,
    fill=Mist,draw=Jade,text=Ink},
  edge/.style={->,>=stealth,semithick,Stone}]
\node[stage] (start) at (0,8.8)
  {Affine starting data\\Corollary~\ref{i:affinesites}};
\node[stage] (data) at (4.8,8.8)
  {Data for differentiation\\Definition~\ref{i:data}};
\node[stage] (sites) at (9.6,8.8)
  {Geometry and trials\\Lemmas~\ref{i:room}, \ref{i:blend}, \ref{i:realize}};
\node[stage] (jets) at (9.6,6.6)
  {Convergence of jets\\Lemma~\ref{i:differentiate}\\Corollary~\ref{i:center}};
\node[stage] (eq) at (4.8,6.6)
  {Bounded equation and\\Taylor estimate\\Lemmas~\ref{i:clean}, \ref{i:vertical}};
\node[stage] (solve) at (0,6.6)
  {Solve at each level\\Proposition~\ref{i:advance}};
\node[stage] (coeff) at (0,4.4)
  {Old derivative trees\\Lemmas~\ref{i:operations}, \ref{i:derivative}};
\node[stage] (gap) at (4.8,4.4)
  {Expand the difference\\of two solutions\\Lemmas~\ref{i:loss}, \ref{i:chord}, \ref{i:approx}};
\node[stage] (restrict) at (9.6,4.4)
  {Restrict the trees\\Theorem~\ref{i:transport}};
\node[stage] (thick) at (9.6,2.2)
  {Interleave anchors\\Lemma~\ref{i:interleave}};
\node[stage] (real) at (4.8,2.2)
  {One real solution\\Lemma~\ref{i:realgraph}};
\node[stage] (induct) at (0,2.2)
  {Induction on real solves\\Proposition~\ref{i:replayhistory}};
\node[stage] (extra) at (0,0)
  {Subsequences and\\extra parameters\\Lemma~\ref{i:auxiliary}};
\node[stage] (activate) at (4.8,0)
  {Repeat after insertion\\Lemma~\ref{i:repeat}};
\node[stage] (protocol) at (9.6,0)
  {Algebra for elimination\\Theorem~\ref{a:protocol}};
\draw[edge] (start)--(data);
\draw[edge] (data)--(sites);
\draw[edge] (sites)--(jets);
\draw[edge] (jets)--(eq);
\draw[edge] (eq)--(solve);
\draw[edge] (solve)--(coeff);
\draw[edge] (coeff)--(gap);
\draw[edge] (gap)--(restrict);
\draw[edge,dashed,Ochre] (restrict.east)--(12.04,4.4)
  --(12.04,10.1)--(4.8,10.1)--(data.north);
\draw[edge] (restrict)--(thick);
\draw[edge] (thick)--(real);
\draw[edge] (real)--(induct);
\draw[edge] (induct)--(extra);
\draw[edge] (extra)--(activate);
\draw[edge] (activate)--(protocol);
\end{tikzpicture}
\caption{The solid arrows give one order of application,
starting in the upper left. The dashed arrow returns to
the data for differentiation with one fewer independent
ordinary coordinate. The last two rows turn the solutions
on tests into a single real graph and explain how to
recover it when the variables or the layout change.}
\label{i:dependencies}
\end{figure}

\subsubsection{A single geometry for a family of trials}

\begin{lemma}[A reference profile for the maximum estimates]\label{i:blend}
Let the curves be those of
Construction~\ref{a:freecurve} or their translates
as in Lemma~\ref{a:translate}. Suppose the trials
of~\eqref{i:trial} have values in a compact
subset of the ordinary domain, and in \textup{(F)}
the defining sites have $\rho\to0$. Fix
$2<K<K'<4$ and $A$ above the base thresholds
for $[K,K']$. Suppose the graph profile satisfies
Definition~\ref{i:profile} at the sites of these
trials in \textup{(F)} and \textup{(I)}, with
the larger exponent $K'$ and slightly larger
active and flank margins than the ones in the
conclusions. Then the following hold.
\begin{enumerate}
\item At parameter $K$ there is one $C^2$ reference
profile $Y^\circ(s)$ for each trial. With the
level profiles $Y_j(s,r(s))$ it satisfies the
geometric and profile requirements of
Hypothesis~\ref{a:testdata}(1)--(3).
\item For a full tree satisfying Definition~\ref{i:trees}
at the same sites, restriction of each row to
$(s,r(s))$ gives the regularity, growth, defects
and transitions of Hypothesis~\ref{a:testdata}(2),
(4) and (5). The leaf argument is $r(s)$.
\item At a join at $j>0$ the two values of
each node $k<j$ differ by $O(e^{-a'R_j})$
for some $a'>0$. An error damped at the
lower input is $O(e^{-D R_j})$ for every fixed
$D>0$, with $R_j$ measured at the upper input.
\end{enumerate}
Part 3 holds also at independent sites on the
same sufficiently thin whole flanks.
\end{lemma}
\begin{proof}
\focus{One reference profile (item 1).}
The derivatives of the trials tend to zero in
\textup{(F)} by $\rho\to0$. They also tend to
zero on the tail of each fixed trial by
Lemma~\ref{i:through}.
First use the reference profile $T_M(s,r(s))$
of Lemma~\ref{i:room}(4). It agrees with
the real state on the axis, is symmetric, has bounded first
two derivatives and has zero Cauchy--Riemann defect on the axis.
Use the fixed order $M$ of Construction~\ref{i:margins}.
The ordinary states on the active parts differ
from this one by $O(|h|^M)$. On translates,
to obtain the geometry for $u\ge-B$ we carry
out the interpolation below for $u\ge-B-1$.
If we use Lemma~\ref{a:translate} there for the
predictor, we request its bounds back to $-B-2$.
Each of these is a fixed left endpoint in \textup{(F)}.

We now construct a reference profile exponentially
close to the level state on each active part.
Fix a small $\kappa>0$ for
which the bounds on the first two jets and the gaps through
order two hold at all levels on margins slightly larger
than those to be used. This is one finite request for
the state. Keep this $\kappa$ also when testing a row to
higher orders on narrower active parts or thinner collars.
Starting at $Y_{-1}$ outside level
zero, change from $Y_{j-1}$ to $Y_j$ on
$\kappa\le w_j\gamma_j\le 2\kappa$ as one moves inward.
Choose a smooth function $\psi$ with $\psi=0$
on $(-\infty,1]$ and $\psi=1$ on $[2,\infty)$.
Define the level-$j$ cutoff by
\[
 \psi_j(s)=
 \begin{cases}
 \psi(w_j\gamma_j/\kappa) &\text{in the predicted first sector of }j,\\
 0 &\text{outside that sector}.
 \end{cases}
\]
It already vanishes where $w_j\gamma_j\le\kappa$,
in a neighbourhood of the outer edge of the
sector. The extension by zero therefore needs
no evaluation or derivative of that angle
outside the sector. On the transition strip
use $Y_{j-1}+\psi_j(Y_j-Y_{j-1})$.
Elsewhere use the individual state selected
there, never evaluating an unavailable faster
state with multiplier zero. All the transition
strips are disjoint by nesting. Derivatives of the cutoff
through order two are bounded by a fixed power of $w_j$
there, by the log-node bounds and real speed estimates.
Each term with a differentiated cutoff is multiplied by
a derivative of $Y_j-Y_{j-1}$ of order at most one.
The resulting reference profile is symmetric, bounded in
$C^2$, holomorphic near the axis, and within $O(|h|^M)$
of the predictor on $|h|w_0\le4$. For any larger
fixed geometric width continue it by $Y_{-1}(r(s))$
outside this strip. All active parts lie inside the strip.
On the
active part of $j$ it equals $Y_j$, or differs through
order two by $O(e^{-a'R_j})$. Indeed a difference can
only occur on the flank of $j$, or in the overlap with
$j+1$, where $R_j=O(R_{j+1})$. The latter case can
also be excluded by shrinking the active margin.
By Lemma~\ref{i:room}(1), each region at $K$
of this common profile lies in the corresponding
predicted region at $K'$ with the reserved margins.

Variations $O(e^{-aR_j})$ of the state change a log-node
through $j$ by at most this amount times a fixed power
of $w_j$, and the nodes themselves by at most a
further factor $O(e^{v_j})$. These losses have logarithm
$o(R_j)$. For an allowed modulus $U_l$ at this level,
the formula for $\log U_l$ uses only these nodes and
the ordinary background. Its change tends to zero.
The cosines at indices through $j$ have polynomial
lower bounds in the corresponding log-nodes. Hence
all the weights at $j$ in the common and actual
geometries have ratio tending to one.

\focus{Rows along a trial (item 2).}
The trials have bounded derivatives of each fixed order.
The chain rule gives the growth and defect estimates for
the composed rows and states, as in
Lemma~\ref{a:composejet}. The nodes through $j$ have
these same bounds since their triangular identities
are holomorphic and their finite derivative costs are
absorbed by $\exp(C H_j)$. The transitions follow
from~\eqref{i:joint} with the same $r(s)$ at both
levels. In the expansions and the defect estimates
we use the actual rows and actual states throughout.
Only the locations of the regions use the reference
profile.

\focus{Comparison across a join (item 3).}
On the flank of $j$ we have
$Y_j-Y_{j-1}=O(e^{-aR_j})$. Apply the bound
on node variation from the proof of item 1
to these two states. The loss $e^{o(R_j)}$
gives the asserted $O(e^{-a'R_j})$ gap for
$0<a'<a$. To check the damping weights, transfer
each lower weight to the upper input, which changes
it by a factor $1+o(1)$. There are two cases.
If the lower weight uses $U_j$, its ratio to the
upper $R_j$ is $1/\gamma_j$ or
$\gamma_k/\gamma_j$ with $k<j$. Both ratios tend
to infinity on the flank by
Proposition~\ref{a:nesting}. If it uses $U_l$
with $l>j$, then $c(l)\le j-1$ and the same
weight belongs to \eqref{a:weights} at level
$j$. Its ratio to $H_j\ge R_j$ tends to
infinity by Lemma~\ref{a:price}. These
comparisons only involve values at a site, so
work also without restricting to a trial.
\end{proof}

\subsubsection{The maximum estimates at independent inputs}

We need three consequences of Section~\ref{a:uniquechapter}.
One concerns real values, one allows deletion of earlier
coefficients, and one estimates derivatives. The last will
be used even before the derivatives have trees of their own.

\begin{lemma}[Uniqueness, deletion and concentration at sites]\label{i:realize}
Take a graph profile as in Definition~\ref{i:profile}.
Fix $2<K<K''<4$ and choose $A$ above the base
thresholds on $[K,K'']$. In part 3 include the
thresholds for its finitely many gap estimates.
The following
assertions hold at sites in \textup{(F)} and \textup{(I)} of Definition~\ref{i:sites},
locally in the real ordinary box.
\begin{enumerate}
\item Let a full tree on the profile satisfy
Definition~\ref{i:trees}, with root $F$. If both leaves
at every exponent vanish, then $F=0$ eventually at
the real sites. Otherwise let $a$ be the first exponent
with a nonzero leaf. Its two leaves are equal to
a common germ $g$. For every integer $N\ge0$, at
real sites,
\[
 Z_0^N\left(\frac{F(u,p)}{m_a(z^{[q-1]}(u,p))}
                    -g(p)\right)\longrightarrow0 .
\]
\item Let a finite path in such a tree select one
child at each step, starting from the root.
Suppose at each step every child of strictly
smaller exponent has a formally zero subtree.

Then at every selected level $j>0$ there exist
$C,c>0$ such that each earlier row has modulus
at most $C e^{-cV_j}$ on the whole sufficiently thin flank of
$j$, with $c>0$ unchanged on thinner flanks. At $j=0$
the earlier leaves vanish. Here $V_j$ uses the real
base $(u,p)$ of the site.
\item Suppose $E_{-1}=0$ and $E_j(s,r)$ are smooth
local functions on the profile's active parts, holomorphic at the top.
At each fixed level the local representatives agree on overlaps.
Require the mixed jet estimates of
Definition~\ref{i:trees}(1) through order one, and
$E_j-E_{j-1}=O(e^{-d_j R_j})$ on a sufficiently thin
whole flank of each $j$, with $d_j>0$.
Then for each integer $N\ge0$ we have
$U_0^N E_j\to0$ throughout the active parts, reducing
their active margins if necessary.
\end{enumerate}
\end{lemma}
\begin{proof}
\focus{Obtaining a family of tests.}
Take a sequence of sites $(n_m,u_m+ih_m,p_m+ih_m \rho_m)$
in \textup{(F)} or \textup{(I)}, with $p_m\to p_0$ and
$\rho_m\to0$. In case (1) take $h_m=0$. Use the
corresponding trials $r_m$ of Lemma~\ref{i:through}.
Choose $K'$ strictly between $K$ and $K''$.
The trial regions will use $K'$.
In \textup{(F)} take the original free curves
$X_{n_m}$, and on curve $m$ compose the rows with
$s\mapsto(s,r_m(s))$. For a fixed request, all
arguments along these curves, for the required backward
room and at the indicated heights, satisfy its site
estimates uniformly. Indeed $\Re r_m(s)$ stays in a slightly
larger real box. Over the entire indicated part of
curve $m$, the supremum of $|\Im r_m(s)|/|\Im s|$
off the axis tends to zero as $m\to\infty$. Thus
Lemma~\ref{i:criterion} gives uniform estimates on
these parts of the curves. Each individual trial
also meets these requirements eventually down its ray
since the same ratio tends to zero there, for fixed $m$.

\focus{Starting farther along a single ray.}
In \textup{(I)} $n_m=n$ is fixed and $u_m\to\infty$.
Use a new time $\zeta$ and compose the existing formulas
with
\[
       s=u_m+\zeta,\qquad
       X^{(m)}(\zeta)=X_n(s),\qquad
       r^{(m)}(\zeta)=r_m(s).
\]
The site to be tested is now at $\zeta=ih_m$.
Fix any request for the rows and the state.
It has some starting time
$u_1$ and bound $\rho_0>0$ for this $n$ on the slightly
larger real box. For every fixed $B>0$, eventually
$u_m-B-1\ge u_1$ and
$|\Im r^{(m)}(\zeta)|\le \rho_0|\Im\zeta|$ throughout
the required widths for $\Re\zeta\ge-B-1$.
Thus the uniform profile bounds extend one unit
to the left of $-B$, as required by
Lemma~\ref{a:translate} for the geometric
estimates on $\Re\zeta\ge-B$. With $m$ now fixed,
the absolute time still tends to infinity, and the
imaginary ratio tends to zero. Hence \emph{every}
request also holds individually on this member
eventually. This argument uses only the original
index threshold for individual eventual validity.
The translated curves retain all the old functions
and coefficients. Starting the free-curve construction
again at their new origins could change those curves.

\focus{Regions and derivatives.}
The trials in either family have bounded derivatives
and their first derivatives tend to zero. The real
ordinary value at the distinguished base is exactly
$p_m$. The extra real velocity there is
$D_p S\,r_m'(u_m)=o(1)$, where $S$ is the real state.
Thus the speeds in the two descriptions have ratio
tending to one by Lemma~\ref{a:variation}, and so
do the two values of $V_j$. At other points the
real part of a trial differs from its value at
the real base by $O(h^2)$, by Taylor's formula
and reality on the axis.

Lemma~\ref{i:room}(4) gives a reference profile
from the predictor along each trial. Apply
item 1 of that lemma in \emph{both} directions.
First the distinguished site in the predicted region
for $K$ belongs to the trial region for $K'$.
Conversely, the trial region for $K'$ at every
time needed lies over sites in the predicted
region for $K''$. Use strictly wider fixed inner
and flank margins in each inclusion. For example,
the image of a fixed collar of margin
$\varepsilon$ is covered by the three collars of
margins $\varepsilon/2,\varepsilon,2\varepsilon$.
We may start with $\varepsilon$ small enough for
all three estimates. With these margins
Lemma~\ref{i:blend} supplies the boundary regularity
and the profile and row bounds in
Hypothesis~\ref{a:testdata}. In particular the
common leaf argument is the holomorphic trial. For
(3) the chain rule gives the growth and conjugate
derivative bounds along that trial directly from the
assumed first jets of $E_j$. The gaps in (3) use
the same independent argument at both levels.

\focus{Applying the three estimates.}
For (1) use Theorems~\ref{a:uniqueness} and
\ref{a:recovery}. The additional constant tests for
recovery exist for every real $p$ in a small open
box by taking $r(s)=p$ on one late ray. Any sequence
violating real vanishing or the displayed limit would
violate the corresponding uniform conclusion for the
family just constructed.

For (2) apply Proposition~\ref{a:erase}. To see that
one flank margin and positive rate work at sites,
argue by contradiction. At step $m$ choose an
offending site on a flank of margin at most $1/m$,
with $|\rho_m|\le1/m$, where the earlier row exceeds
$m e^{-V_j/m}$. If no bound as claimed exists, such
sites occur arbitrarily late in the relevant limit.
On one of the two families constructed above they
eventually belong to any fixed allowable flank.
The uniform bound~\eqref{a:earlier} on that family
contradicts the chosen violations, since the two
values of $V_j$ have ratio tending to one.

For (3) apply Proposition~\ref{a:center} with
$N+1$. If $U_0^{N+1}|E_j|$ had no uniform bound
for any sufficiently small active margin, choose
offending sites on active parts with the margin
tending to zero and this product tending to
infinity. They eventually belong to the active
parts for the margin of the resulting family.
This contradicts the proposition. The bound with
$N+1$ implies the asserted limit with $N$ since
$U_0\to\infty$. Thus the margin can be fixed
before specifying how small the product in (3)
has to become.

For each of (1)--(3) we kept $A$ fixed throughout
the argument. In (3) its initial choice included
the thresholds for the assumed gaps. For (1) the
assertion concerns only the ray. The bound in (2)
holds on a whole flank, and the bound with $N+1$
in (3) holds on a whole active part. Both bounds
persist on restricting to smaller such regions.
Thus Lemma~\ref{a:finite}(1) gives common bounds
and margins in \textup{(F)} and \textup{(I)}
for these requests.
\end{proof}

\subsubsection{Derivatives of an exponentially accurate equality}

We have a bound on the value of the remainder in
\eqref{i:joint}. A small function can have large
derivatives, so this bound alone tells us little
about the differentiated equality. We combine a
deeper expansion with a coarse bound on one more
derivative. This use of lower and higher derivative
bounds is related to the Landau--Kolmogorov
inequalities \cite{LandauKol,Kolmogorov}. Here we give the
finite difference argument on short segments to
keep control of the derivatives at the original
cutoff.

\begin{lemma}[Differentiating a join]\label{i:differentiate}
For every tree on a graph profile, \eqref{i:joint} can be
differentiated in the real and imaginary coordinates
of $(s,r)$ to any fixed order, with an error
$O(e^{-d R_j})$ at the same cutoff. The derivative
acts on the entire finite sum, including its phases.
\end{lemma}
\begin{proof}
Fix a word of $k$ partial derivatives. Reserve
$K<K'<4$ and wider active and flank margins for
the nearby arguments below. At $K'$ first fix
a preliminary side parameter giving bounded state
jets through $k+1$. Apply the growth estimates for
the upper row there. On a flank its jets through
this order cost at most $\exp(C_0 R_j)$, since
$\log(1+1/|h|)=o(R_j)$. This bound persists on
restriction to any larger $A$. Positive derivatives
of the phase node $z_j^{[j]}$ through this order
cost $\exp(o(R_j))$ by the log-node estimates and
the bounded state jets.

Let $E_{d_{\rm hi}}$ be the error in \eqref{i:joint} at a
higher cutoff $d_{\rm hi}$. For a fixed finite list of terms,
their jets through order $k+1$ cost at most
\[
                     \exp((-\lambda+\vartheta)R_j)
\]
for any chosen $\vartheta>0$ on collars, and on the
whole flank after increasing $A$. Indeed apply
Lemma~\ref{a:budget} to the lower jets, then
absorb the phase derivatives with the remaining
margin. At a leaf the coefficient jets are
bounded. Thus taking $\vartheta\le1$ gives a growth
exponent $C$ for the jets of $E_{d_{\rm hi}}$ independent
of $d_{\rm hi}$. For instance take $C>C_0+2$ and
$C>2-\inf(\operatorname{supp}F_j)$ if the
row $F_j$ has nonempty support.
The requisite increase in $A$ can wait until
we know $d_{\rm hi}$.

Choose $\sigma_{\rm step}>C+|d|+1$, then $d_{\rm hi}>d+k\sigma_{\rm step}+1$, also $d_{\rm hi}>d$.
Choose $\vartheta\le1$ smaller than every positive
gap $\lambda-d$ for $d<\lambda\le d_{\rm hi}$. Now increase $A$ for
this finite list and the order-$d_{\rm hi}$ value estimate,
using the reserved margins.
Use successive forward differences in the prescribed
directions with common step $a=e^{-\sigma_{\rm step} R_j}$ computed
at the original site. The entire small parallelepiped
of arguments is admissible for the estimates with
room to spare by Lemma~\ref{i:room}. Its $R_j$ differs
by $o(1)$ from the original one. The bounds
are uniform over this entire parallelepiped. Indeed,
a sequence of points violating either bound would
still satisfy the site conditions in the enlarged
regions of Lemma~\ref{i:room}(2). Their real parts
remain in a slightly larger box and their changed
ratios $\Im r/h$ still tend to zero there, since
$e^{-\sigma_{\rm step} R_j}/|h|\to0$ on a flank by
Lemma~\ref{a:price}. Such a sequence would contradict
Lemma~\ref{i:criterion}. The difference
quotient of $E_{d_{\rm hi}}$ is at most
$O(a^{-k}e^{-d_{\rm hi} R_j})$. By repeated integration of
the directional derivatives it is the average of the
desired derivative over this parallelepiped, and
differs from that derivative at the original site
by $O(a e^{C R_j})$. Both errors are $O(e^{-d R_j})$.
Finally, the finitely many additional terms $d<\lambda\le d_{\rm hi}$
have all these derivatives $O(e^{-d R_j})$ by the
termwise bound. This proves the formula, including
for repeated directions. For the collar assertion
at any original fixed $A$ observe that each fixed
collar eventually lies inside the zone for the
increased $A$. The estimates just obtained there
apply to exactly the same local functions.
\end{proof}

\begin{corollary}[Convergence of clean jets]\label{i:center}
Let a full clean tree on a graph profile have central
rows $F_j$ and common central leaf $g(r)$. At every
fixed order $k$, the mixed real jet through order $k$
of $F_j(s,r)-g(r)$ tends to zero on the active part
of each level $j$. This can require a larger side
parameter $A$ for each $k$. On the intersection
with a fixed core the result holds with the original
side parameter. This includes the initial row
of any subtree reached by following zero edges
from the top. Such a row need not be holomorphic.
The holomorphy hypothesis concerns the root of
the original full tree.
\end{corollary}
\begin{proof}
At each central join choose a positive cutoff strictly
below the first positive exponent, if any. There is
only the central term, with constant phase factor one.
Lemma~\ref{i:differentiate} gives an exponential bound
on the difference of the two actual central jets. For
each differential operator $\partial^\alpha$ in the
real coordinates of $(s,r)$, $|\alpha|\le k$, set
$E_j=\partial^\alpha(F_j-g)$ and $E_{-1}=0$.
These functions have the permitted first-jet growth
and damped conjugate derivatives, by the estimates
through order $k+1$ and commutation of derivatives.
They are holomorphic at the top. Fix $A$ large
enough for the finitely many whole-flank gaps just
proved and apply Lemma~\ref{i:realize}(3).
It gives convergence at all the required sites
on slightly smaller active parts. Every fixed
core eventually lies in this more restricted
zone. At this stage we need only estimates for
the derivatives as functions. We have yet to
construct their coefficient trees.
\end{proof}

\subsubsection{A Taylor estimate across successive active parts}

\begin{lemma}[Vertical Taylor estimate]\label{i:vertical}
Suppose symmetric rows $\Psi_j$ have uniformly bounded
mixed jets through order $N$, holomorphic top along
the real sites, and exponentially small gaps of jets
through order $N-1$ at the joins. Include a common
holomorphic leaf $\Psi_{-1}(r)$. Let $\Psi$ be
the real top function on the ray. Then
\[
 \Psi_j(u+ih,p+ih \rho)=
     \sum_{k<N}\frac{i^k}{k!}D^k \Psi(u,p)[(h,h\rho)^k]
                         +O(|h|^N)
\]
at the active sites of $j$. For $j=-1$ use the flank
of $0$ and the remaining heights up to $4/w_0$.
\end{lemma}
\begin{proof}
Join the real site to the given site by
$(u+i\tau,p+i\tau \rho)$, $0\le\tau\le h$, reversing
orientation for negative $h$. Use the predicted
geometry along this segment. Its angle estimates and
nesting apply also to this segment, since the real
base is fixed and the ordinary polynomial along
the segment has bounded first two derivatives,
with the correct real velocity up to an $o(1)$
ordinary change. Equivalently use the trial
$r(\zeta)=p+\rho(\zeta-u)$ locally to measure these
angles. There is one crossing of each intervening
collar. Choose the crossing height at a sufficiently
small fixed margin at which all the jet estimates
hold. Work on a smaller active part at the
endpoint if needed, so the crossing into the
desired row takes place before that endpoint.
On the last row we may take the endpoint even
on the side of the $(A,K)$ zone, using estimates
on a larger zone as in Lemma~\ref{i:room}.
There are at most $q$ crossings.

On each closed subsegment use the actual row there.
Taylor's formula with integral remainder, or
integration by parts applied separately on these
subsegments, gives the Taylor expansion at zero
with a remainder $O(|h|^N)$ and additional terms
\[
 \sum_{\tau_l}\sum_{k<N}
       \frac{(h-\tau_l)^k}{k!}
       \bigl(\Psi_{\rm after}^{(k)}(\tau_l)
                         -\Psi_{\rm before}^{(k)}(\tau_l)\bigr).
\]
Superscripts here denote derivatives along the
segment. Each jump is $O(e^{-a R_l})$ at the
crossing of level $l$. Since $|\tau_l|\asymp1/w_l$
and $R_l\gg\log w_l$, it is $O(|\tau_l|^N)$,
hence $O(|h|^N)$. The initial polynomial is the
one displayed because the top is holomorphic at
the real site. Bounds along the whole segment
follow by Lemma~\ref{i:criterion} and compactness,
also for moving endpoints and arbitrarily tiny
nonzero heights.
\end{proof}

In particular this applies to the central rows of
a symmetric clean full tree by
Corollary~\ref{i:center}. It applies to a profile
itself for every larger fixed order once its
bounds and gaps of that order are known.
No fixed complex radius for the top germ was used.

\source{Hilbert16/Flags/Variations/ReadyThread.lean}
\source{Hilbert16/Flags/Intrinsic/PanelGate.lean, PreparedDeck.lean}
\source{Hilbert16/Flags/Deck.lean, ProfilePredict.lean, VerticalTaylor.lean}

\subsubsection{Selecting a pivot on the old graph}

\begin{lemma}[Bounded real functions]\label{i:clean}
Suppose the top of a full tree on a graph profile
represents a real-valued germ on real inputs. Assume
it has a finite limit at the real starting points
as the ordinary parameter tends to its centre.
There is a symmetric clean tree with this same real
top germ. Its central leaf is real
on the real box, and its value and ordinary derivatives at
the centre give the limits there of the corresponding real
ordinary jets of the function.
\end{lemma}
\begin{proof}
As in Lemma~\ref{a:symmetry}, reflect each row by
$F_j^*(s,r)=\overline{F_j(\bar s,\bar r)}$ and
interchange the two leaf sides under reflection.
The profile commutes with conjugation by
Definition~\ref{i:profile}, as does its predictor.
Thus the predicted regions are invariant, the weights
are unchanged and each exponential in~\eqref{i:joint}
is conjugated. The reflected rows satisfy the same
jet, defect and transition bounds of
Definition~\ref{i:trees}. Averaging the two trees
row by row preserves these bounds and the real
top germ.

The asserted joint limit implies a uniform bound on a fixed small
real ordinary neighbourhood at all late starting points.
Indeed failure would give unbounded values for
ordinary inputs tending to the centre along a
subsequence of anchors. If there is a first nonzero
coefficient, Lemma~\ref{i:realize}(1) identifies its two
lateral values. Its exponent cannot be negative. Indeed
choose a real ordinary point in this neighbourhood where
the coefficient is nonzero. Such points exist by the
identity theorem applied in each variable. Along the
constant ordinary test through that point, the negative
monomial tends to infinity, contradicting the bound.
The argument includes the case of a coefficient which
vanishes at the centre.

At each central row delete its children of negative
exponent, leaving the actual function of that row
unchanged. All leaves below these children, and all
their predecessors, are zero germs. This remains true
if the full tree is formally zero. Follow the path
of zero exponents, adjoining missing zero edges with
zero subtrees if necessary. Lemma~\ref{i:realize}(2)
then allows the deletions in
\eqref{i:joint} at any prescribed cutoff. In detail,
there are finitely many negative children at that row.
One can request an order exceeding the cutoff plus
the greatest absolute value of their exponents. The
bound at the scale $V_j$ on the flank gives this
order by shrinking the flank margin. The hypotheses
of Lemma~\ref{i:realize}(2) concern the negative
subtrees of the \emph{original} tree at the
successive zero edges. Apply the lemma there
before removing any edge. The resulting bound does
not assert that the deleted actual child
rows are zero. The jet and defect estimates of the
retained rows are unchanged. If the central leaf is
nonzero on either side, it is the first nonzero
coefficient, hence equal on both sides. Otherwise
both lateral germs there are zero. Conjugation
symmetry now gives reality of the central leaf.
Corollary~\ref{i:center} proves the jet assertion.
\end{proof}

In particular, suppose our old independent ordinary
coordinates are $(r,t)$, with $t$ scalar, and the
real equation $\Phi=0$ is regular at the base in the
sense of Definition~\ref{e:protocol}(4). Thus
$\Phi$ tends to zero at $(r_*,t_*)$ with
$\Phi_t$ tending to a nonzero value. After cleaning,
the successive central rows of its tree will be denoted
by $D_j$ and its common leaf by $\phi$. We have
\begin{equation}\label{i:pivot}
      \phi(r_*,t_*)=0,\qquad \phi_t(r_*,t_*)=\ell\ne0.
\end{equation}
We have taken the derivative of the function \emph{on}
the old graph. The ambient derivative keeping all
previously restored coordinates fixed would not
in general satisfy \eqref{i:pivot}.

\subsubsection{Solving at every level}

The construction of a solution at each level
follows \cite{LeanH}. We give the common real
predictor, the contraction discs and the
comparison of neighbouring solutions explicitly.

The following notation describes how to locate the
old arguments at which to solve a new equation.
Write $S(u,p,t)$ for the old real state and
$t_{\R}(u,p)$ for the real solution on the ray
when it exists. The resulting real state is
$\widetilde S(u,p)=S(u,p,t_{\R}(u,p))$.
Use the fixed order $M$ of
Construction~\ref{i:margins}. Denote the
predictors~\eqref{i:predict} of $S$, $t_{\R}$
and $\widetilde S$ by $T$, $\widehat t$ and
$\widetilde T$, respectively.

For $s=u+ih$, $h\ne0$, $p=\Re r$ and a fixed
$C>0$, consider the disc of old arguments $t$ given by
\begin{equation}\label{i:pad}
            |t-\widehat t(s,r)|\le C|h|^M .
\end{equation}
We need two estimates throughout this disc.
The first makes $(s,r,t)$ an old site and the
second compares the old and new predicted
geometries there.
\begin{align}
 \Re t-t_{\R}(u,p)&=O(h^2),\qquad \Im t/h=o(1),
                       \label{i:oldsite}\\
 T(s,r,t)&=\widetilde T(s,r)+O(|h|^M).
                       \label{i:composepred}
\end{align}

\begin{proposition}[Graph profile of a regular solution]\label{i:advance}
Let $Y_j$ be a graph profile in the independent
ordinary variables $(r,t)$, with $t$ scalar. Assume
that a symmetric clean full tree satisfies
Definition~\ref{i:trees} on this profile.
Write $D_j$ for its central rows and $D_{-1}=\phi$
for its common central leaf. Assume~\eqref{i:pivot}.
Then locally about $r_*$ the following hold
in \textup{(F)} and \textup{(I)} at sites.
\begin{enumerate}
\item \emph{Real and limiting solutions.}
On the real ray the top equation has a unique
solution $t_{\R}(u,p)$ in a fixed interval
about $t_*$. Its real jets converge through
each fixed order to those of $\chi(p)$, where
$\phi(r,\chi(r))=0$ and $\chi(r_*)=t_*$.
\item \emph{Allowed old inputs.}
For every fixed $C>0$ the estimates
\eqref{i:oldsite} and~\eqref{i:composepred}
hold uniformly on~\eqref{i:pad}. On the active
part or flank of a level $j$ predicted by
$\widetilde T$, the entire disc consists of
inputs in the corresponding old region at
the same $A$, any fixed $K'$ with $K<K'<4$
and the enlarged margins of
Lemma~\ref{i:room}(1).
\item \emph{Solutions at all levels.}
There is a graph profile in $r$ with states
\begin{equation}\label{i:advanceform}
 \widetilde Y_j(s,r)=Y_j(s,r,t_j(s,r)),\qquad
                D_j(s,r,t_j(s,r))=0 .
\end{equation}
Here $t_{-1}(r)=\chi(r)$ and
$t_{q-1}(u,p)=t_{\R}(u,p)$. For $h\ne0$ and
each sufficiently large fixed $C$, $t_j$ is
eventually the unique zero in~\eqref{i:pad}
on the active part of $j\ge0$. The $t_j$ satisfy
the profile and gap estimates of
Definition~\ref{i:profile}(1)--(4), with
$\widehat t$ as the predictor of $t_j$.
The new regions use $\widetilde T$, and
the weights at $j$ use $\widetilde Y_j$.
On a sufficiently thin flank of $j$ both
$t_{j-1}$ and $t_j$ belong to~\eqref{i:pad}.
Their whole segment is available at level
$j-1$ of the old graph, including the leaf
domain when $j=0$.
\end{enumerate}
\end{proposition}

\begin{proof}
\focus{The real solution (item 1).}
First solve in the real variables $(u,p)$ on the
ray. This suffices to locate the complex domains
along that ray. The assertion about a real
solution in \emph{all} free and ordinary inputs
will be proved separately in Lemma~\ref{i:realgraph}.
Take a small fixed product box about $(r_*,t_*)$,
using the implicit function theorem at the leaf.
On a slightly smaller box the derivative $\phi_t$
differs from $\ell$ by less than $|\ell|/8$,
also in complex coordinates. Choose a real
$t$-interval on whose endpoints $\phi$ has strictly
opposite signs uniformly over a smaller real
$r$-box. By Corollary~\ref{i:center} the real
top equation on the ray has the same endpoint
signs and derivative close to $\ell$. It has a
unique real analytic solution $t=t_{\R}(u,p)$ on this
box for late real sites. It tends to $\chi(p)$
in \textup{(F)} and \textup{(I)}. Differentiating its equation
gives convergence of all real jets to those of
$\chi(p)$ independent of $u$. Indeed for a derivative
of order $k>0$ the coefficient of the highest
derivative of $t_{\R}$ is $(D_{q-1})_t$ and the remaining
terms involve only lower derivatives of $t_{\R}$ and
convergent jets of $D_{q-1}$. This proves the
claim by induction. The new real state
\[
                   \widetilde S(u,p)=S(u,p,t_{\R}(u,p))
\]
therefore has the same convergence to the new
limiting state $Y_{-1}(p,\chi(p))$.

\focus{Locating the old inputs (item 2).}
In $\widehat t$ the linear term is purely imaginary
and the terms of higher degree are $O(h^2)$.
The radius of~\eqref{i:pad} is $O(|h|^M)$ for
fixed $C$, so the real estimate
in~\eqref{i:oldsite} holds on the entire disc.
The imaginary estimate uses $\partial_u t_{\R}=o(1)$,
bounded $\partial_p t_{\R}$
and $\Im r/h=o(1)$. To prove~\eqref{i:composepred}, first
re-expand the real coefficients of $T$ from
$(u,p,\Re t)$ at $(u,p,t_{\R}(u,p))$. Through total degree
$M-1$ this gives precisely the Taylor polynomial
of $S$ with increments $(ih,i\Im r,t-t_{\R}(u,p))$.
The omitted terms are $O(|h|^M)$ by the real
jet bounds and~\eqref{i:oldsite}. Substituting the
polynomial of $t_{\R}$ gives \eqref{i:composepred}
by the chain rule for Taylor polynomials.

Take the reference profile for $\widetilde T$
at the new site given by Lemma~\ref{i:room}(4).
By~\eqref{i:composepred} both predictors lie
within $O(|h|^M)$ of this reference profile.
Their real bases differ by $O(h^2)$, and their
real velocities by $o(1)$ by the real jet estimates.
The reference profiles have common $C^2$ bounds
and range in a common compact set after
restriction near the ordinary centre.
Lemma~\ref{i:room}(1) therefore applies uniformly. On the predicted
new active part all inputs of \eqref{i:pad}
lie in the corresponding old active part with
slightly enlarged margins. The same is true on
the flanks. We have used only the \emph{real}
new solution in this argument, so the old estimates
are available to construct the complex one.

\focus{Accuracy of the prediction (item 3).}
Apply Lemma~\ref{i:vertical} to the old central
equation at $t=\widehat t$, with real ordinary
base $(p,\Re\widehat t)$. Re-expand its polynomial
as in \eqref{i:composepred}. Through degree $M-1$
it agrees with the Taylor polynomial of the
identically zero real function
\[
                       D_{q-1}(u,p,t_{\R}(u,p)).
\]
Consequently $|D_j(s,r,\widehat t)|\le C_0|h|^M$
for all active $j$. Use the finite list of estimates
needed at order $M$ to fix the present geometric
margins. By the same Taylor computation for the leaf
on the outer heights of Lemma~\ref{i:vertical},
$\phi(r,\widehat t)=O(|h|^M)$ there. It follows from
the derivative bound on the leaf box that
$\chi(r)-\widehat t=O(|h|^M)$ at these heights.

\focus{Existence and agreement.}
On \eqref{i:pad} the real differential of $D_j$
in the two real coordinates of $t$ differs from
multiplication by $\ell$ by less than $|\ell|/2$,
by Corollary~\ref{i:center}. This holds on the
whole disc for every fixed $C$ by \eqref{i:oldsite}
and Lemma~\ref{i:criterion}. Take $C>2C_0/|\ell|$.
The map $t\mapsto t-D_j(s,r,t)/\ell$ contracts
the disc into itself. Its unique fixed point is
$t_j$. The inequality for $C$ puts the fixed
point strictly inside the disc. It varies smoothly
by the real implicit function theorem in the two
real components of the complex unknown. At the
top the equation is holomorphic in all its variables,
so the holomorphic implicit function theorem applies.
At every level uniqueness and reflection give symmetry.
At $h=0$
use $t_{\R}$ and the holomorphic implicit germ about
the real site. For each fixed such base point, the
solution on the approaching wedge agrees locally
with that germ by continuity and local uniqueness.
For all requests on this graph take the fixed
degree $M-1$ of Construction~\ref{i:margins}.
At a site where two requests
give discs with different constants $C$, the
discs are concentric. The zero in the smaller
one is the unique zero in the larger one.
Thus the local representatives agree, including
when an estimate is made on a smaller region
or farther down a ray. If one later uses a
higher-degree predictor of $t_{\R}$, the real
jet bounds proved in item 1 of this proposition
allow us to apply
Lemma~\ref{i:room}(3) to this scalar function.
Its disc is contained in one of the original
degree with a larger fixed constant.
The same argument identifies the solutions.

\focus{Jets and defects.}
The real two-by-two differential in the last
variable has uniformly bounded inverse. At the
side parameter chosen for the solve the jets of
$t_j$ through any fixed order grow at most as
$\exp(C H_j)$. Indeed each successive implicit
derivative involves this inverse, jets of the old
equation and only lower derivatives of $t_j$.
To get \emph{bounded} jets through a given order,
first take $A$ large enough for
Corollary~\ref{i:center} through that order.
The very same formulas then give bounded jets.
For an independent complex coordinate $\xi$ of
$(s,r)$ the conjugate derivative satisfies
\[
 (D_j)_t\,\partial_{\bar\xi}t_j
  =-(D_j)_{\bar\xi}
     -(D_j)_{\bar t}\,\overline{\partial_\xi t_j}.
\]
Here the subscripts are Wirtinger derivatives at
the old input $(s,r,t_j)$. The coefficient on the
left is bounded away from zero. On the right both
terms are damped. Further differentiation gives
damping in every fixed order by the product and
chain rules. The weights are at exactly the new
input because the state there is defined by
\eqref{i:advanceform}. The new state has the same
jet and defect bounds by composition. It differs
from $\widetilde T$ by $O(|h|^M)$ by the old
profile estimate and \eqref{i:composepred}. At
the outer heights this conclusion also holds for
the new limiting state, by the bound for
$\chi-\widehat t$ and the corresponding old
estimate. Extending the last analytic leaf
segment in Lemma~\ref{i:vertical} gives room
beyond $4/w_0$ if needed.

\focus{Gaps at a join.}
The two solved coordinates on the flank of $j$
lie in a common disc \eqref{i:pad}, also at
$j=0$. At $t=t_j$, \eqref{i:joint} for $D_j$
with a small positive cutoff gives
\[
               |D_{j-1}(s,r,t_j)|=O(e^{-aR_j}),
\]
where for $j=0$ the function is $\phi$. Along the
segment in the disc the lower $t$-differential
differs from multiplication by $\ell$ by less
than $|\ell|/2$. Integration on this segment
and $D_{j-1}(s,r,t_{j-1})=0$ give
\begin{equation}\label{i:tgap}
                         |t_j-t_{j-1}|=O(e^{-aR_j}).
\end{equation}
To compare through order $k$ fix $A$ large
enough for bounded jets through $k+1$ and for
the differentiated whole-flank estimate of
order $k$. The old jets of the two equations at the same
$t_j$ differ exponentially little by
Lemma~\ref{i:differentiate}. Moving the lower jet
along the segment to $t_{j-1}$ costs at most the
length times a bounded jet of one higher order.
The formulas for the implicit derivatives involve
only sums, products and inverse matrices with
bounded inverses. For two such matrices use
$U^{-1}-V^{-1}=U^{-1}(V-U)V^{-1}$.
Induction proves \eqref{i:tgap} for all the
requested jets, with a possibly smaller rate.
Apply the same segment comparison to the old
state and then the chain rule. This proves the
gap assertion for $\widetilde Y_j$.

\focus{Common thresholds.}
For hypothesis (c) of Lemma~\ref{a:finite} the
fixed finite request consists of the endpoint
signs, real jets through order $M+1$ for
the predictor and its $C^2$ bounds, the
vertical estimate giving $C_0$, and
the first-derivative estimate on~\eqref{i:pad}.
These give existence and agreement on overlaps
by the concentric-disc argument. Include the
bounds and gaps through order two in the choice
of the base threshold for the new profile.
A request for additional derivatives or gaps
through order $k$ uses the same solution, the old
jets through $k+1$ and the differentiated gap
estimate through $k$. Once these inputs hold,
the implicit formulas and segment comparison
use only points at the same real time. Thus
the time advance in (c) is $t_{\rm adv}=0$.

For (a) the old profile and equation have a common
individual index threshold after taking the larger
one. For (b) the domains can be restricted as
in Construction~\ref{i:margins}. We keep the
ordinary box and leaf equation chosen for the
solve. Lemma~\ref{a:finite}(2) gives \textup{(F)}
and \textup{(I)}, retaining the index of (a)
in \textup{(I)} for all orders.
\end{proof}

\begin{example}[Two independent derivatives]
In Example~\ref{i:twosolve} let $t=c(x,r)$ be the
real solution. Differentiating the \emph{equation}
with $L=e^{x+c(x,r)}$ gives exactly
\[
       c_r=\frac{1}{1+L e^{-L}},\qquad
       c_x=-\frac{L e^{-L}}{1+L e^{-L}} .
\]
At the lower level $t_0=r$ the two derivatives are
$1$ and $0$. The differences from the top
derivatives include a factor $L$, which grows
at real sites but costs less than any prescribed
positive fraction of the exponential order.
\end{example}

\observation{The disc of radius $C|h|^M$ locates one
solution at each level. Its radius is never used as
the error in a signed expansion. The exponentially
smaller gap between two exact solutions is what
enters that expansion.}

\source{Hilbert16/Flags/RecordPivot.lean, ProfileProgress.lean}
\source{Hilbert16/Flags/ProfileAdvance.lean, ProfileLocal.lean}
\source{Hilbert16/Flags/CoreSolve.lean, ProfileLink.lean}

\subsection{Restriction of expansions to an implicit graph}
\label{i:transportchapter}

Consider a join at which the upper state solves for a coordinate
$t_j$ and the lower state for $t_{j-1}$. To use the old expansion,
hold the independent $t$ equal to $t_j$. This gets the exponential
phase precisely right. The lower coefficients are now evaluated
at the wrong $t$. We shall expand them along the short segment
from $t_{j-1}$ to $t_j$. The coefficients in this second expansion
involve ordinary derivatives on the old graph. We first show why
these derivatives themselves have trees.

\subsubsection{Arithmetic and differentiation on a graph}

We use the data of Definition~\ref{i:data}. A
real ordinary direction $\nu$ varies the real
parts of the parameters, with the imaginary
parts held fixed.

\begin{lemma}[Operations on a graph profile]\label{i:operations}
Trees on a graph profile admit sums and products. Full clean
trees admit holomorphic operations near their central
values, giving full clean trees. Their central rows are
the corresponding operations on the old central rows.
The same rule holds for their central subtrees.
\end{lemma}
\begin{proof}
Lemma~\ref{a:arithmetic} uses the upper phase
and the lower arguments. Products of the allowed
growth bounds are again allowed, and multiplying
a damped derivative by such a bound preserves
damping. This proves the arithmetic rules.

For a holomorphic operation $G$, shrink the ordinary
box once so the limiting tuple stays in a smaller
polydisc in the domain of $G$. Corollary~\ref{i:center}
at order zero keeps the actual central values there
too, after fixing a sufficiently large $A$.
At a join let $F$ denote the tuple of upper
central values and $C_b$ its tuple of lower
children at exponent $b$. By \eqref{i:joint}
at a small positive order the increment $F-C_0$
is exponentially small. Taylor expand $G$ at
$C_0$, with this increment. In the polynomial
part substitute the expansions of $F-C_0$,
all with the same upper phase $z_j^{[j]}$.
The coefficients are exactly \eqref{a:collection},
evaluated entirely at the lower state. The
positive lower bound on the nonzero exponents
gives the same finite Taylor calculation as in
the proof of Lemma~\ref{a:exactcalc}(3).
For the site estimates, each of the finitely
many coefficients in the polynomial costs at
most $\exp(C H_{j-1})$ if $j>0$ and is
bounded on smaller compact sets if $j=0$.
Lemma~\ref{a:budget} absorbs these costs into
the strict gaps of the finitely many discarded
terms, on each fixed collar and, for sufficiently
large $A$, on the whole flank.

By induction from the leaves the derivatives of
$G$ at $C_0$ have trees on the lower central
subtrees. This uses convergence at those levels,
already given by the full clean trees. The jet
and defect bounds for the new roots follow
by the chain rule in the independent $(s,r)$.
All derivatives of $G$ are holomorphic on the
same polydisc, so the original choices of that
disc and the base threshold for $A$ suffice
for the whole tree.
\end{proof}

\begin{lemma}[Ordinary derivative trees]\label{i:derivative}
With the data of Definition~\ref{i:data}, every ordinary
derivative of a row of a tree on the profile has a tree
at that level, with the derivative itself as root.
Differentiating a clean full tree gives a clean tree
with central rows the actual derivatives of the old
central rows. All orders can use the same ordinary
leaf domain after intersecting with that of the data.
\end{lemma}
\begin{proof}
First obtain a tree for the phase velocity
$Q=\partial_{\nu} z_j^{[j]}$ at level $j$ with first support
in $[0,\infty)$. For a free node it is zero. For the
dependent nodes through $j$ differentiate their exact
identities at the upper input in increasing order of
index. Suppressing the superscript $[j]$, the formula is
\[
       \partial_{\nu} z_l
       =z_l\left(\sum_{k<l}A_{lk}\partial_{\nu} z_k
                     + D h_l(Y_j)\,\partial_{\nu} Y_j\right).
\]
Here $h_l$ is the ordinary background in the logarithm
of the node. Replace $z_l$ for each dependent $l\le j$
by $M_{j,-A_l}\exp h_l(Y_j)$, padding $A_l$ by zeros.
Its $j$th exponent is zero. All required products and
ordinary operations on the state are available by
Lemma~\ref{i:operations}. The background in the layout
is affine, and the exponential of it is entire. This
proves the support assertion. In particular a large
phase velocity can be represented using slower signed
orders without a loss in the current exponent.

Proceed by induction from the leaves. The derivative
of a leaf is its ordinary derivative on each side.
At level $j$ let $F_\lambda$ be the old children and $Q_l$
the children of the chosen velocity tree. With zero
children understood, take as child at exponent $b$
\begin{equation}\label{i:derivativechild}
          \partial_{\nu} F_b
               -\sum_{\lambda+l=b} \lambda\,F_\lambda Q_l .
\end{equation}
These are lower trees by induction and arithmetic.
The supports are left finite, as in multiplication.
The root is the actual $\partial_{\nu} F$. Its smoothness,
growth and defects use one more order of the old
estimates. At the join differentiate the finite sum
by Lemma~\ref{i:differentiate}. The phase derivative
is $-\lambda e^{-\lambda z_j^{[j]}}Q$. Expand $Q$ at the same
join and collect like powers. For a given cutoff
one first takes both expansions far enough beyond
it to absorb their growth losses, exactly as in
Lemma~\ref{a:arithmetic}. This proves
\eqref{i:derivativechild}. If the old first support
is nonnegative, the term at $b=0$ in the sum has
factor $\lambda=0$. Thus on the clean branch one takes
only ordinary derivatives down to the common leaf.

Repeat for higher derivatives. The only additional
data used are the same phase velocities, whose row
formulas use finitely many of the state and monomial
trees. Derivatives of holomorphic leaves are defined
on their original domain. No new domain shrink is
needed as the order increases. Fix the phase
velocities and the trees of the finitely many
ordinary factors $\exp h_l(Y_j)$ at the outset.
Iteration uses only sums, products and derivatives
of these data. The growth bounds for higher jets
already hold at the base side threshold.
There is no need at each order to enlarge that
threshold to ensure convergence of a new central
jet just to construct its signed tree.
\end{proof}

We needed the stored velocity trees to get
\eqref{i:derivativechild}. In contrast, the convergence of
the actual clean jets in Corollary~\ref{i:center} was
proved before constructing these trees. This order permits
the same argument at a new solve without assuming that
we already know how to differentiate on the new profile.

\subsubsection{One expansion across a join}

\begin{symbols}{Calculations at a join of level $j$}
$Z,\ R$ & The exact upper node $z_j^{[j]}$ on the
new graph and its real part\\
$\mathrm{X}^b$ & Formal power evaluated as $e^{-bZ}$
for a real exponent $b$\\
$d,\ d_{\rm hi}$ & Desired scalar cutoff and cutoff
taken in an old expansion\\
$d_{\rm seg},\ d_{\rm mid}$ & Accuracy of the Taylor
estimate along the segment and accuracy of the
series for $\Delta$, respectively\\
$A_{b,k},\ B_{b,k}$ & Taylor coefficients in the old
unknown $t$ for the function and the equation\\
$J,\ \mathcal H$ & Lower slope and formal series
for the exact displacement $\Delta=t_j-t_{j-1}$\\
$\Gamma,\ \sigma$ & Additive monoid of pivot orders and
a positive lower bound for its positive generators\\
$\operatorname{ev}$ & Evaluation at the solved lower
argument $t_{j-1}$\\
Letters reused locally & $R$ elsewhere denotes a rate map.
In this calculation $J$ is a scalar function. In the
calculus on moving tests $J$ is an ordinary domain.\\
\end{symbols}

Take the profiles of Proposition~\ref{i:advance}, and assume
that the old profile has the data of Definition~\ref{i:data}.
Fix a level $j$. At its join abbreviate
\[
       Z=z_j(X_n(s),\widetilde Y_j(s,r)),\quad R=\Re Z,
       \qquad \Delta=t_j-t_{j-1}.
\]
Letters $b,c$ below denote real exponents. The abstract variable
$\mathrm{X}$ in $\mathrm{X}^b$ obeys $\mathrm{X}^b\mathrm{X}^c=\mathrm{X}^{b+c}$. We evaluate
$\mathrm{X}^b$ as $e^{-bZ}$, also for nonintegral $b$.
This specifies the power without a further choice
of logarithm. In the equation for $\Delta$ we
keep $Z$ fixed at its exact upper value.

Let $\mathcal R$ be the complex ring of functions represented
by old lower trees, with the arguments $(s,r,t)$ still
independent. For $j=0$ use the pairs of holomorphic leaf
functions. We can work with formulas in this ring and keep
a tree for each formula. We only use identities of functions
on their respective late domains. In particular a reciprocal
of a clean unit multiplied by that unit is one there.
Write $\operatorname{ev}$ for evaluation of these functions
at $(s,r,t_{j-1})$ on the join, using the appropriate
side of a leaf. We record how to bound these evaluations.

\begin{lemma}[Lower coefficients at a join]\label{i:loss}
Fix any finite list of elements of $\mathcal R$ and
derivatives of them, and any $\vartheta>0$. Each has
modulus $\le e^{\vartheta R}$ eventually on a fixed
collar, and on a sufficiently thin whole flank for
$A$ sufficiently large. The bound holds along the
entire segment $[t_{j-1},t_j]$. One may include
any fixed finite products in the list.
\end{lemma}
\begin{proof}
For $j=0$ use compactness in the leaf domain.
For $j>0$ take each lower growth bound at a fixed
preliminary parameter. The whole upper sector
lies in the corresponding lower core eventually.
Choose the upper flank thin enough for the lower
active parts. Proposition~\ref{i:advance}(3) supplies
the segment, and the bounded first derivatives
of the old state give a change $O(e^{-aR})$ on
it. Thus the upper and lower node comparisons
of Lemma~\ref{i:blend} hold along it. For a
product add the growth constants. Apply
Lemma~\ref{a:budget} to the resulting finite list.
This last choice of $A$ never changes a coefficient
or its earlier growth constant.
\end{proof}

For a row $F$ of the old tree at $j$, let $F_b$ be its
lower child. Form the lower functions
\begin{equation}\label{i:At}
             A_{b,k}=\frac{1}{k!}\partial_t^k F_b
                 \quad (k\ge0),
\end{equation}
where $\partial_t$ now means the derivative in the
\emph{real} direction of the old independent $t$.
Use $B_{b,k}$ for these same functions made from
the central equation $D_j$. All of them lie in
$\mathcal R$ by Lemma~\ref{i:derivative}. The slope
\[
          J=B_{0,1}=\partial_t D_{j-1}
\]
has a reciprocal in $\mathcal R$. Indeed it is a
central row in the derivative of the clean pivot,
with limiting value $\phi_t$ close to $\ell\ne0$.
Take the reciprocal by Lemma~\ref{i:operations}
on the whole central branch. This one choice works
at every level and for all Taylor orders.

\begin{lemma}[The scalar segment]\label{i:chord}
For any prescribed $d_{\rm seg}$ and all sufficiently large
finite cutoffs $d_{\rm hi}$ and Taylor lengths $m$, one has
\begin{equation}\label{i:chordformula}
 F(s,r,t_j)
   =\sum_{b\le d_{\rm hi},\ 0\le k<m}
       e^{-b Z}\operatorname{ev}(A_{b,k})\Delta^k
                         +O(e^{-d_{\rm seg} R}).
\end{equation}
On the whole flank the required size of $A$,
smallness of the margin and starting threshold
may depend on these finite choices.
\end{lemma}
\begin{proof}
Apply the old \eqref{i:joint} at exactly
$(s,r,t_j)$. By Proposition~\ref{i:advance}(2)--(3)
the solution $t_j$ lies in~\eqref{i:pad} and
satisfies~\eqref{i:oldsite} and~\eqref{i:composepred}.
Thus we are on the old flank with the reserved
margins. Its upper phase is exactly
$Z$. For each child in the finite cutoff take
Taylor's formula from $t_{j-1}$ to $t_j$ on the
lower old graph. By Lemma~\ref{i:loss}
these jets cost at most $e^{\vartheta R}$ for any
prescribed $\vartheta>0$, also along the segment.

The real Taylor polynomial in the complex increment
$\Delta$ is a sum of terms in $\Delta,\bar\Delta$.
Any derivative involving $\partial_{\bar t}$ is
damped at the lower input. By Lemma~\ref{i:blend}
it is $O(e^{-P R})$ for every fixed $P$ at this
join. The same applies to the difference between
pure Wirtinger derivatives and the real derivatives
used in \eqref{i:At}, since
$\partial_{\Re t}=\partial_t^{\rm Wirtinger}
                  +\partial_{\bar t}^{\rm Wirtinger}$.
At a leaf the conjugate terms are zero.
The Taylor remainder costs at most
$O(|\Delta|^m e^{\vartheta R})$. Use $\vartheta<1$.
Fix the rate $a$ in \eqref{i:tgap} at a preliminary
$A$. This bound on the same two solutions survives
restriction to any larger $A$. Thus we can choose
the Taylor length before increasing $A$ to apply
Lemma~\ref{i:loss} at that length.
Let $-E$ be a lower bound of the support with
$E\ge0$. It suffices to take $d_{\rm hi}>d_{\rm seg}$ and
$m a>d_{\rm seg}+E+1$ for the rate $a$ of
\eqref{i:tgap}, using $P>d_{\rm seg}+E+1$
for the discarded derivatives. This proves
\eqref{i:chordformula}.
\end{proof}

\subsubsection{Formal division and its error}

We use generalised power series with real exponents.
For a related analytic setting see \cite{GenSeries}.
Our coefficients are functions on the unsolved lower
graph. At each finite cutoff all algebraic operations
will be finite. We prove an estimate for evaluation
of the truncated series separately.

Let $S_D$ be the support of $D_j$, adjoining zero
if necessary. It is nonnegative. We need the following
elementary case of the finiteness principle of
Neumann \cite{Neumann}. The additive monoid $\Gamma$
generated by the positive members of $S_D$, including
the empty sum $0$, is left finite. Indeed the positive
generators of value at most $d_{\rm mid}$ form a finite set and
have a positive minimum if nonempty. Sums of value
at most $d_{\rm mid}$ use only these generators and have
bounded length. Write $\sigma>0$ for a lower
bound on the positive generators, arbitrary if
there are none.

Define a series $\mathcal H=\sum_{\beta\in\Gamma,\ \beta>0}
 H_\beta \mathrm{X}^\beta$ over $\mathcal R$ by the identity
\begin{equation}\label{i:formal}
 J\mathcal H+
 \sum_{\substack{b\in S_D,\ k\ge0\\
                 (b,k)\ne(0,0),(0,1)}}
       B_{b,k} \mathrm{X}^b \mathcal H^k=0 .
\end{equation}
The original constant $B_{0,0}$ was removed
because $\operatorname{ev}(B_{0,0})=0$ \emph{exactly}.
It need not be the zero function on the unsolved lower
graph. The only occurrence of $H_\beta$ in the
coefficient of $\mathrm{X}^\beta$ in \eqref{i:formal} is
$J H_\beta$. All other occurrences of coefficients
of $\mathcal H$ use smaller positive indices, since
either $b>0$ or $k\ge2$. There are finitely many
such terms. Multiply their sum by $-J^{-1}$ to
obtain $H_\beta$. This constructs a unique series.
If $S_D=\{0\}$ it is zero.

\begin{lemma}[Evaluating the formal solution]\label{i:approx}
For each $d_{\rm mid}>0$,
\[
       \Delta=\sum_{0<\beta\le d_{\rm mid}}
                e^{-\beta Z}\operatorname{ev}(H_\beta)
                           + O(e^{-d_{\rm mid} R}) .
\]
\end{lemma}
\begin{proof}
Denote the finite sum by $H^{(d_{\rm mid})}$. By
Lemma~\ref{i:loss} with $\vartheta<\sigma/2$ it is
$O(e^{-\sigma R/2})$ if nonempty and zero otherwise.
Apply Lemma~\ref{i:chord} to $D_j$ with
$d_{\rm seg}=d_{\rm mid}+1$. Take $d_{\rm hi}$
and $m$ large enough for that lemma and for
$d_{\rm hi}>d_{\rm seg}$, $m\sigma>d_{\rm mid}$
and $m\ge2$.
Let $P(v)$ be the resulting finite polynomial in a
scalar $v$, omitting $B_{0,0}$ and evaluating the
remaining coefficients and exponential factors.
Its residual at the true $\Delta$ is $O(e^{-d_{\rm mid} R})$.
In $P(H^{(d_{\rm mid})})$ every term through exponent $d_{\rm mid}$
cancels by \eqref{i:formal}. No omitted term could
contribute to this cutoff. There are only finitely
many remaining terms, all of strictly larger
exponent. Apply Lemma~\ref{i:loss} to their
coefficient products with $\vartheta$ smaller than
every resulting gap above $d_{\rm mid}$.
Thus $P(H^{(d_{\rm mid})})=O(e^{-d_{\rm mid} R})$ as well.

Along the straight segment between $\Delta$ and
$H^{(d_{\rm mid})}$ the derivative $P'(v)$ differs from
$\operatorname{ev}(J)$ by $o(1)$. Each nonlinear
term of the derivative has a factor $v$ which
is exponentially small there. Each additional
linear term has a positive exponential order.
Bound the coefficients by Lemma~\ref{i:loss}
with $\vartheta$ smaller than these positive orders
and both decay rates of the segment endpoints.
These are again finite requirements, and
$\operatorname{ev}(J)$ is bounded away from zero.
Integrating the complex polynomial derivative on
the straight segment bounds its length by a fixed
multiple of the difference of the residuals.
This proves the estimate. In this last comparison
the variable $v$ belongs just to a polynomial.
There is no need to evaluate a graph at the
approximating displacement.
\end{proof}

\begin{example}
Suppose the pivot at one join has expansion
$D_0+\mathrm{X} D_1+\mathrm{X}^2D_2+\cdots$, using subscripts here
for exponents. With $J=\partial_tD_0$ the first
coefficients of the displacement are
\[
 H_1=-J^{-1}D_1,\qquad
 H_2=-J^{-1}\left(D_2+(\partial_tD_1)H_1
                    +\tfrac12(\partial_t^2D_0)H_1^2\right).
\]
For a row beginning with $\mathrm{X}^{-1}F_{-1}+F_0+\cdots$
the coefficient at zero after restriction becomes
$F_0+(\partial_tF_{-1})H_1$, restricted to the
lower solution. Merely restricting $F_0$ would lose
a term of order one.
\end{example}

\begin{example}[The lost constant in the running example]\label{i:constant}
For the join in Example~\ref{i:twosolve} we have
$J=1$, $B_{1,0}=-1$ and $B_{0,0}=t-r$.
The latter vanishes at $t_0=r$.
After its removal, \eqref{i:formal} reads
$\mathcal H-\mathrm{X}=0$. Evaluation gives the exact
identity $t_1-t_0=e^{-z_1(x,t_1)}$.
For the old row $e^{z_1}(t-r)$ the only child
is $F_{-1}=t-r$. Its direct restriction to
$t_0=r$ vanishes. But differentiation gives
$\partial_tF_{-1}=1$, so the new formal sum is
\[
       \mathrm{X}^{-1}\big((t-r)+\mathcal H\big)
                   = \mathrm{X}^{-1}(t-r)+1 .
\]
At the lower solution only the constant survives.
Thus the old tree yields exactly the value
predicted by~\eqref{i:model}.
\end{example}

\subsubsection{Transport of every row}

The coefficient substitution in the next theorem
follows the restriction procedure of \cite{LeanH}.
Here we use the formal series~\eqref{i:formal} to
give all the coefficients in a single expression.

\begin{theorem}[Restriction of trees]\label{i:transport}
In Proposition~\ref{i:advance}, assume that the old
profile has the data of Definition~\ref{i:data}.
Each old tree at each level has a tree on the new
profile with root exactly $F(s,r,t_j)$ at that
level. At a leaf use $t=\chi(r)$ on both sides.
The lower bound of any first support is preserved.
At the successive exponent-zero rows of a clean
tree the new rows are the exact restrictions at
their respective levels, and the new tree is clean.
The new profile again has all the data of
Definition~\ref{i:data}.
\end{theorem}
\begin{proof}
We first prove transport simultaneously for all
old trees, by induction on depth. At a leaf the
assertion follows from holomorphic composition.
At level $j$ retain the exact root stated in the
theorem. Its jets obey the growth and defect
estimates by the chain rule, since the derivatives
of $t_j$ have the allowed growth with damped conjugate
derivatives, and the old input has exactly the
new state. The root is holomorphic at the top.
For its new children form over the old lower ring
\begin{equation}\label{i:newchild}
             \sum_{b\in S_F,\ k\ge0}
                 A_{b,k}\mathrm{X}^b \mathcal H^k .
\end{equation}
Here $S_F$ is the old first support of $F$. The
support is contained in $S_F+\Gamma$, left finite
with the same lower bound as $S_F$. Each coefficient
is a finite sum of products of elements in the old
lower ring. Transport the trees of these coefficients
at the next slower level by the induction hypothesis.
This makes their actual values at the lower join
precisely the $\operatorname{ev}$ of the indicated
coefficients. If $S_F$ is empty the new support
can also be taken empty.

To verify a cutoff $d$ let $\inf S_F\ge-E$ with
$E\ge0$ in the nonempty case. Choose $d_{\rm mid}>d+E+1$
positive for the approximation of $\Delta$.
For the segment expansion of $F$ use
Lemma~\ref{i:chord} with $d_{\rm seg}=d+1$.
Choose $d_{\rm hi}$ and $m$ large enough for
that lemma and for $d_{\rm hi}>d_{\rm seg}$
and $m\sigma>d+E$.
Replacing $\Delta$ in that finite polynomial by
$H^{(d_{\rm mid})}$ costs $O(\exp((E-d_{\rm mid}+1)R))$,
by Lemma~\ref{i:approx} and boundedness of both
arguments. In the resulting finite sum the terms
through $d$ are exactly those of
\eqref{i:newchild}. The rest have strictly larger
exponents. For the replacement use
Lemma~\ref{i:loss} with $\vartheta<1$ and for the
discarded products use $\vartheta$ less than every
positive gap above $d$.
This proves \eqref{i:joint}. When $S_F$ is
nonnegative, the coefficient at zero is just
$A_{0,0}$. Induction proves the assertion about
clean trees.

\focus{A common domain.}
Use one smaller ordinary polydisc where
$(r,\chi(r))$ takes values in the old leaf
domain, and where the old limiting slope on
the corresponding product box stays away from
zero. The old tree, the pivot and the stored
data are the only families of leaves needed.
All operations constructing coefficients from
them are finite sums, products, arbitrary
derivatives, and the one reciprocal operation
on the central slope and its successive central
children. Formula~\eqref{a:collection} for that
operation uses derivatives of $1/z$ on the
same nonzero domain. Thus through the finite
depth of this recursion we need no additional
shrink depending on the exponent or the Taylor
order. The base side threshold covers the
old trees, the new profile and the nonvanishing
of the finitely many central slopes. All other
coefficient operations are products, sums and
derivatives, with jet growth already available
at that threshold. For a transition on a fixed
collar, every larger $A$ used in the calculation
still contains that collar in its zone, eventually
by Remark~\ref{i:sameranges}. Thus the base threshold
works for the entire tree including its infinitely
many potential children. For a whole-flank
transition increase $A$ for the finite coefficient
list involved. The given common domain for the monomial
data can be intersected with the domains of
the equation and any finite list of old trees.
For a single transported tree this intersection
works even when we must test all its infinitely
many leaves for vanishing.

\focus{Restoring the differentiation data.}
Transport the state trees and all monomial trees.
They have the required roots, central state rows
and first support bounds. In order to obtain the
new state derivatives, let $\nu$ be a remaining
ordinary direction and let $\nu_t$ denote the old last
ordinary direction. On the old profile form the
full clean tree with central rows
\begin{equation}\label{i:tangent}
        \partial_{\nu} Y_j
         -\frac{\partial_{\nu} D_j}{\partial_{\nu_t} D_j}
                                    \,\partial_{\nu_t} Y_j .
\end{equation}
This is possible by Lemmas~\ref{i:derivative}
and~\ref{i:operations}. Transport this tree by the
result just proved. At the holomorphic top and
at the common leaf \eqref{i:tangent} restricted
to the new solution is exactly
$\partial_{\nu}\widetilde Y_j$. At a smooth lower
row it differs from this derivative only by a
damped error in every fixed jet.

For a lower row put $\dot t_j=\partial_{\nu} t_j$.
For any old function $F$ used here, the actual
derivative of $F(s,r,t_j(s,r))$ in the retained
real direction $\nu$ is
\[
 \partial_{\nu} F+(\partial_{\nu_t} F)\dot t_j
          +(\partial_{\bar t}F)(\overline{\dot t_j}-\dot t_j)
\]
at the substituted arguments. Indeed $\partial_{\nu_t}$
differentiates the real part of $t$, so
$\partial_{\nu_t} F=\partial_t F+\partial_{\bar t} F$
in Wirtinger notation. The last term in
the display is damped through every fixed order.
Take $F=D_j$. The left-hand derivative is zero,
and $\partial_{\nu_t} D_j$ stays away from zero.
The reciprocal and all its fixed jets satisfy
the ordinary growth bounds. Thus
$\dot t_j+\partial_{\nu} D_j/\partial_{\nu_t} D_j$
is damped through each fixed order. Now take
$F=Y_j$. This gives the asserted comparison
with~\eqref{i:tangent}.

Adjoin zero edges with zero
subtrees if necessary. Replace the central rows of
the transported tree of \eqref{i:tangent} by the
actual new derivatives. This preserves the defect
and growth bounds. To check the two transitions involving
a changed row at level $j$, use an arbitrary
cutoff $d$. At the join of $j$ the change is
$o(e^{-dR_j})$ by Lemma~\ref{a:price}.
At the join of $j+1$ it enters as the
coefficient of the zero edge. There it is
$o(e^{-dR_{j+1}})$ by Lemma~\ref{i:blend}(3)
applied with an order strictly above $d$.
Thus the two cutoff estimates survive. This supplies the exact
derivative trees specified in Definition~\ref{i:data}.

\focus{One set of rays.}
We check the hypotheses of Lemma~\ref{a:finite}
for each output row. For (a), the old monomial
family already has one common $n_0$ in
\textup{(I)}, by Definition~\ref{i:data}(3).
Increase it once to include the equation, the
finite list of further input trees, and the
existence of the new profile. The common
domain and the margin choices just proved
give (b).

For (c), the request for existence and
agreement of the $t_j$ in
Proposition~\ref{i:advance} and the separation
of the central slopes from zero supply the
substitutions and the reciprocal. To define a
particular output row, include also the finitely
many old derivatives occurring in its expression
in~\eqref{i:newchild}. This fixed request for the
row gives agreement on overlaps by agreement of
the solutions and of the old germs. Its estimates
hold eventually on each ray with $n\ge n_0$.
As the row varies the starting time may change,
but no further ray is discarded.

For a specified cutoff and jet order the
additional input request consists of the finite
lists in the segment and coefficient estimates
above. Sums, products and substitution at fixed
time require no further advance in real time.
Thus $t_{\rm adv}=0$ in (c). The constants and positive rates
depend only on the request and the input bounds.
Lemma~\ref{a:finite}(2) gives \textup{(F)} and
\textup{(I)} with the index $n_0$ of (a).
We chose that index independently of the new
monomial and of the output row. Hence it works
for the entire family in Definition~\ref{i:data}(2)
and for the derivative data in item 1.
\end{proof}

\focus{Why the induction closes.}
In \eqref{i:newchild} the derivatives belong to
the \emph{old} graph. One proves transport for
all lower functions before using it at the current
level. Formula~\eqref{i:tangent} is needed only
afterwards, to prepare ordinary derivatives for
the \emph{next} solve. In particular no unknown
derivative on the new graph was used to construct
its own coefficients.

\source{Hilbert16/Flags/PanelDeriv.lean, ProfilePassage.lean}
\source{Hilbert16/Flags/LinkChord.lean, Frozen.lean, CrossAssembly.lean}
\source{Hilbert16/Flags/PanelStep.lean, LinkTransport.lean, ProfileArchive.lean}

\subsection{The real algebra on successive graphs}\label{i:realalgebra}

The tests so far give a complex continuation in
one time variable, with ordinary parameters.
Elimination requires real neighbourhoods in all
the free coordinates as well. We now pass to
these neighbourhoods, specify the class of
graphs and prove that it admits the changes
of input required in Definition~\ref{e:protocol}.

\subsubsection{From curves to open real neighbourhoods}
\label{i:neighbourhood}

The curves used to test a function have one complex argument.
The isolated zeros in Section~\ref{e:chapter} concern a
function of \emph{all} the independent real inputs. We give
the passage between these two statements explicitly.

Denote the free starting points of a fixed layout by $x_n$
and the remaining ordinary centre by $r_*$, called
$b$ in Definition~\ref{e:graph}. Put $m_a=\exp(-a\cdot Z)$
on the real graph, as in Section~\ref{e:chapter}. Recall that
the order of the components of $a$ for lexicographic comparison
is fastest first. The states to which we apply the following
observation have finite thick limits locally in the ordinary
variables, so Lemma~\ref{s:stable} applies to their nodes.

\begin{lemma}[Interleaving starting points]\label{i:interleave}
Suppose the state has finite thick limits locally in
the ordinary variables. Use the notation of
Definition~\ref{e:thick}.
Take the original sequence and every interleaving of
it with points $x_{k_n}+\Delta_n$, $k_n\to\infty$,
$\Delta_n\to0$. The indices $k_n$ may repeat.
Assume that the state and $f$ are fixed real
functions of $(x,r)$, common to all these
sequences. Require the following on \emph{each}
sequence.
\begin{enumerate}
\item There is an open real box about $r_*$ on which,
for all late starting points $x$ of this sequence and
every $r$ in the box, the state and $f$ are analytic
in \emph{all} independent inputs near $(x,r)$.
In particular, when the analytic neighbourhoods
for two sequences overlap, the state and $f$
agree there with their respective fixed functions.
\item There are a profile and a full tree for $f$
satisfying Definitions~\ref{i:profile} and~\ref{i:trees}.
On the slice $u=0$ the real top rows give the state
and $f$ at $(x,r)$ throughout the box. The box,
the tree and the connected leaf domain may depend
on the sequence.
\end{enumerate}

Then $f$ has a thick representative. It either vanishes
as a germ near the late points or has the leading term
and estimate~\eqref{e:seam} of
Definition~\ref{e:protocol}(2). If it is bounded for
$x=x_n$, $r\to r_*$, it has a finite analytic thick
limit locally in $r$. In that case the limit is the
central leaf of any cleaned tree near the centre.
\end{lemma}
\begin{proof}
First, analyticity on balls of fixed positive radius
about $(x_n,r_*)$ for late $n$ follows by contradiction.
Otherwise, on a subsequence, take points with
$x=x_n+o(1)$ and $r\to r_*$ where no analytic germ
of the given formula is defined. Include their free inputs in an
interleaving and use the analytic top germs there,
on a common real ordinary neighbourhood. The
compatibility of the formula identifies the germs
on overlaps. This step requires analyticity in all
the real inputs at the anchors.

On the original sequence, Lemma~\ref{i:realize}(1)
at the real anchor sites gives either zero values or a first exponent
and a common nonzero analytic coefficient germ.
The conclusions hold for every nearby real
ordinary input, locally uniformly. Consider the corresponding
alternatives on an interleaving. They must agree
on the retained original subsequence. Indeed a
nonzero limit can be tested at a nearby real point
where it does not vanish. For two leading terms
use a point where neither vanishes. Two different
exponents would give a ratio of monomials tending
to zero or infinity there. For equal exponents the
limits agree at every nearby real point, so their
analytic germs agree. In the zero case an
interleaving containing failures of actual
vanishing at $x=x_n+o(1)$, $r\to r_*$ would
contradict the zero conclusion there. Hence $f$
vanishes on fixed small balls for late indices.

For a nonzero leading term write $g$ for its
coefficient. Division by $m_a$ preserves thick
real analyticity. We claim that on fixed small
balls about $(x_n,r_*)$ for all sufficiently large $n$,
\[
 \left|\frac{f(x,r)}{m_a(x,r)}-g(r)\right|
              \le \frac{1}{Z_0(x,r)} .
\]
Otherwise choose points of failure with $x=x_{k_n}+o(1)$,
$r\to r_*$. Pass to the interleaving with these free
inputs. Its leading exponent and germ agree with
$a,g$ by the preceding comparison. Apply
Lemma~\ref{i:realize}(1) with $N=1$ there to the
offending real sites. Their ordinary arguments are
eventually in a common compact box. The estimate at time zero
makes the product of the left side and $Z_0$
tend to zero. This contradicts failure of the
inequality. On smaller balls $Z_0$ is positive.
It is the slowest free node, $Z_q$ in the indexing
of Section~\ref{e:chapter}. The bound now gives
the thick limit $g(v)$ at every nearby $v$, by
continuity and Lemma~\ref{s:stable}. Finally, boundedness
at the base gives a bound at every sufficiently
nearby fixed ordinary input along $x_n$. Taking one
where $g$ is nonzero excludes a negative exponent.
A positive exponent gives zero thick limit, and
exponent zero gives $g$. The limits for a cleaned
tree are precisely its common leaf at exponent zero.
\end{proof}

For example, sampling the analytic function $r$ only at
$r=0$ would give zero on every sequence of free inputs.
Also, testing only free inputs $x_n=n$ would miss
$\sin(\pi x)$, even on a whole ordinary box. Testing
the box and allowing arbitrary displacements of free
inputs address different failures.

For a regular equation we construct the real germ in
all inputs first. This step must use only the leading
alternative on the \emph{old} graph. We cannot yet
invoke Lemma~\ref{e:solve}, which was proved under
the assumption that the algebra axioms hold.

\begin{lemma}[One real solution for all the tests]\label{i:realgraph}
Let the independent ordinary block be $(r,t)$ with
centre $(r_*,t_*)$, where $t$ is scalar. Suppose $\Phi$
has a thick analytic representative and both $\Phi$
and its derivative $\Phi_t$ have finite analytic thick
limits locally about $(r_*,t_*)$. Their values at
the centre are $0$ and $\ell\ne0$, respectively.
Then on a thick neighbourhood about $(x_n,r_*)$
there is a real analytic solution $c(x,r)$ to
$\Phi(x,r,c(x,r))=0$. It is unique in a fixed
interval about $t_*$, and has a thick analytic
limit $\chi$ with $\chi(r_*)=t_*$.
\end{lemma}
\begin{proof}
Denote the limiting germs by $\phi$ and $e$. The
convergence on every sufficiently small compact
ordinary box is uniform along $x=x_n+o(1)$.
Otherwise a sequence violating uniformity has a
subsequence whose ordinary inputs converge inside
that box, contradicting the thick limit there.
Integrating $\Phi_t$ on a fixed $t$-segment and
passing to the limit gives $e=\phi_t$.
Take a closed interval $I$ about $t_*$ and a
closed box $P$ about $r_*$, small enough that
$|\phi_t-\ell|\le|\ell|/4$ on $P\times I$ and
the two endpoint values of $\phi$ have opposite
strict signs on $P$. The zero $\chi(r)$ of
$\phi(r,\cdot)$ in $I$ is analytic near $r_*$.

For $\Phi$ the same endpoint signs and the estimate
$|\Phi_t-\ell|\le|\ell|/2$ hold throughout $P\times I$
over free balls of some fixed radius about all
late $x_n$. Indeed failure for every radius
would produce violations along $x=x_{k_n}+o(1)$
of the uniform convergence just proved. Thus
$\Phi$ has exactly one zero in $I$. The local
analytic implicit functions there agree by
uniqueness. Finally,
\[
     |c(x,r)-\chi(r)|
        \le \frac{2}{|\ell|}\,|\Phi(x,r,\chi(r))|.
\]
The right side tends to zero uniformly for
$r\in P$ along $x=x_n+o(1)$.
\end{proof}

\subsubsection{The class of real graphs}

For related algebras of germs with unique asymptotic
expansions see \cite{Speis,GKS}. Here the algebra
must also be available after inserting width variables.
Retaining the successive equations to meet this
requirement follows the formal argument discussed in
Section~\ref{hist:input}. The definition of a real
history below is our way of organising its sequence
of equations, selected inputs and states.

We specify a class by retaining the real equations
that produced each graph. The complex curves and
coefficient trees used to check those equations
are allowed to change on enlarging a flag.
For instance, to repeat the solve of~\eqref{i:model}
on an enlarged flag we need the function
$\Phi(x,r,t)=t-r-e^{-e^{x+t}}$ with all three
arguments independent. Its restriction to
$t=c(x,r)$ is identically zero, so that
restriction by itself would no longer tell
us which equation to solve.

\begin{definition}[Real history]\label{i:historydata}
Work over any saturated flag of Section~\ref{s:chapter}
with free anchors $x_n$ and a nonempty free block.
Use limits at the base and real germs as in
Definition~\ref{e:graph}. The stage $l$ of a history
counts equations already solved. It is independent
of the delay $k$ of a moving test.
\begin{enumerate}
\item At stage zero choose an independent ordinary block
$r_0$, selected values $r_{0,n}\to r_{0,*}$ and an affine
map $S_0(r_0)$ to the flag's ambient ordinary block.
It may ignore some of the independent variables.
The initial generators are the real source ring of
Definition~\ref{a:source} at ambient centre $S_0(r_{0,*})$,
read with state $Y=S_0(r_0)$,
and all ordinary real analytic germs in $r_0$ at $r_{0,*}$.
\item At each stage $l$ form $\mathcal A_l$ by closing
its generators under finite real algebra operations
and the following composition. If a finite tuple
$G$ of expressions already formed has limit $g_*$ at
the base, and $P$ is real analytic at $g_*$,
include $P(G)$. Each expression uses finitely
many operations. Identify expressions giving
the same real germ.
\item An allowable next step chooses affine coordinates
$(r_{l+1},t)$ for $r_l$ and $\Phi\in\mathcal A_l$ with
\[
             \lim \Phi=0,\qquad \lim \Phi_t=\ell\ne0
\]
at the base, with $\ell$ finite. Keep the equation,
the coordinate change and the selected inputs.
For the unique local solution $t=c(x,r_{l+1})$
tending to the old $t$-centre, write
\[
 \sigma_l(x,r_{l+1})=
       (x,r_{l+1},c(x,r_{l+1}))
\]
in the chosen coordinates. The next state is
$S_{l+1}=S_l\circ\sigma_l$. Its independent
selected ordinary values and centre are the
$r_{l+1}$ projections of the old ones. The new
generators are $F\circ\sigma_l$ for \emph{every}
$F\in\mathcal A_l$, and all ordinary real analytic
germs in $r_{l+1}$ at its centre.
\end{enumerate}
A \emph{history} is the affine start followed by
finitely many such steps in order. We allow zero
steps. For an equation use a finite expression
representing its germ. The selections specify
the base at each stage. In particular the old
selected $t_n$ need not be equal to
$c(x_n,r_{l+1,n})$.
\end{definition}

\begin{definition}[Class for elimination]\label{i:class}
Use all saturated layouts just specified. For
each history take as designated graph the terminal
state, independent inputs and selections, together
with this history. Its admitted functions are
the terminal algebra $\mathcal A_l$.
\end{definition}

In item 3 the test for allowing a step concerns
functions before the step. We now prove that
every allowable step produces the stated solution
and algebra, and that independent differentiation
stays in these algebras. Differentiation was
deliberately omitted from the generating operations.
In the induction, a request for the derivative of
a restricted function will reduce to an expression
on the preceding graph.

\begin{proposition}[Induction at fixed layout]\label{i:replayhistory}
The affine start and every allowable next step
of Definition~\ref{i:historydata} exist. At
every resulting stage the following statements hold.
\begin{enumerate}
\item The state has a thick representative with analytic
thick limits locally in the ordinary variables. Its
components and all monomials are in $\mathcal A_l$.
\item On the original and each interleaved sequence
of Lemma~\ref{i:interleave} there is a profile on
this graph with the data of Definition~\ref{i:data}.
Every $F\in\mathcal A_l$ has a full tree on this
profile. There is a real ordinary box about $r_{l,*}$
such that at each $(0,r_l)$ in the corresponding
time-zero slice of every sufficiently late curve
the top row agrees \emph{as a germ in time and
ordinary parameters} with $F(X_n(u),r_l)$.
Here $X_n$ runs through the curves for the
sequence in question. Evaluate the real expression
representing $F$ on its common domain for the
original and interleaved sequences.
In particular the slice values agree as required
in Lemma~\ref{i:interleave}.
\item Every such $F$ has a thick representative and
satisfies Definition~\ref{e:protocol}(2). If it
has a finite limit at the base, it has finite
analytic thick limits locally in the ordinary
variables.
\item $\mathcal A_l$ is closed under partial
differentiation in each of the real independent
coordinates.
\end{enumerate}
The neighbourhood and late range for testing $F$
can depend on its finite expression. A finite list
of functions can be tested together.
\end{proposition}
\begin{proof}
\focus{The affine generators.}
The affine state has the required thick limit.
Corollary~\ref{i:affinesites} gives item 2 on
every required family, with germ agreement
from Theorem~\ref{a:affine}(3b). Lemma~\ref{i:interleave}
therefore gives item 3 for the generators.
Their independent derivatives are expressions
in the same generators by Theorem~\ref{a:affine}(1).

\focus{Finite expressions at any stage.}
Fix a stage $l$ at which the generators of
$\mathcal A_l$ satisfy items 2 and 3, and all
their independent partial derivatives belong
to $\mathcal A_l$. We prove items 2--4 for
every expression in $\mathcal A_l$ by induction
on the number of operations forming it.
Sums and products retain
the existing real formulas and have trees by
Lemma~\ref{i:operations}. At an analytic operation
the input limits at the original points are
already thick by Lemma~\ref{i:interleave} for its
arguments. Thus the operation is defined on thick
real domains and its arguments satisfy the
boundedness requirement on every interleaving.
Use Lemma~\ref{i:clean} for each, complexify the
analytic operation, and apply
Lemma~\ref{i:operations}. The operations take the sum,
product or analytic function of the old top germs.
Thus their agreement near the time-zero slice
persists. The output now satisfies
Lemma~\ref{i:interleave} in turn. These rules
include the reciprocal at a nonzero finite limit.
The usual real chain rule stays in this algebra
for derivatives of the operations, since their
outer derivatives are analytic at the same
limiting tuple. Terms multiplying them need
have no bound.

\focus{The next set of generators.}
Suppose all four assertions hold at stage $l$.
An affine change of the ordinary coordinates
preserves the centres and selections expressed
in the new coordinates, takes sites to sites
and commutes with forming the Taylor predictor.
The ordinary derivative data transform by the
linear part of the change. In the splitting
of the next step both $\Phi$ and $\Phi_t$ are old
functions by item 4. Their limits are thick
by item 3. Lemma~\ref{i:realgraph} constructs
the compatible real solution with a thick limit.
Composition with the old state thus gives the
new state with a thick limit at each nearby
ordinary argument. To see existence on thick
neighbourhoods, shrink the interval and box
in that lemma to fit inside the old thick
domains. For each further old function, $c$
also takes values in its ordinary domain on
sufficiently small thick neighbourhoods,
by the thick limit at the centre.

Work on the original sequence or on any one
of its interleavings. By Lemma~\ref{s:stable}
the flag still has the same order and saturation.
By item 2 at the old stage, on this entire
sequence the old equation and its slope have
trees and agree with their real germs along
the curves. Their thick limits give the same
limiting equation, the same limiting slope
and the same strict real endpoint signs as
on the original sequence. The coefficients
away from the central path may change.

Use Lemma~\ref{i:clean} on the equation,
Proposition~\ref{i:advance} on its simple
zero and Theorem~\ref{i:transport} on the
old functions and the data for differentiation.
At time zero the new top solution and the real
solution $c$ lie in the same real interval,
on a smaller common ordinary box for the
equation. They coincide there by uniqueness.
For each late anchor and each parameter in
the box, item 2 at the old stage identifies
the two equation germs in $(u,r_{l+1},t)$.
The slope is nonzero at the solution, so
uniqueness of the implicit germ identifies
the top solution with $c(X_n(u),r_{l+1})$
as a germ in time and parameters. Substituting
in the old top germs proves item 2 for all
the restricted generators. Each is therefore
eligible for Lemma~\ref{i:interleave}. Ordinary inputs on
the smaller graph have constant-in-level trees.
The solved coordinate is the restriction of
the old ordinary coordinate. All signed monomials
are likewise restrictions.

For any real independent coordinate $\xi$ still
present, \emph{including a free coordinate}, one has
\[
  c_\xi=-\left.\frac{\Phi_\xi}{\Phi_t}\right|_{t=c},
  \qquad
  \partial_\xi(F|_{t=c})
    =\left.\left(F_\xi-F_t\,\frac{\Phi_\xi}{\Phi_t}\right)\right|_{t=c}.
\]
The expression inside the restriction belongs to
the old algebra. Apply the product and chain
rules to any further operations at this stage.
This proves closure under one differentiation,
hence inductively under arbitrary finite mixed
orders. In particular the time derivatives used
in the complex estimates have never been
substituted for independent free derivatives.

The finite-expression argument proves the
four assertions for $\mathcal A_{l+1}$.
Every added expression uses the same graph
profile, with estimates combined as in
Lemma~\ref{a:finite}. The real analytic
identity theorem makes the construction
independent of the chosen thick representatives
on smaller balls.
\end{proof}

\subsubsection{Keeping a history when independent inputs change}

\begin{lemma}[Subsequences and extra parameters]\label{i:auxiliary}
The class of Definition~\ref{i:class} satisfies
Definition~\ref{e:protocol}(3a) and (3b).
\end{lemma}
\begin{proof}
A subsequence has the same dependent marks
and coefficient rows by Lemma~\ref{a:fromflag}.
These and the ordered node indices are the
only data of the original layout used in the
quantifier over faithful maps in
Definition~\ref{a:uniform}. Thus the total
actions in the affine generators still qualify.
Retain the selections on the subsequence,
the equations and their splittings. Every
earlier operation at a finite limit still
has that limit. The slopes and real solutions
are the restrictions of the previous ones.
The result is a history in its own right,
so Proposition~\ref{i:replayhistory} applies.

For an extra parameter $v$ with $v_n\to v_*$
keep the layout unchanged. Replace the affine
start by $\widehat S_0(r_0,v)=S_0(r_0)$.
This is allowed even if the ambient ordinary
space is zero-dimensional. In each old
splitting write the larger block in the order
$(r_{l+1},v,t)$. Use the same equation
$\Phi(x,r_{l+1},t)$, ignoring $v$. By induction
it is in the larger algebra, its slope has
the same nonzero limit, and its unique root
in the chosen interval is independent of $v$.
All the old functions then restrict as before.
Throughout this history we also have ordinary
analytic germs using $v$. In a subsequent step
the equation and the scalar direction may
involve $v$, even though the state so far is
independent of it.
\end{proof}

\focus{The issue with an extra scale.}
After a width insertion the free curves on the
old indices need not be any of the curves used
before insertion. The levelwise solutions and
coefficients can change. Transferring just their
estimates along the old curves would therefore
leave a gap. We retain the real history and
carry out the complex construction again on
the entire enlarged flag. The repetition of
the recorded equations after an insertion
follows \cite{LeanH}. We prove below that the
same history also transfers every member of the
algebra, including its independent derivatives.

\begin{lemma}[Activation of an enlarged layout]\label{i:repeat}
Let $B$ be the terminal graph of a history as in
Definition~\ref{i:historydata}. Take a tower of
saturated layouts as in Definition~\ref{e:tower}
beginning at its layout. Write the composite
projection in split ambient coordinates as
$(\widehat x,Y,z)\mapsto(p\widehat x,Y)$.
Use the retained indices throughout. Let $\widehat x_n^0$
be the final layout's free anchors, and take any
\[
  \widehat x_n=\widehat x_n^0+o(1),\qquad
  p\widehat x_n=x_n,\qquad z_n\to z_* .
\]
There is a history on the final layout with
free anchors $\widehat x_n$. At \emph{each}
stage $l$ of the history of $B$ it has a
corresponding stage, with selected ordinary
inputs $(r_{l,n},z_n)$, satisfying
\begin{equation}\label{i:activate}
 \begin{split}
 \widehat S_l(\widehat x,r_l,z)&=
                    (S_l(p\widehat x,r_l),z),\\
 F\in\mathcal A_l\quad &\Longrightarrow\quad
       F(p\widehat x,r_l)\in\widehat{\mathcal A}_l .
 \end{split}
\end{equation}
These are assertions about real germs. The history
also admits the final layout's own initial sources
restricted through these steps.
\end{lemma}
\begin{proof}
\focus{The receiving layout.}
Use the splittings in Definition~\ref{e:tower} and
the free coordinates of the final flag. Each
inserted independent slot contributes either to
$\ker p$ or to $z$. The old node formulas
hold identically after projection. By
Theorem~\ref{a:affine}(3c) the ordered
inclusion on this tower is faithful, so each
old dependent row extends by zeros at the new
indices. The same theorem says that the free
marks are preserved as well.
The identities for the free nodes identify $p$
with $p_\iota$ in the flag coordinates.
Since $p\widehat x_n=x_n$ on the retained
indices, \eqref{a:anchorfamily} holds exactly
there. It continues to hold with an $o(1)$
error on the interleavings used for the
enlarged graph. Thus these insertions have
additional properties beyond faithfulness.
We need the anchor and projection identities
to transfer the real graph and its thick
limits. The action on the receiving layout
continues to quantify over every further
faithful map, including those that carry
a free node to a dependent one.

By Lemma~\ref{s:stable}, the final flag remains
saturated at $\widehat x_n$ for every bounded
ordinary state. Projection to any intermediate
layout changes its recorded free anchors by
$o(1)$ because all projections are fixed and
linear. Thus the slot derivative bounds of
Definition~\ref{e:layout}(3) hold at these projected
points with bounded ordinary states. In
particular we may begin at the ordinary state
\[
                    \big(S_0(r_0),z\big)
\]
of the affine start of the history designating
$B$. A width may have been measured on
a different graph where an extra equation
held. Here we keep the width as a function
of the ambient slots. Neither that equation
nor the old numerical width is imposed at
$(S_0(r_0),z)$.

\focus{Selections before and after a solve.}
Write $(x_n,r_{l,n})$ for the recorded inputs
at step $l$ of the history of $B$. In the
new history use $(\widehat x_n,r_{l,n},z_n)$.
At the next step apply the recorded affine
change to $r_l$ and leave $z$ unchanged.
If $r_{l,n}$ becomes $(r_{l+1,n},t_n)$,
keep exactly $r_{l+1,n}$ and $z_n$. The
computed solution is used in the state.
It need not equal the discarded selection
$t_n$. Projection at either step now gives
the recorded inputs at that same step.

On the new affine start include all its own
sources. The old generators pull back to
generators. Extend exponents by zeros for
monomials. For an old uniform action, use
Lemma~\ref{a:project} with the composite node
inclusion and the ordinary projection. This
checks the action also on every \emph{further}
enlargement, as required on the new layout.
Conjugation on the real inputs and ordinary
analytic substitutions commute with projection.
For any further composition $P(G)$ in the
algebra, the projected tuple has the old limit
at the base. In fact a vanishing displacement
of the enlarged free anchors also projects
to a vanishing displacement of $x_n$, so
the old thick limits apply. This proves
\eqref{i:activate} at $l=0$.

\focus{Repeating a solve.}
Suppose~\eqref{i:activate} holds at $l$.
In the recorded splitting $r_l=(r_{l+1},t)$
lift the equation to
\[
         \widehat \Phi(\widehat x,r_{l+1},z,t)=\Phi(p\widehat x,r_{l+1},t).
\]
The inductive assertion gives membership in
$\widehat{\mathcal A}_l$, with $t$ still
independent. Its derivative in the lifted
direction is $\Phi_t(p\widehat x,r_{l+1},t)$. The
base limits are $0$ and the old nonzero
slope, respectively. This verifies the
conditions for an allowable step \emph{before}
making the new solve. By
Proposition~\ref{i:replayhistory} we obtain
the next stage on the enlarged flag. The old
solution composed with projection lies in
the uniqueness interval of
Lemma~\ref{i:realgraph} and solves
$\widehat \Phi=0$ there. Thus as germs
\[
                 \widehat c(\widehat x,r_{l+1},z)=c(p\widehat x,r_{l+1}).
\]
This equality gives the state identity in
\eqref{i:activate} at $l+1$. It also shows
that for each old function the pullback of
its restriction is the restriction of its
pullback. This proves inclusion of the
generators. The argument about limiting
tuples proves inclusion after every further
operation. The enlarged stage includes in
particular the restrictions of all sources
of its own affine start.

Taking the terminal stage gives precisely
Definition~\ref{e:protocol}(3c). The finite
history of $B$ alone fixed the list of
equations. The same enlarged graph works for
all its old functions. If we then introduce
other functions or solve other equations,
the resulting graph again has a history
starting on a saturated flag. We can apply
the lemma to it in turn.
\end{proof}

\begin{example}[A new free scale between the two old ones]
Take $x_n=n$ in Example~\ref{i:twosolve}.
The width $e^{-n^2}$ can be represented by
adding the free coordinate $x'$ with $x'_n=n^2$,
as after Lemma~\ref{s:width}. Now
$x\ll x'\ll L=e^{x+t}$ at the selected inputs
and $\log x'=o(\log L)$, even on going back
to the unsolved graph. On this flag repeat
$t-r-e^{-L}=0$. The real root is independent
of $x'$, and the restricted function
$e^L(t-r)$ is still exactly one.
Reanchoring $x'_n$ to $n^2+\delta_n$,
$\delta_n\to0$, preserves both identities.
The value of the width function becomes
$e^{-n^2-\delta_n}$. This illustrates why
the calibration of a width at insertion and
the identities for old functions under
projection are separate assertions.
\end{example}

\subsubsection{The conclusion for real equations}

\begin{theorem}[Algebra for elimination]\label{a:protocol}
For every initial saturated flag with a nonempty
free block, the identity graph
and the real initial source algebra of
Definition~\ref{a:source} belong to a class of
graphs and admitted functions satisfying
Definition~\ref{e:protocol}. The layout properties
of Definition~\ref{e:layout} hold as well.
\end{theorem}
\begin{proof}
Use the class of Definition~\ref{i:class}. In the
ambient variables the analytic node identities
give the triangular formulas in
Definition~\ref{e:layout}(1). Lemma~\ref{s:stable}
gives their order at displaced free anchors and
converging ordinary arguments, and the reanchoring
in item 2. Lemma~\ref{s:width} gives the
one-dimensional insertion, projection, width
identity and slot derivative bound of item 3,
including persistence under $o(1)$ changes of
the free inputs and bounded changes of the
ordinary ones.
Lemma~\ref{a:fromflag} identifies the corresponding
layouts for the analytic tests.

Table~\ref{i:protocoltable} lists the requirements
for functions. We verify also the common designation
requirement, which concerns the order of choices
when changing graphs.
\begin{localtable}
\small
\centering
\renewcommand{\arraystretch}{1.2}
\begin{tabularx}{\linewidth}{@{}l
 >{\raggedright\arraybackslash}X
 >{\raggedright\arraybackslash}p{.33\linewidth}@{}}
\toprule
Item & Property or choice of new history & Result used\\
\midrule
1 & Algebra operations, all basis derivatives,
analytic functions of tuples with a limit &
Definition~\ref{i:historydata}(2),
Proposition~\ref{i:replayhistory}(1),(4)\\
2 & Vanishing or a leading term on fixed real balls &
Lemma~\ref{i:interleave},
Proposition~\ref{i:replayhistory}(3)\\
3a & Keep the same history on the subsequence &
Lemma~\ref{i:auxiliary}\\
3b & Retain the extra parameters in each step.
Keep the old state independent of them &
Lemma~\ref{i:auxiliary}\\
3c & Repeat the history with corrected free anchors
and append the new ordinary slots to the state &
Lemma~\ref{i:repeat}\\
4 & Append the affine splitting and one scalar
equation to the history &
Lemma~\ref{i:realgraph},
Proposition~\ref{i:replayhistory}\\
\bottomrule
\end{tabularx}
\caption{Verification of the algebra axioms of
Definition~\ref{e:protocol}. In items 3 and 4 the
new history designates one graph for all old functions.}
\label{i:protocoltable}
\end{localtable}

At every stage the generators include ordinary
analytic germs, and the algebra contains the state
components and every monomial. By
Proposition~\ref{i:replayhistory}(4) this
algebra is closed under differentiation in
every independent coordinate, including the
free ones. Composing with $v\mapsto1/v$
at a nonzero limit gives the reciprocal. For item 2
the thick estimate in Lemma~\ref{i:interleave} is
\eqref{e:seam} with the slowest node in its
denominator, also where the leading coefficient
vanishes.

For items 3a--3c choose the new history in the
indicated way \emph{before} taking any function
to pull back. In 3c the projected selected inputs
agree exactly with the old selections. By
\eqref{i:activate} the algebra of this one history
contains every old expression composed with the
projection. The choices in 3a and 3b are likewise
independent of the expression. Only neighbourhoods,
estimates and late indices for particular expressions
can depend on them.

For item 4 write the current ordinary block as
$(r_{l+1},t)$ and fix the prescribed equation
$\Phi\in\mathcal A_l$. By items 1 and 2 its
derivative is admitted and both finite limits
are thick. The limits $0$ for $\Phi$ and
$\ell\ne0$ for $\Phi_t$ make this an allowable
step of Definition~\ref{i:historydata}(3).
The real solution $c$ from Lemma~\ref{i:realgraph}
is locally unique. Append this step with selections
$(x_n,r_{l+1,n})$ and state $S_l\circ\sigma_l$.
Discard the old selected $t_n$, which need not
solve the equation. The extended history exists
by Proposition~\ref{i:replayhistory}. By definition
its generators include $F\circ\sigma_l$ for
\emph{every} $F\in\mathcal A_l$. In particular
neither the solution nor the designation of
the new graph is chosen afresh for $F$.

Finally take the history of length zero with
$S_0(r_0)=r_0$ and the given initial selections.
It designates the identity graph and includes
the entire real source ring at the selected
ordinary limit.
\end{proof}

\source{Hilbert16/Flags/RealTransitions.lean, SeamTests.lean}
\source{Hilbert16/Flags/Intrinsic/RecordTransfer.lean}
\source{Hilbert16/Flags/Intrinsic/TriangularRegistry.lean, AxisRegistry.lean}
\source{Hilbert16/Flags/Intrinsic/Protocol.lean, Replay.lean}

\section{The supply theorem and passages with one large clock}\label{j:models}
The supply theorem connects the five differential equations
of Section~\ref{t:chap} to the source algebra of
Definition~\ref{a:source}. A \emph{clock} is a positive
argument measuring a length or a rate. We begin with
bounded clocks and with a single divergent clock. Two
divergent clocks can give poles in individual coefficients.
In an additive passage the two ends of a long interval can
require different approximations. Those cases occupy
Sections~\ref{t:dual} and~\ref{j:absolute}.
The passage analysis and its use for systems of
equations are in \cite[\S\S7--8, 11.3]{OpenAI}.
The supply of one endpoint function for a chosen
sequence and its estimates on every receiving
layout follow \cite{LeanH}. We spell out the hypotheses for
checking an endpoint formula in Lemma~\ref{t:total} and
illustrate the expansion at each level for a single clock.
For Theorem~A we need the endpoint estimates on moving
tests. The parallel endpoint estimates on smooth sequence
tests are supplementary.
\subsection{Which estimates are needed for each passage}
\source{Hilbert16/Interior/BridgeSupply}
\source{Hilbert16/Flags/Intrinsic/Bound}

The orbit construction uses values of the maps in
Section~\ref{t:chap}. The isolated-zero problem of
Lemma~\ref{b:flat} also uses their partial derivatives with
respect to independent arguments. We will obtain all those
derivatives by varying the input to an endpoint in a small
complex polydisc. The challenge is to keep a \emph{single}
polydisc as the expansion proceeds to arbitrary order.
Table~\ref{t:data} distinguishes the inputs on the two layouts.

\begin{table}[!ht]
\begin{symbols}{The data of the supply theorem and its estimates}
$L,\ W,\ q,\ p_+$ & Clock lengths or rates, lower end and corrected upper end. The additive length is $L=p_+-q$.\\
$L_{\rm in},\ W_{\rm in}$ & Initial layout and ordinary space used in Theorem~\ref{t:supply}.\\
$E,\ E^+,\ \pi$ & Endpoint map, atom and projection from the atom's arguments to the physical arguments.\\
$X,\ x=\pi X$ & Selected atom inputs and their physical part, expressed in the initial flag.\\
$E_x^{\mathbb C},\ \mathcal E_x,\ g_x$ & Total complex representative of $E$ at the selection, its value at $x(z,y)+\xi$, and its limiting germ.\\
$Y,\ y,\ \xi$ & Ordinary inputs of the receiving backgrounds, ordinary inputs of the initial flag and physical increments.\\
$R,\ \iota,\ R_*a$ & Rate map, its embedding of node indices and the coefficient vector $a$ extended by zeros.\\
$\widehat d,\ \eta,\ \eta_\xi$ & Independent increments of receiving nodes, original ordinary inputs and physical increments.\\
$q_{\rm nodes},\ Z_i,\ z_i$ & Number of nodes, real node values and complex node slots, slowest first.\\
$T,\ r,\ \rho,\ \mu_j$ & A clock, its leading index, leading coefficient and slower coefficients.\\
$A_i,\ h_i,\ c(i)$ & Row of node coefficients, background and last index of that row for a dependent node $i$.\\
$R_i,\ U_i,\ H_i$ & Real part, modulus and weight bounding growth at level $i$.\\
$A_{\rm sd},\ K_{\rm sd},\ K_*$ & Parameters of a side and the upper bound on its exponent.\\
$A_0,\ A_1$ & Base and whole-flank thresholds on $A_{\rm sd}$ in Notation~\ref{t:sidechoice}.\\
$i,\ d,\ N$ & Row level, exponential cutoff and jet order in Lemma~\ref{t:total}.\\
$\tau,\ \tau_p,\ X_p$ & Comparison tolerance in Lemma~\ref{t:enlarge}. In a row formula, $\tau_p=\log X_p$ is an independent cutoff size in logarithmic units.\\
\end{symbols}
\caption{The inputs are first selected on the initial flag.
The map \(R\) takes the rate vectors to the receiving layout,
where the comparisons use \(R_i,U_i,H_i\).}\label{t:data}
\end{table}

\begin{localtable}\small
\caption{The five models. Each has analytic parameters, layer
amplitudes and an independent initial state.}\label{t:models}
\medskip
\noindent\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.27\linewidth}c>{\raggedright\arraybackslash}X@{}}
\toprule
Model & Effective clocks & Source of the variation in the state\\
\midrule
Box, Def.~\ref{t:box} & \(L\) &
Ordinary drift and exponential layers, with an optional
exponential weight.\\[3pt]
Damped root, Def.~\ref{t:damped} & \(L,W\) &
Exponential layers of rates \(r_i L\), with damping of rate \(W\).\\[3pt]
Two-clock annulus, Def.~\ref{t:two} & \(L,W\) &
Layers of rates \(s_i W\) and \(\alpha_j L+\beta_j W\).
The field vanishes when the latter layers are zero.\\[3pt]
Additive root, Def.~\ref{t:addroot} & \(q,p_+-q\) &
Damping over the corrected length \(p_+-q\), with layers
that are powers of \(v/q\) or \(v/p_+\).\\[3pt]
Additive annulus, Def.~\ref{t:addann} & \(q,p_+-q\) &
Powers of \(v/q\) and \(v/p_+\) combined with
layers exponential in the corrected coordinate \(\chi(v)\).\\
\bottomrule
\end{tabularx}\par
\end{localtable}

Maps of this kind arise when one follows a trajectory
between transverse arcs. For the classical study of
passage near singularities see \cite{Roussarie,Mourtada,IY}.
Here a \emph{model} specifies the equation and domain.
Its \emph{endpoint map} \(E\) takes physical inputs to
a final state. The \emph{atom} \(E^+=E\circ\pi\)
has extra arguments on which to test clock ratios and
logarithms. Table~\ref{t:models} distinguishes the
models by the clocks in the equation itself.

First classify the arguments at the samples of the initial
flag. The \emph{effective clocks} are \(L\) for the box,
\(L,W\) for the damped root and two-clock annulus,
and \(q,L=p_+-q\) for either additive model. These
lists depend only on the type of the equation, even
when an individual forcing term vanishes identically.
Every other physical input can be expressed using
these clocks and bounded ordinary arguments, except
for unused box slots, which can be omitted.
The reads of an initial flag already distinguish
the six cases in Table~\ref{t:regimes}. The last
column records what must be decided before the
selection of inputs.

\begin{table}[!ht]\small
\caption{The six cases and the choice of real domains.}\label{t:regimes}
\medskip
\noindent\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}Xc>{\raggedright\arraybackslash}X@{}}
\toprule
Clocks at the selected inputs & Proposition & How to choose the restrictions\\
\midrule
All effective clocks bounded
 & \ref{t:bounded}
 & Real existence up to finite boundaries (Proposition~\ref{t:domains}).\\[3pt]
Box, damped root or two-clock annulus with one divergent clock
 & \ref{t:onecase}
 & Bounds for a box or for one short piece (Section~\ref{t:singleapps}).\\[3pt]
Damped root or two-clock annulus, both clocks divergent,
\(W/L\to c_0\in(0,\infty)\)
 & \ref{t:comparison}
 & Weighted Taylor bound \eqref{t:reserve} for grouping equal rates.\\[3pt]
Both clocks divergent,
\(W/L\to0\) or \(L/W\to0\)
 & \ref{t:separated}
 & The same weight suffices for the residues by
   Section~\ref{t:tworestrictions}.\\[3pt]
Additive model, \(q\to\infty\) and \(L/q\) bounded,
including bounded or vanishing \(L\)
 & \ref{t:boundedcase}
 & Amplitude and state bounds independent of the subdivision
   (Section~\ref{t:boundedrel}).\\[3pt]
Additive model, \(L/q\to\infty\), with \(q\) bounded or divergent
 & \ref{t:sectoruniform}
 & Lower bound for \(q\), detuning interval and weighted amplitude
   bound \eqref{t:absolute-reserve} (Construction~\ref{t:restrictions}).\\
\bottomrule
\end{tabularx}
\end{table}

Only the damped root allows \(W/L\to\infty\) in the
fourth row. The extra ratio and logarithm arguments
can diverge even in the first row. They will be used
to compare the large clocks, then projected away
before evaluating the differential equation.

\subsubsection{How a flag reads a clock}
\source{Hilbert16/Interior/LinkRead}

Write \(q_{\rm nodes}\) for the number \(q\) of nodes
of a layout, to distinguish it from the lower additive
endpoint \(q\). Index \(z_0,\ldots,z_{q_{\rm nodes}-1}\)
from slowest to fastest. Write \(Z_i\) for the real values.
In Theorem~\ref{s:initial}, which numbers the nodes from
one in the opposite order, index \(i\) becomes
\(q_{\rm nodes}-i\). The initial state of an endpoint is denoted
by \(\zeta\). Each dependent node satisfies
\[
     Z_i=\exp(A_i\cdot Z+h_i(Y)),\qquad A_{ij}=0\quad(j\ge i).
\]
Write \(c(i)\) for the last nonzero index of \(A_i\).
It is strictly smaller than \(i\), and \(A_{i,c(i)}>0\).
We reserve \(Y\) for the ordinary argument in the
geometric background and \(y\) for the ordinary
argument of a physical input. They can be varied
independently in the tests.

By Theorem~\ref{s:initial} a linear function of the
original coordinates is a sum of an affine ordinary
function and a linear combination of dependent nodes.
We call this expression a \emph{read}. Since
\(Z_j=o(Z_i)\) for \(j<i\), a bounded read is ordinary.
We call a positive length or rate argument a
\emph{clock}, allowing a bounded one. A clock
with a nonzero node coefficient diverges. Its read is
\begin{equation}\label{t:action}
       T=\rho Z_r+\sum_{j<r} \mu_j Z_j+g(y),\qquad \rho>0 .
\end{equation}
Its \emph{leading index} is \(r\). In subsequent complex
formulas use \(z\) for \(Z\) and allow a bounded holomorphic
offset \(g\). Under the changes of anchors in
Lemma~\ref{s:stable}, we still have \(Z_j/Z_i\to0\)
for \(j<i\). Hence \(T/Z_r\to\rho\) and the limits of
ratios of divergent clocks are unchanged. We need the
inequalities on the extra arguments only at the original
samples, to deduce the following identities.

\begin{lemma}[Information from the extra arguments]\label{t:split}
Suppose the reads of the arguments of an endpoint atom
eventually lie in \(\mathcal D^+\) of Definition~\ref{t:atom}.
If two divergent clocks \(T,S\) have leading indices \(r>s\) and
a ratio argument \(J\) satisfies \(|J S-T|<1\), then
\(J\) diverges. Its leading index \(k\) is dependent,
\(k<r\), and \(A_r=A_s+A_k\).
If a divergent clock \(T\) of leading index \(r\) has an
argument \(J^{\log}\) with \(|e^{J^{\log}}-T|<1\), all nonzero entries of
\(A_r\) are at dependent indices.
\end{lemma}
\begin{proof}
We have \(T/S\to\infty\) and \(JS/T\to1\), hence
\(J\) diverges with some dependent leader \(k\). Now
\(Z_sZ_k/Z_r\) tends to a strictly positive finite number.
Since \(Z_s\to\infty\), this forces \(k<r\).
Taking logarithms shows that
\((A_s+A_k-A_r)\cdot Z\) is bounded. A last nonzero
coefficient would contradict the ordering of the nodes.
Similarly \(J^{\log}-\log T\to0\), so
\(J^{\log}-A_r\cdot Z\) is bounded. Thus \(A_r\)
is exactly the vector of node coefficients in the
read of \(J^{\log}\). Such a read uses
only dependent nodes.
\end{proof}

\subsection{The supply theorem}\label{t:supplysection}

\begin{definition}[Endpoint at a selection of inputs]\label{t:selection}
Fix an initial flag of Theorem~\ref{s:initial} and a
linear selection \(X\) from the original coordinates to
all the arguments of \(E^+\) in Definition~\ref{t:atom}.
Require \(X\) at the selected samples to lie eventually
in \(\mathcal D^+\). Write \(x=\pi X\) in the reads
of the initial flag. Introduce one independent complex
ordinary variable \(\xi_j\) for each physical argument,
with centre zero. A \emph{total complex representative}
of \(E\) at this selection is a function \(E_x^{\mathbb C}\)
on the whole complex physical argument space satisfying
the two local conditions below. Its shifted function is
\begin{equation}\label{t:shifted}
     \mathcal E_x(z,y,\xi)=E_x^{\mathbb C}\big(x(z,y)+\xi\big).
\end{equation}
To state the conditions, write \(Z(w)\) for the nodes formed from the independent
real inputs \(w=(w_{\rm free},y)\) of the initial flag.
Eventually for \(w\) in the product of the free anchor
filter with the neighbourhood filter of the ordinary
centre, and throughout a neighbourhood of each such \(w\),
we require
\begin{equation}\label{t:realholo}
  E_x^{\mathbb C}\text{ is holomorphic near } x(Z(w),y)
\end{equation}
in all the \emph{independent complex physical arguments}, and
\begin{equation}\label{t:realshift}
 \mathcal E_x(Z(w),y,\xi)=E\big(x(Z(w),y)+\xi\big)
        \qquad\text{for all sufficiently small real }\xi .
\end{equation}
Here \(E\) is analytic at the real inputs in question,
as in Remark~\ref{t:realvalue}. The neighbourhoods
and the permitted size of the real increments in this
agreement may vary with the point.
\end{definition}

In the formal proof \cite{LeanH}, the trace of the
uniform action supplies the complex analyticity needed
for differentiation. Here we require \eqref{t:realholo}
explicitly and prove it directly in each of the six cases.

In checking \eqref{t:realholo}--\eqref{t:realshift} we can use the
original ordering of the nodes on this product
filter. For \(j<i\), Lemma~\ref{s:stable} gives
\(Z_j/Z_i\to0\) along any sequence of late anchors
with ordinary arguments tending to their centre. If a
comparison failed on the product filter, one could
choose counterexamples with anchor indices tending
to infinity and ordinary distances at most \(1/n\)
at step \(n\). Thus every divergent clock and
quotient of two divergent clocks has the same
limit there as at the samples. Bounded reads
have their ordinary limits. Strict inequalities
at any such point then persist on a neighbourhood
by continuity. We use this sequence argument only
for the initial real flag.

For example, in the unweighted long box \(b\) and \(c\)
have separate increments \(\xi_b,\xi_c\). The relation
\(b=Lc\) on a particular physical orbit imposes no
restriction on either increment. The same principle
applies to the length and the two end arguments in an
additive passage, where the increment of \(L\) is
\(\xi_{p_+}-\xi_q\).

We fix \(E_x^{\mathbb C}\) before any change of layout.
In the proofs it has a prescribed complex evaluation
on an open domain, for example a solution along a
specified path or a normally convergent series.
Assign zero where that evaluation is undefined.
This gives a total function. We prove that the
displaced inputs in the tests eventually lie inside
its holomorphic domain. The choice of evaluation
may use the regime and the finite limits at the original
selection. The total function is the same for all
subsequent rate maps, backgrounds and tests.

\begin{theorem}[Supply theorem for endpoint maps]\label{t:supply}
Fix any model of Definitions~\ref{t:box}--\ref{t:addann},
including its analytic germ, orientation, finite lists of
rates and bases, and all cone constants where applicable.
There is a restricted domain \(\mathcal D\) of
Definition~\ref{t:boxes} satisfying
Proposition~\ref{t:domains} with the following two
properties. Both persist on every further restriction.

Take any initial flag and selection of Definition~\ref{t:selection}.
Let \(L_{\rm in}\) be the layout of that flag given by
Lemma~\ref{a:fromflag}. Let \(W_{\rm in}\) be the product
of the complexified ordinary space of the flag and the
complex space of independent physical increments. The
ordinary centre is \((y_*,0)\), where \(y_*\) is the
ordinary limit of the flag. In Definition~\ref{a:uniform}
use \(L_{\rm in}\) as starting layout and \(W_{\rm in}\)
as ordinary space.
\begin{enumerate}
\item There are total functions
\(E_x^{\mathbb C}\) and \(g_x\) for which
\eqref{t:realholo}--\eqref{t:realshift} hold and \(\mathcal E_x\) is a
uniform action in Definition~\ref{a:uniform}, with
limiting germ \(g_x(y,\xi)\). It also satisfies
Definition~\ref{a:jointaction}. In particular, for
each faithful rate map into a layout on any nontrivial
filter and for each choice of analytic background
germs there, one tree and one choice of ordinary and
shift neighbourhoods work for all compatible moving
families, coefficient cutoffs and jet orders.
\item For every such selection and every finite list of
constant real directions \(\nu_1,\ldots,\nu_k\) in the
full argument space of the atom, the function
\[
            \big(D_{\nu_1}\cdots D_{\nu_k}E^+\big)\circ X
\]
agrees, in the independent coordinates of the initial
flag, with one element of the real source ring of
Definition~\ref{a:source} on a neighbourhood of
each sufficiently late selected sample. This includes
\(k=0\).
\end{enumerate}
\end{theorem}

The proof of \hyperref[intro:main]{Theorem~A} uses part 2. We deduce this part
from the uniform action of part 1 and the calculus on moving
tests. Part 1 also records estimates on smooth sequence tests
for the endpoint maps. These supplementary estimates are
not needed for the bound on cycles. They are distinct from
the estimates for the smooth implicit graphs used to prove
Theorem~\ref{a:protocol}.

The real restrictions in this theorem are chosen
\emph{before} the sequence or the flag. In particular
the cone constants \(0\le k_0<k_1\) and \(m_j>0\)
are arbitrary fixed data, and the mixed rates may
have coefficients of either sign. The choice of a
complex neighbourhood is later. The proof below
reduces the theorem to the numbered results of
Table~\ref{t:regimes}. Their proofs use the fixed
models and the estimates of Sections~\ref{j:curves}--\ref{j:graphs}.
The separate analyses of one and two large rates and the
application to derivatives already occur in
\cite[\S\S7--8, 11.3]{OpenAI}. We use the supply theorem
of the formal proof \cite{LeanH}, including its requirement
of one shift polydisc at all orders on each receiving layout.
Here we give a common sufficient condition in
Lemma~\ref{t:total} and isolate the six cases so
that the choice of domains can be checked before
the proofs of the individual estimates.
Section~\ref{hist:input} explains this division of work.

\source{Hilbert16/Interior/LinkDisplaced}
\source{Hilbert16/Interior/LinkDirections}
\source{Hilbert16/Interior/LinkAtLimit}
\begin{proof}[Proof of Theorem~\ref{t:supply}]
\leavevmode\phantomsection\label{pr:t:supply}%
For a given model take the intersection of the
domains furnished by the applicable rows of
Table~\ref{t:regimes}. In Definition~\ref{t:boxes}
this means taking the smaller of any two
radii and the larger of any two lower bounds.
The clock inequalities are identical in all
these domains. The intersection is a further
restriction of each domain, so each proposition
still applies. The same is true of every further
restriction of the intersection. In particular
we can leave strict margins at its finite
boundaries. No limit or flag enters this choice.

Now take the flag and selection. When all effective
clocks are bounded, apply
Proposition~\ref{t:bounded} below. For the first
three models every remaining case has at least
one divergent clock. Proposition~\ref{t:onecase}
covers exactly one. For two such clocks, compare
their leading indices. Equal indices give a finite
positive limiting ratio, so apply
Proposition~\ref{t:comparison}. For distinct
indices use the proxy for the larger clock divided
by the smaller. Lemma~\ref{t:split} supplies
the row identity needed in
Proposition~\ref{t:separated}.

For an additive model, \(q>b_0\). If \(L/q\)
stays bounded and one of the effective clocks diverges,
\(q\) diverges and Proposition~\ref{t:boundedcase}
applies. Otherwise \(L/q\to\infty\), so \(L\)
diverges and \(q\) is ordinary or has a smaller
leading index. The logarithm tests supply the
support requirements of Proposition~\ref{t:sectoruniform}
by Lemma~\ref{t:split}. These alternatives exhaust
the reads by \eqref{t:action}. The cited results
fix the total complex representative \(E_x^{\mathbb C}\) of the
endpoint map, establish \eqref{t:realholo}--\eqref{t:realshift} and verify
(Q) and (U1)--(U5)
of Definition~\ref{a:jointaction}. Extend the
specified limiting germ by zero outside its domain.
Lemma~\ref{a:certify} gives the uniform action.

For part 2 we first identify the derivatives at the original
real inputs. Fix \(w=(w_{\rm free},y)\) in one of the open
neighbourhoods of \eqref{t:realshift}, and put \(z=Z(w)\).
By \eqref{t:realholo} in part 1 we can differentiate
\eqref{t:realshift} in the independent increments \(\xi\).
The complex line derivative in a real
direction agrees there with the real directional
derivative of \(E\). Applying this argument successively
gives, on the open locus \(X\in\mathcal D^+\) near
each sufficiently late selected point,
\[
 \big(D_{\nu_1}\cdots D_{\nu_k}E^+\big)(X)
  =\left.
      D_{\xi,\pi\nu_1}\cdots D_{\xi,\pi\nu_k}
                      \mathcal E_x(z,y,\xi)\right|_{\xi=0}.
\]
Each direction is projected by \(\pi\), just as the input is.
The directions need not lie in the range of \(X\).

We next show that one function of the source ring realizes
the derivative germs at all sufficiently late samples.
Take the iterated complex line derivatives of the total
function \(\mathcal E_x\), assigning zero wherever a
required derivative does not exist. Lemma~\ref{a:line}
gives a uniform action for this function. By
Lemma~\ref{a:project} we can set \(\xi=0\).
Evaluation on the nodes of the original flag gives a
generator of the complex algebra in Definition~\ref{a:source},
with ordinary centre \(Y_{\rm src}=y_*\). Take its real part on the
real domain. Even if the distance to the boundary of
\(\mathcal D^+\) tends to zero, this identity of germs
holds near every late point. The extra inequalities
are needed at the selected samples to apply
Lemma~\ref{t:split}. They impose no restriction
on the independent complex shifts in the proof.
\end{proof}

\paragraph{How the case proofs are organized.}
The middle column of Table~\ref{t:checks} concerns
the actual endpoint, before separating any exponential
terms. At each slower level the functions in the last
column must use only the inputs available there. For
instance, after passing a dependent node \(z_j\) one
can reconstruct it through level \(c(j)\) by its
exponential formula. Below \(c(j)\) one needs a new
expansion. Lemma~\ref{t:total} shows how these
estimates verify Definition~\ref{a:jointaction}
when smooth cutoffs are needed. The total representatives
\(E_x^{\mathbb C}\) of the endpoint maps in
Definition~\ref{t:onefunction},
Remark~\ref{t:wordvalue} and Propositions~\ref{t:bounded},
\ref{t:boundedcase} and~\ref{t:sectoruniform}
are chosen before any change of layout.

\begin{localtable}\small
\caption{Where to check the analytic estimates.}\label{t:checks}
\medskip
\noindent\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.26\linewidth}>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X@{}}
\toprule
Mechanism & Actual holomorphic solution & Coefficients and transitions\\
\midrule
Bounded clocks &
Proposition~\ref{t:domains} &
Ordinary tree in Proposition~\ref{t:bounded}\\[4pt]
Opposing layers or strong damping &
Propositions~\ref{t:layerlaw}, \ref{t:stablelaw} &
Lemmas~\ref{t:profiles}, \ref{t:gatelemma} and Proposition~\ref{t:single}\\[4pt]
Comparable rates &
Lemmas~\ref{t:cone}, \ref{t:actual} &
Proposition~\ref{t:comparison}\\[4pt]
Separated rates &
Lemmas~\ref{t:angular}, \ref{t:rootbounds} &
Lemmas~\ref{t:projection}, \ref{t:above}--\ref{t:below} and
Proposition~\ref{t:extraction}\\[4pt]
Additive passage, $L/q$ bounded &
The corrected coordinate of
Section~\ref{t:boundedrel}, then Propositions~\ref{t:layerlaw}
and~\ref{t:stablelaw} &
Lemmas~\ref{a:composeaction}, \ref{t:lowerclock}
and Proposition~\ref{t:single}\\[4pt]
Additive passage, $L/q\to\infty$ &
Lemma~\ref{t:contlaw} and Propositions~\ref{t:stablecoord}, \ref{t:firstintegral} &
Lemmas~\ref{t:lowercut}, \ref{t:matched}, \ref{t:recover} and Proposition~\ref{t:sectoruniform}\\
\bottomrule
\end{tabularx}\par
\end{localtable}

\subsubsection{When all effective clocks stay bounded}

\begin{proposition}[Bounded physical inputs]\label{t:bounded}
For any of the five models with the domains of
Proposition~\ref{t:domains}, take a selection of
Definition~\ref{t:selection} with all effective clocks
bounded at the samples. There is a total complex
representative \(E_x^{\mathbb C}\) satisfying
\eqref{t:realholo}--\eqref{t:realshift}. Its shifted
function \(\mathcal E_x\) satisfies
Definition~\ref{a:jointaction} and is a
uniform action with limit the germ of \(E(x(y)+\xi)\),
ignoring unused arguments in \(x\) and \(\xi\). The conclusion
persists under every further restriction.
\end{proposition}
\begin{proof}
Each physical argument that enters the equation
is a bounded read, hence depends only on the
ordinary inputs. In the additive models this
includes \(p_+=q+L\). Discard the extra ratios
and logarithms by the projection \(\pi\).
If the box has unused slots, replace their
values at the samples by fixed admissible
constants. The resulting physical tuples still
belong to \(\mathcal D\) at late samples and
converge to a finite point of \(\overline{\mathcal D}\).

By Proposition~\ref{t:domains}, at this point
the real endpoint has a holomorphic extension on
a polydisc even if the interval has collapsed.
Keep only the slots that enter the equation.
On their polydisc use this extension for
\(E_x^{\mathbb C}\), at every value of the unused
slots. Outside that polydisc assign zero.
The ordinary reads stay
in the polydisc with room near the original late
inputs, proving \eqref{t:realholo}--\eqref{t:realshift}.

Now take any receiving layout, faithful rate map and
backgrounds in Definition~\ref{a:uniform}. In
\eqref{a:actionshift} write \(\eta,\eta_\xi\) for the
increments of \(y,\xi\). Omitting the unused slots,
the displaced function is
\[
         E_x^{\mathbb C}\big(x(y+\eta)+\xi+\eta_\xi\big).
\]
It is independent of all the nodes, their displacements
and the receiving backgrounds. This gives (U1) of
Definition~\ref{a:jointaction}. At every level use
this function as the row, with a single
edge of exponent zero and both leaves equal to
the same function (U2). On compact subsets
Cauchy's inequality bounds all fixed jets with
zero defect (U3). The transition is exact at
nonnegative cutoffs. For a negative cutoff
the bounded row itself meets the error estimate
(U4). The limit in (U5) holds identically.
These estimates have (Q) with delay zero.
Apply Lemma~\ref{a:certify}.
\end{proof}

\subsection{Clocks at complex inputs}\label{t:complex}

\source{Hilbert16/Flags/ModelEmbed}
\source{Hilbert16/Flags/RateFaithful}
\source{Hilbert16/Interior/LinkUniformView}

Take any faithful rate map \(R\) of Definition~\ref{a:rate}.
Its target may be any layout on any nontrivial filter.
Number the nodes in the target throughout the case proofs.
If the old \(j\) has image \(\iota(j)>0\), the preceding
level is \(\iota(j)-1\), possibly a newly inserted level.
For an old vector \(a\) let \(R_*a\) have entries
\(a_j\) at \(\iota(j)\) and zero elsewhere. For independent
complex slots \(\widehat z\) the identity
\[
       (R_* a)\cdot\widehat z
                   = a\cdot(\widehat z_{\iota(j)})_j
\]
holds everywhere. In particular it gives the new read
of a physical clock. For \emph{dependent} \(j\),
faithfulness says that \(\iota(j)\) is dependent with
logarithmic row \(R_*A_j\). An old free node can
become dependent. No condition relates the target
anchors to the original ones. We use the real samples
only to identify the regimes, the constant rates and
the row identities of Lemma~\ref{t:split}. A rate map
acts on node indices. It leaves the physical rates
of the scalar equation unchanged. We use the target's
own geometry in all subsequent complex tests.

Choose arbitrary background germs \(h_j(Y)\) holomorphic
at a new centre for the dependent indices of the target.
We use zero at free indices, where the background has
no effect. The space of \(Y\) is finite-dimensional
by Definition~\ref{a:uniform}(2), so we can fix
complex coordinates on it.
The background germs need not be real at the centre
or agree with the old ones. On a moving test
they agree with the time backgrounds, in the sense
of Definition~\ref{a:bandinputs}. In particular along
such a test their imaginary parts are \(O(|h|)\) at
height \(h\). The same bound holds for the additional
smooth sequence tests of Definition~\ref{a:smoothinputs}.

For (U1) of Definition~\ref{a:jointaction}, give
the full vector of target nodes and the ordinary slots
\(Y,y,\xi\) arbitrary independent complex shifts.
Projection retains only the node shifts in the image
and the shifts of \(y,\xi\). Write \(\widehat d\) for the
node shifts in target numbering and \(\eta,\eta_\xi\)
for the latter two shifts.
In \eqref{t:action} the resulting ordinary offset is
\begin{equation}\label{t:offset}
      g(y+\eta)+\xi_T+\eta_{\xi,T}
               +\rho\widehat d_r+\sum_{j<r} \mu_j\widehat d_j .
\end{equation}
For a linear combination of inputs, use the same
combination of the corresponding increments. Bounded
reads have no node terms. We absorb all these shifts
into the physical reads. The geometric backgrounds
\(h_j(Y)\), the nodes in the phases of the expansion
and the sizes of its smooth cutoffs use the actual
geometric input \emph{before} the shifts. This
distinction is needed even on the real ray, where
the physical increments can be complex.

In the transfer estimates write \(A_{\rm sd},K_{\rm sd}\)
for the parameters of the side function in
Definition~\ref{a:side}. This leaves \(A\) and \(K\)
available for constants in the differential equations
and their estimates.

\focus{Plan of the estimates.}
We have three questions to answer before treating
the individual models.
\begin{itemize}
\item Where is a shifted clock large? At its leading
index Lemma~\ref{t:enlarge} controls its real part.
At slower levels Lemmas~\ref{t:passlevel}
and~\ref{t:lowerclock} determine where its modulus
can still be computed.
\item How much accuracy is needed at a change of level?
Definition~\ref{t:border} and Notation~\ref{t:sidechoice}
distinguish estimates on a fixed collar from those on
the whole flank. Lemma~\ref{t:uniformtimes} records
the uniformity in the test family.
\item How can a smooth lower formula certify a
holomorphic endpoint? Lemma~\ref{t:total} gives
a criterion involving ordinary derivatives with
the cutoff sizes held independent.
Figure~\ref{t:onelevels} shows where these questions
arise for one large clock.
\end{itemize}

\begin{lemma}[Clocks on the target layout]\label{t:enlarge}
Take the faithful rate map, target backgrounds
and bounded independent complex offsets just described.
Fix a finite list of clocks and positive relative
monomials and a tolerance \(0<\tau<1\).
There is a threshold \(A_0\) such that for every fixed
\(A_{\rm sd}\ge A_0\) the following hold on moving
tests, for all their permitted parameters
\(2\le K_{\rm sd}\le K_*\), \(K_*\) arbitrary.
On the smooth sequence tests of Definition~\ref{a:smoothinputs}
the conclusions hold at the permitted margins in senses
\textup{(F)} and \textup{(I)} of Definition~\ref{a:request}.
\begin{enumerate}
\item A clock with leading term $\rho z_r$ satisfies
$|T|\sim\rho U_r$, $|\Re T-\rho R_r|\le\tau\rho R_r$
and $\log(2+|T|)=o(\Re T)$ on the whole zone of $r$.
Every slower clock $S$ on the list satisfies
$|\Re S|\le\tau\Re T$ there. On each fixed core
of $r$, including a fixed joining collar, and on the sector
of any faster level, $\Re T\sim\rho R_r$ and
$\Re S=o(\Re T)$.
\item A relative monomial $\exp(-a\cdot z)$ with
last nonzero entry $a_l>0$ has modulus between
$\exp(-(1+\tau)a_l R_l)$ and
$\exp(-(1-\tau)a_l R_l)$ on the zone of $l$.
On its fixed cores or the sector of any faster level
the modulus is $\exp(-(a_l+o(1))R_l)$.
For dependent \(j\), the node \(z_j\) and \(1/z_j\)
can both be evaluated from the ordinary inputs and
the nodes through index \(c(j)\), using the exponential
identity and its inverse. The row sum and the
support condition in Lemma~\ref{t:split} hold at the
image indices of the rate map.
\end{enumerate}
\end{lemma}
\begin{proof}
Use Lemma~\ref{a:exactgeo} on moving tests,
and Proposition~\ref{a:nesting} and
Corollary~\ref{a:linearangle} on smooth sequence tests.
We have \(U_k=o(U_r)\) for \(k<r\) throughout
the zone of \(r\). For a linear form
$T$ as in \eqref{t:action}, take $C_T=\max_{j<r}|\mu_j|$,
or zero for the empty list. At an unperturbed input,
\[
 |\Re(T-\rho z_r)|\le C_T\sum_{j<r}R_j+O(1)
             \le C_T R_r/A_{\rm sd}+O(1).
\]
Use the same estimate for $S$ with leading coefficient
zero at $r$, and for $a\cdot z$ at $l$. On the
specified cores the sum is $o(R_r)$, also when a
faster sector places the point in such a core. In
all cases $\log(2+U_r)=o(R_r)$. Choose $A_{\rm sd}$
for the finitely many coefficients with strict slack
in the desired inequalities. This choice uses only
those coefficients and the tolerance. It precedes
\(K_*,K_{\rm sd}\) and the choice of a moving test.
The offsets contribute only \(O(1)\), uniformly on
compact ordinary and displacement sets. For the
additional smooth sequence tests the relative \(o(1)\) variation
of the real parts in Lemma~\ref{a:room} fits inside
the strict slack. Carrying a vector preserves its
last nonzero coefficient, at the image of its old
index. For dependent indices it carries sums of
logarithmic rows as well, since it carries each of
these rows. In particular \(c(\iota(j))=\iota(c(j))\)
for dependent \(j\), even if \(c(j)\) was free
and \(\iota(c(j))\) is dependent. Changing the
background multiplies the exponential formula by
an ordinary analytic factor with bounded inverse
on compact subsets of a common neighbourhood.
\end{proof}

\begin{lemma}[Passing through an unused level]\label{t:passlevel}
Let \(z_j\) be dependent and \(c=c(j)\).
For \(c<i<j\), let a row at \(i\) depend only on
the nodes through \(c\), the ordinary inputs and
shifts, and the following reconstructed quantities.
\[
        z_j^{\rm rec}=\exp(A_j\cdot z_{\le c}+h_j(Y)),
        \qquad U_j=|z_j^{\rm rec}|.
\]
Use the same formula for its child at \(i-1\) and
give this edge exponent zero. At the common input
of a join the transition is then the identity
\[
              F_i(z_{\le i})=e^{-0z_i} F_{i-1}(z_{\le i-1}) .
\]
If freezing a smooth cutoff in \(U_j\) gives an
error \(O(e^{-aU_j})\), \(a>0\), this is an
allowed damped error at either level. Both
statements include a newly inserted \(i\).
\end{lemma}
\begin{proof}
The displayed reconstruction uses the same
arguments at either level, since \(i-1\ge c\).
In particular the cutoff uses the same modulus.
The conditions for the weight \(U_j\) in
\eqref{a:prices} are \(c(j)\le l<j\), which
hold for \(l=i,i-1\). Lemmas~\ref{a:price}
and~\ref{a:exactprice} apply with the target geometry.
\end{proof}

\begin{definition}[Border at a passage level]\label{t:border}
Use the flank and joining collars of
Section~\ref{a:zones}. An estimate on the
\emph{border of level \(i\)} is required on the
part of the zone with \(w_i\gamma_i\le2\varepsilon\)
for \(\varepsilon>0\) sufficiently small. In particular
it covers the fixed collar for a moving test,
\(2\varepsilon/3\le w_i\gamma_i\le3\varepsilon/2\),
specified in Definition~\ref{a:moving}, and the
fixed collars \(\varepsilon\le w_i\gamma_i\le2\varepsilon\)
of the smooth sequence tests. Lemma~\ref{a:activecompare}
compares the two conventions.
On the moving tests use the nodes of the moving path.
On the smooth sequence tests locate these sets with the reference
profile and evaluate functions, phases and defect weights
at the actual input of Definition~\ref{a:smoothinputs}.
A transition through exponent \(d\) has two requirements.
On fixed collars the same bound on \(A_{\rm sd}\) must
serve every \(d\). To cover the whole flank the bound
may depend on \(d\), as specified next.
\end{definition}

\begin{notation}[The two choices of side threshold]\label{t:sidechoice}
Use the following thresholds for (Q) of
Definition~\ref{a:jointaction}. On moving tests both
thresholds precede \(K_*\), \(K_{\rm sd}\in[2,K_*]\),
the nontrivial filter of the moving family and the family
itself. On smooth sequence tests we may fix a compact
range of \(K_{\rm sd}\) in \((2,4)\) first.
\begin{enumerate}
\item The \emph{base threshold} \(A_0\) must work
before choosing test families, profiles, rows, cutoffs or jet orders.
For every fixed \(A_{\rm sd}\ge A_0\) we require
convergence, growth and defect estimates, and transitions
on sufficiently thin fixed collars. In each construction
we list the finitely many linear forms to which we apply
Lemma~\ref{t:enlarge}. They include the clocks, the
individual layer rates and the exponents in the
dependent identities and node quotients.
\item For an expansion through a prescribed exponent
on the \emph{whole flank}, we may require
\(A_{\rm sd}\ge A_1\ge A_0\). This
\emph{whole-flank threshold} allows for the growth
of finitely many surplus coefficients when we discard
them, by Lemma~\ref{a:budget}.
\end{enumerate}
Changing \(A_{\rm sd}\) changes the region where
the error is estimated. The row functions, supports,
truncation parameters and increment domains remain
fixed. For smooth sequence tests, Lemma~\ref{a:room} permits
us to place perturbed points inside a slightly
larger zone by lowering \(A_{\rm sd}\) or raising
\(K_{\rm sd}\) within the permitted range. We choose
the thresholds with room for such a change.
\end{notation}

\paragraph{Conventions for the case proofs.}
Throughout Sections~\ref{j:models}--\ref{j:absolute}, the geometry and
cost estimates of Proposition~\ref{a:nesting}
and Lemma~\ref{a:price} on smooth sequence tests have
their counterparts on moving tests in
Lemmas~\ref{a:exactgeo} and~\ref{a:exactprice}.
For arithmetic, substitutions and ordinary
Cauchy integrals on moving tests we use
Lemma~\ref{a:exactcalc}, including when the
initial level of an expansion is below the top.
In these sections,
when we use a projection, an elementary formula, a
line derivative or a composition, the accompanying
assertion on smooth sequence tests uses
Lemma~\ref{a:smoothclosure}. The rules for partial
trees on those tests are Lemmas~\ref{a:arithmetic},
\ref{a:average}, \ref{a:holop} and~\ref{a:insert}
and Corollary~\ref{a:easyroot}.

\begin{lemma}[Reading a clock below its leading index]\label{t:lowerclock}
Let \(T\) have the form \eqref{t:action}, with the
shifts of \eqref{t:offset} included in \(g\).
Assume \(r\) and every \(j<r\) with \(\mu_j\ne0\)
are dependent, as they are for the reads of the
initial flag and their images under faithful maps.
Put \(c=c(r)\). On the locus of the dependent
identities, \(T\) has the representation
\begin{align}
       T&=\rho e^{A_r\cdot z+h_r}(1+\Theta),\label{t:clockunit}\\
   \Theta&=\rho^{-1}\left(\sum_{j<r} \mu_j
               e^{-(A_r-A_j)\cdot z+h_j-h_r}
                         +g e^{-A_r\cdot z-h_r}\right).\notag
\end{align}
Omit the terms with \(\mu_j=0\). Every monomial in
\(\Theta\) has positive order and uses indices at
most \(c\). At active levels \(i\ge c\) the unit
\(1+\Theta\) tends to one and \(|T|\sim\rho U_r\).
The formula and its reciprocal are holomorphic
locally in the independent lower inputs there.
\end{lemma}
\begin{proof}
For each \(j\) used in the sum, \(Z_j/Z_r\to0\)
on the original samples. Taking logarithms shows
that \(A_r-A_j\) has positive last nonzero entry.
Since \(A_{j,c(j)}>0\), this also implies \(c(j)\le c\).
Extension by zero preserves these two facts.
Substitute the exponential identities to obtain
\eqref{t:clockunit}. By Lemma~\ref{t:enlarge} the
monomials tend to zero on the indicated levels.
The bounded factors \(e^{h_j-h_r}\) do not affect
their convergence. In particular the division by
\(1+\Theta\) is regular, even when \(i<r\) and the
phase of the reconstructed \(z_r\) is unrestricted.
\end{proof}

\begin{example}[Which argument can be frozen?]\label{t:clockexample}
Suppose \(z_1=e^{z_0}\), \(z_2=e^{z_1+Y}\) and
the clock is \(T=z_2+z_1+\xi\). Here \(r=2\),
\(c(r)=1\), and the lower formula is
\[
 T=e^{z_1+Y}
      \big(1+e^{z_0-z_1-Y}+\xi e^{-z_1-Y}\big).
\]
At level 1 the parenthesis tends to one. The node
\(z_2\) can leave the right half-plane. We can still
compute its modulus \(U_2=e^{\Re(z_1+Y)}\).
Suppose we weight the inverse powers \(T^{-k}\)
by \(\psi(k/(\vartheta U_2))\) for a smooth cutoff
\(\psi\). At a full node vector \(Z\), freeze only
the size in \(\psi\) at \(|Z_2|\). In \(T^{-k}\)
the variables \(z_0,z_1,Y,\xi\) still vary.
Thus the frozen formula has the correct value at
the base. A derivative lost by freezing must have
differentiated the weight. This observation is the
reason for the second bound in \eqref{t:mixedsize}.
\end{example}

At a point of level \(i<r\) we evaluate \(U_r\) in
\eqref{t:clockunit} at the actual input. On smooth sequence
tests an \(O(|h|^8)\) change of background argument
can change this modulus by an unbounded factor.
For \(c(r)\le i<r\)
Lemmas~\ref{a:price} and~\ref{a:exactprice}
give \(U_r/H_i\to\infty\)
at the new input. This is the comparison we use
when freezing a cutoff.

\begin{lemma}[Uniformity of the geometric comparisons]\label{t:uniformtimes}
Fix a target layout, a faithful rate map, the new
backgrounds and a finite list in Lemma~\ref{t:enlarge}
with fixed real-part tolerances. Use thresholds as
in Notation~\ref{t:sidechoice}.
\begin{enumerate}
\item On every moving family with compatible
inputs as in Definition~\ref{a:bandinputs}, the estimates
of Lemmas~\ref{t:enlarge} and~\ref{t:lowerclock}
hold eventually at \emph{stage zero}. Thus for each fixed
tolerance, eventually in the family's filter, the bounds
hold at all points of the indicated regions with real
time at least the prescribed starting time of that path.
This includes a single path with receding starting times.
The whole-zone comparisons restrict to every active
part of that zone, with the same eventual set. Thus
their range of active margins can be fixed before the
jet order and the tolerance in a row limit. For a
comparison restricted to a core or collar, the
specified core or collar margin remains fixed.
\item On the smooth sequence tests of Definition~\ref{a:smoothinputs},
fix compact subsets of the ordinary and shift domains
and common bounds on profiles and perturbations.
For every finite request the same comparisons hold
with the following uniformity.
\begin{enumerate}
\item In sense \textup{(F)}, given \(B>0\), they hold
for \(u\ge-B\) on every test with \(n\ge n_1\).
\item In sense \textup{(I)}, there is one \(n_0\)
independent of the request. For each \(n\ge n_0\)
they hold for \(u\ge u_{\rm L}\), where \(u_{\rm L}\) can
depend on \(n\) and the request.
\end{enumerate}
Here \(u\) is the real part of the path parameter.
In both statements the starting bounds and constants
are uniform over the profiles and inputs just specified.
\end{enumerate}
In either setting we may prescribe any positive
upper bound on each of the small monomials of
\eqref{t:clockunit}.
\end{lemma}
\begin{proof}
Lemma~\ref{a:exactgeo} gives the comparisons of
node sizes, real parts and angles at stage zero.
In particular \(R_l\to\infty\) there. On smooth sequence tests
Proposition~\ref{a:nesting} and Lemma~\ref{a:room}
give the corresponding limits in senses \textup{(F)}
and \textup{(I)} of Definition~\ref{a:request}. By Lemma~\ref{t:enlarge}
each small monomial is bounded by \(C e^{-a R_l}\),
\(a>0\), at its last index \(l\). The bounded
backgrounds and offsets on compact ordinary sets
only affect \(C\). On moving tests intersect the
finitely many eventual sets in the moving filter.
This requires neither a sequence approaching the
filter nor a delay of the starting times.
On smooth sequence tests increase \(n_1\) for the forward
ranges. For individual paths use the range
\(n\ge n_0\) of the basic geometric limits.
On each such path increase \(u_{\rm L}\) until the finitely
many bounds hold. This changes neither \(n_0\)
nor the input domains.
\end{proof}

\subsubsection{From explicit formulas to uniform actions}

A truncation may depend on the size of a faster node,
even though the row itself must be readable from the
slower nodes. The dependent identity supplies that size
as a smooth function of the slower inputs. The next
lemma compares the resulting live formula with the
holomorphic formula obtained by holding the size fixed.

\begin{definition}[Explicit formulas for total rows]\label{t:extend}
At level \(i\) let \(v\) consist of the nodes through \(i\)
and all ordinary and displacement slots. An explicit
row formula is a function \(\Phi(v,\tau)\) with
finitely many independent real variables \(\tau_p\),
indexed by dependent nodes \(p\) with \(c(p)\le i<p\).
There may be no such variables, as at the fastest level.

\focus{Live value and total extension.}
The live formula \(F^{\rm live}\) evaluates \(\Phi\) at
\begin{equation}\label{t:logsize}
 \tau_p=\log X_p=\Re\big(A_p\cdot z+h_p(Y)\big),
                  \qquad c(p)\le i<p ,
\end{equation}
where \(Y\) is the ordinary input of the receiving
backgrounds. At a lower level, read \(v\) from the
full input. When there are two lateral formulas, select
one by the sign of \(\Im z_0\), with the positive choice
at zero. Assign zero if the selected expression
is undefined. A lower row \emph{has this explicit formula}
if at every full input its value equals the live value
extended by this rule. Two leaves with a common germ
use the same extension from their common domain.
At the fastest level take \(\Phi(v)\) to be the prescribed
total root itself.

\focus{Frozen value.}
For a full vector \(Z\) of unshifted geometric nodes
the frozen formula is
\[
      F^{\rm fr}_Z(v)=\Phi\big(v,(\log|Z_p|)_p\big).
\]
Here the lateral choice uses \(\Im Z_0\) and the same
convention at zero. Assign zero when a required modulus
vanishes or the expression is undefined. At a tested
point with nodes \(Z=z\), the dependent identities give
\(X_p=|Z_p|=U_p\). Away from that point the live formula
recomputes \(X_p\) from \(v\) by \eqref{t:logsize},
whereas the frozen formula keeps \(|Z_p|\) fixed.

\focus{Bounds in the independent variables.}
We say the formula satisfies the mixed estimates
at a point if it is smooth near the point in
\((v,\tau)\), holomorphic in \(v\) for fixed
real \(\tau\), and has the bounds
\begin{align}
 \|D_v^k\Phi\|&\le e^{C_N H_i} &&(0\le k\le N),\notag\\
 \|D_v^k\partial_\tau^\alpha\Phi\|
    &\le e^{C_N H_i-a_N X_p}
        &&(k+|\alpha|\le N,\ \alpha_p>0),\label{t:mixedsize}
\end{align}
through the requested jet order \(N\), with
\(a_N>0\) and \(C_N<\infty\). The norm is the
operator norm of the \(k\)-linear derivative in \(v\)
for a fixed product norm, and absolute value for \(k=0\).
The derivatives are taken with the log-sizes independent
and then evaluated at \eqref{t:logsize}.
\end{definition}

\source{Hilbert16/Flags/FrozenAt}
\source{Hilbert16/Flags/Freezing/Tests}
\source{Hilbert16/Flags/Freezing/Trace}
\source{Hilbert16/Flags/SideFit}
\begin{lemma}[Total functions and their lower rows]\label{t:total}
Fix total functions \(F,g\) on the starting layout
and its ordinary space as in Definition~\ref{a:uniform},
with \(g\) holomorphic near the ordinary centre.
For \eqref{t:shifted} use \(F=\mathcal E_x\), \(g=g_x\).
For each faithful rate map and choice of target
backgrounds as in Section~\ref{t:complex}, assume
there are one tree, one product of ordinary and
displacement polydiscs and thresholds as in
Notation~\ref{t:sidechoice}. Denote the two displaced
functions in \eqref{a:actionshift} by \(F^\sharp,g^\sharp\).
Assume the following.
\begin{enumerate}
\item \emph{Actual endpoint and leaves.}
The tree has legal supports, is clean, and has
\(F^\sharp\) itself as its total root. On the whole
fastest zone \(F^\sharp\) is eventually holomorphic
locally in all independent inputs. The leaves
are holomorphic on the common polydiscs, with
both central leaves equal there to \(g^\sharp\).
\item \emph{Explicit row formulas.}
Every row has an explicit formula in the sense of
Definition~\ref{t:extend}. For each finite order
\(N\), the formula eventually satisfies the mixed
estimates of that definition on the active part, with
the uniformity in item~4.
\item \emph{Limits and transition errors.}
Each central row differs from \(g^\sharp\) by
\(o(1)\) on the active part. At each row, for each
real \(d\), the error after retaining exactly the
exponents at most \(d\) in \eqref{a:transition}
is \(O(e^{-dR_i})\). This bound holds on all
sufficiently thin fixed collars at the base
threshold, and on the whole flank at the
whole-flank threshold for \(d\).
\item \emph{Uniformity of the estimates.}
In items 1--3 the moving tests and smooth sequence tests
have the respective quantifiers of
Lemma~\ref{t:uniformtimes}. On moving tests use stage
zero. At each row the range of sufficiently small fixed
active margins is chosen before the jet order
and the tolerance in the convergence assertion.
For the error in item 3, the constant may depend on the
family and, for a fixed collar, on its margin.
On smooth sequence tests require both \textup{(F)}
and \textup{(I)} with a common first ray index
in \textup{(I)} for all finite requests.
\end{enumerate}

Then the following conclusions hold.
\begin{enumerate}[label=(\alph*)]
\item The rows have the stationary frozen comparisons
of Definition~\ref{a:freezing} and the joint jet
bounds of Definition~\ref{a:pointwise} on smooth sequence tests.
\item On moving tests each row is jointly \(C^1\)
in time and the independent ordinary inputs, and
its time defect after substitution satisfies the
cost bound of Definition~\ref{a:allowed}.
\item The errors have order \(d\) on the narrow
and side filters. Each individual term of exponent
\(a\) has every order \(b<a\) on the side filter.
The moving tests require zero delay.
\item The root agrees with \(F^\sharp\) on the
interior filter. The pair \((F,g)\) is a joint
action and hence a uniform action.
\end{enumerate}
\end{lemma}
\begin{proof}
\focus{(a) Stationary freezing.}
By item 2 and Definition~\ref{t:extend},
\(F^{\rm live}\) reads the row for \emph{every}
completion of the lower slots satisfying the
dependent identities. This holds throughout a
neighbourhood of the tested lower inputs. The choice
of \(F^{\rm fr}_Z\) uses only the full base nodes \(Z\).
By Remark~\ref{a:activesign}, on a lower active
part \(\Im z_0\ne0\) eventually. The lateral choice
is then locally constant. The live
and frozen sizes coincide at the tested point.

All derivatives of positive order of
\eqref{t:logsize} in \(v\) are bounded on
smaller compact ordinary sets. In the chain rule
the terms without a \(\tau\)-derivative are
precisely the frozen jet. Every other term
contains a derivative bounded by the second
line of \eqref{t:mixedsize} for some \(p\).
Lemmas~\ref{a:price} and~\ref{a:exactprice}
give \(X_p/H_i\to\infty\). Thus the entire
jet error is at most \(e^{-a'_N X_p}\) for
some \(a'_N>0\), using the smallest of the
finitely many sizes present. With no such
terms the error vanishes. The first line of
\eqref{t:mixedsize} bounds the frozen jet
and therefore also bounds the live jet after
increasing \(C_N\).

\focus{(b) Time and independent ordinary inputs.}
On a moving test the path nodes through \(i\) are
holomorphic where used. Substituting them while
leaving the ordinary variables free gives a jointly
smooth function near the tested point, even off the
dependent identities. On substituting the compatible
holomorphic ordinary inputs the only contribution
to \(\bar\partial_s\) is
\(\sum_p(\partial_{\tau_p}\Phi)\bar\partial_s\log X_p\).
For each term
\[
  2\bar\partial_s\log X_p
   =\overline{\sum_{j\le i}A_{pj}z'_j(s)
                   +(h_p\circ Y)'(s)} .
\]
The last derivative is that of the controlled time
background, since the two holomorphic germs agree
along the band, even at a point on its boundary.
At stage zero Definition~\ref{a:testpath}(2)
gives \(|z'_j|\le2U_jw_j\) for \(j\le i\).
By Lemma~\ref{a:exactgeo} this costs at most
\(\exp(C H_i)\).
Here \(X_p=U_p\) is allowed at \(k=i\) in
Definition~\ref{a:allowed}. Applying
\eqref{t:mixedsize} and Lemma~\ref{a:exactprice}
gives the defect bound \(e^{-cX_p}\) for
a smaller \(c>0\), with the smallest cost
when several terms occur. This calculation
requires no derivative bound on the independent
ordinary time inputs. Receding starts give
the same estimate on a single path.

\focus{(c) Uniform orders.}
For a cutoff \(d\), take \(d'>d\) in the next gap
of the support. The two partial sums are identical.
On the whole flank use the threshold for \(d'\)
before choosing a moving family. Since \(R_i\to\infty\),
even an error \(C e^{-d'R_i}\) with \(C\) depending on
that family is eventually at most \(e^{-dR_i}\).
This is an estimate on the side filter of
Definition~\ref{a:interior} with a common prefactor.
On every sufficiently small fixed collar the same
argument gives prefactor one for the narrow filter
without changing the base threshold. For a term
of exponent \(a\) and \(b<a\), subtract
two partial sums with cutoffs \(d_1,d_2\) satisfying
\(b<d_1<a\le d_2\) and isolating just that term.
The difference is eventually at most \(e^{-bR_i}\)
in modulus, by the two tail bounds. This gives the
individual orders required on the side filter.
Only the order-specific whole-flank threshold was
increased. The original threshold and delay work
for all rows on fixed collars and active parts.

\focus{(d) Root agreement and the two actions.}
The fully displaced root is the same total
function at \emph{all} inputs. In particular it
agrees on the interior filter, as required in
Definitions~\ref{a:jettrace} and~\ref{a:displaced}.
At the ordinary centre the central agreement holds
on a neighbourhood. Together with the estimates
just proved these are the conditions of
Lemma~\ref{a:certify}.

\end{proof}

\begin{corollary}[Partial trees]\label{t:partialtrees}
Fix one receiving layout and its backgrounds. Let
a tree start at a level below the fastest, have legal
supports and leaves holomorphic on one common
ordinary domain. Assume items 2 and 4 and the
transition bounds of item 3 of Lemma~\ref{t:total}
at its rows, with estimates in the full layout.
Then conclusions (a)--(c) of that lemma hold on
the partial tree. In particular it satisfies
Notation~\ref{a:calculusdata}(1) at stage zero
and base threshold \(A_0\).

If the tree is clean, with both central leaves
equal to a function \(g_{\rm low}\) on the ordinary
domain, and every central row converges to
\(g_{\rm low}\) as in items 3 and 4, it also
satisfies Notation~\ref{a:calculusdata}(2) there.
The hypotheses do not involve a function or an
action at the fastest level.
\end{corollary}
\begin{proof}
The proof of Lemma~\ref{t:total}(a) uses the lower
row formula and the full unshifted node vector
for the stationary comparison.
Part (b) differentiates that row on its own active
part, and (c) compares it only with its children.
None uses a row at a faster level. These arguments
give growth, the time defect, freezing, transitions
and the single-term orders on every row of the
partial tree. These are exactly the estimates of
Notation~\ref{a:calculusdata}(1) below the top.
The additional assertion is the central limit in
item 3 with the margin range of item 4.
\end{proof}

\begin{remark}[Checking the derivative in the cutoff size]\label{t:sizederiv}
In the sums below the only occurrence of
\(\tau_p\) in a term is in a factor
\(\psi(j e^{-\tau_p}/\vartheta)\).
A derivative of order \(k>0\) in this slot
applies the operator \((-u\partial_u)^k\)
to \(\psi(u)\) at \(u=j e^{-\tau_p}/\vartheta\).
It is bounded and vanishes outside
\([1/2,1]\). Thus a summable bound of order
\(e^{-a X_p}\) on the terms in that range,
on a complex ball of radius \(e^{-C H_i}\),
gives the second line of \eqref{t:mixedsize}
by Cauchy's inequality. A bound \(e^{C H_i}\)
for the full sum of norms gives the first line.

Finite sums and products preserve these two
inequalities. Indeed, for every \(\alpha_p>0\)
some factor in each differentiated product
receives at least one \(\tau_p\)-derivative.
The same argument works for a holomorphic
operation if its arguments remain in a compact
subset of its domain. For an integral on a
fixed compact contour with uniform estimates
use the same \(\tau\) at every point of the
contour. Bounds for the resulting mixed
derivatives follow by differentiation under
the integral. Lemma~\ref{a:exactcalc} gives
the corresponding rules for the trees.
\end{remark}

\subsection{Passages with one large clock}\label{t:one}
\source{Hilbert16/Transfer/Layer/Equation}
\source{Hilbert16/Transfer/Slow/Step}
\source{Hilbert16/Transfer/One/Extraction}

\begin{definition}[Endpoint and limit with one large clock]\label{t:onefunction}
Take a model of Definition~\ref{t:box}, \ref{t:damped}
or~\ref{t:two} and a selection with exactly one
divergent effective clock. Omit unused arguments.
Write \(T\) for the divergent clock and \(\mathbf b\)
for the tuple of the remaining physical arguments,
including the initial state. Fix the analytic representative
of the field from Remark~\ref{t:realvalue}.
Define \(E_x^{\mathbb C}(T,\mathbf b)\) by solving the
complex scalar equation of the model along the real
segment \(0\le t\le1\). Take the final state if
the solution exists along the segment and stays
in the open analytic domain of the field.
Give the function value zero elsewhere.
Write
\begin{equation}\label{t:oneglimit}
   \mathcal L(\mathbf b)=
       \lim_{\substack{T\to+\infty\\T\ {\rm real}}}
                           E_x^{\mathbb C}(T,\mathbf b)
\end{equation}
where the limit exists, and set it to zero elsewhere.
Here \(\mathbf b\) may be complex. The notation
\(\mathbf b(y,\xi)\) means the bounded slots in
\(x(z,y)+\xi\) of \eqref{t:shifted}. They depend
only on \(y,\xi\).
\end{definition}

\begin{proposition}[One large clock]\label{t:onecase}
Fix a box, a damped simple root or a two-clock annulus.
There is a choice of the restrictions in
Definition~\ref{t:boxes}, depending only on this model,
with the following property, preserved by every
further restriction. For any selection as in
Definition~\ref{t:selection} with exactly one
divergent effective clock, use the total function of
Definition~\ref{t:onefunction}. The limit \eqref{t:oneglimit}
exists and is holomorphic near the limiting tuple of
bounded physical arguments. Set
\(g_x(y,\xi)=\mathcal L(\mathbf b(y,\xi))\).
Then \eqref{t:realholo}--\eqref{t:realshift} hold and
\((\mathcal E_x,g_x)\) of \eqref{t:shifted}
is a joint action and a uniform action.
\end{proposition}

We prove this result on p.~\pageref{pr:t:onecase}.
There are two analytic problems. When \(L\) is large
we have layers entering from opposite ends. When
\(W\) alone is large we have one strongly damped
state. We first derive a common type of approximation
for these problems. We then construct a tree from
the approximation. The last step is to reduce the
given model to finitely many such problems. The ordinary
limit is a composition of the leading coefficients of
the short maps. A bounded clock may have any finite
limit. We must explain why its size affects the number
of short maps but leaves the real restrictions unchanged.

\subsubsection{An integral that explains the truncations}

Here is the effect of one left layer with a slowly varying
amplitude. Up to a small constant the change of state is
\[
               I_Q(f)=Q\int_0^1 e^{-Qt} f(t)\,dt .
\]
Integration by parts gives
$I_Q(f)=f(0)-e^{-Q}f(1)+Q^{-1}I_Q(f')$.
Repeating the calculation $n$ times gives the exact identity
\[
 I_Q(f)=\sum_{k=0}^{n-1}
  \frac{f^{(k)}(0)-e^{-Q}f^{(k)}(1)}{Q^k}
                     +Q^{-n} I_Q(f^{(n)}).
\]
Choose $f(t)=1/(2-t)$. The two coefficients in the numerator
are $k!/2^{k+1}$ and $k!$. Both inverse-power series diverge
at every finite nonzero $Q$. The integral itself is entire in
$Q$. How can the divergent series be useful?

For $\Re Q\ge0$ the last term is bounded in modulus by
$|Q|\,n! |Q|^{-n}\le |Q|(n/|Q|)^n$.
Choose $n=\lfloor a|Q|\rfloor$ with a fixed $0<a<1$.
The error is then $O(e^{-c|Q|})$ for some $c>0$.
On any approach with $\Re Q\to\infty$ and
$\Re Q/|Q|\to0$, this beats $e^{-d\Re Q}$ for every
fixed $d$. We can resolve the small contribution from the
\emph{opposite} endpoint, even though its coefficient
series diverges too.

Factorial coefficient bounds of this kind are called
Gevrey bounds of order one \cite{RamSib}. For
the bound \(n!|Q|^{-n}\) the ratio of successive
terms is \((n+1)/|Q|\). Its least term thus occurs
at \(n=|Q|+O(1)\). The estimate above shows that
even stopping at a small fixed fraction of this
index gives an exponentially small error. For the
relation between factorial estimates and exponentially
accurate truncations see \cite{RamSch}, and for an
application to differential equations see \cite{BerryHowls}.
We also need to differentiate the resulting functions.

The integer $n$ jumps as $|Q|$ changes. Replacing
the sharp truncation by a smooth cutoff removes
the jumps. The terms on which a derivative of the
cutoff is nonzero are exponentially small. This gives
the estimate on $\bar\partial$ that motivates freezing
the cutoff in Definition~\ref{a:frozen}. For the
classical method of almost-analytic extension see
\cite{Dynkin,MelinSjostrand}.
The nonlinear equations below require many more terms,
but the choice of where to stop has the same explanation.

Table~\ref{tab:oneclock} gives the notation for the
single-clock estimates below.

\begin{table}[!ht]
\begin{symbols}{}
\(Q,\zeta\) & The large complex argument and the entering state.\\
\(x_0,x_1\) & Independent layer variables in the analytic equation.\\
\(u=e^{-Q},\,v=Qe^{-Q}\) & Endpoint values used in the analytic profiles.\\
\(w=1/Q\) & Variable in the inverse-power expansion.\\
\(g_{b,\ell,k}\) & Coefficient at \(e^{-bQ}Q^{\ell-k}\). Here \(b\) is an integer, \(0\le\ell\le b\), and \(k\ge0\).\\
\(P,S,I\) & Projection onto resonances and the two bounded inverses of layer derivatives.\\
\(\vartheta_b,\psi\) & Rate and smooth function used to truncate at exponent \(b\rho\).\\
\(\rho,\mu_j,g\) & Leading coefficient, slower coefficients and ordinary offset of \(Q\).\\
\(U_r,R_r\) & Modulus and real part of the leading node of \(Q\), computed before shifting \(Q\).\\
\(z,\ z_r\) & In the scalar ODE, \(z\) is a state. In a clock read, \(z\) is the node vector and \(z_r\) its \(r\)th entry.\\
\(R,\ r_{\rm f},\ \omega\) & Radius of the state disc, full layer rate, and rate unit. The ordinary centre \(\omega_*\) in a substitution is independent of this unit.\\
\(\tau,\ \tau_r,\ \hat t\) & Relative tolerance, independent log-size set to \(\log U_r\) at the tested point, and time rescaled to a piece.\\
\(D,\ \Delta\) & \(D\) is a layer operator in Sections~\ref{t:layers} and~\ref{t:stable}. In the factorial bound it is a constant. \(\Delta\) is the loss of tube width per step or the length of a piece in normalized time.\\
\(x,\ b,\ \mathbf b\) & \(x(z,y)\) gives physical arguments. In the box reduction \(x\) is a scalar state and \(b\) the drift coefficient. The tuple \(\mathbf b\) collects bounded physical arguments.\\
\(n,\ \zeta_j\) & In the piece construction \(n\) counts pieces and \(\zeta_j\) is the \(j\)th limiting exit state. Earlier \(n\) is a truncation order or a coefficient index.\\
\end{symbols}
\caption{Expansion of a passage with one large clock.}
\label{tab:oneclock}
\end{table}

\subsubsection{Uniform approximation in a complex half-plane}

The estimates for a complex clock \(Q\) in this
subsection will be uniform as
\begin{equation}\label{t:qd}
 |Q|\longrightarrow\infty,\qquad
 \frac{\Re Q}{\log(2+|Q|)}\longrightarrow\infty .
\end{equation}
More precisely, each estimate holds whenever
\(|Q|\ge M\) and \(\Re Q\ge M\log(2+|Q|)\)
for some finite \(M\) chosen for that estimate. Ordinary parameters suppressed
in the formulas range over one fixed complex polydisc.
We may reduce it once to make the estimates uniform. We write
\(w=1/Q,\ u=e^{-Q},\ v=Qe^{-Q}\).
An estimate with an exponentially small error in \(|Q|\) is especially
useful near the edges of the half-plane. There it implies estimates of
\emph{arbitrary} exponential order in \(\Re Q\).

\begin{lemma}[Approximation by analytic profiles]\label{t:profiles}
Fix an ordinary polydisc \(\mathcal Y\) and a bidisc
\(\mathcal V\) centred at zero. Suppose there are constants
\(C,M>0\) independent of \(j\) such that for every
integer \(j\ge0\), \(F_j(y,u,v,w)\) is holomorphic of
modulus at most \(M\) on
\[
         \mathcal Y\times\mathcal V\times
                     \{\,|w|<1/(C(j+1))\,\}.
\]
At \(w=0\) suppose \(F_{j+1}-F_j\) vanishes to order
at least \(j+1\). For every sufficiently small fixed
\(a>0\) and \(j=\lfloor a|Q|\rfloor\), assume
\[
 F(Q,y)-F_j(y,e^{-Q},Qe^{-Q},1/Q)=O(e^{-c(a)|Q|})
\]
uniformly for \(y\in\mathcal Y\) in \eqref{t:qd},
with \(c(a)>0\). Then there are holomorphic coefficients
\(g_{b,\ell,k}\) on \(\mathcal Y\), \(0\le \ell\le b,\ k\ge0\),
such that for all integers \(K\ge0\) and all sufficiently
small fixed \(a>0\)
\begin{equation}\label{t:approx}
 F(Q,y)=
 \sum_{b=0}^{K} e^{-bQ}\sum_{\ell=0}^b Q^\ell
       \sum_{k=0}^{\lfloor a|Q|\rfloor}g_{b,\ell,k}(y)Q^{-k}
 + O_K\big((1+|Q|)^{K+1}e^{-(K+1)\Re Q}+e^{-c'|Q|}\big).
\end{equation}
Here \(c'>0\) may depend on \(a,K\), and
\(|g_{b,\ell,k}|\le C_b D^k k!\) with constants independent of the
parameters. The same conclusion holds without the slot \(v\),
taking \(g_{b,\ell,k}=0\) for \(\ell>0\).
\end{lemma}
\begin{proof}
Take the coefficient of \(u^{b-\ell}v^\ell w^k\) in \(F_k\). It is the
same in \(F_j\) for \(j\ge k\). Cauchy's bound on the disc of
radius \(1/(2C(k+1))\) gives \(C_b(2C(k+1))^k\), which has the
required factorial bound by \(k^k\le e^k k!\). Taylor truncation
in \(u,v\) to total degree \(K\) costs at most
\(O_K((|u|+|v|)^{K+1})\). In each retained term truncate the
\(w\)-series of \(F_j\) at \(j\). Its tail is bounded by a constant
times \((2C(j+1)/|Q|)^{j+1}\) when the base is below \(1/2\).
These estimates prove the formula, with coefficients independent of
the truncation rate \(a\).
\end{proof}

\subsubsection{Opposing layers and their resonances}\label{t:layers}

Both constructions below control a long iteration
by assigning a small loss of complex domain to each
derivative. This is a classical method for obtaining
exponentially small errors in analytic perturbation
problems \cite{Neishtadt,RamSch}. The two equations
and their estimates in Propositions~\ref{t:layerlaw}
and~\ref{t:stablelaw} follow the passage analysis in
\cite[\S7]{OpenAI} and its formal development
\cite{LeanH}. We derive both estimates here and
put them in the common form of
Lemma~\ref{t:profiles}. The resonant terms we
must retain differ in the two equations.

One left and one right layer suffice when all exponents
are integer multiples of a common rate. Write the
equation in their two independent values as
\begin{equation}\label{t:lf}
 z'=Q f(t,e^{-Qt},e^{-Q(1-t)},z),\qquad z(0)=\zeta .
\end{equation}
Write \(x_0,x_1\) for the two layer variables. Assume holomorphy on a
complex tube of width \(d_0\le1\) about \([0,1]\),
\[
 |x_0|<2,\quad |x_1|<2,\quad |x_0 x_1|<2,\qquad |z|<R.
\]
The analytic parameters in \(f,\zeta\) can include \(w,v\) in fixed
small discs, with \(|v|\le1\). Assume \(f(t,0,0,z)=0\). We may
require \(\sup |f|/R,\ \sup|f_z|,\ |\zeta|/R\) sufficiently small
by absolute constants. In applications \(x_0,x_1\) are raised to fixed
integer powers and multiplied by small physical amplitudes before
entering \(f\).

\source{Hilbert16/Transfer/Layer/Endpoint}
\source{Hilbert16/Transfer/Layer/Optimal}
\begin{proposition}[Two layers of one rate]\label{t:layerlaw}
Let \(f\) be bounded holomorphic on the time, layer,
state and parameter domains above, with \(f(t,0,0,z)=0\).
There is an absolute positive upper bound on
\(\sup |f|/R,\ \sup |f_z|\) and \(|\zeta|/R\)
that ensures the following. Under \eqref{t:qd} the
solution of \eqref{t:lf} exists over \([0,1]\) with
a strict state margin. Its endpoint is bounded and
jointly holomorphic locally, and satisfies
\eqref{t:approx} with the coefficient bounds of
Lemma~\ref{t:profiles}.
\end{proposition}
\begin{proof}
The obstruction to inverting the layer derivative
\(D=-x_0\partial_{x_0}+x_1\partial_{x_1}\) is that it kills every
power of \(x_0 x_1\). We will integrate this part in time,
invert \(D\) on the remainder, and iterate only the
small correction involving \(Q^{-1}\partial_t\).

\focus{Removing the terms killed by \(D\).} For a bounded holomorphic \(H\) use the
periodic orbit \((x_{0,\theta},x_{1,\theta})=(x_0 e^{-2\pi i\theta},
x_1 e^{2\pi i\theta})\) and define
\[
 PH=\int_0^1 H(x_{0,\theta},x_{1,\theta})\,d\theta,\qquad
 SH=2\pi i\int_0^1(\theta-\tfrac12)
                       H(x_{0,\theta},x_{1,\theta})\,d\theta .
\]
The operator norms on bounded functions are at most \(1,\pi/2\).
Integration by parts gives \(DS=1-P\), and \(PS=0\).
In the Taylor expansion at the origin \(P\) keeps just the powers
of \(x_0 x_1\), so \(PH(x_0,x_1)=PH(1,x_0 x_1)\) throughout the domain by analytic
continuation. If \(H(t,0,0)=0\), \(PH(1,\chi)/\chi\) is holomorphic
for \(|\chi|<2\) and has norm at most \(\|H\|\), by the maximum
principle. The division is the reason for requiring a bound on
the product in the phase domain.

\focus{Constructing the profiles.}
For a small forcing \(V\), solve the following fixed point
equation for \(Z\), writing
\(H(t,x_0,x_1)=f(t,x_0,x_1,Z(t,x_0,x_1))\).
\begin{align}\label{t:homol}
 Z(t,x_0,x_1)={}&\zeta+
 S(H-V)(t,x_0,x_1)-S(H-V)(0,1,x_0 x_1)\notag\\
 &+v\int_0^t \frac{PH(s,1,x_0 x_1)}{x_0 x_1}\,ds .
\end{align}
The suppressed parameters are held fixed. The segment of integration
stays in the convex tube and has length at most 2. In the closed ball
\(\|Z\|\le R/2\) of the space of bounded holomorphic functions, the
right side is Lipschitz in \(Z\) with constant
\((\pi+2)\sup|f_z|\). It maps the ball into itself when the given
smallness bounds and \(\|V\|/R\) are sufficiently small. Choose the
Lipschitz constant below \(1/2\). The fixed point is then holomorphic
in all slots and Lipschitz, with absolute constant \(C_1\), in \(V\).
These conclusions hold uniformly on smaller time tubes. Uniqueness
ensures agreement of the constructions on their overlaps.

Starting with \(Z_{-1}=0\), obtain \(Z_j\) from \eqref{t:homol} with
\(V=w\partial_t Z_{j-1}\). In constructing through stage \(j\), use
loss \(\Delta=d_0/(2(j+2))\) at each derivative. Cauchy's inequality
bounds the derivative by \(\|Z_{l-1}\|/\Delta\) on the next tube.
For \(|w|\le1/(C(j+1))\) with \(C\) sufficiently large this forcing
is allowed, and on the successively smaller tubes
\[
 \|Z_l-Z_{l-1}\|\le (R/2)(C_1 |w|/\Delta)^l
 \qquad(0\le l\le j).
\]
One further loss \(\Delta\) is available at the end. The profiles
at different depths agree to the indicated order in \(w\), since
the fixed point at a given stage is unique.

\focus{Comparing with the exact solution.}
On the physical path \(x_0 x_1=e^{-Q}\), write \(Z_j^*(t)=
Z_j(t,e^{-Qt},e^{-Q(1-t)})\). We have \(Z_j^*(0)=\zeta\).
Equation \eqref{t:homol} gives
\[
 DZ_j=(1-P)(H-w\partial_t Z_{j-1}),\qquad
 P\partial_t Z_j=v\,PH/(x_0 x_1).
\]
Consequently the differential equation for \(Z_j^*\) has defect
\((1-P)\partial_t(Z_j-Z_{j-1})\) evaluated on the path. Its uniform
norm is at most \((R/\Delta)(C_1|w|/\Delta)^j\).
For \(j=\lfloor a_0|Q|\rfloor\), with \(a_0>0\) sufficiently small,
this is \(O(e^{-c|Q|})\). In the state disc \(|z|\le3R/4\),
\[
 |f_z(t,x_0,x_1,z)|\le C_2(|x_0|+|x_1|),\qquad |x_0|,|x_1|\le1
\]
by Cauchy's bounds and the vanishing at \(x_0=x_1=0\).
Until a first exit the integrated Lipschitz constant of
\eqref{t:lf} is therefore at most \(2C_2|Q|/\Re Q\).
Gronwall's inequality increases the defect bound by only
\(\exp(o(|Q|))\). This both excludes first exit and proves the
exponential endpoint estimate. The strict state margin gives local
holomorphic dependence by continuation on a finite partition of
the time segment. Apply Lemma~\ref{t:profiles} to \(Z_j(1,u,1)\),
with \(v,w\) independent in the construction. The potentially
secular term \(Qe^{-Q}\) has been kept in \(v\).
\end{proof}

\subsubsection{One stable direction}\label{t:stable}
For background on Gevrey solutions of singularly
perturbed equations see \cite{Gevrey}. Here the
second one-rate equation is
\begin{equation}\label{t:sf}
 z'=-Qz+f(t,z),\qquad z(0)=\zeta ,
\end{equation}
where \(f\) is bounded and holomorphic on a fixed tube and state
disc, with possible holomorphic dependence on \(w=1/Q\).
By shrinking the state disc slightly we may bound \(f_z,f_{zz}\)
there. The input is taken sufficiently small depending on these
bounds and the disc.

\begin{proposition}[Strong damping]\label{t:stablelaw}
Let \(f\) in \eqref{t:sf} have the stated uniform
holomorphic bounds on a time tube and state disc.
For \(|\zeta|\) sufficiently small in terms of those
bounds and the disc, the conclusion of
Proposition~\ref{t:layerlaw} holds without the
variable \(v=Qe^{-Q}\).
\end{proposition}
\begin{proof}
Seek a profile \(\Phi(t,x_0)\) with \(x_0=e^{-Qt}\). The
equation it must solve is
\((x_0\partial_{x_0}-1)\Phi=w(\partial_t\Phi-f(t,\Phi))\).
Here the exceptional term is linear in \(x_0\).
We solve for that coefficient exactly before
iterating in \(w\).

On holomorphic functions of \(|x_0|<2\) put \(D=x_0\partial_{x_0}-1\).
On functions with zero linear coefficient it has a bounded inverse
with zero linear coefficient, given by
\[
 I\Phi(x_0)=-\Phi(0)+\int_0^1[\Phi(t x_0)-\Phi(0)]\,dt/t^2 .
\]
Boundedness follows from the double zero at \(x_0=0\) and the maximum
principle on the disc. The power series shows \(DI\Phi=\Phi\).
For a small function \(V(t,x_0)\) of zero linear coefficient define
\[
 \Phi_V=V+x_0(\zeta-V(0,1))
     \exp\!\left(\int_0^t f_z(s,V(s,0))\,ds\right).
\]
It has the required initial value at \(t=0,x_0=1\).
On a sufficiently small fixed ball of \(V\)'s it stays within half
the available state disc, and is Lipschitz in \(V\) uniformly on
every smaller tube. Indeed the integral has bounded length times
\(\sup|f_z|\) and its difference is bounded by length times
\(\sup|f_{zz}|\,\|\Delta V\|\). The coefficient of \(x_0\) in
\(\partial_t \Phi_V-f(t,\Phi_V)\) vanishes exactly.

Start with \(V_0=0\) and put
\(V_{j+1}=wI(\partial_t \Phi_{V_j}-f(t,\Phi_{V_j}))\).
On losing tube width \(\Delta\le1\) each step has bound and
Lipschitz constant at most \(C_3|w|/\Delta\), by the preceding
bounds and Cauchy's inequality. As in the preceding proof, choose
\(\Delta=d_0/(2(j+2))\) and work on \(|w|\le1/(C(j+1))\).
There all the iterates through \(j+1\) stay in the fixed ball
and \(\|V_{j+1}-V_j\|\le(C_3 |w|/\Delta)^{j+1}\), increasing
\(C_3\) if necessary. The defect of \(\Phi_{V_j}(t,e^{-Qt})\)
is \(Q D(V_{j+1}-V_j)\) on the path. The norm of \(D\) going
from the radius-2 disc to the unit disc is bounded.
As in the truncation at the start of Section~\ref{t:one},
take \(j=\lfloor a_0|Q|\rfloor\) with a fixed small \(a_0>0\).
Then \(C_3|w|/\Delta\le1/2\) and \(|w|\le1/(C(j+1))\)
for all sufficiently large \(|Q|\). The defect is
\(O(|Q|2^{-j})\), exponentially small in \(|Q|\).

The integral equation for the difference from the exact solution
uses \(e^{-Q(t-s)}\) on \(s\le t\), of modulus at most one.
Gronwall's factor is at most \(\exp(\sup |f_z|)\) until first exit
from the state disc. This proves existence and the exponential
error. The strict margin permits analytic continuation
in the inputs along finitely many time discs. Apply Lemma~\ref{t:profiles} to \(\Phi_{V_j}(1,u)\).
\end{proof}

\begin{remark}[The two auxiliary endpoint maps]\label{t:onevalue}
For either of the equations \eqref{t:lf}, \eqref{t:sf}
we use the same convention as in
Definition~\ref{t:onefunction}. Solve along \([0,1]\)
at the independent complex inputs and return the
final state, assigning zero if the evaluation fails.
At a successful input the solution arc is compact
and lies inside the open analytic domain.
Cover it by finitely many discs of analytic existence
and dependence. For nearby inputs the successive
solutions exist and agree on overlaps by uniqueness.
Thus the set of successful inputs is open and the
endpoint is holomorphic there. Propositions~\ref{t:layerlaw}
and~\ref{t:stablelaw} put all sufficiently large
clocks of \eqref{t:qd} in this set, uniformly on
smaller ordinary polydiscs.

In particular, take a divergent clock read \(Q\)
of \eqref{t:action} on the original real flag.
Suppose its ordinary offset is real on the real
slice. The ordered nodes and positive leading
coefficient give \(Q\to+\infty\).
Lemma~\ref{s:stable} and the product-filter argument
after \eqref{t:realshift} give the same limit on
the product of the free anchor filter and the
neighbourhood filter of the ordinary centre. The
limit also persists along the displaced or interleaved
anchors of Lemma~\ref{a:fromflag}. If the
other inputs stay in the smaller polydiscs above,
the auxiliary endpoint is holomorphic near each
such late input. For real equation data and real
inputs nearby, uniqueness along \([0,1]\) gives
the real endpoint. These are the analogues of
\eqref{t:realholo} and \eqref{t:realshift} for
the auxiliary equations.
\end{remark}

\subsubsection{From a factorial expansion to a tree}
\source{Hilbert16/Transfer/One/Model}
\source{Hilbert16/Flags/ModelFamily}
\source{Hilbert16/Transfer/Freeze/Cutoff}

On the border specified in Definition~\ref{t:border},
Lemma~\ref{a:exactgeo} and Proposition~\ref{a:nesting} give
\(R_i\to\infty,\ R_i=o(U_i)\), and
\(\log(2+U_i)=o(R_i)\). The last estimate holds even on
the whole zone. Thus a fixed power of \(U_i\) costs
\(\exp(o(R_i))\). The cost of a signed exponential in
slower nodes depends on the part of the border being
used. On every fixed collar it too is \(\exp(o(R_i))\).
On the whole flank we use
\(\sum_{j<i}R_j\le R_i/A_{\rm sd}\) at the reference
input, with relative \(o(1)\) slack at a perturbed input.
At any level at or above the leading index of
\(Q=\rho z_r+\sum_{j<r}\mu_j z_j+g(y)\), we have
\eqref{t:qd}, \(|Q|\sim\rho U_r\) and
\(\Re Q\ge\rho R_r/2\), by Lemma~\ref{t:enlarge}.
At levels \(i<r\) there need be no positive lower
bound on \(\Re Q\).

\begin{lemma}[Passing to an exact cutoff]\label{t:trim}
Let a row \(F_i\) have proposed exponents
\(\mathcal A\subset\mathbb R\), finite below each
cutoff, with prescribed child functions \(F_{i-1,a}\)
for \(a\in\mathcal A\) on the side considered.
At level zero read these children as ordinary
leaf functions. Fix \(d\in\mathbb R\).
Suppose there is a finite index set \(J\) of
terms \((a_j,B_j)\) such that on the border
of Definition~\ref{t:border}
\[
 F_i=\sum_{j\in J}e^{-a_j z_i}B_j+O(e^{-d'R_i}),
     \qquad d'>d .
\]
All phases and functions are evaluated at one
common input. For every \(a\le d\) require
\[
 \sum_{\{j\in J:\,a_j=a\}} B_j =
 \begin{cases}
    F_{i-1,a}, & a\in\mathcal A,\\
    0, & a\notin\mathcal A .
 \end{cases}
\]
An empty sum is zero. For \(a_j>d\) suppose
\(|B_j|\le\exp(C H_{i-1}+o(R_i))\), omitting
\(H_{i-1}\) at \(i=0\). Assume these estimates
for every fixed \(A_{\rm sd}\ge A_0\), with
the finite list and \(C\) chosen before the side
parameters and moving tests. The \(o(R_i)\) term
may depend on the test. Then the sum over
\(\mathcal A\cap(-\infty,d]\)
in \eqref{a:transition} has error \(O(e^{-dR_i})\)
on both domains of Notation~\ref{t:sidechoice}.
One increased threshold for the whole flank
suffices for any finite collection of requests.
\end{lemma}
\begin{proof}
When there are extra terms, let \(\mu>0\) be
the smallest of their gaps \(a-d\).
At \(i=0\) the cost is \(\exp(o(R_0))\) on
both domains. For \(i>0\), on a fixed collar
\(H_{i-1}=o(R_i)\).
On a whole flank use Lemma~\ref{a:exactgeo}
or Lemma~\ref{a:budget}, as appropriate.
Choose \(A_{\rm sd}>4C/\mu\) so that
\(C H_{i-1}\le\mu R_i/2\) eventually.
Each extra term is then \(O(e^{-dR_i})\).
On smooth sequence tests \(R_i\) in the phase is the real
part at the actual input. By Lemma~\ref{a:room}
it is \(1+o(1)\) times the reference value.
The unused half of the gap \(\mu\) absorbs this
relative error. Take the largest of the
finitely many required thresholds. With no
extra terms the desired estimate already holds.
\end{proof}

In the applications, a factor
\(\exp(\sum_{j<i}a_j z_j)\) with signed real coefficients
costs at most \(\exp(\sum_{j<i}|a_j|R_j)\).
Fixed additional powers of \(U_i\) and \(1+1/|h|\)
cost \(\exp(o(R_i))\) on the border, by
Lemmas~\ref{a:exactgeo}, \ref{a:exactprice}
and~\ref{a:price}. Thus for finitely many such terms
the constant multiplying \(H_{i-1}\) can be chosen
from the exponent vectors alone. This applies even
at an unused level when the only exponent is zero
and the cutoff is negative.

At levels below the leading index of \(Q\), an
inverse-power series may diverge and the analytic
endpoint itself may be unavailable. We use a
smooth truncation as the actual lower function. Fix a smooth function \(\psi\) on the
real line with \(0\le\psi\le1\), equal to one below \(1/2\) and
zero above 1. For a truncation size \(X>0\), let
\begin{equation}\label{t:gate}
 {\cal S}_X(W)=\sum_{k\ge0}\psi(k/(\vartheta X))W_k ,
 \qquad 0<\vartheta\le1 .
\end{equation}
The sum is locally finite. At a test point we may keep \(X\)
constant during differentiation. This gives a holomorphic function
called the frozen sum, with the same value at the point.

\begin{lemma}[Cutoff estimates]\label{t:gatelemma}
At level \(i\), suppose \(X/(1+R_i)\to\infty\) and the real
derivatives of each fixed order of \(X\) are bounded by
\(\exp(C(1+R_i))\). Suppose \(W_k\) are holomorphic in the
lower coordinates and parameters on the ball of radius \(e^{-R_i}\)
about the point, and there
\[
 |W_k|\le M_* (D/X)^k k!\qquad(k\le 2\vartheta X+1),
\]
where \(X\) on the right is the value at the centre. If \(D\vartheta<1/8\),
the sum is bounded by \(2M_*\) for large \(X\). The error on keeping
the terms \(k<m\), for fixed \(m\), is \(O_m(M_*X^{-m})\).
If \(M_*\le e^{C(1+R_i)}\), the jets to any fixed order of the live
sum have size \(\le e^{C'(1+R_i)}\) and those of the difference
from the frozen sum have size \(\le e^{-cX}\), for some \(c>0\).
Keeping \(\log X\) independent, the sum satisfies
the mixed derivative bounds \eqref{t:mixedsize}
for the size \(X\).
\end{lemma}
\begin{proof}
Consecutive majorants have ratio \(D(k+1)/X\le1/2\) throughout
the required range. This proves the first two assertions. Cauchy's
inequality in finitely many coordinates bounds the jets of \(W_k\)
by the same majorant times \(C_N e^{N R_i}\) through order \(N\).
Each positive derivative of the cutoff vanishes unless
\(\vartheta X/2\le k\le\vartheta X\). On that range its size is at most
\(C_N e^{C_N(1+R_i)}\) by the chain rule, since \(k/X\le1\).
In the difference of jets every summand has such a differentiated
cutoff. Derivatives of any positive order in
the independent variable \(\log X\) are bounded
on the same range and vanish elsewhere by
Remark~\ref{t:sizederiv}. The majorants sum
to at most \(C_N M_* e^{C_N(1+R_i)}2^{-\vartheta X/2}\).
This proves the claim.
\end{proof}

\begin{proposition}[From a one-rate estimate to a uniform action]\label{t:single}
Fix an ordinary centre \(y_*\) and an open polydisc
\(\mathcal Y\) about it. Let \(E(Q,y)\) be a fixed
total function. Suppose that for some \(M>0\) it
is bounded on the set
\[
  |Q|\ge M,\qquad \Re Q\ge M\log(2+|Q|),\qquad y\in\mathcal Y,
\]
and jointly holomorphic near every point of that set.
Assume \eqref{t:approx} with the factorial bounds of
Lemma~\ref{t:profiles}, uniformly on that polydisc, for
every \(K\) and every sufficiently small truncation
rate \(a>0\). Let \(Q\) be the complex read of a clock
as in \eqref{t:action}, with holomorphic ordinary
offset and with all its nonzero node coefficients
at dependent indices. Extend the offset outside its
domain by any fixed rule. Then \(E(Q,y)\) satisfies
Definition~\ref{a:jointaction} and is a uniform action
with ordinary limiting germ \(g_{0,0,0}(y)\). This holds
also with an independent increment of \(Q\) in its
offset and independent increments of the ordinary
inputs, as in \eqref{t:shifted}.
\end{proposition}
\begin{proof}
Fix any faithful rate map and arbitrary analytic
backgrounds on its target as in Section~\ref{t:complex}.
Absorb the displacements by \eqref{t:offset}, and use
\(y\) below to stand for the resulting ordinary inputs.
Write \(Q=\rho z_r+\sum_{j<r}\mu_j z_j+g\) and
\(c=c(r)\) in the target layout. Use the common
ordinary domain of the coefficient functions, keeping
room for all the independent shifts. Choose the
base threshold for \(Q\), \(A_r\) and the
finitely many relative monomials of
Lemma~\ref{t:lowerclock}, using tolerance \(\tau=1/4\).
Figure~\ref{t:onelevels} shows how the representation changes.

\focus{Actual function (U1).}
At and above \(r\) use the total function \(E\)
of the shifted read and shifted ordinary inputs.
By the projection identity in Section~\ref{t:complex}
this root formula agrees everywhere with the
displacement of the prescribed function. On the
whole zone of \(r\) Lemmas~\ref{t:enlarge}
and~\ref{t:uniformtimes} put its arguments
in \eqref{t:qd} with room.

\focus{The tree (U2).}
Above \(r\), use a single edge of exponent zero.
At \(r\) the exponents are \(b\rho\) for
\(b=0,1,\ldots\). Fix \(b\). At \(c\le i<r\)
the row after extracting the phases at the
higher indices is
\begin{equation}\label{t:onerow}
 e^{-b(g+\sum_{j\le i}\mu_j z_j)}
 \sum_{\ell=0}^b Q^\ell\,{\cal S}_{U_r}
           \big((g_{b,\ell,k}(y)Q^{-k})_{k\ge0}\big).
\end{equation}
Here \(Q\) uses \eqref{t:clockunit}, so it depends
only on the nodes through \(c\) and the ordinary
variables. Fix the parameter \(\vartheta_b\) of
\eqref{t:gate} small enough to use the factorial
bounds even with \(|Q|\ge\rho U_r/3\). For
example take \(3D\vartheta_b/\rho<1/8\), with
\(D\) from Lemma~\ref{t:profiles}. These choices
precede all moving tests and requested accuracies.

At \(c\) expand each term without the cutoff.
For a given \(\ell,k\) the factor \(Q^{\ell-k}\)
in the term equals
\[
  \rho^{\ell-k}e^{(\ell-k)(A_r\cdot z+h_r)}
                           (1+\Theta)^{\ell-k}.
\]
The last factor is holomorphic in the small
monomials of \eqref{t:clockunit}. The least possible
exponent at \(c\) is
\(b\mu_c+(k-\ell)A_{rc}\), tending to infinity
with \(k\). Consequently only finitely many
pairs \((\ell,k)\) and Taylor powers at \(c\)
contribute at or below any given exponent.
Collect their coefficients and use
Lemma~\ref{a:elementary} for the slower levels,
with Lemma~\ref{a:smoothclosure} on smooth sequence tests.
Extend all lower rows and leaves to the full input
space by Definition~\ref{t:extend}. This constructs
the tree before the choice of test or requested
cutoff. For \(b=0\), only \(\ell=0\) occurs
and the least exponent at \(c\) is \(k A_{rc}\ge0\).
Only \(k=0\) has exponent zero along the central
branch. Negative exponents can occur only after
a positive edge. Each use of \eqref{t:clockunit}
reproduces the clock on the dependent identities.
The Taylor coefficients of \((1+\Theta)^{\ell-k}\)
are holomorphic throughout the common ordinary
polydisc because \(\Theta=0\) when all its small
monomials vanish. This also covers negative powers.

\focus{Growth and jets (U3).}
For \(i\ge r\) a ball of radius \(e^{-R_i}\) in
the independent inputs changes the linear clock
by \(O(e^{-R_i})\). It still satisfies
\eqref{t:qd}, so the bounded holomorphic formula
and Cauchy's inequality give the claimed jets,
with zero defect. At \(c\le i<r\), on the same
ball, the exponent of each replaced node changes
by \(O(e^{-R_i})\). Lemma~\ref{t:lowerclock}
then gives \(|Q|\ge\rho U_r/3\) on the ball
with the centre modulus on the right. The
prefactors in \eqref{t:onerow} have size at most
\(e^{C_b(1+R_i)}\), since \(\log U_r=O(1+R_i)\).
Each fixed derivative of
\(U_r=\exp\Re(A_r\cdot z+h_r)\) in these lower
inputs is \(O(U_r)\). Lemmas~\ref{a:exactprice}
and~\ref{a:price} give \(U_r/H_i\to\infty\) at the actual
geometric input. In the frozen formula of
Definition~\ref{t:extend} only the weights use the
constant modulus of node \(r\) at the full base
vector. To obtain \eqref{t:mixedsize}, apply
Lemma~\ref{t:gatelemma} with \(\tau_r\)
an independent variable in the weights.
The prefactors are holomorphic, independent of
\(\tau_r\) and have the growth just estimated.
By Remark~\ref{t:sizederiv} their products with
the truncated sums therefore satisfy hypothesis~2 of
Lemma~\ref{t:total}. The defect is \(O(e^{-c_b U_r})\)
for a possibly smaller \(c_b>0\). Below \(c\) the
finite formulas are holomorphic and need no cutoff,
by Lemmas~\ref{a:elementary} and~\ref{a:smoothclosure}.

\focus{Transitions (U4).}
At \(r\), for given \(d\) take \(K\) with
\((K+1)\rho/2>\max(d,0)\). The first error
in \eqref{t:approx} then has strictly better
order than \(d\) by Lemma~\ref{t:enlarge}.
Choose its auxiliary truncation rate \(a\)
so small that \(\lfloor a|Q|\rfloor\) is
below \(\vartheta_b U_r/2\) for every \(b\le K\).
The geometric estimate of Lemma~\ref{t:gatelemma}
bounds the change to the fixed smooth sums
by \(O_K(e^{-c_K U_r})\). Since \(R_r=o(U_r)\)
on the border, this and the second error in
\eqref{t:approx} have every exponential order
in \(R_r\). For each of the finitely many
extra terms its power of \(Q\) costs
\(\exp(o(R_r))\), and the signed lower factor
costs at most \(\exp(C_b H_{r-1})\).
Lemma~\ref{t:trim} gives the two exact
cutoff estimates.

At \(c<i<r\), \eqref{t:onerow} factors exactly
into the phase at \(b\mu_i\) and the next row.
At a newly inserted index \(\mu_i=0\) and
Lemma~\ref{t:passlevel} applies to the truncated
sum. If \(b\mu_i\le d\), the transition has
zero remainder. If \(b\mu_i>d\), at the border
of \(i\) the child is on an active part of \(i-1\)
by Lemmas~\ref{a:budget} and~\ref{a:exactgeo}.
Its (U3) bound there is \(\exp(C_b H_{i-1})\).
The leading constant here can be fixed before
the tests, since the series is bounded and
the growing factors are fixed powers of \(Q\)
and signed exponentials through \(i-1\).
Use \eqref{t:clockunit} for those powers.
Lemma~\ref{t:trim} then discards the entire term.
Above \(r\) the bounded row itself meets any
negative cutoff.

At \(c\), keeping \(k<m\) in the smooth sum
costs \(O_m(U_r^{-m})\) before multiplication
by fixed prefactors. On the whole border,
Lemma~\ref{t:enlarge} at tolerance \(1/4\) gives
\(\log U_r\ge 3A_{rc}R_c/4-O(1)\ge A_{rc}R_c/2\)
eventually. Thus increasing \(m\)
gives any prescribed order, even after the
prefactors. In the finite sum that remains,
expand the monomials of last index \(c\) in
the units to sufficiently high Taylor degree.
Each such monomial is exponentially small in
\(R_c\) at the base threshold. Include all \(k,\ell\) and Taylor powers whose
exponent can be at most \(d\). They are finite
in number by the least-exponent bound following
\eqref{t:onerow}. Therefore the coefficients through
\(d\) are the prescribed child functions. The
extra terms have lower factors bounded by
\(\exp(C H_{c-1})\) for \(c>0\) and by a
constant for \(c=0\). Apply Lemma~\ref{t:trim}
at \(c\) and Lemmas~\ref{a:elementary}
and~\ref{a:smoothclosure} at levels below \(c\).

\focus{Concentration (U5).}
At and above \(r\), take \(K=0\) in
\eqref{t:approx} and use the geometric bound
for the inverse powers. At \(c\le i<r\), put
\(b=0\) in \eqref{t:onerow}. The prefactor
is one and the terms with \(k>0\) sum to
\(O(U_r^{-1})\). At \(c\) only \(k=0\) can
continue along the zero branch. Both central
leaves therefore equal \(g_{0,0,0}(y)\)
at the shifted ordinary inputs. Node shifts
and geometric backgrounds do not enter this
limit. For (Q), the only geometric comparisons
were for the finite list fixed at the start of
this proof. Lemma~\ref{t:uniformtimes} gives
stage zero on moving tests and \textup{(F)} and
\textup{(I)} on smooth sequence tests. Lemma~\ref{t:total}
gives the asserted action and joint bounds.
\end{proof}

\begin{localfigure}
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,font=\small,
   level/.style={draw=Stone!45,rounded corners=2pt,fill=Jade!8,
           minimum width=2.3cm,minimum height=6mm},
   rowinfo/.style={anchor=west,text width=9.6cm}]
 \node[level] (hi) at (0,4.8) {\(i>r\)};
 \node[rowinfo] at (1.45,4.8)
            {Keep the holomorphic endpoint \(E(Q,y)\). Pass at exponent zero.};
 \node[level,fill=Ochre!13] (lead) at (0,3.6) {\(i=r\)};
 \node[rowinfo] at (1.45,3.6)
            {Expand \(E(Q,y)\) in \(e^{-bQ}\).
             Extract \(e^{-b\rho z_r}\) and follow one child \(b\).};
 \node[level] (mid) at (0,2.4) {\(c<i<r\)};
 \node[rowinfo] at (1.45,2.4)
            {Reconstruct \(Q\) by \eqref{t:clockunit}.
             Keep the sum \eqref{t:onerow} and extract \(e^{-b\mu_i z_i}\).};
 \node[level,fill=Ochre!13] (last) at (0,1.2) {\(i=c(r)\)};
 \node[rowinfo] at (1.45,1.2)
            {Expand the powers \(Q^{\ell-k}\) in \eqref{t:onerow}.
             This is the last level where the cutoff size \(U_r\) can be computed.};
 \node[level] (lo) at (0,0) {\(i<c\)};
 \node[rowinfo] at (1.45,0)
            {Expand the remaining signed monomials and convergent series
             down to ordinary holomorphic leaves.};
 \foreach \first/\second in {hi/lead,lead/mid,mid/last,last/lo}
    \draw[->,thick,Stone] (\first.south) -- (\second.north);
\end{tikzpicture}
\caption{Descent through the levels for one large clock.
The representation changes at \(r\) and \(c=c(r)\).
An empty range of intermediate levels is skipped.
If \(c=0\), the children at \(c\) are already leaves.}
\label{t:onelevels}
\end{localfigure}

\begin{example}[The two levels of the integral \(I_Q\)]\label{t:integraltree}
Return to \(f(t)=1/(2-t)\) and take
\[
 Q=\rho z_1+g,\qquad z_1=e^{A z_0+h_1},
                     \qquad A,\rho>0 .
\]
Here \(g\) is the ordinary offset including shifts,
and \(h_1\) is a geometric background. The
integration-by-parts identity gives
\eqref{t:approx} with just two families of
coefficients, both at \(\ell=0\).
\[
       a_{0k}=k!/2^{k+1},\qquad a_{1k}=-k! .
\]
At level one the row is the actual integral
\(I_Q(f)\). Its exponents are zero and \(\rho\).
Writing them as \(b\rho\) for \(b=0,1\), their
children at level zero are
\[
       e^{-b g}\,{\cal S}_{|e^{Az_0+h_1}|}
            \left(\left(
                    \frac{a_{bk}}{(\rho e^{A z_0+h_1}+g)^k}
                  \right)_{k\ge0}\right).
\]
These functions have exponents \(nA\), \(n\ge0\).
To compute a leaf, expand
\[
       Q^{-k}=\rho^{-k} e^{-k A z_0-k h_1}
                   (1+(g/\rho)e^{-A z_0-h_1})^{-k}.
\]
At \(n=0\) the leaf is \(e^{-bg}a_{b0}\).
At \(n\ge1\) it is
\[
 \rho^{-n}e^{-bg-nh_1}
      \sum_{k=1}^n a_{bk}(-g)^{n-k}\binom{n-1}{k-1}.
\]
Indeed only \(k\le n\) matters and the cutoff for
each such \(k\) is eventually one. These leaves
are the same on both sides. At \((b,n)=(0,0)\)
we recover \(1/2=f(0)\). At \((1,0)\) the
value is \(-e^{-g}\). Together with the phase
\(e^{-\rho z_1}\) it gives \(-e^{-Q} f(1)\),
the contribution from the other end. The
divergent factorial series has produced smooth
intermediate functions and finite formulas for
every leaf.
\end{example}

\subsubsection{Reducing the models to the two equations}\label{t:singleapps}
\source{Hilbert16/Interior/LinkFront}
\source{Hilbert16/Interior/LinkWing}
\source{Hilbert16/Interior/LinkTwinShort}

\begin{proof}[Proof of Proposition~\ref{t:onecase}]
\leavevmode\phantomsection\label{pr:t:onecase}%
First obtain bounds for one piece of each equation.
In every reduction keep the state at the start of
the piece and its layer amplitudes independent.

\focus{Boxes.}
Only a long box has a divergent clock. For a long
unweighted box remove the drift by \(z=\phi_t(x)\),
where \(\phi_t\) is the flow of \(b f(p,0,z)\).
For small \(b\) the maps \(\phi_t,\phi_t^{-1}\) are
holomorphic on fixed state and time neighbourhoods,
and \(\partial_x\phi_t\) is bounded away from zero.
Indeed the maps are the time-\(bt\) and time-\((-bt)\)
flows of \(f(p,0,z)\) on a slightly larger state disc.
After substitution the equation is
\[
 x'=Lc\,\frac{\widetilde f(p,u,\phi_t(x))}
                       {\partial_x\phi_t(x)} .
\]
For a weighted long box the factor \(E_{e,\lambda L}\)
already vanishes when both formal layer variables are
zero. In either case take a rate unit \(\omega>0\)
with \(r_i/\omega\) and, when used, \(\lambda/\omega\)
positive integers. Set \(Q=\omega L\). Each layer
is a power of one of the two variables of
\eqref{t:lf}. On the phase domain of
Proposition~\ref{t:layerlaw} such a power is bounded
by \(2^{r_i/\omega}\) or \(2^{\lambda/\omega}\).
First choose the amplitudes small enough to keep
the arguments inside the analytic domain. Then
make \(c/\omega\) or \(B/\omega\) sufficiently small
to meet the forcing and derivative bounds of that
proposition. Proposition~\ref{t:single} applies.
In the unweighted case compose the answer with
\(\phi_1\) to recover the original state. The
resulting endpoint agrees with the total function
of Definition~\ref{t:onefunction} wherever the
solution arc is inside the analytic domain.
On the original product filter,
Remark~\ref{t:onevalue} and the strict margins
give \eqref{t:realholo}. Undoing the change of
variable along the whole real time segment
proves \eqref{t:realshift}.
The strict state and drift margins persist for ordinary
increments near the original limits. Apply
Lemmas~\ref{a:composeaction} and~\ref{a:smoothclosure}
to the change of state.
The shifted \(Q\) satisfies the limits \eqref{t:qd}
on the whole fastest zone, with the uniformity
of Lemma~\ref{t:uniformtimes}.
Proposition~\ref{t:layerlaw} keeps the solution
in the state disc throughout \([0,1]\). In the
unweighted box, applying \(\phi_t\) keeps the arc
in the original domain. In the weighted box the
state is unchanged. Thus uniqueness on \([0,1]\)
identifies the root with the prescribed endpoint
of Definition~\ref{t:onefunction} locally in all
the shifted inputs.

\focus{Uniform bounds on a short piece.}
For the other two models let \(0<\Delta\le1\) be
the fraction of the interval occupied by the piece.
The new time \(\hat t\) is given by
\(t=t_0+\Delta\hat t,\ 0\le\hat t\le1\).
Write \(L'=\Delta L,\ W'=\Delta W\).
A layer of either model, with full rate \(r_{\rm f}\), has
the exact factorization
\[
 a E_{e,r_{\rm f}}(t)=a' E_{e,\Delta r_{\rm f}}(\hat t),\qquad
 a'=a e^{-r_{\rm f} b_e},\qquad
 b_0=t_0,\quad b_1=1-t_0-\Delta .
\]
On real samples \(b_e\ge0\) and \(r_{\rm f}\ge0\), hence
\(|a'|\le|a|\). We prove estimates with the bounded
one of \(L',W'\) of modulus at most one, including
a complex neighbourhood of its limiting value.
All smallness bounds for this step will be
independent of \(\Delta\) and of the original
bounded clock.

\begin{enumerate}
\item If \(W'\) diverges while \(|L'|\le1\), the cone
excludes the annulus. In the damped root use
\eqref{t:sf} with \(Q=W'\) and
\(f_{\rm piece}(\hat t,z)=L'\widetilde f(p,u(\hat t),z)\).
On a fixed small complex time tube each
\(E_{e_i,r_iL'}\) is uniformly bounded. Taking the
amplitudes small and staying inside the state disc
bounds the forcing and its first two state derivatives
there. Proposition~\ref{t:stablelaw} applies.

\item If \(L'\) diverges while \(|W'|\le1\), remove
damping in the simple root by \(z=e^{-W'\hat t}x\).
For \(Q=\omega L'\) the new right side is
\[
       Q\,\omega^{-1}e^{W'\hat t}
             \widetilde f\big(p,u(\hat t),e^{-W'\hat t}x\big),
\]
where \(\omega>0\) makes each \(r_i/\omega\) an integer.
On the fixed time tube \(e^{\pm W'\hat t}\) are
uniformly bounded. Take a smaller state disc to
allow for this bound. The forcing divided by \(Q\)
and its state derivative tend uniformly to zero
with the amplitudes on the enlarged layer domain.
Use Proposition~\ref{t:layerlaw} and restore the
factor \(e^{-W'}\) at the end.

\item In the annulus only \(L'\) can diverge alone.
Taking \(W/L\to0\) in the rate inequalities gives
\(\alpha_j\ge m_j>0\). Factor a mixed layer of
the piece as
\[
                 E_{e_j,\alpha_j L'} E_{e_j,\beta_j W'} .
\]
Choose \(\omega>0\) with each \(\alpha_j/\omega\) a
positive integer. The first factor becomes a power
of a formal layer at \(Q=\omega L'\). The second
factor and all pure \(W'\) layers are bounded
holomorphic functions of time and bounded arguments
on the fixed tube. The normalized forcing vanishes
identically when the fast layers are zero. Thus a
fixed reduction of the amplitudes gives the same
smallness for the forcing and its state derivative
as in the second case.
\end{enumerate}

Each piece, with its incoming state independent,
now has (Q) and (U1)--(U5) by \eqref{t:approx} and
Proposition~\ref{t:single}. An ordinary change
of state or its inverse preserves these properties
by Corollary~\ref{a:elementaction} and
Lemmas~\ref{a:composeaction} and~\ref{a:smoothclosure}. Reduce
the original real boxes once, using
Proposition~\ref{t:domains} to keep the entire real
state arc strictly inside the common incoming
state bound just obtained. Up to this point all
restrictions used only the model.

\focus{From the pieces to the full endpoint.}
For the damped root or annulus, take the
selection and choose an integer \(n\)
such that \(\Delta=1/n\) times the limiting bounded
clock is less than \(1/2\). The bound by one
therefore persists on a fixed small complex
ordinary and shift neighbourhood. The \(n\) short
maps are those of Remark~\ref{t:onevalue}. Their
composition, with the inverse state changes, solves
the equation in Definition~\ref{t:onefunction} on
the whole segment whenever the solutions stay
inside their analytic domains.
All choices so far precede the rate map. The
amplitude factors \(e^{-r_{\rm f} b_e}\) give joint and
uniform actions by Corollary~\ref{a:elementaction}
and Lemma~\ref{a:smoothclosure}. A
divergent rate with \(b_e>0\) gives limit zero,
a bounded rate gives its ordinary exponential,
and \(b_e=0\) gives one. Take the base
threshold for the finite list of these rates
and the piece clocks with their offsets.

\focus{Agreement on the original real inputs.}
The endpoint of one piece is the
initial value of the next. On the original real
samples the states and amplitudes have the strict
margin just proved. By \eqref{t:approx} at \(K=0\),
the output at each piece converges if its ordinary
inputs converge. The resulting limiting inputs
of the next piece are therefore interior to its
analytic domain. Shrink the ordinary and shift
discs so that all these limits stay interior.
For real arguments near the original samples
in the product filter of \eqref{t:realshift},
the large clock still diverges. The explicit
exponentials give the same amplitude limits,
including when a bounded rate
approaches zero. The piece estimates then give
the strict margins by the same finite induction.
At each such input Remark~\ref{t:onevalue} gives
open neighbourhoods where the piece maps are
holomorphic. Their finite composition, with the
analytic changes of time, field and state, agrees
there with the full complex evaluation by uniqueness
on the segment. This proves \eqref{t:realholo}.
For real inputs in the same neighbourhoods the
composition gives the real endpoint, proving
\eqref{t:realshift}.

\focus{The limit (U5).}
First fix the bounded tuple \(\mathbf b\) near its
limiting real value and let \(T\) tend to \(+\infty\)
on the real axis. The piece amplitudes have the
limits computed above, locally uniformly in
the complex tuple \(\mathbf b\). The initial state
of the first piece is the given \(\zeta\).
For each piece let \(G_j\) be its coefficient
\(g_{0,0,0}\) in \eqref{t:approx}, evaluated at
the limiting amplitudes, with any change of state
undone at the end. The strict state bounds and
\eqref{t:approx} at \(K=0\) give successively
\[
  \zeta_0=\zeta,\qquad \zeta_j=G_j(\mathbf b,\zeta_{j-1})
         \quad(1\le j\le n),\qquad
              \mathcal L(\mathbf b)=\zeta_n .
\]
For the box use the same argument with \(n=1\).
This proves existence and holomorphy in
\eqref{t:oneglimit}. Each central row of the
composite converges to this function of the
shifted bounded slots by the same substitutions.

\focus{The displaced root (U1).}
Take an arbitrary target layout and backgrounds.
On the whole fastest zone of late tests, the
incoming states and amplitudes remain near their
limiting values by concentration. The bounds of
Propositions~\ref{t:layerlaw} and~\ref{t:stablelaw}
keep the state of each short equation inside
the analytic domain throughout the piece,
including after undoing the state change.
Consequently the composition gives the solution
along the full segment. Uniqueness identifies its
germ with the evaluation of Definition~\ref{t:onefunction}
at the independently shifted physical inputs.
This conclusion holds on both classes of tests.
There are two ways to extend the endpoint map
to a total function. Definition~\ref{t:onefunction}
uses the full equation wherever it has a solution
in the analytic domain on \([0,1]\). Alternatively,
fix \(n\) from the original selection and evaluate
the \(n\) short maps, giving the value zero if
a step fails. At late tested inputs the full
solution and all \(n\) steps exist on open
neighbourhoods and give the same analytic germ.
The two extensions can differ elsewhere. The
agreement uses uniqueness on the real time
segment and affine changes of its parameter.
It requires no contour deformation in complex time.

\focus{Substitution and jet estimates (U2)--(U4).}
Use Lemma~\ref{a:project} to put every piece on
the same layout. In Lemma~\ref{a:composeaction}
the limiting value \(b(y_*)\) of the inputs being
substituted is the centre \(\omega_*\) for the short map.
We proved that this point is inside its open
ordinary domain. Holomorphy of each short map on
a closed polydisc about \(\omega_*\), uniformly on the
whole fastest zone, allows the root to be the
total function of \eqref{t:shifted}.
Lemma~\ref{a:composeaction} gives the tree and
its estimates on moving tests.
Lemma~\ref{a:smoothclosure} gives the supplementary
joint jets and transitions for the same tree.
In the coefficient calculation one expands
each short map about the central incoming state
and amplitudes and collects products of
positive-order terms of the prescribed exponent.
The phases use the unshifted geometric nodes.

\focus{Common choices (Q) and further restrictions.}
The independent state and amplitude slots do
not determine any cutoff size. Thus the same
frozen comparison applies on the entire
substitution contour in Lemma~\ref{a:exactcalc}(4).
The stage-zero estimates of the pieces give a
stage-zero estimate for the composition.
There are only finitely many substitutions, so
we can take common smaller ordinary domains and
the largest base threshold before choosing
tests, cutoffs or jet orders. The size of the
bounded clock affects \(n\) and the complex
domains of this composition. The real data
bounds were fixed before \(n\), and persist
under every further restriction.
\end{proof}

\section{Passages with two diverging rates}\label{t:dual}
\source{Hilbert16/Interior/LinkDCases}
\source{Hilbert16/Interior/LinkTwinHigh}
\source{Hilbert16/Transfer/Clusters/Actual}

When both clocks of a passage diverge, there need be no
fixed separation between its exponential rates. Taylor
expansion of the scalar equation produces sums of rates,
and two different sums can coincide even when the original
rates are far apart. The endpoint is analytic at a
coincidence. We must preserve the cancellations that make
it analytic while separating the terms belonging to
different levels of a flag.

We prove the two remaining results for the damped simple
root and the two-clock annulus in Table~\ref{t:regimes}.
The real restrictions in both propositions can be chosen
simultaneously. The argument fixing their size ends just
after Proposition~\ref{t:extraction}. We begin with a
linear example, then define the limiting germ and
state the two propositions. For Theorem~A we need the
endpoint estimates on moving tests. The parallel
estimates here on smooth sequence tests are supplementary
(Lemma~\ref{a:certify}).

Iterated integrals and divided differences supply the
classical formulas used below \cite{Chen,deBoor}.
The organization of expansions by words also occurs in
\'{E}calle's mould calculus \cite{Ecalle}. The
distinction between the two regimes and the problem
of poles accumulating at zero appear in
\cite[\S8]{OpenAI}. The two constructions in
Propositions~\ref{t:comparison} and~\ref{t:separated}
follow the formal proof \cite{LeanH}. In both we use
its word expansion and its convolution estimate at
complex duration (Lemmas~\ref{t:actual} and~\ref{t:cone}).
For comparable clocks its grouping by principal rate
gives Lemma~\ref{t:cluster}. For separated clocks we
follow its estimates for the angles and the full
endpoint (Lemmas~\ref{t:angular} and~\ref{t:rootbounds})
and its counts of word positions and choice of a pair
in rapid damping (Lemmas~\ref{t:positions} and~\ref{t:goodpair}).
These lead to the bounds on residues and their sums
(Lemma~\ref{t:projection} and Proposition~\ref{t:extraction})
and the successive expansion of the resulting coefficients
(Lemmas~\ref{t:above}--\ref{t:below}).
Here we give a common deletion argument for the
residues and the error, and show in
Example~\ref{t:sharp} why a uniform factorial
bound cannot in general be improved.

Table~\ref{tab:clocklevels} gives the notation
for comparing the two clocks.

\begin{table}[!ht]
\begin{symbols}{}
\(L,W,\ c=W/L\) & Length, second clock and slope in elapsed time \(Lt\).\\
\(\Delta,\ u_0\) & For comparable clocks, \(W-c_0L\) and \(\Delta/L\).\\
\(F,S,\ u=S/F\) & For separated clocks, the larger clock, the smaller clock and their small ratio.\\
\(r,s,\ \rho,\sigma\) & Leading indices of \(F,S\) and their respective leading coefficients.\\
\(\omega,\ a_*\) & Common rate unit for separated clocks and principal-rate cutoff for comparable clocks.\\
\(J,\ t\) & Ratio argument with \(|JS-F|<1\) at the samples and its leading index.\\
\(c(j)\) & Last index in the logarithmic row of dependent node \(j\).\\
\(R_j,U_j,\gamma_j\) & Real part, modulus and \(\gamma_j=R_j/U_j\) of the node at the geometric input.\\
\(b_j=|h|w_j\) & Breadth at level \(j\), measured using the real logarithmic speed.\\
\(\lambda(u)=|\Im u|/|u|\) & Distance to the real axis as a fraction of \(|u|\).\\
\(z,\ t\) & In the equation on \([0,1]\), \(z\) is the state and \(t\) the time. In a clock read, \(z\) is the node vector and, for separated clocks, \(t\) the leading index of \(J\).\\
\(A_j,\ A_{\rm sd}\) & \(A_j\) is the exponent row of dependent node \(j\). The side parameter \(A_{\rm sd}\) has thresholds \(A_0,A_1\) in Notation~\ref{t:sidechoice}. See Table~\ref{tab:convkey} for \(A,A_w\).\\
\end{symbols}
\caption{The two clocks and their levels in the target layout.}
\label{tab:clocklevels}
\end{table}

\subsection{Cancellation at a coincidence of rates}

\begin{example}[A linear damped passage]\label{t:linear}
Take one layer in the damped equation and start at zero.
For an amplitude \(a\) the equation and its endpoint are
\[
 z'=-Wz+aL e^{-Lt},\qquad
 z(1)=aL\int_0^1 e^{-W(1-t)-Lt}\,dt
             =aL\,\frac{e^{-W}-e^{-L}}{L-W}\quad(L\ne W).
\]
Write \(W=L+\Delta\). The endpoint is
\(aL e^{-L}(1-e^{-\Delta})/\Delta\), with value \(aL e^{-L}\)
at \(\Delta=0\). At \(\Delta=e^{-2L}\) the magnitudes of the
two separate terms in the quotient for \(z(1)\) are about
\(|a|L e^L\). Even their orders of magnitude give no useful
bound on the endpoint. In the variables \(x=e^{-L}\) and
\(\alpha=1-W/L\), the same expression is \(ax\) times
\[
              \frac{x^{-\alpha}-1}{\alpha},
\]
with value \(-\log x\) for the quotient at \(\alpha=0\).
This is the \'{E}calle--Roussarie compensator.
For the saddle-passage setting see
\cite{Ecalle,Roussarie,Mourtada,IY}.
For the coefficients in asymptotic expansions
of Dulac maps and times see \cite{Compensator}.
\end{example}

At \(W/L\to1\) we will retain the integral that represents
the compensated quotient. At \(W/L\to0\) we can instead
use the convergent expression
\[
            z(1)=a(e^{-W}-e^{-L})\sum_{k=0}^{\infty}(W/L)^k .
\]
Here three quantities have to be developed in the correct
order, namely \(e^{-L}\), \(e^{-W}\) and the powers of
\(W/L\). We return to this example when we have constructed
the two expansions.

\subsection{Two limit germs and the estimates that give them}
Use elapsed time \(\tau=Lt\) and put \(c=W/L\).
Expand the analytic part of the scalar equation in its
layers and in the state. Each Taylor monomial gives one
term of
\begin{equation}\label{t:wordode}
 \frac{dz}{d\tau}=-D(c)z+
  \sum_{\ell} f_\ell(y)
    e^{-P_\ell(c)\tau-N_\ell(c)(L-\tau)}z^{d_\ell}.
\end{equation}
Here \(D(c)=c\) for the damped root and zero for the annulus.
In elapsed time the layer rates are \(r_j\) for the root,
and \(s_i c,\alpha_j+\beta_jc\) for the annulus.
In the term indexed by \(\ell\), sum the rates of the layers
based at the left end, with their Taylor multiplicities,
to get \(P_\ell\). The sum for the right end is \(N_\ell\).
Each monomial contains at least one layer of
rate \(r_j\) in the root or \(\alpha_j+\beta_jc\)
in the annulus, by the subtraction defining
\(\widetilde f\). If this list is empty the nonlinear
sum is empty. We use the closed real slope sets
\begin{equation}\label{t:slopes}
 \mathcal C_{\rm root}=[0,\infty),\qquad
 \mathcal C_{\rm ann}=
  \{c\ge0:\ \alpha_j+\beta_jc\ge m_j/2
                   \text{ for every }j\}.
\end{equation}
Every individual rate is nonnegative there. The
sum \(P_\ell+N_\ell\) has a strictly positive
lower bound independent of \(\ell\) and \(c\).
These sets give us room to vary the real inputs
even at a limiting slope on the boundary of the
original cone.

Use a small positive unit \(a_z\) for the state.
From now on the equation, the initial state
\(\zeta\) and the solution \(z\) are in scaled
units unless the original units are specified.
Let \(y\) denote the bounded physical arguments
after adding their independent increments, with
the state slot in scaled units. For any finite
\(B_*>0\) we choose \(a_z\) and a closed polydisc
\(\mathcal P_{\rm w}\) in \(y\), centred at the model
parameter centre with zero amplitudes and zero
initial state. The coefficients are holomorphic
near \(\mathcal P_{\rm w}\), and we require
\begin{equation}\label{t:reserve}
 |\zeta|\le1/2,\qquad
 \sum_\ell \sup_{y\in\mathcal P_{\rm w}}|f_\ell(y)|
             \exp(B_*(1+d_\ell+n_\ell))<1/4 ,
\end{equation}
where \(n_\ell\) counts the layer factors with multiplicity.

To obtain these bounds, first fix a smaller closed
parameter polydisc inside the domain of the field.
A coefficient of state degree \(d\) acquires the
factor \(a_z^{d-1}\). Choose \(a_z\) small enough
for convergence in the state with the weight
\(e^{B_*d}\). Then choose the amplitude radii
of \(\mathcal P_{\rm w}\) to absorb \(1/a_z\), the remaining
exponential weights and the number of multi-indices
at each degree. This is possible since \(n_\ell\ge1\).
Require the restricted real boxes to have closure
inside \(\mathcal P_{\rm w}^\circ\) and the scaled real
arc to have \(|z|<1\), by Proposition~\ref{t:domains}.
The choices of \(B_*\) in the two cases will use
only the rates and the fast-rate lower bounds.
Thus \(\mathcal P_{\rm w}\) can be fixed before an initial
flag or a limiting slope is given.

To expand the endpoint, work backwards from its final
value, the state monomial \(z^1\). Applying
\(f_\ell z^{d_\ell}\partial_z\) to \(z^m\)
gives \(m f_\ell z^{m-1+d_\ell}\), and damping at rate
\(D\) acts on \(z^m\) at rate \(mD\). For a list
\(w=(\ell_1,\ldots,\ell_n)\) in time order, called a
\emph{word}, set \(m_n=1\) and define
\(m_{k-1}=m_k-1+d_{\ell_k}\) in descending order.
Omit the word if \(m_k=0\) for any \(1\le k\le n\).
Its \emph{costs} \(C_k\) and coefficient \(A_w\) are
\[
 C_k=m_kD+\sum_{j>k}P_{\ell_j}+\sum_{j\le k}N_{\ell_j},
 \quad 0\le k\le n,\qquad
 A_w=\zeta^{m_0}\prod_{k=1}^n m_k f_{\ell_k}.
\]
Indeed, on the interval between operations \(k\) and
\(k+1\), a layer measured from the left counts this
interval if its operation is still to come. A layer
measured from the right counts it if its operation
has already occurred. Thus \(C_k\) is the net
decay rate on that interval. We also use the empty
word, with cost \(D\) and coefficient \(\zeta\).

\begin{definition}[Limit at a finite slope]\label{t:limits}
Take a finite limit \(c_*\ge0\) of admissible slopes.
For a word \(w\) with costs \(C_0,\ldots,C_n\) put
\[
 \ell_w(c_*)=
 \begin{cases}
   \displaystyle\prod_{j\ne k} C_j(c_*)^{-1},
       & \text{if some \(C_k\) is identically zero as a function of \(c\)},\\[3pt]
   0,  & \text{otherwise}.
 \end{cases}
\]
The germ in original state units is
\begin{equation}\label{t:zeroformula}
               \mathcal L_{c_*}(y)=a_z\sum_w A_w(y)\ell_w(c_*).
\end{equation}
\end{definition}

To see that the product is well defined, let \(b_*>0\)
be a lower bound for \(P_\ell(c_*)+N_\ell(c_*)\)
over all letters. In the definition of the costs,
\(C_j(c_*)+C_k(c_*)\) includes both layer sums of
every letter between the two positions. All other
summands are nonnegative. Thus if \(C_k\equiv0\),
then \(C_j(c_*)\ge b_*|j-k|\) for \(j\ne k\).
This proves uniqueness of \(k\) and gives
\[
        |\ell_w(c_*)|\le
       \frac{b_*^{-n}}{k!(n-k)!}\le\frac{(2/b_*)^n}{n!}.
\]
The factors \(m_k\) in \(A_w\) are at most
\(1+\sum_{\ell\in w}d_\ell\), counted with multiplicity.
Their product divided by \(n!\) is therefore at most
\(\exp(1+\sum_{\ell\in w}d_\ell)\). By
\eqref{t:reserve}, for sufficiently large \(B_*\)
the series defines a holomorphic germ on the common
domain of bounded physical arguments. The lower
bound \(b_*\) uses just the fast layers.

The condition \(C_k\equiv0\) matters when \(c_*=0\).
For instance \(C_k(c)=c\) vanishes at that limit,
but \(e^{-LC_k}=e^{-W}\) still tends to zero.
In Example~\ref{t:linear} with both clocks divergent
the limiting germ is zero for every \(c_*\).

The next two propositions follow the comparable and
separated cases of the formal supply theorem \cite{LeanH}.
Figure~\ref{t:twoproofs} shows where the proofs diverge.

\begin{proposition}[Comparable clocks]\label{t:comparison}
Fix a model of Definition~\ref{t:damped} or~\ref{t:two}.
There is a restricted domain as in
Proposition~\ref{t:domains} with the following property,
preserved by further restriction. Take any selection in
Definition~\ref{t:selection} for which \(L,W\) both
diverge and \(W/L\to c_0\in(0,\infty)\).
The total function \(E_x^{\mathbb C}\) of
Remark~\ref{t:wordvalue} satisfies
\eqref{t:realholo}--\eqref{t:realshift}.
The shifted function \(\mathcal E_x\) of \eqref{t:shifted}
satisfies Definition~\ref{a:jointaction}. It is a uniform
action with limit \(\mathcal L_{c_0}\) of
Definition~\ref{t:limits} evaluated at the bounded
physical arguments of \(x+\xi\).
\end{proposition}

\begin{proposition}[Separated clocks]\label{t:separated}
Fix a model of Definition~\ref{t:damped} or~\ref{t:two}.
There is a restricted domain as in
Proposition~\ref{t:domains} with the following property,
preserved by further restriction. Take any selection in
Definition~\ref{t:selection} for which \(L,W\) both
diverge and either \(W/L\to0\) or \(L/W\to0\).
The same choice of \(E_x^{\mathbb C}\) in
Remark~\ref{t:wordvalue} satisfies
\eqref{t:realholo}--\eqref{t:realshift}.
The shifted function \(\mathcal E_x\)
satisfies Definition~\ref{a:jointaction} and
is a uniform action. If \(W/L\to0\),
its limit is \(\mathcal L_0\) of
Definition~\ref{t:limits} evaluated at the bounded
physical arguments of \(x+\xi\).
If \(L/W\to0\), the model is a damped root and the limit
is zero.
\end{proposition}

For instance, the initial state in the sum for
\(\mathcal L_{c_*}\) is the initial state from the
selection plus its own increment, divided by \(a_z\).
Changing \(L,W\) by bounded offsets does not change
\(c_*\) or the limiting germ. The proofs of the two propositions
are on pages~\pageref{pr:t:comparison} and~\pageref{pr:t:separated}.
Their common starting point is an exact series of
convolution integrals. For comparable clocks we separate
groups of terms according to their rate at \(c_0\).
For separated clocks we also have to expand in the small
ratio. The \emph{reciprocal} of this ratio can grow either
faster or slower than the smaller clock.

\begin{figure}[!htp]
\centering
\begin{tikzpicture}[font=\small,>=Stealth,
 box/.style={draw=Stone,rounded corners=2pt,align=center,
             inner sep=4pt,text width=3.79cm},
 result/.style={box,fill=Sea!22,draw=Jade},
 clockArrow/.style={->,draw=Jade,thick}]
\node[box,text width=12.55cm] (start) at (0,0)
 {Convolution and deletion \eqref{t:delete}.\quad
  Uniform bound and exact word series
  (Lemmas~\ref{t:cone}, \ref{t:actual}).};
\node[box,minimum height=2.15cm] (group) at (-4.39,-2.2)
 {Group equal principal rates\\[2pt]
  Lemma~\ref{t:cluster}};
\node[box,minimum height=2.15cm] (angle) at (0,-2.2)
 {Control the slope angle and bound the endpoint\\[2pt]
  Lemmas~\ref{t:angular}, \ref{t:rootbounds}};
\node[box,minimum height=2.15cm] (count) at (4.39,-2.2)
 {Sum deletion bounds and count positions\\[2pt]
  Results~\ref{t:deletionbounds}--\ref{t:goodpair}};
\foreach \branch in {group,angle,count}
  \draw[clockArrow] (start.south -| \branch.north) -- (\branch.north);
\node[box,text width=8.18cm] (res) at (2.195,-4.45)
 {Bound each residue (Lemma~\ref{t:projection}) and
  expand the endpoint at the larger clock
  (Proposition~\ref{t:extraction}).};
\draw[clockArrow] (angle.south) -- (res.north -| angle.south);
\draw[clockArrow] (count.south) -- (res.north -| count.south);
\node[box,text width=8.18cm] (slope) at (2.195,-6.35)
 {Expand the coefficients above, at and below the
  ratio index \(t\) (Lemmas~\ref{t:above}--\ref{t:below}).};
\draw[clockArrow] (res.south) -- (slope.north);
\node[result] (comparable) at (-4.39,-8.1)
 {Comparable clocks\\Proposition~\ref{t:comparison}};
\node[result,text width=8.18cm] (separated) at (2.195,-8.1)
 {Separated clocks\\Proposition~\ref{t:separated}};
\draw[clockArrow] (group.south) -- (comparable.north);
\draw[clockArrow] (slope.south) -- (separated.north);
\end{tikzpicture}
\caption{The two proofs start from the same endpoint.
The arrows group the principal dependencies. The count
in Lemmas~\ref{t:positions} and~\ref{t:goodpair} is needed
only for rapid damping. Both final steps use
Lemma~\ref{t:total}.}\label{t:twoproofs}
\end{figure}

\subsection{A convergent series of convolution integrals}

The symbols for the convolution estimates are in
Table~\ref{tab:convkey}.
\begin{table}[!htp]
\begin{symbols}{}
\(\tau,D(c)\) & Elapsed time \(Lt\) and the damping rate in this time.\\
\(\ell,d_\ell,n_\ell\) & One Taylor term, its state degree and its total number of layer factors.\\
\(w,m_k,A_w,C_k\) & Ordered list of terms, intermediate state degree, word coefficient and decay rate on interval \(k\).\\
\(K(I;z)\) & Integral for a list \(I\) of costs and complex duration \(z\).\\
\(V,T,A\) & Pointwise size of a cost, time bound and spread constant of Lemma~\ref{t:cone}.\\
\(a_z,\ \mathcal P_{\rm w}\) & State unit and closed ordinary polydisc in \eqref{t:reserve}.\\
\(B_*,D_w,M_w\) & Exponential weight, degree bound and total size of a word.\\
\(\mathcal B(I)\) & A coefficient or error attached to a sublist \(I\) in the deletion rule \eqref{t:recursion}.\\
\(J_*\) & Bound independent of the word for the terminal and division factors in Corollary~\ref{t:deletionsum}.\\
\(C_{ij},\ K_i\) & A cost with label \((i,j)\) and an estimate constant for fixed first index \(i\). \(C_k\) denotes the cost at a word position.\\
\(j_a^{\rm L},\ j_a^{\rm R}\) & Left and right rate counts at position \(a\) in Lemma~\ref{t:positions}.\\
\(j_N,\ \mathcal R\) & Upper bound on the second index and rectangle of labels in \eqref{t:recterror}.\\
\end{symbols}
\caption{From a word to its convolution integral.
Both proofs in Figure~\ref{t:twoproofs} use this series.}
\label{tab:convkey}
\end{table}

The integration domain for operations in time order
is \(0\le\tau_1\le\cdots\le\tau_n\le L\), the simplex
used in iterated integrals \cite{Chen}. Use the fractions
\(\alpha_k\) of the duration spent in the successive
intervals. For a list of \(n+1\) complex
numbers and a complex duration \(z\) let
\[
 K(C_0,\ldots,C_n;z)=z^n\int_{\Delta_n}
       \exp\!\left(-z\sum_{k=0}^n \alpha_k C_k\right)\,d\alpha .
\]
Here \(\sum\alpha_k=1,\ \alpha_k\ge0\), with measure of mass \(1/n!\)
in the last \(n\) coordinates. For \(n=0\) take \(e^{-z C_0}\).
This is the convolution of exponentials over a segment of length
\(z\). By the Hermite--Genocchi formula it is
\((-1)^n\) times the divided difference of
\(v\mapsto e^{-zv}\) at the \(C_k\), including
repeated values \cite{deBoor}. Its integral shows
directly that it is entire in all the arguments,
symmetric in the costs and satisfies
\begin{equation}\label{t:delete}
 (b-a)K(a,b,I;z)=K(a,I;z)-K(b,I;z)
\end{equation}
by integrating on the segment in the two corresponding simplex
coordinates. At pairwise distinct costs partial fractions give
\(\sum_k e^{-z C_k}\prod_{l\ne k}(C_l-C_k)^{-1}\), by the same
recursion. At a multiple cost \(a\) the contribution is
\begin{equation}\label{t:principal}
 e^{-az}\sum_{m=0}^{\operatorname{mult}(a)-1}
 \frac{z^m}{m!}
 [p^{-m-1}]\prod_{k=0}^n(p+C_k-a)^{-1}.
\end{equation}
The bracket extracts a Laurent coefficient at
\(p=0\). The whole contribution is the residue
at \(-a\) of \(e^{pz}\prod_k(p+C_k)^{-1}\).
To pass to a collision, integrate on disjoint small
circles, one enclosing each group that coalesces.
The integrals converge on the circles and give the
residues \eqref{t:principal} at the limiting costs.

In Example~\ref{t:linear} only the one-letter word
contributes. It has \(m_0=0,\ m_1=1,\ C_0=1,\ C_1=c\).
In original units its value is \(aK(1,c;L)\).
The integral defining \(K\) stays regular as \(c\to1\).
The two terms given by partial fractions have denominators
\(c-1\) and \(1-c\). Nonlinear equations require a
bound that works even for a long list of almost equal costs.

The following estimate from the formal convolution
argument \cite{LeanH} avoids separating every pair.
It suffices for each long sublist to
contain one cost of large size. We address the
poles of the separated terms in
Section~\ref{t:angles}.

\begin{lemma}[Uniform convolution bound]\label{t:cone}
Fix a finite list of costs and one duration \(z\).
Suppose each cost is assigned a number \(V(C)\ge0\) with
\[
 |V(C)-V(C')|\le |C-C'|,\qquad
 \Re(zC)\ge T V(C),\qquad
 |z|\le M e^{T A/4},
\]
where \(T\ge0,\ A>0,\ M=\max(1,4/A)\). Suppose every sublist of
length \(k+1\) contains a cost with \(V(C)\ge Ak\).
These are pointwise conditions. No dependence of \(V,T\)
on nearby costs or durations is prescribed. Then for any
such sublist \(I\) with \(\Re(zC)\ge d\) throughout,
\[
 |K(I;z)|\le e^{-d/2}M^k/k!
 \qquad(d\ge0).
\]
\end{lemma}
\begin{proof}
For \(k=0\) the claim follows from \(\Re(zC)\ge d\).
For \(k\ge1\), if all \(V(C)\ge Ak/2\), use the simplex bound and
\(\Re(zC)\ge d/2+TAk/4\). Otherwise two costs are separated
by at least \(Ak/2\). Equation~\eqref{t:delete} and induction
give two bounds of order \(k-1\) divided by \(Ak/2\).
Their sum has the required bound since \(4/A\le M\).
\end{proof}

Here is one way to check the sublist hypothesis.
A cost is a sum of individual layer rates and the
damping rate \(D\), each counted with a nonnegative
integer multiplicity. Call these affine functions of
\(c\) the \emph{rate generators}. Assign each such
function a nonnegative number. For an entry \(C\),
let \(v(C)\) be the sum of the assigned numbers
with the same multiplicities. Suppose
\(v(P_\ell+N_\ell)\ge 2A\) and \(V(C)\ge v(C)\)
for every entry. If \(a,b\) are the first and
last positions of a sublist of length \(k+1\) in the original word,
\[
     v(C_a)+v(C_b)\ge
     \sum_{\nu=a+1}^b v(P_{\ell_\nu}+N_{\ell_\nu})
                  \ge 2A(b-a)\ge2Ak .
\]
This works after arbitrary deletions and even when two entries
coincide as complex numbers. We call this the spread bound.

For the endpoint identity we follow the formal
word expansion \cite{LeanH}. To prove
\eqref{t:realholo} directly we add a local
convergence argument. For each real length and
admissible real slope, a small part of the exponential
weight in \eqref{t:reserve} dominates the extra growth
of the words on a complex neighbourhood of that pair. This
argument is separate from the uniform bound
in the regions where the clocks grow.

\begin{lemma}[Word series for the actual endpoint]\label{t:actual}
For \eqref{t:wordode}, let \(\mathcal C\) be the
corresponding closed slope set in \eqref{t:slopes}.
Choose \(A>0\) with \(P_\ell(c)+N_\ell(c)\ge2A\)
for all letters and all \(c\in\mathcal C\).
Assume \eqref{t:reserve} with
\(B_*>2+\log\max(1,4/A)\).
For \(L\ge0\) real, \(c\in\mathcal C\) and \(y\in\mathcal P_{\rm w}\),
the endpoint in scaled state units equals
\begin{equation}\label{t:wordsum}
 \sum_w A_w K(C_0(c),\ldots,C_n(c);L).
\end{equation}
The series converges normally in a complex neighbourhood
of each \((L,c,y)\) with \(L\ge0,\ c\in\mathcal C\)
and \(y\in\mathcal P_{\rm w}^\circ\), including \(L=0\)
and slopes on the boundary of \(\mathcal C\).

Let \(\mathcal O\subset\mathbb C^2\) be open in \((L,c)\).
Suppose at every point of \(\mathcal O\) the hypotheses
of Lemma~\ref{t:cone} hold for each word with \(z=L\)
and the same \(A\). The real number \(T\) and the
assignment \(V\) may depend on the word and the point.
Then the sum is bounded and jointly holomorphic
in \((L,c,y)\) on \(\mathcal O\times\mathcal P_{\rm w}^\circ\).
On each real slice \(L\ge0,\ c\in\mathcal C\) of this
open set the sum agrees with the same endpoint.
For \(L\ne0\) the map \((L,W,y)\mapsto (L,W/L,y)\)
is holomorphic. Evaluating the sum at \((L,W/L,y)\)
therefore gives a holomorphic function near each
point mapped into either complex domain described above.
\end{lemma}
\begin{proof}
Use \(m_k\le 1+\sum d_{\ell_j}=:D_w\) and
\(D_w^n/n!\le e^{D_w}\). Put
\(M_w=n+D_w+\sum n_{\ell_j}\) and \(M=\max(1,4/A)\).
Even with an extra factor \(e^{M_w}\) the majorants sum at
each length \(n\) to at most
\[
  \sum_{|w|=n} e^{M_w} M^n e^{D_w}\prod_{\ell\in w}\|f_\ell\|
       \le e^2\left(\sum_\ell
          e^{B_*(1+d_\ell+n_\ell)}\|f_\ell\|\right)^n
       \le e^2\,4^{-n}.
\]
Here \(\|f_\ell\|\) is the supremum in \eqref{t:reserve}.
This proves boundedness and normal convergence on
\(\mathcal O\times\mathcal P_{\rm w}^\circ\).

\focus{Neighbourhood of a real pair.}
Fix \(L_0\ge0\) and \(c_0\in\mathcal C\). The cost
\(C_k\) is the sum of at most \(M_w\) generators
counted with multiplicity. By continuity of the
finitely many generators there is a neighbourhood of
\((L_0,c_0)\) where
\[
   |L C_k(c)-L_0 C_k(c_0)|\le M_w/4
\]
for every word and position. If \(L_0>0\), also
take \(|L|\le e^{1/4}L_0\). In the simplex integral
the real integrand at \((L_0,c_0)\) is positive.
The modulus of the perturbed kernel is therefore
at most \(e^{(n+M_w)/4}\) times the real kernel.
The latter is at most \(M^n/n!\) by
Lemma~\ref{t:cone} with \(T=L_0,\ V(C)=C,\ d=0\)
and the spread bound. If \(L_0=0\), take \(|L|\le1\).
Direct integration then bounds the perturbed kernel
by \(e^{M_w/4}/n!\). In either case the spare
factor \(e^{M_w}\) in the preceding majorant gives
normal convergence.

\focus{The value of the sum.}
For \(c\in\mathcal C\) at least one
of \(P_\ell,N_\ell\) is at least \(A\), so the layer
exponential of each term has integral at most
\(1/A\) over the elapsed interval \([0,L]\).
Damping is nonnegative. Up to first exit from
\(|z|<1\), variation of constants thus gives
\[
             |z|\le|\zeta|+A^{-1}\sum_\ell\|f_\ell\|<1
\]
by the choice of \(B_*\). The solution exists on the
whole real time interval, also for complex \(y\in\mathcal P_{\rm w}\)
and slopes in the relaxed set \(\mathcal C\).

To verify the value, introduce the candidate
for the map from time \(\tau\) to the final time \(L\).
Keep \(c\in\mathcal C\) and \(y\in\mathcal P_{\rm w}\) fixed.
In \eqref{t:wordsum} replace the duration \(L\) by \(L-\tau\)
and the factor \(\zeta^{m_0}\) in \(A_w\) by \(x^{m_0}\).
Multiply each word by \(e^{-\tau\sum P_{\ell_j}}\).
The candidate's value at \(\tau=L\)
is \(x\). Differentiation in \(\tau\) uses the convolution identity
\(\partial_z K(C_0,I;z)=K(I;z)-C_0 K(C_0,I;z)\), with the
first term zero for \(I=\varnothing\). The surviving term
\(m_0 D\) cancels the derivative along \(-Dx\). Multiplication
of the \(x\)-derivative of a word by the term of
\eqref{t:wordode} for \(\ell\) cancels the negative shorter
convolution from the word \((\ell,w)\). Indeed all the old costs
have acquired \(N_\ell\), and the new first cost uses the new
state degree and \(P_\ell\). Thus the derivative along
the solution vanishes after summation.

To justify the differentiations for \(|x|\le1\), put
\(z=L-\tau\). In Lemma~\ref{t:cone} take \(T=z\),
\(V(C)=C\) and \(d=0\). All rates are nonnegative on
\(\mathcal C\), and \(z\le (4/A)e^{zA/4}\).
The spread bound applies to every sublist, including
\(I=(C_1,\ldots,C_n)\) in the derivative formula.
For \(n\ge1\) it gives
\[
 |K(I;z)|\le \frac{M^{n-1}}{(n-1)!}
              =\frac{n}{M}\,\frac{M^n}{n!}.
\]
The other extra factors from differentiation are bounded,
for fixed \(c\), by a polynomial in \(M_w\), since the rates
are sums of individual generators with multiplicities and
\(m_k\le D_w\). The spare factor \(e^{M_w}\) in the majorant
therefore gives uniform absolute convergence of the
differentiated series, including the shorter convolutions.
The candidate is constant along the solution. At \(\tau=L\)
it returns the final state, and at \(\tau=0\) it is
\eqref{t:wordsum}.
\end{proof}

\source{Hilbert16/Transfer/Clusters/Transport}
\source{Hilbert16/Transfer/Clusters/Family}
\begin{remark}[One function of the two clocks]\label{t:wordvalue}
For both propositions take \(E_x^{\mathbb C}\) to be
\(a_z\) times \eqref{t:wordsum} at \(c=W/L\),
using the physical inputs, including \(\zeta\) in the
rescaled unit. Use the sum wherever \(L\ne0\),
the word coefficients are defined and the series
converges absolutely. Give the function value zero
elsewhere. Each convolution uses the entire simplex
integral, including when its costs coincide. This is
one total function, defined before moving the nodes
or choosing backgrounds. The tests below take values
in open sets of normal convergence. There is no
choice of lateral value or pole separation in this
function. Even in the rapid damping calculation,
which uses \(u=L/W\), the cost list in the sum is
evaluated at the slope \(c=W/L\).
\end{remark}

\subsection{Comparable clocks}\label{t:comparableclocks}
\source{Hilbert16/Transfer/Clusters/Extract}
\source{Hilbert16/Transfer/Comparable/Build}

If \(W/L\to c_0\in(0,\infty)\) the two linear
reads have the same leading index \(r\). Write
\[
              \Delta=W-c_0L,\qquad u_0=\Delta/L .
\]
The leading node cancels in \(\Delta\), even at the
independently shifted inputs \eqref{t:offset}.
Thus \(\Delta\) is ordinary or one of \(\Delta,-\Delta\)
is a slower clock. Each cost is an affine function
\(a+b u_0\), where \(a\) is its value at \(c_0\).
We call \(a\) its \emph{principal rate}. We will group
entries with equal principal rate even if their rates
at the current slope are slightly different. This
grouping and the estimates in the next lemma follow
the comparable-clock construction in \cite{LeanH}.

\begin{lemma}[Expansion in groups of equal principal rate]\label{t:cluster}
Take a selection with comparable clocks as in
Proposition~\ref{t:comparison}. Assume \eqref{t:reserve}
with \(B_*\) sufficiently large in terms of the lower
bounds on the fast rates. Use any target of a
faithful rate map, analytic backgrounds and
offsets as in Section~\ref{t:complex}.
There is a base threshold \(A_0\) with the following
property for both classes of tests in Lemma~\ref{t:uniformtimes}.
Fix \(A_{\rm sd}\ge A_0\) and compact subsets of the
ordinary and shift polydiscs on which the shifted bounded
inputs \(y\) belong to \(\mathcal P_{\rm w}^\circ\). Eventually,
at every point of the whole zone of level \(l\ge r\),
the series \eqref{t:wordsum} is jointly holomorphic on
the ball of radius \(e^{-R_l}\) about that point in all
independent node, ordinary and shift variables. Its
bound is uniform over these points and balls.

For every \(a_*>0\) there is a radius \(\delta_{a_*}>0\).
Eventually \(|u_0|<\delta_{a_*}\) throughout those
zones and the series there is a finite sum of terms
\begin{equation}\label{t:comp}
 G(u_0,y)\,e^{-aL} L^m K(b_0\Delta,\ldots,b_m\Delta;1),
 \qquad 0\le a\le a_* ,
\end{equation}
up to \(O_{a_*}(e^{-a_*\Re L/4})\). The coefficients
for a given \(a\) are unchanged on increasing \(a_*\).
Each \(G\) is holomorphic on
\(\{|u_0|<\delta_{a_*}\}\times\mathcal P_{\rm w}^\circ\).
Increasing \(a_*\) may decrease \(\delta_{a_*}\) and
postpone the estimate. It leaves \(A_0\) and
\(\mathcal P_{\rm w}\) unchanged.
\end{lemma}
\begin{proof}
Every nonzero rate generator has \(a>0\). For the mixed
rates of an annulus this follows by taking the closed
inequalities \(\alpha_j+\beta_j c_0\ge m_j\) at the
limiting slope. Since the generators are finite in
number, only finitely many pairs \((a,b)\) occur below
any bound on \(a\), and
\[
               |b|\le C_* a
\]
for every pair, with \(C_*\) possibly depending on
\(c_0\). Also, every letter contributes a fast layer
whose principal rate has a positive lower bound
independent of \(c_0\). Fix \(A>0\) so that the
sum of principal rates of the layers of each letter
is at least \(4A\). The spread bound then gives a
principal rate at least \(2Ak\) on every sublist
of length \(k+1\).

\focus{A bound for every word.}
Include \(L\) and the slower clock, if any, in
Lemma~\ref{t:enlarge}. Choose \(A_0\) large enough
that \(C_*|\Re\Delta|\le\Re L/3\) on the whole
zone of \(r\). The modulus comparison gives \(u_0=o(1)\).
For every cost \(C=a+b u_0\) we therefore have
\[
           a/2\le |C|\le2a,\qquad
           \Re(LC)=a\Re L+b\Re\Delta\ge a\Re L/2 .
\]
We have left room in these bounds for small variations
of the independent arguments. Take \(V(C)=|C|\) and
\(T=\Re L/4\) in Lemma~\ref{t:cone}. The spread
constant for this choice is \(A\), since \(|C|\ge a/2\).
The duration bound follows from \(\log(2+|L|)=o(\Re L)\).
Lemma~\ref{t:actual} gives the claimed bounded
holomorphic sum.

\focus{Which costs to separate.}
Starting with the list of a word, apply the following
rule recursively.
\begin{enumerate}
\item If the least principal rate exceeds \(a_*\), put
the remaining convolution in the error.
\item If all principal rates agree and equal \(a\le a_*\),
take \(e^{-aL}\) out of the simplex integral. A list of
length \(m+1\) gives exactly the other two factors
\(L^m K(b_0\Delta,\ldots,b_m\Delta;1)\).
\item Otherwise use \eqref{t:delete} at entries with
least and greatest principal rate, always resolving
ties by the same ordering of positions.
\end{enumerate}
By spread, a list in the second case has length
at most \(1+a/(2A)\). There are only finitely many
such lists for \(a\le a_*\). Their coefficients \(G\)
are sums of the signed factors collected in the
deletions, multiplied by the word coefficients \(A_w\).

\focus{Convergence after the deletions.}
If \(\min a\le a_*\) and \(\max a\ge 2a_*+1\), the
denominator in the third step has modulus at least
\(\max a/4\) for sufficiently small \(|u_0|\). This
follows from the bound by \(C_*a\) on the slopes.
For \(\max a<2a_*+1\) there are only finitely many
pairs with different principal rates. Their differences
stay bounded away from zero on a possibly smaller
\(u_0\)-disc. On a list of length \(k+1\),
\(\max a\ge2Ak\), so in the large-rate case the
reciprocal has modulus at most \(2/(Ak)\). Along any branch
from length \(n+1\) to \(m+1\) the product of
reciprocal denominators is therefore at most
\[
                   C_{a_*}\,(2/A)^{n-m}m!/n! .
\]
Only a bounded number of final steps can use the
finite-pair estimate. There are at most \(2^n\)
branches. For a remainder use Lemma~\ref{t:cone}
with \(d=a_*\Re L/2\). Its \(1/m!\) cancels the
remaining factorial. For a list of equal principal
rates use the coefficient bound alone, since \(m\)
is bounded in terms of \(a_*\). In both cases the
sum over words converges by \eqref{t:reserve} with
a finite \(B_*\) depending only on \(A\). This proves
the error estimate. The losses from small differences
at bounded principal rate are in the prefactor
\(C_{a_*}\).

All the denominators depend on \(u_0\) alone. Normal
convergence on the product with the common ordinary
domain proves the asserted holomorphy. Finally, deletions
can only increase the least principal rate of a list.
No part of the remainder can contribute to a group
with \(a\le a_*\) at a later cutoff.
\end{proof}

For Example~\ref{t:linear} at \(c_0=1\), the two
principal rates both equal one. We make no deletion.
The term \(aL e^{-L}K(0,\Delta;1)\) in original state
units uses the entire function \(K(0,d;1)=(1-e^{-d})/d\).
If \(\Delta\) stays bounded we retain this entire
function. If \(|\Delta|\) diverges, the two terms
\(1/\Delta,-e^{-\Delta}/\Delta\) can be developed
at slower levels. In particular \(e^{-\Delta}\)
can grow if \(\Delta\) is a negative slower clock.
It occurs only after the positive principal rate
has been taken out at \(r\).

\source{Hilbert16/Interior/LinkUniformComparable}
\begin{proof}[Proof of Proposition~\ref{t:comparison}]
\leavevmode\phantomsection\label{pr:t:comparison}%
Choose the real boxes for \eqref{t:reserve} and the
real state bound. Fix the selection and the total
function \(E_x^{\mathbb C}\) of Remark~\ref{t:wordvalue}. Take any
faithful rate map and target backgrounds as in
Section~\ref{t:complex}. Use the new indices and the
offsets \eqref{t:offset}, including shifts of the ordinary
arguments. The two leading coefficients, their ratio
\(c_0\), and the cancellation in \(\Delta\) are unchanged.
Take common polydiscs with strict margins in the
ordinary domain of the word coefficients. In addition
to the clocks, include in the base choice of \(A_0\)
the fixed dependent rows and relative monomials for
\(L\) and the slower clock in Lemma~\ref{t:lowerclock}.
We check Definition~\ref{a:jointaction}.
For Lemma~\ref{t:total}, the endpoint, tree and
central leaves in (U1), (U2) and (U5) give
hypothesis~1. The row formulas in (U2) and
jet estimates in (U3) give hypothesis~2.
The errors and limits in (U4) and (U5) give
hypothesis~3, and (Q) verifies hypothesis~4.

\focus{Actual endpoint (U1).}
At and above \(r\) evaluate \(E_x^{\mathbb C}\) on
the projected, shifted physical slots. On the
original nearby real slices, both clocks diverge and
their ratio tends to \(c_0\) by their linear reads.
The mixed rates satisfy the bounds \(m_j/2\) even
if the limiting slope lies on the boundary of the
original cone. These bounds persist locally under
real increments. Since \(L>0\) and the bounded slots
are interior to \(\mathcal P_{\rm w}\), Lemma~\ref{t:actual}
gives \eqref{t:realholo} and \eqref{t:realshift}
after multiplying by \(a_z\).
On the target, Lemma~\ref{t:cluster} gives open
neighbourhoods of normal convergence at the
displaced inputs throughout the fastest zone,
including every point required by the interior
filter. The projection identity and
Remark~\ref{t:wordvalue} give equality of the
functions themselves at every such input.

\focus{Lower formulas and one tree (U2).}
Keep only exponent zero above \(r\). Write \(L=\rho z_r+
(L-\rho z_r)\) and collect \eqref{t:comp} at exponent
\(a\rho\) of \(z_r\). For bounded \(\Delta\) the kernel
in \eqref{t:comp} is ordinary holomorphic. Otherwise
\eqref{t:principal} writes it as a finite sum of
exponentials \(e^{-b_j\Delta}\) times powers of
\(\Delta^{-1}\). Equal \(b_j\)'s are taken in one
residue, so the constant differences in these
denominators are nonzero.

By Lemma~\ref{t:lowerclock}, \(L^m\) and, when needed,
\(\Delta^{-1}\) are signed convergent expressions in
the lower variables in the sense of
Definition~\ref{a:convergent}.
The offset exponential \(e^{-a(L-\rho z_r)}\) and
\(e^{-b_j\Delta}\) are signed monomials times
ordinary exponentials. The quotient \(u_0\) is
an analytic function of ordinary variables and
finitely many positive monomials below \(r\).
Indeed, divide the slower terms in \(\Delta\)
individually by \(z_r\) and divide once more by
the nonvanishing unit of \(L/z_r\).
Setting the small monomials to zero gives \(u_0=0\)
identically, for every ordinary argument and every
independent shift on the chosen polydiscs.
Thus the Taylor coefficients of \(G(u_0,y)\)
after substitution are holomorphic on the same
ordinary and shift domains for all \(a\). A small
slope disc only postpones the estimates for its
particular group. Lemmas~\ref{a:elementary},
\ref{a:arithmetic} and~\ref{a:smoothclosure} give
the lower rows and both lateral leaves. Extend them
by Definition~\ref{t:extend}. Replacing faster node
arguments by their exponential expressions preserves
the values for every completion satisfying the dependent
identities. The resulting rows are fixed before
profiles and finite requests are chosen.

\focus{Growth and frozen jets (U3).}
At an admissible point of level \(l\ge r\), a ball of
radius \(e^{-R_l}\) in all independent lower inputs
changes \(L,\Delta\) by \(O(e^{-R_l})\). The linear
reads have bounded coefficients and the ordinary
offsets have bounded derivatives on compact subdiscs.
The two cost inequalities in Lemma~\ref{t:cluster}
persist there with the displayed margins, uniformly
over all words. The word sum is bounded on the ball.
Its frozen germ is the formula itself, with derivatives
through order \(k\) bounded by \(C(k)e^{kR_l}\) by
Cauchy's inequality. Below \(r\), each fixed term
of \eqref{a:elementaryformula} is bounded on such
a ball by \(\exp(C(1+R_l))\).
Its linear exponents change by \(O(e^{-R_l})\), keeping
all remaining small monomials inside their discs.
Cauchy's inequality again gives the required jet
bounds with zero defect. These estimates hold at the
actual geometric inputs of Lemma~\ref{t:uniformtimes},
including \(Y-Y^\circ=O(|h|^8)\) for smooth sequence tests.
As there is no live cutoff, the frozen formula
of Definition~\ref{t:extend} is the lower formula itself.

\focus{Transitions (U4).}
At \(r\), given a cutoff \(d\), take \(a_*\) with
\(a_*\rho/8>\max(d,0)\). Then the error in
Lemma~\ref{t:cluster} has better order than \(d\)
by \(\Re L\ge\rho R_r/2\). The factor left after
removing \(e^{-a\rho z_r}\) from each retained term
has size at most \(\exp(C H_{r-1}+o(R_r))\).
Indeed the signed exponents involve only slower
nodes and bounded offsets, the unit denominators
are bounded away from zero and
\(\log(2+|L|)=o(R_r)\). Apply Lemma~\ref{t:trim}.
Above \(r\) the passage at exponent zero is exact,
and below \(r\) Lemmas~\ref{a:elementary}
and~\ref{a:smoothclosure} give both
transition estimates. They use common inputs and
unshifted geometric phases as required.

\focus{The central coefficient (U5).}
By spread a list of principal rate zero has just
one entry and the inequality \(|b|\le C_*a\) gives
\(b=0\). Denote its coefficient by \(G_0\), taking
it to be zero if absent. At and above \(r\), use
any fixed positive \(a_*\). Each retained group
of positive rate tends to zero by the simplex
bound \(e^{-a\Re L/2}|L|^m/m!\), and the remainder
tends to zero. The surviving term tends to \(a_z G_0(0,y)\).
For each contributing word the unique zero of the
principal rates is an identically zero cost, since
\(|b|\le C_* a\). Its simple residue in
\eqref{t:principal} at slope \(c_0\) is
\(\ell_w(c_0)\). Thus \(a_z G_0(0,y)=\mathcal L_{c_0}(y)\). Below \(r\) this central branch
uses only the positive monomials in \(u_0\).
It stays clean and concentrates by
Lemmas~\ref{a:elementary} and~\ref{a:smoothclosure}.
The signed factors arise
only after a positive edge. Neither a background nor
a shift of a node enters the limiting ordinary germ.
The base threshold used only the fixed list in
the first paragraph of this proof. Thus (Q) follows by
Lemma~\ref{t:uniformtimes}. Apply Lemma~\ref{t:total}
to get the uniform action, including the side orders
and frozen estimates with delay zero.
\end{proof}

\subsection{Why separate the rates off the real axis?}\label{t:angles}
\source{Hilbert16/Transfer/Slopes/Reserve}
\source{Hilbert16/Transfer/Rapid/Sector}

Now suppose the clocks have different leading indices.
The geometric series in Example~\ref{t:linear} would
suggest expanding the coefficients at slope zero after
writing the endpoint as a sum of separate exponentials.
For a nonlinear equation there may be no disc about
zero where all these coefficients are holomorphic.

\begin{example}[Real poles approaching zero]\label{t:poles}
Consider a damped root with nonzero small initial state
\(\zeta\) and
\[
              z'=-Wz+\frac{aL e^{-L(1-t)}}{1-z}.
\]
Take \(u=W/L\). In original units the one-letter term
of state degree \(n\) contributes
\[
       a\zeta^n K(nu,1+u;L)
         =a\zeta^n\frac{e^{-nuL}-e^{-(1+u)L}}{1-(n-1)u}.
\]
For every \(n\ge2\) the individual exponential
coefficients have a pole at \(u=1/(n-1)\). Their
sum has a removable singularity there. Already the
terms linear in \(a\) exhibit infinitely many
different coincidences.
\end{example}

\begin{localfigure}
\begin{tikzpicture}[font=\small,>=Stealth]
 \begin{scope}[x=.78cm,y=.78cm]
 \draw[->,Stone] (-.48,0)--(11.1,0) node[below] {\(\Re u\)};
 \draw[->,Stone] (0,-.46)--(0,4.12) node[left] {\(\Im u\)};
 \fill[Ink] (0,0) circle (1.25pt);
 \node[below left] at (0,0) {\(0\)};
 \foreach \k in {2,3,4,5,6,7,8,9,10,11,12,14,16,19,23,28,34,44,60,90}
   \fill[Ochre] ({18/\k},0) circle (1.6pt);
 \foreach \k in {2,3,4,6}
   \node[below] at ({18/\k},0) {\(1/\k\)};
 \filldraw[draw=Jade,fill=Sea!26] (3.9,2.2) circle (.87);
 \draw[Stone,dashed] (0,0)--(3.9,2.2);
 \draw[Stone,densely dashed] (3.9,0)--(3.9,2.2);
 \draw[->,Jade,thick] (3.9,2.2)--(4.77,2.2);
 \fill[Jade] (3.9,2.2) circle (1.7pt);
 \node[above left,Jade] at (3.9,2.2) {\(u_*\)};
 \node[right,Jade] at (4.93,2.2)
       {radius \(c'\lambda(u_*)|u_*|\)};
 \node[right,Stone] at (3.98,.86)
       {\(\lvert\Im u_*\rvert=\lambda(u_*)|u_*|\)};
 \end{scope}
 \begin{scope}[shift={(11cm,1.3cm)}]
 \pgfmathsetmacro{\angmax}{acos(-.25)}
 \pgfmathsetmacro{\angmin}{360-\angmax}
 \fill[Sea!28] (0,0)--(30:1.45)
        arc[start angle=30,end angle=\angmax,radius=1.45]--cycle;
 \fill[Sea!28] (0,0)--(\angmin:1.45)
        arc[start angle=\angmin,end angle=330,radius=1.45]--cycle;
 \foreach \a in {30,\angmax,\angmin,330}
        \draw[Jade] (0,0)--(\a:1.45);
 \draw[->,Stone] (-1.48,0)--(1.61,0);
 \draw[->,Stone] (0,-1.48)--(0,1.61);
 \draw[Ochre,thick] (.70,0) arc (0:30:.70);
 \node[Ochre] at (15:1.12) {\(30^\circ\)};
 \node[Jade,above] at (0,1.65) {Factorial bound};
 \end{scope}
\end{tikzpicture}
\caption{Left, some real poles of the separate coefficients
in Example~\ref{t:poles} and a disc avoiding all of them.
Right, the shaded sectors satisfy both
\(\lambda(u)\ge1/2\) and \(\Re u\ge-|u|/4\), the angular
conditions for the factorial bound in Lemma~\ref{t:projection}.
Their boundaries have \(|\arg u|=\pi/6\) and
\(|\arg u|=\arccos(-1/4)\).}
\label{t:polepicture}
\end{localfigure}

We retain the whole convolution on the real ray.
We separate the exponentials where the paths of
Section~\ref{a:zones} give a lower bound on the imaginary
part of the slope. During the descent we will replace
some of the smaller terms of the slope by zero. We need
the same lower bound for each slope so obtained.

\begin{definition}[Inputs and partial slopes for separated clocks]\label{t:sepdata}
The data consist of a selection in the regime of
Proposition~\ref{t:separated}, any faithful rate map
and target backgrounds as in Section~\ref{t:complex},
and the physical shifts \eqref{t:offset}. Node indices
refer to the target layout. The larger and smaller
shifted clocks, \(F,S\), are the following.
\begin{itemize}
\item For \(W/L\to0\), \(F=L,\ S=W\). This includes
slow damping and the two-clock annulus.
\item For \(L/W\to0\), \(F=W,\ S=L\). This is
\emph{rapid damping}, possible only for the damped root.
\end{itemize}
The leading indices of \(F,S\) are \(r>s\) and their
respective leading coefficients are \(\rho,\sigma>0\).
The ratio of the shifted clocks is \(u=S/F\).
The unshifted reads on the original samples satisfy
\(|J S-F|<1\), the test in \eqref{t:ratiotests}
for the argument \(J\) representing \(F/S\).
Its leading index is dependent.
Lemmas~\ref{t:split} and~\ref{t:enlarge}
give, at the image \(t<r\) of this index, the
target row identity \(A_r=A_s+A_t\). Thus
\begin{equation}\label{t:partial}
 u=B/z_t,\qquad
 B=e^{h_s+h_t-h_r}
 \frac{\sigma+(S-\sigma z_s)/z_s}{\rho+(F-\rho z_r)/z_r}.
\end{equation}
By Lemma~\ref{t:lowerclock} both corrections in
\eqref{t:partial} are finite sums of monomials.
For \(-1\le p<r\) the unit \(B_p\) is given by
the same quotient with each sum restricted to
monomials whose last nonzero exponent has index
\(\le p\). In particular \(B_{-1}=(\sigma/\rho)
e^{h_s+h_t-h_r}\). The \emph{partial slope}
through \(p\) is \(u_p=B_p/z_t\).

For these data we consider each moving test and
each smooth sequence test with the side parameters
of Notation~\ref{t:sidechoice}. All estimates
on these tests have the respective quantifiers of
Lemma~\ref{t:uniformtimes}.
The breadth \(b_j=|h|w_j\) uses the speed \(w_j\)
at the real base of the reference path. For \(v\ne0\)
we write \(\lambda(v)=|\Im v|/|v|\).
\end{definition}

The identity of rows in this definition gives
\(c(r)=\max(c(s),c(t))<\max(s,t)\), because the
last coefficients are positive. Consequently \(B_p\)
is available at level \(p\) and \(B_{c(r)}=B\).
The node \(z_t\) in \eqref{t:partial} is geometric.
Complex shifts of the clocks enter only the numerators
of the corrections, through bounded offsets divided
by \(z_s\) or \(z_r\). The formal proof \cite{LeanH}
already controls the angles of the successive partial
slopes as well as the full one. We give the argument
for both kinds of tests together.
\source{Hilbert16/Transfer/Slopes/Partial}
\source{Hilbert16/Transfer/Slopes/Margin}

\begin{lemma}[Distance of the partial slopes from real poles]\label{t:angular}
With the inputs of Definition~\ref{t:sepdata} there
is a base threshold \(A_0\) for the following
bounds. Throughout the zone of \(r\) the real parts and moduli of \(F,S\)
are comparable to those of \(z_r,z_s\) respectively,
\(\Re u\ge-|u|/4\), and
\(\Re F/|F|\le C\Re S/|S|\).
On the border of \(r\),
\[
 |u|\asymp U_t^{-1},\qquad
 \lambda(u)\ge c\Re S/|S|,\qquad
 \log(1/\lambda(u))=o(\Re S).
\]
Fix any sufficiently small active margin. On the
active part of level \(i\) for \(t\le i<r\), the
partial slopes \(u_p=B_p/z_t\), \(-1\le p\le i\), satisfy
\[
 |u_p|\asymp U_t^{-1},\quad
 \Re u_p\ge-|u_p|/4,\quad \lambda(u_p)\ge c b_t,
 \qquad b_t\ge c/(1+v_s^2).
\]
These bounds also hold on the border of \(r\) for \(p<r\).
On the border of \(t\), \(\lambda(u_p)\to1\) for \(p\le t\). If also
\(s\le i\), then \(\log(1/b_t)=o(\Re S)\) when \(b_t\le1\).
The strict angular bounds hold with reduced constants on
discs of radius \(c'\lambda(u_p)|u_p|\) in the slope.
The admissible range of active margins depends only
on the geometric comparisons in this lemma. We
can fix that range before specifying any jet order
or tolerance for the convergence of a row.
\end{lemma}
\begin{proof}
\focus{The full slope.}
Apply Lemma~\ref{a:exactgeo} on moving
tests and Proposition~\ref{a:nesting} and
Lemma~\ref{a:room} on smooth sequence tests. For a clock
with leading index \(j\), its ratio to \(z_j\) tends to its
positive leading coefficient. By Lemma~\ref{t:enlarge}
its real part is comparable to \(R_j\) on the whole
zone for sufficiently large fixed \(A_{\rm sd}\).
Thus the first cosine comparison follows
from \(\gamma_r\le C\gamma_s\). The phases of the two nodes
have the same sign, with absolute value at most \(\pi/2\).
The limits of the two clock-to-node quotients therefore give
\(\Re u/|u|\ge-o(1)\). At the border of \(r\),
\(\gamma_r=o(\gamma_s)\). In particular \(|\Im F|/|F|\to1\), and
\[
 \lambda(u)\ge
    \frac{\Re S}{|S|}\frac{|\Im F|}{|F|}
            -\frac{|\Im S|}{|S|}\frac{\Re F}{|F|}.
\]
The second term is \(o(\Re S/|S|)\).
The bound for \(\log(1/\lambda(u))\) follows
from \(\log(2+|S|)=o(\Re S)\).

\focus{The available breadth.}
The speed identity \(w_r=w_s+w_t+O(1)\) follows by differentiating
the real logarithm relation including backgrounds. On the active
part of \(i<r\) we have \(b_{i+1}>1/4\) eventually
by Remark~\ref{a:activesign}. Indeed if \(b_{i+1}\le 1/4\), then
\(|\theta_{i+1}|\le1/2\) and
\(w_{i+1}\gamma_{i+1}\to\infty\), placing the point
inside the excluded core for every sufficiently small
fixed active margin. Thus the margin range here
is independent of the analytic estimates to follow.
This argument uses the phase only for
\(|h|w_{i+1}\le1/4\). We need no control of a
faster phase outside its first sector.
On the additional smooth sequence tests, when
\(|h|w_{i+1}>3\), Lemma~\ref{a:room} gives
\(1/\widetilde w_{i+1}<|h|/2\), so the perturbed
breadth exceeds two. This excludes the first sector. At bounded
\(|h|w_{i+1}\), the phase estimate of that lemma
preserves exclusion of the core after a small
increase in its parameter. This applies even
when \(i+1\) is a newly inserted index.
Hence \(b_r\) is bounded below by the ordering of speeds.
On the border of \(r\) this follows directly from
\(\gamma_r\to0\).
Thus \(b_t=b_r w_t/w_r\ge c w_t/(w_s+w_t)\).
Since \(w_t\to\infty\) and \(w_s\le v_s^2\) eventually
by \eqref{a:deriv}, we obtain \(b_t\ge c'/(1+v_s^2)\).
This uses real speeds even when the phase at \(s\)
is unavailable.

\focus{The partial slopes.}
In the smooth sequence tests, by Lemmas~\ref{a:variation}
and~\ref{a:room}, the perturbation \(O(|h|^8)\)
of the reference profile
changes each logarithm through the current level
by \(O(w_j|h|^8)\). This gives \(o(b_j)\) in phase for
\(h\ne0\), and relative \(o(1)\) in the modulus and
real part. On moving tests there is no perturbation.
Consider on either class of tests a term
\(z_j/z_k\), \(j<k\), retained in \eqref{t:partial}.
Its dependent expression with last exponent
\(l\le i\) has modulus at most \(C e^{-aR_l}\),
\(a>0\). The imaginary part of its logarithm is bounded by
\[
 C|h|\left(1+\sum_{\nu\le l} U_\nu w_\nu\right).
\]
In fact each phase through \(l\) is bounded by \(2|h|w_\nu\)
and the imaginary part of each background along
the test is \(O(|h|)\). On moving tests this follows
from compatibility with the time backgrounds,
which are real along the axis and have bounded
derivatives on the smaller strip. It imposes no
reality or velocity condition on the ordinary
inputs themselves.
Since \(R_l\ge e^{v_l/2}\), \(U_l\le e^{2v_l}\) and
\(w_l\le v_l^2\), multiplication by \(e^{-aR_l}\) gives
\(o(|h|)\). The quotient has imaginary part \(o(b_t)\)
because \(|\sin x|\le |x|\) for real \(x\).
Its multiplier in the read is a real constant.
The entire bounded ordinary offset divided by \(z_k\),
\(k=s,r\), need not have this reality property. If retained,
it has modulus
\(O(e^{-aR_{c(k)}})\). This is \(o((1+v_s^2)^{-1})\), since
\(v_s\le v_r\) and \(v_k=O(e^{2v_{c(k)}})\) at the real base.
In detail, \(\log(1+v_s^2)=O(1+v_{c(k)})\)
for \(k=s\) and for \(k=r\), while
\(R_{c(k)}\ge e^{v_{c(k)}/2}\) whenever the
offset is retained.
The leading background factor of \(B_p\) has argument \(O(|h|)\)
and modulus bounded above and away from zero. Thus
\(\arg B_p=o(b_t)\), uniformly for physical displacements
in fixed small complex discs. The phase \(\theta_t\) has absolute value between
\(b_t/2\) and \(2b_t\) and at most \(\pi/2\).
Thus \(|\sin\theta_t|\ge 2|\theta_t|/\pi\), and
adding the phase of the unit to \(-\theta_t\)
changes the sine by only \(o(b_t)\). At the
border of \(t\), \(\gamma_t\to0\), giving
\(\lambda(u_p)\to1\). The bound
\(R_s\ge e^{v_s/2}\) for \(s\le i\) gives
the logarithmic estimate there. Finally a move
of size \(c'|\Im u_p|\) leaves a fixed positive
fraction of \(|\Im u_p|\) if \(0<c'<1\).
Choosing \(c'\) small also preserves
\(\Re u_p\ge-|u_p|/4\), since before the move
\(\Re u_p/|u_p|\ge-o(1)\).
\end{proof}

\subsection{Integer indices for the costs}
\source{Hilbert16/Transfer/Residue/Grid}
\source{Hilbert16/Transfer/Rapid/Zone}

The rational rates allow us to index all the costs by
integer pairs, called \emph{labels}. First take the
case \(W/L\to0\) of Definition~\ref{t:sepdata}. Choose
\(\omega>0\) so that all the intercepts and slopes
of the generators are integer multiples of \(\omega\).
When \(W/L\to0\), the fast intercepts are bounded below
by a positive number, by the annular cone inequalities or the
positive root rates. Generators with zero intercept have
nonnegative slope. Hence for some integer \(\kappa\ge0\) all
the costs have the form
\begin{equation}\label{t:ordinarygrid}
 C_{ij}=\omega(i(1-\kappa u)+ju),\qquad i,j\in\mathbb N_0 .
\end{equation}
Indeed, for a generator \(\omega(i+bu)\) take
\(j=b+\kappa i\). Requiring \(\kappa\ge-b/i\) whenever
\(i>0\) makes \(j\ge0\) for all the generators.
The change \((i,b)\mapsto(i,b+\kappa i)\) is an
integer shear and commutes with addition of rates.

In the rapid damping case take \(\omega>0\) with
each root rate an integer multiple of \(\omega\). The damping
rate is now \(1/u\), the duration of \eqref{t:wordsum}
is \(S\), and
\begin{equation}\label{t:rapidgrid}
 C_{ij}=i/u+\omega j,\qquad i,j\in\mathbb N_0 .
\end{equation}
Here \(i\) is the state degree \(m_k\) at the corresponding
place of the word. The total left and right rate of the layers in each
letter is at least \(\omega\). In either lattice
all indices are bounded by \(C M_w\), where
\(M_w=1+n+\sum_{\ell\in w}(d_\ell+n_\ell)\) as above.

The two lattice estimates for the full sum follow
the word estimates for separated clocks in
\cite{LeanH}. They give the endpoint before any
division by a difference of costs.

\begin{lemma}[Bound and limit of the full endpoint]\label{t:rootbounds}
Take the inputs of Definition~\ref{t:sepdata} with
\eqref{t:reserve} for \(B_*\) sufficiently large
in terms of the rates. For sufficiently large \(A_0\),
throughout the zone of every level
\(l\ge r\) the word sum is holomorphic and bounded
on balls of radius \(e^{-R_l}\) in the independent
inputs. In original units its limit is
\(\mathcal L_0\) of \eqref{t:zeroformula} when
\(W/L\to0\), and zero for rapid damping.
\end{lemma}
\begin{proof}
\focus{Bounds independent of the word.}
For costs \eqref{t:ordinarygrid}, \(|C_{ij}|\asymp i+|u|j\) by the
angular bound on \(u\). Use Lemma~\ref{t:enlarge}
with the fixed shear \(\kappa\) to ensure
\(\kappa\Re S\le\Re F/2\) on the whole zone of \(r\),
leaving a strict margin in the base choice of \(A_{\rm sd}\).
Thus \(\Re(F C_{ij})\ge\omega(i\Re F/2+j\Re S)\)
for all pairs of indices at once.
Take \(V=|C|\) and \(T=c'\Re F\) in Lemma~\ref{t:cone},
using
\(|u|\Re F\le C\Re S\) from Lemma~\ref{t:angular}. Spread follows from the
intercepts \(i\) alone, with a constant fixed by the finite
generators.

For rapid damping the real exponent is
\(i\Re F+\omega j\Re S\). If \(\lambda(u)\ge1/2\), take
\(V=\omega j/2\). The Lipschitz bound follows by orthogonal
projection perpendicular to \(1/u\), and we can take
\(T=\Re S\). Otherwise \(\Re(1/u)>0\), so take \(V=|C|\)
and \(T=\min(\Re S,|u|\Re F)\). Spread in both choices
follows from \(j\) alone.

For rapid damping with \(\lambda(u)<1/2\), we verify
\(T/\log(2+|S|)\to\infty\).
If \(b_s\le1/16\), the argument of \(S\) has absolute
value below \(1/4\) eventually. Since \(|\arg u|\le\pi/6\),
\(\Re F/|F|\) is bounded below by a positive constant.
If \(b_s>1/16\), then \(b_r\le2\) yields
\(v_r/2\le w_r\le32 w_s\le32 v_s^2\).
Fix \(K_*\ge2\) bounding \(K_{\rm sd}\) as in
Lemma~\ref{a:exactgeo}. For smooth sequence tests use \(K_*=4\).
Lemma~\ref{a:exactgeo} and Proposition~\ref{a:nesting}
give \(\gamma_r\ge c_{K_*} v_r^{-K_*-1}\). Hence
\[
         |u|\Re F\ge c'_{K_*}|S|/(1+v_s^{2(K_*+1)}).
\]
Since \(|S|\asymp U_s\ge e^{v_s/2}\) eventually,
this proves the assertion for every finite \(K_*\)
at the same base threshold. For rapid damping with
\(\lambda(u)\ge1/2\), the duration is again \(S\)
and \(T=\Re S\). For \eqref{t:ordinarygrid} the
duration is \(F\) and \(T=c'\Re F\).
In both cases Lemma~\ref{t:enlarge} gives the
duration bound of Lemma~\ref{t:cone} directly.

On each indicated ball the two clock reads change by
\(O(e^{-R_l})\) and the relative change in \(u\) is
\(o(1)\). The bounds on the real exponents persist
by the strict margin in the choice of \(A_0\).
For rapid damping one can use overlapping ranges
\(\lambda\ge 1/3,\ \lambda\le 2/3\), replacing
\(V=\omega j/2\) by \(\omega j/3\) in the first.
In the second, \(|\arg u|\le\arcsin(2/3)\),
which still gives a positive lower bound on the
cosine of the angle of \(F\) when \(b_s\le1/16\).
The comparisons in the other range of \(b_s\)
also persist by relative \(o(1)\) changes of the
real parts. Lemma~\ref{t:actual} now applies.

\focus{The limit, one word at a time.}
For a fixed word use \eqref{t:principal}. At sufficiently small
nonzero \(u\), distinct labels of this word have distinct costs.
When \(W/L\to0\) the coefficients have at most finite-order
poles at zero. An entry with \(i=0\) is unique by spread in
\(i\), and its coefficient has no pole and no length factor.
All terms with \(i>0\) tend to zero since
\(\log(2+|F|+|u|^{-1})=o(\Re F)\). For \(i=0\) the
terms with \(j>0\) tend to zero. The remaining
label \((0,0)\) is exactly the identically zero
cost of Definition~\ref{t:limits}. Its scalar
coefficient tends to \(\ell_w(0)\). In the rapid damping case each
reciprocal difference between distinct costs is regular at
zero, and terms with \(j>0\) or \(i>0\) vanish by the
corresponding positive real exponent and
\(\log(2+|S|)=o(\Re S)\). An entry with \(j=0\) is unique
by spread. A zero-cost entry has another entry with
\(i=m_n=1\), so one reciprocal difference vanishes at zero.
These limits pass through the word sum by the common summable
bound in Lemma~\ref{t:actual}.
\end{proof}

\subsection{Extracting residues off the real axis}\label{t:separate}
\source{Hilbert16/Transfer/Residue/Project}
\source{Hilbert16/Transfer/Rapid/Packing}
\source{Hilbert16/Transfer/Rapid/Extract}

For a single word, \eqref{t:principal} gives the
coefficient of each exponential exactly. To sum these
coefficients over words we need estimates that allow
\(\lambda(u)\) to be small. We then need a second,
factorial estimate where \(\lambda(u)\) is bounded
below, a Gevrey estimate of order one in the
sense of \cite{RamSib}. Figure~\ref{t:polepicture}
shows the two angular regimes. The two bounds
will be used at different levels of the flag.

Write \(P_{ijm}(w,u)\) for the coefficient including \(1/m!\)
in \eqref{t:principal} at the cost \(C_{ij}\) of a word,
taking it to be zero for absent labels and out-of-range \(m\).
Off the real line, distinct labels give different costs.
Several entries of a word can have the same label.
When \(W/L\to0\) each letter has total intercept
at least one in units of \(\omega\). Thus a sublist
of length \(k+1\) with common first index \(i\)
satisfies \(2i\ge k\) by the spread bound. Take
\(p_i=2i\) in this case, and \(p_i=0\) for
rapid damping.
Call \(u^{p_i}P_{ijm}(w,u)\) the \emph{normalized
word coefficient}. The power removes a possible
pole at zero. Call its weighted sum \(G_{ijm}\)
the \emph{normalized residue},
\[
 G_{ijm}(u,y)=\sum_w A_w(y)\,u^{p_i}P_{ijm}(w,u).
\]
For the rapid damping case the number of entries with second index
\(j\) is at most \(2j+1\), by spread in layer units.
Consequently \(m\le p_i\) for \eqref{t:ordinarygrid} and
\(m\le2j\) in the rapid damping case.

\subsubsection{Bounds for repeated deletion}

We will use the same recursion for one coefficient
and for the error of a finite expansion. We give an
induction for both uses. A sublist \(I\) retains
the original positions, so \(m_a\) always refers
to the degree at position \(a\) of the original
word. Put \(k=|I|-1\) and \(D_w=1+\sum_{\ell\in w}d_\ell\).

\begin{lemma}[Induction for a deletion bound]\label{t:deletionbounds}
Let \(\mathcal B(I)\) be a complex number for every nonempty
sublist of a word. Suppose that at any sublist either
\(|\mathcal B(I)|\le E M^k/k!\), or there is a pair of positions
\(a,b\in I\) for which \(C_a\ne C_b\) and
\begin{equation}\label{t:recursion}
   \mathcal B(I)=\frac{\mathcal B(I\setminus\{b\})-\mathcal B(I\setminus\{a\})}{C_b-C_a}.
\end{equation}
Fix a stopping rule and a choice of pair at every
step, stopping only where the first bound holds.
At each division assign a factor \(q_I\ge1\).
Let \(Q(I)\) be the maximum product of the \(q\)'s
along a branch starting at \(I\), with empty product
one. For \(c'>0\) put \(M'=\max(1,M,2/c')\).
\begin{enumerate}
\item If \(|C_b-C_a|\ge c' k/q_I\) at each division, then
\[
             |\mathcal B(I)|\le E\,Q(I)\,(M')^k/k! .
\]
\item If instead
\(|C_b-C_a|\ge c'\max(1+m_a,1+m_b)/q_I\)
at each division, then
\[
       |\mathcal B(I)|\le
       E\,Q(I)\,\frac{(M')^k e^{3D_w}}
                           {\prod_{a\in I}(1+m_a)} .
\]
\end{enumerate}
\end{lemma}
\begin{proof}
Induct on \(k\). A singleton must be terminal.
At any terminal list the first estimate holds,
and the second follows from
\[
   \frac{\prod_{a\in I}(1+m_a)}{k!}
    \le\frac{(1+D_w)^{k+1}}{k!}
    \le(1+D_w)e^{1+D_w}\le e^{3D_w}.
\]
Here \(D_w\ge1\). At a division use
\eqref{t:recursion} and both child bounds.
Each child has \(Q\le Q(I)/q_I\).
In the first case the division supplies \(1/k\),
turning \(1/(k-1)!\) into \(1/k!\).
In the second it supplies the missing factor
\(1/(1+m_b)\) or \(1/(1+m_a)\) for each child.
The two terms together contribute at most
\(2/c'\le M'\) in either case.
\end{proof}

\begin{corollary}[Summation over words]\label{t:deletionsum}
Suppose the full-list bound of either part of
Lemma~\ref{t:deletionbounds} holds with \(E Q(I)\)
replaced by a common bound \(J_*\) independent
of the word, and with \(M'\) fixed. For a sufficiently
large \(B_*\) in \eqref{t:reserve} depending only
on \(M'\), the sum of the absolute bounds multiplied
by \(|A_w|e^{M_w}\) over words of length \(n\)
is at most \(C J_*4^{-n}\).
\end{corollary}
\begin{proof}
For the first bound use \(\prod_{k=1}^n m_k/n!\le
e^{D_w}\). For the second use
\(\prod_{k=1}^n m_k/\prod_{k=0}^n(1+m_k)\le1\).
The word-dependent part is bounded in both cases
by \((M')^n e^{M_w+3D_w}\prod_{\ell\in w}\|f_\ell\|\).
Since \(M_w=1+\sum_{\ell\in w}(1+d_\ell+n_\ell)\),
taking \(B_*\ge4+\log M'\) in \eqref{t:reserve}
suffices. In particular the extra factor \(e^{M_w}\)
is available for bounds on Taylor coefficients.
\end{proof}

We next bound the number of divisions at which the
second estimate of Lemma~\ref{t:deletionbounds}
needs a factor \(q_I>1\). For rapid damping,
the formal proof \cite{LeanH} counts positions in
a word and then finds a sufficiently separated pair
in a long list. Lemmas~\ref{t:positions}
and~\ref{t:goodpair} give these two arguments.

\begin{lemma}[Counting positions in a word]\label{t:positions}
In a word with costs \eqref{t:rapidgrid} choose
an occurrence of a target \((i,j)\). For any
real interval of length \(\nu\ge0\) there are at
most \(\nu+2j+1\) positions on either side of this
occurrence whose second indices belong to the
interval. The target may be included on either
side. This bound still holds in every sublist
containing the chosen occurrence.
\end{lemma}
\begin{proof}
At each position \(a\) write \(j_a=j_a^{\rm L}+j_a^{\rm R}\).
These two integers count, in units of \(\omega\),
the left rates still to come and the right rates
already consumed. The left count decreases and the
right count increases, with total change at least
one unit per letter. Before the target \(j_a^{\rm R}\le j\),
and after it \(j_a^{\rm L}\le j\).
On one side of the target take the first and last
positions \(a,b\) with \(j_a,j_b\) in the given interval.
Let \(n_{\rm L}=j_a^{\rm L}-j_b^{\rm L}\) and
\(n_{\rm R}=j_b^{\rm R}-j_a^{\rm R}\). Then
\[
 b-a\le n_{\rm L}+n_{\rm R}
  = |j_b-j_a|+2\min(n_{\rm L},n_{\rm R})
  \le \nu+2j .
\]
This bounds the count in the original word,
hence also after deletions.
\end{proof}

\begin{lemma}[Choosing a pair for rapid damping]\label{t:goodpair}
For \eqref{t:rapidgrid} take sufficiently small
\(0<|u|<u_*\), \(\Re u\ge-|u|/4\) and
\(\lambda=\lambda(u)>0\). In a sublist containing
a target \((i,j)\), call a pair with another
entry \((i',j')\) \emph{good} if
\[
   |C_{i'j'}-C_{ij}|\ge c'\max(1+i,1+i').
\]
There is a \(c'>0\) depending only on the rate unit
and there are constants \(K_i\) such that the
following hold.
\begin{enumerate}
\item A good pair exists if the list has more
than \(K_i(1+j)\) entries.
\item Every nonmatching pair with the target satisfies
\begin{equation}\label{t:weakerpair}
 |C_{i'j'}-C_{ij}|\ge
            \frac{c'\lambda}{1+i}\max(1+i,1+i').
\end{equation}
\item For target \((0,0)\) every nonmatching pair is good.
\end{enumerate}
\end{lemma}
\begin{proof}
Fix a small \(c'>0\). For \(i'\le2i+1\), failure
of the good-pair inequality implies
\[
  \big|(i'-i)\Re(1/u)+\omega(j'-j)\big|<2c'(i+1).
\]
For each such \(i'\) this puts \(j'\) in an interval
of length \(4c'(i+1)/\omega\).
For \(i'>2i+1\) and \(\lambda\ge1/2\), the imaginary
part \(|i'-i|\lambda/|u|\) already gives a good pair.
If \(\lambda<1/2\), the slope condition gives
\(\Re(1/u)\ge1/(2|u|)\). For a pair with \(i'>2i+1\)
to fail the inequality we must then have \(0\le j'\le j\).
Apply Lemma~\ref{t:positions} once to this last
interval and once for each small \(i'\). On both
sides of the target the total number of entries
failing the inequality, including all matching labels,
is at most
\begin{equation}\label{t:badcount}
  2(2i+2)\left(\frac{4c'(i+1)}{\omega}+2j+1\right)
           +2(3j+1)\le K_i(1+j).
\end{equation}
For \eqref{t:weakerpair}, if \(i'\ne i\), use the
imaginary part and
\(\max(1+i,1+i')\le2(1+i)|i'-i|\). If \(i'=i\),
use \(\omega |j'-j|\ge\omega\). Finally
\[
      |i'/u+\omega j'|\ge c''(i'/|u|+\omega j')
\]
by \(\Re u\ge-|u|/4\). For \((i',j')\ne(0,0)\)
this proves the last assertion. All assertions
hold after decreasing \(c'\) if necessary.
\end{proof}

\subsubsection{The coefficients and their factorial bound}

The formal proof \cite{LeanH} bounds the normalized
residues of individual words and then sums the estimates.
We state the bounds for the sum and derive them with
the deletion rule \eqref{t:recursion}.

\begin{lemma}[Residue bounds and expansion in the slope]\label{t:projection}
For the words of \eqref{t:wordode} with costs
\eqref{t:ordinarygrid} or~\eqref{t:rapidgrid}, take \(B_*\) in
\eqref{t:reserve} sufficiently large in terms of the
rates. There are \(u_*>0,\ D_{\rm G}<\infty\) and constants
\(K_i<\infty\) with the following properties.
For \(0<|u|<u_*,\ \Re u\ge-|u|/4\) and
\(\lambda=\lambda(u)>0\), the sums \(G_{ijm}\)
are locally holomorphic and satisfy
\[
 |G_{ijm}|\le (K_i/\lambda)^{K_i(1+j)} .
\]
For \(i=j=m=0\) there is a constant bound
independent of \(\lambda\). As \(u\to0\) in this
region, \(a_z G_{000}\to\mathcal L_0\) for
\eqref{t:ordinarygrid} and \(a_z G_{000}\to0\)
for \eqref{t:rapidgrid}. For \(\lambda\ge 1/2\),
\[
 \left|G_{ijm}-\sum_{k<q}g_{ijmk}(y)u^k\right|
 \le K_i^{1+j} D_{\rm G}^q q! |u|^q,\qquad
 |g_{ijmk}|\le K_i^{1+j}D_{\rm G}^k k!.
\]
Here \(q\ge1,\ k\ge0\) are integers.
The coefficients \(g_{ijmk}\) on the two sides of the
real axis are the same. They are holomorphic on the
common ordinary domain of \eqref{t:reserve}. The
constant \(D_{\rm G}\) is independent of \(i,j,m\).
\end{lemma}
\begin{proof}
Fix a target \((i,j)\) and a degree \(m\).
Let \(\mathcal B(I)\) be the coefficient \(P_{ijm}\) of
\eqref{t:principal} computed in the sublist \(I\).
If the target is absent, the value is zero.
If all entries match it, the value is \(1/k!\)
for \(m=k=|I|-1\), zero otherwise. In any other
list, pair a target with a different label.
Partial fractions in the corresponding two
factors of the rational function in
\eqref{t:principal}, followed by Laurent
coefficient extraction, give \eqref{t:recursion}.
Thus the terminal bound of
Lemma~\ref{t:deletionbounds} holds with \(E=M=1\).

\focus{When \(W/L\to0\).}
Use \eqref{t:ordinarygrid}. To pair with the target
choose the largest remaining first index if it
exceeds \(i\). Otherwise choose any first index
different from \(i\), if possible. Use an equal
first index only when no different one remains.
Here are lower bounds on the resulting denominator
\(\Delta C\), with positive constants \(C,c'\)
depending just on the rates.
\begin{equation}\label{t:slowden}
 |\Delta C|\ge
 \begin{cases}
 c' k,& k>C(i+|u|j+1),\\
 c'\lambda k,& C(i+1)<k\le C(i+|u|j+1),\\
 \omega\lambda,& k\le C(i+1),\ \text{different first indices},\\
 \omega |u|,& \text{equal first indices}.
 \end{cases}
\end{equation}
For the first bound the largest first index
is at least \(k/2\) by spread. The modulus
of its cost is at least a constant times
\(k\), whereas the modulus of the target cost
is \(O(i+|u|j)\). For the next two bounds,
orthogonal projection perpendicular to \(u\)
gives \(\omega\lambda|i'-i|\) for a difference
of first indices \(i'-i\). The last bound follows
from the integer separation of the second indices.

In Lemma~\ref{t:deletionbounds}(1) take \(q_I=1\)
in the first range. The second range adds at most
\(C|u|j+1\) factors \(1/\lambda\) along a branch.
The last two ranges contribute at most \(C(i+1)\)
factors \(K_i/\lambda\) or \(K_i/|u|\). At most
\(p_i\) of them involve \(1/|u|\), since the first
such division occurs in a sublist entirely of first
index \(i\), of size at most \(p_i+1\).
For a full word of length \(n\) we obtain
\begin{equation}\label{t:slowword}
   |u^{p_i}P_{ijm}(w,u)|
   \le \frac{(M')^n}{n!}\,
               (K_i/\lambda)^{K_i+C|u|j}.
\end{equation}
For target \((0,0)\), the largest first index
is at least \(k/2\) at every division. Its cost
itself has modulus at least \(c'k\), independently
of \(\lambda\). Thus \(q_I=1\) at every step.
The coefficient for a fixed word tends to
\(\ell_w(0)\) of Definition~\ref{t:limits},
because the target is a unique simple zero cost
if present. Corollary~\ref{t:deletionsum} gives
dominated convergence, hence
\(a_z G_{000}\to\mathcal L_0\) throughout the
stated slope region.

\focus{Rapid damping.}
Use \eqref{t:rapidgrid}. Choose a good pair with
the target whenever possible, in the sense of
Lemma~\ref{t:goodpair}. In part (2) of
Lemma~\ref{t:deletionbounds} take \(q_I=1\) for
a good pair and \(q_I=(1+i)/\lambda\) otherwise.
By \eqref{t:badcount}, the first use of the
weaker bound can only occur with at most
\(K_i(1+j)\) entries left. We conclude that
\begin{equation}\label{t:fastword}
 |P_{ijm}(w,u)|\le
 \frac{(M')^n e^{3D_w}}{\prod_{a=0}^n(1+m_a)}
              (K_i/\lambda)^{K_i(1+j)} .
\end{equation}
For target \((0,0)\) all divisions are good.
The individual limits are zero by
Lemma~\ref{t:rootbounds}, so dominated convergence
again gives the claimed limit.

In both estimates \(M'\) is independent of the
label. Summation by Corollary~\ref{t:deletionsum}
gives the asserted bounds and local normal
convergence away from the real slope axis.

\focus{Where the factorial comes from.}
The disc on which a single word gives holomorphic
coefficients can shrink inversely with the size of
the word. More precisely, on the disc
\(|u|\le d_*/M_w\) the normalized \emph{word}
coefficient extends holomorphically with the same bounds
as for \(\lambda=1/2\). Indeed for unequal first indices
the difference for \eqref{t:ordinarygrid} has modulus at least
\(\omega |i'-i|/2\), and in the rapid damping case at least
\(|i'-i|/(2|u|)\), by choosing \(d_*>0\) small.
In both cases we used the bound \(C M_w\) on
every index, including those of any target
present in the word. For \eqref{t:ordinarygrid}
the bound by the first-index difference gives
\(c' k\) for \(k>C(1+i)\) and \(\omega/2\)
for the remaining unequal first indices.
Equal first indices again require at most
\(p_i\) factors of \(1/|u|\).

For \eqref{t:rapidgrid} and \(i'>2i+1\), the
bound \(|i'-i|/(2|u|)\) gives a good pair
on this whole punctured disc. For \(i'\le 2i+1\)
the real-part argument leading to
\eqref{t:badcount} still applies. For each
nonmatching pair the bounds \(|i'-i|/(2|u|)\)
if \(i'\ne i\) and \(\omega\) if \(i'=i\)
replace \eqref{t:weakerpair} with
\(\lambda=1/2\), up to a fixed factor.
The induction of Lemma~\ref{t:deletionbounds}
therefore gives both word bounds with
\(\lambda=1/2\) on this disc.
The singularity at zero is removable by boundedness.

Use Taylor coefficients from these individual word discs.
On half the disc the Taylor error of order \(q\)
is bounded by twice the disc majorant times
\((M_w|u|/d_*)^q\). Outside the half-disc, for
\(\lambda\ge1/2\), bound the value and each of the
first \(q\) Taylor terms separately. Their sum is
bounded by the same majorant times
\(2(4M_w|u|/d_*)^q\). These estimates and the
coefficient estimates sum by \(M_w^q\le q!e^{M_w}\),
using the same spare factor for every \(q\).
Thus the factorial constant can use \(D_{\rm G}=4/d_*\)
up to an absolute factor, independently of the
target. Summing the individual Taylor coefficients
gives \(g_{ijmk}\) on both sides, on the same
ordinary domain.
\end{proof}

\begin{example}[Sharpness of the uniform factorial bound]\label{t:sharp}
For Example~\ref{t:poles} choose \(\omega=1,\ \kappa=0\)
and fix the initial state \(\zeta\in(0,1)\) small in
original units. In those units the derivative at
\(a=0\) of the normalized residue \(a_z G_{110}\)
at \((i,j,m)=(1,1,0)\) is
\[
             -u^2\sum_{n\ge0}\frac{\zeta^n}{1-(n-1)u}.
\]
Indeed, only the one-letter words contribute linearly
in \(a\), and the exponential with rate \(1+u\)
has this label. The power \(u^2\) is the normalization
\(u^{p_1}\). By the termwise coefficient construction
of Lemma~\ref{t:projection}, the coefficient of
\(u^{k+2}\) here is \(-b_k\), where
\[
 b_k=\sum_{n\ge0}\zeta^n(n-1)^k,\qquad
 \sum_{k\ge0} b_k\,\frac{x^k}{k!}
                =\frac{e^{-x}}{1-\zeta e^x}.
\]
Write \(R=-\log\zeta>0\). The nearest pole of
the last expression is \(R\), with principal
part \(\zeta/(R-x)\). Subtract it and the
difference is holomorphic on a disc of radius
strictly larger than \(R\). Cauchy's inequality
gives \(b_k\sim \zeta k!/R^{k+1}\).

If the bound for the coefficients on an ordinary
polydisc could use \(D_{\rm G}^k(k!)^\sigma\) with any
\(\sigma<1\), Cauchy's inequality in the amplitude
would give the same improvement for their derivatives
at zero. The computed asymptotic rules this out,
even with the shift by two in the coefficient index.
Thus Gevrey order one is sharp for the uniform
estimate on separate coefficients. The cancellation
producing an analytic endpoint at each finite
coincidence is unaffected.
\end{example}

\subsubsection{A finite expansion with a uniform error}

The bound in Lemma~\ref{t:projection} depends
on the first index \(i\). We will sum in the second
index \(j\) for each fixed \(i\) and keep finitely
many \(i\)'s. To bound the error we must still
control the collective contribution of all the
remaining \(i\)'s. The following expansion uses
the rectangular projection of the formal proof
\cite{LeanH}. Here we estimate its error by the
same deletion rule as for a single residue.

\begin{proposition}[Expansion at the larger clock]\label{t:extraction}
For the inputs of Definition~\ref{t:sepdata}, use
the threshold in Lemma~\ref{t:rootbounds} and the
reserve in Lemma~\ref{t:projection}, increased if
necessary by a constant depending only on the rates.
On the border of \(r\), for every integer \(N\ge1\)
the word sum \eqref{t:wordsum} differs by
\(O_N(e^{-cN\Re F})\) from the following expression.
When \(W/L\to0\) it is
\begin{equation}\label{t:opacket}
 \sum_{i\le N} e^{-\omega i F+\omega \kappa i S}u^{-p_i}
 \sum_{m\le p_i} F^m
       \sum_{j\ge0}G_{ijm}(u,y)e^{-\omega j S}.
\end{equation}
In the rapid damping case it is
\begin{equation}\label{t:rpacket}
 \sum_{i\le N} e^{-i F}
       \sum_{j\ge0}\sum_{m\le2j}G_{ijm}(u,y)S^m e^{-\omega j S}.
\end{equation}
In \eqref{t:rpacket}, \(i\) in \(e^{-i F}\) is the
nonnegative integer index. The series in \(j\)
converge locally normally. The constant \(c>0\)
and the base threshold are independent of \(N\).
\end{proposition}
\begin{proof}
\focus{An induction for the error.}
Put \(j_N=\lceil N\Re F/\Re S\rceil\) and let
\(\mathcal R=\{(i,j):0\le i\le N,\ 0\le j\le j_N\}\).
By the real exponent bounds in
Lemma~\ref{t:rootbounds}, every omitted cost has
\(\Re(L C_{ij})\ge c_1N\Re F\) with \(c_1>0\)
independent of \(N\). On sublists \(I\) of one word
define the error by
\begin{equation}\label{t:recterror}
 \mathcal B(I)=K(I;L)-
     \sum_{(i,j)\in\mathcal R}
        \mathop{\rm Res}_{p=-C_{ij}}
              e^{pL}\prod_{a\in I}(p+C_a)^{-1}.
\end{equation}
The operation of retaining just these residues
is the \emph{rectangular projection}. Both \(j_N\)
and the rectangle are held fixed for this induction.

If every label of \(I\) is in \(\mathcal R\),
the error vanishes by \eqref{t:principal}.
If none is in \(\mathcal R\), the cone bound
of Lemma~\ref{t:cone} gives
\[
       |\mathcal B(I)|\le E M^k/k!,\qquad
       E=e^{-c_1N\Re F/2},\quad k=|I|-1 .
\]
Otherwise take any target from \(I\) in \(\mathcal R\)
and choose a different label to pair with it.
The partial fraction identity gives \eqref{t:recursion}
for \eqref{t:recterror}, since it holds for the
convolution and for each residue. We apply
Lemma~\ref{t:deletionbounds} with these terminal
conditions. It remains to bound \(Q(I)\), allowing
the target to change after a deletion.

\focus{Number of divisions with a loss.}
In the case \(W/L\to0\), use the choice leading to
\eqref{t:slowden}. By Lemma~\ref{t:angular},
\[
   |u|j_N\le |u|+N\frac{\Re F/|F|}{\Re S/|S|}
             \le C_N .
\]
Since \(i\le N\), the first bound of
\eqref{t:slowden} holds at every division with
\(k>C'_N\), regardless of which target is chosen.
For the remaining divisions we have the lower
bound \(c'\lambda|u|\), or \(c'k/q_I\) with
\(q_I=C'_N/(\lambda |u|)\). Thus
\[
                   Q(I)\le(C'_N/(\lambda|u|))^{C'_N}.
\]
For rapid damping choose good pairs whenever
possible. By \eqref{t:badcount}, every target in
\(\mathcal R\) has a good pair when
\(k>C'_N(1+j_N)\), taking the largest constant
for \(i\le N\). At all later divisions use
\eqref{t:weakerpair} with \(q_I=(1+N)/\lambda\).
This gives
\[
                   Q(I)\le((1+N)/\lambda)^{C'_N(1+j_N)} .
\]
The argument counts steps by the remaining length
of the sublist, which decreases at every division
even if the target changes.

\focus{Summing the rectangular error.}
Both bounds give \(\log Q(I)=o(\Re F)\) for fixed
\(N\). Indeed, \(\log(1/\lambda)=o(\Re S)\) by
Lemma~\ref{t:angular}, \(\log(1/|u|)\le
\log |F|=o(\Re F)\), and \(1+j_N=O_N(\Re F/\Re S)\).
Therefore \(E Q(I)\le e^{-c_1 N\Re F/3}\)
eventually, uniformly over all words.
In Lemma~\ref{t:deletionbounds}, \(M'\) uses only
the cone constant and the fixed \(c'\) in the
denominator bounds. It is independent of \(N\).
Corollary~\ref{t:deletionsum} now bounds the entire
sum of errors by \(O(e^{-c_1N\Re F/3})\), without
adjusting the real domain to \(N\).

\focus{Completing the series in the smaller clock.}
For each \(i\le N\), sum the terms with \(j>j_N\) using
Lemma~\ref{t:projection}. The logarithmic cost
per \(j\) is \(O_N(1+\log(1/\lambda)+\log(2+|S|))\),
which is \(o(\Re S)\). The tail is thus at most a
constant times \(e^{-\omega j_N\Re S/2}\) before the
outside factors. In \eqref{t:opacket} keep the two
exponential factors together. Their product has
modulus at most one, by \(\kappa\Re S\le\Re F/2\)
from Lemma~\ref{t:rootbounds}. In \eqref{t:rpacket}
we likewise have \(|e^{-iF}|\le1\). For fixed \(N\)
the remaining powers of \(F\) and \(1/u\) cost
\(e^{o(\Re F)}\). This proves the
claim, with a decrease of \(c\). The point-dependent
\(j_N\) is used only for bounding the error. The
coefficient functions in \eqref{t:opacket} and
\eqref{t:rpacket} do not depend on \(j_N\).
\end{proof}

\subsubsection{The size of the real domain}\label{t:tworestrictions}
We can now fix the real restrictions in \eqref{t:reserve}
for both the comparable and the separated cases. In each
word bound the part depending on the word is at most
\(e^{C M_w}\prod_{\ell\in w}\|f_\ell\|\).
Use the largest of the finitely many such \(C\)'s,
including the terminal cone factors, and take \(B_*>C+1\)
as well as the bound of Lemma~\ref{t:actual}. In the
comparable case small denominators at bounded principal
rates contribute only to the prefactor \(C_{a_*}\).
In the separated cases the losses depending on labels
or on \(N\) have likewise been factored out. The spread
constants used for the word bounds depend only on the
fast-rate lower bounds and the two fixed lattices.
Thus \(B_*\) is independent of the selected sequence,
expansion orders and jet orders. Any further restriction
in Definition~\ref{t:boxes} preserves this bound and the
real arc estimate.

\subsection{Following the ratio down the flag}\label{t:ratio}
\source{Hilbert16/Transfer/Release/Certified}
\source{Hilbert16/Transfer/Rapid/Certified}

Proposition~\ref{t:extraction} removes the exponentials
at the larger clock. Its coefficients still depend on
the smaller clock and on the ratio \(u\).
The ratio has size \(1/U_t\) near the real ray.
Its powers become exponentials at the index \(c(t)\),
which may be far below \(t\). These two indices have
different roles even in the linear example.

\begin{example}[Four levels of the linear passage]\label{t:ladderexample}
Take the clocks of Example~\ref{t:linear} on a
flag with indices \(0<t<s<r\) and dependent formulas
\[
       z_t=e^{z_0},\qquad
       S=W=z_s=e^{2z_0},\qquad F=L=z_r=e^{3z_0}.
\]
For this calculation omit shifts and take the initial
state to be zero. We have \(u=1/z_t=e^{-z_0}\) and
\(c(t)=0\). The endpoint is
\[
         a\,\frac{e^{-z_s}-e^{-z_r}}{1-e^{-z_0}} .
\]
At level \(r\) the part with exponent zero still
contains \(e^{-z_s}\). Take exponent one at \(s\)
and the coefficient becomes \(a/(1-u)\). It passes
through level \(t\) at exponent zero, because any
fixed \(u^k\) decays more slowly than
\(e^{-\epsilon z_t}\) on the real ray for every
\(\epsilon>0\). At level zero the powers \(u^k\)
give terms \(a e^{-kz_0}\). The other part of
the endpoint takes exponent one at \(r\), zero
at \(s,t\), and gives \(-a e^{-kz_0}\) at
level zero. The central leaf is zero.
\end{example}

\begin{localfigure}
\begin{tikzpicture}[font=\small,>=Stealth,
   entry/.style={anchor=west,inner sep=1pt},
   idx/.style={anchor=east,inner sep=2pt}]
 \node[entry,Stone] at (1.3,4.35) {Operation};
 \node[entry,Stone] at (8.0,4.35) {Coefficient in the example};
 \draw[Stone!50] (-.30,4.03)--(12.1,4.03);
 \foreach \y in {3.5,2.35,1.2} {
   \draw[->,Jade,semithick] (.82,\y-.10)--(.82,\y-1.02);
 }
 \foreach \y in {3.5,2.35,1.2,.05} \fill[Jade] (.82,\y) circle (2.4pt);
 \node[idx] at (.58,3.5) {\(r\)};
 \node[idx] at (.58,2.35) {\(s\)};
 \node[idx] at (.58,1.2) {\(t\)};
 \node[idx] at (.58,.05) {\(c(t)\)};
 \node[entry] at (1.3,3.5) {Separate exponentials of \(F\).};
 \node[entry] at (1.3,2.35) {Separate exponentials of \(S\).};
 \node[entry] at (1.3,1.2) {Express the slope by inverse powers.};
 \node[entry] at (1.3,.05) {Separate the powers of \(1/z_t\).};
 \node[entry,Jade] at (8.0,3.5) {\(a e^{-z_s}/(1-u)\)};
 \node[entry,Jade] at (8.0,2.35) {\(a/(1-u)\)};
 \node[entry,Jade] at (8.0,1.2) {\(a\sum_{k\ge0} z_t^{-k}\)};
 \node[entry,Jade] at (8.0,.05) {\(a\) at each \(k\ge0\)};
\end{tikzpicture}
\caption{Successive coefficients starting with exponent zero
at \(r\) and exponent one at \(s\) in
Example~\ref{t:ladderexample}. In general \(s\) can also
coincide with \(t\) or lie below it.}
\label{t:ladder}
\end{localfigure}

Interchanging \(z_t,z_s\) in this example gives
\(S=e^{z_0}\), \(1/u=e^{2z_0}\) and \(F=e^{3z_0}\).
The coefficient at exponent zero of \(F\) is again
\(a e^{-S}/(1-u)\). This time it still contains
the entire factor \(e^{-S}\) when we reach \(t\).

\begin{localfigure}
\begin{tikzpicture}[font=\small,>=Stealth,
   entry/.style={anchor=west,inner sep=1pt},
   idx/.style={anchor=east,inner sep=2pt}]
 \node[entry,Stone] at (1.3,4.35) {Operation};
 \node[entry,Stone] at (8.05,4.35) {Coefficient when \(s<t\)};
 \draw[Stone!50] (-.30,4.03)--(12.1,4.03);
 \foreach \y in {3.5,2.35,1.2} {
   \draw[->,Jade,semithick] (.82,\y-.10)--(.82,\y-1.02);
 }
 \foreach \y in {3.5,2.35,1.2,.05} \fill[Jade] (.82,\y) circle (2.4pt);
 \node[idx] at (.58,3.5) {\(r\)};
 \node[idx] at (.58,2.35) {\(t\)};
 \node[idx] at (.58,1.2) {\(s\)};
 \node[idx] at (.58,.05) {\(c(t)\)};
 \node[entry] at (1.3,3.5) {Separate exponentials of \(F\).};
 \node[entry] at (1.3,2.35) {Keep \(e^{-S}\) in the expansion in \(u\).};
 \node[entry] at (1.3,1.2) {Remove \(e^{-S}\).};
 \node[entry] at (1.3,.05) {Use \(1/z_t=e^{-2z_0}\).};
 \node[entry,Jade] at (8.05,3.5) {\(a e^{-z_s}/(1-u)\)};
 \node[entry,Jade] at (8.05,2.35) {\(a e^{-z_s}\sum_{k\ge0} z_t^{-k}\)};
 \node[entry,Jade] at (8.05,1.2) {\(a\sum_{k\ge0} z_t^{-k}\)};
 \node[entry,Jade] at (8.05,.05) {\(a\) at each \(2k\), \(k\ge0\)};
\end{tikzpicture}
\caption{The same branch as in Figure~\ref{t:ladder},
with \(s,t\) interchanged. The inverse powers here
contribute exponent \(2k\) at level zero.}
\label{t:laddertwo}
\end{localfigure}

The series of inverse powers in Figures~\ref{t:ladder} and~\ref{t:laddertwo}
converges. In the nonlinear problem we have only the
factorial estimates of Lemma~\ref{t:projection}. To
obtain genuine functions throughout the descent,
we divide it into three steps.
\begin{enumerate}
\item Above \(t\), keep the slope in the coefficient
and evaluate it off the real axis.
Lemma~\ref{t:angular} gives discs of relative radius
\(c b_t\) avoiding every pole, even if \(b_t\to0\).
\item At the border of \(t\), the slope is almost
vertical. The factorial estimates apply on a disc
of fixed relative radius. Replace the coefficient
by a smooth truncation of size proportional to
\(U_t\), with an error exponentially small in \(U_t\).
\item Below \(t\), reconstruct \(z_t\) and \(U_t\)
from the logarithmic row and use the truncated sum
as the actual lower function. At \(c(t)\) expand
the inverse powers as exponentials. No estimate
of the angle of \(z_t\) is needed below \(t\).
\end{enumerate}
The exponential involving \(S\) must be expanded
when we reach level \(s\), whichever of the three
steps contains it. The next definition makes this
timing precise.

\begin{definition}[Functions and independent slots for the descent]\label{t:ratioinputs}
On the data of Definition~\ref{t:sepdata} we have
the bounds of Lemmas~\ref{t:angular}
and~\ref{t:projection}. The parameters here are
a fixed first rate index \(i\) in \eqref{t:opacket}
or~\eqref{t:rpacket} and, when \(W/L\to0\), a
fixed \(m\) with \(0\le m\le p_i\).
The following table gives the values of the slots
\(X,\upsilon\) and the coefficient \(\mathcal H_j\).
\[
\begin{array}{c|c|c|l}
   & X & \upsilon & \mathcal H_j(u,\upsilon,y) \\ \hline
 W/L\to0 & e^{-\omega S} & \text{unused} & G_{ijm}(u,y)\\
 L/W\to0 & S^2 e^{-\omega S} & 1/S
        & \displaystyle\sum_{m=0}^{2j} \upsilon^{2j-m}G_{ijm}(u,y).
\end{array}
\]
The \emph{normalized function} is
\[
                 \mathcal F(u,X,\upsilon,y)=\sum_{j\ge0} X^j\mathcal H_j(u,\upsilon,y).
\]
This omits the explicit factors outside the sums
in \eqref{t:opacket} and~\eqref{t:rpacket}.
For \eqref{t:ordinarygrid} the formulas have no
\(\upsilon\) slot.

Each positive monomial in the corrections of
\eqref{t:partial} has an independent slot \(\beta_\nu\).
Its value is \(e^{-d_\nu\cdot z}\) for a lexicographically
positive \(d_\nu\), and its \emph{last index} is the
greatest \(l\) with \(d_{\nu l}\ne0\).
In these slots the unit in \eqref{t:partial} is
\(B(\beta,y)\).
Here \(y\) includes the bounded
offsets of the clock reads and we suppress the
independent geometric argument \(Y\).
The lists \(\beta_{>l},\beta_{=l}\) consist of slots
with last index greater than \(l\), equal to \(l\),
respectively.
A bracket such as \([\beta_{>l}^{\alpha}]\) denotes the
Taylor coefficient at zero in the indicated slots,
holding \(X,\upsilon\), the other slots, the geometric
backgrounds and all physical increments fixed.
Unless stated otherwise, the remaining slots
take their prescribed values after extraction.
\end{definition}

Thus passing the last index of a slot means expanding
in it at zero. Extracting index \(n\) in \(\beta_\nu\)
at \(l\) gives the phase \(e^{-n d_{\nu l}z_l}\) and
the lower factor \(\exp(-n\sum_{k<l}d_{\nu k}z_k)\).
Keep this lower factor outside the normalized function.
Even if \(X,\upsilon\) use the same monomials, they have been
held independent during the extraction. The slope
at \(\beta_{>l}=0\) is \(u_l\) and at
\(\beta_{>l}=\beta_{=l}=0\) it is \(u_{l-1}\).

To locate the levels of \(X,\upsilon\), write
\(S=\sigma z_s+\sum_{j<s}\mu_j z_j+g\). We have
\[
 e^{-\omega S}=e^{-\omega g}
           \exp\!\left(-\omega\sigma z_s
                         -\omega\sum_{j<s}\mu_j z_j\right).
\]
For any integer \(b\), Lemma~\ref{t:lowerclock} gives
\[
              S^b = \sigma^b e^{b h_s} e^{b A_s\cdot z}
                                  (1+\Theta_s)^b ,
\]
where the last factor is an analytic unit in small
monomials through \(c(s)<s\). For \(b=2\), the
exponential \(e^{2A_s\cdot z}\) does not change
the last exponent \(\omega\sigma>0\) when multiplied
by \(e^{-\omega S}\). For \(b=-1\), the last
exponent of \(1/S\) is \(A_{s,c(s)}>0\).
This proves that \(X,\upsilon\) each consist of a positive
monomial times an analytic unit.

For
\(|\upsilon|\le2\) the estimates of Lemma~\ref{t:projection}
hold for \(\mathcal H_j\) with enlarged \(K_i\), because
\(\sum_{m=0}^{2j}2^{2j-m}\le2^{2j+1}\). In the
sector \(\lambda\ge1/2\) the factorial expansion in
\(u\) consequently holds for \(\mathcal F\) itself on a fixed
\(X\)-disc for this \(i\). The factorial constant
\(D_{\rm G}\) is unchanged. Ordinary derivatives on compact
subdiscs satisfy the corresponding estimates by
Cauchy's inequality.

Table~\ref{tab:slopeslots} describes the variables
we expand and the coefficients we keep at each level.

\begin{table}[!ht]
\begin{symbols}{}
\(l,\ i,j,m\) & Current node level, first rate index, second rate index and power of the duration.\\
\(p_i,\kappa\) & Power of \(u\) used in normalization and the shear in \eqref{t:ordinarygrid}.\\
\(G_{ijm},g_{ijmk}\) & Normalized residue and its formal coefficient of \(u^k\).\\
\(\mathcal F,\mathcal H_j\) & Series of normalized residues in \(X\) and its \(j\)-th coefficient.\\
\(X,\upsilon\) & Auxiliary inputs for the smaller exponential and, in rapid damping, \(1/S\).\\
\(\beta_\nu,B,B_p\) & Slot for a small monomial, full unit of \(u z_t\) and its partial value through \(p\).\\
\(d_\nu, \alpha\) & Exponent vector for slot \(\beta_\nu\) and multi-index of a Taylor coefficient.\\
\(M_l,\ D_{\rm G}\) & Bound depending on the angle in Lemma~\ref{t:above} and angle-independent factorial constant in Lemma~\ref{t:projection} for \(\lambda\ge1/2\).\\
\(\vartheta,D_{\rm cut}\) & Cutoff rate and factorial constant including the size of \(B\) in \eqref{t:ratiochoice}.\\
\(G^{(l)},\ G_*,\ \widetilde G_*\) & Selected function of the slope at level \(l\), selected function at the transition at \(t\), and its smooth truncation.\\
\end{symbols}
\caption{Slots and coefficients in the descent through the ratio level.}
\label{tab:slopeslots}
\end{table}

How do we find the exponent of a term at a given
level? Start with \eqref{t:opacket} or~\eqref{t:rpacket}.
Each factor in the product has an exponential
phase at its own leading level, listed in
Table~\ref{t:descenttable}. Add the exponents of
all factors at the level being passed. For example,
in \eqref{t:opacket} the shear gives
\(e^{\omega\kappa i S}\), so the net exponent at
\(s\) from the two exponentials in \(S\) is
\(\omega(j-\kappa i)\sigma\).
The lower terms in a clock or a previously expanded
slot also contribute at their own levels.
Offset terms with no nodes stay in the coefficients.

\begin{localtable}\small
\caption{When to expand each factor for separated clocks.}
\label{t:descenttable}
\medskip
\noindent\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}Xl@{}}
\toprule
Level & Operation and exponent contributed & Result\\
\midrule
\(r\) & Separate \(F\), giving \(\omega i\rho\) or \(i\rho\). &
   Prop.~\ref{t:extraction}\\
\(s>t\) & Expand \(X\) at \(s\), giving \(\omega j\sigma\).
At \(t\) truncate each remaining residue in \(u\). &
   Lemmas~\ref{t:above}, \ref{t:at}\\
\(s=t\) & Expand \(X\) at exponent \(\omega j\sigma\)
and truncate each residue on this same border. &
   Lemma~\ref{t:at}\\
\(s<t\) & At \(t\) truncate with \(X\) still present.
At \(s\) expand \(X\) at exponent \(\omega j\sigma\). &
   Lemmas~\ref{t:at}, \ref{t:below}\\
\(c(r)\) & In \eqref{t:opacket}, \(F^m\) has leading exponent
\(-mA_{r,c(r)}\). & Lemma~\ref{t:lowerclock}\\
\(c(t)\) & In \eqref{t:opacket}, \(u^{-p_i}=z_t^{p_i}B^{-p_i}\)
contributes \(-p_i A_{t,c(t)}\) from \(z_t^{p_i}\).
Expand \(B^{-p_i}\) at the indices of its slots. &
    Equation~\eqref{t:partial}\\
\(c(t)\) & Expand \(z_t^{-k}\) at exponent \(kA_{t,c(t)}\). &
   Lemma~\ref{t:below}\\
\(c(s)\) & In rapid damping the leading term of
\(S^m\) contributes \(-m A_{s,c(s)}\). &
   Lemma~\ref{t:lowerclock}\\
\bottomrule
\end{tabularx}
\end{localtable}

A power \(\beta_\nu^n\) gives exponent \(n d_{\nu l}\)
at its last index \(l\). It comes with the signed
factor in the nodes below \(l\) displayed after
Definition~\ref{t:ratioinputs}. Thus coincident
levels in the table pose no ambiguity.

Table~\ref{t:positionscase} gives the possible
orders of the relevant levels. To see the middle
column, if \(a<b\) are dependent nodes then
\(c(a)\le c(b)\). Otherwise \(\log Z_a\)
would dominate \(\log Z_b\). Use also
\(c(r)=\max(c(s),c(t))\) from \eqref{t:partial}.

\begin{localtable}\small
\caption{Position of the smaller clock relative to the
index \(t\) of the reciprocal ratio.}\label{t:positionscase}
\medskip
\noindent\begin{tabularx}{\linewidth}{@{}ll>{\raggedright\arraybackslash}X@{}}
\toprule
Indices & Logarithmic leaders & Order of operations\\
\midrule
\(s>t\) & \(c(t)\le c(s)=c(r)<s\) &
Expand \(X\) at \(s\). If \(c(s)>t\), pass its
slots before truncating in \(u\) at \(t\).\\[3pt]
\(s=t\) & \(c(s)=c(t)=c(r)<t\) &
Expand \(X\) and truncate in \(u\) at one level.\\[3pt]
\(s<t\) & \(c(s)\le c(t)=c(r)<t\) &
Truncate in \(u\) first. Expand \(X\) before,
with or after the inverse powers of \(z_t\)
according as \(s>c(t)\), \(s=c(t)\) or \(s<c(t)\).\\
\bottomrule
\end{tabularx}\par
\end{localtable}

Apply Lemma~\ref{t:enlarge} to the clocks,
\(F-\kappa S\) when \eqref{t:ordinarygrid} applies,
the dependent rows and the small monomials in
\eqref{t:partial} and the formulas for \(X,\upsilon\).
With tolerance at most \(1/4\), this fixes the base
threshold \(A_0\) of Notation~\ref{t:sidechoice}.
In the next three lemmas, both transition
estimates in that notation are required. The
functions and their supports are fixed even
if the whole-flank estimate at a given cutoff
requires \(A_{\rm sd}>A_0\). The successive expansions
of the slope coefficients follow the formal construction
\cite{LeanH}. We separate the three ranges of levels
to make the change from a holomorphic slope function
to a smooth truncation explicit.

\begin{lemma}[Descent above the ratio index]\label{t:above}
Take the inputs of Definitions~\ref{t:sepdata}
and~\ref{t:ratioinputs}. At level \(t\le l<r\),
for any fixed multi-index \(\alpha\), consider the
Taylor coefficient
\begin{equation}\label{t:abovevalue}
 [\beta_{>l}^{\alpha}]\,G^{(l)}\big(B(\beta,y)/z_t\big),
 \qquad
 G^{(l)}(u)=
 \begin{cases}
 \mathcal F(u,X,\upsilon,y),&l\ge s,\\
 G_{ijm}(u,y),&l<s .
 \end{cases}
\end{equation}
In the second case fix \(j,m\) in the ranges of
\eqref{t:opacket} or~\eqref{t:rpacket}. This
coefficient is locally holomorphic on the active
part of \(l\), with the growth and frozen jet
bounds of Definition~\ref{a:frozen}. For \(l>t\)
its children are obtained by expanding \(X\)
if \(l=s\) and Taylor expanding \(\beta_{=l}\) when
present. They satisfy both transition estimates
of Lemma~\ref{t:trim}. The size and holomorphy
bounds at \(l=r-1\) hold also on the border of \(r\).
\end{lemma}
\begin{proof}
\focus{Summing until we reach the smaller clock.}
Before and at \(s\) we have \(l\ge\max(s,t)\)
at the active level \(l<r\). By Lemma~\ref{t:angular},
the factor \(e^{-\omega\Re S}\) dominates any fixed
power of \(1/b_t\) and of \(1+|S|\).
In fact on the disc of relative radius \(c b_t\)
about the selected slope, Lemma~\ref{t:projection}
gives, with constants depending on \(i\),
\[
 |X|^j |\mathcal H_j|\le M_l\,(M_l |X|)^j,\qquad
 M_l=C(1+1/b_t)^C .
\]
By Lemma~\ref{t:enlarge} and the bound on \(b_t\)
we have \(\log M_l+\log(2+|S|)=o(\Re S)\).
Thus \(M_l |X|\le e^{-3\omega\Re S/4}\)
eventually, and \(\mathcal F\) has size at most \(2M_l\).
This applies also at the \(r\)-border.
If \(s>t\), expand \(X\) at \(s\).
The tail after \(j<j_{\rm cut}\) is
\(O_{j_{\rm cut}}(\exp(-\omega j_{\rm cut}\Re S/2))\), by the geometric
bound above. Since \(\Re S\ge\sigma R_s/2\),
take \(j_{\rm cut}\) large for any desired order on the
whole \(s\)-border. After removal of the exponential
at \(s\), factor out the remaining signed convergent
expressions separately for each \(m\). In particular
in rapid damping
\[
 e^{\omega j\sigma z_s}X^j\upsilon^{2j-m}
      =e^{-\omega j(S-\sigma z_s)} S^m .
\]
The offset uses only smaller indices, and \(S^m\) has
a lower formula through \(c(s)\) by the dependent
identities. Thus the factor \(S^m\) can be
developed on its own even if \(c(s)>t\).
We are left with individual \(G_{ijm}\)'s, again
bounded by \(C(1+1/b_t)^C\) on the indicated discs.

\focus{Slots above the ratio level.}
For \(l>t\) only levels \(\le c(r)\) can require a
Taylor expansion in \(\beta\). In that case
\(l\le c(r)=\max(c(s),c(t))\) and \(c(t)<t\), so
\(l\le c(s)<s\). Thus \(s\) has already been passed.
The quotient \(B(\beta,y)\) is holomorphic with bounded
derivatives on a fixed small polydisc. A polydisc
of radius \(c' b_t\) in the passed slots about zero,
including those being passed now, therefore preserves
the required angular disc about \(B_{l-1}/z_t\).
On the border of \(l\), the slots passed there are
\(O(e^{-a R_l})\) with \(a>0\), whereas
\(\log(1+1/b_t)=o(R_l)\) by
\(b_t=|h|w_t\ge |h|\) eventually from
\eqref{a:deriv} or Definition~\ref{a:testpath}(1),
and Lemmas~\ref{a:price} and~\ref{a:exactprice}.
More explicitly, after any fixed previous coefficient
extractions the Taylor tail of total degree at least
\(d\) in the newly passed slots has size at most
\[
       C_d b_t^{-C}\big(C' e^{-a R_l}/b_t\big)^d .
\]
This follows by summing the geometric Cauchy bounds
in the finitely many new slots. It gives every
desired exponential order by increasing \(d\).
Each Taylor coefficient of fixed degree has a
bound by a fixed power of \(1+1/b_t\). Given
an exponent cutoff \(d_0\), include every power
with \(\sum_\nu n_\nu d_{\nu l}\le d_0\), summing
over slots of last index \(l\). There are finitely
many such powers because \(d_{\nu l}>0\). Increase
the Taylor degree further until its tail has
order strictly greater than \(d_0\). Each term has a lower signed factor of
size at most \(\exp(C H_{l-1})\), by
Proposition~\ref{a:nesting} at \(l-1\), and a
coefficient of size at most \(\exp(o(R_l))\)
by the bound \(\log(1+1/b_t)=o(R_l)\) just proved.
Apply Lemma~\ref{t:trim}.
The same argument covers powers of \(X\) at
\(s\), with the additional factor \(S^m\)
costing \(\exp(o(R_s))\).
On the whole active part use the
disc about the actual partial slope \(B_l/z_t\)
and vary the previously passed slots about zero.
This gives the same growth bound as on the border.

\focus{Independent complex jets.}
After taking the indicated Taylor coefficients,
the remaining monomials have last index at most
\(l\). On a ball of fixed small radius in the
remaining inputs, each exponential of a fixed
linear form in \(z_{\le l}\) is bounded by
\(e^{C(1+R_l)}\) in modulus. Its first derivatives
have the same bound, since differentiation
multiplies it by a fixed coefficient. The
ordinary factors and their derivatives are bounded
on smaller ordinary polydiscs. The small monomials
remain small on this ball since their exponents
change by a bounded amount. Thus the denominator
of \(B_l\) stays away from zero, and the quotient
rule gives the same gradient bound for \(B_l\),
after increasing \(C\).

Take a concentric ball of radius
\(\delta_{\rm ball} e^{-2C(1+R_l)}\min(1,|h|)\).
Integration on line segments bounds the change
of each monomial and of \(B_l\) by \(\delta_{\rm ball}|h|\le
\delta_{\rm ball} b_t\) eventually. As \(B_l\) is bounded away
from zero and \(|z_t|\to\infty\), the relative
change in \(B_l/z_t\) is \(O(\delta_{\rm ball} b_t)\).
Choose \(\delta_{\rm ball}>0\) small enough for the angular
disc of Lemma~\ref{t:angular}. The linear clocks
change by \(O(1)\), which preserves the strict
convergence bounds. This gives an exact holomorphic
frozen germ on the smaller ball. Cauchy's inequality
bounds each fixed jet by an exponential in \(R_l\)
times a fixed power of \(1+1/|h|\).
At levels with no extraction \eqref{t:abovevalue}
passes unchanged with exponent zero.
\end{proof}

\begin{lemma}[Transition at the ratio index]\label{t:at}
Suppose the inputs satisfy Definitions~\ref{t:sepdata}
and~\ref{t:ratioinputs}. For each fixed first index \(i\)
we specify a function \(G_*\) and its coefficients \(g_k\).
When \(s\ge t\), for each fixed \(j,m\) in the indicated
ranges they are \(G_*(u)=G_{ijm}(u,y)\) and \(g_k=g_{ijmk}(y)\).
When \(s<t\), the slots \(X\) and, in rapid damping,
\(\upsilon\) of Definition~\ref{t:ratioinputs} remain
independent. In this case
\(G_*(u)=\mathcal F(u,X,\upsilon,y)\) with
\[
 g_k=
 \begin{cases}
    \sum_{j\ge0} X^j g_{ijmk}(y), & W/L\to0,\\
    \sum_{j\ge0} X^j\sum_{m=0}^{2j}
                  \upsilon^{2j-m}g_{ijmk}(y), & L/W\to0 .
 \end{cases}
\]

Let \(B_{\max}\) bound \(|B(\beta,y)|\) on fixed
sufficiently small ordinary, shift and \(\beta\)-polydiscs,
including the variation of the geometric backgrounds.
With \(D_{\rm G}\) from Lemma~\ref{t:projection}
suppose
\begin{equation}\label{t:ratiochoice}
       D_{\rm cut}=D_{\rm G}\max(1,B_{\max}),\qquad
              0<\vartheta\le1,\qquad 2D_{\rm cut}\vartheta<1/8 .
\end{equation}
The smooth truncation corresponding to \(G_*\) is
\begin{equation}\label{t:cutratio}
  \widetilde G_*(\beta)={\cal S}_{U_t}\big(
      (g_k\,B(\beta,y)^k z_t^{-k})_{k\ge0}\big).
\end{equation}
On the border of \(t\), for every fixed
multi-index \(\alpha\) and some \(a>0\),
\begin{equation}\label{t:ratioerror}
  \left|[\beta_{>t}^\alpha]\!
   \left(G_*(B(\beta,y)/z_t)-\widetilde G_*(\beta)\right)\right|
              = O(e^{-aU_t}).
\end{equation}
In this estimate the remaining slots take their
geometric values after coefficient extraction.
When \(s=t\), the estimate is for each residue
retained after expanding \eqref{t:abovevalue} in
\(X\) at \(t\) and factoring out the signed
convergent expressions.

In all three cases the Taylor expansion of
\(\widetilde G_*\) in slots of last index \(t\),
with the signed factors restored and terms of
equal exponent collected, satisfies both transition
estimates of Lemma~\ref{t:trim} at \(t\). At the next
level the children use the exponential identity
for \(z_t\) through \(c(t)\) and \(U_t=|z_t|\).
One choice of \(\vartheta\) works for every
label, test and order.
\end{lemma}
\begin{proof}
\focus{The position of the smaller clock.}
If \(s=t\), the same bound \(M_l|X|\le
e^{-3\omega\Re S/4}\) used in Lemma~\ref{t:above}
holds here by Lemma~\ref{t:angular}. Truncate
in \(j\) to an order giving the desired error
in \(R_t\), using \(\Re S\ge \sigma R_t/2\).
After removing \(e^{-\omega j\sigma z_t}\)
the remaining factor for a retained \(j,m\)
is \(e^{-\omega j(S-\sigma z_t)}\), times
\(S^m\) in the rapid damping case. Both have
convergent lower formulas. Only finitely many
\(G_{ijm}\)'s need to be approximated.
For \(s>t\) this separation has already occurred.
If \(s<t\), keep \(X,\upsilon\) inside \(\mathcal F\). Then
\(c(s)\le c(t)\), since otherwise
\(\log Z_s\) would dominate \(\log Z_t\).
Consequently \(\upsilon=1/S\), when present, has a
formula through \(c(t)\) and remains available
until we expand the inverse powers of \(z_t\).

\focus{Truncation on the border.}
Lemma~\ref{t:angular} gives \(\lambda(u_p)\to1\)
here including at \(p=-1\). In fact the slope
at \(\beta=0\) is nearly vertical, since
\(z_t\) is nearly vertical and
\(B(0,y)=(\sigma/\rho)e^{h_s+h_t-h_r}\) has
argument \(O(|h|)\). On fixed sufficiently small
polydiscs in all \(\beta\), the relative change of
\(B\) from this value is uniformly small. Thus the
slope stays in \(\Re u\ge-|u|/4\), \(\lambda\ge1/2\)
there. The factorial estimates of Lemma~\ref{t:projection}
bound both the term of index \(n\) and the error after
keeping \(k<n\) by
\[
               C(D_{\rm cut}/U_t)^n n!.
\]
Here \(D_{\rm cut}\) can use the same bound on \(|B|\) and
the same factorial constant \(D_{\rm G}\) for all labels.
The prefactor \(C\) can depend on the label. For
\(\mathcal F\), sum on a sufficiently small disc in \(X\)
for the given \(i\) and \(|\upsilon|\le2\).

On the balls of Lemma~\ref{t:below}, \(1/|z_t|\)
can double. Inequality~\eqref{t:ratiochoice}
allows for this change.
For \(n=\lfloor\vartheta U_t/3\rfloor\), \(n!\le n^n\)
gives error \(O(e^{-cU_t})\). The terms with
\(k<n\) have cutoff one. By the geometric ratio
estimate in Lemma~\ref{t:gatelemma}, the terms
added in \eqref{t:cutratio} have total size
\(O(e^{-cU_t})\) as well. The cutoff does not
depend on the monomial slots \(\beta_\nu\) or on
the auxiliary inputs \(X,\upsilon\) when present.
Cauchy's inequality in those variables therefore
preserves the estimate for each prescribed coefficient.
It has every exponential order in \(R_t\)
because \(R_t=o(U_t)\) on the border by
Proposition~\ref{a:nesting}.

\focus{Extraction at \(t\).}
The bounded sum on the slot polydiscs now admits
ordinary Taylor expansion in the slots of last
index \(t\). They are \(O(e^{-a R_t})\) for some
\(a>0\) by Lemma~\ref{t:enlarge}. A Taylor tail from total degree \(n\) is
\(O_n(e^{-na R_t})\) by the fixed Cauchy radii.
Take enough terms to include all exponents through
the cutoff and to obtain a strictly better error.
Each extra term has a bounded coefficient times
signed convergent factors of size at most
\(\exp(C H_{t-1})\). Apply Lemma~\ref{t:trim}. After extracting the phases, replace
\(z_t\) everywhere by \(\exp(A_t\cdot z+h_t)\) and
\(U_t\) by its modulus. This leaves the same values
at the common input and removes the last dependence
on the coordinate \(z_t\) itself. On the active part
of \(t\) the row before replacement still uses the
holomorphic formula of Lemma~\ref{t:above}.
\end{proof}

\begin{lemma}[Descent below the ratio index]\label{t:below}
Suppose the inputs satisfy Definitions~\ref{t:sepdata}
and~\ref{t:ratioinputs} and the cutoff is as in
\eqref{t:ratiochoice}. Write \(c_t=c(t)\). At each
level \(c_t\le l<t\) define \(z_t=\exp(A_t\cdot z_{\le c_t}+h_t)\)
and \(U_t=|z_t|\) from the lower inputs. For a multi-index
\(\alpha\) in the slots \(\beta_{>l}\) the lower row is
\begin{equation}\label{t:belowvalue}
 [\beta_{>l}^\alpha]\,
 {\cal S}_{U_t}\big((g_{l,k}B(\beta,y)^k z_t^{-k})_{k\ge0}\big).
\end{equation}
Here \(g_{l,k}\) is the sum in \(X,\upsilon\) defining
\(g_k\) in Lemma~\ref{t:at} if \(l\ge s\). For \(l<s\) it
is \(g_{ijmk}\) for any fixed \(j,m\) in the indicated
ranges. The remaining slots take their geometric
values after coefficient extraction. Then
\begin{enumerate}
\item On the active part of \(l\), \eqref{t:belowvalue}
satisfies \eqref{t:mixedsize} with size \(U_t\).
Through each fixed order the live jets satisfy
Definition~\ref{a:frozen} and their difference
from the frozen jets is \(O(e^{-a_{\rm cut}U_t})\)
for some \(a_{\rm cut}>0\).

\item On the border of each \(c_t\le l<t\)
the children satisfy both estimates of
Lemma~\ref{t:trim}. They are obtained by
expanding slots of last index \(l\), and
at \(c_t\) also the inverse powers of \(z_t\)
with exponents \(k A_{t,c_t}\).
\item Below \(c_t\) every child is a finite sum of
the convergent expressions \eqref{a:elementaryformula}.
All leaves are holomorphic on one common
ordinary and shift domain.
\end{enumerate}
\end{lemma}
\begin{proof}
\focus{Uniform factorial constant.}
Write \(g_k=g_{l,k}\). First bound the coefficients before substituting
the remaining monomials. If \(X\) is still a slot,
choose fixed radii \(d_X,d_\beta>0\)
in \(X,\beta\) inside their polydiscs. Then
\[
 \big|[X^j\beta^\alpha]\big(g_k B^k\big)\big|
       \le C\,d_X^{-j}d_\beta^{-|\alpha|}D_{\rm cut}^k k!.
\]
Use Lemma~\ref{t:projection} and a fixed bound
on \(B\) there. For an individual \(g_k\) after
\(X\) has passed, omit \(X^j\) and use the bound
for its fixed label. The same estimates apply for
partial coefficient extractions in these slots.
The radius \(d_X\) can depend on \(i\), since the
limiting value of \(X\) is identically zero. The
ordinary and shift polydiscs are common to all
\(i\). In the displayed Cauchy bound the
slots contribute \(d_X^{-j}d_\beta^{-|\alpha|}\),
independent of \(k\). Specializing \(j,\alpha\)
therefore changes only the prefactor, leaving
\(D_{\rm cut}\) in the factorial bound unchanged.

\focus{Freezing the cutoff.}
To check the hypotheses of Lemma~\ref{t:gatelemma}
at \(c_t\le l<t\), write \(U_t=\exp\Re(A_t\cdot z+h_t)\).
On the active part \(U_t/H_l\to\infty\) by
Lemmas~\ref{a:exactprice} and~\ref{a:price}.
Also \(\log U_t=O(1+R_l)\) by the linear
formula and Lemma~\ref{t:enlarge}. All real
derivatives of \(U_t\) in the lower coordinates
through any fixed order are \(O(U_t)\) on compact
ordinary sets. In a ball of radius \(e^{-R_l}\)
in these coordinates the complex exponent
\(A_t\cdot z+h_t\) varies by \(O(e^{-R_l})\).
Thus \(|z_t^{-1}|\le 2/U_t\) there, using the
centre value on the right. The same small variation
of each linear exponent keeps the remaining positive
monomials inside their discs. If \(X\) remains,
\(l\ge s\), and its clock \(S\) changes by
\(O(e^{-R_l})\) in its linear formula.
The analytic factors defining \(\upsilon\) in lower
coordinates are bounded, with nonvanishing
denominator after factoring out \(z_s\).
The coefficient bound above therefore gives the
ball majorant \(C(2D_{\rm cut}/U_t)^k k!\) for a fixed
row \eqref{t:belowvalue}. The choice of \(\vartheta\) in
Lemma~\ref{t:at} permits precisely this loss.
In the frozen weights use \(|Z_t|\) from the full
unshifted base vector \(Z\), as in Definition~\ref{t:extend}.
Lemma~\ref{t:gatelemma} gives the asserted jet
and defect bounds, including \eqref{t:mixedsize}
for mixed derivatives in \(\log U_t\) and the other slots.
There is no angular condition on the reconstructed
\(z_t\) in this argument.

\focus{Intervening levels.}
At a border with \(c_t<l<t\) keep \(U_t\) fixed
when expanding the slots of last index \(l\). It
uses only indices through \(c_t\). The geometric
majorant just proved bounds the truncated sum
uniformly on the fixed slot polydiscs. Each
new slot is \(O(e^{-aR_l})\) for some \(a>0\)
by Lemma~\ref{t:enlarge}, so the Taylor tail
from total degree \(n\) is \(O_n(e^{-naR_l})\).
If \(s=l\), expand \(X\) on its fixed disc.
In the rapid damping case the identity
\(X^j\upsilon^{2j-m}=e^{-\omega j S}S^m\) separates
the \(m\)'s. The remaining power \(S^m\) has
a lower formula through \(c(s)\). Taking an
\(X\)-coefficient commutes with the smooth
truncation, which is independent of this slot.
Thus every resulting coefficient has the
same \(\vartheta\). The bounded
coefficient and its lower signed factors meet
the cost bound of Lemma~\ref{t:trim}. With no slot
to expand, the transition of \eqref{t:belowvalue} is exact at
exponent zero. This includes any intervening
inserted index as in Lemma~\ref{t:passlevel}.

\focus{The last index of the ratio row.}
At the border of \(c_t\) we have
\(\log U_t\ge3A_{t,c_t} R_{c_t}/4-O(1)
                 \ge A_{t,c_t}R_{c_t}/2\)
eventually by Lemma~\ref{t:enlarge}. Keeping \(k<n\)
in \eqref{t:cutratio} gives error \(O_n(U_t^{-n})\)
by Lemma~\ref{t:gatelemma}. Choose \(n\) large
enough for the desired order, allowing for any
fixed signed prefactor. For each retained \(k\)
the cutoff equals one eventually and
\[
 z_t^{-k}
  = e^{-kA_{t,c_t}z_{c_t}}\,
    \exp\bigl(-k h_t-k\textstyle\sum_{j<c_t}A_{tj}z_j\bigr).
\]
The other factors of \eqref{t:belowvalue} are holomorphic functions
of ordinary inputs and positive monomials through
\(c_t\), including any slots of last index \(c_t\).
Indeed if \(X\) remains then \(s\le c_t\) and the
factor \(S^2\) in rapid damping uses the dependent
formula through \(c(s)<s\). Thus \(X\) has positive
order at \(s\), and \(\upsilon\) at \(c(s)\).
Lemmas~\ref{a:elementary} and~\ref{a:smoothclosure}
apply to all these factors,
including simultaneous powers when \(s=c_t\).
For each of the finitely many \(k<n\), expanding
these slots to sufficiently high degree gives any
requested order already at the base threshold,
since every slot of last index \(c_t\) is exponentially
small in \(R_{c_t}\). The minimum possible exponent of the
\(k\)-th term at \(c_t\) is at least \(kA_{t,c_t}\).
This proves finiteness at each cutoff. Applying
Lemma~\ref{t:trim} to the finite expansion gives
both border estimates, followed by the
remaining convergent developments as in
Proposition~\ref{t:single}. The ordinary domain
used for these operations is the one fixed for
the word coefficients and the holomorphic units.
Only radii in slots with limit zero and constants
in the estimates need depend on a coefficient.
\end{proof}

\subsection{Proof for separated clocks}

\source{Hilbert16/Interior/LinkUniformSmall}
\begin{proof}[Proof of Proposition~\ref{t:separated}]
\leavevmode\phantomsection\label{pr:t:separated}%
Use the real boxes and state unit chosen after
Proposition~\ref{t:extraction}. For the selection
with separated clocks fix the total function of
Remark~\ref{t:wordvalue}. Take any faithful rate map,
target layout and analytic backgrounds. The inputs and
labels are those of Definitions~\ref{t:sepdata}
and~\ref{t:ratioinputs} in the target numbering.
Choose common polydiscs with room in the domain
of \eqref{t:reserve} and in the unit denominators
of \eqref{t:partial}. In particular the size of the
factor \(e^{h_s+h_t-h_r}\) can change arbitrarily
between layouts. The bound \(B_{\max}\) in
\eqref{t:ratiochoice} is chosen afresh on these
polydiscs before any moving test. We verify
Definition~\ref{a:jointaction}.
For Lemma~\ref{t:total}, the endpoint, tree and
central leaves in (U1), (U2) and (U5) give
hypothesis~1. The row formulas in (U2) and
jet estimates in (U3) give hypothesis~2.
The errors and limits in (U4) and (U5) give
hypothesis~3, and (Q) verifies hypothesis~4.

\focus{Actual endpoint (U1).}
At and above \(r\) apply the total function of
Remark~\ref{t:wordvalue} to the shifted physical
slots. The original reads give the limits of
Definition~\ref{t:sepdata} also on the nearby real
slices. In an annulus \(\alpha_j\ge m_j\)
at slope zero, so the weaker real bounds \(m_j/2\)
hold for all nearby real ordinary values at late
anchors. For a root the damping and layer rates
are positive. Thus \(L>0\) and \(W/L\in\mathcal C\)
persist on a real neighbourhood of each such input.
The bounded slots are interior to \(\mathcal P_{\rm w}\).
Lemma~\ref{t:actual} gives
\eqref{t:realholo}--\eqref{t:realshift} in the
original state units. On both
classes of tests Lemma~\ref{t:rootbounds}
gives open neighbourhoods of normal convergence
at arbitrary displaced points throughout the
fastest zone. The identity of the projected
clock reads makes the root the same total function
on every layout and, in particular, on the
displaced interior filter. On the real ray
every cost coincidence is evaluated by its full
convolution integral. The residue formulas enter
only in the coefficient rows below \(r\).

\focus{One tree (U2).}
Above \(r\) use only exponent zero. At \(r\) take
the exponents \(\omega i\rho\) for \eqref{t:ordinarygrid} and \(i\rho\) for rapid damping. After
extracting their phases, the outside factors
in \eqref{t:opacket} and \eqref{t:rpacket}
are signed convergent expressions of
Definition~\ref{a:convergent}. For example, in
\eqref{t:opacket} the outside factor for \(i,m\) is
\[
  e^{-\omega i(F-\rho z_r)+\omega\kappa i S}
                u^{-p_i} F^m .
\]
Use \eqref{t:partial} for \(u^{-p_i}\) and
Lemma~\ref{t:lowerclock} for \(F^m\).
For the rest of each term use the normalized
function of Definition~\ref{t:ratioinputs} and
Lemmas~\ref{t:above}--\ref{t:below}.

At each level these formulas use finitely many
slots with positive last exponent. The inverse
powers at \(c(t)\) contribute multiples of the
positive number \(A_{t,c(t)}\). Products with
the signed convergent factors have left-finite
supports, and collecting terms at any one
exponent is a finite sum by
Lemma~\ref{a:arithmetic}. A signed outside
factor at \(r\) requires \(i>0\), since for
\(i=0\) we have \(p_i=0\) and for \eqref{t:ordinarygrid} \(m=0\). At lower levels signed factors
from slot extraction likewise require a
positive degree in the extracted slot.
The tree is therefore clean.

Fix the truncation rate \(\vartheta\) as in Lemma~\ref{t:at}.
Form each row from the residues, Taylor coefficients and
smooth truncations just described. Extend each
lower row by Definition~\ref{t:extend}. When a
faster node is replaced by its exponential
formula, equality holds on every completion
satisfying the dependent identities. Each coefficient
of a fixed slot order is holomorphic in the
ordinary arguments and shifts at the leaves
on the common domains of
Lemmas~\ref{t:projection} and~\ref{t:below}.
The choices of support, cutoff function and
ordinary domains are independent of the
moving families, profiles and all finite requests.

\focus{Growth and frozen jets (U3).}
By Lemma~\ref{t:rootbounds} and Cauchy's
inequality the full sum at \(l\ge r\) has
derivatives through order \(k\) bounded by
\(C(k)e^{kR_l}\). For \(t\le l<r\)
Lemma~\ref{t:above} gives exact holomorphic
germs on balls with inverse radius at most
\(\exp(C H_l)\). The same bound for the
signed convergent factors follows from
Lemmas~\ref{a:elementary} and~\ref{a:smoothclosure}.
For \(c(t)\le l<t\), Lemma~\ref{t:below}(1) gives
\eqref{t:mixedsize}. In the cutoff we differentiate in
the independent log-size \(\tau_t\) before setting
\(\tau_t=\log U_t\). The signed factors are holomorphic
and independent of \(\tau_t\). Their products with these
rows thus satisfy hypothesis~2 of Lemma~\ref{t:total}
by Remark~\ref{t:sizederiv}.

In \eqref{t:logsize} the value used here is
\[
        U_t=\exp\Re\big(A_t\cdot z_{\le c(t)}+h_t(Y)\big).
\]
On a smooth sequence test \(Y\) is the actual ordinary
input, which may differ from the reference profile by
\(O(|h|^8)\). The independent increments of the
physical clocks and other model arguments do not
enter this formula for the size.
Lemmas~\ref{a:price} and~\ref{a:exactprice} give
\(U_t/H_l\to\infty\) there. Hence in the products and
their derivatives of each fixed order the errors in
the frozen jets remain exponentially small in \(U_t\).
Below \(c(t)\) the convergent formulas are again
holomorphic and the defect vanishes.

\focus{Transitions (U4).}
Fix a cutoff \(d\) at \(r\). In
Proposition~\ref{t:extraction} choose \(N\)
to include all exponents through \(d\) and
to have \(cN\rho/2>d\). The error then has
strictly higher order since \(\Re F\ge\rho R_r/2\).
For each extra \(i\le N\) the outside
exponentials with the phase removed have
size at most \(\exp(K_i H_{r-1})\).
The powers of \(F\) and \(1/u\) cost
\(\exp(o(R_r))\) and the normalized function
satisfies the bound of Lemma~\ref{t:above}.
Thus Lemma~\ref{t:trim} gives both estimates
at \(r\). Above \(r\) the transition at
exponent zero is exact. Below \(r\) use
the estimates of Lemmas~\ref{t:above}--\ref{t:below}
and the product rule of Lemma~\ref{a:arithmetic}.
All terms at any one join are evaluated at
the same geometric and shifted ordinary inputs.

\focus{The central coefficient (U5).}
At and above \(r\) the limit follows from
Lemma~\ref{t:rootbounds}. Below \(r\) use
\(i=0\). While \(X\) remains, its terms of
positive degree tend to zero by the geometric
bound in Lemma~\ref{t:above} or by the
fixed-disc bound in Lemma~\ref{t:below}.
For degree zero only \(G_{000}\) remains.
Lemma~\ref{t:projection} gives its limit
even when the slope approaches the real axis.
At a smoothly truncated row the same limit
follows by keeping \(k=0\), with error
\(O(1/U_t)\) by Lemma~\ref{t:gatelemma}.
Setting every remaining slot to zero leaves
\(g_{0000}\) on both sides. Multiplication
by \(a_z\) returns the claimed limit in
original state units. It uses the shifted
bounded physical arguments and is independent
of the clock offsets and geometric backgrounds.

\focus{Uniformity (Q).}
We use one threshold \(A_0\) for the clocks,
dependent rows and small monomials listed before
Lemma~\ref{t:above}. Lemma~\ref{t:angular}
uses the speed of the next node on the target layout.
This includes inserted levels and the images of free
levels that are now dependent. No old speed, height
block or path is transported. By
Lemma~\ref{t:uniformtimes} all the comparisons hold
at stage zero on any moving family. By
Lemma~\ref{t:angular} we can choose the range
of active margins independently of the jet order
and convergence tolerance. On smooth
sequence tests the comparisons hold in senses \textup{(F)}
and \textup{(I)}, with one first ray index \(n_0\) and
times uniform over profiles with the prescribed bounds.
A larger threshold for a whole-flank transition
uses only the finite exponent gaps and fixed
lower exponents in Lemma~\ref{t:trim}.
Lemma~\ref{t:total} gives the remaining side orders,
stationary comparisons and the uniform action.
\end{proof}

\section{Comparing the two ends of an additive passage}\label{j:absolute}
The independent variable in these last two models has a
positive inner endpoint $q$ and a corrected outer endpoint
$P=q+L$. When $P/q$ diverges we will use the same
sectorial functions at both ends. We begin with a scalar
equation in which the two evaluations can be seen explicitly.
Classical sectorial solutions and their asymptotic expansions
are described in \cite{Wasow,RamSib}. The use of
an equation for the endpoint with recursively computed
coefficients appears in \cite[Proposition~6.6]{OpenAI}.
The contour, the matching of the two expansions and the uniform estimates
for these models come from \cite{LeanH}. We give one
criterion for both endpoint equations in
Lemma~\ref{t:recover}. Its last hypothesis explains where
real inputs enter a proof on complex domains.
Figure~\ref{fig:absproof} shows where we use the
contour estimates and where we solve that equation.
As in Section~\ref{t:dual}, only the moving tests of the
endpoint maps are needed for Theorem~A.
\subsection{An endpoint formula and two ranges of lengths}\label{t:add}
\source{Hilbert16/Interior/SectorPassage}
\source{Hilbert16/Interior/SectorSupply}

\subsubsection{One function evaluated at two very different points}

In both additive models there is a physical coordinate $v$.
It ranges from $q$ to the solution $v_+$ of $\chi(v_+)=P$.
Table~\ref{tab:endkey} lists the notation for the three
comparisons we need.
\begin{table}[!ht]
\begin{symbols}{Endpoints and rates in this section}
$q,\ v_+$ & Inner and outer physical endpoints.\\
$w=\chi(v)$ & Corrected coordinate $v+\delta q\log(v/q)$.\\
$P=p_+=q+L$ & Outer corrected endpoint. The corrected length is $L$.\\
$\alpha=L/q$ & Relative length, which decides which proof applies.\\
$r,\ s$ & Indices of the leading nodes of $L,q$ when they diverge.\\
$U_r,\ R_r$ & Modulus and real part of $z_r$ on the complex test.\\
$\omega$ & A common unit for the finitely many rational powers and rates.\\
$\sigma$ & Sign of the imaginary test height. It chooses a sector.\\
$\Pi,\ \Pi_0$ & Change in $w$ on an end segment of the contour, and its real part.\\
$b,\ b_0$ & Lower bounds for $D_\sigma(v)=\Re v+\sigma\Im v$ and for the real $q$.\\
$\vartheta,\ \tau_p$ & Fixed cutoff fraction and independent logarithm of the cutoff size at node $p$.\\
$c(p),\ d$ & Leading indices of $\log z_p$ and $\log(P/q)$, respectively.\\
$H,D,J$ & Nonnegative kernel indices of Definition~\ref{t:kernel}. They give degree $H-D+J$.\\
$H_i,\ H_j^\sigma(x)$ & Growth scale on a test, and coefficient of order $j$ in the endpoint equation.\\
$B_{\rm in}, B_{\rm out}$ & Weights in the summability estimates for the input and output terms.\\
$\mathcal D_\epsilon,\ \mathcal L_q$ & Differential operator for the simple root, and the logarithm $\log v-\log q$ for the annulus.\\
$\zeta,\ x_*,\ x_m$ & Initial state, exact final state and coefficient of order $m$ of its expansion.\\
$A_0,\ A_1$ & Base threshold for the side parameter, and a possibly larger one for a specified order on a whole flank.\\
$a,\ a_j$ & Rate in the endpoint equation or in a kernel equation, and layer amplitude. In a kernel expansion $a_j$ is the coefficient of $v^{\theta-j}$.\\
$B,\ B_\alpha$ & Smallness exponent in \eqref{t:absolute-reserve} and bound for one kernel. In Lemma~\ref{t:recover}, $B$ is a signed factor.\\
$C,\ C_N$ & Constants in bounds, the latter allowed to depend on $N$. In \eqref{t:hprimitive}, $C$ is the kernel to be integrated.\\
$G,\ M$ & $G$ solves the opening example and denotes a clean factor in Lemma~\ref{t:recover}. $M=H+D+J$ for a kernel. In Lemma~\ref{t:lowercut} it is a cutoff size.\\
\end{symbols}
\caption{Notation for both additive passages. The shorter guides in
Sections~\ref{t:match} and~\ref{t:absfirst} give the indices used
in matching the two ends and in constructing a first integral.}
\label{tab:endkey}
\end{table}

Here $q$ always denotes the inner endpoint. The number
of nodes will not be denoted by $q$ in this section.
The ratio $L/q$ decides whether one can rescale to a
compact interval. The ratio $R_r/U_r$ decides when a
small remainder beats every prescribed exponential
order. Finally the distance from the two ends decides
which of the layers in the equation can still be large.

To see why both ends matter, take
$\epsilon=1,\ \delta=0$ in Definition~\ref{t:addroot}
and a single forcing $a_{\rm f}q/v$ inside $\widetilde f$.
In the $v$ variable the equation and its solution read
\[
 \frac{dz}{dv}=-z+\frac{a_{\rm f}q}{v^2},\qquad
 z(P)=e^{-L}z(q)+a_{\rm f}q\big(G(P)-e^{-L}G(q)\big),
 \quad P=q+L,
\]
where $G'+G=1/v^2$. The second formula follows by
subtracting the particular solution $a_{\rm f}q G(v)$.
The formal inverse-power solution is
\[
         \frac{1}{v^2}+\frac{2!}{v^3}
                    +\frac{3!}{v^4}+\cdots .
\]
Indeed differentiation of each term cancels the next.
This series diverges. Solutions $G$ on two sectors may
differ on their overlap by $C e^{-v}$, invisible to the
series along the positive ray. Yet the ambiguity in the
endpoint formula is exactly zero, since
$e^{-P}-e^{-L}e^{-q}=0$.

This ambiguity of a sectorial solution across a common ray
is an instance of the \emph{Stokes phenomenon}. For the
classical theory of sectorial solutions and changes of
coordinates see \cite{Wasow,HKM,Martinet}.
Expansions in both inner and outer variables are
treated in \cite{FS}. Here we must control an error even after collecting
every term with a specified endpoint exponential.

This calculation explains the organisation of Section~\ref{j:absolute}.
When $P/q$ is large, $q$ may even stay finite. We need
an actual sectorial function at $q$ and accurate
expansion estimates at $P$, with compatible choices.
Section~\ref{t:contour} constructs the integration
operators that give these functions. Section~\ref{t:match} explains how to
use the same functions at both ends.
Section~\ref{t:absbuild} constructs the analogue of
$z-a_{\rm f}qG(v)$ for the nonlinear equations. We first
dispose of the case in which $P/q$ stays bounded.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[
 box/.style={align=center,font=\small,text width=5.7cm,
   draw=Stone,inner sep=4pt,minimum height=13mm},
 wide/.style={box,text width=10.2cm},
 endpointArrow/.style={semithick,Stone,-{Stealth[length=2.1mm]}}]
 \node[box] (path) at (-3.4,6.3)
    {One contour for the actual solution\\Lemma~\ref{t:contlaw}};
 \node[box] (kernel) at (3.4,6.3)
    {Sectorial integration and its errors\\Lemma~\ref{t:kops}};
 \node[wide] (both) at (0,4.3)
    {Use the same kernels at both ends. Expand at $v_+$.
     At $q$ use the actual sum if $q$ is bounded.
     If $q$ diverges, expand there too.\\
     Lemmas~\ref{t:arguments}, \ref{t:lowercut} and~\ref{t:matched}};
 \node[box] (root) at (-3.4,2.15)
    {Simple root. Decay of a coordinate\\Proposition~\ref{t:stablecoord}};
 \node[box] (ann) at (3.4,2.15)
    {Annulus. Approximate first integral\\Proposition~\ref{t:firstintegral}};
 \node[wide] (recover) at (0,0)
    {Check the bounds on the coefficients and identify the two limits
     on real inputs. Solve for the final state by Lemma~\ref{t:recover}
     in the proof of Proposition~\ref{t:sectoruniform}.};
 \draw[endpointArrow] (path.south)--([xshift=-3.4cm]both.north);
 \draw[endpointArrow] (kernel.south)--([xshift=3.4cm]both.north);
 \draw[endpointArrow] ([xshift=-3.4cm]both.south)--(root.north);
 \draw[endpointArrow] ([xshift=3.4cm]both.south)--(ann.north);
 \draw[endpointArrow] (root.south)--([xshift=-3.4cm]recover.north);
 \draw[endpointArrow] (ann.south)--([xshift=3.4cm]recover.north);
\end{tikzpicture}
\caption{The proof when $L/q\to\infty$. Follow the branch
for the model in question. The two branches produce
different equations for the endpoint. Both are solved
by the same lemma. Bounded $L/q$ is treated separately
in Proposition~\ref{t:boundedcase}.}
\label{fig:absproof}
\end{figure}

\subsubsection{When the relative length stays bounded}\label{t:boundedrel}

\begin{proposition}[Bounded relative length]\label{t:boundedcase}
Take a selection as in Definition~\ref{t:selection} for
either additive model. Suppose $L/q$ is bounded on the
selected sequence. There is a total complex
representative $E_x^{\mathbb C}$ satisfying the
local holomorphy and real agreement conditions
\eqref{t:realholo} and~\eqref{t:realshift}. Its shifted
function $\mathcal E_x$ in \eqref{t:shifted} is a
uniform action (Definition~\ref{a:uniform}). It has the estimates {\rm(Q)} and {\rm(U1)--(U5)} of
Definition~\ref{a:jointaction} for all the increments
in \eqref{t:offset}.
The real amplitude, initial-state and parameter restrictions
can be chosen from the model alone, before any upper bound
for $L/q$ is known. The conclusion holds on every further
restriction in Definition~\ref{t:boxes}.
\end{proposition}
\begin{proof}
We make two choices in a particular order. First we
choose one formula in the physical slots. The number
of short maps in it will depend only on the original
selection. Then we construct its tree on an arbitrary
receiving layout. Put $\alpha=L/q$ after displacement
of the clocks. We first treat $\alpha$ as a separate
ordinary input.

Throughout the proof the original real clock limits
and ratios hold on the product filter in
\eqref{t:realshift}. Indeed a bounded input is ordinary.
For divergent clocks, Lemma~\ref{s:stable} gives the
same leading-node comparisons for any sequence of
ordinary inputs tending to the centre at late free
anchors. If a product-filter estimate failed, we
could violate it with anchor indices at least $n$
and ordinary inputs within $1/n$ of the centre for
each $n$. This would contradict those comparisons.

If $q$ stays bounded then $L$ does too. Both are ordinary and
the assertion is Proposition~\ref{t:bounded}. Otherwise write
$q$ as its leading node times a unit by
Lemma~\ref{t:lowerclock}. If $L$ has the same leader the quotient
is a quotient of units. If it has a slower leader the quotient
has in addition a positive monomial factor. If $L$ is
ordinary use $L$ times the reciprocal of $q$. Thus $\alpha$
has a convergent expansion with finite limit $\alpha_0\ge0$,
independent of the shifts of divergent clocks. The reciprocal
of $q$ tends to zero. In each formula the denominator unit
stays away from zero on a small ordinary polydisc.
Define the quotient everywhere, setting it to zero
when $q=0$. Fix any faithful map of Definition~\ref{a:rate},
any allowed background germs on the receiving layout
and their centre. Take the independent increments
of \eqref{t:offset}, including those of the node slots.
Recompute the units using the new backgrounds.
The clock leaders are dependent, so their rows are
carried unchanged, with zeros at the unused indices.
Their leading coefficients and the limit $\alpha_0$
are unchanged. We use no condition on the images of
free nodes or on the new anchors. At the fastest level the root is the quotient
$(p_+-q)/q$ of the displaced physical reads.
Two evaluations with the same physical inputs
therefore give the same value. In the lower
formulas, the displacements of divergent clocks occur
divided by their leading nodes. The resulting limits
are unchanged even if the backgrounds change. Each lower formula uses holomorphic operations
on the ordinary arguments, shifts and monomials
with positive exponents.
Lemmas~\ref{a:elementary} and~\ref{a:smoothclosure}(1)
give the estimates for these
lower formulas with all increments included. The unit
factorizations of $p_+$ and $q$ use the equations
for the unshifted dependent nodes. We must also
differentiate where those equations are not imposed.
At a late tested point $|q|$ is comparable to
the modulus of its leading node. Varying the
independent slots on bounded discs changes each
physical read by a bounded amount. Hence $q$
stays away from zero there and $|(p_+-q)/q|$
stays bounded. Cauchy's inequalities on smaller
discs bound every mixed derivative of the quotient. Together
these facts give the criterion of
Definition~\ref{a:jointaction}, by Lemma~\ref{t:total}.
The finite list of monomials to be estimated is the
same on every moving test of this receiving layout.

\focus{An equation regular at $\alpha=0$.}
Measure elapsed time $t\in[0,1]$ in the corrected coordinate.
Write $\chi(v)=q+L\tau$, with $\tau=t$ in increasing and
$\tau=1-t$ in decreasing traversal. For $S=v/q$ this gives
\[
           S+\delta\log S=1+\alpha\tau .
\]
For real $L\ge0$ on this interval $S\ge1$ and $1+\delta/S\ge1/2$.
The identity $d\chi=(v+\delta q)\,d\log v$ now gives
the simple-root equation
\[
 z'=-Lz+\epsilon\frac{\alpha}{S+\delta}\widetilde f(p,u,z).
\]
For the annulus the equation and its fast arguments become
\[
 z'=L\frac{S}{S+\delta}\widetilde f((p,v^{\rm slow}),u,z),
 \qquad
 u_j=a_j\left(\frac{S}{1+e_j\alpha}\right)^{\beta_j}
                       E_{e_j,4r_j L}(t).
\]
The slow layers use $S^{-s}$ or $(S/(1+\alpha))^s$.

If $L$ is bounded and $q$ diverges then $\alpha_0=0$.
At $\alpha=0$ we have $S=1$. The first equation has
solution $z(t)=e^{-Lt}\zeta$. In the second, the
coefficient is $L/(1+\delta)$ and the fast-layer powers
are one. Its total change in the state is bounded,
until first exit, by
$2C\sum_j|a_j|/(4r_j)$, using
$L\int_0^1 E_{e_j,4r_jL}\,dt\le1/(4r_j)$.
At $(L,\alpha)=(0,0)$ both fields vanish. Small real data therefore
leave a strict state margin, independently of the finite
limit of $L$. Local analytic dependence along the compact
solution arc gives an ordinary holomorphic function of
$L,\alpha,\delta$ and the other slots, including at
$\alpha=L=0$. Fix this ordinary function on a
neighbourhood of the limiting inputs and put it equal
to zero elsewhere. Composing it with the total
quotient gives the desired function of the physical
slots. It agrees locally with the real endpoint by
the change of time just derived. To see this also
at the boundary $L=0$, solve for $S$ near $1$.
For small negative $L$ we still have $S>1/2$
on the whole interval. For $L\ne0$ the same
reparametrization works on this branch, with
the signed exponentials of Definition~\ref{t:addann}
in the annulus. At $L=0$ both parametrizations
give the constant solution $z=\zeta$.
Since $q\ne0$ there, the quotient and the composite are holomorphic on a complex
neighbourhood. This proves \eqref{t:realholo} and
\eqref{t:realshift} in this case. Apply
Corollary~\ref{a:elementaction} and
Lemma~\ref{a:composeaction} on moving tests.
Lemma~\ref{a:smoothclosure} gives the
supplementary smooth estimates.

\focus{A complex neighbourhood for each short equation.}
Suppose now that $L$ diverges. Choose an integer $n$ with
$\Delta_t=1/n$ and $\Delta_t(1+\alpha_0)<1/100$. Subdivide the interval
into $n$ equal pieces. At either real end $\tau_*$ of a piece let
$S_*=S(\tau_*)$. For $S=S_*(1+\xi)$ the equation is
\[
 (1+\delta/S_*)\xi
 = \alpha(\tau-\tau_*)/S_*
    -(\delta/S_*)\,[\log(1+\xi)-\xi] .
\]
First use the real limiting data. On the complex tube of
width $1/4$ in the rescaled time of the piece,
$|\tau-\tau_*|\le 2\Delta_t$. Following division by $1+\delta/S_*$,
the first term has modulus at most $4/100$ and the second
has Lipschitz constant at most $1/3$ on $|\xi|\le1/4$.
Indeed $|(\log(1+\xi)-\xi)'|\le1/3$ there and
$|\delta|/(S_*+\delta)\le1$. Thus the disc maps strictly
inside itself and the contraction gives a holomorphic solution.
Each $S_*$ extends holomorphically by the implicit function
theorem. Since there are only $2n$ choices of ends, one
neighbourhood of the limiting $\alpha,\delta$ works for
all pieces, with Lipschitz constant $<1/2$ and strict
disc inclusion. The neighbourhood may shrink with
$\alpha_0$; the bounds on $S/S_*$ and its inverse are
absolute. Uniqueness makes the solutions agree across
the overlaps.

\focus{Small data independent of the subdivision.}
On the real interval $S_*\ge1$ and
$S_* /(1+\alpha)\le e$ by \eqref{t:amplitudebound}.
On the tubes the slow powers are therefore bounded by
constants depending only on their exponents, after a
further shrink in $\alpha,\delta$. The same is true of
$S/(S+\delta)$ and $\Delta_t\alpha/(S+\delta)$. For the annulus, $t=\tau$.
Choose the left endpoint $t_*$ of the piece if
$e_j=0$ and the right endpoint if $e_j=1$. Then put
\[
 a'_j=a_j\left(\frac{S(t_*)}{1+e_j\alpha}\right)^{\beta_j}
                           e^{-4r_j d_{e_j}(t_*) L}.
\]
The remaining factor of this layer is $(S/S_*)^{\beta_j}$
times an exponential with rate $4r_j\Delta_t L$ in the rescaled time.
Although the first power in $a'_j$ need not be bounded
independently of $\alpha_0$, the \emph{product} at real
samples is bounded by $e^{|\beta_j|}|a_j|$ by \eqref{t:amplitudebound}. Its limiting value has
the same bound. If $d_{e_j}(t_*)=0$ the exponential
is one. Otherwise its exponent is a negative multiple
of the divergent $L$, so it is a positive monomial
times an ordinary factor, including every shift.
By Corollary~\ref{a:elementaction} and
Lemma~\ref{a:composeaction}, $a'_j$ is a uniform action.
Lemma~\ref{a:smoothclosure} supplies the smooth
estimates for the same scaled amplitude.

In the simple-root case Proposition~\ref{t:stablelaw}
applies with $Q=\Delta_tL$. The forcing and its first two state
derivatives on a smaller disc are bounded by constants
independent of $n$, by the tube bounds and Cauchy's
inequality. In the annulus choose $\omega>0$ with
$4r_j/\omega$ positive integers. Apply
Proposition~\ref{t:layerlaw} with $Q=\omega \Delta_tL$.
On its phase domain the integer powers cost at most
$2^{4r_j/\omega}$. The field divided by $Q$ and its first
state derivative are bounded by a constant times
$\sum_j|a'_j|$. This follows by integration in the fast
slots, since the field and its state derivative vanish
when those slots are zero. Choose the real amplitudes
small enough for these tube bounds and both propositions.
Choose them and the entering state also so that the
\emph{whole real trajectory} is strictly inside the
permitted input-state disc of either proposition, using
Proposition~\ref{t:domains}. We have used no bound on $n$
in any of these choices. All strict bounds persist on
smaller initial-state, parameter and amplitude boxes.

\focus{Verification of uniform action.}
Regard the entering state, the ratio and the new
amplitudes as independent ordinary slots of each
short map. Use the total function of these slots and the short
clock supplied by Proposition~\ref{t:single}.
In particular we need values of $S(t_*)$ at the
subdivision points and the powers used to compute
$a'_j$. For each such function of $\alpha,\delta$
use its holomorphic representative near the
ordinary centre and give it value zero elsewhere. Start at the
given initial state and evaluate the short maps in
order. This defines the promised total function
$E_x^{\mathbb C}$ of the physical slots. Near the
original late inputs the factors come from the same
change of time and the short maps give consecutive
pieces of the real flow. This remains true in an
open neighbourhood of each late real input by
continuity of the successive states, the strict
margins and uniqueness on each piece. This gives
\eqref{t:realshift} for all the physical increments.
For \eqref{t:realholo}, each amplitude and each short
map is holomorphic near its own real input. Starting
at the first piece, shrink the complex neighbourhood
of the physical input so that the output lies in the
domain of the next piece. There are only $n$ pieces.
Their composition gives the germ of $E_x^{\mathbb C}$.
The bound on the whole
trajectory leaves the limiting entering state
strictly inside the next state disc.

At each of the $n$ pieces use
Lemma~\ref{a:composeaction} on moving tests and
Lemma~\ref{a:smoothclosure} on smooth sequence tests. Here the short-map roots used in the
substitution are actual analytic evaluations near
each late point in the fastest zone of either kind
of test. The independent slots of the next short
map can vary in a fixed smaller closed polydisc
around their limiting values. Use its distinguished
boundary for the Cauchy integrals. By (U5) for the
preceding pieces the substituted values eventually
lie inside. Cauchy's formula thus gives the actual
composite on a neighbourhood of each such point,
also with independent shifts. We can take the
total composite as the root everywhere (U1). Substitution in the common trees
preserves the independent jets and both transition
estimates (U2)--(U4). Substitution of the limits gives
the new limit (U5). For (Q) take common subdiscs
and the largest of the finitely many base
thresholds. Choices involving $n$ use only
$\alpha_0$. In particular a change of filter or a
new dependence of an old free node cannot change
the total function or the number of pieces.
\end{proof}

\subsection{The contour for unbounded relative length}\label{t:contour}
\source{Hilbert16/Interior/ContourLeg}
\source{Hilbert16/Interior/ContourProfiles}
\source{Hilbert16/Interior/ContourSector}
\source{Hilbert16/Interior/SectorBeyondG}
\source{Hilbert16/Interior/SectorBeyondH}
\source{Hilbert16/Interior/SectorCone}
\source{Hilbert16/Interior/SectorFlight}
\source{Hilbert16/Interior/SectorFrozen}

Assume henceforth \(L/q\to+\infty\). Write \(P=p_+=q+L\),
so \(P\) has the same leading index \(r\) and coefficient
\(\rho>0\) as \(L\). Use \(s\) for the leading index of
\(q\) if it diverges. Then \(s<r\). A bounded \(q\) is
ordinary and its real centre is at least \(b_0\).
The outer endpoint escapes at level $r$. If $q$ is
finite, an inverse-power expansion there is of no
use, however far the outer endpoint travels. If $q$
diverges, its inverse powers become small at a
different level. In both cases the physical endpoint
is still defined by one and the same contour.

On changing to the physical variable \(v\), the two equations
become
\begin{align}
 \frac{dz}{dv}&=-\epsilon(1+\delta q/v)z+
              v^{-1}\widetilde f(p,u,z),\label{t:gphysical}\\
 \frac{dz}{dv}&=\widetilde f((p,v^{\rm slow}),u,z).
                                               \label{t:hphysical}
\end{align}
For \(\epsilon=-1\) in \eqref{t:gphysical} start at \(v_+\)
and finish at \(q\). The paths in the rest of this section
are parametrized in increasing order and traversed in
reverse in that case. We use principal logarithms of
individual arguments and their differences for logarithms
of ratios. For real \(\beta\) this convention gives
\(\big|\exp(\beta(\log v-\log q))\big|=(|v|/|q|)^\beta\)
exactly, and likewise for the other real powers.

The middle leg of the path can be much longer than \(\Re L\).
We first move far enough in the direction of increasing real
part to make each left fast layer integrable on this long leg.
We leave the same distance at the other end for the right
layers. We choose this distance holomorphically in the
physical length, as follows.

Choose \(\omega>0\) with \(\omega^{-1}\in\mathbb N\), making
the rational powers and the fast rates integer multiples
of \(\omega\). For the annulus fix a positive integer \(K_f\) with
\(|\beta_j|\le K_f(4r_j/\omega)\) for each fast layer of
the model. For the simple root there are no fast layers.
Fix \(C_{\rm piv}>0\) according to the model by
\begin{equation}\label{t:pivotchoice}
       C_{\rm piv}=1\quad\text{for the simple root},\qquad
       C_{\rm piv}\,\omega\ge 1+2K_f\quad\text{for the annulus}.
\end{equation}
In particular \(4r_j C_{\rm piv}\ge 1+2|\beta_j|\) for every fast layer.
\begin{construction}[Order of the domain choices]\label{t:restrictions}
The choices for both additive models are made in the
following order.
\begin{enumerate}
\item Fix the model, including all its powers and rates. Choose $\omega,K_f,C_{\rm piv}$ as above, with
$K_f=0$ for the root. Fix
\[
 b=\max(1,12K_f/\omega),\qquad
 b_0>b_{\min}:=\max\bigl(4b,\ 1,\ \max_j|\beta_j|/r_j\bigr),
\]
omitting the last maximum if there are no fast layers.
The real model domain uses $b_0$ as its lower bound
for $q$. For the contour estimates it suffices that
a real $q$ is greater than $b_{\min}$. The strict
gap allows variation about an ordinary limit $q=b_0$.
Choose the kernel constants $C\ge4/\omega$ and
$k\ge100C$ of Definition~\ref{t:kernel}.
\item Fix a finite input bound $B_{\rm in}$ in
\eqref{t:absolute-reserve}. How large it must be is
proved in Section~\ref{t:absroot} for the root and
Lemma~\ref{t:cost} for the annulus. It only uses the
rates, powers and constants of step~1. Next choose the
constant state rescaling. In an old state disc of radius
$R_z$, write the old state as $\lambda z$ with
$0<\lambda e^{B_{\rm in}}<R_z/2$. The weighted sum
over state degrees now converges. The forcing has at
least one amplitude in every monomial, so shrinking
those amplitudes absorbs the factor $1/\lambda$ in
the new equation. Take
$\delta_0<e^{-2B_{\rm in}}/2$ small enough for the
inverse in Lemma~\ref{t:contlaw}. Take strict real
state, parameter and amplitude margins for that lemma
and \eqref{t:absolute-reserve}. The real restriction
is complete at this point.
\item For the selection, fix the function of the
physical slots specified below. For each faithful map,
receiving layout and choice of background germs, fix
ordinary and shift discs inside the margins. Choose
the base threshold $A_0$ and the constants in
the smooth cutoffs. Lemma~\ref{t:matched} explains
how to reduce a cutoff constant to accommodate a large
ordinary unit without increasing $B_{\rm in}$.
\item Only now take moving tests, or the smooth inputs
used at sites. Given a finite request, choose the expansion order
$N$ and eventual bounds. A higher requested precision
on a whole flank can require a larger side parameter.
No request changes choices 1--3.
\end{enumerate}
\end{construction}

On the zone of $r$ and all higher zones,
use the principal logarithm and set
\[
     \Pi=C_{\rm piv}\log L,\qquad \Pi_0=\Re \Pi=C_{\rm piv}\log|L|.
\]
In the corrected coordinate \(w=\chi(v)\) use the polygon
\begin{equation}\label{t:path}
 q,\qquad q+\Pi,\qquad P-\Pi,\qquad P .
\end{equation}
Let \(\sigma=1\) or \(-1\) be the sign of
the imaginary part of the complex test time, using either sign at zero, and set
\(D_\sigma(v)=\Re v+\sigma\Im v\).
For the fixed $b$ in Construction~\ref{t:restrictions}, define
\[
 \Omega_\sigma=\{v:D_\sigma(v)>b,\ |v|<4D_\sigma(v)\}.
\]
Each domain is the intersection of an open cone with a half-plane.
It is convex and avoids the cut of the principal logarithm.
Both domains contain the ray $(b,\infty)$.
\begin{localfigure}
\begin{tikzpicture}[x=.94cm,y=.94cm,>=Stealth,font=\small]
 \begin{scope}
  \clip (-1.65,-2.1) rectangle (4.45,2.1);
  \foreach \sgn/\tone in {1/Jade,-1/Ochre}{
    \begin{scope}[yscale=\sgn]
       \clip (-4,4.72)--(6,-5.28)--(6,5)--(-4,5)--cycle;
       \fill[\tone,opacity=.22] (0,0)--(-34.82:8)
        arc[start angle=-34.82,end angle=124.82,radius=8]--cycle;
       \draw[\tone,thick] (-34.82:8)--(0,0)--(124.82:8);
    \end{scope}
    \draw[\tone,thick,yscale=\sgn] (-1.642,2.362)--(2.362,-1.642);
  }
 \end{scope}
 \draw[->,black!65] (-1.85,0)--(4.9,0) node[right] {$\Re v$};
 \draw[->,black!65] (0,-2.35)--(0,2.35) node[above] {$\Im v$};
 \node[Jade] at (.95,1.35) {$\Omega_+$};
 \node[Ochre] at (.95,-1.35) {$\Omega_-$};
 \node at (3,.48) {both};
 \fill[white,draw=Ink] (.72,0) circle (2pt);
 \node[below] at (.72,-.05) {$b$};
 \node[align=left,text width=4.6cm] at (8.6,0)
  {The straight cuts through $b$ enforce $D_\sigma(v)>b$.\\[6pt]
   The rays enforce $|v|<4D_\sigma(v)$. Both sectors continue beyond the picture.};
\end{tikzpicture}
\caption{The two domains in the physical $v$-plane.
All real endpoints in this construction lie in the overlap.
We keep the same sign along an entire contour.}\label{fig:sectors}
\end{localfigure}

\begin{localfigure}
\begin{tikzpicture}[line cap=round,line join=round,>=Stealth,font=\small]
 \coordinate (a) at (0,0);
 \coordinate (b) at (1.85,.014);
 \coordinate (c) at (8.5,1.95);
 \coordinate (d) at (10.35,1.964);
 \draw[thick,Ochre] (a)--(b) (c)--(d);
 \draw[thick,Jade] (b)--(c) node[midway,above=3pt,sloped] {$L-2\Pi$};
 \draw[->,thick,Ochre] (a)--(.98,.007);
 \draw[->,thick,Ochre] (c)--(9.48,1.957);
 \draw[->,thick,Jade] (b)--(5.175,.982);
 \foreach \pt in {a,b,c,d} \fill[Stone] (\pt) circle (1.5pt);
 \node[below] at (a) {$q$};
 \node[below] at (b) {$q+\Pi$};
 \node[above] at (c) {$P-\Pi$};
 \node[above] at (d) {$P$};
 \node[above,Ochre] at (.93,.01) {$\Pi$};
 \node[below,Ochre] at (9.43,1.95) {$\Pi$};
\end{tikzpicture}
\caption{The path in the corrected coordinate, with the two short
segments enlarged. The arrows show increasing real part. The
equation can be traversed in either direction as required by the model.}
\label{fig:pivot}
\end{localfigure}

Why is a logarithmic displacement enough? On the middle
segment of Figure~\ref{fig:pivot}, a fast layer from
either end has already acquired a decay factor
$e^{-4r_j\Pi_0}=|L|^{-4r_j C_{\rm piv}}$. This pays for a power
$|L|^{|\beta_j|}$ and for the length $O(|L|)$ of
that segment. The two short segments let us integrate
the layer near its own endpoint. The proof below
checks that the state stays in its analytic domain
through all three segments.

\focus{Fixing the function before choosing any tests.}
The polygon \eqref{t:path} uses just $P,q$. Use principal
logarithms and traverse the polygon in the model's
orientation. At each point $w$ take the unique inverse
$v=w(1+\xi_v)$ in $|\xi_v|\le1/16$ from the contraction
in the proof below. Use this prescription on the open set
where the logarithms are defined, the contraction maps
that disc strictly inside itself with Lipschitz constant
less than one throughout the polygon, and the solution
stays inside the analytic domains of the field and the
chosen state disc. These are open conditions by compactness
of the legs and continuous dependence of the solution.
Return the final state in the original units. Return zero
on the rest of the input space. This defines
$E_x^{\mathbb C}$ in \eqref{t:shifted}.
Neither a sector sign nor a receiving layout occurs
in the prescription. To use it we have to prove
that the tested inputs, including their displacements,
eventually lie in the open set.

\begin{lemma}[Logarithmic contour]\label{t:contlaw}
Fix either model, its orientation and the constants
$\omega,K_f,C_{\rm piv},b,b_0$ of
Construction~\ref{t:restrictions}. For every sufficiently
small state disc there are a $\delta_0>0$ and real
parameter, amplitude and initial-state boxes depending
only on the model and disc. Suppose that
\begin{enumerate}[label=(\alph*)]
\item $L/q\to\infty$ for a selection of
Definition~\ref{t:selection}. The clock $L$ has
leader $r$ and leading coefficient $\rho>0$.
Either $q$ has leader $s<r$ or $q$ is ordinary
with real centre at least $b_0$.
\item At the original real samples, the state,
parameters and amplitudes have limits in the closures
of the chosen boxes, and $|\delta|\le\delta_0$.
\end{enumerate}
The test inputs include the separate complex
increment of each physical argument in \eqref{t:offset}.
Fix any faithful rate map and analytic backgrounds
as in Definition~\ref{a:uniform}. From here on $r,s$ denote the
images of the original indices and the rows are
those of the receiving layout. There are polydiscs
about the ordinary centre and zero displacement
and a base threshold $A_0$ such that
for every $A_{\rm sd}\ge A_0$ the conclusions below
hold on the whole zones at levels $i\ge r$.
For every moving family and input of
Definition~\ref{a:bandinputs}, the conclusions
hold eventually from the starting times $d_\nu$
(stage zero). The upper bound on the side power
can be arbitrarily large. For the smooth inputs
of Definition~\ref{a:inputs}, use both the family
estimate (F) and the individual-ray estimate (I)
of Definition~\ref{a:request}, with fixed profile
bounds. Both assertions are uniform on smaller
compact subsets of the polydiscs.
\begin{enumerate}[label=(\roman*)]
\item Along \eqref{t:path}, $\Re w$ is strictly increasing.
At arclength $l$ from $q$ the branch of $\chi^{-1}$
starting at $q$ satisfies
\[
  |v/w-1|\le1/16,\qquad |dv/dw|\le2,\qquad
  D_\sigma(v)\ge 0.8(|q|+l).
\]
The inverse path lies in $\Omega_\sigma$.
Let $\ell_j(v)$ denote the time-dependent factor
of layer $j$, whose amplitude is $a_j$. On the inverse
path the following integrals are bounded independently
of its length:
\[
 \int |\ell_j(v)|\,|dv/v|\quad\text{for a slow layer},
 \qquad
 \int |\ell_j(v)|\,|dv|\quad\text{for a fast layer}.
\]
\item In the prescribed orientation the whole solution
stays in the chosen disc. In particular, with the
rescaling of Construction~\ref{t:restrictions} and
the disc $|z|<1/4$, the final value $x_*$ has
$|x_*|<1/4$.
\item The endpoint $x_*$ is holomorphic jointly
in the independent inputs on balls of radius $e^{-R_i}$
about the shifted inputs, after restricting to smaller
compact subsets of the ordinary and shift polydiscs.
The germs agree wherever the physical inputs coincide,
including for opposite signs. On real inputs both
signs give the real endpoint in the prescribed
orientation. More precisely, for the fixed model, constants
and strict bounds on the bounded physical inputs, there
is a constant $L_0>1$ such that for all real $q>b_{\min}$
and $L/q>L_0/b_{\min}$ both signs give this same
endpoint and the state satisfies (ii). Here $b_{\min}$ is from
Construction~\ref{t:restrictions}. No test path is
required for the real assertion.
\end{enumerate}
\end{lemma}
\begin{proof}
For moving tests use the geometry of
Lemma~\ref{a:exactgeo}, and for smooth inputs
Proposition~\ref{a:nesting} and Corollary~\ref{a:linearangle}.
Apply Lemma~\ref{t:enlarge} in both cases. Choose the base threshold for
\(A_{\rm sd}\) so that \(\Re L\ge\rho R_r/2\) and similarly for
divergent \(q\), with room. This uses the bounds for the
lower terms of the two clocks on the \emph{whole} zones.
Then \(|P|\sim |L|\sim\rho U_r,\ |q|=o(|L|)\) and
\(\log(2+|L|)=o(\Re L)\). Consequently
\begin{equation}\label{t:pivotdepth}
  500<\log|L|,\qquad 100\Pi_0<\Re L,\qquad
  |\Im \Pi|\le \Pi_0/100,\qquad |\Pi|\le 2\Pi_0 .
\end{equation}
For the third inequality use \(|\arg L|\le\pi/2\).
No change of \(C_{\rm piv}\) or of the analytic boxes is called
for when \(A_{\rm sd}\) increases.

For \(T=L\) or divergent \(q\), \(T/z_j\) tends to a
positive number at its leading index \(j\).
Since \(\sigma\Im z_j\ge0\), this gives
\(\sigma\Im T\ge-o(|T|)\). If \(\sigma\Im T<0\),
then \(\Re T\sim |T|\) there. Thus
\(\sigma\Im T>-\Re T/250\) eventually.
For ordinary \(q\) impose this inequality for both signs
on a small fixed disc about its positive centre.
These bounds allow independent bounded complex displacements
of the divergent reads. They hold with both signs at height
zero, including after the displacements.

The vectors \(q,\Pi,L-2\Pi\) each have positive real part
and satisfy \(\sigma\Im v\ge-\Re v/100\), by
\eqref{t:pivotdepth}. In particular
\(D_\sigma(v)\ge0.9|v|\) for each of them.
By linearity, if \(l\) is the arclength travelled
from \(q\) in \eqref{t:path}, then
\[
     D_\sigma(w)\ge0.9(|q|+l),\qquad |w|\le|q|+l .
\]
The total length is at most \(|L|+4|\Pi|=O(|P|)\).
Every estimate so far holds with a margin on local
neighbourhoods of the test inputs.

Write \(v=w(1+\xi_v)\). The equation for \(\xi_v\) is
\[
 \xi_v=-\delta(q/w)\{\log w-\log q+\log(1+\xi_v)\}.
\]
The product \((q/w)(\log w-\log q)\) is uniformly
bounded here, since \(|w|\ge c'|q|\) and
\((1+\log t)/t\) is bounded for \(t\ge1\).
For small \(\delta_0\) the right side maps
\(|\xi_v|\le1/16\) strictly inside itself with Lipschitz
constant \(<1/2\), since \(|q/w|\) is bounded.
Its fixed point is holomorphic in \(w,q,\delta\),
by uniform iteration. In this disc
\(\log(w(1+\xi_v))=\log w+\log(1+\xi_v)\) since \(\Re w>0\).
Thus \(dv/dw=(1+\delta q/v)^{-1}\) has modulus
at most 2 after the same restriction. The bounds on
\(D_\sigma(w)\) leave a fixed relative margin for
\(v\) in \(\Omega_\sigma\), since
\(|D_\sigma(v)-D_\sigma(w)|\le\sqrt2|w|/16\).
At \(w=q\) the fixed point is zero, so \(v=q\).
At \(w=P\) it gives \(v=v_+\) and
\begin{equation}\label{t:hunit}
 v_+/P=\Lambda,\qquad
 \Lambda=1-\delta(q/P)(\log P-\log q+\log\Lambda).
\end{equation}
This unit tends to one uniformly since
\((|q|/|P|)\log(|P|/|q|)\to0\) and the imaginary
parts of the principal logarithms are bounded.

In \eqref{t:gphysical} the integrating factor between
ordered points has modulus at most one in the direction
of traversal, because the corrected real part increases.
Each slow layer of order \(a>0\) has uniformly bounded
integral against \(|dv|/|v|\). Indeed \(|v|\asymp |q|+l\)
and the required integrals are bounded by constant
multiples of the integrals of
\[
 \left(\frac{|q|}{|q|+l}\right)^a\frac{dl}{|q|+l},
 \qquad
 \left(\frac{|q|+l}{|P|}\right)^a\frac{dl}{|q|+l}
\]
up to \(C|P|\). This proves the bound on the state
as in Proposition~\ref{t:domains}.

For an annular fast layer let \(Q=q\) or \(P\) be
its base, \(B_Q=\max(|v/Q|,|Q/v|)\), and
\(t_Q=|\Re(w-Q)|\). On the leg adjacent to \(Q\)
the arclength from that end is at most \(2t_Q\)
and \(|dw|\le2|dt_Q|\). There \(B_q\le C(1+t_q)\)
on the first leg, and \(B_P\le C\) on the last since
\(|\Pi|=o(|P|)\). Integration of
\(B_Q^{|\beta_j|}e^{-4r_jt_Q}\) against \(|dv|\)
is bounded on that leg. On the other two legs
\(t_Q\ge \Pi_0,\ B_Q\le C|L|\), so the integral is at most
\[
        C_j |L|^{1+|\beta_j|-4r_j C_{\rm piv}}\le C_j
\]
by \eqref{t:pivotchoice}. The same argument pointwise,
using \(K_f\) and one unit of rate, gives
\begin{equation}\label{t:powerdamp}
         B_Q^{K_f}\exp(-\omega t_Q)\le C,\qquad Q=q,P .
\end{equation}
In particular the modulus of a fast profile before
multiplication by its amplitude is at most
\(C^{4r_j/\omega}\). All slow profiles are bounded.
The bound on \(\widetilde f\) in
Proposition~\ref{t:domains} now gives a uniform strict
state margin by the same first-exit argument on the
three legs. This proves the asserted continuation
and bounds throughout the contour.

Parametrize each leg affinely on \([0,1]\).
Its vertices and velocities depend holomorphically
on the physical slots. Compose the inverse just
constructed with this parametrization and multiply
the physical equation by the resulting \(dv/dt\).
On each closed leg the field is locally holomorphic
in time, state and slots, up to either end. Apply
the finite-disc argument of Proposition~\ref{t:domains}
and compose the three endpoint maps, reversing the
order and direction when required.
For any two tests at the same shifted physical
arguments the pointwise polygon is identical.
The inverse for \(\chi\) is the unique small
solution of the fixed point equation and the
initial state prescribes a single continuation
along that polygon. Thus the representatives
agree on overlaps, including between the two
signs and between different enlargements.
On real inputs the polygon divides the real interval
into three consecutive pieces. The inverse is real by
the iteration and increasing by its derivative formula.
It therefore ends at the \(v_+\) of \eqref{t:clock},
and the continuation gives the required real endpoint.
Choose $L_0>1$ independently of $q$ so that
$2C_{\rm piv}\log L<L$ for every $L>L_0$.
Then $L/q>L_0/b_{\min}$ and $q>b_{\min}$
imply $L>L_0$, so the three real pieces occur
in the stated order. The inverse exists on the
whole real interval: $\chi'(v)=1+\delta q/v\ge
1-\delta_0>0$ for $v\ge q$, and $\chi(v)\to\infty$.
Since $w\ge q$, we also have $q/w\le1$ and
$(q/w)\log(w/q)\le1/e$. Thus the contraction
with the chosen $\delta_0$ works uniformly there,
and its real inverse is the increasing one just
described. The path lies on the positive axis, in
both sectors.
The same real state bound follows from
Proposition~\ref{t:domains} with the strict margins
chosen here. These facts use no equations between nodes.

At levels \(i\ge r\) vary all the independent inputs
in balls of radius \(e^{-R_i}\). The clocks there
are linear in the nodes with holomorphic ordinary
offsets, so the variations of the clocks are
\(O(e^{-R_i})\). All the bounds just proved hold
on these balls. Cauchy's inequality gives the
required jet growth, with exact holomorphic freezing.
\end{proof}

We next construct approximate coordinates of these
two scalar equations. For the first this is a
linearizing coordinate with a correction to the
linear rate. For the second it is a first integral.
The construction uses auxiliary functions of a
single complex variable \(v\). They have the same
inverse-power coefficients for both choices of
\(\sigma\), even though their values need not agree.
The main estimates are given next.

\subsubsection{Sectorial kernels and their inverse-power estimates}\label{t:kernels}
\source{Hilbert16/Transfer/Sector/Kernel}
\source{Hilbert16/Transfer/Sector/Expansion}
\source{Hilbert16/Transfer/Sector/Primitive}

Use the rate unit \(\omega\) of \eqref{t:pivotchoice}.
The constants $C,k,b$ from
Construction~\ref{t:restrictions} remain fixed. In this section write
\(R=D_\sigma(v)\), so \(R/2\le |v|\le4R\).
The three indices are those of the sectorial
estimates in \cite{LeanH}. The formal names
\texttt{high}, \texttt{low} and \texttt{fast}
correspond to $H,D,J$ below. We state the
bounds on the function, its coefficients and
its remainder together so that the change of
each index under integration can be checked.
Use three nonnegative numbers \(H,D,J\), with
\[
 \theta=H-D+J,\quad M=H+D+J,\qquad
 W(R)=(4\max(R,kH))^H(2/R)^D(4R)^J .
\]
Here \(H\) records positive powers which can cause
growth near the inner end, \(D\) negative powers,
and \(J\) positive powers controlled by an
exponential rate difference. All orders used below
are in \(\omega\mathbb Z\).

\begin{definition}[Sectorial kernel of degree $\theta$]\label{t:kernel}
Fix the constants \(C,k,b,\omega\) above. The data are a
sign \(\sigma\), a triple \((H,D,J)\) of nonnegative
numbers with \(\theta=H-D+J\in\omega\mathbb Z\), a
bound \(B\ge0\), a function \(A\) holomorphic on \(\Omega_\sigma\)
and coefficients \(a_j\) for every integer \(j\ge0\).
Require the following inequalities with
\(\mathcal T_j=(C(M+j))^j,\ \mathcal T_0=1\),
\begin{align*}
 |A(v)|&\le B W(R), & |a_j|&\le B \mathcal T_j,\\
 \left|A(v)-\sum_{l<j} a_l v^{\theta-l}\right|
     &\le B W(R) \mathcal T_j(2/R)^j &&(R>k(H+1)).
\end{align*}
Its degree is \(\theta\). Arguments and indices of
\(B,W,\mathcal T\) will be suppressed when fixed.
\end{definition}

\begin{example}[The kernel in the linear passage]\label{t:gkernel}
The source $v^{-2}$ in the equation $G'+G=v^{-2}$
takes $(H,D,J)=(0,2,0)$ and $\theta=-2$. Its coefficient
sequence is $1,0,0,\ldots$ and its kernel bound is one.
For either sign the inverse in the next lemma gives
a kernel $G^\sigma$ with the same indices and coefficients
$1,2!,3!,\ldots$. Its degree specifies the leading
\emph{allowed} power $v^{-2}$. The function itself
has no homogeneity property.
\end{example}
For fixed indices, after removal of $v^\theta$ the
factorial estimates in \eqref{t:nkr} below are of
Gevrey order one. Compare Ramis--Sibuya
\cite{RamSib} on sectorial solutions with exponentially
small differences. Here we must also estimate the
dependence on the three indices as they grow.

\begin{lemma}[Kernel operations]\label{t:kops}
The monomial \(v^\theta\) is a kernel with bound 1.
Kernels multiply with bound \(6B_1 B_2\), adding
their three indices. In this addition some of
the resulting \(J\) may be reallocated to \(H\).
For \(a\in\mathbb R,\ |a|\ge\omega,\ 12J\le b|a|\),
one can solve \(Y'+aY=A\) by a kernel with the
same indices and bound \(C_1 B/|a|\).
If \(J=0\), one can write
\begin{equation}\label{t:euler}
 vY'=A-A_*,\qquad
 A_*=\begin{cases}a_\theta&\theta\in\mathbb N_0,\\
                         0&\text{otherwise}.
       \end{cases}
\end{equation}
Both \(Y\) and the constant function \(A_*\) are
kernels of the same indices, with bound
\(C_2(1+H)B\). For this Euler primitive \(Y\)
the coefficient of \(v^0\) is zero whenever the
expansion includes that power. The coefficients of all outputs
depend only on those of the inputs, with rules
independent of \(\sigma\).
\end{lemma}
\begin{proof}
The monomial estimate follows from the inequalities
on \(|v|\). For products the new weight dominates
the product of the two weights, also after the
allowed reallocation. Denote the remainder after
powers through \(j-1\) by \(E_j\). For a product
of \(A,\widetilde A\) it is
\[
 E_j(A)\widetilde A+
     \sum_{l<j}a_l v^{\theta-l} E_{j-l}(\widetilde A).
\]
The product of the two budgets \(\mathcal T_l,\widetilde{\mathcal T}_{j-l}\)
divided by the combined \(\mathcal T_j\) is at most
\(2^{-l}+2^{-(j-l)}\). Indeed the two bases before
multiplication by \(C\) add to \(M+\widetilde M+j\),
and at least one is at most half the sum. Summing
proves both product estimates.

For the nonzero rate we use a Laplace integral
along a ray, as in Borel--Laplace summation
(see Balser \cite{Balser}). In
this first-order equation the integral acts directly
on the source. Set
\[
 \xi=-1/a+2\sigma\mathrm i/|a|,\qquad
 Y(v)=-\xi\int_0^\infty e^{a \xi t} A(v+\xi t)\,dt .
\]
The ray stays in the sector, with \(R\) increasing
at a rate between \(1/|a|\) and \(3/|a|\).
The upper logarithmic derivative of \(W\) with
respect to \(R\) is at most \(1/k+J/R\).
Therefore \(W\) grows by at most \(e^{t/2}\)
along the ray. The integral converges locally
normally, gives the announced function bound and
solves the equation by differentiation of the
translated integral, or by integration by parts.
Its coefficients obey
\[
 y_0=a_0/a,\qquad
 y_j=(a_j-(\theta-j+1)y_{j-1})/a.
\]
Since \(|\theta-j+1|\mathcal T_{j-1}\le \mathcal T_j/C\), induction
gives \(|y_j|\le 2B \mathcal T_j/|a|\).
For \(j>0\) apply the same integral operator
to \(E_j(A)-(\theta-j+1)y_{j-1}v^{\theta-j}\).
This gives \(E_j(Y)\) exactly by integration by
parts on the polynomial, whose boundary term
at infinity vanishes. The bound follows since
\(R^{-j}\) decreases along the ray.
If the two input functions agree on the sector
overlap, the two outputs there differ by a
multiple of \(e^{-av}\). For \(a<0\) polynomial
growth at positive infinity forces that multiple
to vanish. For \(a>0\) the two outputs can have
the same coefficients and different values.

In \eqref{t:euler} put \(y_l=a_l/(\theta-l)\)
when \(\theta\ne l\), and zero otherwise.
All nonzero denominators have modulus at least
\(\omega\). For any integer \(j>\theta,\ j\ge0\),
set
\[
 Y(v)=\sum_{l<j} y_l v^{\theta-l}
          -\int_1^\infty E_j(A)(tv)\,\frac{dt}{t}.
\]
This is independent of \(j\), by integration of
each decaying power. At large \(R\), the weight
is homogeneous of degree \(\theta\), and the
remainder integral costs at most \(1/(j-\theta)\)
times its prescribed bound for \(A\).
Holomorphy and \eqref{t:euler} follow by local
normal convergence and radial differentiation.
For \(0\le j\le\theta\) take the first integer
\(n>\theta\). Now \(D\le H,\ M\le2H\), and the
ratios of the budgets \(\mathcal T_{l+1}(2/R)^{l+1}\)
to \(\mathcal T_l(2/R)^l\) through \(n\) are at most
\(2e C(M+l+1)/R<1/2\) for \(R>k(H+1)\).
Adding back the powers from \(j\) to \(n-1\)
proves the remaining estimates, also for the
single constant term \(A_*\).

For \(R\le k(H+1)\) move radially out to
\(k(H+1)\). Along this portion \(W\) never exceeds
\(e\) times its initial value, since the increase
of its positive factor is at most
\((1+1/H)^H\) for \(H>0\). This proves the
constant-term bound there. Integrate
\eqref{t:euler} back over a logarithmic length
at most \(\log(k(H+1))\). This proves the claimed
function bound everywhere.
\end{proof}

\subsection{The expansions at the inner and outer endpoints}\label{t:match}
\source{Hilbert16/Transfer/Sector/Rows}
\source{Hilbert16/Transfer/Matched/Read}
\source{Hilbert16/Interior/SectorReleaseAt}
\source{Hilbert16/Interior/SectorFreezeInner}

\subsubsection{The exponential orders and the smaller variables}

There are two successive expansions. First we collect terms
by the power of a small exponential at an endpoint. Then we
expand its coefficient in smaller variables. Here is the
counting rule for the annulus. The \emph{mesh} $\omega$ is
the common rational unit chosen in \eqref{t:pivotchoice}.

\begin{definition}[Common and endpoint charges]\label{t:charge}
Give a term with factor
\[
 E_{lm}(v)=e^{-\omega l(w-q)-\omega m(P-w)},\qquad w=\chi(v),
\]
the ordered pair $(l,m)$ of nonnegative integers. Its
\emph{common charge} is $\min(l,m)$. Its \emph{endpoint charge}
is $m$ at $v=q$ and $l$ at $v=v_+$.
\end{definition}
Indeed if $a=\min(l,m)$ then
$E_{lm}=e^{-\omega aL}E_{l-a,m-a}$. At an endpoint
even the remaining factor can contribute a power of
$e^{-\omega L}$. For example $(l,m)=(3,1)$ gives one
power on the whole contour, one at the inner end and three
at the outer end. In either model the \emph{endpoint
order} means the power of $e^{-aL}$ in the scalar
equation, with $a=\omega$ for the annulus and
$a=1$ for the simple root. For the annulus this
is the endpoint charge just defined. We reserve
the index $j_\alpha$ in \eqref{t:inread} for an
\emph{algebraic} power.

Which quantities, besides $e^{-a L}$, become small?
For $q$ we have two possibilities, and even for
divergent $q$ the order in which the quantities
should be expanded can vary. First separate the
convergent factors from the possibly growing ones.
For the terminology see Definition~\ref{a:convergent}.

\begin{symbols}{From a kernel to a scalar equation (see also Table~\ref{tab:endkey})}
$X_\omega,\Lambda,Y_\omega$ & Two small variables and a unit, defined in \eqref{t:auxact}. The unit is $\Lambda$.\\
$d,\ c(r)$ & Leading index of $\log(P/q)$ and of $\log z_r$, respectively.\\
$(H,D,J),\ \theta$ & Kernel indices and degree $H-D+J$ in Definition~\ref{t:kernel}.\\
$\mathcal T_k,\ T_k$ & Numerical bound in that definition, and the coefficient sum just after \eqref{t:outread}.\\
$R_i,\ H_i$ & Real part of node $i$, and the size governing growth on its zone.\\
$R^\sigma,\mathcal R^\sigma$ & Correction to the decay rate of the stable coordinate, and its integral against $dv/v$.\\
$H_j^\sigma(x)$ & Coefficient at endpoint order $j$ in an equation for the state $x$.\\
\end{symbols}

\begin{lemma}[Three arguments for the endpoint expansions]\label{t:arguments}
Assume the hypotheses of Lemma~\ref{t:contlaw}.
Take the shifted clocks of \eqref{t:offset}
and the rate unit $\omega$ of \eqref{t:pivotchoice}.
Require the logarithmic row of each leading node
to involve only dependent nodes, as supplied by the
logarithm tests of Lemma~\ref{t:split}. Set
\begin{equation}\label{t:auxact}
 X_\omega=\exp(\omega(\log q-\log P)),\qquad
 \Lambda=v_+/P,\qquad Y_\omega=X_\omega\log(v_+/q).
\end{equation}
Use the test ranges, domains and thresholds of
Lemma~\ref{t:contlaw}. Then the following hold.
\begin{enumerate}
\item All three arguments are clean convergent
expressions below $r$. Their limits are $0,1,0$,
respectively.
\item Write $\Delta=A_r-A_s$ for divergent $q$,
$\Delta=A_r$ otherwise. Its last nonzero index $d$
exists and $\Delta_d>0$. For divergent $q$,
$c(r)=\max(d,c(s))$. For ordinary $q$, $c(r)=d$.
\item The four quantities $q,P,X_\omega^{-1},\log(v_+/q)$
have signed convergent expressions below $r$.
Each fixed product of nonnegative integer powers
of them is bounded by a polynomial in $1+|P|$
on the whole zone of $r$.
\end{enumerate}
\end{lemma}
\begin{proof}
In the divergent case write
\[
 P=z_r V,\qquad q=z_s V_0,\qquad
 \Delta=A_r-A_s,\qquad d=\max\{j:\Delta_j\ne0\}.
\]
In the bounded case write \(q=V_0\), use
\(\Delta=A_r\), and omit \(s\) and its background.
The units \(V,V_0\) are convergent expressions with
positive real limits at the centre by \eqref{t:clockunit}. Then
\begin{equation}\label{t:auxratio}
 X_\omega=e^{-\omega\Delta\cdot z}\,\mu,\qquad
 \mu=e^{\omega(h_s-h_r)}(V_0/V)^\omega .
\end{equation}
Why is $\Delta_d>0$? This row is the coefficient of the
nodes in $\log(P/q)$ after removing an ordinary bounded
term. On the original samples $P/q$ tends to infinity.
Thus the last coefficient is positive. A faithful
map transports exactly that row, including its last
nonzero entry. Adding the row
$A_s$ back to $\Delta$ gives $A_r$. No cancellation is
possible at the largest of their last indices, because
both last coefficients are positive. Thus
$c(r)=\max(d,c(s))$ when $q$ diverges, and $c(r)=d$
otherwise. For ordinary $q$ set $h_s=0$ in
\eqref{t:auxratio}. On the zone of $r$ and faster zones the imaginary
parts of the node logarithms are within $o(1)$ of
$[-\pi/2,\pi/2]$ and the unit arguments are small.
Thus the sum of the node and unit logarithms is
already the principal logarithm of the product.
This argument works even for complex background germs. On lower zones we use the
right-hand side of \eqref{t:auxratio} itself. This
avoids taking a new principal logarithm after a larger
node has rotated out of its initial quadrant.

By Lemma~\ref{t:split} for \(L\) and for \(q\),
all positions in \(\Delta\) refer to dependent
nodes. The difference \(\log P-\log q\) is
\(\Delta\cdot z\) plus a convergent unit logarithm
and ordinary backgrounds. Thus
\(X_\omega(\log P-\log q)\) is clean. Indeed each term
\(z_j e^{-\omega\Delta\cdot z}\) for
\(\Delta_j\ne0\) is itself a positive monomial
times an ordinary factor, since \(c(j)<j\le d\).
The same holds with \(X_1\), obtained by setting
\(\omega=1\) in \eqref{t:auxratio}. The implicit function theorem applied
to \eqref{t:hunit} now gives \(\Lambda\) as
a holomorphic function about the limiting
values of these arguments and \(\delta\).
Finally \(Y_\omega=X_\omega(\log P-\log q)+X_\omega\log\Lambda\).
The remaining factors \(q,P,X_\omega^{-1},\log(v_+/q)\)
are signed convergent expressions below \(r\).
Each fixed product of their nonnegative powers
is bounded on the whole zone of \(r\) by a
polynomial in \(1+|P|\). Indeed \(|q|\) stays
away from zero, \(|q/P|\to0\), and the chosen
logarithms have bounded imaginary parts there.
For these four quantities
$\log(1+|P|)=o(R_r)$ proves subexponential growth
at level $r$. For a general signed monomial in
slower nodes we only have a bound
$C\exp(C\sum_{k<r} R_k)$. The difference matters
on the outer flank, where $\sum_{k<r} R_k$
need not be $o(R_r)$.
All these computations allow bounded complex
shifts of the two physical clocks.

In each convergent expression above, the
arguments tending to zero are monomials with
lexicographically positive exponents. Call the finite
list of those monomials the \emph{generators} for
the expression. Include the ones used in dividing
by the two units. Increase the base threshold $A_0$
of Lemma~\ref{t:contlaw} once for this whole list.
If \(a\) is one of the exponent
vectors with last nonzero entry \(a_l>0\), require
\(\Re(a\cdot z)\ge a_l R_l/2\) throughout
the zone of \(l\). For instance, if a lower row
uses $U_p$ from the identity
$z_p=\exp(A_p\cdot z+h_p)$, include $A_p$ in this
finite list of exponent vectors. The index $l$
for that vector is $c(p)$. For $A_p$ use
relative tolerance $1/4$ in Lemma~\ref{t:enlarge}.
The remaining quarter absorbs the bounded $\Re h_p$
since $R_{c(p)}\to\infty$. This gives
$\log U_p\ge A_{p,c(p)}R_{c(p)}/2$. Take the maximum of
the finitely many thresholds from Lemma~\ref{t:enlarge}. The
inequalities then hold at every allowed perturbed
input. This base threshold works for all powers
of the generators, since taking a power multiplies
both sides of the logarithmic inequality by the
same number. At an exact cutoff, discarding finitely
many higher exponents on a whole flank may call
for a larger threshold by Lemma~\ref{a:budget}.
\end{proof}
\begin{localfigure}
\begin{tikzpicture}[>=Stealth,font=\small,
 levelbox/.style={text width=2.8cm,align=center,rounded corners=2pt,
                  minimum height=1.04cm,draw=Jade,fill=Jade!5},
 slowArrow/.style={->,thick,Stone}]
 \node[levelbox] (top) at (0,0) {Level $r$\\Both endpoints};
 \node[levelbox] (atD) at (4.65,1.02) {Level $d$\\Expand $X_\omega$};
 \node[levelbox] (atS) at (9.15,1.02) {Level $s$\\Expand in $1/q$};
 \node[levelbox] (firstS) at (4.65,-1.02) {Level $s$\\Expand in $1/q$};
 \node[levelbox] (thenD) at (9.15,-1.02) {Level $d$\\Expand $X_\omega$};
 \draw[slowArrow] (top.east)--node[above,sloped] {$d>s$} (atD.west);
 \draw[slowArrow] (top.east)--node[below,sloped] {$s>d$} (firstS.west);
 \draw[slowArrow] (atD)--(atS);
 \draw[slowArrow] (firstS)--(thenD);
\end{tikzpicture}
\caption{The inner sum for $q\to\infty$. Arrows lead to slower
levels. For $s=d$ the two operations start on the same flank.
Here $c(p)$ is the leading index of $\log z_p$,
whereas $d$ is the leading index of $\log(P/q)$.
Since $c(r)=\max(d,c(s))\le\max(d,s)$, the initial cutoff
$U_r$ is available until the first operation. The expansion
in $1/q$ uses a new cutoff $U_s$ down to $c(s)$.
For bounded $q$ there is only the step at $d$.}
\label{fig:endlevels}
\end{localfigure}

\subsubsection{Cutoffs below the leading level}

There will be two uses of a cutoff. One truncates a
sum of actual sectorial kernels. The other truncates
an inverse-power expansion. We give the estimates
for the lower rows in both uses.

\begin{lemma}[Cutoffs at a dependent node]\label{t:lowercut}
Let \(p\) be a dependent index, \(c=c(p)\), and
\(c\le i<p\). Use the lower formulas
\[
 \widehat z_p=\exp(A_p\cdot z+h_p),\qquad U_p=|\widehat z_p|.
\]
Consider a level-$i$ active input of a moving test or a
smooth input of Definition~\ref{a:inputs}. Write $M$
for the value of $U_p$ there. For fixed
$\lambda_{\rm ball}>0$, let $\|\cdot\|_*$ be the
supremum on the ball about that input of radius
$e^{-\lambda_{\rm ball}(1+R_i)}$. Its variables are
the node slots through $i$ and the independent
ordinary arguments, including state and shifts.
Let $j_\alpha$ be nonnegative integers. Suppose that
for some fixed $\vartheta,a,C>0$ and all
$j_\alpha\le2\vartheta M+1$, the summands $S_\alpha$
are holomorphic on that ball and satisfy
\[
 \sum_{j_\alpha\le 2\vartheta M+1}\|S_\alpha\|_*\le C,
 \qquad
 \sum_{\vartheta M/3\le j_\alpha\le 2\vartheta M+1}\|S_\alpha\|_*
                       \le C e^{-aM},
\]
eventually on the specified tests. Then for any fixed
integer $j_0\ge0$ the function
\[
       \sum_\alpha S_\alpha\,
            \psi\big((j_\alpha+j_0)/(\vartheta U_p)\big)
\]
has frozen jets,
jointly in all ball variables, with value bounded by
$C$ and jet through each order $n$ bounded by
$C_n e^{n\lambda_{\rm ball}(1+R_i)}$.
The difference from the holomorphic jet is
$O_n(e^{-a_{\rm err}M})$ for some $a_{\rm err}>0$. In the sectorial case the
hypotheses and conclusion concern a single
determination on the entire ball.

In particular let \(T_k\) be ordinary holomorphic
on a common domain with bounds \(C G_1^k k!\), and
let \(V\) be an independent ordinary unit bounded
away from zero. For sufficiently small fixed \(\vartheta\)
the smoothly truncated inverse-power sum
\[ 
             {\cal S}_{U_p}\big((T_k(V \widehat z_p)^{-k})_{k\ge0}\big)
\]
has a clean concentrating development below \(p\),
with limiting germ \(T_0\). We call this sum a
\emph{column}: its index $k$ runs through inverse
powers at one fixed node. The coefficients $T_k$
here are the same for both signs.
The column tree starts at $p-1$. It satisfies
both conditions of Notation~\ref{a:calculusdata}
at stage zero and a base threshold chosen for
the logarithmic row of $p$. It also satisfies
Definition~\ref{a:pointwise} on smooth inputs.
\end{lemma}
\begin{proof}
All derivatives of positive fixed order of
\(\log U_p=\Re(A_p\cdot z+h_p)\) in the lower
coordinates and ordinary variables are bounded on
smaller ordinary sets. On the given ball \(U_p/M=1+o(1)\).
Thus only terms in the first sum can contribute
near the input. The sum is smooth there by normal
convergence, Cauchy's inequality on smaller balls and
the chain rule. To freeze the weights at a full base point
$(Z,Y_0)$, put $M=|Z_p|$ in the cutoff. Use this
same rule at every order. The frozen expression
is independent of $Y_0$, as required in
Definition~\ref{a:freezing}. Its running variables, including
$Y$, are still independent. On a point satisfying
the node equations, $|Z_p|$ equals the recomputed
modulus $|\widehat z_p|$. Thus the frozen
holomorphic germ gives exactly the live value. Through order \(n\), derivatives of a summand
cost at most \(C_n e^{n\lambda_{\rm ball}(1+R_i)}\) times its norm.
Positive derivatives of the weights are bounded by
\(C'_n\), since they involve derivatives of \(\log U_p\)
and powers of the bounded cutoff argument. At the input
they vanish unless \(\vartheta M/2\le j_\alpha+j_0\le\vartheta M\).
This lies in the second range for \(M\) large.
To check \eqref{t:mixedsize}, replace $\log M$
in the weight alone by an independent variable
$\tau$. At $u=(j_\alpha+j_0)e^{-\tau}/\vartheta$
its $k$th derivative in $\tau$ is
$(-u\partial_u)^k\psi(u)$. For $k>0$ this is
bounded and supported in $1/2\le u\le1$.
Cauchy's bounds for the summands now give
the mixed estimates of Definition~\ref{t:extend}
as in Remark~\ref{t:sizederiv}.
The first bound gives jet growth. The second gives
the claimed defect, since \(M/H_i\to\infty\)
by Lemmas~\ref{a:price} and~\ref{a:exactprice}.
In particular \(M\) itself
is an allowed weight of \eqref{a:weights}.

For the column take \(j_k=k\), \(j_0=0\).
The norms on the balls are at most \(C(G_2/M)^k k!\)
by the unit bound and \(U_p/M=1+o(1)\) there.
Choose \(G_2\vartheta<1/8\). Consecutive majorants
have ratio at most \(1/2\) up to \(2\vartheta M+1\).
This proves both bounds and an error \(O_m(M^{-m})\)
on retaining \(k<m\), as in Lemma~\ref{t:gatelemma}.
Use exponent zero and the same formula down to \(c\).
At \(c\) the term for fixed \(k\) has exponent
\(k A_{pc}\) and child
\[
       T_k V^{-k}\exp\!\left(-k h_p-k\sum_{j<c} A_{pj}z_j\right).
\]
The children have signed elementary developments.
Since \(A_{pc}>0\), choose the base threshold $A_0$
to give \(\log M\ge A_{pc}R_c/2\) even on the
whole flank. For a prescribed order \(d'\) take
\(m A_{pc}/2>d'\). This bounds the tail.
To discard also the finitely many terms with
\(k<m,\ k A_{pc}>d'\), observe that the
absolute value of the child is at most
\(C_k\exp(C_k\sum_{j<c}R_j)\).
On any fixed collar the sum in the exponent
is \(o(R_c)\). On a whole flank take
\(A_{\rm sd}\) large enough for these finitely
many positive gaps \(k A_{pc}-d'\) by
Lemmas~\ref{a:budget} and~\ref{t:trim}. This gives the exact
cutoff in both cases.
The case \(m=1\) gives concentration before this
expansion. Its zero child is $T_0$.
The estimates for the elementary children use the
same ordinary domain for all $k$. The supports
at $c$ are locally finite since $A_{pc}>0$.
Together with the independent-size bounds above,
the transitions and this central limit give the
two stated conditions by Corollary~\ref{t:partialtrees}.
\end{proof}

\subsubsection{What survives at each endpoint}\label{t:read}

Consider kernels \(A_\alpha^\sigma\) as in
Definition~\ref{t:kernel}, with common coefficients
\(a_{\alpha k}\) on the two sides. Denote the
normalized kernel by
\(K_\alpha^\sigma(v)=v^{-\theta_\alpha}A_\alpha^\sigma(v)\).
From the definition there are constants \(C_3,G_3\)
independent of the indices such that, putting
\(\widehat B_\alpha=B_\alpha e^{C_3(1+M_\alpha)}\),
\begin{align}
 |K_\alpha^\sigma(v)|&\le
    \widehat B_\alpha (1+H_\alpha/|v|)^{H_\alpha},
                                                   \label{t:nk}\\
 |a_{\alpha k}|&\le\widehat B_\alpha G_3^k k!,\notag\\
 \left|K_\alpha^\sigma(v)-
        \sum_{l<k}a_{\alpha l}v^{-l}\right|
      &\le\widehat B_\alpha G_3^k k! |v|^{-k}
        \quad\text{if } |v|>4k_0(H_\alpha+1).
                                                   \label{t:nkr}
\end{align}
Here \(k_0\) denotes the constant called \(k\)
in Section~\ref{t:kernels}. Use
\((M+j)^j\le e^{M+j}j!\) and the comparison
of \(R\) with \(|v|\). The factor \(k_0^{H_\alpha}\)
in the first estimate is absorbed in \(\widehat B_\alpha\).

\begin{hypothesis}[Data for endpoint matching]\label{t:readsdata}
Use a selection in the unbounded range of
Section~\ref{t:contour}, with the clock rows of
\eqref{t:auxratio} and the parameter domains there.
For a countable family of normalized kernels as in
\eqref{t:nk}--\eqref{t:nkr}, let
\(i_\alpha,j_\alpha\) be nonnegative integers.
With fixed $C_0\ge0,C_4>0$ assume
\[
 H_\alpha\le \omega j_\alpha+C_0,\qquad
 M_\alpha+i_\alpha+j_\alpha\le C_4 n_\alpha ,
\]
where \(n_\alpha\ge1\) is a size assigned to each
index. We use ordinary holomorphic factors \(f_\alpha\)
on a common domain. They may include a power of
an independent state variable on a fixed disc.
The hypothesis on the sum is
\begin{equation}\label{t:ksum}
 \sum_\alpha \|f_\alpha\|\widehat B_\alpha e^{B n_\alpha}<\infty .
\end{equation}
We require $B$ to be sufficiently large. For
the fixed kernel estimates, the required size depends
only on the rate unit $\omega$ and $C_4$, independently
of $C_0$. For instance, in the
annulus $C_0$ can grow when we increase the
maximum charge $N$. The sum in \eqref{t:ksum}
may then grow with $N$, but the same $B$ must
suffice at every finite $N$.
\end{hypothesis}

For instance, an outside factor
$q^{\omega i_\alpha}P^{-\omega j_\alpha}$ multiplying
a kernel of degree $\omega(j_\alpha-i_\alpha)$ leaves
$X_\omega^{j_\alpha}$ at $q$, but
$X_\omega^{i_\alpha}\Lambda^{\theta_\alpha}$ at $v_+$.
This exchange of indices explains the two sums below.
More general terms will have additional factors that
we keep outside the sums. Define
\begin{align}
 I^\sigma&=\sum_\alpha f_\alpha
       \psi(j_\alpha/(\vartheta U_r)) X_\omega^{j_\alpha}
                                   K_\alpha^\sigma(q),\label{t:inread}\\
 O^\sigma&=\sum_\alpha f_\alpha
       \psi(j_\alpha/(\vartheta U_r)) X_\omega^{i_\alpha}
                   \Lambda^{\theta_\alpha} K_\alpha^\sigma(v_+).
                                                   \label{t:outread}
\end{align}
We may shift the numerator of either cutoff by
a fixed nonnegative integer. The cutoff in
\eqref{t:gate} is used, and \(\vartheta>0\) is
small. In particular take \(\vartheta U_r\le |P|\)
at the physical inputs. Denote the coefficient
functions for the outer sum by
\[
 T_k(X_\omega,\Lambda,y)=
     \sum_\alpha f_\alpha(y) X_\omega^{i_\alpha}
                     \Lambda^{\theta_\alpha} a_{\alpha k}.
\]

\begin{lemma}[Matching lemma]\label{t:matched}
Assume Hypothesis~\ref{t:readsdata} and use the
sums \eqref{t:inread} and \eqref{t:outread}.
Take the state and shift variables as independent
arguments on the common domain of the hypothesis.
\begin{enumerate}
\item There are $c>0$ and a fixed sufficiently small
cutoff fraction for the $k$-sum such that throughout
the zones at and above $r$ the expression
\begin{equation}\label{t:outside}
 {\cal S}_{U_r}\big((v_+^{-k} T_k(X_\omega,\Lambda,y))_{k\ge0}\big)
\end{equation}
differs from $O^\sigma$ by $O(e^{-c U_r})$.
\item The expression \eqref{t:outside} and $I^\sigma$
have trees starting at $r-1$. With the choice of signs
in item~3 these satisfy both conditions of
Notation~\ref{a:calculusdata} at stage zero and
the base threshold of Lemma~\ref{t:arguments}.
They are clean concentrating developments for
Definition~\ref{a:pointwise} as well. Every
fixed row at level $i<r$ has size at most
$\exp(C H_i)$ on its active part. It has the
frozen jets of Definition~\ref{a:frozen} to all
finite orders jointly in the node slots through $i$,
the ordinary geometric inputs, the independent
state and all ordinary arguments and shifts.
These bounds hold at stage zero of each moving test,
and in (F) and (I) of Definition~\ref{a:request}
for smooth inputs, locally uniformly on the common
ordinary domains.
\item The limits on the chosen side are
\begin{align*}
 O_0&=\sum_{i_\alpha=0} f_\alpha a_{\alpha0},\\
 I_0^\sigma&=
 \begin{cases}
  \sum_{j_\alpha=0} f_\alpha a_{\alpha0},
                              & q\to\infty,\\
  \sum_{j_\alpha=0} f_\alpha K_\alpha^\sigma(q),
                              & q\text{ ordinary}.
 \end{cases}
\end{align*}
These are also the limits of the two original sums
on the whole zone of \(r\). For divergent \(q\)
take the sector corresponding to each side of the
test. This gives a clean tree. For ordinary \(q\)
each fixed choice of sector gives its own clean
tree, valid on both lower sides. Its limit can
depend on the sector chosen.

\emph{Real inputs.} Fix $C_P\ge1$ before choosing
the cutoff fractions. Suppose $q>b_{\min}$ of
Construction~\ref{t:restrictions}, $P/q\to\infty$
and $q$ either stays fixed or tends to infinity.
Apart from the state, fix the remaining bounded
arguments at allowed real values. For either sign,
these same limits
and the error bound in item~1 hold uniformly on
the closed state disc for any positive sizes $U_r$
with $C_P^{-1}\le P/U_r\le C_P$. This assertion
requires no test path.
\end{enumerate}
\end{lemma}
\begin{proof}
\focus{The outer endpoint.}
The \(T_k\) are holomorphic on fixed discs about
\(X_\omega=0,\Lambda=1\), with bounds \(C_5 G_3^k k!\),
by \eqref{t:ksum}. For the outer replacement,
first take \(\vartheta\) small enough that
\(|v_+|>4k_0(H_\alpha+1)\) for all retained
indices eventually. This uses \(|v_+|\asymp U_r\)
and works for any fixed \(C_0\). Choose the cutoff
constant \(\vartheta'\) for the \(k\)-sum so that
\(G_3(k+1)/|v_+|<1/2\) through \(k\le2\vartheta' U_r\).
Apply \eqref{t:nkr} at \(k=\lfloor\vartheta' U_r/3\rfloor\).
Both its remainder and the additional terms up to the
smooth cutoff are bounded by \(C\widehat B_\alpha e^{-cU_r}\),
by the geometric ratio. Multiply by the other factors
of \eqref{t:outread} and sum using \eqref{t:ksum}.
At this intermediate stage both cutoffs are present.
Dropping the original one affects only \(j_\alpha\ge
\vartheta U_r/3\) eventually, hence \(n_\alpha\ge
\vartheta U_r/(3C_4)\). The spare exponential in
\eqref{t:ksum} and the same geometric bound for
the whole \(k\)-sum give error \(O(e^{-c' U_r})\).
Only the \(k\)-cutoff remains in the lower row.
For \eqref{t:outside} write \(v_+=z_r V\Lambda\).
Temporarily regard \(V,\Lambda,X_\omega\) as independent
ordinary arguments near their limits.
Apply Lemma~\ref{t:lowercut} with \(p=r\) and
unit \(V\Lambda\), decreasing \(\vartheta'\) if needed.
Why can we now substitute the actual $V,\Lambda,X_\omega$?
They have clean expansions with converging central
rows by Lemmas~\ref{t:arguments}, \ref{a:elementary}
and~\ref{a:smoothclosure}(1).
The column has limit $T_0$ on its central rows by
Lemma~\ref{t:lowercut}. At its initial level $r-1$
it is holomorphic in the three auxiliary slots on
an entire polydisc, since the cutoff is independent
of those slots and $V\Lambda$ stays away from zero.
These are the hypotheses of Lemma~\ref{a:exactcalc}(4)
on moving tests and Lemma~\ref{a:insert} on smooth
sequence tests. Both rules give the outer limit by substitution.

\focus{The inner endpoint.} First take \(\mu,V_0\) in
\eqref{t:auxratio} as independent ordinary
arguments near their limiting values. Use
\(X_\omega=\mu e^{-\omega\Delta\cdot z}\) and
\(q=V_0 z_s\), or \(q=V_0\) in the bounded case.
In this proof the ordinary arguments in the
cutoff size \(U_r\) are only the backgrounds.
Write \(s=-1\) when \(q\) is ordinary. At
\(l\ge\max(s,d),\ l<r\) the modulus
\(U_r=\exp\Re(A_r\cdot z+h_r)\) is determined
through level \(l\). The sector of \(q\) with
the indicated sign has a fixed relative margin,
since the argument of \(z_s\) lies in the
corresponding quadrant and \(V_0\) is near
a positive constant. For ordinary \(q\) both
sector margins are available. Moreover
\[
 |X_\omega|\to0,\qquad |X_\omega|^{1/\omega}
                  \le C_6 |q|/U_r .
\]
Indeed the quotient \(|X_\omega|^{1/\omega}U_r/|q|\)
is \( |\mu|^{1/\omega}e^{\Re(h_r-h_s)}/|V_0|\),
with \(h_s=0\) in the ordinary case. Thus the
bound survives independent changes of both units
on fixed discs. Here \(C_6\) can depend on the
backgrounds and the chosen discs.
Decrease \(\vartheta\) so \(4C_6\vartheta\le1\).
For \(j=j_\alpha\le 2\vartheta U_r+1\) the growth
factor in \eqref{t:nk} satisfies, for each fixed
integer \(m\) with \(0\le m\le j\),
\begin{equation}\label{t:matchtail}
 |X_\omega|^{j-m}(1+H_\alpha/|q|)^{H_\alpha}
 \le C_{m,C_0} e^{C_7 j}(1+j)^{C_0+\omega m}.
\end{equation}
Indeed \(|X_\omega|^{1/\omega}(1+\omega j/|q|)\)
is bounded by an absolute constant. Replacing
\(\omega j\) by \(\omega j+C_0\) costs at
most \(e^{C_0}\) on the power \(\omega j\),
by \((1+C_0/(|q|+\omega j))^{\omega j}\le e^{C_0}\).
The remaining fixed powers cost the polynomial
shown. The constant \(C_7\) is independent of
\(C_0,m\). Discarding \(j\ge m\) therefore
costs \(O_m(|X_\omega|^m)\), and indices with \(j\ge n\)
also have an absolute bound \(O(e^{-c n})\).
Both facts use a spare exponential in
\eqref{t:ksum}.

On the balls of Lemma~\ref{t:lowercut}, \(X_\omega,q\)
change by relative \(o(1)\) since the exponents
are linear and the units are bounded away from
zero. The chosen sector still contains \(q\)
with room. Thus \eqref{t:matchtail} with \(m=0\)
bounds the suprema of the individual summands
there by \(\|f_\alpha\|\widehat B_\alpha\)
times the displayed right side, with a fixed
increase in \(C_7\). For \(j\ge\vartheta U_r/3\)
use \(n_\alpha\ge j/C_4\) and the spare
exponential again. These are the two bounds
of Lemma~\ref{t:lowercut} with \(p=r,\ i=l\),
since \(c(r)\le\max(s,d)\). The defect is
\(O(e^{-c' U_r})\). By Remark~\ref{a:activesign},
on a lower active part $\Im z_0$ eventually has
the same nonzero sign as the height. Thus the
side selection is locally constant. In a Cauchy estimate keep the sector fixed on
the entire ball. The holomorphic summands for that
choice are defined there even if the ball crosses a
change of sign. We use their jets at its centre.
Above \(\max(s,d)\) the inner formula
continues unchanged through edges of exponent zero.

If \(d\ge s\), expand \(X_\omega^j\) at \(d\) using
\eqref{t:matchtail}. The \(j\ge m\) tail is
\(O_m(e^{-\omega m\Delta_d R_d/2})\)
at the base threshold $A_0$. The terms at \(j<m\)
have leading exponents \(\omega j\Delta_d\).
For each fixed \(j\)
the cutoff equals one eventually. Its multiplier
after extracting the exponential at \(d\) is
\(\mu^j e^{-\omega j\sum_{k<d}\Delta_k z_k}\),
a signed elementary factor. The remaining
kernel sum uses a bounded \(H_\alpha\) and has
the uniform factorial expansion \eqref{t:nkr}
in \(q\), when \(q\) diverges. At \(s\) replace
it by the smoothly truncated inverse-power
series at size \(U_s\). We begin reducing the
weights of its terms only when the factorial
bound on the remainder is already exponentially
small in \(U_s\) (see \cite{RamSch}).
Indeed the remainder at
order $k$ has the factorial bound in~\eqref{t:nkr}.
Throughout the transition of the cutoff, $k\asymp U_s$
and $G_3 k/|q|<1/2$ for a sufficiently small fixed
cutoff fraction. The inequality $k!\le k^k$ then gives
a geometric bound $2^{-k}$ times the summable kernel
majorant. Hence the smoothed truncation has error
\(O(e^{-cU_s})\) for some \(c>0\). This includes \(d=s\),
where the replacement is made on the same border
as the expansion of \(X_\omega\). Until this replacement
the sector formula is bounded and holomorphic
on the indicated balls. The replacement uses
the same geometric estimate as for the outer
sum, since \(|q|\asymp U_s\). For the lower
column use Lemma~\ref{t:lowercut} with
\(p=s\), unit \(V_0\) and coefficients
\(\sum_{j_\alpha=j} f_\alpha a_{\alpha k}\).
For ordinary \(q\), the fixed-\(j\) kernel sum
is an ordinary germ, by \eqref{t:nk}.
The kernel sums for fixed \(j\) are bounded.
In removing the surplus \(j<m\) above a
prescribed order the only possible growing
factor thus costs \(C_j e^{C_j\sum_{k<d}R_k}\).
Apply the collar and flank estimates of
Lemma~\ref{a:budget} as in Lemma~\ref{t:lowercut}.

If \(s>d\), make the inverse-power replacement
first, now with coefficients
\[
 T_k^{\rm in}(X_\omega,y)=
        \sum_\alpha f_\alpha(y)X_\omega^{j_\alpha} a_{\alpha k}.
\]
To justify it at \(s\), discard indices
\(j_\alpha\ge a U_s\) for fixed small \(a>0\),
at cost \(O(e^{-c_a U_s})\) by the spare
exponential, in both the original and the
replacement. The retained indices are on
the part of the original cutoff where $\psi=1$ since
\(U_s/U_r\to0\) here, by the above bound for
\(\Re(\Delta\cdot z)\) at \(d<s\).
Choose \(a\) small enough
to have \(|q|>4k_0(H_\alpha+1)\) there.
Use \eqref{t:nkr} as for the outer sum, with
\(q\) in place of \(v_+\). This proves the error
\(O(e^{-c'U_s})\). The \(T_k^{\rm in}\) are
ordinary holomorphic in \(X_\omega\) on a common
disc with uniform factorial bounds.
Apply Lemma~\ref{t:lowercut} with \(p=s\),
unit \(V_0\) and those coefficients. Substitute
$X_\omega$ below $s$. Here again the column
is clean with converging central rows. Its formula
at $s-1$ is holomorphic on the entire auxiliary
$X_\omega$-disc by the bounds for $T_k^{\rm in}$.
The converging clean expansion for $X_\omega$
starts no higher than $d<s$. At each missing level
up to $s-1$, add a single edge of exponent zero.
Both trees now start at $s-1$. Thus
Lemmas~\ref{a:insert} and~\ref{a:exactcalc}(4)
apply, and this substitution
covers either order of \(d\) and \(c(s)\),
including equality.

\focus{One choice for the widths.}
For clarity, let $m_r>0$ bound $|v_+|/U_r$ from below
eventually. For divergent $q$ let $m_s>0$ do the same
for $|q|/U_s$. Use smaller bounds to allow for variation
on the balls. To cover the real inputs in item~3
as well, take $m_r\le 1/(2C_P)$ and $C_6\ge C_P$.
The cutoff fractions can now be chosen once by
requiring
\[
   8 k_0\omega\vartheta<m_r,\qquad
   4C_6\vartheta\le1,\qquad
   16G_3\vartheta'<\min(m_r,m_s),
\]
omitting $m_s$ for bounded $q$. Reduce $\vartheta'$
also as required by Lemma~\ref{t:lowercut}. For
$s>d$ take $8k_0\omega a<m_s$ in the interior
truncation at $aU_s$. For example, the outer bound
on $H_\alpha$ gives
$4k_0(H_\alpha+1)\le 8k_0\omega\vartheta U_r+
4k_0(\omega+C_0+1)$.
The strict gap to $m_r U_r$ eventually covers the
last constant for every fixed $C_0$. This is why the
same widths work for every fixed endpoint order.

\focus{The joint jet bound.}
Before substitution there are three kinds of rows.
For a live cutoff the two bounds on the joint ball
in Lemma~\ref{t:lowercut} give the value and jet
bounds there. For an uncut sum with fixed $j$, the
same ball is inside the sector and \eqref{t:nk}
bounds the sum there, since $H_\alpha$ is bounded
for this $j$. Cauchy's inequality on that ball
gives through order $n$ a bound $C_n e^{C_n(1+R_i)}$.
After the last inverse-power expansion there are
only ordinary holomorphic factors and signed
monomials in the available nodes. At a fixed row
the latter have fixed exponent vectors and all
their jets are bounded by $\exp(C_n H_i)$ by
Lemmas~\ref{a:elementary} and~\ref{a:smoothclosure}(1).
The last two types are
already holomorphic. In the first type, freezing
the cutoff at the geometric input gives the jet
comparison of Lemma~\ref{t:lowercut}.

Throughout these estimates $f_\alpha$ is bounded
in the supremum norm of \eqref{t:ksum}. This
leaves room for all the joint derivatives on
smaller compact subsets, with the independent
state and increments varying just as the other
ordinary arguments do. Substitute the units and
the arguments of Lemma~\ref{t:arguments}. For
each fixed jet order the chain rule involves
finitely many products of bounded jets. In the
difference of two such products at least one
factor is a damped error. Lemmas~\ref{a:composejet}
and~\ref{a:insert} therefore give the jet estimates
in item~2 for the smooth sequence tests, including displaced
inputs. On moving tests the substitutions use
Lemma~\ref{a:exactcalc}(4).
The units are clean with convergent central rows.
Convergence of the outer and inner central rows
before substitution follows from the estimates
in the next paragraph with the units still independent.
At the starting level of each lower formula, its
sector is fixed locally. The cutoffs depend on the
geometric input alone. The sector margins and
summable bounds just proved hold for the entire
closed polydisc of each auxiliary slot. Both the
live and frozen expressions are therefore
holomorphic in those slots throughout the
polydiscs enclosed by the Cauchy contours.
All estimates for derivatives in the independent
logarithmic sizes persist under these operations
by Remark~\ref{t:sizederiv}.

\focus{Concentration.}
Taking $m=1$ in \eqref{t:matchtail} and then the
first inverse-power term if $q$ diverges gives
the limit before the first expansion. The same
fixed-$j$ and column estimates give the limit
on the subsequent central rows.
The estimates on each lower row give stationary
freezing, the transition bounds and central
convergence by Corollary~\ref{t:partialtrees}, with
the support and sector conventions just described.
Thus items 1 and 2 of Notation~\ref{a:calculusdata}
hold for the partial trees.

For a fixed sufficiently small active margin $\lambda_{\rm act}$
at level $r-1$, choose a flank at $r$ with
$2\varepsilon<\lambda_{\rm act}$. By Proposition~\ref{a:nesting}
it is in the zone of $r-1$. Since
$w_r\gamma_r\le2\varepsilon$ there, it is in
the active part of $r-1$. On this overlap
the Cauchy substitutions evaluate the lower
expressions exactly. Their roots therefore give
the two functions in item~2 on the flank.
The proof at \(l\ge r\) of the two limit
statements uses these same estimates directly,
without freezing either of the original sums.

\focus{Real inputs in item~3.}
Both sectors contain the positive contour by
Lemma~\ref{t:contlaw}(iii). We have
$X_\omega^{1/\omega}=q/P\to0$ and
$\Lambda=v_+/P\to1$ by \eqref{t:hunit}. Hence
\[
   v_+/U_r\ge 1/(2C_P)\ge m_r,\qquad
   X_\omega^{1/\omega}U_r/q=U_r/P\le C_P\le C_6
\]
eventually. The first inequality gives the
outer replacement of item~1 by the same
factorial and tail bounds. The second gives
\eqref{t:matchtail} at the inner end. Both use
the cutoff fractions already fixed above.
Since $U_r\to\infty$, every fixed cutoff
weight tends to one. For a fixed
kernel index, \eqref{t:nkr} with $k=1$ gives the
outer constant $a_{\alpha0}$, and also the inner
constant if $q\to\infty$. At finite $q$ we keep
$K_\alpha^\sigma(q)$. To interchange the limits and
sums use \eqref{t:ksum}. On the support of the cutoff
the outer bound follows from \eqref{t:nk} and
$H_\alpha=O(1+j_\alpha)$ with $j_\alpha\le\vartheta U_r$.
For the inner sum use \eqref{t:matchtail} with $m=0$.
The exponential weight in \eqref{t:ksum}
dominates both bounds. Thus only
$i_\alpha=0$ survives at the outer end and
$j_\alpha=0$ at the inner end. Convergence is uniform
on the closed state disc, as the summable bounds use
suprema there. This real limit does not require a
moving test through the prescribed physical inputs.
\end{proof}

\focus{Return to the linear equation.}
We can now evaluate the kernel of
Example~\ref{t:gkernel} with a different
accuracy at each end.
At $P$ we use the truncated inverse powers of $P$.
At finite $q$ the coefficient of $e^{-L}$ contains
the actual value $-a_{\rm f}q G^\sigma(q)$. Replacing this value by a
few inverse powers of $q$ would give an error of order
$e^{-L}$ however large $P$ became. At divergent $q$
we expand the inner kernel at the level of $q$.
This is the distinction in Lemma~\ref{t:matched}.
The exact endpoint difference still cancels every
addition $C e^{-v}$ to $G^\sigma$.

\subsubsection{Solving the endpoint equation for the state}\label{t:recovery}
\source{Hilbert16/Transfer/Sector/StableSolve}
\source{Hilbert16/Transfer/Matched/Overlap}
\source{Hilbert16/Transfer/Matched/Diagonal}

There are two different unknowns here. The first
is the final state of an actual trajectory. The second
is a formal series in a small exponential. We find its
coefficients by solving an equation, then compare each
finite truncation with the actual state.

\begin{lemma}[Recovery from an endpoint equation]\label{t:recover}
Use the selection of Lemma~\ref{t:arguments} and the
endpoint $x_*$ of Lemma~\ref{t:contlaw}, with $|x_*|<1/4$.
For each sign let $H_j^\sigma(x)$, $j\ge0$, be given
independently of the truncation order.

There are two conventions for the signs in items 2 and 3.
A single tree can use the $+$ formula on the upper
side and the $-$ formula on the lower side. Alternatively
one can give two trees, one for each sector, each valid
on \emph{both} sides at lower levels. In that case
item 5 will identify the limiting roots. With either
convention impose the following hypotheses.
\begin{enumerate}
\item \emph{Domains, bounds and uniformity.}
\begin{enumerate}[label=(\alph*)]
\item \emph{State disc.} Every $H_j^\sigma$ is holomorphic
in the independent state $x$ on one disc containing
$|x|\le3/4$. On that closed disc and the zone of
$r$, each fixed $H_j^\sigma$ is bounded by a polynomial
in $1+|P|$.
\item \emph{Order of choices.} For the chosen receiving
layout, rate map and backgrounds the ordinary and
shift domains and the base threshold $A_0$ in (Q) of
Definition~\ref{a:jointaction} are common to all orders
and all test families. The bounds in (a) and the
errors in item~4 hold at stage zero on moving tests.
On smooth sequence tests they hold in (F) and (I)
of Definition~\ref{a:request}, with one first ray
index $n_0$ in (I) for all orders. The polynomial,
error constants and eventual set may depend on the order.
\end{enumerate}
\item \emph{Endpoint order zero.}
Below $r$, $H_0^\sigma$ has a clean concentrating
development in the independent inputs of
Definition~\ref{a:pointwise}, including $x$ and the
shifts. The clock leader $r$ is dependent, so $r>0$.
Require both conditions of
Notation~\ref{a:calculusdata} at stage zero and
threshold $A_0$ for this tree starting at $r-1$,
on the common ordinary domain of item~1. The live and frozen
formulas are holomorphic in $x$ on the disc of item~1.
Its limit $h_0^\sigma(x)$ satisfies
$\sup_{|x|\le3/4}|h_0^\sigma(x)-x|<1/8$. Convergence
to it holds also on the whole zone of $r$.
\item \emph{Positive endpoint orders.}
Below $r$ each $H_j^\sigma$, $j>0$, is a finite
sum of terms $B\,G(x)$. Here $B$ is a signed
convergent factor of Definition~\ref{a:convergent},
independent of the state. Each clean factor $G$
meets all the requirements of item~2 except for
the closeness of its limit to $x$. In particular,
both conditions of Notation~\ref{a:calculusdata}
hold for its tree.

\emph{Agreement at the join.} On the
level-$r$ outer flank the root of the lower tree
in item~2 must equal $H_0^\sigma$. There the
products of the signed factors and the roots of
the clean trees in item~3 must sum to $H_j^\sigma$.
Use the sector sign of the point in these equalities.
\item \emph{Residual on the actual trajectory.}
For some $a>0$ and every integer $N\ge0$,
on the zone of $r$ with the indicated sign,
\begin{equation}\label{t:relation}
 \sum_{j=0}^N e^{-a j L} H_j^\sigma(x_*)
   = O_N\big((1+|P|)^{C_N}e^{-a(N+1)\Re L}
                          +e^{-c_N U_r}\big),\qquad c_N>0 .
\end{equation}
\item \emph{Comparison on real inputs.}
Besides $x$, the two limiting equations use only
the bounded physical arguments, including their
ordinary increments. For each real tuple in an
open neighbourhood of those arguments there are
real comparison inputs with that tuple held fixed,
$L\to\infty$, $L/q\to\infty$ and a common
final state $|x_*|\le1/4$ for both signs. Along those inputs
there are order-zero equations for each sign with
residual $o(1)$ at $x_*$ and uniform limits on the
state disc equal to the two functions $h_0^\sigma$ of
item~2. The comparison inputs can come from the
original layout.
\end{enumerate}
Then $x_*$ has a clean concentrating development.
The two limiting small roots coincide as holomorphic
germs of the bounded physical arguments. Each row
at level $i$ is bounded in modulus by $\exp(C H_i)$
on its active part and has frozen jets, jointly in
all the independent inputs, through every order.
All these conclusions have the quantifiers of item 1.
The coefficients at positive endpoint orders may
have different lateral values.
\end{lemma}
\begin{proof}
The limiting equation at endpoint order zero has one simple
zero in \(|x|<1/4\) by Rouch\'e's theorem. Apply
Corollary~\ref{a:easyroot} on smooth sequence tests and
Lemma~\ref{a:exactcalc}(5) on moving tests. Item~2
gives the convergence of the central rows and
holomorphy on the full state disc required for the
circle integral. Apply the rules below $r$ to the joint
development in the first convention, or separately
for each fixed sector in the second convention.
This gives the concentrating small root \(x_0^\sigma\)
of the actual equation \(H_0^\sigma=0\). Suppressing
the sign on the roots and subsequent coefficients,
the formula is
\[
 x_0=\frac{1}{2\pi\mathrm i}\oint_{|x|=1/3}
           x\,\frac{\partial_x H_0^\sigma(x)}
                         {H_0^\sigma(x)}\,dx ,
\]
valid whenever its denominator has no zero
on the circle and the small zero is the
unique zero inside. The derivative and
integral have the estimates of
Lemma~\ref{a:exactcalc}(2) on moving tests
and Lemma~\ref{a:average} on smooth sequence tests.
The denominator is
inverted around its nonvanishing limiting
values. At and above \(r\) the same formula
selects the actual zero of \(H_0^\sigma\).

Determine successively
\[
 x_m=-\frac{[T^m]\sum_{j=0}^m T^j
      H_j^\sigma(x_0+\sum_{0<l<m}T^l x_l)}
                         {\partial_x H_0^\sigma(x_0)} ,
 \qquad m\ge1 .
\]
The constant-order equation and the nonzero
limiting derivative justify the divisions.
For \(m>0\) the numerator uses only finite
products of previous coefficients and
ordinary state derivatives at \(x_0\).
Expand the outside factor of each summand into
signed monomials times clean factors, by
Definition~\ref{a:convergent}. Keep the monomials
outside the state derivatives and apply
Lemma~\ref{a:exactcalc}(2),(4) to the clean part
on moving tests. On smooth sequence tests use
Lemmas~\ref{a:average} and~\ref{a:insert}.
Both give signed lower developments. To see
that the ordinary domain need only be shrunk
once, let \(G(x)\) be any concentrating
factor in this calculation. Use
\[
 \frac{\partial_x^k G(x_0)}{k!}
  =\frac{1}{2\pi\mathrm i}\oint_{|x|=1/3}
           \frac{G(x)}{(x-x_0)^{k+1}}\,dx .
\]
Lemma~\ref{a:exactcalc}(1),(2) uses the same
relatively compact ordinary neighbourhood for
the finite sums and products at each order.
The state domain is common to all the factors.
The limiting root lies in \(|x|<1/4\), so one
margin suffices for every power of the reciprocal.
The only other inversion in the recursion is that
of the one derivative at endpoint order zero. In particular
no growing \(x_m\) is used as a state argument
in constructing a lower development. All
\(x_m\) with \(m\le N\) have at most polynomial
growth in \(1+|P|\) by Cauchy's inequality
in \(x\) and this recursion.

Write \(x^{[N]}(T)=\sum_{m=0}^N T^m x_m\).
We claim that
\[
 \sum_{j=0}^N e^{-a j L}H_j^\sigma(x^{[N]}(e^{-aL}))
     = O_N((1+|P|)^{C'_N}e^{-a(N+1)\Re L}).
\]
Indeed on the disc \(|T|\le c_N(1+|P|)^{-C''_N}\)
the substituted state lies in \(|x|<1/3\). The function
\[
                  \sum_{j=0}^N T^j H_j^\sigma(x^{[N]}(T))
\]
is holomorphic on this disc with a polynomial bound. Its first
\(N+1\) Taylor coefficients vanish. Apply
Cauchy at \(T=e^{-a L}\), which lies well
inside this small disc. On \(|x|\le1/3\)
the derivative in \(x\) of the left side
of \eqref{t:relation} differs from 1 by less
than \(1/2\) eventually, by the \(1/8\)
margin, Cauchy's estimate and decay of the
terms \(j>0\). Integration on a segment
therefore bounds the distance between the
substituted state and \(x_*\) by twice the
difference of the two equation values.
This proves the same error for the endpoint
expansion, including the \(e^{-c_N U_r}\) term.

\focus{Comparison of the two signs.}
Take the real comparison inputs of item~5. On them
$h_0^\sigma(x_*)=o(1)$ for both signs. Every cluster
point of the states in the closed quarter disc is
therefore a zero of both limiting equations. Each
has just one small zero. Hence these roots agree
on a real open set. By the identity theorem they
agree on a complex neighbourhood of the centre.
Give the two central leaves the same extension
outside this neighbourhood, say by zero. They
then agree as total functions, as cleanness
requires. This argument compares roots even when the two
equations differ. For the separate developments
take the union of the two supports at each node,
putting zero at missing entries, and use the
corresponding lower formula on each side.
Remark~\ref{a:activesign} ensures that at every
sufficiently late point of a lower active part
the sign of $\Im z_0$ is locally constant. There
the row has the smooth representative for that sign.

At \(r\) use the exponents \(a m\rho\) with
children \(e^{-a m(L-\rho z_r)} x_m\).
Fix a cutoff \(d'\) and take \(N\) with
\(a(N+1)\rho/2>d'\). On the whole flank
\(\log(2+|P|)=o(R_r)\), \(U_r/R_r\to\infty\)
and \(\Re L\ge\rho R_r/2\). Thus the
endpoint estimate through \(N\) already has
the required accuracy. It can contain surplus
terms of orders \(a m\rho>d'\).
By \eqref{t:action} and the polynomial bound
for \(x_m\), the logarithm of the size of
each such child is bounded above by
\[
             C_m\sum_{j<r} R_j+o(R_r).
\]
Here \(C_m\) uses only \(a,m\) and the clock
coefficients. On a fixed collar the sum is
\(o(R_r)\). On the whole flank choose
\(A_{\rm sd}\) large enough that
\(C_m/A_{\rm sd}< (a m\rho-d')/2\)
for the finitely many surplus terms.
Lemma~\ref{a:budget} then gives the exact cutoff
there too. All the \(x_m\) and their lower
developments remain unchanged.
\focus{Jets and growth.}
At and above $r$ keep the actual holomorphic
endpoint. Above $r$ pass it unchanged to a child
of exponent zero. Lemma~\ref{t:contlaw}(iii)
and Cauchy's inequality bound its joint derivatives
through order $n$ by $C_n e^{nR_i}$ at level $i$.
Freezing here is exact. The estimate for $N=0$
gives concentration.

Below $r$ use the circle $|x|=1/3$ in both
integrals. Eventually $|x-x_0|\ge1/12$ there,
and $|H_0^\sigma(x)|\ge 1/3-1/8-o(1)$.
The derivative at the small root stays away from
zero. Thus all reciprocals needed in the two
integrals and in the recursion are holomorphic
operations near the compact range of their
limiting arguments. At a fixed row and order $n$
the product rule and the chain rule use only
finitely many jets of order at most $n$ and
ordinary state derivatives of finitely many
coefficients. The latter are Cauchy integrals
on the common state disc. The weights controlling
jet defects are independent of the integration
variable. Lemma~\ref{a:exactcalc} applies to
the partial trees, including on the circle:
their roots are holomorphic in the independent
state by items~2 and~3, and the extra state
argument does not occur in any background.
This gives a bound $\exp(C_n H_i)$
on all mixed derivatives, including derivatives
in the shifts. For moving tests use
Lemma~\ref{a:exactcalc}(1)--(3), and for smooth
sequence tests Lemmas~\ref{a:average}, \ref{a:arithmetic}
and~\ref{a:holop}.
In the difference from the frozen jet, every
product has a damped factor, which remains
damped under these growth bounds by
Lemmas~\ref{a:price} and~\ref{a:exactprice}.
Taking $n=0$ gives the
asserted size. All lower central rows come from
the small solve at order zero. Concentration
follows from the first circle integral.
\end{proof}

\subsubsection{The size of an endpoint coefficient}

It is worth seeing how large the recovered coefficients
can be. For $P=q+L$ and $T=e^{-L}$ take the equation
\[
                  x-\zeta-T P(1+x^2)=0
\]
with small $\zeta$. We are interested in the solution
near $\zeta$. Writing $x=x_0+T x_1+T^2 x_2+\cdots$
and equating the first three powers gives
\[
 x_0=\zeta,\qquad
 x_1=P(1+\zeta^2),\qquad
 x_2=2P^2\zeta(1+\zeta^2).
\]
Even the first coefficient after the constant one can
diverge. The expansion in $T$ need not have a radius
of convergence bounded below independently of $P$.
For $\zeta=0$, the small root is
\[
               \frac{2TP}{1+\sqrt{1-4T^2P^2}},
\]
with singularities at $T=\pm(2P)^{-1}$.

The point of the shrinking Cauchy disc in the proof is
that the actual $T$ is \emph{much smaller} than its radius.
Here $|T|\,|P|^k\to0$ for every fixed $k$ at the upper
join. This allows a coefficient such as $P^2$ to be
expanded on the slower levels using signed monomials.
Only the equation at exponent zero needs a uniformly
small, simple root. We shall check this property for
each of the two nonlinear coordinates in Section~\ref{t:absbuild}.

\subsection{Sectorial coordinates and the passage estimates}\label{t:absbuild}

The two equations require different transport
identities. In Proposition~\ref{t:stablecoord}
the final coordinate equals the initial coordinate
times $e^{-L} e^{\epsilon\mathcal R^\sigma}$, up to
an exponentially small error. The exponent
$\mathcal R^\sigma$ is bounded. In
Proposition~\ref{t:firstintegral} the multiplier is one.
There we estimate the difference of the two coordinate
values for every finite truncation order. In both
cases we estimate the error along the
\emph{actual solution}. This is what lets the
endpoint equation determine the final state.
The two propositions give the state bounds and
residuals of Lemma~\ref{t:recover}. The uniformity
in its item~1(b) is common to the two models. Its
proof is the step marked (Q) in
Proposition~\ref{t:sectoruniform}.

\subsubsection{Choice of the analytic bounds}\label{t:smallabs}
\source{Hilbert16/Transfer/Sector/Alphabet}
\source{Hilbert16/Transfer/Root/Paid}
\source{Hilbert16/Transfer/Annulus/Budget}

Use the notation and the sector estimates of
Sections~\ref{t:add} and~\ref{t:match}. We rescale the
state of each scalar equation by a constant, writing
\(z\) for the rescaled variable. Require \(|\zeta|<1/32\)
for the initial state, and take its whole orbit to be
in \(|z|<1/4\) by Lemma~\ref{t:contlaw}. In the
rescaled field expand the analytic forcing in
the state and all layer arguments. Each Taylor
monomial, called a letter \(\ell\), has state
degree \(d_\ell\), layer count \(n_\ell\ge1\)
and ordinary factor \(f_\ell\), including
the amplitudes. In the annulus at least one
of the layers must be fast. The remaining
arguments of the analytic germ vary on a
fixed smaller polydisc. In both constructions
we use the freedom to require
\begin{equation}\label{t:absolute-reserve}
 |\delta|e^{B}+
 \sum_\ell \|f_\ell\| e^{B(1+n_\ell+d_\ell)}
 \le e^{-B}
\end{equation}
for any prescribed finite \(B\), by the
argument of \eqref{t:reserve} for the letters
and the freedom to choose \(\delta_0\) in
Section~\ref{t:chap}. For example, take
\(|\delta|<e^{-2B}/2\) on the ordinary
complex neighbourhood and reserve the
other half of \(e^{-B}\) for the letters.
Choose the restricted closed real boxes
strictly inside the resulting complex bounds,
and take the real lower bound for \(q\)
equal to $b_0>b_{\min}$ as in
Construction~\ref{t:restrictions}. Thus
independent state, amplitude, parameter
and \(\delta\) displacements have room even
at ordinary limits on the boundary of the
restricted real domain.
Use $B=B_{\rm in}$ from
Construction~\ref{t:restrictions}. Its size depends
only on the data of the model. We
explain explicitly why no increase in
\(B\) is needed at arbitrarily high
orders of the final expansion.

\focus{Where we can compare the two signs.}
An arbitrary complex background in Definition~\ref{a:uniform}
need not admit a real test. We use the original
selection for item~5 of Lemma~\ref{t:recover}. Retain
the divergent arguments of the original samples.
For each bounded physical argument prescribe one
real value near its limit. Allow the prescribed
values to vary over a fixed small open box. In
particular if $q$ is bounded, keep the divergent
$P$ and replace $q$ by the prescribed value.
Then $L=P-q$ changes by a bounded amount.
In both cases $L/q\to\infty$. If $\rho>0$ is the
leading coefficient of $L$, then $P/U_r\to\rho$
for the original node size $U_r$, since $P=L+q$
and the replacement leaves $P$ unchanged.
Thus in Lemma~\ref{t:matched}(3) we can fix
$C_P=2\max(\rho,1/\rho)$ before choosing the
cutoff fractions on any receiving layout.

We need only a real endpoint and the two equations
at order zero. Lemma~\ref{t:contlaw}(iii) gives
the same real endpoint for both signs. Along the
positive contour the kernel bounds apply in both
sectors. The proofs below estimate the residuals at
order zero there using $P/q\to\infty$, $U_r$
comparable to $P$, and the strict bounds on the
physical inputs. The real case of
Lemma~\ref{t:matched}(3) gives convergence of
the coefficients uniformly on the state disc.
This comparison does not assert that the changed
inputs lie on any test path.

Both proofs below will identify the limiting
order-zero equation by the last part of
Lemma~\ref{t:matched}. Its formulas $O_0$ and
$I_0^\sigma$ contain no cutoff or geometric
background. The identical limiting equations
therefore occur on the original comparison inputs
and on any receiving layout. The approximation
before taking the limit can use different cutoffs
on these two layouts.

\focus{A convention for inverse powers.}
A power \(1/v\) multiplying a kernel may
be treated in either of two ways. It may
increase its index \(D\) by one, using
multiplication by the monomial kernel. It
may alternatively keep the degree and all
indices unchanged and shift the coefficients
up by one place, inserting a zero in the
first place. This latter kernel has the
same bound up to a fixed constant by
Definition~\ref{t:kernel}, since its remainder
of order \(j\ge1\) is \(v^{-1}\) times the
old remainder of order \(j-1\), with
\(|v|^{-1}\le2/R\) and \(\mathcal T_{j-1}\le \mathcal T_j\).
We use the second convention unless the
factor is paired with a power of \(q\)
or expressly assigned a negative degree.

\subsubsection{The stable coordinate for a simple root}\label{t:absroot}
\source{Hilbert16/Transfer/Root/Recursion}
\source{Hilbert16/Transfer/Root/Balance}
\source{Hilbert16/Transfer/Root/Primitive}
\source{Hilbert16/Transfer/Root/Expansion}

\begin{proposition}[Approximate stable coordinate]\label{t:stablecoord}
Take the simple root with either orientation
$\epsilon=\pm1$ under the hypotheses of
Lemma~\ref{t:arguments}. Impose
\eqref{t:absolute-reserve} with $B$ sufficiently
large depending only on the model.
Let $v_a,v_b$ be the initial and final physical
endpoints and $\zeta,x_*$ the states there.
Fix a receiving layout, map, backgrounds and
the smaller domains of Lemma~\ref{t:contlaw}.
Then one may choose the cutoff width $\vartheta$
of \eqref{t:inread} before choosing a test.
Eventually on the zone of $r$ there are a coordinate
$\Phi^\sigma(v,z)$ and a scalar $\mathcal R^\sigma$
such that $|\Phi^\sigma(v,z)-z|<1/16$ for $|z|\le3/4$
along the entire contour and $|\mathcal R^\sigma|\le C$.
These bounds hold on each side for the corresponding
sign, and for either sign at real time, over the chosen
ordinary and shift domains. The transport identity is
\begin{equation}\label{t:grel}
 \Phi^\sigma(v_b,x_*)=
 e^{-L}e^{\epsilon\mathcal R^\sigma}
                 \Phi^\sigma(v_a,\zeta)+O(e^{-c U_r}),\qquad c>0.
\end{equation}
Replacing the outer readings by the expansion of
Lemma~\ref{t:matched} gives coefficients $H_j^\sigma$
of \eqref{t:relation} with $a=1$ and $H_j^\sigma=0$
for $j>1$. The resulting endpoint equation satisfies
items~1(a) and~2--5 of Lemma~\ref{t:recover}.
\end{proposition}
\begin{proof}
Write \(F(v,z)\) for the rescaled \(\widetilde f\)
in \eqref{t:gphysical}. Its terms are
\begin{equation}\label{t:gletter}
 f_\ell z^{d_\ell} q^{\omega i_\ell}P^{-\omega j_\ell}
                   v^{\omega(j_\ell-i_\ell)},
 \qquad i_\ell+j_\ell\ge1.
\end{equation}
Indices \(i_\ell,j_\ell\) sum the left and right
powers in units of \(\omega\). We construct a
coordinate \(\Phi(v,z)\), close to \(z\), with
coefficient \([z]\Phi=1\). Its desired transport
equation, with a rate \(R(v)\) to be found, is
\begin{equation}\label{t:gcoordinate}
 \partial_v\Phi+(-\epsilon\chi' z+F/v)\partial_z\Phi
          =(-\epsilon\chi'+R/v)\Phi .
\end{equation}
The linear coefficient forces
\(R=[z](F\partial_z\Phi)\).
For \(m\ne1\), put \(a_m=-\epsilon(m-1)\).
The coefficient of \(z^m\) must solve
\begin{equation}\label{t:gstep}
 (\partial_v+a_m)\Phi_m
   =-a_m\delta q\,\Phi_m/v
       -[z^m](F\partial_z\Phi)/v
       +[z^m](R(\Phi-z))/v .
\end{equation}
In particular the linear term is never inverted
at speed zero.

\paragraph{Construction by finite trees.}
Begin with \(z\) in \(\Phi\). Make all terms
on the right of \eqref{t:gstep} from earlier
terms, projecting onto \(m\ne1\), and apply
the nonzero rate inverse of
Lemma~\ref{t:kops}. In the term containing
\(R\), replace it by the indicated linear
coefficient formed from one letter and
one earlier term of \(\Phi\). Thus a new
term takes one previous term and one
\(\delta\), one previous term and one
letter, or two previous terms and one
letter. The two inputs in the last case
are ordered. Terms multiplied by a zero
integer are omitted. Form \(R\) itself
by the final linear-coefficient rule,
without an inverse. This description
indexes the terms by finite ordered
rooted trees. It defines each term before
any infinite summation is used.

Every resulting term in \(\Phi\) or
\(R\) has the form
\begin{equation}\label{t:gterm}
 f_\alpha z^m q^{\omega i_\alpha}
 P^{-\omega j_\alpha} A^\sigma_\alpha(v),
 \qquad
 (H,D,J)=(\omega j_\alpha,\omega i_\alpha,0).
\end{equation}
For \(R\) omit \(z^m\). The indices for
the two sides add under multiplication.
A \(\delta q/v\) step increases \(i\)
by \(1/\omega\) and includes \(\delta\)
in \(f_\alpha\). The extra inverse powers
in the other steps use the shift
convention of Section~\ref{t:smallabs}.
Hence the kernel claim follows by induction
from Lemma~\ref{t:kops}.

There is a fixed constant \(C\) such that
the bound of each kernel is at most
\(C^{n_\alpha}\), where \(n_\alpha\) is
one plus the number of \(\delta\)'s
and the sum of \(1+n_\ell+d_\ell\)
over letters, counted with multiplicity.
Indeed a derivative of a prior term of
degree \(m'\) incurs a factor \(m'\).
When a letter gives degree \(m=m'+d_\ell-1\),
we have \(m'\le m+1\), so
\(m'/|a_m|\le3\) for \(m\ne1\).
For the projection defining \(R\),
\(m'\le2\). At a \(\delta\) step the
factor \(a_m\) cancels the reciprocal
speed. There are at most a fixed number
of kernel operations at each vertex.
Also \(i_\alpha+j_\alpha+m\le C n_\alpha\).
The number of tree shapes with \(n\)
internal vertices is bounded by \(C^n\).
For instance list the vertex types,
including terminals, in depth-first
order, using at most \(2n+1\) symbols
from a fixed finite set. Summing the
letter and \(\delta\) factors independently
at these vertices proves \eqref{t:ksum}
with any fixed necessary reserve, by
\eqref{t:absolute-reserve}. The sum
excluding the seed can be made arbitrarily
small. Factors polynomial in \(n_\alpha\)
are absorbed by an extra exponential
in the reserve. The estimates hold for $|z|\le1$.
Cauchy's inequality gives estimates for each fixed
number of state derivatives on a smaller disc.

\paragraph{Truncation and its error.}
Sum the terms with weight
\(\psi(j_\alpha/(\vartheta U_r))\), taking
the cutoff size constant along the
physical contour. Denote the sums by
\(\Phi^\sigma,R^\sigma\). On the
contour the modulus of the nonordinary
part of \eqref{t:gterm} is at most
\[
 \widehat B_\alpha
 \left(\frac{|q|}{|v|}\right)^{\omega i_\alpha}
 \left(\frac{|v|+\omega j_\alpha}{|P|}\right)^{\omega j_\alpha}.
\]
For retained indices this costs at most
an exponential in \(n_\alpha\) with
fixed base, by \(|q|\le C|v|\),
\(|v|\le C|P|\) and \(\vartheta U_r\le|P|\).
The seed contributes $z$ exactly.
Choose $B$ in \eqref{t:absolute-reserve} so the
sum of the remaining majorants is less than
$1/16$ on $|z|\le1$. The required $B$ depends
only on the exponential base and the model.
The series and their \(v\)-derivatives
converge normally locally along the
contour. For the derivative one may
use the same bound on small discs about
the contour in the sector, then Cauchy.

To compute the error put
$\mathcal D_\epsilon=\partial_v-\epsilon\chi'(z\partial_z-1)$
and $w_j=\psi(j/(\vartheta U_r))$. Write
$\mathcal W$ for multiplication of each indexed term
by $w_j$. In a product, apply $\mathcal W$ \emph{after}
adding the indices. Initially these are rules on the
entries of the tree lists. They require no convergence
of an unweighted sum. The rule commutes with
$\mathcal D_\epsilon$ since the cutoff is constant along the
contour and multiplication by $\delta q/v$ changes
only $i$. Equations~\eqref{t:gstep} and the final
projection therefore give the following exact residual
for the weighted coordinate.
\begin{align}
 v\mathcal E_\sigma
  &:=v\mathcal D_\epsilon\Phi^\sigma+F\partial_z\Phi^\sigma-R^\sigma\Phi^\sigma
       \notag\\
  &= F\partial_z\mathcal W\Phi-\mathcal W(F\partial_z\Phi)
     +\mathcal W(R\Phi)-(\mathcal W R)(\mathcal W\Phi).
       \label{t:rootres}
\end{align}
For example, pair a letter of index $j$ with a term
of the coordinate of index $j'$. Differentiating the
inverse at their output contributes $-w_{j+j'}$,
while the field differentiating the input contributes
$w_{j'}$. The two terms from $R\Phi$ have net
coefficient $w_{j+j'}-w_j w_{j'}$. For state degree
one the same cancellation follows from the projection
defining $R$. Both differences vanish for
$j+j'\le\vartheta U_r/2$. Every
unmatched term therefore has total
size at least \(c_1\vartheta U_r\).
For outputs with nonzero cutoff,
every subterm satisfies the preceding
contour majorant, because its index $j$ cannot exceed the
output index. For
products of truncated inputs with
untruncated forcing, use the majorants
for each input separately and the
direct monomial bound from
\eqref{t:gletter} for the untruncated
letter. This latter bound needs no
cutoff. The differentiated state
powers cost at most a polynomial in
the total size. Spending a spare factor
\(e^{-c_2 n_\alpha}\) in the summed
majorants bounds $\mathcal E_\sigma$ by $O(e^{-c U_r})$ on
$|z|\le3/4$ all along the contour. In particular both
weighted products in \eqref{t:rootres} converge
absolutely there, justifying the pairing.
The identical argument for the final
projection gives
\[
 R^\sigma=[z](F\partial_z\Phi^\sigma)
                      +O(e^{-c U_r}).
\]
By the slow-layer integral bound in
Lemma~\ref{t:contlaw} and Cauchy in
\(z\), \(\int|R^\sigma|\,|dv|/|v|\)
over the contour is bounded uniformly.

Set \(\mathcal R^\sigma=\int_q^{v_+} R^\sigma(v)\,dv/v\).
The integrating factor
of \(-\epsilon\chi'+R^\sigma/v\) over
any part of that traversal is bounded
by the last integral estimate and
monotonicity of \(\Re w\).
Variation of constants in
\eqref{t:gcoordinate} on the actual
solution, using length $O(|P|)$, gives
\eqref{t:grel} with a possibly smaller $c>0$.
The sign in the primitive records the
direction of travel.

\paragraph{The logarithm of the rate correction.}
At \(q\) and at \(v_+\), \eqref{t:gterm}
gives exactly the two readings in
Lemma~\ref{t:matched}. Apply
\eqref{t:euler} to the kernel of each
term of \(R^\sigma\). The primitive
is the difference of the corresponding
two readings of its regular kernel,
plus a possible term
\[
 f_\alpha q^{\omega i_\alpha}P^{-\omega j_\alpha}
                 A_{\alpha *}\log(v_+/q)
\]
with the same cutoff. A nonzero
\(A_{\alpha *}\) requires
\(\omega(j_\alpha-i_\alpha)\ge0\).
Every term of \(R^\sigma\) contains
a letter, so \(j_\alpha+i_\alpha\ge1\).
In particular \(j_\alpha\ge1\) for
a nonzero residue. Write its contribution
as
\[
 f_\alpha Y_\omega X_\omega^{j_\alpha-1}
               q^{-\theta_\alpha}A_{\alpha *}.
\]
This is \(Y_\omega\) times an inner reading
with the right count decreased by one,
a shifted cutoff and \(C_0=\omega\).
The cost \(C_2(1+H_\alpha)\) of the
primitive is absorbed by the spare
exponential. Thus Lemma~\ref{t:matched}
applies to every part of \(\mathcal R^\sigma\).
In particular there is no unsuppressed
large logarithm in its exponential.

Replace the outer readings in
\eqref{t:grel} by \eqref{t:outside}.
The relation retains error
\(O(e^{-c''U_r})\), since the rate
integral and all the other factors
are bounded. The new \(\Phi^\sigma\)
at the target is \(H_0^\sigma\) of
Lemma~\ref{t:recover}, close to \(x\)
on its disc. The negative of the
exponential rate correction times
the initial coordinate is $H_1^\sigma$.
In item~3 of Lemma~\ref{t:recover} take
$B=1$ and $G=H_1^\sigma$. Indeed, apply the
exponential to the matched rate correction with
its orientation sign and multiply by minus the
matched initial coordinate. These operations
preserve the clean development by
Lemma~\ref{a:exactcalc}(1),(3) and, for smooth
sequence tests, by Lemma~\ref{a:smoothclosure}.
Since the initial state is an independent
ordinary input, both the live and the frozen
formulas for $G$ may ignore the final state $x$.
The summable majorants for the
readings hold on \(|x|<1\), and
the rate correction is independent
of the state. Both coefficients
are bounded on the zone of \(r\).
For \(\epsilon=1\) the target uses
the outer column, and for
\(\epsilon=-1\) it uses the inner
reading. In either case the
limiting target coordinate is
within \(1/8\) of \(x\) by the
small bound on all terms other
than \(z\). The lower formulas
agree with the new coefficients
on the flank by construction.
Lemma~\ref{t:matched} gives
joint clean developments for
divergent \(q\) and separate ones
for each fixed sector for ordinary
\(q\). In the latter case the
target limit can depend on the
sector only for \(\epsilon=-1\),
through the ordinary inner reading.
Use \(a=1\) and zero for the remaining
coefficients. At \(N=0\) the discarded
term is \(O(e^{-\Re L})\).
At the real comparison inputs described above both
signs give \eqref{t:grel} for the same $x_*$.
Since $\mathcal R^\sigma$ and the initial
coordinate are bounded, the target coordinate
is $o(1)$ there. Its order-zero limit comes
from $O_0$ or $I_0^\sigma$ of
Lemma~\ref{t:matched}(3), and uses only
bounded physical inputs. This verifies
item~5 in both orientations.
\end{proof}

\subsubsection{A first integral for the additive annulus}\label{t:absfirst}
\source{Hilbert16/Transfer/Annulus/Grid}
\source{Hilbert16/Transfer/Annulus/Parameter}
\source{Hilbert16/Transfer/Annulus/Primitive}
\source{Hilbert16/Transfer/Annulus/Legal}

Write \(F(v,z)\) for the right side of
\eqref{t:hphysical}. Use the phase
\[
 E_{lm}(v)=\exp\big(-\omega l(\chi(v)-q)
                         -\omega m(P-\chi(v))\big),
 \qquad l,m\ge0 .
\]
\begin{symbols}{Indices for the annulus (see also Table~\ref{tab:endkey})}
$\ell,\ d_\ell,\ n_\ell$ & A Taylor monomial of the field, its degree in the state and its number of layer factors.\\
$\alpha,\ d_z,\ n_\alpha$ & A list of operations, the resulting state degree and the weighted length of the list.\\
$l,m,\ a$ & Phase labels in $E_{lm}$ and the signed rate $a=\omega(m-l)$.\\
$\mathcal L_q,\ p$ & The logarithm $\log v-\log q$ and its power.\\
$u,\ H,\ J,\ D$ & Number of degree increases and the three kernel indices in \eqref{t:hindices}.\\
$B_{\rm in},B_{\rm out},B_\alpha$ & Input and output weights for the sums and a bound for one kernel.\\
\end{symbols}
Each Taylor letter of \(F\) takes the form
\begin{equation}\label{t:hletter}
 f_\ell z^{d_\ell} E_{lm}(v)
 (q/v)^{\omega i}(v/P)^{\omega j}
 (v/q)^\lambda(v/P)^\nu .
\end{equation}
Here \(l,m,i,j\) are nonnegative integers,
\(l+m\ge1\), and \(\lambda,\nu\) are signed
multiples of \(\omega\). The first two powers
record the slow layers, the last two the
powers belonging to the fast layers.
In this calculation put \(K=K_f\) from
\eqref{t:pivotchoice}. Then
\(|\lambda|\le Kl,\ |\nu|\le Km\) on
the given generators, hence on their sums.
We have $12K/\omega\le b$ by
Construction~\ref{t:restrictions}.

The coordinate \(\Phi\) starts with \(z\)
and is to satisfy
\begin{equation}\label{t:hcoord}
                  \partial_v\Phi=-F\partial_z\Phi .
\end{equation}
We first describe its terms. Put \(\mathcal L_q(v)=\log v-\log q\).
For each term use the form
\begin{equation}\label{t:hterm}
 f_\alpha z^{d_z} \mathcal L_q(v)^p E_{lm}(v)
             q^{\omega i-\lambda} P^{-\omega j-\nu}
                        A_\alpha^\sigma(v).
\end{equation}
The phase labels and all the power labels add
when a letter is appended. Additional steps
described below may add \(1/\omega\) to \(i\).
We keep a count \(u\) of integrations that
raise the degree by one. The indices and
degree of the kernel are
\begin{align}
 H&=\omega j+2K\min(l,m)+u,\quad
 J=K|l-m|,\notag\\
 D&=\omega i+K(l+m)-\lambda-\nu,\qquad
 \theta=\omega(j-i)+\lambda+\nu+u .
                                                     \label{t:hindices}
\end{align}
All three indices are nonnegative. The common charge of Definition~\ref{t:charge}
accounts for the term $2K\min(l,m)$ in $H$. In particular
\(E_{lm}=e^{-\omega \min(l,m)L}
 E_{l-\min(l,m),m-\min(l,m)}\).

\paragraph{The three operations.}
For the seed \(z\) all labels and indices
except \(d_z=1\) vanish. To append a letter
differentiate the old state power and
multiply by the negative of that letter.
Stop this step if the state derivative
vanishes. With the outside powers, the
state and the ordinary factors suppressed,
the source for a new term is now
\(E_{lm}\mathcal L_q^p A(v)\), where \(A\) is
the old kernel times a monomial kernel.
In the product reallocate from \(J\)
to \(H\) as in \eqref{t:hindices}.
The amount reallocated is nonnegative
by the triangle inequality for \(|l-m|\).
Put \(a=\omega(m-l)\).

If \(a\ne0\), use the inverse of
\(\partial_v+a\) on \(A\), giving \(Z\).
The condition \(12J\le b|a|\) follows
from the choice of \(b\). The term
\(E_{lm}\mathcal L_q^p Z\) has derivative equal
to the source plus
\[
 E_{lm}\big(a\delta q\, \mathcal L_q^p Z/v+
                         p \mathcal L_q^{p-1}Z/v\big).
\]
Enter the negatives of these two errors
as new sources at the same phase. The
first, called the correction for \(\chi'\),
increases \(i\) by \(1/\omega\), multiplies
the ordinary factor by \(\delta\) and
the kernel by \(-a/v\), counted in
\(D\). The second, called logarithmic
differentiation, decreases \(p\) by
one, shifts the inverse-power coefficients
for \(1/v\) as in Section~\ref{t:smallabs},
and multiplies by \(-p\). Omit it
for \(p=0\). Apply the nonzero rate
inverse again to each new source.

If \(a=0\), also \(J=0\).
There are two sources for the zero-rate equation.
For a letter set $C=vA$, which increases $u$
and $H$ by one. For a source
$E_{lm}\mathcal L_q^p C/v$ from logarithmic
differentiation use its kernel $C$ unchanged,
with the same $u$ and $H$. In both cases
\eqref{t:euler} separates the constant coefficient
$C_*$ of $C$ and supplies $Z$ with $vZ'=C-C_*$.
The primitive includes the two terms
\begin{equation}\label{t:hprimitive}
 E_{lm} \mathcal L_q^p Z,\qquad
 E_{lm}\frac{\mathcal L_q^{p+1}}{p+1} C_*,
 \qquad v Z'=C-C_* .
\end{equation}
Their combined derivative is the desired
source plus \(E_{lm}p \mathcal L_q^{p-1} Z/v\).
Only this last error is entered as
a new negative source. The logarithmic
term with constant kernel has already
been differentiated in the combined
identity. In particular no further
correction for its derivative is made.
A logarithmic differentiation at equal
phase labels generates no new nonzero
residue. Its source kernel is \(Z\), whose
\(v^0\) coefficient vanishes by the Euler
part of Lemma~\ref{t:kops}.

These rules can be read recursively as
a list of operations leading from the
seed to a single term. At any generated
term a new letter can be appended.
The other allowed choices are the
indicated corrections for its defects
of differentiation. For
\eqref{t:hprimitive} retain a mark
distinguishing its two outputs, so
that only the regular one permits
the indicated correction. This gives
all terms of \eqref{t:hterm} by finite
lists, with signs and scalar
multiplicities included in the
kernels. Formula \eqref{t:hindices}
holds at every step by the product
rule and the choices for \(1/v\).
The ordinary factor is a product of
Taylor factors and powers of \(\delta\).

Table~\ref{t:listops} gives a way to check the indices
in a long list. The elementary cost of each step is
the factor by which a bound for the input kernel is
multiplied. The letter factor $f_\ell$ and the factor
$\delta$ are kept in the ordinary coefficient $f_\alpha$.
\begin{localtable}\small
\caption{Changes to the indices of \eqref{t:hterm}. Write
$I=(l,m,i,j,\lambda,\nu)$ and $I_\ell$ for the same six
indices on a letter. Entries are increments. In a cost,
$d_z$ and $p$ are the incoming state and logarithm degrees and $H$ is the new
kernel index. Constants $C$ are independent of the list.}
\label{t:listops}
\medskip
\noindent\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}X c c c c l@{}}
\toprule
Operation & $\Delta I$ & $\Delta d_z$ & $\Delta p$ & $\Delta u$
 & Cost at most\\
\midrule
Append $\ell$ & $I_\ell$ & $d_\ell-1$ & 0 & 0 & $Cd_z$\\[2pt]
Invert at rate $a\ne0$ & 0 & 0 & 0 & 0 & $C/|a|$\\[2pt]
Form $\chi'$ correction & $(0,0,1/\omega,0,0,0)$ & 0 & 0 & 0 & $C|a|$\\[2pt]
Differentiate log power & 0 & 0 & $-1$ & 0 & $Cp$\\[2pt]
Euler, regular term & 0 & 0 & 0 & $\iota$ & $C(1+H)$\\[2pt]
Euler, residue term & 0 & 0 & $1$ & $\iota$ & $C(1+H)/(p+1)$\\
\bottomrule
\end{tabularx}
\end{localtable}
Here $\iota=1$ after an append and $\iota=0$ after
logarithmic differentiation. For the $\chi'$ correction
the next inverse cancels the factor $|a|$. At zero
rate, only the regular term can lead to a logarithmic
differentiation. The triple $(H,D,J)$ for each output
is recomputed from \eqref{t:hindices}.

\begin{example}[How two fast layers give a logarithm]\label{t:annworked}
Let $\delta=0$, $\omega=1$, $K_f=1$. Take the two
terms of the field
\[
        A z e^{-(v-q)},\qquad B(q/v)e^{-(P-v)} .
\]
Here $B$ can include the amplitude of a slow left
layer $q/v$ and that of a fast right layer. All
the fast power exponents are zero. Follow the list
that appends the left fast layer first.
\begin{enumerate}
\item The seed $z$ gives source $-AzE_{10}$ and
rate $-1$. Its primitive is $AzE_{10}$, since
$\partial_v E_{10}=-E_{10}$. The indices are
$I=(1,0,0,0,0,0)$, $(d_z,p,u)=(1,0,0)$.
\item Differentiate this primitive in $z$ and multiply
by the negative of the other letter. The source is
$-ABq E_{11}/v$. Now $E_{11}=e^{-L}$ is constant
in $v$. The kernel in the Euler equation is constant,
so only the residue term remains. The output is
\[
                -ABq\,e^{-L}\log(v/q).
\]
Its indices are $I=(1,1,1,0,0,0)$, $(d_z,p,u)=(0,1,1)$.
Formula~\eqref{t:hindices} gives $(H,D,J)=(3,3,0)$
and degree zero, as required for a constant kernel.
\end{enumerate}
At the inner endpoint the term is zero. At the outer
endpoint it contains a large logarithm, but also one
power of $e^{-L}$. Had we appended the right layer
first, the resulting term would have been independent
of $z$ and the other append would have given zero.
Thus the \emph{order} of the letters matters.
\end{example}

\subsubsection{Bounds at fixed common charge}\label{t:abscost}
\source{Hilbert16/Transfer/Annulus/Cost}
\source{Hilbert16/Transfer/Annulus/Terms}
\source{Hilbert16/Transfer/Annulus/Pooling}
\source{Hilbert16/Transfer/Annulus/Fault}

Fix \(N\ge0\) and for now retain only
lists with \(\min(l,m)\le N\). Both
phase labels increase weakly, so this
restriction holds at all earlier
stages of a retained list. Define
\[
 n_\alpha=1+
    \sum_{\ell\text{ appended}}(1+d_\ell+n_\ell)
        +\#\{\text{steps that append no letter}\}.
\]
Count repeated uses of the same letter separately.
Each correction for $\chi'$ and each logarithmic
differentiation adds one to $n_\alpha$.
All state degrees, powers and indices
in the list are bounded in absolute
value by \(C n_\alpha\), with fixed
\(C\) from the rate lists. Every
appended letter contributes at least
one to \(l+m\). An append ending
at equal labels therefore occurs
among the first \(2N\) appends.
Consequently \(u\le2N,\ p\le2N\),
and the number of logarithmic
differentiations is at most \(2N\).
For the last assertion, nonzero
logarithmic powers can be created
only at an append ending at equal
labels. Each logarithmic differentiation
consumes one, by the zero residue
property in \eqref{t:hprimitive}.
Thus
\[
                     H\le\omega j+2(K+1)N .
\]

The following uniformity in $N$ is a feature of the
annulus construction in \cite{LeanH}. A separate choice
of the amplitudes for each $N$ would give no single
domain on which to apply the uniqueness theorem.

\begin{lemma}[One amplitude bound for every charge]\label{t:cost}
For every $B_{\rm out}\ge0$ there is a finite $B_{\rm in}$
depending only on $B_{\rm out}$ and the fixed model
constants. Impose \eqref{t:absolute-reserve} with
$B=B_{\rm in}$. Then for every integer $N\ge0$
\[
   B_\alpha\le C_N e^{C n_\alpha}
       \quad(\min(l,m)\le N),\qquad
   \sum_{\min(l,m)\le N}\|f_\alpha\|\widehat B_\alpha
                     e^{B_{\rm out} n_\alpha}\le C'_N .
\]
Here $B_\alpha$ is a kernel bound in \eqref{t:hterm}
and $\widehat B_\alpha$ is as in \eqref{t:nk}.
Neither $C$ nor $B_{\rm in}$ depends on $N$.
When $N=0$, the sum with the seed omitted can be made
arbitrarily small by increasing $B_{\rm in}$.
\end{lemma}
\begin{proof}
A correction for \(\chi'\) costs
a fixed factor, since the speed
factor cancels the reciprocal
speed in the inverse. A logarithmic
differentiation or an append costs
at most \(C n_\alpha^2\), using
the bound on state and logarithmic
degrees and the linear loss in
\eqref{t:euler}. After appending the $t$th
letter, if $t>4N$ then
\[
 |m-l|=l+m-2\min(l,m)\ge t-2N>t/2 .
\]
The inverse of $\partial_v+a$ has a factor
$1/|a|=1/(\omega|m-l|)$, so the bound
for this step is $C n_\alpha/t$.
If there are $T$ letters in all, the product
of these bounds for $4N<t\le T$ is at most
$C^T(4N)!\max(1,n_\alpha^T/T!)$,
which is at most \(C_N e^{C'n_\alpha}\).
At most \(6N\) of the other factors
are quadratic in \(n_\alpha\).
For each \(N\) any such polynomial
is bounded by \(C_N e^{n_\alpha}\).
This proves the kernel bound with
a fixed exponential base.

Fix the number \(t\) of letters appended and the
number \(c\) of corrections for \(\chi'\).
There are at most \(2N\) logarithmic differentiations.
Record the type of each operation and its mark,
if any, as a symbol from a fixed finite alphabet.
There are at most \(C_N C^{t+c}\) such lists. At the appends
sum the weighted norms of letters
independently. Each correction for
\(\chi'\) carries a factor \(\delta\).
More explicitly, choose $B_{\rm in}$ to cover
$B_{\rm out}+C$ and the fixed linear cost in
$n_\alpha$ of passing from $B_\alpha$ to
$\widehat B_\alpha$. Increase it until
$C e^{-B_{\rm in}}<1/2$ for the base in the
list count. Up to a constant depending on $N$,
summing the resulting bounds now costs at most
$\sum_{t,c\ge0}2^{-t-c}$. The bounded number of
extra logarithmic operations is absorbed into that
constant. For \(N=0\) the sum
excluding the seed can be made
arbitrarily small.
\end{proof}

\subsubsection{The approximate first integral}
\begin{proposition}[Approximate first integral]\label{t:firstintegral}
Take the annulus under the hypotheses of
Lemma~\ref{t:arguments}. Impose
\eqref{t:absolute-reserve} with $B$ sufficiently
large depending only on the model. For each
receiving layout, map, backgrounds and smaller
domains as in Lemma~\ref{t:contlaw}, one can fix
the cutoff width $\vartheta$ of \eqref{t:inread}
before the tests and independently of $N\ge0$.
For each $N$ let $\Phi_N^\sigma(v,z)$ be the sum
of all terms \eqref{t:hterm} of
common charge $\min(l,m)\le N$ (including the
seed $z$), each weighted by
$\psi(j/(\vartheta U_r))$. On the zone of $r$,
at the actual endpoint of Lemma~\ref{t:contlaw}(ii),
\begin{equation}\label{t:hrel}
 \Phi_N^\sigma(v_+,x_*)-\Phi_N^\sigma(q,\zeta)
     =O_N\big((1+|P|)^{C_N}e^{-\omega(N+1)\Re L}
                                    +e^{-c_N U_r}\big),\qquad c_N>0 .
\end{equation}
Grouping these expressions by endpoint order and
replacing the outer readings as in
Lemma~\ref{t:matched} gives one sequence of
coefficients $H_j^\sigma$ for \eqref{t:relation},
with $a=\omega$. The resulting endpoint equation
satisfies items~1(a) and~2--5 of
Lemma~\ref{t:recover}.
\end{proposition}
\begin{proof}
\focus{How many exponential factors can be retained?}
The choice of $\vartheta$ below is independent of $N$.
On the contour a term with nonzero
cutoff has, apart from its ordinary
and state factors, the following
bound for \(0\le n\le\min(l,m)\),
\(n\le N+1\),
\begin{equation}\label{t:credit}
 C_N (1+|P|)^{C_N} e^{-\omega n\Re L}
                            \widehat B_\alpha e^{C n_\alpha}.
\end{equation}
Here \(C\) is fixed. To check this,
apply \eqref{t:nk} to the kernel
and write the factors before the
growth term as
\[
 |\mathcal L_q(v)|^p |v|^u |q/v|^{\omega i}
 |v/P|^{\omega j} |v/q|^\lambda
                  |v/P|^\nu |E_{lm}|.
\]
The first two factors are polynomial
in \(1+|P|\) for fixed \(N\).
Use \(H\le\omega j+2(K+1)N\)
in the growth term
\((1+H/|v|)^H\). Its first
\(\omega j\) powers combine with
\(|v/P|^{\omega j}\) exactly as
in \eqref{t:matchtail}, since
\(|v|\le C|P|\) and \(j\le |P|\).
The extra fixed powers cost a
polynomial, with an additional
constant depending only on \(N\).
Use \(|q|\le C|v|\) for the
left slow factors. For the fast
powers put \(B_A=\max(|v/A|,|A/v|)\).
Their product is at most
\(B_q^{Kl}B_P^{Km}\). Remove
\(n\) exponents at each end, leaving
the factor \(e^{-\omega n\Re L}\)
and the power cost \((B_q B_P)^{Kn}\).
This cost is at most a fixed
polynomial for \(n\le N+1\).
The remaining factors are bounded by
\[
\bigl(B_q^K e^{-\omega\Re(\chi(v)-q)}\bigr)^{l-n}
\bigl(B_P^K e^{-\omega\Re(P-\chi(v))}\bigr)^{m-n}.
\]
Equation~\eqref{t:powerdamp} bounds this product
by \(C^{l+m}\). Thus a single logarithmic
pivot suffices even for unbounded phase labels.
The powers from the \(n\) removed pairs cost
only the polynomial already allowed at fixed \(N\).
This proves \eqref{t:credit}.
For \(N=n=0\) the polynomial factor
is unnecessary, since \(u=p=0\)
and \(H=\omega j\).

A retained term multiplied by a new,
untruncated Taylor letter satisfies
the same estimate with the total
phase labels and total size, for
\(n\le N+1\) permitted by these
labels. Indeed the growth term
comes only from the old kernel,
the extra slow factors are bounded
exponentially in the size of the
letter, and the fast powers can
be estimated together after the
labels are added. This observation
is needed when the new append
would exceed the charge cutoff.
It avoids using a kernel estimate
at the new, possibly much larger
common charge.

\paragraph{The defect of the first integral.}
The preceding bounds give normal
convergence on the contour, also
for state differentiation on a
smaller state disc. For local
\(v\)-derivatives, move slightly
inside the fixed sector margin
and use Cauchy. On small discs of
fixed radius the exponential change
in \(E_{lm}\) is at most \(C^{l+m}\),
since \(\chi'\) is bounded there.
All geometric estimates have room
for this fixed reserve. Equivalently
one can use directly the differential
equations for the inverse and
\eqref{t:hprimitive}.

\paragraph{The residual after both cutoffs.}
Write $F_\ell$ for the full term in \eqref{t:hletter},
and $\Phi_\alpha$ for the term in \eqref{t:hterm},
including the seed. Define a weight on index triples by
\[
 w_N(l,m,j)=\mathbf1_{\min(l,m)\le N}\,
                        \psi\big(j/(\vartheta U_r)\big).
\]
In $w_N(\ell+\alpha)$ add just these three indices.
Then
\begin{equation}\label{t:annres}
 \partial_v\Phi_N^\sigma+F\partial_z\Phi_N^\sigma
   =\sum_{\ell,\alpha}
    \big(w_N(\alpha)-w_N(\ell+\alpha)\big)
                          F_\ell\,\partial_z\Phi_\alpha .
\end{equation}
Indeed the new primitive differentiates to
$-F_\ell\partial_z\Phi_\alpha$ with the weight of
the output. Its two correction terms retain $l,m,j$,
so their contributions cancel with the corresponding
derivatives of the correction primitives. In
\eqref{t:hprimitive} the two primitives also have
identical weights. The term from $F\partial_z\Phi_N^\sigma$
has the weight of the input. This proves the formula
by pairing individual entries of the lists. The following
bounds justify summing the paired terms.

If the new common
charge exceeds \(N\), the old term
times the new letter is bounded by
\eqref{t:credit} with \(n=N+1\).
Otherwise any difference in the
weights requires new \(j>\vartheta U_r/2\).
This implies total size at least
\(c\vartheta U_r\). For a nonzero new
weight the old kernel is within
the same size cutoff in \(j\).
Use \eqref{t:credit} at \(n=0\)
for the old term times the letter
and spend a spare exponential of
total size. Lemma~\ref{t:cost}
proves that the summed defect is
\[
 O_N\big((1+|P|)^{C_N}
            e^{-\omega(N+1)\Re L}+e^{-c_N U_r}\big).
\]
Integrating along the orbit adds
only a polynomial factor by
Lemma~\ref{t:contlaw}. This proves \eqref{t:hrel}.

\focus{Grouping the terms at each endpoint.}
\source{Hilbert16/Transfer/Annulus/Terminal}
\source{Hilbert16/Transfer/Annulus/Expansion}
\source{Hilbert16/Interior/SectorUniformG}
\source{Hilbert16/Interior/SectorUniformH}

At the inner end \(v=q\) the phase is
\(e^{-\omega m L}\) and \(\mathcal L_q=0\). Thus
only \(p=0\) contributes. At the outer
end \(v=v_+\) the phase is
\(e^{-\omega l L}\). For the expansions
through charge \(N\) drop all terms
with \(m>N\) at the inner end and
with \(l>N\) at the outer end.
The error is \(O_N((1+|P|)^{C_N}
e^{-\omega(N+1)\Re L})\). To see this
for \(v=q\), repeat the proof of
\eqref{t:credit}, removing \(N+1\)
right factors and leaving the left
factors unchanged. All the exponential
cost is then the desired real one.
There is at most a polynomial loss
from \(B_P^{K(N+1)}\). For \(v=v_+\)
remove \(N+1\) left factors and
argue in the same way. Summability
uses the fixed common-charge bound
already in force. Among the remaining
terms it is redundant, since
\(\min(l,m)\) is at most the label
of the opposite end. Hence for each
endpoint charge the terms defining
its coefficient are independent
of the choice of \(N\) above it.

Suppress \(f_\alpha z^{d_z}\), the cutoff
and the attenuating exponential.
At the inner and outer ends the
respective factors of \eqref{t:hterm}
are, by \eqref{t:hindices},
\begin{align}
 &q^u X_\omega^{\nu/\omega}\,
           X_\omega^j K_\alpha^\sigma(q) \qquad (p=0),
                                                     \label{t:innerfactor}\\
 &P^u X_\omega^{-\lambda/\omega}
       \log(v_+/q)^p\,
           X_\omega^i \Lambda^{\theta_\alpha} K_\alpha^\sigma(v_+).
                                                     \label{t:outerfactor}
\end{align}
The \(\nu\)'s at fixed \(m\) and the
\(\lambda\)'s at fixed \(l\) belong to
finite sets, by the mesh and the bounds
\(Km,Kl\). Also \(u,p\) are bounded
at each fixed endpoint charge.
Collect equal outside factors in
these two formulas. They are signed
convergent expressions of at most
polynomial growth on the zone of \(r\),
by Section~\ref{t:match}.
Inside each such group the remaining
sum is exactly one of
\eqref{t:inread} and \eqref{t:outread}.
The hypotheses of
Lemma~\ref{t:matched} follow from
\eqref{t:hindices} and
Lemma~\ref{t:cost}. We can choose
a single cutoff constant in each
inner sum and one in the replacement
outer columns, independently of
\(N\). Indeed the constants needed
in choosing the cutoffs in that
lemma use the fixed kernel bounds,
the leading clock coefficients
and bounds on the units and
backgrounds on fixed ordinary
domains. The additive
\(2(K+1)N\) in \(H\) only changes
how far out the estimates start.
The ordinary domain is likewise
independent of \(N\). In particular
the state powers in the groups
have norm at most one on
\(|z|<1\), so the very same
summable bounds give all the
readings and their developments
on this state disc.

At charge zero both outside
factors are 1. If \(m=0\) there
has been no right fast factor
and \(\nu=0\). If \(l=0\)
there has been no left fast
factor and \(\lambda=0\).
In both cases \(u=p=0\), since
no append could have made the
two labels equal. The charge-zero
endpoint coordinates are uniformly
close to their seed \(z\),
by \eqref{t:credit} for \(N=n=0\)
and the smallness clause of
Lemma~\ref{t:cost}. Indeed the sum of the norms of the corrections
to the seed is small. Discarding any of these
corrections leaves that bound intact.

Replace the outer sums in
\eqref{t:hrel} by their matched
columns. The polynomial factors
in \eqref{t:outerfactor} preserve
the exponential error in \(U_r\)
with a reduced constant. Subtract
the inner readings at \(\zeta\)
from the outer readings at the
independent state \(x\), separately
at each endpoint charge. The result
is \(H_j^\sigma(x)\) of
Lemma~\ref{t:recover}, with
\(a=\omega\). For \(j=0\) its
limiting distance from \(x\)
on the stated disc is at most
\(|\zeta|\) plus two arbitrarily
small correction bounds, hence
less than \(1/8\). All the estimates
hold also on the positive ray with
both signs, by the contour proof.
The signed outside factors are
independent of \(x\), and the
groups of readings give the
concentrating factors on the same
state disc. Their lower formulas
are those just used in the relation
on the flank. As for the simple root,
use the joint development when
\(q\) diverges and the two fixed
sectors when \(q\) is ordinary.
Finally both order-zero limits use
only bounded physical inputs by
Lemma~\ref{t:matched}(3), including $q$ if it
is finite. At the real comparison inputs
the $N=0$ error is $o(1)$ and the two
equations refer to the same state by
Lemma~\ref{t:contlaw}(iii). These two
order-zero limits therefore satisfy item~5.
\end{proof}

\subsection{Uniform action for unbounded relative length}

\begin{proposition}[Unbounded relative length]\label{t:sectoruniform}
For either additive model there is a real
restriction of Definition~\ref{t:boxes}, chosen
from the model alone, with the following property
on that and every further restriction. Take a
selection as in Definition~\ref{t:selection}. Suppose \(L\) is a clock
\eqref{t:action} of leading index \(r\) and coefficient
\(\rho\). Suppose \(q\) is ordinary with centre at least
\(b_0\), or a clock of leading index \(s<r\).
Require the rows \(A_r\) and, when applicable, \(A_s\)
to be supported on dependent indices. Take the physical
inputs other than $q,p_+$ to be ordinary, with limiting values in
the closure of the restricted boxes.

The total complex representative $E_x^{\mathbb C}$
defined before Lemma~\ref{t:contlaw} satisfies
\eqref{t:realholo} and \eqref{t:realshift}.
The shifted function $\mathcal E_x$ of
\eqref{t:shifted} is a uniform action in the sense
of Definition~\ref{a:uniform}. It satisfies
{\rm(Q)} and {\rm(U1)--(U5)} of
Definition~\ref{a:jointaction}.
Its limiting germ is the small zero of the limiting
equation at endpoint order zero in Lemma~\ref{t:recover},
in the original state scale.
\end{proposition}
\begin{proof}
We verify the four hypotheses of Lemma~\ref{t:total}.
Steps (U1), (U2) and (U5) identify the endpoint,
tree and central leaves for hypothesis~1.
Steps (U2) and (U3) give the row
formulas and derivative bounds of hypothesis~2.
Steps (U4) and (U5) give the errors and limits of
hypothesis~3. Step (Q) fixes the common choices in
hypothesis~4 before we use the endpoint equation.

\focus{Real restriction.}
Use steps 1 and 2 of Construction~\ref{t:restrictions}.
All the restrictions used by
Propositions~\ref{t:stablecoord} and~\ref{t:firstintegral}
are met by this choice, since the weights in
\eqref{t:absolute-reserve} are fixed independently
of the flag and of $N$. Shrinking a box or raising
$b_0$ preserves every margin. The strict inequalities
on the clocks are unchanged.

\focus{What survives a rate map.}
Take an arbitrary receiving layout on a proper
filter, a faithful map $\iota$ and analytic background
germs with centre as in Definition~\ref{a:uniform}.
The new anchors may be unrelated to the original
selection. Apply Lemma~\ref{t:enlarge}. Write $r,s$
for the image indices of the divergent clocks. They
were dependent. Their rows now have zeros at unused
positions, so $c(r),c(s)$ and the last index $d$ of
the difference in \eqref{t:auxratio} are the images
of the old indices. Omit $s,c(s)$ when $q$ is bounded. The sign
$\Delta_d>0$ persists. Every nonzero entry of these
rows was on a dependent node, which remains
dependent. These are all the row identities the
proof uses. An old free node may now be dependent.
For instance the new $r-1$ can be an inserted
node. In each estimate below $w_i$ and the side
function at $i$ are those of the receiving layout,
including at inserted indices.

\focus{Complex domains.}
For each clock fix a bounded complex disc of offset changes.
For ordinary \(q\) choose the disc about its centre small
enough to lie well inside both sectors. Restrict the
remaining physical slots to discs inside the analytic
and smallness margins. Work on smaller compact subsets of
these discs and of a domain of the new backgrounds.

\focus{(U1) The root must represent the prescribed endpoint.}
Fix the base threshold $A_0$ for $A_{\rm sd}$
on the receiving layout.
Use the finite list of clocks, dependent rows and
positive monomial generators in
Section~\ref{t:match}, with room in the lower
bounds by half the leading term. Include also
the flag's threshold in Lemma~\ref{a:price}.
For a moving test use Lemmas~\ref{a:exactgeo}
and~\ref{a:exactprice}.
Only the composed backgrounds on the path need
the symmetry required by Definition~\ref{a:bandinputs}.
The other ordinary inputs can take any
values in their chosen compact sets.
In particular we impose no reality condition
on them and no bound on their time derivatives. The side estimates
use $A_{\rm sd}$ and the fixed coefficients
of the rows. The base threshold is independent
of the test, in particular of its side power
$K_{\rm sd}\ge2$.

For the supplementary smooth sequence tests use the actual
geometric ordinary argument, including the perturbations
of Section~\ref{a:near}. By Lemma~\ref{a:room} a
change bounded by a constant times the eighth power
of the absolute height preserves the available node
moduli, real parts and cosines up to relative $o(1)$.
For these tests, with $2<K_{\rm sd}<4$, we can
also increase $K_{\rm sd}$ slightly and widen the
inner and flank margins.
At levels \(i\ge r\), apply
Lemma~\ref{t:enlarge} to \(L,q,P=L+q\) where divergent.
By nesting this gives
\[
  \Re L\ge\rho R_r/2,\qquad
  \frac{|P|}{U_r}\to\rho,\qquad
  \frac{|q|}{|P|}\to0,\qquad
  \frac{\log(2+|P|)}{\Re L}\to0.
\]
The same estimates hold with bounded clock displacements.
In particular \(100C_{\rm piv}\log|L|<\Re L\) eventually
for every such fixed side. Lemma~\ref{t:contlaw}
supplies the sector and state margins on the
contour with the fixed model constants.
The estimates for
the actual endpoint apply on the whole displacement
polydisc and on the small balls used for exact freezing.

Continuation along the three successive pieces with
the given initial condition gives a holomorphic germ
in all independent physical inputs. Indeed each piece
parametrized by $[0,1]$ varies holomorphically, and
Lemma~\ref{t:contlaw} keeps the solution strictly
inside the analytic domain. We are in the open set defining $E_x^{\mathbb C}$.
Use that function itself at the root, with the
physical arguments read after projection and
displacement. This is equality of functions,
hence also eventual equality on the interior
filter in Definition~\ref{a:interior}.
On the original real product filter we still
have $L/q\to\infty$ by Lemma~\ref{s:stable}
and the sequence argument at the start of
Proposition~\ref{t:boundedcase}. Lemma~\ref{t:contlaw}(iii)
identifies the endpoint with that of the real solution
in the prescribed orientation. The inverse along the
polygon lies on the branch
$v>q/2$ of Remark~\ref{t:realvalue}. The
state and contour margins are strict. Thus
near each late point the same agreement holds
for all sufficiently small independent real
increments, proving~\eqref{t:realshift}.
The strict margins also persist for small complex
changes of the real input. Holomorphic dependence
on each of the three pieces gives \eqref{t:realholo}.
Auxiliary slots absent from the field have zero effect.

\focus{(Q) The domains and base threshold must precede all orders.}
For the root, Proposition~\ref{t:stablecoord} gives
two coefficients. For the annulus,
Proposition~\ref{t:firstintegral} gives infinitely
many. We must check the quantifiers in item 1 of
Lemma~\ref{t:recover} \emph{before} invoking it.

Choose the two cutoff constants in
Lemma~\ref{t:matched} from the bounds on the units
of Lemma~\ref{t:arguments}, the clock coefficients
and the fixed factorial bound. Use smaller ordinary
and shift polydiscs once for all the orders.
Increasing the endpoint order can increase $C_0$
in the kernel bound and the prefactor of
\eqref{t:ksum}. It only delays the inequalities
$|v_+|>4k_0(H_\alpha+1)$ and, when $q$ diverges,
their inner analogues. All orders use the same
exponential base by the tree count of
Section~\ref{t:absroot} or Lemma~\ref{t:cost}.
The state disc $|x|\le3/4$ is common to them all.
The cutoff weights are independent of $x$.
For the annulus, the sums left after extracting
the signed factors $B$ of Lemma~\ref{t:recover}(3)
have absolute majorants on $|x|<1$ and hence
are holomorphic in $x$ there. For the simple root
the only positive-order coefficient that can be
nonzero is independent of $x$. This gives the
common disc for every clean factor $G$ in item~3.

Only the finite list of Lemma~\ref{t:arguments}
is needed for the factors $q,P,X_\omega^{-1},\log(v_+/q)$.
At order $m$, the additional multiplier
$e^{-am(L-\rho z_r)}$ is the $m$th power of
one slower monomial times an ordinary exponential.
Thus no order introduces a new clock or requires
a stronger comparison of positive generators.
Powers increase the growth constants for the
individual rows. On fixed collars they never
change the base threshold $A_0$.

For moving tests the comparisons of
Lemma~\ref{t:uniformtimes} hold at stage zero.
Given a larger lower bound on $|P|$ or on
divergent $|q|$, take the corresponding eventual
set in that test's filter. Neither the stage
nor the construction of any row changes.

For smooth sequence tests fix smaller compact sets and
the bounds for profiles and perturbations.
Lemma~\ref{t:uniformtimes} gives both assertions
of Definition~\ref{a:request}. In (F), fix a left
endpoint of the time window. For each order, all
sufficiently late anchors satisfy the lower bounds
on $|P|$ and, if divergent, $|q|$ throughout that
window. In (I), first choose $n_0$ for all orders.
For any $n\ge n_0$ and given order, a sufficiently
late starting time on ray $n$ gives those bounds
thereafter. In both cases the estimates are
simultaneous over the profiles and perturbations
with the specified bounds. At each order we combine
only finitely many estimates, retaining $n_0$ by
Lemma~\ref{a:finite}(1). No intersection over the
endpoint orders is required. This verifies item~1(b)
of Lemma~\ref{t:recover}.

\focus{Cutoffs on lower levels.}
For the root, Proposition~\ref{t:stablecoord} gives
items~1(a) and~2--5 of Lemma~\ref{t:recover}.
For the annulus, Proposition~\ref{t:firstintegral}
gives the same items. Together with (Q) above
this accounts for all the hypotheses of endpoint
recovery. In steps (U2)--(U4) we also need
to know which inputs determine a cutoff and
which are held fixed when differentiating.

On a row of level $i<p$, a cutoff of size
$U_p$ with $p=r$ or $p=s$ may be used only
when $c(p)\le i$. For the inner sum this follows
from $c(r)\le\max(s,d)$, as in
Figure~\ref{fig:endlevels}, with $s=-1$ for
ordinary $q$. For the inverse-power columns
it follows from the stopping level $c(p)$ in
Lemma~\ref{t:lowercut}. At the \emph{actual}
input we then have
\[
 \log U_p\ge \tfrac12 A_{p,c(p)}R_{c(p)},\qquad
 U_p/H_i\longrightarrow\infty .
\]
The first bound uses the real parts through
$c(p)$. The second follows from
Lemmas~\ref{a:price} and~\ref{a:exactprice}.
If the slower nodes are recomputed after a change
of ordinary input, $U_p$ can change by an
unbounded factor. At the full unshifted node vector $Z$ fix
the cutoff size at $|Z_p|$ and read any sector
sign from $Z_0$. In the resulting comparison
function, evaluate every factor \emph{outside}
the cutoff at the variable lower input. Thus the
choice of comparison uses $Z$ alone. Its value
at the base equals that of the live formula by
the dependent identity at $p$. This is one
stationary rule for every test and order.

For a fixed row and joint derivative order $n$,
Lemma~\ref{t:lowercut} bounds the terms involving
a derivative of this cutoff by
$C_n\exp(C_n H_i-cU_p)$. The last comparison
makes this $O_n(e^{-cU_p/2})$. The undifferentiated
cutoff costs no such loss. Thus derivatives falling on a cutoff
give exponentially small errors even at the
displaced inputs. The partial trees in items~2 and~3
are those of Lemma~\ref{t:matched}(2), with the
two conditions of Notation~\ref{a:calculusdata}.

\focus{(U2) One clean tree must work for the entire receiving layout.}
We can now apply Lemma~\ref{t:recover} to
\eqref{t:grel} or \eqref{t:hrel}. In the annulus,
endpoint order $j$ requires terms of common
charge at most $j$. In both equations the
coefficient recursion at order $j$ uses only
orders through $j$. Thus increasing the accuracy
adds coefficients without changing the old ones.
For a lower row use Definition~\ref{t:extend}.
At level $i$ we evaluate its formula
on the slots through $i$ and the ordinary arguments.
Give it value zero wherever it is undefined.
For a lateral choice use the sign of $\Im z_0$,
with the positive sign at zero. This gives a total
row even off the dependent locus. Near every late
active point it is smooth jointly in the path
variable and the ordinary arguments. Vary the
lower input in a neighbourhood of that point.
Every completion satisfying the dependent equations
gives the same row value, since the formula ignores
all remaining slots. The ordinary and shift
polydiscs for the leaves are common to all orders.
Outside the support at a given level use the zero
subtree.
In the scalar solve only the auxiliary radius
for the formal variable $T$ can shrink with the
order. The Cauchy circle in the state does not.

\focus{(U3) One frozen comparison must control every finite jet.}
The jet estimate in Lemma~\ref{t:recover} now
gives (U3), including simultaneous variation
of all the shifts and the size bound at order zero.

For Lemma~\ref{t:total}(2) we must also differentiate
with respect to the cutoff sizes. Keep their logarithms
as independent variables in both circle integrals and
in the recursion for $x_m$. The circles are fixed and
the denominators there are bounded away from zero.
The backgrounds do not depend on the state. Thus
Lemma~\ref{t:matched} and Remark~\ref{t:sizederiv}
give \eqref{t:mixedsize} at every new row.

\focus{(U4) Every cutoff must give the stated error on both regions.}
There are two comparisons. First,
$R_i/U_i=\gamma_i\le 2\varepsilon/w_i$ on the
whole flank of Definition~\ref{a:side}.
Since $w_i\to\infty$, the error $e^{-c U_i}$
is eventually smaller than $e^{-d_{\rm cut} R_i}$ for
any fixed $c,d_{\rm cut}>0$. Lemma~\ref{a:room} gives
the same comparison for the perturbed inputs.

Second, the cutoff proofs of
Lemmas~\ref{t:lowercut}, \ref{t:matched} and
\ref{t:recover} discard finitely many surplus
terms. At level $i$, for an edge of exponent $\kappa>d_{\rm cut}$,
the loss in the exponent has the form
\[
              C_\kappa\sum_{j<i}R_j+o(R_i).
\]
The constant $C_\kappa$ uses only fixed exponent vectors.
Inverse powers give multiples of a dependent row,
$X_\omega$ gives multiples of $\omega\Delta$,
and the endpoint exponential gives multiples
of the lower coefficients of $L$. The remaining
kernel sums at fixed index are bounded, or cost
a polynomial in $|P|$ at level $r$.
Thus $C_\kappa$ is known before the test is chosen.
The loss is $o(R_i)$ on each fixed collar.
On the whole flank Lemma~\ref{a:budget} gives
\[
     \sum_{j<i}R_j\le (1/A_{\rm sd}+o(1))R_i .
\]
Choose a whole-flank threshold $A_1\ge A_0$ with
$C_\kappa/A_1<(\kappa-d_{\rm cut})/2$ for all
the finitely many surplus terms. For $A_{\rm sd}\ge
A_1$ the remaining strict gap absorbs any fixed
prefactor eventually, even if it depends on the test.
This proves both transition estimates for the
truncated inverse-power sums. The product and integral
rules of Lemma~\ref{a:exactcalc} preserve them.
The order bound for a single edge follows by
subtracting the transition at that edge from
the transition just below it, as in
Lemma~\ref{a:certify}. Increasing $A_{\rm sd}$
only narrows the regions of the estimates. The
coefficient formulas, contour and polydiscs stay fixed.

\focus{(U5) All central rows must have the same limiting germ.}
At positive endpoint order the exponential tends to
zero even after multiplication by any fixed power of
$P$. At endpoint order zero Lemmas~\ref{t:matched}
and~\ref{t:recover} give convergence on every active
part to the small zero of the limiting equation.
This limit is independent of shifts in the old
nodes and offsets of \emph{divergent} clocks.
For finite $q$ the inner evaluation still uses
$q$ with its ordinary increment. The two
determinations give the same limiting zero, since
both approximate the same endpoint on the real
comparison inputs of Lemma~\ref{t:recover}(5), and the
limiting zeros are holomorphic germs. Individual
sectorial kernels can still differ, as in the linear
example. The physical ordinary inputs with their
increments give exactly $g_x(y+\eta,\xi+\eta_\xi)$ after we undo
the constant state rescaling. This also proves
independence of the enlargement and of the backgrounds.
Fix the resulting holomorphic germ on one neighbourhood,
assigning zero elsewhere, to obtain the total $g_x$.
Lemma~\ref{t:total} now gives the asserted uniform
action for the original pair $\mathcal E_x,g_x$.
\end{proof}

\section{Proof of the uniform bound}\label{f:chapter}
In the example $y^2-e^{-L}=0$ of Section~\ref{intro:guide},
fixing $L$ gives two isolated roots. Letting $L$ vary gives
two curves with no isolated points. The same distinction
matters in the proof of Theorem~A. Elimination concerns
isolation with \emph{all} variables free. For a given field
we must count with the parameters fixed. The counting
principle connects the two problems by considering every
derived system. Section~\ref{f:choices} traces that connection
in reverse, starting with unbounded counts.

Make one choice before using the geometry. For each of
the five kinds of model and each choice of its fixed
analytic and numerical data, take domains given by
Theorem~\ref{t:supply}. These choices depend on neither
an orbit nor a sequence of inputs. They are an assignment
allowed by Definition~\ref{g:syntax}. Keep this assignment
throughout the section.
\begin{symbols}{Points, component bounds and orbit bounds}
$u_i$ & Isolated zeros, all variables free, in one derived system.\\
$N_{w,j}$ & Bound on components with parameters fixed, for one system $w$ and one rank chart $j$.\\
$M$ & Bound on orbits set aside in the geometric construction.\\
$B(d)$ & Bound on limit cycles for all fields of degree at most $d$.\\
\end{symbols}

\subsection{Finiteness for one system with all variables free}

\begin{theorem}[Hereditary finiteness]\label{f:finite}
Every system of allowed formulas and successive open tests from
Definition~\ref{g:syntax}, with the local passage domains used in
Theorem~\ref{t:supply}, has hereditary finiteness in the sense
of Definition~\ref{c:hereditary}.
\end{theorem}
\begin{proof}
Proposition~\ref{b:task} reduces the theorem to two
conditions on the same algebra and the same subsequence.
Fix a derived system, treat all its parameters as unknowns and flatten it
by Lemma~\ref{b:flat}. Take any escaping sequence of isolated
solutions $u_i$ in the enlarged space. Since the linear map
of effective inputs satisfies $\|L_{\mathrm{in}}u_i\|\to\infty$, we have
$\|u_i\|\to\infty$. Apply Theorem~\ref{s:initial} to the
\emph{whole} vector $u_i$. On a subsequence this gives a
saturated flag with at least one free coordinate. Its
independent inputs $(x,y)$ map back to $u$ by a local analytic
diffeomorphism at each late point $(x_i,y_i)$.

\focus{Condition 1. Represent the functions in the equations.}
For each coordinate and each jet in the flattened list
we need a single algebra element that agrees with it
near every sufficiently late selected point.

Every old coordinate is a linear combination of ordinary
coordinates and dependent nodes. A dependent node, by
\eqref{s:exp}, is a signed monomial times an ordinary analytic
factor. Thus the old coordinates belong to the real source
algebra in Definition~\ref{a:source}. Check the three types
of atoms of Lemma~\ref{b:flat}.
\begin{enumerate}
\item Every input to a restricted analytic atom is bounded.
A bounded linear selection of $u$ has zero coefficients at
all dependent nodes, since the term at the fastest node with a
nonzero coefficient would force divergence. The jet at the selected input is therefore
ordinary analytic even at its limit, by extension across the
closed box.
\item For a linear selection written as $c\cdot Z+\ell(y)$,
its exponential is $m_{-c}\exp(\ell(y))$.
Each partial derivative of a scalar exponential in its own
argument has this same form.
\item For a passage atom all the selected points are eventually
in its open domain, including the tests on any added slots.
No fixed distance from the boundary is required.
Proposition~\ref{t:domains} gives analytic extension
at finite boundary points, and Proposition~\ref{t:bounded}
treats bounded effective clocks. In all cases, including
diverging clocks, Theorem~\ref{t:supply}(2) applies
to the linear selection of the atom's arguments.
For a jet, take as directions the coordinate vectors
of the argument space, repeated with the prescribed
multiplicities. This represents the derivative
taken \emph{before} substituting the arguments. The
empty list of directions gives the endpoint itself.
\end{enumerate}
The list is finite, so all these identifications hold at the
same late points. The neighbourhoods may shrink from point
to point. This proves condition~1 even when only arguments
of exponentials escape and there are no passage atoms.

\focus{What stays fixed when we insert a width?}
Theorem~\ref{t:supply}(1) chooses one function for each
passage and initial selection. It agrees locally with the
physical endpoint. For each receiving layout, faithful
rate map and choice of backgrounds we can then choose
a tree representing that function. When an earlier solve
is repeated on a larger layout (Lemma~\ref{i:repeat}),
the tree may change. The function in the real equation
stays the same. This is why the next step applies to
the very functions chosen in condition~1.

\focus{Condition 2. Exclude infinitely many isolated zeros.}
Take any real member $f$ of the source algebra on the
initial graph $S(x,y)=y$. Since the free block is nonempty,
Theorem~\ref{a:protocol} puts this graph and its algebra
in a class with both the layout properties of
Definition~\ref{e:layout} and the rules for admitted
functions of Definition~\ref{e:protocol}. These are the
hypotheses of Theorem~\ref{e:exact}. It follows that only
finitely many $(x_i,y_i)$ can be isolated zeros of $f$
in the full space of the independent inputs.

In particular, condition~1 gives one such $f$ for the sum
of squares of the flattened equations. Near each late
point its real zero set corresponds, by the local
diffeomorphism, to their common zero set. The hypothesized
sequence of isolated solutions would violate condition~2.
This is the contradiction in Proposition~\ref{b:task},
which proves hereditary finiteness.
\end{proof}

\subsection{A single bound for a degree}

\begin{proof}[Proof of Theorem A]
\leavevmode\phantomsection\label{pr:A}%
Fix $d\ge1$. Apply Theorem~\ref{g:family} to the
assignment made above. It gives an exception bound $M$
and finitely many matching systems $E_w$ depending only on $d$.
Take the positive left sides of the successive domain tests
as margins, writing a test $|H|<1$ as $1-H^2>0$. Each left
side is analytic where the preceding tests hold, by
Definition~\ref{g:syntax}. This gives \eqref{c:closed} by
the argument in Section~\ref{c:derived}.
Apply Theorem~\ref{f:finite} to each $E_w$.
Restrict each system in turn to each chart on which a maximal
unknown-variable minor is nonzero. The restriction is a
derived system and still has hereditary finiteness. By
Theorem~\ref{c:count} there is a finite integer $N_{w,j}$
bounding the number of components of all fibres in chart $j$.

Set
\[
                    B(d)=M+\sum_w\sum_j N_{w,j}.
\]
The sum is finite. No coefficient of the field has yet been
chosen. For each field the single parameter tuple of
Theorem~\ref{g:family} serves all its represented orbits.
With this tuple the separation and rank conclusions give
the two hypotheses of Proposition~\ref{c:sum}. The sum bounds
the number of hyperbolic orbits in the square. Given any finite selection
of isolated periodic images anywhere in the plane,
Corollary~\ref{r:square}(1) gives at least as many hyperbolic
orbits in the square for another field of degree at most $d$.
Consequently the selection has at most $B(d)$ members.
If there were more than $B(d)$ images, we could select
$B(d)+1$ of them. Hence $n(V)\le B(d)$ and $H(d)<\infty$.
\end{proof}

For degree zero the field is constant. All solutions are
stationary or affine straight lines, so $H(0)=0$.
For each fixed $d$ the possible counts form a nonempty
bounded set of nonnegative integers. Thus some field
attains $H(d)$. The proof does not identify such a field
in general.

\subsection{Order of the uniform choices}\label{f:choices}

Suppose instead that the counts for a fixed degree were
unbounded. For each $n$ choose $n$ distinct cycles from
one field. The fields, the sizes of the cycles and all the
periods may change with $n$. After rotation and rescaling
we still have at least $n$ hyperbolic cycles to count.
Discarding at most $M$ leaves an unbounded count.

There are only finitely many words and minors. At least
one fixed choice must therefore have fibres with unbounded
component counts. By the contrapositive of
Theorem~\ref{c:count}, some \emph{one} derived system
has infinitely many isolated zeros when we treat all
its parameters as variables.
Only here do we take a sequence of zeros and choose the
scales adapted to it. The elimination argument rules out
exactly this last sequence.

\observation{The proof never needs a single choice of scales
that works for all fields of the given degree. It needs a
finite list of matching systems that works for all of them.}

\subsection{Why there is no numerical estimate}

There are several finite numbers in the proof for which no
size is estimated. The local scalar descriptions are reduced
to a finite family by a compactness argument. An attempted
infinite sequence of solutions is ruled out using a choice
of scales adapted to the sequence. The counting principle
uses the resulting finiteness statement on further systems.
In \eqref{c:sumformula}, for example, we know that
each component bound $N_{w,j}$ exists, but the argument
does not estimate its size. The sum makes clear how to assemble a bound
from component bounds. It is not an algorithm to compute one.

Nor have we shown that all passage maps together belong to
one o-minimal structure. The finite subdivisions in the
physical plane used polynomial signs. For bounded analytic
inputs we used a local sign partition and compactified
the remaining coordinates. The analysis of the unrestricted
passages furnished the more specific property of hereditary
finiteness that the counting argument needed.

\source{Hilbert16/Main.lean}
\source{Hilbert16/Statement.lean, ODE.lean}

\section{Comparison with the OpenAI preprint}\label{diff:main}

The quantifiers in \cite[Theorem~1.1, p.~3]{OpenAI} and in
Theorem~A are identical. In both statements a periodic orbit
is an image, isolation means containment of no other such image
in a neighbourhood, and the choice of bound precedes the choice
of coefficients. The restriction to a square and the requirement
of hyperbolicity enter only inside the proof. None of the changes
below adds a hypothesis to the degree bound.

The comparison is with the PDF dated 24 September 2026
and released on 6 October \cite{OpenAI}. Appendix~\ref{m:chapter}
gives its digest. The
\href{https://github.com/openai/math}{release repository}
credits an unnamed internal OpenAI model, cautions that
unformalized results may have issues and lists the Apache
2.0 licence. Its \href{https://github.com/openai/math/blob/main/lean/docs/143.md}
{formalization record for family 143} identifies a
result for the special family of quintic
Li\'enard equations. We know of no published
independent expert verification of the entire
September argument as written. The separate
\texttt{H16OpenAILean} development distributed here
\cite{LeanH} proves the general degree bound in Lean.
It makes different choices at several steps. We follow the chain of implications ending at
\texttt{Hilbert16.theoremA} and give mathematical proofs of
the intermediate assertions in Sections~\ref{j:count}--\ref{f:chapter}.
This section can be omitted when checking those proofs.
No theorem from the preprint or the Lean library is used
as a premise in them. The result and the strategy are
due to \cite{OpenAI}. We distinguish the specific
contributions of the two later treatments below.

Three changes make the argument easier to check. We derive
the exact finiteness question posed by the orbit count before
introducing complex test curves. We prove the preparation
needed for the cuts by studying roots of polynomials. And
we identify, in the supplement, the formal statement whose
proof can be replayed independently of the written account.
The advantages concern the hypotheses one must check and
the means of checking them. The conclusion about $H(d)$
has the same strength as in the preprint.

\focus{Attribution of the refinements.}
Three refinements deserve separate attribution.
In Section~\ref{j:elim} we
record implicit equations, obtain a nonvanishing
minor and correct an approximate solution back to
an exact one. In Section~\ref{j:graphs} one
function is required to work under every faithful
change of node indices. The proof constructs a
new expansion after each such change and keeps
the old function. In Section~\ref{t:dual} we control the
angle of a ratio of rates and descend through three
ranges of levels. We take these refinements from the
formal development \cite{LeanH}. Our presentation
includes a direct Cauchy--Binet argument for the minor,
an elementary preparation of the geometric regions
and a single explicit set of hypotheses against which
to check the passage cases. The comparison in
Appendix~\ref{m:chapter} identifies further adaptations.
We have no basis for a wider claim of priority.

\subsection{What the proofs have in common}\label{diff:common}

The geometric task is to assign orbits to components of
regular fibres of a fixed finite list of systems. The analytic
task is to exclude infinitely many isolated solutions of
\emph{each fixed derived system} with all parameters free.
This particular form of finiteness already appears in
\cite[Definition~11.1, Theorem~11.2 and Remark~11.3,
pp.~145--147]{OpenAI}. Pointwise finiteness for one polynomial
field would not do the work. The same distinction underlies
Theorems~\ref{c:count} and~\ref{f:finite} here.

Several elements of this strategy have classical antecedents.
Rotated fields were studied by Duff \cite{Duff}.
Khovanskii's planar Rolle argument \cite{KhovRolle}
explains the crossing restriction of Lemma~\ref{g:cross}.
Ilyashenko and Yakovenko \cite[\S0.4]{IY} used equations
matching successive transitions in the study of polycycles.
Here the freedom to move a cut along an orbit gives
positive-dimensional families of solutions. That is one
reason to count connected components.

Gabrielov \cite{Gabrielov} obtained uniform bounds on the
number of components of fibres in relatively compact
subanalytic families. See also Bierstone and Milman
\cite[Theorem~3.14]{BM}. Khovanskii
\cite[\S4]{KhovProper} used critical points of proper
functions for counting in the Pfaffian setting. The present
count uses that idea and a special case of Sard's critical
value theorem \cite{Sard}. The noncompact domains
in this problem require the specific finiteness condition
of Section~\ref{c:chapter}. Compare the accounts of these
connections in \cite[pp.~3--4, 145]{OpenAI}.

The preprint develops the analytic machinery first. We start
with the count and derive the precise problem it poses for
the analysis. For example, in Section~\ref{j:elim} we can use
the leading-term alternative as a hypothesis well before
we prove it. Table~\ref{diff:parallel} gives the corresponding
locations in the two texts. Correspondence by
subject need not imply identical intermediate statements.

\begin{table}[htbp]
\centering\small
\caption{Corresponding sections of the preprint and this article.}
\label{diff:parallel}
\medskip
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}Xrr@{}}
\toprule
Subject & Preprint \cite{OpenAI} & This article\\
\midrule
Rotation and counting & 11.1, 11.4 & \ref{j:count}\\[2pt]
Subdivision, passages and matching & 9, 10, 11.2 & \ref{j:geometry}\\[2pt]
Logarithmic coordinates and complex tests & 2--3 & \ref{j:flags}, \ref{j:curves}\\[2pt]
Uniqueness and first terms & 3 & \ref{a:uniquechapter}\\[2pt]
Derivatives and implicit graphs & 4 & \ref{j:graphs}\\[2pt]
Elimination of isolated zeros & 5 & \ref{j:elim}\\[2pt]
One large rate & 7 & \ref{j:models}\\[2pt]
Two large rates & 8 & \ref{t:dual}\\[2pt]
Passages in absolute action & 6 & \ref{j:absolute}\\[2pt]
Application to the derived equations & 11.3--4 & \ref{b:chapter}, \ref{f:chapter}\\
\bottomrule
\end{tabularx}
\end{table}

Sections~\ref{diff:poles}--\ref{diff:short} examine the four
local issues. The first concerns the hypotheses of a lemma,
the second the order of error estimates, the third the
scope of a subdivision statement, and the fourth the domain
of a function. The distinctions are local. The examples
do not exhibit a failure of the preprint's main argument.
In each case we explain both the limitation and what is
available in the preprint at the point of use.
Sections~\ref{diff:count}--\ref{diff:supply} then describe
changes of method. These concern steps for which the
preprint already gives arguments.

Two features of the later analysis help in reading the first
two comparisons. A passage can involve several large positive
quantities, or \emph{clocks}. Their relative sizes determine
which exponentials must be kept together. The complex domain
of a faster scale is narrower than that of a slower one.
A \emph{collar} is a thin region near the side of the narrower
domain where we can compare a function with its expansion
in terms of functions of the slower scales. If the expansion
at scale $z$ contains $e^{-az}F_a$, we call $F_a$ the
\emph{child} at exponent $a$. Expanding $F_a$ in turn at
the slower scales produces a tree of coefficients.

\subsection{Complex pole avoidance near a selected vertical line}\label{diff:poles}

A collision of rates is harmless for the full convolution.
For example, \((1-e^{-dL})/d\) has value \(L\) at \(d=0\).
Fixing the exponential at \(e^{-d_0L}\ne1\) and varying \(d\)
in the coefficients gives a genuine pole. OpenAI already
distinguishes the full convolution from its individual residues
and keeps a bounded cluster together
\cite[\S\S8.2--8.3, Example 8.4 and (8.16), pp.~103--104]{OpenAI}.
The difficulty is to specify the region on which a bound
remains valid once the residues \emph{have} been separated.

OpenAI's common-column lemma selects \(u_*\) so that finitely
many real functions \(x_a(u_*)\) stay a fixed distance from
their respective real pole lattices. The union bound in this
selection needs no independence of the lattices. The lemma
assumes control of the vertical displacement at \(u_*\) and
concludes, under additional hypotheses, that avoidance persists
through a narrow window about \(u_*\)
\cite[\S2.4, Lemma 2.9, pp.~18--19]{OpenAI}. The last
estimate of the proof controls \(x_a(u)-x_a(u_*)\).
For complex avoidance one also needs control of
\(\Re x_a(u+iv)-x_a(u)\) when \(|\Im x_a(u+iv)|<1\),
at the other \(u\)'s in the window.

One can see the distinction even for entire functions.
For integer \(n\to\infty\) take any \(M=M_n\ge n^4\) and set
\[
 x_n(z)=z^2+\tfrac12+M^{-2}\sin(M(z-n)).
\]
On the real half-line \(u\ge1\), \(x_n'=2u+O(M^{-1})\)
and \(|x_n''|\le3\). At \(u_*=n\) the distance to
\(\mathbb Z\) is \(1/2\). On that vertical line
\(|\Im x_n(n+iv)|\ge2n|v|\), and the real displacement
is \(-v^2\). Yet at
\[
 u=n+\frac{\pi}{2M},\qquad v=\frac{\operatorname{arcosh}(M^2/2)}{M}
\]
the sine term contributes exactly \(1/2\), so
\(x_n(u+iv)=n^2+1+o(1)\). Increasing \(M\) makes both
displacements of the input as small as desired. In this
example the entire function may vary with $n$. It shows
which inference fails uniformly from the given real
derivative bounds and control on one vertical line alone.
It does not test all the band conditions of the lemma
or refute the estimate for the actual ratio functions.

For those functions the preprint supplies the needed control.
In its notation, \(|\Im C^\bullet|<1\) implies
\(|v_{\rm ang}|\Lambda_k=O(|Z_k|^{-1})\) by (8.7).
Thus (8.8) bounds the \emph{absolute} real displacement by
\(O(|Z_k|^{-1})\) at every admissible column
\cite[\S8.1, Lemma 8.2, pp.~100--101, and \S8.4.2,
Lemma 8.6, pp.~106--107]{OpenAI}. One can strengthen the
general lemma by requiring this control throughout the
window. The sum of the horizontal and vertical errors
then bounds the loss of real separation by the triangle
inequality.

The Lean proof and the present account use another way to
control these losses. Write \(u=S/F\) for the smaller clock
divided by the larger. The ratio slots supply the identity
of exponent vectors in Lemma~\ref{t:split}. On the lower
active regions Lemma~\ref{t:angular} bounds
\(\lambda=|\Im u|/|u|\) from below in terms of the imaginary
height, also for the partially expanded ratios. This bound
can tend to zero. For real \(a,b\) the projection perpendicular
to \(u\) gives \(|a+bu|\ge |a|\lambda\).
Lemmas~\ref{t:rootbounds} and~\ref{t:projection} keep the
full convolution at the top and bound the separated coefficients
on angular discs below it. This works even for \(W/L\to\infty\),
where the preprint uses separate input and
output charts \cite[\S\S8.5--8.6, pp.~108--113]{OpenAI}.
We follow the formal proof in counting poorly
separated pairs (Lemma~\ref{t:goodpair}) to permit
direct extraction from the convolution
(Proposition~\ref{t:extraction}).
The corresponding Lean estimates, relative to \texttt{Hilbert16/},
are in \path{Transfer/Slopes/Reserve} and
\path{Transfer/Rapid/Hold}. The resulting bounds may contain
powers of the inverse imaginary height. After joining the
rows we use the same quadratic multiplier as
\path{Transfer/Annular/Disc.lean}. On a circle
\(|z-x|=R,\ x\in\mathbb R\), we have
\(|(z-x)^2-R^2|=2R|\Im z|\).
Use the $N$th power of this quadratic if the loss
is a power of $1/|\Im z|$ of order less than $N$.
At the target $z=x+ih$, $|h|<R$, the quadratic
has modulus $R^2+h^2$. Dividing out its $N$th power
therefore costs at most $R^{-2N}$. In Lemma~\ref{a:submean}
the radius at the next slower level $i$ is
$R=e^{-v_i(x)}$, where $v_i(x)=\log Z_i(x)\to+\infty$
along the real ray. Thus $R\to0$, but the factor
$R^{-2N}=Z_i(x)^{2N}$ fits within the exponential
growth bound at level $i$.
There is no need to select pole-free vertical lines.

\subsection{Exponential precision on a joining collar}\label{diff:precision}

In \cite[Definition~3.1(4), p.~22]{OpenAI} the instruction
for a join is to choose the collar parameter so small that
the fixed normalisations consume at most half the available
exponential precision. The instruction also allows an increase
of the transition order. Its scope depends on how the
precision was obtained. In the notation of
Proposition~\ref{a:nesting}, let $z$ be the complex node at
the join, $R=\Re z$ and $V=Z_i(u)/w_i(u)$. On a collar of
parameter $\epsilon$ we have $R\asymp\epsilon V$, with
comparison constants independent of small fixed $\epsilon$.
Here $i$ counts from zero at the slowest scale, as in
Section~\ref{j:curves}.

Consider the exact two-term expansion $F=1+e^{-z}$.
After extracting the child at exponent zero, a further
normalisation by $e^{\mu z}$ gives
\[
                     |e^{\mu z}(F-1)|=e^{(\mu-1)R}.
\]
At $\mu=1$ this is identically one. For $\mu>1$ it
diverges on every fixed collar. Reducing $\epsilon$
reduces the gain and the loss in the same proportion.
Increasing the transition order has no effect on this
example, since the two-term formula already has zero
remainder. The error comes from discarding its second term.

There are three sources of precision. The cutoff controls
the remainder, a separate decay estimate controls the earlier
children, and exponent gaps control the later ones.
The distinction is already visible in the
preprint's proof of separation. Its Lemma~3.8 includes
the full current exponent in the isolation formula
\cite[(3.41), p.~33]{OpenAI}. Its Lemma~4.7 distinguishes
a freely chosen transition order from a decay rate
established independently of the new collar
\cite[pp.~42--43]{OpenAI}. The example limits the general
instruction in Definition~3.1(4). It gives no counterexample
to the separation theorem \cite[Theorem~3.2]{OpenAI}.

To see the corrected order of choices, follow a path on which
at every step all earlier children have formally zero subtrees.
At a step selecting exponent $a$, write the transition
\eqref{a:transition} through $M>a$ as a finite sum with
children $C_b$ and remainder $E_M$. The exact decomposition is
\[
 e^{az}F-C_a
     =e^{az}E_M
      +\sum_{b<a} e^{(a-b)z}C_b
      +\sum_{a<b\le M} e^{-(b-a)z}C_b .
\]
The first term is $O(e^{-(M-a)R})$. For an earlier child
$b<a$ with formally zero subtree, Proposition~\ref{a:erase}
supplies $O(e^{-c_bV})$ with $c_b>0$ fixed on a whole thin
flank. Now we can reduce $\epsilon$ until
$(a-b)R\le c_b V/2$ for every such child. For a later child
$b>a$ the bound is $\exp(-(b-a)R+o(R))$ on the fixed collar.
An additional loss $e^{\mu R}$ is covered by this last
estimate only for $\mu<b-a$. The resulting isolation
\eqref{a:isol} thus has a rate in $V$ that may depend
on the chosen collar. Subsequent normalisations at slower
levels have logarithmic size $o(V)$ there.

The formal statements in \path{Hilbert16/Expansion/Isolation.lean}
make the two orders of quantifiers explicit.
The condition \texttt{Collars.small} puts the positive rate before
the quantifier over small collar parameters.
\texttt{Collars.isolates} permits a new rate for each
fixed parameter. The theorem \texttt{Collars.isolate}
uses \texttt{Collars.small} for the earlier children and
requires $a<M$. In the differentiated argument here,
Lemma~\ref{i:differentiate} likewise increases the cutoff
before taking small finite differences and estimates
every extra term before dropping it.

There is a related distinction about uniformity. To obtain
decay of every order on one fixed real ray we may start
farther along the ray for each higher order. A bound needed
at the starting points of a whole family must be uniform
there. The preprint already distinguishes these requirements
\cite[Lemmas~3.3 and~3.6, pp.~23--25, 30--31]{OpenAI}.
Here the second application of the maximum principle in
Lemma~\ref{a:double} removes dependence on the size of the
individual real-ray bound. This allows Proposition~\ref{a:erase}
to use qualitative decay of all orders on individual rays
while making only finitely many uniform estimates.

\subsection{Fields with identically zero horizontal component}
\label{diff:vertical}

The preprint includes $\{P=0\}$ among the cuts in the
physical plane and asserts the resulting subdivision for
every field $(P,Q)$ of the given degree bound
\cite[\S9.5 and Theorem~9.7(1), pp.~127--128]{OpenAI}.
The distinction made there between an actual frontier and
an equality holding on an open set is important. For
$(P,Q)=(0,1)$ the frontier of $\{P=0\}$ relative to
the square is empty, but the set to be included is the
whole square. It cannot be covered by finitely many points
and regular arcs. Omitting the set and retaining the
interior equation $dy/dx=Q/P$ also fails.

On p.~128 the preprint observes that a periodic
Jordan curve cannot lie in a vertical line and explicitly
excludes fibres on which no arc of a periodic orbit
can be parametrized by its horizontal coordinate. This suffices
for counting orbits once the subdivision is restricted
to $P\not\equiv0$.
In Lean, \texttt{Prepared.covers} in
\texttt{Hilbert16/Assembly.lean} invokes
\texttt{vertical\_no\_orbit} before requesting any cells.
We make the same restriction in Section~\ref{g:prep}.
If $P\equiv0$, a periodic solution has constant $x$ and
is stationary by uniqueness at a maximum of $y$.
Otherwise $\{P=0\}$ has empty interior, even if $P$
vanishes on some entire vertical lines. This is enough
for Proposition~\ref{g:interior} and Lemma~\ref{g:edges}.
The orbit bound remains valid for all coefficients.

\subsection{An independent coefficient on a shrinking interval}
\label{diff:short}

In the bounded-action case of
\cite[\S10.4.2, (10.25), pp.~134--135]{OpenAI}, the
normalized field contains the factor $Lw_e e^{-L(1-s)}$,
$0\le s\le1$. The displayed restriction on the independent
arguments bounds its integral $I=w_e(1-e^{-L})$ by $h$.
For $0<a<h$, take $L_n=1/n$ and $w_{e,n}=an$.
Then $I_n<a$ and $I_n\to a$, although $w_{e,n}\to\infty$.
Thus the integral controls the forcing but cannot by
itself enforce the bounded range of $w_e$. The preprint
mentions coefficient ranges on p.~150, and the example
does not refute the alternative allowing a divergent
coordinate in \cite[Lemma~10.6, pp.~141--144]{OpenAI}.

One possible remedy, when a physical upper bound on
$w_e$ is available, is to impose a slightly larger bound
on the independent slot itself. Lean uses separate short and
long coefficient formulas in \path{Interior/Nonvanishing.lean}
and proves their bounds in \path{Interior/BoxRules.lean}.
For the factor above, Lemma~\ref{g:box} and
Definition~\ref{t:box} amount to the choices
\[
   b=Lw_e\le eI\quad(0<L\le1),
   \qquad B=w_e\le eI\quad(L>1).
\]
Indeed $I=w_e\int_0^L e^{-t}\,dt\ge e^{-1}w_e\min(L,1)$.
The short rule uses $b e^{-L(1-s)}$ and extends analytically
at $L=0$ with $b$ independent by Proposition~\ref{t:domains}.
In the example $b=a$ throughout. The substitution $b=Lw_e$
recovers the original factor identically for nearby independent
arguments, so derivatives in the original slots use the
ordinary chain rule. No bound on $w_e$ at a collapsing
interval is inferred or needed.

\subsection{Counting on a sequence of parameter values}\label{diff:count}

In the induction for square systems
\cite[Theorem~11.2, pp.~146--147]{OpenAI}, one parameter is
released. The solutions then form curves over that parameter.
Sard's theorem and Fubini's theorem yield one linear tilt
for which the critical points on the curves are regular
for almost every remaining parameter. A finite selection of
regular solutions persists under small parameter changes.
This extends the count to the exceptional parameter values.

The preprint already uses a countable sequence of parameters
in the subsequent rectangular case. Here we use that device
in the square induction as well. If no uniform bound exists,
choose a sequence of fibres with more than $1,2,3,\ldots$
components. For each fibre the bad tilts form a null set.
Choose one tilt outside their countable union. The critical
point equations with this tilt are now \emph{one} system to
which the induction applies. This suffices even if the tilt
is bad at many parameters outside the sequence. It removes
the exceptional-parameter argument from this step
(Lemma~\ref{c:tilt} and Corollary~\ref{c:pointcomp}).

There is a separate simplification in matching. For a short
connector the preprint chooses a nonzero velocity component
and a transverse scale \cite[(11.3), p.~148]{OpenAI}.
Lemma~\ref{g:connector} uses the flow of the field with a
bounded coefficient vector and an independent time.
One equation determines this time. The other gives the
transverse mismatch of Lemma~\ref{g:rank}. The propagation
of the orbit along the regular component and the common
choice of a rotation sign already occur in
\cite[pp.~152, 157--158]{OpenAI}. In particular the sign
is chosen by comparing the two \emph{total} counts.
One need not find a sign that preserves every selected orbit
separately.

\subsection{Restriction to an implicit graph}\label{diff:graphs}

A scalar implicit function theorem gives a solution at a
finite point. The analytic induction asks for expansions
of every previously available function \emph{at the exact
solution}, including after a further solve. For example,
suppose $t-u=e^{-L}$ with $L=e^{x+t}$. Using the limiting
value $u$ for $t$ in $e^L(t-u)$ loses the entire answer,
which is one. Replacing the phase $L$ by its value at a
different level can also change an exponential by a large
factor.

The preprint recognises this difficulty and retains the upper
phase in its differentiated transition
\cite[(4.2), Theorem~4.4(4), pp.~39--40, 45--51]{OpenAI}.
We must also keep the previously solved equations valid
on all the trial domains. Here we first construct holomorphic test curves through
independent complex inputs (Lemma~\ref{i:through}), then
use a Taylor estimate to locate a disc about the predicted
solution on each level (Proposition~\ref{i:advance}).
The functions at two adjacent levels are evaluated at
two different exact solutions. We expand along the segment
between them, keeping the exponential at the upper input.
The short segment estimate of Lemma~\ref{i:chord}
and the coefficient recursion \eqref{i:formal}, combined
in Theorem~\ref{i:transport}, use
derivatives on the \emph{old} graph. Only after this step
do we construct the data for differentiation on the new graph.
This order avoids assuming the closure property being proved.

\subsection{Exact zeros and the last change of input}\label{diff:elim}

There are two differences here. First, the preprint handles
exact zeros, visible values and negligible values in a
simultaneous induction \cite[Proposition~5.5, pp.~60--65]{OpenAI}.
Visibility compares a value with powers of a prescribed
small accuracy scale. The proof records how much precision
a later change of variables will require.

Here the auxiliary Proposition~\ref{e:two} has just two
outcomes. In the visible case the change of variables is
locally invertible. In the negligible case we allow a small
displacement and even a drop in dimension. The change
needed for \emph{exact} zeros is justified separately.
Lemma~\ref{e:minor} selects a minor with the original inputs
held fixed. Lemma~\ref{e:correct} corrects the added
coordinates, and Proposition~\ref{e:reopen} proves local
invertibility when lifting from the derivative centre.
Theorem~\ref{e:exact} can therefore pass isolation to a
problem of smaller ordinary dimension or smaller order of
vanishing. An error smaller than every power of the tested
scale would still be insufficient to identify an exact zero.

Second, the preprint perturbs a recoverable free input in
the final chart and tests the formal data again
\cite[Definition~5.6 and Theorem~5.7, pp.~65--66]{OpenAI}.
Here the zero-or-leading-term alternative holds on open real
neighbourhoods \emph{before} the real induction begins.
To obtain it, interleave the original anchors with slightly
displaced ones (Lemma~\ref{i:interleave}). Their common
subsequence determines whether the real germ vanishes
and, otherwise, fixes the first exponent and its analytic
coefficient. Equality of every later coefficient on every
new test is unnecessary. The final contradiction is local
nonisolation, with no further change of the primitive
inputs at the end.

\subsection{How the endpoint estimates enter the proof}\label{diff:supply}

In \cite[\S11.3, pp.~152--157]{OpenAI} the analytic results
are applied after introducing auxiliary variables for
compositions, clearing denominators and arranging a finite
collection of derivative requests.
The formal theorem combines two statements about one
algebra, \texttt{sourceRings}. One supplies the endpoint
functions and the other excludes isolated zeros.
The distinction matters. An estimate only for values on
physical trajectories would give no information on
derivatives in directions transverse to the relations
between their arguments.

In this article an endpoint $E$ with selected arguments
$A(Z,y)$ is first represented at $A(Z,y)+\xi$ for an
\emph{independent} shift $\xi$. Cauchy differentiation in
$\xi$ supplies the required derivatives. The same
representations must work if extra scales are inserted or
initial points are displaced. In particular the auxiliary
ratio and logarithm arguments have open inequalities
around their defining values (Section~\ref{t:guards}).
Those inequalities give relations among the leading
exponents without forcing the independent variables to
lie on lower-dimensional graphs.
Theorems~\ref{t:supply} and~\ref{a:protocol} establish the
two statements for the algebra of Definition~\ref{a:source}.

For the additive models this check involves all orders.
In \cite[Proposition~6.6 and (6.64), pp.~84--87]{OpenAI}
the higher coefficients and their growth are obtained
recursively.
Here the same sectorial integration operators are used at
both endpoints. For a fixed number $N$ of paired layers
the bound in Lemma~\ref{t:cost} has a factor depending
on $N$, but its exponential growth in the size of a
term has a base independent of $N$. This lets us fix
one neighbourhood of the ordinary inputs for all orders.
Otherwise bounds for arbitrarily many finite truncations
could fail to define a single expansion to which uniqueness
applies.

\subsection{Geometric prerequisites and independent verification}\label{diff:verify}

The preprint uses simultaneous preparation and uniform
subdivision for globally subanalytic functions
\cite[Theorem~9.1 and \S9.5, pp.~118--119, 127]{OpenAI}.
For the preparation result it cites Lion and Rolin
\cite{LionRolin} and the simultaneous formulation
of Opris \cite{Opris}.
Here we reduce the amount of geometry the reader must
take for granted. The cuts in the plane need only polynomial
tests. The issue is that the endpoint equations involve
integrals and unrestricted exponentials. Why do they not
force more complicated cuts? For example, if a corrected
coordinate has the form $bU(p,X)$ with $b$ a positive
semialgebraic gain and $U$ an analytic unit at $(p_*,0)$,
one can force its modulus to exceed $K$ by making $b$
sufficiently large and keeping $(p,X)$ in a small box.
No level set of $U$ is needed. The proof of
Proposition~\ref{g:interior} checks this reasoning for
each type of passage.

Lemma~\ref{g:cells} constructs the subdivision by following
ordered polynomial roots, the idea of cylindrical algebraic
decomposition \cite{Collins}. Lemma~\ref{g:prepare} handles
a multiple root by shifting to a nearby root of a derivative.
The degree of that derivative is smaller and the multiplicity
at the next scale drops. This gives the precise local result
we need. Lemmas~\ref{b:local} and~\ref{b:finite} give the
other geometric finiteness argument, when the analytic
inputs stay bounded. We do not attempt to prove the
general subanalytic theorems.

In the formal proof one can check more than whether a file
compiles. First expand the final statement, including the
order of the quantifiers and the treatment of an infinite
set. Next inspect the logical axioms used by the declaration.
Finally check the proof term and its dependencies, starting
in an empty kernel environment. The supplement includes
a further test with two scalar differential equations and
an arbitrary list of $m$ pairwise distinct orbit images.
It concludes $m\le B(d)$, without using a cardinality
convention in the statement. Appendix~\ref{m:chapter}
identifies the declarations, scripts and replay procedure.

This adds a way of checking the full chain of formal implications.
In the ordinary proof the dependence on domain size and
requested precision is explicit in Section~\ref{a:places}.
Appendix~\ref{m:chapter} traces these estimates and the
implicit graph argument to the corresponding formal
declarations. Neither proof gives a numerical estimate in general degree.

\appendix
\section{Folds, canards and the van der Pol family}\label{ex:chapter}

In a planar system with two time scales a trajectory can
follow an attracting branch through a fold and continue
along a repelling branch. This appendix examines the
scales near such a fold, the direction in which to use
each passage map, and the derivatives that enter the
matching equations. Under the shrinking-cycle
hypotheses of Proposition~\ref{ex:area}, the
coefficient $4/3$ in the logarithm of the return
multiplier comes from the area between a parabola
and a line. The examples are independent of Theorem~A.

\subsection{Why a comparison with a moving root can fail}

Even a Liénard equation with linear restoring force can
have many cycles. Dumortier, Panazzolo and Roussarie
\cite{DPR} give a polynomial $f$ of degree six for
which $\ddot x+f(x)\dot x+x=0$ has four limit cycles.
Here we will use a simpler family to see what happens
to the individual pieces of a return map.

Consider the Liénard equations
\begin{equation}\label{ex:lien}
   \dot x=y-f(x),\qquad \dot y=\varepsilon(a-x),
                 \qquad \varepsilon>0.
\end{equation}
When $\varepsilon=0$ the curve $y=f(x)$ consists entirely
of equilibria. For $\varepsilon$ small the vertical
coordinate changes slowly in a bounded region. At fixed
$y$ an equilibrium in $x$ attracts if $f'(x)>0$ and
repels if $f'(x)<0$. Where $f'=0$ and $f''\ne0$
the curve has a \emph{fold}. Near the fold the rate
deciding attraction or repulsion vanishes.

Set $U=y-f(x)$. Off $U=0$ use $x$ as independent
variable. The exact scalar equation and its zero
at fixed $x$ are
\begin{equation}\label{ex:abel}
 \frac{dU}{dx}=\frac{\varepsilon(a-x)}{U}-f'(x),
 \qquad U_*(x)=\frac{\varepsilon(a-x)}{f'(x)}
\end{equation}
when the quotient gives a nonzero point of the domain.
The derivative of the right side with respect to $U$ at the root is
$-f'(x)^2/(\varepsilon(a-x))$. A root of this right
side is generally \emph{not} a solution of the equation.
On replacing $U$ by $U_*(x)+V$ there is an extra
forcing term $-U_*'(x)$. Well away from a fold the
term can be handled using a large normal derivative.
At a fold this comparison may lose its lower bound
or the root may be unbounded. This explains the
moving-centre corrections and rescalings of
Section~\ref{g:prep}.

For the quadratic example $f(x)=x^2$, the fold is
at zero. Write $x=\rho X$, $y=\rho^2Y$, $\tau=\rho t$.
Then
\[
       \frac{dX}{d\tau}=Y-X^2,\qquad
       \frac{dY}{d\tau}=\frac{\varepsilon}{\rho^3}
                                  (a-\rho X).
\]
Two different balances determine useful choices of
$\rho$.
\begin{itemize}
\item If $a=O(\sqrt\varepsilon)$, take $\rho=\sqrt\varepsilon$.
Put $M=a/\sqrt\varepsilon$. The new fields are
$X'=Y-X^2$, $Y'=M-X$ with bounded $M$.
\item If $|a|\gg\sqrt\varepsilon$, take
$\rho=(\varepsilon|a|)^{1/3}$. Now
$Y'=\operatorname{sgn}(a)-(\rho/|a|)X$ and
$\rho/|a|\to0$. In a fixed box $Y$ is a regular
clock. The limiting equation in it is the Riccati
equation $dX/dY=\operatorname{sgn}(a)(Y-X^2)$.
\end{itemize}
In particular the fractional powers in the
preparation are already visible by balancing the three
terms of an elementary polynomial equation.

\subsection{A trajectory that follows the repelling branch}

For the first balance at $M=0$ the curve
\[
                       Y=X^2-\tfrac12
\]
is an exact trajectory. In fact $X'=-1/2$ and
$Y'=2X\,X'=-X$. It approaches the fold on the
attracting side $X>0$ and leaves on the repelling
side $X<0$, staying close to the curve of equilibria
in the original coordinates. A trajectory that
stays near a repelling slow branch for an appreciable
distance is called a \emph{canard}. For the classical
analysis of this phenomenon see Benoît, Callot, Diener
and Diener \cite{BCCD}. For the geometry near folds and
canard points and the transition to relaxation oscillations
see Krupa and Szmolyan \cite{KS1,KS2}.
Dumortier and Roussarie \cite{DR} study canard cycles
using centre manifolds. The integral of the slow
divergence in the cyclicity estimates of
De Maesschalck, Dumortier and Roussarie \cite{DDR}
measures the competition between contraction and
expansion along slow branches. Here we can see that
competition directly from the scalar arm equation.

Set $V=Y-X^2+1/2$. The exact equation is
$V'=-2XV$. On the distinguished trajectory the normal
variation in $V$ at $X_1$ relative to the one at $X_0$ is
\[
          \exp\big(2(X_1^2-X_0^2)\big).
\]
Indeed $d\tau=-2\,dX$ there. From $X=R$ down to
zero the variation shrinks by $e^{-2R^2}$. From
zero down to $-R$ it grows by the reciprocal
factor. For fixed physical $x_0>0$,
$R=x_0/\sqrt\varepsilon$. These two factors can
thus be exponentially small and exponentially large
in $1/\varepsilon$.

\observation{Give the repelling passage its final point as input.
Both long passages then contract toward the same middle section.
The matching equations compare their two outputs.}

Suppose two maps $C,D$ from a section to the
middle section are obtained in this way, including
any short links. In compatible increasing transverse
coordinates the return map is $D^{-1}\circ C$.
At a matched point put $A=C'$ and $B=D'$. They
are positive. The return multiplier is $A/B$.
The matching equation $C-D=0$ is regular exactly
when $A-B\ne0$. Both $A,B$ may be tiny, and
the ratio can still be arbitrarily close to one.
This possibility is why the proof of rank has to
be pointwise and the count uniform across \emph{all}
positive margins.

\subsection{The van der Pol family}

Now take $f(x)=x^3/3-x$. At the fold $(1,-2/3)$
write $r=\sqrt\varepsilon$, $x=1+rX$,
$y=-2/3+r^2Y$, $a=1+rM$, $\tau=rt$.
The balance chart is exactly
\[
               X'=Y-X^2-rX^3/3,\qquad Y'=M-X.
\]
At $a=1$ the quotient in \eqref{ex:abel} extends
across the fold as $-\varepsilon/(1+x)$, yet the
normal derivative still goes to zero there.
At $r=M=0$ the distinguished trajectory of
the quadratic example has horizontal velocity
$-1/2$. On any fixed compact $X$-interval choose
a tube about it in which this velocity remains
bounded away from zero for small $r,M$. The
equation for $dY/dX$ is analytic there. For
sufficiently small $r,M$ and initial displacement
the whole middle passage stays in this tube and
its endpoint depends analytically on the inputs.

Farther out put $\widetilde U=Y-X^2-rX^3/3$,
$R=|X|$, $W=-\widetilde U$. The scalar equation
along either slow arm is
\begin{equation}\label{ex:arm}
       W_R=R\left(2+rX-\frac{1-M/X}{W}\right).
\end{equation}
Where $rX,M/X$ are small, its root lies near $1/2$
and its slope in $W$ is positive of size comparable
to $R$. Use decreasing $R$ on both arms. On one
arm this reverses the motion. The normal direction
is now contracting on both, with gain comparable
to $\int R\,dR$. At a turning point $W=0$ the
division in \eqref{ex:arm} is unavailable. The
original vector field there has a nonzero vertical
component on a nonstationary trajectory. A short
connector, using the other coordinate, crosses the
turning point.

The intervals between these regions can grow with
the parameters. For instance $rX$ and $M/X$ are
monomials of opposite rates in the logarithmic
coordinate $\log R$. On changing from $\log R$
to a clock proportional to $R^2$, powers of $R$
give power-law profiles. Integration of a term
proportional to $R^{-1}$ gives a logarithmic
correction. These are exactly the features for which
the absolute action and the corrected clock in
\eqref{t:clock} are useful. We can compute
the correction on either arm.

\focus{Which model gives the arm passage?}
Write $\varsigma=\operatorname{sgn}X$, $t=\log R$,
$u=rX=\varsigma r e^t$, $b=M/X=\varsigma M e^{-t}$.
Then $W_t=e^{2t}F$ with
\[
 F=2+u-\frac{1-b}{W},\quad
 \alpha=\frac{1-b}{2+u},\quad
 c=F_W(u,b,\alpha)=\frac{(2+u)^2}{1-b}.
\]
Near $u=b=0$, $W=1/2$, this is the simple zero
in Proposition~\ref{g:simple} with gain $e^{2t}$.
In fact its state change is explicit. Put
$w=W-\alpha$, $z=w e^{w/\alpha}$. Then
$Fz_W=cz$. The remaining contribution to $z_t$
is $u z_u-b z_b$, with $W$ held fixed. It vanishes
at $u=b=0$.

In the series for $c=(2+u)^2\sum_{j\ge0}b^j$
a term $u^i b^j$ is resonant if $2+i-j=0$.
The resonant sum is $b^2(2+ub)^2$. Thus in
Lemma~\ref{g:clock}
\[
 I_0=e^{2t}b^2(2+ub)^2=M^2(2+rM)^2,\qquad H_0=2 .
\]
Let $s=t+g(u,b)$ be the corrected time from that
lemma, $g(0,0)=0$. Put $v=2e^{2s}$ and
$\gamma=I_0/2$. The new profiles are
$\varsigma r\sqrt{v/2}$ and $\varsigma M\sqrt{2/v}$.
In increasing $\log v$ the residual term is
\[
 \frac{u z_u-b z_b}{2(1+u g_u-b g_b)}.
\]
It is analytic in the new profiles and $z$ by
the inverse in Lemma~\ref{g:clock} and by $z_W\ne0$.
In decreasing $\log v$ the linear term contracts.
For the two end values $v_{\rm hi}>v_{\rm lo}$
the independent slots of Definition~\ref{t:addroot}
are read as
\[
 q=v_{\rm lo},\qquad
 \delta=\gamma/q,\qquad
 p_+=v_{\rm hi}+\gamma\log(v_{\rm hi}/q),\qquad
 U=\log(v_{\rm hi}/q).
\]
Here $U$ is computed from the slots by \eqref{t:clock}.
The two amplitudes are $\varsigma r\sqrt{p_+/2}$
and $\varsigma M\sqrt{2/q}$. At the inner end
$\delta=b^2(1+ub/2)^2 e^{-2g(u,b)}$. Thus on
an arm with $R$ large and $|u|,|b|,|w|$ small
we have the required large $q$, small correction,
small amplitudes and small state. For the growing
profile use the bound on $p_+/v_{\rm hi}$ following
\eqref{g:addslots}.

This calculation identifies the arm rule. A closed
orbit also needs the middle passage, connectors
at turns and charts for any excursion outside
this window, including a fast jump. Section~\ref{g:assembly}
provides a finite choice of words covering all these
pieces and proves rank at the matched points, however
close $A/B$ is to one when it differs from one.

\subsection{Measuring the loss of hyperbolicity}

The next calculation starts with a periodic orbit
and measures its horizontal extent from the fold.
Its hypotheses concern both that extent and the
distance of the parameter $a$ from $1$. We derive
the estimate directly from the equations of motion.
The proposition leaves open which prescribed
extents can be realized by varying $a$.

\begin{proposition}[The multiplier of shrinking cycles]\label{ex:area}
Let $\Gamma$ be a periodic image of \eqref{ex:lien}
for $f(x)=x^3/3-x$. Write $a=1+\varepsilon m$ and
assume $|m|$ bounded. Suppose
\[
                h=1-\min_\Gamma x>0,\qquad
                \delta=\varepsilon/h^2>0.
\]
Uniformly as $h,\delta\to0$, the return multiplier
$\Pi'_\Gamma$ satisfies
\[
         \log\Pi'_\Gamma
          =-\frac{h^3}{\varepsilon}
                   \left(\frac43+O(h+\sqrt\delta)\right).
\]
Explicitly, for each $m_0$ there are $h_0,\delta_0,K>0$
such that for every orbit as above with
$|m|\le m_0$, $0<h<h_0$, $0<\delta<\delta_0$,
\[
     \left|-\frac{\varepsilon}{h^3}\log\Pi'_\Gamma
                       -\frac43\right|\le K(h+\sqrt\delta).
\]
\end{proposition}

\begin{localfigure}
\begin{tikzpicture}[x=4.5cm,y=2.65cm,
   arr/.style={draw=Jade,line width=.9pt,-{Stealth[length=5pt]}}]
\fill[Mist] (-1,1) parabola bend (0,0) (1,1) --cycle;
\draw[thin,Stone,-Stealth] (-1.22,0)--(1.28,0) node[right]{$\xi$};
\draw[thin,Stone,-Stealth] (0,-.11)--(0,1.38) node[above]{$\psi$};
\draw[Jade,thick](-1,1) parabola bend(0,0) (1,1) --cycle;
\draw[arr](-.64,1)--(-.33,1);
\draw[arr](.26,1)--(.55,1);
\draw[arr](.75,.5625) .. controls (.65,.4125) .. (.55,.3025);
\draw[arr](-.55,.3025) .. controls (-.65,.4125) .. (-.75,.5625);
\node[text=Ink,above] at (.57,1.02){$\psi=1$};
\node[text=Ink,right] at (.78,.48){$\psi=\xi^2$};
\node[text=Ink] at (-.31,.62){$A\to4/3$};
\foreach \a in {-1,1}{\draw[dotted,Stone](\a,1)--(\a,0)node[below]{$\a$};}
\end{tikzpicture}
\caption{The limiting contour in the rescaled variables. The top arc is traversed to the right.}
\end{localfigure}

\begin{proof}
Rescale once more, this time by the height of the
particular orbit. Put $x=1+h\xi$, $y=-2/3+h^2\psi$,
$\tau=ht$, $c=h\delta m$, $\phi(\xi)=\xi^2+h\xi^3/3$.
The system becomes
\begin{equation}\label{ex:rescaled}
              \xi'=\psi-\phi(\xi),\qquad
              \psi'=\delta(c-\xi),\qquad
              \min_\Gamma \xi=-1.
\end{equation}

\focus{The shape.}
At every extremum of $\xi$ its second derivative is
$\delta(c-\xi)$, which cannot vanish there because
that would give an equilibrium. All minima lie
to the left of $c$, all maxima to the right.
The line $\xi=c$ is crossed to the right only
above $(c,\phi(c))$, and to the left only below it.
The crossing argument of Lemma~\ref{g:cross} applies
to each open half-line. All crossings of the same
half-line have the same orientation, so there is
at most one. Thus there is one maximum, say $b$,
one minimum and two monotone arcs. The curve is
clockwise. Denote the upper, increasing arc by
$\psi_+$ and the lower arc by $\psi_-$. The
differences $U_\pm=\psi_\pm-\phi$ have signs
$\pm$ and vanish at the endpoints.

\focus{Two identities.}
Write $T$ for the least positive period in $\tau$ and $A$ for the
enclosed area in the rescaled plane. Integrating
$\psi'$ gives $\int_0^T\xi\,d\tau=cT$. The
multiplier formula \eqref{r:multiplier} and Green's
theorem now give
\begin{align*}
 \log\Pi'_\Gamma
    &=-\int_0^T(2\xi+h\xi^2)\,d\tau,\\
 A  &=-\oint \xi\,d\psi
      =\delta\int_0^T\xi^2\,d\tau-\delta c^2T .
\end{align*}
In particular
\begin{equation}\label{ex:identity}
       -\frac{\delta}{h}\log\Pi'_\Gamma
                    =A+\delta(c^2+2\delta m)T.
\end{equation}
It remains to estimate an area and, much more
coarsely, a period.

\focus{The upper arc.}
On its interior
\[
      (U_+)_\xi=\delta(c-\xi)/U_+-\phi'(\xi).
\]
From $-1$ to $-1/2$ both terms are positive.
Here $c-\xi$ and $-\phi'$ have fixed positive
lower bounds. Integrate the equations for $U_+$
and $U_+^2$ from the left endpoint by taking
a limit from inside the interval. With $l=\xi+1$
we get $U_+\ge k\max(l,\sqrt{\delta l})$ for
some $k>0$. Since $\psi_\xi=\delta(c-\xi)/U_+$,
splitting the integral at $l=\delta$ bounds the
variation by $O(\delta(1+|\log\delta|))$.
On $[-1/2,1/2]$ one has $\phi\le1/3$ for
small $h$. As long as $\psi_+\ge3/4$, the
slope of $\psi_+$ is $O(\delta)$. Starting
at $\psi_+(-1/2)=1-h/3+O(\delta(1+|\log\delta|))$
this prevents first exit below $3/4$ or a
turn before $1/2$. The maximum of $\psi_+$
is at $c$, so $\phi(b)=\psi_+(b)$ is bounded
above by $1+o(1)$ and $b<2$. On $[1/2,b]$
integrate backwards from the turn. Both terms
in $-(U_+)_\xi$ are positive with the same
lower bounds used at the left turn, now
with $l=b-\xi$. Hence $U_+\ge k\max(l,\sqrt{\delta l})$
after decreasing $k$ if necessary. Splitting the
integral of $|\psi_\xi|$ at $l=\delta$ gives the
same variation bound on $[1/2,b]$. On the whole arc
\[
 \psi_+=1+O(h+\delta(1+|\log\delta|)),\qquad
 b=1+O(h+\delta(1+|\log\delta|)).
\]

\focus{The lower arc.}
Put $U_-=-\delta W$ with $W>0$. Then
\[
          \delta W_\xi=\xi(2+h\xi)-(\xi-c)/W .
\]
At $W=2$ the right side is positive when
$\xi\ge\sqrt\delta$ and negative when
$\xi\le-\sqrt\delta$, since $c=o(\sqrt\delta)$.
Moving inwards from each turning point
therefore keeps $W\le2$ there. At the two
ends of the remaining central interval
$|\psi_-|=O(\delta)$. On that interval
$\psi_-$ has no interior maximum, by
\eqref{ex:rescaled}. Where it is negative,
$\phi\ge0$ implies
\[
              |(\psi_-^2)_\xi|
                         \le2\delta\,|\xi-c| .
\]
Integrate from an endpoint or a zero of
$\psi_-$ to bound its negative part by
$O(\delta)$ throughout. Thus
$\psi_-=\phi+O(\delta)$ on the entire arc.
Integrating the difference of the arcs gives
\[
                  A=\int_{-1}^1(1-\xi^2)\,d\xi
                         +O(h+\delta(1+|\log\delta|)).
\]

\focus{Time near the equilibrium.}
Where $|\xi-c|\ge\sqrt\delta/4$ we have
$|\psi'|\ge\delta^{3/2}/4$. The total
variation of $\psi$ in one period is bounded,
since it changes monotonicity just twice
and both arcs are bounded. The time outside
the strip is $O(\delta^{-3/2})$.
Inside it put $u=\xi-c$, $v=\xi'/\sqrt\delta$,
$s=\sqrt\delta\,\tau$. We get
$u_s=v$, $v_s=-u-\phi'(\xi)v/\sqrt\delta$.
Here $|\phi'(\xi)|/\sqrt\delta\le1$ eventually.
The angle of $(u,v)$ therefore decreases at
speed at least $1/2$ in $s$, by
$|uv|\le(u^2+v^2)/2$. Each of the two visits
to the strip lies in a half-plane of constant
sign of $v$. Their total time is $O(\delta^{-1/2})$
in $\tau$. In particular $\delta^2T=O(\sqrt\delta)$.

Return to \eqref{ex:identity}. The area has
leading term $4/3$. Since $c=h\delta m$, the two
period terms are $O(h^2\delta^{3/2})$ and
$O(\sqrt\delta)$. The larger error comes from
the crude period bound. Finally $h/\delta=h^3/\varepsilon$.
This proves the formula.
\end{proof}

\subsection{The matching equations as the multiplier approaches one}

\focus{Hyperbolic cycles near the Hopf bifurcation.}
We can prove the absence of a uniform positive lower
bound for $|1-\Pi'_\Gamma|$ among the hyperbolic
cycles by a separate limit. Fix any $\varepsilon>0$
and vary $a$ near $1$. Put $X=x-a$,
$Y=(f(a)-y)/\sqrt\varepsilon$ and use time
$\sqrt\varepsilon\,t$. The field becomes
\[
 X'=-Y-X B,\qquad Y'=X,\qquad
 B=\frac{a^2-1+a X+X^2/3}{\sqrt\varepsilon}.
\]
Writing $(X,Y)=r(\cos\theta,\sin\theta)$ gives
\[
 \frac{dr}{d\theta}=
       -\frac{r B\cos^2\theta}{1+B\sin\theta\cos\theta}.
\]
The denominator is positive near $(a,r)=(1,0)$.
Start at $r(0)=\rho$ and write the return radius
as $r(2\pi)=\rho(1+D(a,\rho))$. Since zero radius
is invariant, $D$ extends analytically to $\rho=0$.
The linear equation in $r$ at zero gives $D(1,0)=0$
and
\[
 \partial_aD(1,0)=-\frac{2}{\sqrt\varepsilon}
                   \int_0^{2\pi}\cos^2\theta\,d\theta
                 =-\frac{2\pi}{\sqrt\varepsilon}.
\]
At $a=1$ the radial equation is $r_\theta=F r^2+G r^3+O(r^4)$,
where
\[
 F=-\frac{\cos^3\theta}{\sqrt\varepsilon},\qquad
 G=-\frac{\cos^4\theta}{3\sqrt\varepsilon}
             +\frac{\sin\theta\cos^5\theta}{\varepsilon}.
\]
Substitute $r=\rho+u\rho^2+v\rho^3+O(\rho^4)$.
Then $u'=F$, $v'=2uF+G$ with $u(0)=v(0)=0$.
Since $u(2\pi)=0$, the integral of $2uF=(u^2)'$
vanishes. Integration of $G$ gives
$D(1,\rho)=-\pi\rho^2/(4\sqrt\varepsilon)+O(\rho^3)$.
By the implicit function theorem $D(a,\rho)=0$
has a solution $a(\rho)=1-\rho^2/8+O(\rho^3)$.
For small $\rho>0$ this gives a periodic orbit.
Differentiate the return radius with $a$ held fixed,
then evaluate at $a=a(\rho)$, to obtain
\[
 \Pi'_\Gamma=1+\rho\,\partial_\rho D(a(\rho),\rho)
       =1-\frac{\pi\rho^2}{2\sqrt\varepsilon}+O(\rho^3).
\]
Thus these cycles are hyperbolic and their multipliers
approach one. All error constants in this calculation
may depend on the fixed $\varepsilon$.

\focus{What the shrinking-cycle estimate predicts.}
Now let $\varepsilon\to0$. Here $\sim$ means that
the ratio tends to one. Suppose a family satisfying
Proposition~\ref{ex:area} has $h\sim\varepsilon^{2/5}$.
Then $\delta\sim\varepsilon^{1/5}$ and
$1-\Pi'_\Gamma\sim(4/3)\varepsilon^{1/5}$.
Under the same hypotheses, $h\sim\varepsilon^{1/3}$
would give a limiting multiplier $e^{-4/3}$, and
$h\sim\varepsilon^{1/4}$ would give limit zero.
These predictions are conditional. The fixed-$\varepsilon$
Hopf calculation does not construct the three families.

\focus{Two scales in the matching derivative.}
Suppose
$0<A<B$ for the two directed passage derivatives,
and put $l=\log B$, $z=-\log\log(B/A)$.
Then
\[
       B-A=e^{l-z} E(e^{-z}),\qquad
       E(t)=\frac{1-e^{-t}}{t},\qquad E(0)=1.
\]
The function $E$ is entire. When $A/B\to1$,
$z\to+\infty$ records a second scale beyond
the size of $B$. There is no need to guess
its rate from the degree of the vector field.
Near each point, $l,z$ are unique auxiliary
variables defined by ordinary logarithm and
exponential equations. Reverse $A,B$ for the
other sign. This simple example ties together
the orientation of the passages, the nonzero
minor in the counting theorem, the graph
enlargement and the discovery of new scales.

\section{Concordance with the formal proof}\label{m:chapter}

\subsection{The closed claim}

In \texttt{Hilbert16/Main.lean} the main theorem is \texttt{Hilbert16.theoremA}. With the definition of
\texttt{TheoremA} expanded, it has the order of quantifiers
\[
 \forall d\in\N,\quad 1\le d\ \Longrightarrow\
 \exists B\in\N,\quad \forall P,Q,\quad
 (\deg P\le d\ \land\ \deg Q\le d)
       \ \Longrightarrow\ 
       \#\mathcal L(P,Q)\le B .
\]
Here $\mathcal L$ is the set of isolated images from
Definition~\ref{intro:orbit}. The cardinality takes values
in the natural numbers with an extra value $+\infty$.
There is no hypothesis that this cardinality is already
finite. In particular there is no operation that assigns
the ordinary natural number zero to an infinite set and
then compares it to $B$.

The file \texttt{Hilbert16/ODE.lean} gives a second
form of the claim. It writes out the solution, its
positive period, the differential equation and the
isolating open set using standard objects of the
mathematical library. Its proposition is \texttt{ODE.Uniform}.
The theorem \texttt{Hilbert16.ODE.uniform} proving
it is in \texttt{Main.lean}. It is worth reading
this version even if the reader has no interest in
proof assistants. It makes explicit why periodic
\emph{images} are counted, why equilibrium points
are excluded and why the field need not have a
complete flow at other initial points.

\subsection{The two inputs to the last proof}

The proof must place the endpoint maps and their
derivatives in a class for which the elimination
theorem excludes a sequence of isolated zeros.
If elimination were proved only for a smaller class,
it might miss one of those functions. In Lean
the class used in both places is called
\texttt{sourceRings}, defined in
\path{Flags/Intrinsic/Inputs.lean}. The corresponding mathematical
definition here is Definition~\ref{a:source}.

\begin{enumerate}
\item \texttt{Interior.Bridge.supply\_source} is the
input from the differential equations. Its declaration
is in \path{Flags/Intrinsic/Bound.lean}.
The finite choice of local rules uses functions with
the derivative property in Theorem~\ref{t:supply}.
The definition \texttt{Displaced} in
\path{Interior/LinkDisplaced.lean} asks for a uniform
action and agreement at small real increments of
the physical arguments. In \path{Interior/LinkDirections.lean},
\texttt{Displaced.diff} uses the trace of the action to
obtain complex analyticity before differentiating.
Here the six cases give local holomorphy in the physical
arguments directly. We state it separately in
\eqref{t:realholo}. The complex neighbourhood can
depend on the real point.
\item \texttt{Interior.Bridge.initial\_source} in
\texttt{Main.lean} is the analytic input. The real graph properties in
Theorem~\ref{a:protocol} and the induction in
Theorem~\ref{e:exact} exclude sequences of isolated
zeros of the functions in question.
\item \texttt{atlasElimination} combines them.
It gives elimination for the derived systems of an
atlas available in each degree. Finiteness for those
systems gives the sum in \eqref{c:sumformula}.
\item \texttt{theoremA\_of\_elimination} in
\texttt{Elimination.lean} uses these
facts to prove \texttt{theoremA}. No hypothesis
about atlases, passage maps or leading terms appears
in the final statement.
\end{enumerate}

The formal library also treats alternative hypotheses,
larger rings and ways of obtaining a path of zeros
in the total equation space. The result here needs
only the local isolated-zero contradiction. In particular
we require no analogous elimination statement for
every member of the more general \texttt{mobileRings}
of \path{Flags/MobileState.lean}.

\subsection{Entry points in the formal development}

In Table~\ref{map:files} file names are relative to
\texttt{Hilbert16/}, with suffix \texttt{.lean} omitted.
The project's \texttt{docs/ProofMap.md}
gives a longer concordance, including routes to other conclusions.
The electronic supplement \texttt{lean-locations.tsv} lists
the more detailed file references by article location.
The file references can also be printed alongside the proofs
by enabling a switch in the \LaTeX{} source.

Importing a file gives access to all its declarations.
It does not imply that a given proof uses any one of
them. A row marked \emph{explicit reference} in the
index names a declaration in that file and gives its
line number. Starting with this name in
\texttt{theoremA-references.tsv}, follow the predecessors
back to \texttt{Hilbert16.theoremA}. Each predecessor
mentions the next declaration in its type or proof term
in the recorded export. The marked name is one example
from the file. The next subsection describes how the arguments are related.

\begingroup\small
\setlength\tabcolsep{4pt}
\renewcommand\arraystretch{1.15}
\setlength{\LTcapwidth}{\linewidth}
\newcommand{\fileentry}[1]{\texttt{#1}}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.32\textwidth}>{\raggedright\arraybackslash}p{.64\textwidth}@{}}
\caption{Entry points in the Lean project.}\label{map:files}\\
\toprule
This article & Lean entry point\\
\midrule
\endfirsthead
\toprule
This article & Lean entry point\\
\midrule
\endhead
\bottomrule
\endfoot
Orbit count, \S\ref{intro:question} & \fileentry{Statement}, \fileentry{ODE}\\[2pt]
Rotation, \S\ref{r:chapter} & \fileentry{Rotation}, \fileentry{Rescale}\\[2pt]
Counting, Thm.~\ref{c:count} & \fileentry{Critical}, \fileentry{Counting}, \fileentry{Curve}\\[2pt]
Scalar reduction, \S\ref{g:prep} & \fileentry{Interior/SceneResolve}, \fileentry{Interior/SceneFinal}\\[2pt]
Passages, \S\ref{g:models} & \fileentry{Interior/SceneSimple}, \fileentry{Interior/BridgeAtlas}\\[2pt]
Cuts and rank, \S\ref{g:assembly} & \fileentry{Geometry}, \fileentry{Assembly}, \fileentry{Rank}, \fileentry{Separation}\\[2pt]
Escape, \S\ref{b:chapter} & \fileentry{Clearing}, \fileentry{Structural}, \fileentry{Continuation/Extensions}\\[2pt]
Coordinates, \S\ref{s:chapter} & \fileentry{Flags/Saturation}, \fileentry{Flags/Promotion}\\[2pt]
Graph axioms, Def.~\ref{e:protocol} & \fileentry{Flags/Intrinsic/Protocol}\\[2pt]
Lifting, \S\ref{e:lifts} & \fileentry{Insertion/First/Reopening}, \fileentry{Insertion/First/Rescale}\\[2pt]
Elimination, \S\ref{e:induct} & \fileentry{Elimination/Descent}, \fileentry{Insertion/JetTest/Absolute}\\[2pt]
Paths, \S\ref{a:paths} & \fileentry{Flags/Path}, \fileentry{Flags/Zone/Bounds}\\[2pt]
Expansions, \S\ref{a:trees} & \fileentry{Transfer/Tree/Data}, \fileentry{Flags/Development}\\[2pt]
Uniqueness, Thm.~\ref{a:uniqueness} & \fileentry{Maximum}, \fileentry{Expansion/Quasianalytic}, \fileentry{Realization/Root}\\[2pt]
Vanishing on a graph, Lemma~\ref{i:realize}(1) & \fileentry{Flags/RegularNull} (\texttt{Traversal.null\_real}), \fileentry{Flags/ReadSeam}\\[2pt]
Source algebra, Def.~\ref{a:source} & \fileentry{Flags/UniformAction}, \fileentry{Flags/Intrinsic/Source}\\[2pt]
Implicit graphs, Thm.~\ref{a:protocol} & \fileentry{Flags/RealTransitions}, \fileentry{Flags/Intrinsic/AxisRegistry}\\[2pt]
One rate, \S\ref{t:one} & \fileentry{Transfer/Gevrey/Freeze}, \fileentry{Interior/LinkSupply}\\[2pt]
Two rates, \S\ref{t:dual} & \fileentry{Transfer/Clusters/Actual}, \fileentry{Interior/Rapid}\\[2pt]
Absolute action, \S\ref{t:add} & \fileentry{Interior/SectorSupply}, \fileentry{Transfer/Root/Expansion}\\[2pt]
Assembly, \S\ref{f:chapter} & \fileentry{Elimination/Application}, \fileentry{Matching}, \fileentry{Main}\\
\end{longtable}
\endgroup

\subsection{How to compare the two arguments}

The theorem, the use of a countable family in counting, the
two inputs from the source ring and the elimination of isolated
zeros follow the formal argument. We first record changes in
the preliminary reductions. They have their own proofs here.

\begin{itemize}
\item The geometric preparation uses the degree of an algebraic
germ and the multiplicity of a limiting polynomial root.
Lemmas~\ref{g:roots}--\ref{g:cells} and~\ref{g:prepare}
give direct proofs. The formal development uses its own
preparation and subdivision procedures. We also give
the equal-dimension critical-value estimate and a winding
number proof of the crossing property.
\item The formal subdivision allows projections of
analytic sets. The short connector in
\path{Connectors/Transfer.lean} is a scalar graph over
one coordinate axis. Here the cuts are semialgebraic,
and Lemma~\ref{g:connector} uses the planar flow
with a free time. This gives $3k$ equations in $5k$
unknowns before the selection of a rank chart.
\item The formal structural reduction treats exponential
and logarithmic operations separately. Here the list
of effective analytic inputs includes the exponential
arguments. In the bounded case we homogenize the
polynomial variables in one coordinate chart and prove a
local sign decomposition by induction on dimension.
This is the compactification step of Lemma~\ref{b:finite}.
\item The structure \texttt{RowSplit} in
\path{Insertion/Plan/RowSplit.lean} splits the space of
equations into exact and additional components.
Lemma~\ref{e:minor} uses Cauchy--Binet on the numerator
equations to keep an invertible minor at fixed original inputs.
We specify the finite order to which we need the additional
equations and prove the order drop using jets at selected points.
The three cases of Proposition~\ref{e:reopen} correspond
to the comparisons in \cite[pp.~61--63]{OpenAI}.
In \path{Insertion/Recursive.lean} the proof also separates
the case of a nonzero leading coefficient at the base of
the derivative centre from the case requiring a recursive
calculation there. We give one lifting argument for both.
For the normalization of the mass in \eqref{e:mass} compare
\path{Elimination/Centred.lean} and
\path{Elimination/Coefficients.lean}.
\end{itemize}

\subsubsection*{Which estimates must survive a change of scales?}

Here is a way to compare the analytic argument at its most
sensitive points. In each of the following steps the formal
names are given relative to the namespaces of the cited files.

\begin{enumerate}
\item \emph{Curves and domains.}
Construction~\ref{a:freecurve} retains both squares
in \texttt{Layout.rule} in \path{Flags/Path.lean}.
Definition~\ref{a:side} uses \texttt{sideFn} in
\path{Flags/Side.lean}, with the holomorphic
\texttt{correction} in \path{Flags/Correction.lean}.
The moving tests allow every side power $K\ge2$.
For the smooth profiles in the proof on implicit
graphs we use values in $2<K<4$.
The real part of
\[
 z_i-A\sum_{k<i}z_k-\exp(l_i-K\log l_i)
\]
determines the side. Keeping $A$ adjustable is essential.
Lemma~\ref{a:budget} and \eqref{a:twoloss} give the
comparisons on the collar and out to the side.
\item \emph{Quantifiers.}
In \path{Flags/Development.lean} a single tree has to
satisfy the tests. In \path{Flags/NearFits.lean} the
error on narrow collars is required at every order.
In \path{Flags/SideFit.lean} the threshold for a
whole-flank estimate can depend on the desired order.
The tests, delays and two requirements are given
in Definitions~\ref{a:moving} and~\ref{a:develops}.
The conditions on the ordinary inputs are
\texttt{Moving.Inputs} in
\path{Transfer/Tree/Universal.lean}.
The family and individual-ray estimates in
Definition~\ref{a:request} are used in the proof
on real graphs. They do not restrict the filters
in the definition of a uniform action.
The admissible holomorphic paths in
Definition~\ref{a:testpath} correspond to the
\emph{still} case of \texttt{TestPath} in
\path{Realization/Test.lean}. The inner open
set in that construction is the open envelope
of the band. The corrections of the node and
of the side function are both zero. The slope
and sign conditions at the sides give the
buffer neighbourhoods required by the construction.

\item \emph{Testing an implicit graph.}
After solving an equation, the ordinary state used at
one level can differ from the state at the next.
To prove a leading-term estimate we need both the
geometry of a common domain and the exponential
weights at the actual input of each level.

The other case of \texttt{TestPath} allows drift.
For an implicit graph the construction is in
\path{Flags/PilotTravel.lean}. There
\texttt{Readiness.travel} gives a family on a
proper filter with side exponent $2$ and drift
\texttt{some 0}. This differs from the still case
\texttt{none}. With drift \texttt{some 0}, the
path supplies the geometry. The exponential
normalizations have separate regularity estimates
in \path{Flags/MovingWeights.lean}. A
\texttt{Traversal} records the level inputs and
the nodes used in those weights. In this construction
each such node is read at its own level input.

Here Lemma~\ref{i:blend} constructs one smooth
reference profile along each trial. We use both
limits (F) and (I) of a smooth sequence test and two
side exponents $2<K<K'<4$. The larger exponent
leaves room to vary the inputs. Every level
state is within $O(|\Im s|^8)$ of the common
profile where that state is used. We bound its
$\bar\partial$-derivative with the weights at
that level. The cubic bound in
\path{Flags/PilotRegular.lean} concerns a
$\bar\partial$-derivative of the time backgrounds.
The eighth power here bounds a difference of values.

The two sets of test hypotheses need not be
identified. We prove the estimates for the graph
in Lemma~\ref{i:realize} from
Theorems~\ref{a:uniqueness} and~\ref{a:recovery}.
Lemma~\ref{i:interleave} then gives the vanishing
or leading term on neighbourhoods of the real
samples. This part of the written proof has to
be checked independently. We neither use nor
claim an equivalence of the two test classes.

\item \emph{Vanishing and recovery.}
See \texttt{Traversal.null\_real} in
\path{Flags/RegularNull.lean}. Suppose all
the leaves vanish and the root is real analytic
on the nonnegative ray for all members of a set
in the index filter. Then eventually
in the family the root vanishes at
\emph{every} real time $u\ge0$.
\texttt{ReadSeam.null} in \path{Flags/ReadSeam.lean}
uses this at the selected time. The vanishing test
\texttt{Expands.vanishingTest} in
\path{Realization/Root.lean} requires
\texttt{Driven}, which does not hold for drift
\texttt{some 0}. Theorem~\ref{a:uniqueness}
also gives vanishing on the connected complex
domain of holomorphic continuation.

For flatness of a zero subtree and its smallness
on earlier collars see \texttt{ZeroTree.flat} in
\path{Expansion/Tree.lean} and \texttt{Targets.small}
in \path{Expansion/Targets.lean}, respectively.
For the full central prefix the allowance for
advancing the starting time in
Proposition~\ref{a:exactrecover} is the quantity
called \texttt{trimCost} in the formal proof.
Lemma~\ref{a:submean} uses the quadratic multiplier
of \texttt{remove\_height} in
\path{Transfer/Annular/Disc.lean}.
Theorem~\ref{a:recovery} estimates the normalized
error multiplied by an arbitrary power of the
slowest node. This is the precision obtained by
\path{Traversal.precision} in \path{Flags/Traversal.lean}.
Taking the first power
gives \eqref{e:seam} by interleaving, as required by
\texttt{Seam} in \path{Flags/Intrinsic/Seam.lean}.
\item \emph{Rate maps.}
Definition~\ref{a:rate} states two conditions.
For the map see \path{Flags/ModelEmbed.lean}.
For faithfulness see \path{Flags/RateFaithful.lean}.
A rate map is a strictly increasing injection that
takes dependent nodes to dependent nodes. Faithfulness
requires that it carry each dependent row by zero
extension. Free nodes can become dependent. There is no map of
anchor sets in either definition.

For a tower of width insertions we prove the extra
conclusion that free nodes stay free. The proof of
Theorem~\ref{a:affine}(3c) uses
Lemma~\ref{s:width}(1) at each insertion.
The corresponding preservation at the level of
a single frame is explicit in
\texttt{Frame.Extends.free}, used in the conclusion
of \texttt{Frame.promote\_sequence} in
\path{Flags/Promotion.lean}. This property of an
insertion does not follow from faithfulness alone
(Example~\ref{a:ratemapexample}).
\item \emph{Uniform action.}
Compare Definition~\ref{a:uniform} with
\path{Flags/UniformAction.lean}.
Two functions, the actual value in all slots and
the limiting ordinary value, are fixed first.
For each receiving layout on a proper filter,
faithful map and analytic background germs, there
must be a tree for the projected function with
independent displacements. See
\path{Flags/Freezing/Displacement.lean} and
\path{Flags/Freezing/Trace.lean}.
The tree must work for all moving tests in that
layout. Agreement of the root is eventual on
the filter of \path{Flags/InteriorFilter.lean}.
Agreement at the centre is equality of ordinary
germs. These two agreements are different.
\item \emph{Restriction to a graph.}
Interleaving two families of samples and inserting a
width are particular applications of the general
quantifiers. The projections used to repeat an earlier
solve have extra identities at the selected samples.
In \path{Flags/Intrinsic/Replay.lean},
\texttt{Replays.restrict} restores the scalar variable,
pulls back the equation and uses the solve rule.
Lemma~\ref{i:repeat} writes that induction for a whole
history. We package its conclusion as part~3 of
Definition~\ref{e:protocol}. In Lean it is proved
separately from the starting and restriction rules
of \path{Flags/Intrinsic/Protocol.lean}.
\item \emph{Uniformity in an implicit solve.}
The formal proof and this article choose Taylor
orders in different ways. In
\path{Flags/Intrinsic/PanelGate.lean} one first
fixes the leftward extent $B$ and side exponent
$p$, then takes the width parameter $A$ above
a threshold depending on $B,p$. The admissible
anchors and the minimum Taylor degree can depend
on $A,B,p$. The order required to restore the
estimates can also depend on the chosen degree.
For the smooth profiles here we work on compact
subranges of $2<K<4$. We use a fixed degree to locate
a solution in a disc. The comparison in
Lemma~\ref{i:room}(3) allows higher degrees in
estimates of that same solution.
Definition~\ref{i:data}(3) requires a common first ray
index in (I) for all the monomials. The starting time
on any such ray may depend on the row and the requested
order. At the end of the proof of
Theorem~\ref{i:transport} we show why a solve preserves
this distinction. This argument for implicit graphs
is essential to Theorem~A. The parallel smooth estimates
for the endpoint maps are supplementary.
\item \emph{Two unequal rates.}
Compare \texttt{SmallSlope.uniform} in
\path{Interior/LinkUniformSmall.lean} and
\texttt{uniform\_rapid} in \path{Interior/RapidUniform.lean}.
They rebuild the bounds for the new system and identify
its endpoint with the original function. The inequality
in \texttt{Saturated.floor} in
\path{Transfer/Slopes/Speed.lean} uses the speeds
of the new test. Lemma~\ref{t:angular} does so
also for an index that was absent before the enlargement.
See Lemmas~\ref{t:above}--\ref{t:below} for the subsequent
expansion of the coefficients.
\item \emph{Additive passages.}
Both end segments in \eqref{t:path} have displacement
$C_{\rm piv}\log L$, holomorphic on the given sector.
This is the \texttt{pivot} of
\path{Interior/ContourLeg.lean}. Lemma~\ref{t:contlaw}
also bounds the integral along the long middle segment.
For the effect of a change of scales
(Proposition~\ref{t:sectoruniform}), start with
\path{Interior/SectorStable.lean}.
The two applications are \texttt{uniformG} in
\path{Interior/SectorUniformG.lean} and
\texttt{uniformH} in \path{Interior/SectorUniformH.lean}.
\end{enumerate}

For the endpoint maps we prove a sufficient
criterion, Definition~\ref{a:jointaction}, with
explicit common domains and estimates in independent
slots. Lemma~\ref{a:certify} gives the implication
to uniform action. For example, in the unbounded
additive case the function fixed in advance is
continuation along the specified polygon wherever
the construction is defined, extended by zero elsewhere.
The order-zero comparison uses real inputs of the
original selection. It does not require a real path
for the new background.

\subsection{Versions and verification}

The Lean development uses the community mathematics library
\href{https://github.com/leanprover-community/mathlib4}{mathlib}
and local dynamics code from \texttt{Dulac}. Parts of the
latter come from Alex Gerko's \texttt{FourCycles} project.
The following paths are relative to \path{Dulac/Dulac/}.
\begin{itemize}
\item \path{Flow/AnalyticCurve.lean}, \path{Flow/GermAlong.lean}
and \path{Flow/GermFlow.lean} adapt the files with the
same basenames in \texttt{FourCycles}.
\item \path{Dynamics/ClosedSegment.lean} adapts the
construction of a periodic extension from \path{FirstHit.lean}.
The construction of an implicit event time in
\path{Dynamics/Passage.lean} comes from \path{AnalyticRay.lean}.
\end{itemize}
Each file carries Gerko's notice. The supplement includes his
permission text in \path{Dulac/docs/FourCycles-LICENSE.txt}.
The formal Jordan curve argument uses
\href{https://github.com/rkirov/jordan_pick}{\texttt{JordanPick}}.
The two Lake manifests specify the versions of the
external libraries. An archival copy under
\path{snapshot/jordan_pick/} contains the four
Jordan curve modules used from that repository and
its licence, as at the pinned revision.
The imported dynamics results concern
local flows, periodic orbits and plane topology. The proof
does not assume a fixed-field or quadratic finiteness theorem.

The September preprint and the formal proof can be
identified independently of file names. The following
are SHA-256 digests, with each line continued by the
one below it.
\begin{description}[style=nextline]
\item[OpenAI preprint of 24 September 2026]
\texttt{8ff8e55372a94e4f494f3412539a3dfb}\\
\texttt{05cb7f36b66e7b94d9be8f99603fbe89}
\item[Export of the main Lean theorems and dependencies]
\texttt{4d499a4e5bb2159b7e1a4ef785e03017}\\
\texttt{d0bf1361f84b69355640294dfff3c0e4}
\item[File list and digests for the formal supplement]
\phantomsection\label{m:leandigest}%
\texttt{a72ce8568220f41bd1c354b2ab4299da}\\
\texttt{56e6d9f1e9ed4febd41acdec81a0abdb}
\end{description}
To reproduce the last digest, verify the files in
\texttt{SHA256SUMS}, take in order the lines whose path
begins with \texttt{lean/} and hash those lines, including
the final line feed. The 3,255 entries include both
toolchain files and both dependency manifests.
This identifies the source package separately from the
export, which is too large to include.

For the declaration audit and the kernel replays, see
\path{docs/Verification.md} in \cite{LeanH}.
The formal theorem uses the usual Lean principles
\texttt{propext}, \texttt{Classical.choice} and
\texttt{Quot.sound}. The export replay of
14 December 2026 recorded there belongs to the
earlier, incrementally built source edition. Its
description of a PDF rebuild also concerns that edition.
The subsequent rewrite changed the article alone.
No Lean build, export or replay was done for it.
The \texttt{records/} directory preserves four unsigned
outputs of earlier checks. The matching digests identify
the formal sources. They cannot authenticate a run,
and the formal checks do not verify the written argument.

In the supplement the projects \texttt{H16OpenAILean}
and \texttt{Dulac} are siblings. The first project includes
\texttt{scripts/Audit.lean}, which compares the theorem
with a proposition written out in terms of the differential
equation, and \texttt{scripts/RequireTheoremA.lean}, which
requires the closed theorem. In \texttt{scripts/BoundAudit.lean}
the statement uses two scalar derivatives and an injection
from a finite set of indices into the set of orbit images.
The conclusion is the ordinary inequality $m\le B(d)$ under
either isolation convention in Section~\ref{intro:question}.
The supplement contains the source files and instructions
for generating the export whose digest is given above.

\section{Notation and terminology}\label{d:chapter}

The page numbers lead to the definitions or to a calculation
in which the term is used. Some letters have several local
meanings. In Sections~\ref{j:curves}--\ref{j:graphs},
$q$ often counts the scales and $h$ denotes imaginary height.
In Section~\ref{j:absolute}, $q$ is an inner endpoint, $v_+$
the outer endpoint before correction, $P$ the corrected
endpoint and $L=P-q$. Elsewhere $P$ can be the horizontal
component of the vector field. The order and numbering
of the scales change at the start of the complex argument.

\newcommand{\term}[2]{\par\medskip\noindent
  \textbf{#1}\,{\small(p.~\pageref{#2})}\quad\ignorespaces}

\subsection{Basic language of the proof}

\term{Germ}{intro:first}
Two functions give the same germ at a point when they
agree on some open neighbourhood of that point. For
example, at $x=0$ the function $x^2$ has value zero
and gives a nonzero germ. Equality of germs lets us
transfer a claim that a zero is isolated.

\term{Unit}{g:rank}
An analytic function nonzero at the point in question.
It has an analytic reciprocal locally. Over a family,
when we need a fixed positive lower bound on its
absolute value, we must justify that bound as well.

\term{Jet}{a:frozen}
The list of derivatives through a specified finite
order, including the value. The jet through order two
at $b$ contains exactly the data in
$f(b)+Df(b)\xi+\tfrac12D^2f(b)[\xi,\xi]$.
The variables held fixed when taking derivatives matter.

\term{Eventually}{s:finite}
For all indices from some finite index onwards.
An estimate true eventually for each $k$ can start at
an index depending on $k$. For example $n>k$
holds eventually for every $k$. There is no $n$ for
which it holds for every $k$.

\term{Size comparisons}{a:paths}
For positive $B$, $A=O(B)$ means $|A|/B$ is bounded,
$A=o(B)$ means $A/B\to0$, $A\sim B$ means $A/B\to1$.
For positive $A$ as well, $A\asymp B$ means both ratios
$A/B$ and $B/A$ are bounded. Uniformity refers to the
specified ranges of the other inputs.

\term{Definable family}{g:prep}
One fixed formula in a specified structure, with parameters
allowed to vary. In an o-minimal structure each definable
subset of the line is a finite union of intervals and
points. In the geometric cuts here the formulas are
semialgebraic. Lemma~\ref{g:cells} gives a finite
partition for an entire family at once.

\subsection{Cycles, passages and equations}

\term{Cycle image}{intro:question}
The subset of the plane swept out by a nonconstant closed
orbit. Giving it another starting point or going around it
twice leaves the image unchanged. A limit cycle is an isolated
member of this collection.

\term{Multiplier}{r:multiplier}
The derivative of the return map in a transverse coordinate.
It is positive. When it differs from one, the cycle is hyperbolic
and the fixed point of the map is simple.

\term{Passage}{g:models}
The part of an orbit between two sections or boundaries.
Its endpoint function solves a scalar initial value problem.
The initial value is one of its arguments.

\term{Matching system}{g:family}
Equations obtained by going once around a cyclic list of
passages and making consecutive endpoints agree. The
derivative of the last mismatch records the multiplier
minus one, up to a nonzero coordinate factor.

\term{Fibre}{c:count}
The solutions with the parameters held fixed. The counting
argument also uses the total space, in which those same
parameters can vary. Isolation in a fibre can coexist
with a whole curve of solutions in the total space.

\term{Freeing a parameter}{c:def}
Also called releasing it. We move the parameter from
the fixed tuple into the list of unknowns and use
the same equations. A zero isolated in one fibre
can now lie on a curve of zeros.

\term{Derived system}{c:def}
A system allowed in the counting argument. It may use
derivatives and extra unknowns. Hereditary finiteness
means finiteness of the isolated solutions for each
such fixed system in its total space.

\term{Flattening}{b:flat}
Introduce a variable and its defining equation for each
intermediate value in a composition. The extra variables
are locally unique over the original inputs.

\subsection{Coordinates and multiple zeros}

\term{Flag}{s:flag}
Ordered positive quantities called nodes, together with
exact identities expressing some of them as exponentials.
In Sections~\ref{j:flags}--\ref{j:elim} the order is
$Z_1\gg Z_2\gg\cdots\gg Z_q\gg1$.
Here $A\gg B$ means $B/A\to0$. Free nodes are independent
coordinates. Ordinary inputs have finite limits.

\term{Real layout and ordered layout}{a:fromflag}
A real layout retains the free anchors and allows the
ordinary inputs of the node formulas to vary. To get
an ordered layout for the complex tests, use a saturated
flag, its sequence of samples and the tail filter.
Reverse the order of enumeration. General ordered
layouts in Definition~\ref{a:layout} can use any
proper filter.

\term{Saturation}{s:sat}
Two nodes have the same height when each is eventually
bounded by a fixed finite iterate of the exponential
applied to the other. At each height the logarithm of
any free node is little-oh of the logarithm of each
dependent node. This lets us continue
the free nodes on curves while keeping all the ratios in order.

\term{Graph}{e:graph}
The state is $(x,S(x,y))$. Free coordinates $x$ remain
independent. The ambient ordinary coordinates are $Y=S(x,y)$.
The vector $y$ consists of ordinary arguments still available
to vary after equations have been solved.

\term{Monomial}{e:monomial}
$m_a=\exp(-a\cdot Z)$. Read the signs of the components of
$a$ from fastest to slowest. If the first nonzero one is
positive, $m_a$ tends to zero. There can be arbitrarily
large negative components later in the list.

\term{Thick limit}{e:thick}
Convergence is required also after changing the selected
free inputs by $o(1)$. A thick representative gives the
function on balls of fixed positive radius around all
sufficiently late selected inputs.

\term{Derivative centre}{e:lifts}
Near a zero of limiting order $m$, use the equation
$\partial_t^{m-1}f=0$ to find $t=c(x,u)$. The coefficient
of $(t-c)^{m-1}$ vanishes. The quantity $H$
in \eqref{e:mass} measures the remaining lower coefficients.

\term{Width}{s:width}
A positive scale for the displacement from the centre.
When needed we keep its negative logarithm as a new
independent input. It is essential to keep the equations
that recover the original data as well.

\term{Recorded calculation}{e:calculation}
The substitutions, extra variables and regular equations
retained during an induction. They enable us to repeat the
calculation when the suppressed transverse variable is
allowed to move again.

\term{Tower and activation}{e:tower}
A tower is a finite succession of insertions of widths
with projections onto the preceding coordinates.
Activation uses the prescribed projected samples in a
new system of independent coordinates. Its precise
requirements are in Definition~\ref{e:protocol}.
Lemma~\ref{e:towersused} identifies the tower in a
recorded calculation. Lemma~\ref{i:repeat} verifies
activation for the analytic functions used here.

\subsection{Complex tests and their sizes}

\term{Reversed numbering}{a:paths}
In Sections~\ref{j:curves}--\ref{j:absolute}
the complex nodes are $z_0,\ldots,z_{q-1}$, slowest first.
Their real values on the reference curve are again denoted
by $Z_i$. With three nodes the conversion is
\[
\begin{array}{c|ccc}
 &\text{fastest}&\text{middle}&\text{slowest}\\ \hline
 \text{Real argument} & Z_1 & Z_2 & Z_3\\
 \text{Complex argument} & z_2 & z_1 & z_0 .
\end{array}
\]
The fastest component still comes first when comparing exponents.

\term{Anchor and ray for a sequence}{a:freecurve}
The $n$th anchor is the point of the escaping sequence
through which we draw a complex test. Write its argument
$s=u+ih$ with $u=0,h=0$ at the anchor. The real forward
ray has $h=0,\ u\ge0$. We allow a fixed distance to the left
of the anchor for maximum principles.

\term{Logarithm and speed}{a:pathrow}
$l_i$ is the specified logarithm of $z_i$ and $v_i$ its
real value on the ray. The speed is $w_i=v_i'(u)$.
At small heights $\Im l_i$ is close to $hw_i$.
The breadth $b_i=|h|w_i$ is the unsigned height
measured in units of $1/w_i$.

\term{Real part and angle}{a:zones}
$R_i=\Re z_i$, $U_i=|z_i|$, $\theta_i=\Im l_i$ and
$\gamma_i=R_i/U_i=\cos\theta_i$.
The magnitude of $e^{-z_i}$ is $e^{-R_i}$.
The real part can be much smaller than the modulus near
the side of the domain.

\term{Zone, core and flank}{a:zones}
A zone extends almost to $|\theta_i|=\pi/2$.
Its core stays away from the side by requiring
$w_i\gamma_i$ to exceed a fixed positive number.
A collar is a strip $\epsilon\le w_i\gamma_i\le2\epsilon$.
The outer flank extends from the inner edge of that strip
all the way to the side of the zone. At level $i<q-1$
remove the interior of the level-$(i+1)$ core of margin
$\delta$ from the zone of $i$. The remainder is the
\emph{active part} of $i$. At the fastest level the
whole zone is active.

\term{The two parameters on the side}{a:side}
Increasing $A$ reduces the sum of slower real parts allowed
relative to $R_i$. Increasing $K$ gives a little extra room
at every side, including at level zero. A fixed collar
eventually fits inside the zone for any fixed $A$.
The threshold for an estimate at the side itself may
depend on the finite precision requested.

\term{Two sizes of error}{a:places}
$V_i=Z_i/w_i$ sets the size of $R_i$ on a fixed collar.
Taking a thinner collar reduces $R_i/V_i$. This is how
one error $e^{-c V_i}$ can meet any fixed demand
$e^{-d R_i}$. The symbol $H_i$ in this part controls
growth and includes a possible loss from small $|h|$.

\subsection{Expansions and implicit equations}

\term{Row and leaf}{a:tree}
At one scale a row is an actual function with an
expansion in exponentials of that scale. Each coefficient
is again a row, until only ordinary inputs remain.
The two holomorphic coefficients at that point are
a leaf. They correspond to the two signs of $h$.

\term{Prefix and siblings}{a:tree}
The ordered list of exponents on the path from the root
to a row is its prefix. Appending one exponent selects
a child. Children of the same parent are siblings.
The predecessor of a child in an ordered list of siblings
is distinct from the parent, which has a shorter prefix.

\term{Formal zero}{a:exactrecover}
All the leaves vanish identically as germs. See
Theorem~\ref{a:uniqueness} for smooth sequence tests.
Proposition~\ref{a:exactrecover}(1) shows
under the development estimates that the root
of a full tree with all leaves zero on the ordinary
domain vanishes eventually on the fastest zone of the
moving tests. Deleting an earlier formally zero child
at a join needs an extra estimate, on p.~\pageref{a:erase}.

\term{Clean tree}{a:clean}
Follow the edges of exponent zero. There is no negative
edge leaving any row on this path, and the two values of
its last leaf agree. For a full development, Proposition~\ref{a:exactrecover}(4)
gives convergence of the central rows to this leaf on
the active parts.

\term{Damping}{a:weights}
An error bounded by a sum of $C e^{-cW}$ for specified
weights $W$. Every such weight dominates the logarithm
of the growth allowed at that level. Fixed finite products
with factors of that growth preserve damping.

\term{Frozen jet}{a:frozen}
To estimate derivatives at one input, keep the smooth
truncation sizes constant there and differentiate the
resulting holomorphic formula. Derivatives that also
hit the truncations form a damped error.

\term{Smooth sequence tests, requests and two eventual estimates}{a:request}
On a smooth sequence test a curve passes through each
real sample point, with ordinary inputs prescribed along
the curve.
A request specifies finitely many estimates and
their orders and regions.
One estimate is uniform over the forward ranges of all
sufficiently late anchors. The other holds from some time onwards
on each individual late ray. Only the first
estimate can be read off at the original points.
The second supplies flatness to every order on one ray.

\term{Reference profile}{a:reference}
An ordinary input along a curve, real on the real
axis. Its regularity and the Cauchy--Riemann identities
on the axis control its change with height.

\term{Graph profile}{i:profile}
A family of states of the ordinary variables along the
test, one state for each level. At a join corresponding
states differ exponentially little. A new scalar
equation is solved at every level to form a new profile.

\term{Site and trial}{i:sites}
A site specifies a curve, a time and an independent
ordinary input $r=p+ih\rho$. A trial is a holomorphic
function of time taking that value there. Restricting
to the trial permits a one-variable maximum estimate.
The jet at the site still includes independent derivatives
in $r$.

\term{Faithful rate map}{a:rate}
A strictly increasing map $\iota$ on node indices which
preserves dependent nodes and carries their logarithmic
coefficient rows by zero extension. The image of a
free node may be dependent. To project independent
node slots, take entries with indices $\iota(j)$.
The two layouts may have unrelated samples.

\term{Moving test and delay}{a:moving}
A family of paths indexed by a set with a proper
filter (one that excludes the empty set), with
starting abscissas at which all the real logarithms
and their ordered gaps tend to infinity. A delay
of $k$ moves each starting abscissa forward by $10k$.

\term{Interior filter}{a:interior}
An eventual assertion on this filter holds on the
core of the fastest node of every admissible
moving test. The ordinary neighbourhood, delay
and lower threshold for the side parameter are
chosen before the tests. It allows comparison
of two functions even if they differ away from
the tested inputs.

\term{Uniform action}{a:uniform}
Fix a function of all the node and ordinary slots
and an ordinary limiting function. On every receiving
layout, for every faithful map and choice of analytic
background germs, the displaced function must have
a tree as in Definition~\ref{a:jettrace}. Use the same tree
across the moving tests of that layout and choice.
Its root agrees with the displaced function eventually
on the interior filter. Its central leaf agrees near
the ordinary centre with the displaced limit.

\term{Sufficient estimates for a uniform action}{a:jointaction}
In the passage proofs (Q) fixes common choices.
Clauses (U1)--(U5) concern agreement, the tree,
jet bounds, transitions and concentration.
Lemma~\ref{a:certify} shows how these estimates
give the uniform action.

\term{Pivot}{i:pivot}
An equation with a nonzero limiting derivative in the
ordinary coordinate to be solved for. The derivative
is taken on the graph already obtained, so it includes
the motion of previously solved coordinates.

\subsection{Endpoint maps}

\term{Slots and clocks}{t:guards}
Slots are independent arguments. A clock is a positive
length or rate argument, for example $L$ or $W$.
It can stay bounded. A divergent clock has the
representation \eqref{t:action} in terms of nodes and
ordinary inputs. Geometry can prescribe relations between
slots. To take partial derivatives we first vary them
independently.

\term{Physical input}{t:selection}
Also called a physical read. It is the expression for an
argument used in the actual endpoint equation after the
change to node and ordinary coordinates. The additional
ratio and logarithm slots carry domain conditions.

\term{Layers}{t:box}
On $0\le t\le1$ the two basic shapes are $e^{-st}$
and $e^{-s(1-t)}$. At large positive speed $s$ they
concentrate at opposite ends of the interval. The
letter $s$ here is local to the differential equation.

\term{Resonance}{t:layers}
Two rates or sums of rates may coincide. Individual
terms obtained by partial fractions may diverge at a
coincidence. The group of terms belonging to the
coinciding rates has a finite analytic value.

\term{Group of rates}{t:cluster}
Also called a cluster. Terms with the same principal
exponential rate are combined before taking the limit
of the ratio of the clocks.

\term{Additive passage}{t:clock}
Also called an absolute passage. The independent variable
$v$ ranges between $q$ and $v_+$. The corrected variable
is $\chi(v)=v+\delta q\log(v/q)$. Its outer endpoint
is $p_+=P$ and $L=P-q$.

\term{Sectorial kernel}{t:kernel}
A function on one of two complex sectors, with controlled
growth and a controlled expansion in inverse powers.
Separate kernels on the two sides can have the same
expansion.

\term{Mesh and charge}{t:charge}
If $l$ layers start at the left and $m$ at the right,
in units of a common rate $\omega$, every pair of
opposite units supplies the same factor $e^{-\omega L}$.
The unit $\omega$ is the mesh. The common charge counts
these pairs, $\min(l,m)$. The inner and outer endpoint
charges are $m$ and $l$ respectively.

\term{Endpoint recovery}{t:recover}
The approximate coordinate equations at the two ends
are solved for the final state. The error is bounded
for each prescribed finite exponential order on the
outer flank, taking the side parameter sufficiently
large for that order. The original endpoint function
remains the root of the tree.

\observation{To return from these estimates to the statement about
closed curves, follow the argument on p.~\pageref{f:chapter}.}

\end{document}